\documentclass[11pt]{article}
\usepackage[a4paper,left=19.5mm,right=19.5mm,top=21.5mm,bottom=20.5mm,headheight=16pt,headsep=11pt,footskip=25pt]{geometry}
\usepackage{cmap}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern}
\input{t1lmr.fd}\DeclareFontShape{T1}{lmr}{bx}{sc}{<->ssub*cmr/bx/sc}{}\DeclareFontShape{T1}{lmr}{m}{scit}{<->ssub*lmr/m/sc}{}
\usepackage{textcomp}
\usepackage[french,english]{babel}
\usepackage{amsmath}
\usepackage{amssymb}
\usepackage{array}
\usepackage{graphicx}
\usepackage{needspace}
\usepackage{paracol}
\usepackage{tikz}
\usepackage[protrusion=true,expansion=false]{microtype}
\microtypesetup{letterspace=150}
\usepackage{xcolor}
\usepackage[unicode,colorlinks=true,linkcolor={blue!50!black},urlcolor={blue!50!black},bookmarksnumbered=false,bookmarksopen=true,bookmarksopenlevel=0,pdfpagemode=UseOutlines,hypertexnames=false,hyperfootnotes=false]{hyperref}
\usepackage[user,abspage,lastpage]{zref}
\input{glyphtounicode}\pdfgentounicode=1
\usepackage{bookmark}
\usepackage{etoolbox}
\definecolor{Ink}{HTML}{182D3E}
\definecolor{Sea}{HTML}{185966}
\definecolor{Ochre}{HTML}{88471F}
\definecolor{Hairline}{HTML}{A8BCC0}
\hypersetup{pdflinkmargin=0pt,pdftitle={Charles Hermite, Papers and Letters on Numbers, Forms and Functions, 1843–1873. Original text with an AI translation into English},
pdfsubject={Sixteen papers and letters by Charles Hermite: his letters to Jacobi on Abelian functions and on the theory of numbers, quadratic forms with conjugate indeterminates (Hermitian forms), the solution of the equation of the fifth degree by elliptic functions, modular equations, the Hermite polynomials, the irrationality of e, and the exponential function with the first proof that e is transcendental, in French with a translation into English. Generated under the coordination of Floris Alderliefste.},
pdfauthor={Charles Hermite},pdfdisplaydoctitle=true,pdfstartview=FitH,linkcolor=Sea,urlcolor=Sea}
\pdftrailerid{}
\makeatletter
\newcommand{\AtKey}[1]{\Hy@raisedlink{\hypertarget{#1}{}}\zref@labelbyprops{#1}{abspage}}
\newcommand{\PageFor}[1]{\zref@extractdefault{#1}{abspage}{--}}
\makeatother
\AtBeginDocument{\dimen\footins=690pt\relax}
\newcommand{\NoteDisplays}{\abovedisplayskip=5pt plus 2pt\belowdisplayskip=5pt plus 2pt\abovedisplayshortskip=2pt plus 2pt\belowdisplayshortskip=3pt plus 2pt\relax}
\makeatletter\AtBeginDocument{\patchcmd{\@footnotetext}{\footnotesize}{\footnotesize\NoteDisplays}{\typeout{NOTES: displays set}}{\patchcmd{\H@@footnotetext}{\footnotesize}{\footnotesize\NoteDisplays}{\typeout{NOTES: displays set (hyperref)}}{\typeout{NOTES: displays NOT set}}}}\makeatother
\makeatletter\AtBeginDocument{\patchcmd{\@footnotetext}{\floatingpenalty\@MM}{\floatingpenalty900 }{\typeout{NOTES: floating penalty changed}}{\patchcmd{\H@@footnotetext}{\floatingpenalty\@MM}{\floatingpenalty900 }{\typeout{NOTES: floating penalty changed (hyperref)}}{\typeout{NOTES: floating penalty NOT changed}}}}\makeatother
\newcommand{\Go}[2]{\hyperlink{#1}{\textcolor{Sea}{#2}}}
\newcommand{\Drop}[3]{\AtKey{#1}\bookmark[dest=Hermite-#1,level=#2]{#3}}
\newcommand{\Rule}{{\color{Hairline}\hrule height .48pt}}
\newcommand{\Series}[1]{{\sffamily\small\bfseries\color{Ochre}\textls[97]{#1}}}
\newcommand{\Banner}[2]{\par\noindent\Series{#1}\par\vspace{7pt}{\huge\color{Ink}\noindent #2\par}\vspace{9pt}\Rule\vspace{12pt}}
\newcommand{\Subhead}[1]{\par\addvspace{12pt}\Needspace{5\baselineskip}\noindent{\large\bfseries\boldmath\color{Ink}#1}\par\nobreak\smallskip}
\newmarks\UnitMarks
\newcommand{\TopID}{\firstmarks\UnitMarks}
\newcommand{\Here}{or}
\newcommand{\Other}{en}
\newcommand{\HereName}{Original}
\newcommand{\OtherName}{English}
\newcommand{\Languages}{or,en}
\csdef{L@or@code}{ORIGINAL}\csdef{L@en@code}{ENGLISH}
\newcommand{\EnterLanguage}[4]{\renewcommand{\Here}{#1}\renewcommand{\Other}{#2}\renewcommand{\HereName}{#3}\renewcommand{\OtherName}{#4}\setcounter{footnote}{0}}
\makeatletter
\newcommand{\LangCodes}{\@for\LC:=\Languages\do{%
 \ifnum\pdfstrcmp{\LC}{\Here}=0 {\bfseries\csname L@\LC @code\endcsname}\else\Go{\LC-\Current}{\csname L@\LC @code\endcsname}\fi\hskip.5em\relax}\unskip}
\newcommand{\ReadHeader}{%
 \begingroup\normalfont\sffamily\footnotesize\color{Ink}\edef\Current{\TopID}%
 \vbox{\hbox to\textwidth{\Go{cover}{\bfseries Hermite}\quad\ifx\Current\@empty\else\UName{\Current}\fi
 \hfil\Go{list-1}{Contents}\quad\Go{glossary}{Glossary}\quad\Go{symbols}{Notation}\qquad\LangCodes}\kern4pt\Rule}\endgroup}
\newcommand{\GuideHeader}{\vbox{\hbox to\textwidth{\normalfont\sffamily\footnotesize\color{Ink}\Go{cover}{\bfseries Hermite}\quad Editorial appendix\hfil
 \Go{list-1}{Contents}\quad\Go{glossary}{Glossary}\quad\Go{symbols}{Notation}\quad\Go{misprints}{Misprints}\quad\Go{edition}{Edition}}\kern4pt\Rule}}
\def\ps@reading{\def\@oddhead{\ReadHeader}\let\@evenhead\@oddhead
 \def\@oddfoot{\hfil{\normalfont\sffamily\small\color{Ink}\thepage}\hfil}\let\@evenfoot\@oddfoot}
\def\ps@guide{\def\@oddhead{\GuideHeader}\let\@evenhead\@oddhead
 \def\@oddfoot{\hfil{\normalfont\sffamily\small\color{Ink}\thepage}\hfil}\let\@evenfoot\@oddfoot}
\newlength{\PageCol}
\newcommand{\THead}{\noindent\hbox to\linewidth{\hfil\sffamily\footnotesize\bfseries\color{Ink}\makebox[\PageCol][r]{Original}\makebox[\PageCol][r]{English}}\par\vskip 5pt\Rule}
\newcommand{\ContentsLine}{{\sffamily\small\Go{cover}{Title}\hfill\Go{list-1}{Contents}\hfill\Go{glossary}{Glossary}\quad\Go{symbols}{Notation}\quad\Go{misprints}{Misprints}\quad\Go{edition}{Edition}\hfill\thepage}}
\def\ps@contents{\let\@mkboth\@gobbletwo\let\@oddhead\@empty\let\@evenhead\@empty\def\@oddfoot{\ContentsLine}\let\@evenfoot\@oddfoot}
\newcommand{\ContentsFoot}{}

\newcommand{\PlacePrint}[6]{\csgappto{PrintSide@#4}{\put(192mm,\dimexpr#5sp-\paperheight\relax){%
 \makebox[14mm][l]{\normalfont\sffamily\footnotesize\Go{#1-f-#2-#3#6}{\ifcsname Vol@#2\endcsname{\scriptsize\csname Vol@#2\endcsname}\,\fi#3}}}}}
\AddToHook{shipout/foreground}{\csname PrintSide@\number\c@page\endcsname}
\newcommand{\NF@place}[3]{\AtKey{\Here-f-#1-#2#3}\pdfsavepos
 \begingroup\edef\X{\endgroup\noexpand\write\noexpand\@auxout{\string\PlacePrint{\Other}{#1}{#2}{\noexpand\number\noexpand\c@page}{\noexpand\number\noexpand\pdflastypos}{#3}}}\X}
\newcommand{\NFolio}[2]{\NF@place{#1}{#2}{}}
\newcommand{\NFolioR}[2]{\leavevmode\NF@place{#1}{#2}{r}}
\makeatother
\input{book}
\UnitName{or}{1}{1\enspace Deux lettres à Jacobi}
\UnitName{or}{2}{2\enspace Lettres à Jacobi, théorie des nombres}
\UnitName{or}{3}{3\enspace Formes quadratiques, I}
\UnitName{or}{4}{4\enspace Formes quadratiques, II}
\UnitName{or}{5}{5\enspace Équation du cinquième degré}
\UnitName{or}{6}{6\enspace Lettre à Tannery}
\UnitName{or}{7}{7\enspace Équation du quatrième degré}
\UnitName{or}{8}{8\enspace Théorèmes d’Algèbre}
\UnitName{or}{9}{9\enspace Équations modulaires}
\UnitName{or}{10}{10\enspace Équation modulaire du huitième degré}
\UnitName{or}{11}{11\enspace Développement en série}
\UnitName{or}{12}{12\enspace Fonctions de plusieurs variables}
\UnitName{or}{13}{13\enspace Irrationalité de \(e\)}
\UnitName{or}{14}{14\enspace Lettre à Gordan}
\UnitName{or}{15}{15\enspace Lettre à Borchardt}
\UnitName{or}{16}{16\enspace Fonction exponentielle}
\UnitName{en}{1}{1\enspace Two letters to Jacobi}
\UnitName{en}{2}{2\enspace Letters to Jacobi, theory of numbers}
\UnitName{en}{3}{3\enspace Quadratic forms, I}
\UnitName{en}{4}{4\enspace Quadratic forms, II}
\UnitName{en}{5}{5\enspace Equation of the fifth degree}
\UnitName{en}{6}{6\enspace Letter to Tannery}
\UnitName{en}{7}{7\enspace Equation of the fourth degree}
\UnitName{en}{8}{8\enspace Theorems of algebra}
\UnitName{en}{9}{9\enspace Modular equations}
\UnitName{en}{10}{10\enspace Modular equation of the eighth degree}
\UnitName{en}{11}{11\enspace Expansion in series}
\UnitName{en}{12}{12\enspace Functions of several variables}
\UnitName{en}{13}{13\enspace Irrationality of \(e\)}
\UnitName{en}{14}{14\enspace Letter to Gordan}
\UnitName{en}{15}{15\enspace Letter to Borchardt}
\UnitName{en}{16}{16\enspace Exponential function}

\begin{document}
\makeatletter\@ifpackagewith{babel}{german}{\shorthandoff{"}}{}\makeatother
\Drop{cover}{0}{Charles Hermite}
\noindent\Series{READING EDITION, ORIGINAL AND ENGLISH}\hfill{\sffamily\small\color{Sea}1843 to 1873}\par
\vspace*{8mm}
\noindent{\LARGE\color{Ink}Charles Hermite}\par
\vskip 6mm
\noindent{\fontsize{27}{33}\selectfont\color{Ink}\raggedright Papers and Letters on Numbers, Forms and Functions\par}
\vskip 3.5mm
\noindent{\large\color{Ink}with the letter of 1900 to Jules Tannery\par}
\vskip 5mm\Rule\vskip 4.5mm
\noindent{\large Hermite asks Jacobi how to tell one kind of algebraic number from another. He shows how to write the five roots of a quintic as functions of a single variable. In the last paper he proves that \(e\) is transcendental.\par}
\vskip 5mm
\begingroup
\newcommand{\ReadingChoice}[3]{\par\vskip 7pt\noindent
 \Go{#1}{\hbox to\linewidth{\vbox{\hbox{\fontsize{19}{23}\selectfont #2}\kern 5pt\hbox{\large\color{Ink}#3}}\hfil\raisebox{10pt}{\large\sffamily PDF p.~\PageFor{#1}\enspace{\Large\(\longrightarrow\)}}}}\par\vskip 8pt\Rule}
\noindent\Series{READ THE TEXT}\par\vskip 6pt\Rule
\ReadingChoice{or-1}{Original text, AI-transcribed}{French}
\ReadingChoice{en-1}{English translation}{AI translation of all sixteen items}
\endgroup
\vskip 6mm
\noindent\begin{minipage}[t]{.52\linewidth}
\Series{IN ENGLISH}\par\vskip 7pt
\large\raggedright
\Go{list-1}{Contents}\par\smallskip
\Go{en-2}{Letters to Jacobi on numbers (1850)}\par\smallskip
\Go{en-4}{Hermitian forms (1854)}\par\smallskip
\Go{en-5}{The quintic (1858)}\par\smallskip
\Go{en-11}{Hermite polynomials (1864)}\par\smallskip
\Go{en-16}{The transcendence of \(e\) (1873)}\par
\end{minipage}\hfill
\begin{minipage}[t]{.42\linewidth}
\Series{TO CONSULT}\par\vskip 7pt
\large\raggedright
\Go{glossary}{Glossary}\par\smallskip
\Go{symbols}{Notation}\par\smallskip
\Go{misprints}{Misprints}\par\smallskip
\Go{after}{Notes}\par\smallskip
\Go{edition}{Text, sources and credits}\par
\end{minipage}
\vfill
\noindent\begin{minipage}{.91\linewidth}
\raggedright\small The words at the top of a page lead to the same paper in the other language. The numbers in the margin are the page numbers of the print and lead to the same page in the other language.\par
\end{minipage}
\vskip 4mm\Rule\vskip 3mm
\noindent{\sffamily\small\color{Ink}Generated under the coordination of Floris Alderliefste}\par
\clearpage

\pagestyle{contents}\Drop{list-1}{0}{Contents}
\Banner{CONTENTS}{The papers in the order of the years}
\THead
\URow{1}{1}{Extraits de deux lettres à M. Jacobi}{Extracts from Two Letters from Mr. Charles Hermite to Mr. Jacobi}{\emph{J.~reine angew.\ Math.} 32 (1846), pp.~277--299; \emph{\OE uvres}~I, pp.~10--37}
\URow{2}{2}{Lettres à M. Jacobi sur différents objets de la théorie des nombres}{Letters from Mr. Hermite to Mr. Jacobi on Various Topics in the Theory of Numbers}{\emph{J.~reine angew.\ Math.} 40 (1850), pp.~261--315; \emph{\OE uvres}~I, pp.~100--163}
\URow{3}{3}{Sur la théorie des formes quadratiques. Premier mémoire}{On the Theory of Quadratic Forms}{\emph{J.~reine angew.\ Math.} 47 (1854), pp.~313--342; \emph{\OE uvres}~I, pp.~200--233}
\URow{4}{4}{Sur la théorie des formes quadratiques. Second mémoire}{On the Theory of Quadratic Forms}{\emph{J.~reine angew.\ Math.} 47 (1854), pp.~343--368; \emph{\OE uvres}~I, pp.~234--263}
\URow{5}{5}{Sur la résolution de l'équation du cinquième degré}{On the Solution of the Equation of the Fifth Degree}{\emph{C.~R.\ Acad.\ Sci.\ Paris} 46 (1858), p.~508; \emph{\OE uvres}~II, pp.~5--12}
\URow{6}{6}{Lettre à M. Jules Tannery sur les fonctions modulaires}{Letter from Charles Hermite to Mr. Jules Tannery on Modular Functions }{\emph{\OE uvres}~II, pp.~13--21}
\URow{7}{7}{Sur la résolution de l'équation du quatrième degré}{On the Solution of the Equation of the Fourth Degree}{\emph{C.~R.\ Acad.\ Sci.\ Paris} 46 (1858), p.~715; \emph{\OE uvres}~II, pp.~22--29}
\URow{8}{8}{Sur quelques théorèmes d'Algèbre et la résolution de l'équation du quatrième degré}{On Some Theorems of Algebra and the Solution of the Equation of the Fourth Degree}{\emph{C.~R.\ Acad.\ Sci.\ Paris} 46 (1858), p.~961; \emph{\OE uvres}~II, pp.~30--37}
\URow{9}{9}{Sur la théorie des équations modulaires}{On the Theory of Modular Equations}{\emph{C.~R.\ Acad.\ Sci.\ Paris} 48 (1859), pp.~940, 1079, 1096, and 49 (1859), pp.~16, 110, 141; \emph{\OE uvres}~II, pp.~38--82}
\URow{10}{10}{Sur l'abaissement de l'équation modulaire du huitième degré}{On the Lowering of the Modular Equation of the Eighth Degree}{\emph{Ann.\ Mat.\ Pura Appl.} 2 (1859), p.~59; \emph{\OE uvres}~II, pp.~83--86}
\URow{11}{11}{Sur un nouveau développement en série des fonctions}{On a New Series Expansion of Functions}{\emph{C.~R.\ Acad.\ Sci.\ Paris} 58 (1864), pp.~93 and 266; \emph{\OE uvres}~II, pp.~293--308}
\URow{12}{12}{Sur quelques développements en série de fonctions de plusieurs variables}{On Some Series Expansions of Functions of Several Variables}{\emph{C.~R.\ Acad.\ Sci.\ Paris} 60 (1865), pp.~370, 432, 461 and 512; \emph{\OE uvres}~II, pp.~319--346}
\URow{13}{13}{Sur l'irrationalité de la base des logarithmes hyperboliques}{On the Irrationality of the Base of the Hyperbolic Logarithms}{\emph{Report of the British Association} 43 (1873), pp.~22--23; \emph{\OE uvres}~III, pp.~127--130}
\URow{14}{14}{Lettre à M. Paul Gordan sur l'expression \(U\sin x+V\cos x+W\)}{Extract from a Letter from Mr. Ch. Hermite to Mr. Paul Gordan on the Expression \(U\sin x+V\cos x+W\)}{\emph{J.~reine angew.\ Math.} 76 (1873), pp.~303--311; \emph{\OE uvres}~III, pp.~135--145}
\URow{15}{15}{Lettre à M. Borchardt sur quelques approximations algébriques}{Extract from a Letter from Mr. Ch. Hermite to Mr. Borchardt on Some Algebraic Approximations}{\emph{J.~reine angew.\ Math.} 76 (1873), pp.~342--344; \emph{\OE uvres}~III, pp.~146--149}
\URow{16}{16}{Sur la fonction exponentielle}{On the Exponential Function}{\emph{C.~R.\ Acad.\ Sci.\ Paris} 77 (1873), pp.~18--24, 74--79, 226--233 and 285--293; \emph{\OE uvres}~III, pp.~150--181}
\ContentsFoot\clearpage

\pagestyle{reading}
\begingroup\EnterLanguage{or}{en}{Original}{English}
\bookmark[dest=Hermite-or-1,level=0]{AI-transcribed original text}
\selectlanguage{french}\frenchspacing\NoAutoSpacing
\clearpage\AtKey{\Here-1}
\UnitStart{1}{No. 1}{1. Deux lettres à Jacobi (1843)}
\Source{\emph{J.~reine angew.\ Math.} 32 (1846), pp.~277--299; \emph{\OE uvres}~I, pp.~10--37}
\PaperTitle{\NFolio{HM43}{10}EXTRAITS DE DEUX LETTRES DE M. CHARLES HERMITE A M. JACOBI.}
\Center{Tome I des \emph{Opuscula mathematica} de Jacobi, 1846 et \emph{Journal de Crelle}, Tome 32.}
\Head{I.}
\Right{Paris, Janvier 1843.}
L'étude de votre Mémoire publié dans le \emph{Journal de M. Crelle} sous le titre: \emph{De functionibus quadrupliciter periodicis quibus theoria transcendentium Abelianarum innititur}, m'a conduit, pour la division des arguments dans ces fonctions, à un théorème analogue à celui que vous avez donné dans le troisième Volume du même journal, pour obtenir l'expression la plus simple des racines des équations traitées par Abel. M. Liouville m'a engagé à vous écrire pour vous soumettre ce Travail; oserais-je espérer Monsieur, que vous daignerez l'accueillir avec toute l'indulgence dont il a besoin?

Soit
\[\begin{gathered} \Delta(x)=\sqrt{[x(1-x)(1-\varkappa^{2}x)(1-\lambda^{2}x)(1-\mu^{2}x)]}; \\ u=\int_{0}^{x}\frac{(\alpha+\beta x)\partial x}{\Delta(x)}+\int_{0}^{y}\frac{(\alpha+\beta y)\partial y}{\Delta(y)}, \\ u'=\int_{0}^{x}\frac{(\alpha'+\beta' x)\partial x}{\Delta(x)}+\int_{0}^{y}\frac{(\alpha'+\beta' y)\partial y}{\Delta(y)}, \\ x=\lambda_{0}(u, u'), \quad y=\lambda_{1}(u, u'). \end{gathered}\] \NFolio{HM43}{11}Faisons pour abréger
\[x_{n}=\lambda_{0}(nu, nu'), \quad y_{n}=\lambda_{1}(nu, nu');\]
ces deux quantités seront déterminées simultanément par les deux racines d'une équation du second degré,
\[Ux_{n}^{2}+U'x_{n}+U''=0,\]
dont les coefficients seront des fonctions rationnelles de \(x\), \(y\), \(\Delta(x)\), \(\Delta(y)\); j'ai trouvé qu'ils étaient de la forme \(P+Q\Delta(x)\Delta(y)\), où \(P\) et \(Q\) sont des fonctions rationnelles de \(x\) et \(y\); mais cette remarque n'est pas essentielle pour ce qui suit.

Je partirai de ce que les racines simultanées des deux équations
\[\EqKey{or-eq-5-A}Ux_{n}^{2}+U'x_{n}+U''=0, \quad Uy_{n}^{2}+U'y_{n}+U''=0 \tag{A}\]
sont données par les formules
\[\begin{aligned} x=\lambda_{0}\Bigg(&u+\frac{mi_{1}\sqrt{-1}+m'i_{2}+m''i_{3}\sqrt{-1}+m'''i_{4}}{n}, \\ &u'+\frac{mi_{1}'\sqrt{-1}+m'i_{2}'+m''i_{3}'\sqrt{-1}+m'''i_{4}'}{n}\Bigg), \\ y=\lambda_{1}\Bigg(&u+\frac{mi_{1}\sqrt{-1}+m'i_{2}+m''i_{3}\sqrt{-1}+m'''i_{4}}{n}, \\ &u'+\frac{mi_{1}'\sqrt{-1}+m'i_{2}'+m''i_{3}'\sqrt{-1}+m'''i_{4}'}{n}\Bigg), \end{aligned}\]
en attribuant aux nombres entiers \(m\), \(m'\), \(m''\), \(m'''\) les valeurs 0, 1, 2, \(\ldots\), \(n-1\).

Cela posé, soit pour abréger
\[\begin{aligned} I&=mi_{1}\sqrt{-1}+m'i_{2}+m''i_{3}\sqrt{-1}+m'''i_{4}, \\ I'&=mi_{1}'\sqrt{-1}+m'i_{2}'+m''i_{3}'\sqrt{-1}+m'''i_{4}', \end{aligned}\]
et désignons par \(f(x, y)\) une fonction rationnelle symétrique de \(x\) et \(y\), et par \(p\), \(q\), \(r\), \(s\) quatre racines de l'équation binome \(x^{n}=1\), je dis que l'on aura
\[\EqKey{or-eq-6-B}\begin{aligned} &\sum_{0}^{n-1}{}_{m'''}\sum_{0}^{n-1}{}_{m''}\sum_{0}^{n-1}{}_{m'}\sum_{0}^{n-1}{}_{m}\left\{f\left[\lambda_{0}\left(u+\frac{I}{n}, u'+\frac{I'}{n}\right),\right.\right. \\ &\qquad\left.\left.\lambda_{1}\left(u+\frac{I}{n}, u'+\frac{I'}{n}\right)\right]\right\}p^{m}q^{m'}r^{m''}s^{m'''} \\ &=\sqrt[n]{\{A+B\Delta[\lambda_{0}(nu, nu')]+C\Delta[\lambda_{1}(nu, nu')]+D\Delta[\lambda_{0}(nu, nu')]\Delta[\lambda_{1}(nu, nu')]\}}, \end{aligned} \tag{B}\] \NFolio{HM43}{12}\(A\), \(B\), \(C\), \(D\) désignant des fonctions rationnelles de \(\lambda_{0}(nu, nu')\), \(\lambda_{1}(nu, nu')\).

Le premier membre peut d'abord se ramener à une fonction rationnelle de \(\lambda_{0}(u, u')\), \(\lambda_{1}(u, u')\). En effet, d'après la propriété fondamentale des fonctions \(\lambda_{0}\), \(\lambda_{1}\), un terme quelconque, tel que \(f\left[\lambda_{0}\left(u+\frac{I}{n}, u'+\frac{I'}{n}\right), \lambda_{1}\left(u+\frac{I}{n}, u'+\frac{I'}{n}\right)\right]\), pourra être exprimé rationnellement en \(\lambda_{0}(u, u')\), \(\lambda_{1}(u, u')\), \(\Delta[\lambda_{0}(u, u')]\), \(\Delta[\lambda_{1}(u, u')]\), et les quantités analogues relatives à la division des indices. Or on trouve aisément ces formules
\[\begin{aligned} \Delta(x)&=(\alpha+\beta x)\frac{dx}{du}+(\alpha'+\beta' x)\frac{dx}{du'}, \\ \Delta(y)&=(\alpha+\beta y)\frac{dy}{du}+(\alpha'+\beta' y)\frac{dy}{du'}, \end{aligned}\]
qui montrent que les radicaux carrés \(\Delta[\lambda_{0}(u, u')]\), \(\Delta[\lambda_{1}(u, u')]\) pourront s'exprimer rationnellement en \(\lambda_{0}(u, u')\), \(\lambda_{1}(u, u')\); car en faisant disparaître les irrationnelles des équations \Go{or-eq-5-A}{(A)}, puis les différentiant successivement par rapport à \(u\) et \(u'\), on obtiendra les expressions des dérivées partielles en fonction rationnelle de \(\lambda_{0}(u, u')\) et \(\lambda_{1}(u, u')\).

Représentons le premier membre de l'équation \Go{or-eq-6-B}{(B)} par \(\varphi(u, u')\); on démontrera bien aisément que
\[\begin{aligned} &\varphi\left(u+\frac{ki_{1}\sqrt{-1}+k'i_{2}+k''i_{3}\sqrt{-1}+k'''i_{4}}{n}, u'+\frac{ki_{1}'\sqrt{-1}+k'i_{2}'+k''i_{3}'\sqrt{-1}+k'''i_{4}'}{n}\right) \\ &\quad =p^{-k}q^{-k'}r^{-k''}s^{-k'''}\varphi(u, u'), \end{aligned}\]
quels que soient les entiers \(k\), \(k'\), \(k''\), \(k'''\).

En l'élevant à la puissance \(n^{\text{ième}}\), on obtient donc une fonction rationnelle de \(\lambda_{0}(u, u')\), \(\lambda_{1}(u, u')\), qui ne change point en substituant à ces quantités deux autres quelconques des racines simultanées des équations proposées. Il suit de là et de la théorie des fonctions symétriques des racines d'un système d'équations à plusieurs inconnues, que cette fonction pourra être déterminée rationnellement par les coefficients des équations \Go{or-eq-5-A}{(A)}.

J'observe actuellement qu'il a été introduit les quantités \(\frac{d\lambda_{0}(nu, nu')}{du}\), \(\frac{d\lambda_{0}(nu, nu')}{du'}\), \(\frac{d\lambda_{1}(nu, nu')}{du}\), \(\frac{d\lambda_{1}(nu, nu')}{du'}\) que l'on \NFolio{HM43}{13}pourra éliminer par les formules suivantes:
\[\begin{aligned} (\alpha\beta'-\beta\alpha')\frac{dx}{du}&=\frac{\Delta(x)}{y-x}(\alpha'+\beta' y), & (\alpha'\beta-\beta'\alpha)\frac{dx}{du'}&=\frac{\Delta(x)}{y-x}(\alpha+\beta y), \\ (\alpha\beta'-\beta\alpha')\frac{dy}{du}&=\frac{\Delta(y)}{x-y}(\alpha'+\beta' x), & (\alpha'\beta-\beta'\alpha)\frac{dx}{du'}\Sic{1}&=\frac{\Delta(y)}{x-y}(\alpha+\beta x). \end{aligned}\]

Or, une fonction rationnelle quelconque des deux radicaux \(\Delta[\lambda_{0}(u, u')]\), \(\Delta[\lambda_{1}(u, u')]\) peut toujours être mise sous la forme
\[a+b\Delta[\lambda_{0}(u, u')]+c\Delta[\lambda_{1}(u, u')]+d\Delta[\lambda_{0}(u, u')]\Delta[\lambda_{1}(u, u')],\]
ce qui achève la démonstration du théorème énoncé.

En supposant successivement \(f(x, y)=x+y\), et \(f(x, y)=xy\), on aura séparément par une somme de \(n^{4}-1\) radicaux \(n^{\text{ièmes}}\) les coefficients d'une équation du second degré, dont les racines détermineront finalement celles des équations proposées. On pourrait aussi faire voir qu'il suffit de connaître l'un d'eux, l'autre se déterminant rationnellement par celui-là.

Pour obtenir la division des indices, soit
\[\begin{aligned} u&=\frac{ki_{1}\sqrt{-1}+k'i_{2}+k''i_{3}\sqrt{-1}+k'''i_{4}}{n}=\frac{I}{n}, \\ u'&=\frac{ki_{1}'\sqrt{-1}+k'i_{2}'+k''i_{3}'\sqrt{-1}+k'''i_{4}'}{n}=\frac{I'}{n}; \end{aligned}\]
on aura \(x_{n}=0\), \(y_{n}=0\), et les équations à résoudre seront
\[\EqKey{or-eq-13-C}U'=0, \quad U''=0; \tag{C}\]
leurs racines seront comprises dans les formules
\[\begin{aligned} x&=\lambda_{0}\left(\frac{mi_{1}\sqrt{-1}+m'i_{2}+m''i_{3}\sqrt{-1}+m'''i_{4}}{n}, \frac{mi_{1}'\sqrt{-1}+m'i_{2}'+m''i_{3}'\sqrt{-1}+m'''i_{4}'}{n}\right), \\ y&=\lambda_{1}\left(\frac{mi_{1}\sqrt{-1}+m'i_{2}+m''i_{3}\sqrt{-1}+m'''i_{4}}{n}, \frac{mi_{1}'\sqrt{-1}+m'i_{2}'+m''i_{3}'\sqrt{-1}+m'''i_{4}'}{n}\right), \end{aligned}\]
en attribuant aux nombres entiers \(m\), \(m'\), \(m''\), \(m'''\) les valeurs 0, 1, 2, \(\ldots\), \(n-1\). Mais si l'on suppose \(n\) premier et impair, on verra aisément qu'en supposant successivement
\[\EqKey{or-eq-13-D}\left\{\begin{aligned} &I_{1}=i_{1}\sqrt{-1}, \quad I_{1}'=i_{1}'\sqrt{-1}; \quad I_{2}=\mu i_{1}\sqrt{-1}+i_{2}, \quad I_{2}'=\mu i_{1}'\sqrt{-1}+i_{2}'; \\ &I_{3}=\mu i_{1}\sqrt{-1}+\mu' i_{2}+i_{3}\sqrt{-1}, \quad I_{3}'=\mu i_{1}'\sqrt{-1}+\mu' i_{2}'+i_{3}'\sqrt{-1}; \\ &I_{4}=\mu i_{1}\sqrt{-1}+\mu' i_{2}+\mu'' i_{3}\sqrt{-1}+i_{4}, \quad I_{4}'=\mu i_{1}'\sqrt{-1}+\mu' i_{2}'+\mu'' i_{3}'\sqrt{-1}+i_{4}'; \end{aligned}\right. \tag{D}\] \NFolio{HM43}{14}on pourra leur substituer les suivantes
\[\begin{aligned} x&=\lambda_{0}\left(m\frac{I_{1}}{n}, m\frac{I_{1}'}{n}\right), & y&=\lambda_{1}\left(m\frac{I_{1}}{n}, m\frac{I_{1}'}{n}\right), \\ x&=\lambda_{0}\left(m\frac{I_{2}}{n}, m\frac{I_{2}'}{n}\right), & y&=\lambda_{1}\left(m\frac{I_{2}}{n}, m\frac{I_{2}'}{n}\right), \\ x&=\lambda_{0}\left(m\frac{I_{3}}{n}, m\frac{I_{3}'}{n}\right), & y&=\lambda_{1}\left(m\frac{I_{3}}{n}, m\frac{I_{3}'}{n}\right), \\ x&=\lambda_{0}\left(m\frac{I_{4}}{n}, m\frac{I_{4}'}{n}\right), & y&=\lambda_{1}\left(m\frac{I_{4}}{n}, m\frac{I_{4}'}{n}\right), \end{aligned}\]
en excluant la solution zéro, et donnant à \(m\) les valeurs 1, 2, \(\ldots\), \(n-1\) et à \(\mu\), \(\mu'\), \(\mu''\) les valeurs 0, 1, 2, \(\ldots\), \(n-1\).

Mais comme les intégrales qui entrent dans les expressions de \(u\) et \(u'\) ont été prises à la limite inférieure zéro, on a \(\lambda_{0}(-u, -u')=\lambda_{0}(u, u')\), \(\lambda_{1}(-u, -u')=\lambda_{1}(u, u')\), d'où il arrive que les \(n^{4}-1\) solutions des équations \Go{or-eq-13-C}{(C)} sont égales deux à deux; et il suffira de prendre, dans les formules précédentes, \(m=1\), 2, \(\ldots\), \(\frac{1}{2}(n-1)\).

Soit toujours \(f(x, y)\) une fonction rationnelle et symétrique de \(x\) et \(y\); on établira d'abord qu'en désignant par \(I\) l'une des quantités \(I_{1}\), \(I_{2}\), \(I_{3}\), \(I_{4}\), par \(I'\) la quantité correspondante au second argument, l'expression
\[f\left[\lambda_{0}\left(k\frac{I}{n}, k\frac{I'}{n}\right), \lambda_{1}\left(k\frac{I}{n}, k\frac{I'}{n}\right)\right]\]
peut se ramener, quel que soit le nombre entier \(k\), à une fonction rationnelle de \(\lambda_{0}\left(\frac{I}{n}, \frac{I'}{n}\right)\), \(\lambda_{1}\left(\frac{I}{n}, \frac{I'}{n}\right)\). Cela résulte de ce que les radicaux \(\Delta\left[\lambda_{0}\left(\frac{I}{n}, \frac{I'}{n}\right)\right]\), \(\Delta\left[\lambda_{1}\left(\frac{I}{n}, \frac{I'}{n}\right)\right]\) s'expriment eux-mêmes rationnellement en \(\lambda_{0}\left(\frac{I}{n}, \frac{I'}{n}\right)\), \(\lambda_{1}\left(\frac{I}{n}, \frac{I'}{n}\right)\), comme il est facile de le voir d'après ce qui a été dit plus haut.

Cela posé, l'expression
\[\sum_{0}^{\frac{1}{2}(n-1)}{}_{k}\left\{f\left[\lambda_{0}\left(k\frac{I}{n}, k\frac{I'}{n}\right), \lambda_{1}\left(k\frac{I}{n}, k\frac{I'}{n}\right)\right]\right\}^{l},\]
où \(l\) est un entier quelconque, pourra être ramenée à une fonction rationnelle et symétrique de \(\lambda_{0}\left(\frac{I}{n}, \frac{I'}{n}\right)\), \(\lambda_{1}\left(\frac{I}{n}, \frac{I'}{n}\right)\), que je représenterai, \NFolio{HM43}{15}pour abréger, par \(\varphi\left(\frac{I}{n}, \frac{I'}{n}\right)\), et que l'on démontrera aisément jouir de la propriété que
\[\varphi\left(\nu\frac{I}{n}, \nu\frac{I'}{n}\right)=\varphi\left(\frac{I}{n}, \frac{I'}{n}\right),\]
quel que soit le nombre entier \(\nu\).

Donc, donnant successivement à \(I\) et \(I'\) toutes les valeurs correspondantes comprises dans les formules \Go{or-eq-13-D}{(D)}, on pourra construire une équation entièrement rationnelle, qui aura pour racines les valeurs qui en résulteront pour la fonction \(\varphi\left(\frac{I}{n}, \frac{I'}{n}\right)\).

Il est bien facile de voir que son degré sera le nombre
\[1+n+n^{2}+n^{3}=\frac{n^{4}-1}{n-1}:\]
ainsi, l'équation de degré \(\frac{1}{2}(n^{4}-1)\) de laquelle dépend la détermination d'une fonction rationnelle symétrique de \(\lambda_{0}\left(\frac{I}{n}, \frac{I'}{n}\right)\), \(\lambda_{1}\left(\frac{I}{n}, \frac{I'}{n}\right)\), peut être décomposée en \(\frac{n^{4}-1}{n-1}\) facteurs du degré \(\frac{1}{2}(n-1)\), au moyen des racines d'une équation rationnelle du degré \(\frac{n^{4}-1}{n-1}\).

Les équations de degré \(\frac{1}{2}(n-1)\) sont résolubles par radicaux. Pour le faire voir en peu de mots, soit \(\rho\) une racine primitive par rapport au nombre premier \(n\), on établira d'abord que leurs racines peuvent être représentées par la formule
\[f\left[\lambda_{0}\left(\rho^{k}\frac{I}{n}, \rho^{k}\frac{I'}{n}\right), \lambda_{1}\left(\rho^{k}\frac{I}{n}, \rho^{k}\frac{I'}{n}\right)\right],\]
en supposant \(k=0\), 1, 2, \(\ldots\), \(\frac{1}{2}(n-3)\); et si l'on considère la puissance de degré \(\frac{1}{2}(n-1)\) de l'expression
\[\sum_{0}^{\frac{1}{2}(n-3)}{}_{k}f\left[\lambda_{0}\left(\rho^{k}\frac{I}{n}, \rho^{k}\frac{I'}{n}\right), \lambda_{1}\left(\rho^{k}\frac{I}{n}, \rho^{k}\frac{I'}{n}\right)\right]\theta^{k},\]
où \(\theta\) est une racine de \(\theta^{\frac{1}{2}(n-1)}-1=0\), on verra qu'elle peut être ramenée à une fonction rationnelle et symétrique de \(\lambda_{0}\left(\frac{I}{n}, \frac{I'}{n}\right)\), \(\lambda_{1}\left(\frac{I}{n}, \frac{I'}{n}\right)\) que je représenterai, pour abréger, par \(\psi\left(\frac{I}{n}, \frac{I'}{n}\right)\), et qui \NFolio{HM43}{16}jouira, comme la fonction \(\varphi\), de la propriété que
\[\psi\left(\frac{\nu I}{n}, \frac{\nu I'}{n}\right)=\psi\left(\frac{I}{n}, \frac{I'}{n}\right).\]
Dès lors on démontre aisément qu'on peut trouver une fonction rationnelle \(F(x)\) telle que, pour toutes les valeurs de \(I\) et \(I'\) comprises dans les formules \Go{or-eq-13-D}{(D)}, on ait
\[\psi\left(\frac{I}{n}, \frac{I'}{n}\right)=F\left[\varphi\left(\frac{I}{n}, \frac{I'}{n}\right)\right].\]
Or, connaissant la fonction \(\psi\), on sait comment en déduire toutes les racines de l'équation proposée.

Les considérations précédentes semblent pouvoir s'appliquer également aux autres classes des transcendantes nommées généralement par Legendre \emph{fonctions ultra-elliptiques}; il est facile en effet de trouver les formules suivantes. Soit
\[\begin{aligned} \Delta(x)&=\sqrt{[x(1-x)(1-\lambda_{1}^{2}x)\ldots(1-\lambda_{2n+1}^{2}x)]}, \\ \theta_{k}(x)&=\alpha_{k}+\beta_{k}x+\gamma_{k}x^{2}+\ldots+\eta_{k}x^{n}, \\ \Phi_{k}(x)&=\int_{0}^{x}\frac{\theta_{k}(x)dx}{\Delta(x)}; \end{aligned}\]
posons
\[\begin{array}{l} u_{0}=\Phi_{0}(x_{0})+\Phi_{0}(x_{1})+\ldots+\Phi_{0}(x_{n}), \\ u_{1}=\Phi_{1}(x_{0})+\Phi_{1}(x_{1})+\ldots+\Phi_{1}(x_{n}), \\ \hdotsfor{1}, \\ u_{n}=\Phi_{n}(x_{0})+\Phi_{n}(x_{1})+\ldots+\Phi_{n}(x_{n}), \end{array}\]
et soit
\[\begin{array}{l} x_{0}=\lambda_{0}(u_{0}, u_{1}, \ldots, u_{n}), \\ x_{1}=\lambda_{1}(u_{0}, u_{1}, \ldots, u_{n}), \\ \hdotsfor{1}, \\ x_{n}=\lambda_{n}(u_{0}, u_{1}, \ldots, u_{n}), \end{array}\]
on aura
\[\begin{array}{l} \Delta(x_{0})=\theta_{0}(x_{0})\frac{dx_{0}}{du_{0}}+\theta_{1}(x_{0})\frac{dx_{0}}{du_{1}}+\theta_{2}(x_{0})\frac{dx_{0}}{du_{2}}+\ldots+\theta_{n}(x_{0})\frac{dx_{0}}{du_{n}}, \\[7pt] \Delta(x_{1})=\theta_{0}(x_{1})\frac{dx_{1}}{du_{0}}+\theta_{1}(x_{1})\frac{dx_{1}}{du_{1}}+\theta_{2}(x_{1})\frac{dx_{1}}{du_{2}}+\ldots+\theta_{n}(x_{1})\frac{dx_{1}}{du_{n}}, \\[7pt] \hdotsfor{1}, \\ \Delta(x_{n})=\theta_{0}(x_{n})\frac{dx_{n}}{du_{0}}+\theta_{1}(x_{n})\frac{dx_{n}}{du_{1}}+\theta_{2}(x_{n})\frac{dx_{n}}{du_{2}}+\ldots+\theta_{n}(x_{n})\frac{dx_{n}}{du_{n}}. \end{array}\] \NFolio{HM43}{17}Les fonctions \(\theta\) étant du degré \(n\), on trouve aussi que les racines de l'équation du \(n^{\text{ième}}\) degré
\[0=\theta_{0}(x)\frac{dx_{k}}{du_{0}}+\theta_{1}(x)\frac{dx_{k}}{du_{1}}+\theta_{2}(x)\frac{dx_{k}}{du_{2}}+\ldots+\theta_{n}(x)\frac{dx_{k}}{du_{n}}\]
sont les \(n\) fonctions \(x_{0}\), \(x_{1}\), \(x_{2}\), \(\ldots\), \(x_{k-1}\), \(x_{k+1}\) \(\ldots\), \(x_{n}\).

En cherchant à déterminer directement le degré des équations relatives à la division des arguments dans les fonctions \(\lambda\), j'ai été conduit à cette remarque, que l'équation algébrique correspondante à l'équation transcendante
\[\Phi(\alpha_{0})+\Phi(\alpha_{1})+\Phi(\alpha_{2})+\ldots+\Phi(\alpha_{n})=\mu\Phi(x)\]
a ses coefficients rationnels en \(x\), quel que soit le nombre entier \(\mu\); mais voici quelque chose de plus étendu.

Considérez la transcendante \(\int_{0}^{x}\frac{\theta(x)\partial x}{\sqrt[n]{[F(x)^{k}]}}\), où \(F(x)\) est un polynome entier du degré \(m\), \(\theta(x)\) un autre polynome d'un degré \(<m\frac{k}{n}-1\). Si l'on suppose \(n\) et \(m\) premiers entre eux, et si l'on fait \(\nu=\frac{1}{2}(m-1)(n-1)\), on sait que la somme d'un nombre quelconque de pareilles intégrales relatives aux variables \(x\), \(y\), \(z\), \(\ldots\) est réductible à une somme composée de \(\nu\) termes seulement, dont les arguments \(\alpha_{0}\), \(\alpha_{1}\), \(\ldots\), \(\alpha_{\nu-1}\) sont déterminés par les racines d'une équation du degré \(\nu\), dont les coefficients sont rationnels en \(x\), \(y\), \(z\), \(\ldots\), \(\sqrt[n]{[F(x)]}\), \(\sqrt[n]{[F(y)]}\), \(\sqrt[n]{[F(z)]}\), \(\ldots\).

Or, si l'on fait \(x=y=z=\ldots\), l'équation correspondante à l'équation transcendante
\[\begin{aligned} &\int_{0}^{\alpha_{0}}\frac{\theta(x)dx}{\sqrt[n]{[F(x)^{k}]}}+\int_{0}^{\alpha_{1}}\frac{\theta(x)dx}{\sqrt[n]{[F(x)^{k}]}}+\ldots \\ &\qquad +\int_{0}^{\alpha_{\nu-1}}\frac{\theta(x)dx}{\sqrt[n]{[F(x)^{k}]}}=\mu\int_{0}^{x}\frac{\theta(x)dx}{\sqrt[n]{[F(x)^{k}]}} \end{aligned}\]
aura tous ses coefficients rationnels en \(x\).

\ShortRule
\NFolio{HM43}{18}\Head{II.}
\Right{Paris, Août 1844.}
La bonté avec laquelle vous avec\Sic{2} accueilli mes premières recherches sur les fonctions abéliennes m'engage à vous écrire une seconde fois, pour vous soumettre quelques nouveaux résultats auxquels j'ai été conduit par l'étude de vos Ouvrages, en essayant d'étendre aux transcendantes plus générales les principales théories des fonctions elliptiques. Mon Travail m'a amené, naturellement, à rechercher la démonstration de quelques-uns des théorèmes que vous avez énoncés dans le \emph{Journal de M. Crelle}; c'est aussi, Monsieur, ce dont je vous demanderai la permission de vous entretenir d'abord; je m'occuperai surtout de l'expression de \(\operatorname{sin\,am}(u, \varkappa)\) par \(\operatorname{sin\,am}\left(\frac{u}{M}, \lambda\right)\), si importante pour la théorie des fonctions elliptiques; mais je ne sais si j'aurai véritablement rencontré les principes qui vous ont conduit à ce beau théorème.

En suivant vos notations, je nommerai \(H(x)\), \(\Theta(x)\) les deux fonctions qui donnent
\[\operatorname{sin\,am}(x)=\frac{1}{\sqrt{\varkappa}}\frac{H(x)}{\Theta(x)},\]
et qui satisfont aux conditions
\[\EqKey{or-eq-28-1}\left\{\begin{aligned} \Theta(x+2iK')&=-e^{-\frac{i\pi}{K}(x+iK')}\Theta(x), \\ \Theta(x+2K)&=\Theta(x), \\ H(x+2iK')&=-e^{-\frac{i\pi}{K}(x+iK')}H(x), \\ H(x+2K)&=-H(x); \end{aligned}\right. \tag{1}\]
et voici d'abord une remarque sur laquelle je me fonderai principalement. Soit \(\Phi(x)\) une fonction définie par l'équation
\[\EqKey{or-eq-28-2}\Phi(x+2iK')=-e^{-\frac{i\pi}{K}(x+iK')}\Phi(x) \tag{2}\]
et par la condition de périodicité
\[\EqKey{or-eq-28-3}\Phi(x+4K)=\Phi(x), \tag{3}\] \NFolio{HM43}{19}on trouvera qu'en supposant
\[\Phi(x)=\sum_{-\infty}^{+\infty}{}_{m}a_{m}e^{m\frac{i\pi x}{2K}}\]
les coefficients se déterminent de la manière suivante:
\[a_{2\mu}=(-1)^{\mu}a_{0}q^{\mu^{2}}, \quad a_{2\mu+1}=(-1)^{\mu}a_{1}q^{\mu(\mu+1)},\]
de sorte qu'en employant les fonctions \(H\) et \(\Theta\) on a
\[\Phi(x)=AH(x)+B\Theta(x).\]

Cela posé, soient \(n\) un nombre premier, \(p\) un entier compris entre 0 et \(n-1\); faisons \(\alpha=e^{-p\frac{8i\pi}{n}}\) et considérons la somme
\[\begin{aligned} &\frac{H(x)}{\Theta(x)}+\alpha\frac{H\left(x+\frac{4K}{n}\right)}{\Theta\left(x+\frac{4K}{n}\right)}+\alpha^{2}\frac{H\left(x+\frac{8K}{n}\right)}{\Theta\left(x+\frac{8K}{n}\right)}+\ldots \\ &\qquad +\alpha^{n-1}\frac{H\left[x+\frac{4(n-1)K}{n}\right]}{\Theta\left[x+\frac{4(n-1)K}{n}\right]}; \end{aligned}\]
nommons \(\Phi(x)\) le numérateur et \(\Phi_{0}(x)\) le dénominateur, savoir:
\[\Phi_{0}(x)=\Theta(x)\Theta\left(x+\frac{4K}{n}\right)\Theta\left(x+\frac{8K}{n}\right)\ldots\Theta\left(x+\frac{4(n-1)K}{n}\right);\]
on déduit sans peine de la propriété fondamentale des \(\Theta\), qui est exprimée par l'égalité \Go{or-eq-28-1}{(1)}, la condition
\[\Phi_{0}(x+2iK')=-e^{-n\frac{i\pi}{K}(x+iK')}\Phi_{0}(x),\]
et il est clair que l'on a
\[\Phi_{0}\left(x+\frac{4K}{n}\right)=\Phi_{0}(x).\]
Or ces deux équations peuvent être ramenées aux équations \Go{or-eq-28-2}{(2)} et \Go{or-eq-28-3}{(3)}, de la manière suivante. Soit \(\varphi(x)\) une fonction définie par les deux conditions
\[\varphi(x+2iK_{1}')=-e^{-\frac{i\pi}{K_{1}}(x+iK_{1}')}\varphi(x) \text{ et } \varphi(x+4K_{1})=\varphi(x):\] \NFolio{HM43}{20}on aura, d'après ce qui a été dit tout à l'heure,
\[\varphi(x)=AH_{1}(x)+B\Theta_{1}(x),\]
en désignant par \(H_{1}\) et \(\Theta_{1}\) les fonctions \(H\) et \(\Theta\), dans lesquelles \(K\) et \(K'\) seraient supposés devenus \(K_{1}\) et \(K_{1}'\); posons ensuite \(n\frac{K_{1}}{K}=\frac{K_{1}'}{K'}\), et faisons \(x=\frac{nK_{1}}{K}z\); il viendra, comme on le voit facilement
\[\varphi\left[\frac{nK_{1}}{K}(z+2iK')\right]=-e^{-n\frac{i\pi}{K}(z+iK')}\varphi\left(\frac{nK_{1}}{K}z\right)\]
et
\[\varphi\left[\frac{nK_{1}}{K}\left(z+\frac{4K}{n}\right)\right]=\varphi\left(\frac{nK_{1}}{K}z\right).\]

Or ces équations font voir que l'on aura
\[\Phi_{0}(x)=\varphi\left(\frac{nK_{1}}{K}x\right)=AH_{1}\left(\frac{nK_{1}}{K}x\right)+B\Theta_{1}\left(\frac{nK_{1}}{K}x\right),\]
et comme la fonction \(\Phi_{0}\) est paire, il faut faire \(A=0\) et il vient
\[\Phi_{0}(x)=\text{const.}\Theta_{1}\left(\frac{nK_{1}}{K}x\right).\]

Je passe actuellement au numérateur désigné par \(\Phi(x)\). On établit immédiatement qu'il satisfait encore à l'équation
\[\EqKey{or-eq-31-4}\Phi(x+2iK')=-e^{-n\frac{i\pi}{K}(x+iK')}\Phi(x), \tag{4}\]
et l'on peut même observer que chacun des \(n\) produits dont la somme le compose la vérifie isolément. On trouve ensuite, en désignant par \(j\) un nombre entier,
\[\Phi\left(x+\frac{4jK}{n}\right)=\alpha^{-j}\Phi(x).\]
Si donc je pose
\[\Psi(x)=e^{-2p\frac{i\pi x}{K}}\Phi(x),\]
j'aurai
\[\Psi\left(x+\frac{4jK}{n}\right)=\Psi(x).\]
D'ailleurs de l'équation fondamentale \Go{or-eq-31-4}{(4)} on tirera
\[\Psi(x+2iK')=-e^{-n\frac{i\pi}{K}(x+iK')+4p\frac{\pi K'}{K}}\Psi(x),\] \NFolio{HM43}{21}et en mettant \(x-4p\frac{iK'}{n}\) à la place de \(x\), et faisant pour plus de clarté
\[\Psi_{1}(x)=\Psi\left(x-\frac{4piK'}{n}\right),\]
on en déduit
\[\Psi_{1}(x+2iK')=-e^{-n\frac{i\pi}{K}(x+iK')}\Psi_{1}(x).\]
Ainsi par cette transformation nous sommes entièrement ramenés à l'équation \Go{or-eq-31-4}{(4)}. Mais on a la condition de périodicité
\[\Psi_{1}\left(x+\frac{4K}{n}\right)=\Psi_{1}(x),\]
donc, en raisonnant comme plus haut, il viendra
\[\Psi_{1}(x)=AH_{1}\left(\frac{nK_{1}}{K}x\right)+B\Theta_{1}\left(\frac{nK_{1}}{K}x\right).\]

Faisons pour la suite \(\frac{nK_{1}}{K}=\frac{1}{M}\); nous aurons le théorème exprimé par l'égalité
\[\begin{aligned} &\operatorname{sin\,am}(x)+\alpha\operatorname{sin\,am}\left(x+\frac{4K}{n}\right)+\alpha^{2}\operatorname{sin\,am}\left(x+\frac{8K}{n}\right)+\ldots \\ &\quad +\alpha^{n-1}\operatorname{sin\,am}\left[x+\frac{4(n-1)K}{n}\right] \\ &\quad =e^{2p\frac{i\pi x}{K}}\frac{AH_{1}\left(\frac{x}{M}+4p\frac{iK_{1}'}{n}\right)+B\Theta_{1}\left(\frac{x}{M}+4p\frac{iK_{1}'}{n}\right)}{\Theta_{1}\left(\frac{x}{M}\right)}. \end{aligned}\]

J'observe que le premier membre change de signe en augmentant \(x\) de \(2K\); le nombre \(n\) étant impair, il en est de même de la fonction \(H_{1}\left(\frac{x}{M}\right)\); d'ailleurs \(\Theta_{1}\left(\frac{x}{M}\right)\) ne change pas; ainsi il faut faire \(B=0\), et il vient
\[\begin{aligned} &\operatorname{sin\,am}(x)+\alpha\operatorname{sin\,am}\left(x+\frac{4K}{n}\right)+\ldots+\alpha^{n-1}\operatorname{sin\,am}\left[x+\frac{4(n-1)K}{n}\right] \\ &\quad =\text{const.}e^{2p\frac{i\pi x}{K}}\frac{H_{1}\left(\frac{x}{M}+4p\frac{iK_{1}'}{n}\right)}{\Theta_{1}\left(\frac{x}{M}\right)} \\ &\quad =\text{const.}\operatorname{sin\,am}\left(\frac{x}{M}+4p\frac{iK_{1}'}{n}\right)\frac{e^{2p\frac{i\pi x}{K}}\Theta_{1}\left(\frac{x}{M}+4p\frac{iK_{1}'}{n}\right)}{\Theta_{1}\left(\frac{x}{M}\right)}. \end{aligned}\]

\NFolio{HM43}{22}Je substitue maintenant aux fonctions \(\Theta\) à période réelle, les fonctions analogues \(\vartheta(x)=e^{\frac{\pi x^{2}}{4KK'}}\Theta(x)\), à la période imaginaire \(4iK'\); on trouve
\[\vartheta_{1}\left(\frac{x}{M}\right)=e^{n\frac{\pi x^{2}}{4KK'}}\Theta_{1}\left(\frac{x}{M}\right),\]
de sorte qu'à un facteur constant près, l'expression
\[\frac{e^{2p\frac{i\pi x}{K}}\Theta_{1}\left(\frac{x}{M}+4p\frac{iK_{1}'}{n}\right)}{\Theta_{1}\left(\frac{x}{M}\right)}\]
se transforme en la suivante:
\[\frac{\vartheta_{1}\left(\frac{x}{M}+4p\frac{iK_{1}'}{n}\right)}{\vartheta_{1}\left(\frac{x}{M}\right)},\]
où l'exponentielle \(e^{2p\frac{i\pi x}{K}}\) a disparu; ainsi il vient
\[\begin{aligned} &\operatorname{sin\,am}(x)+\alpha\operatorname{sin\,am}\left(x+\frac{4K}{n}\right)+\ldots+\alpha^{n-1}\operatorname{sin\,am}\left[x+\frac{4(n-1)K}{n}\right] \\ &\quad =\text{const.}\operatorname{sin\,am}\left(\frac{x}{M}+4p\frac{iK_{1}'}{n}\right)\frac{\vartheta_{1}\left(\frac{x}{M}+4p\frac{iK_{1}'}{n}\right)}{\vartheta_{1}\left(\frac{x}{M}\right)}. \end{aligned}\]

Pour déterminer la constante, je multiplie les deux membres par \(x-iK'\), puis je fais \(x=iK'\); en nommant \(\varkappa\), \(\varkappa_{1}\) les modules des fonctions \(K\), \(K_{1}\), le terme \(\operatorname{sin\,am}(x)\) qu'il y a seul lieu de considérer dans le premier membre donne \(\frac{1}{\varkappa}\); dans le second il suffit d'avoir la valeur de la dérivée de \(\vartheta_{1}\left(\frac{x}{M}\right)\), pour \(x=iK'\). Or, on obtient sans peine pour résultat \(\frac{i\sqrt{\varkappa_{1}}\vartheta_{1}(0)}{M}\): ainsi on a l'égalité
\[\frac{1}{\varkappa}=\text{const.}\operatorname{sin\,am}\left(\frac{iK'}{M}+4p\frac{iK_{1}'}{n}\right)\frac{\vartheta_{1}\left(\frac{iK'}{M}+4p\frac{iK_{1}'}{n}\right)}{\frac{1}{M}i\sqrt{\varkappa_{1}}\vartheta_{1}(0)},\]
et l'on en tire après quelques transformations faciles
\[\text{const.}=\frac{\varkappa_{1}}{M\varkappa}\frac{\vartheta_{1}(0)}{\vartheta_{1}\left(\frac{4piK_{1}'}{n}\right)}.\]

\NFolio{HM43}{23}Nous voici de la sorte parvenus au théorème exprimé par l'égalité
\[\begin{aligned} &\frac{M\varkappa}{\varkappa_{1}}\left\{\operatorname{sin\,am}(x)+\alpha\operatorname{sin\,am}\left(x+\frac{4K}{n}\right)+\ldots+\alpha^{n-1}\operatorname{sin\,am}\left[x+\frac{4(n-1)K}{n}\right]\right\} \\ &\quad =\operatorname{sin\,am}\left(\frac{x}{M}+4p\frac{iK_{1}'}{n}\right)\frac{\vartheta_{1}(0)\vartheta_{1}\left(\frac{x}{M}+4p\frac{iK_{1}'}{n}\right)}{\vartheta_{1}\left(\frac{x}{M}\right)\vartheta_{1}\left(4p\frac{iK_{1}'}{n}\right)}. \end{aligned}\]

Je n'ai plus maintenant qu'à vous emprunter, Monsieur, la méthode par laquelle vous établissez les propriétés si remarquables de la fonction
\[\chi(u)=e^{ru^{2}}\Omega(u).\]
En formant le produit
\[\psi(x)=\frac{\vartheta_{1}\left(\frac{x}{M}\right)\vartheta_{1}\left(\frac{x}{M}+\frac{4iK_{1}'}{n}\right)\vartheta_{1}\left(\frac{x}{M}+\frac{8iK_{1}'}{n}\right)\ldots\vartheta_{1}\left[\frac{x}{M}+\frac{4(n-1)iK_{1}'}{n}\right]}{\vartheta_{1}(0)\vartheta_{1}^{2}\left(\frac{4iK_{1}'}{n}\right)\vartheta_{1}^{2}\left(\frac{8iK_{1}'}{n}\right)\ldots\vartheta_{1}^{2}\left[\frac{2(n-1)iK_{1}'}{n}\right]},\]
on aura \(\psi\left(x+4p\frac{iK'}{n}\right)=\psi(x)\), et l'on en déduit la formule suivante:
\Wide{\small}{3pt}{\[\begin{gathered} \frac{\vartheta_{1}(0)\vartheta_{1}\left(\frac{x}{M}+4p\frac{iK_{1}'}{n}\right)}{\vartheta_{1}\left(\frac{x}{M}\right)\vartheta_{1}\left(4p\frac{iK_{1}'}{n}\right)} \\ =\left\{\frac{\prod\limits_{1}^{\frac{1}{2}(n-1)}{}_{m}\left[1-\varkappa_{1}^{2}\operatorname{sin^{2}am}\left(\frac{x}{M}\right)\operatorname{sin^{2}am}\left(\frac{4miK_{1}'}{n}\right)\right]\prod\limits_{1}^{\frac{1}{2}(n-1)}{}_{m}\left[1-\varkappa_{1}^{2}\operatorname{sin^{2}am}\left(4p\frac{iK_{1}'}{n}\right)\operatorname{sin^{2}am}\left(\frac{4miK_{1}'}{n}\right)\right]}{\prod\limits_{1}^{\frac{1}{2}(n-1)}{}_{m}\left[1-\varkappa_{1}^{2}\operatorname{sin^{2}am}\left(\frac{x}{M}+4p\frac{iK_{1}'}{n}\right)\operatorname{sin^{2}am}\left(\frac{4miK_{1}'}{n}\right)\right]}\right\}^{\frac{1}{n}}, \end{gathered}\]}
de laquelle découle ainsi la démonstration de votre théorème sur l'expression algébrique de \(\operatorname{sin\,am}(x)\) par \(\operatorname{sin\,am}\left(\frac{x}{M}\right)\).

La méthode précédente est fondée principalement sur ce caractère, digne de toute notre attention, de la fonction \(\operatorname{sin\,am}(x)\), d'être exprimable par le quotient de deux fonctions développables en séries, toujours convergentes, et qui restent les mêmes, ou ne font qu'acquérir un facteur commun, en augmentant l'argument \NFolio{HM43}{24}de certaines quantités constantes. Tel est le lien si simple par lequel se trouve rattaché, aux notions analytiques élémentaires, l'ensemble des propriétés caractéristiques de la nouvelle transcendante, qui ont leur source dans le principe de la double période. Mais il est important d'abord d'observer, dans toute fonction rationnelle de \(\operatorname{sin\,am}(x)\), l'analogie des fonctions qui jouent les rôles de numérateur et de dénominateur, avec les fonctions \(H\) et \(\Theta\). A cet effet, je considère la fonction homogène d'un degré quelconque \(n\):
\[\Phi(x)=AH^{n}(x)+BH^{n-1}\Sic{3}\Theta(x)+\ldots+LH(x)\Theta^{n-1}(x)+I\Theta^{n}(x).\]

On trouve bien facilement, d'après chaque terme en particulier,
\[\Phi(x+2iK')=(-1)^{n}e^{-\frac{ni\pi}{K}(x+iK')}\Phi(x);\]
on a d'ailleurs
\[\Phi(x+4K)=\Phi(x);\]
ainsi dans ce cas général, l'expression analytique du caractère de la double périodicité se présente sous la même forme que pour la fonction \(\operatorname{sin\,am}(x)\). Introduisons aussi la fonction
\[H'(x)\Theta(x)-H(x)\Theta'(x),\]
qui représente le numérateur de la dérivée de \(\frac{H(x)}{\Theta(x)}\); en la désignant un instant par \(\chi(x)\), on aura sans peine
\[\chi(x+2K)=-\chi(x), \quad \chi(x+2iK')=e^{-2\frac{i\pi}{K}(x+iK')}\chi(x).\]
De là résulte que la fonction suivante
\[\EqKey{or-eq-39-alpha}\begin{aligned} \Pi(x)=&AH^{n}(x)+BH^{n-1}(x)\Theta(x)+\ldots+LH(x)\Theta^{n-1}(x)+I\Theta^{n}(x) \\ &+[H'(x)\Theta(x)-H(x)\Theta'(x)] \\ &\times[A'H^{n-2}(x)+B'H^{n-3}(x)\Theta(x)+\ldots+I'\Theta^{n-2}(x)] \end{aligned} \tag{\(\alpha\)}\]
donnera encore
\[\Pi(x+4K)=\Pi(x), \quad \Pi(x+2iK')=(-1)^{n}e^{-n\frac{i\pi}{K}(x+iK')}\Pi(x).\]
Mais on ne peut pas satisfaire à ces deux équations par une solution plus générale que la fonction définie par l'équation \Go{or-eq-39-alpha}{(\(\alpha\))} qui renferme \(2n\) constantes arbitraires.

\NFolio{HM43}{25}Supposons en effet
\[\Pi(x)=\sum_{-\infty}^{+\infty}{}_{m}a_{m}e^{m\frac{i\pi x}{2K}};\]
la seconde équation donnera facilement
\[a_{m+2n}=(-1)^{n}a_{m}q^{m+n},\]
d'où
\[a_{m+2kn}=(-1)^{kn}a_{m}q^{km+k^{2}n},\]
\(k\) étant un nombre entier positif ou négatif. On voit par là que tous les coefficients s'obtiendront au moyen des quantités \(a_{0}\), \(a_{1}\), \(\ldots\), \(a_{2n-1}\) qui restent arbitraires. Si à la condition
\[\Pi(x+4K)=\Pi(x)\]
on substitue la condition plus particulière
\[\Pi(x+2K)=-\Pi(x),\]
tous les coefficients à indices pairs devront être nuls, ce qui réduira à moitié le nombre des constantes arbitraires.

Ainsi je considère l'expression
\[\operatorname{sin\,am}(x)F[\operatorname{sin^{2}am}(x)]-\frac{d\operatorname{sin\,am}(x)}{dx}f[\operatorname{sin^{2}am}(x)],\]
où \(F(x)\) et \(f(x)\) désignent deux fonctions entières, l'une du degré \(m\), l'autre du degré \(m-1\); je remplace \(\operatorname{sin\,am}(x)\) par \(\frac{1}{\sqrt{\varkappa}}\frac{H(x)}{\Theta(x)}\), le numérateur
\[\begin{aligned} \Pi(x)=&\Theta(x)^{2m+1}\left\{\frac{1}{\sqrt{\varkappa}}\frac{H(x)}{\Theta(x)}F\left[\frac{1}{\varkappa}\frac{H^{2}(x)}{\Theta^{2}(x)}\right]\right. \\ &\left.-\frac{1}{\sqrt{\varkappa}}\frac{H'(x)\Theta(x)-H(x)\Theta'(x)}{\Theta^{2}(x)}f\left[\frac{1}{\varkappa}\frac{H^{2}(x)}{\Theta^{2}(x)}\right]\right\} \end{aligned}\]
vérifiera les deux équations
\[\Pi(x+2K)=-\Pi(x), \quad \Pi(x+2iK')=-e^{-(2m+1)\frac{i\pi}{K}(x+iK')}\Pi(x)\]
indépendamment des valeurs des coefficients au nombre de \(2m+1\) qu'il renferme; il en représentera donc la solution la plus générale. Mais, d'une autre part, je considère le produit des \NFolio{HM43}{26}\(2m+1\) facteurs
\[H(x+a_{1})H(x+a_{2})\ldots H(x+a_{2m})H(x+a_{2m+1}):\]
il satisfait évidemment à la première des équations précédentes, et l'on voit sans peine qu'il vérifiera la seconde, en assujettissant les constantes \(a_{1}\), \(a_{2}\), \(\ldots\), \(a_{2m}\), \(a_{2m+1}\), à la seule condition
\[a_{1}+a_{2}+\ldots+a_{2m}+a_{2m+1}=2jK,\]
\(j\) étant un nombre entier quelconque. En introduisant un facteur constant, on aura une nouvelle expression de la solution générale, dont la comparaison avec la première donne le théorème exprimé par l'égalité
\[\begin{aligned} &\operatorname{sin\,am}(x)F[\operatorname{sin^{2}am}(x)]-\frac{d\operatorname{sin\,am}(x)}{dx}f[\operatorname{sin^{2}am}(x)] \\ &\quad =\text{const.}\frac{H(x+a_{1})H(x+a_{2})\ldots H(x+a_{2m+1})}{\Theta^{2m+1}(x)}. \end{aligned}\]
\emph{Ainsi nous obtenons, sous la forme trouvée par Abel, les propriétés fondamentales des fonctions elliptiques relatives à l'addition des arguments.}

Dans le cas le plus simple, celui de \(m=1\), on aura
\[\begin{aligned} &\operatorname{sin\,am}x[\operatorname{sin^{2}am}(x)+A]-B\frac{d\operatorname{sin\,am}(x)}{dx} \\ &\quad =\text{const.}\frac{H(x+a_{1})H(x+a_{2})H(x-a_{1}-a_{2})}{\Theta^{3}(x)}. \end{aligned}\]
Les coefficients \(A\), \(B\) dépendent des quantités \(a_{1}\) et \(a_{2}\), au moyen des deux équations qui expriment que le premier membre s'annule pour \(x=-a_{1}\), \(x=-a_{2}\).

Si l'on suppose \(a_{1}=-a_{2}\), on trouvera
\[B=0, \quad A=-\operatorname{sin^{2}am}(a_{1}),\]
ce qui donnera
\[\operatorname{sin\,am}(x)[\operatorname{sin^{2}am}(x)-\operatorname{sin^{2}am}(a_{1})]=\text{const.}\frac{H(x)H(x+a_{1})H(x-a_{1})}{\Theta^{3}(x)};\]
et par suite
\[\begin{aligned} &\operatorname{sin^{2}am}(x)-\operatorname{sin^{2}am}(a_{1})=\text{const.}\frac{H(x+a_{1})H(x-a_{1})}{\Theta^{2}(x)}, \\ &\log[\operatorname{sin^{2}am}(x)-\operatorname{sin^{2}am}(a_{1})] \\ &\quad =\text{const.}+\log H(x+a_{1})+\log H(x-a_{1})-2\log\Theta(x). \end{aligned}\] \NFolio{HM43}{27}Cette dernière équation conduit à la théorie des fonctions de troisième espèce, en différentiant par rapport à \(a_{1}\), et intégrant par rapport à \(x\).

Mais je reprends les deux équations
\[\Pi(x+4K)=\Pi(x), \quad \Pi(x+2iK')=(-1)^{n}e^{-n\frac{i\pi}{K}(x+iK')}\Pi(x),\]
dont la solution générale est donnée par l'expression
\[\begin{aligned} \Pi(x)=&AH^{n}(x)+BH^{n-1}(x)\Theta(x)+\ldots+I\Theta^{n}(x) \\ &+[H(x)\Sic{4}\Theta(x)-H(x)\Theta'(x)] \\ &\times[A'H^{n-2}(x)+B'H^{n-3}(x)\Theta(x)+\ldots+I'\Theta^{n-2}(x)]. \end{aligned}\]
En faisant \(\alpha=e^{-p\frac{2i\pi}{n}}\) et
\[\begin{aligned} \Phi(x)=&\Pi(x)+\alpha\Pi\left(x+\frac{4K}{n}\right)+\alpha^{2}\Pi\left(x+\frac{8K}{n}\right)+\ldots \\ &+\alpha^{n-1}\Pi\left[x+\frac{4(n-1)K}{n}\right], \end{aligned}\]
on aura toujours la seconde équation
\[\Phi(x+2iK')=(-1)^{n}e^{-n\frac{i\pi}{K}(x+iK')}\Phi(x),\]
mais de plus
\[\Phi\left(x+\frac{4jK}{n}\right)=\alpha^{-j}\Phi(x).\]
Posant donc
\[\Psi(x)=e^{-p\frac{i\pi x}{2K}}\Phi(x),\]
il viendra
\[\Psi\left(x+\frac{4K}{n}\right)=\Psi(x), \quad \Psi(x+2iK')=(-1)^{n}e^{-n\frac{i\pi}{K}(x+iK')+p\frac{\pi K'}{K}}\Psi(x).\]
Je mets à la place du facteur \((-1)^{n}\), \(e^{ni\pi}\), et je fais
\[\Psi_{1}(x)=\Psi\left[x+\frac{(n-1)K}{n}-\frac{p}{n}iK'\right];\]
j'obtiendrai par là les deux équations
\[\Psi_{1}\left(x+\frac{4K}{n}\right)=\Psi_{1}(x), \quad \Psi_{1}(x+2iK')=-e^{-n\frac{i\pi}{K}(x+iK')}\Psi_{1}(x).\]
On aurait pu faire plus généralement
\[\Psi_{1}(x)=\Psi\left[x+\frac{(n-\nu)K}{n}-p\frac{iK'}{n}\right],\] \NFolio{HM43}{28}\(\nu\) désignant un nombre impair quelconque, et l'on serait arrivé aux mêmes conditions. En faisant
\[\frac{1}{M}=\frac{nK_{1}}{K},\]
on trouvera, comme je l'ai déjà établi, que le nombre \(n\) soit impair ou pair,
\[\Psi_{1}(x)=aH_{1}\left(\frac{x}{M}\right)+b\Theta_{1}\left(\frac{x}{M}\right).\]
Nous voici donc parvenu au théorème exprimé par l'égalité suivante:
\[\begin{aligned} &\Pi(x)+\alpha\Pi\left(x+\frac{4K}{n}\right)+\alpha^{2}\Pi\left(x+\frac{8K}{n}\right)+\ldots+\alpha^{n-1}\Pi\left[x+\frac{4(n-1)K}{n}\right] \\ &\quad =e^{p\frac{i\pi x}{2K}}\left\{aH_{1}\left[\frac{x}{M}+\frac{piK'-(n-\nu)K}{nM}\right]+b\Theta_{1}\left[\frac{x}{M}+\frac{piK'-(n-\nu)K}{nM}\right]\right\}. \end{aligned}\]

Sans m'arrêter à la détermination des constantes \(a\), \(b\), il est clair qu'en remplaçant \(\alpha\) successivement par toutes les racines de l'équation binome \(x^{n}=1\), ou en faisant \(p=0\), 1, 2, \(\ldots\), \(n-1\), on aura un système de \(n\) équations linéaires qui donneront
\[\begin{aligned} \Pi(x)=\sum_{0}^{n-1}{}_{p}e^{p\frac{i\pi x}{2K}}&\left\{a_{p}H_{1}\left[\frac{x}{M}+\frac{piK'-(n-\nu)K}{nM}\right]\right. \\ &\left.+b_{p}\Theta_{1}\left[\frac{x}{M}+\frac{piK'-(n-\nu)K}{nM}\right]\right\}. \end{aligned}\]
Cette nouvelle expression de la fonction \(\Pi(x)\) conduit au développement en série de toute fonction rationnelle de \(\operatorname{sin\,am}(x)\) et de sa dérivée. (J'ai remarqué à ce sujet qu'en cherchant le développement de la fonction
\[\vartheta(x)=e^{\frac{\pi x^{2}}{4KK'}}\Theta(x),\]
d'après celui de
\[\begin{aligned} \Theta(x)&=1-2q\cos\frac{\pi x}{K}+2q^{4}\cos 2\frac{\pi x}{K}-\ldots \\ &=1+\sum_{1}^{\infty}{}_{n}(-1)^{n}\left[e^{\frac{n\pi}{K}(ix-nK')}+e^{-\frac{n\pi}{K}(ix+nK')}\right], \end{aligned}\]
on arrivait au résultat suivant:
\[\vartheta(x)=e^{\frac{\pi}{4KK'}x^{2}}+\sum_{1}^{\infty}{}_{n}(-1)^{n}\left[e^{\frac{\pi}{4KK'}(x+2niK')^{2}}+e^{\frac{\pi}{4KK'}(x-2niK')^{2}}\right].\] \NFolio{HM43}{29}La fonction \(e^{\frac{\pi x^{2}}{4KK'}}H(x)\) donne de même
\[\Sic{5}\sum_{1}^{\infty}\Sic{6}{}_{n}(-1)^{n}\left\{e^{\frac{\pi}{4KK'}[x+(2n+1)iK']^{2}}-e^{\frac{\pi}{4KK'}[x-(2n+1)iK']^{2}}\right\}.)\]

La théorie de la transformation découle bien simplement des mêmes principes. Considérez, en effet, la somme ou la somme des produits 2 à 2, 3 à 3, etc., ou le produit des \(n\) fonctions (\(n\) étant impair):
\[\frac{H(x)}{\Theta(x)}\frac{H\left(x+\frac{4K}{n}\right)}{\Theta\left(x+\frac{4K}{n}\right)}\frac{H\left(x+\frac{8K}{n}\right)}{\Theta\left(x+\frac{8K}{n}\right)}\ldots\frac{H\left[x+\frac{4(n-1)K}{n}\right]}{\Theta\left[x+\frac{4(n-1)K}{n}\right]}.\]

Soient \(\Phi_{1}(x)\) le numérateur, \(\Phi_{0}(x)\) le dénominateur: pour l'une et pour l'autre de ces deux fonctions on trouve les conditions
\[\Phi(x+2iK')=-e^{-n\frac{i\pi}{K}(x+iK')}\Phi(x), \quad \Phi\left(x+\frac{4K}{n}\right)=\Phi(x),\]
desquelles il résulte
\[\begin{aligned} \Phi_{1}(x)&=A_{1}H_{1}\left(\frac{nK_{1}}{K}x\right)+B_{1}\Theta_{1}\left(\frac{nK_{1}}{K}x\right), \\ \Phi_{0}(x)&=A_{0}H_{1}\left(\frac{nK_{1}}{K}x\right)+B_{0}\Theta_{1}\left(\frac{nK_{1}}{K}x\right). \end{aligned}\]
Or la fonction \(\Phi_{1}(x)\) sera paire ou impaire selon qu'elle sera relative à une somme de produits d'un nombre pair ou d'un nombre impair de fonctions. Dans le premier cas, on devra faire \(A_{1}=0\), dans le second, \(B_{1}=0\); d'ailleurs pour \(\Phi_{0}(x)\) on a toujours \(A_{0}=0\). De là résulte que la somme des produits 2 à 2, 4 à 4, \(\ldots\), \(n-1\) à \(n-1\) des quantités
\[\frac{H(x)}{\Theta(x)}, \quad \frac{H\left(x+\frac{4K}{n}\right)}{\Theta\left(x+\frac{4K}{n}\right)}, \quad \ldots, \quad \frac{H\left[x+\frac{4(n-1)K}{n}\right]}{\Theta\left[x+\frac{4(n-1)K}{n}\right]},\]
est constante, et qu'elles peuvent être considérées comme les racines d'une équation du \(n^{\text{ième}}\) degré, dont les coefficients sont des fonctions du premier degré de \(\frac{H_{1}\left(\frac{nK_{1}}{K}x\right)}{\Theta_{1}\left(\frac{nK_{1}}{K}x\right)}\). On en conclut \NFolio{HM43}{30}l'expression connue de cette dernière fonction, par une fonction rationnelle de l'une quelconque des quantités précédentes, etc. Toutes ces propriétés, spéciales à la fonction à double période \(\frac{H(x)}{\Theta(x)}\), découlent immédiatement, comme on le voit, de l'équation de définition des fonctions \(H\) et \(\Theta\) simplement périodiques; on peut même remarquer la grande extension que reçoit le développement en produit infini de \(\operatorname{sin\,am}(x)\), qui a été obtenu la première fois comme conséquence des formules de transformation, au moyen de l'égalité obtenue plus haut, savoir:
\[\begin{aligned} &\operatorname{sin\,am}(x)F[\operatorname{sin^{2}am}(x)]-\frac{d\operatorname{sin\,am}(x)}{dx}f[\operatorname{sin^{2}am}(x)] \\ &\quad =\text{const.}\frac{H(x+a_{1})H(x+a_{2})\ldots H(x+a_{2m+1})}{\Theta^{2m+1}(x)}. \end{aligned}\]

Jusqu'à présent, je n'ose point encore espérer, Monsieur, d'appliquer avec succès la méthode précédente à l'analyse des fonctions de deux variables à quatre périodes simultanées; ce sera donc sous un autre point de vue que je vais essayer de lier en quelques points, par des résultats analogues, la théorie des fonctions abéliennes et des fonctions elliptiques. Ainsi je prendrai les fonctions de troisième espèce, et sous la forme suivante:
\[\int\left[\left(\frac{\Delta a}{x-a}+\frac{\Delta b}{x-b}\right)\frac{dx}{\Delta x}+\left(\frac{\Delta a}{y-a}+\frac{\Delta b}{y-b}\right)\frac{dy}{\Delta y}\right];\]
l'intégrale étant assujettie à s'évanouir, lorsque l'on fait à la fois \(x=0\), \(y=0\), \(\Delta x\) représentant la racine carrée du polynome \(p_{1}x^{1}+p_{2}x^{2}+p_{3}x^{3}+p_{4}x^{4}+p_{5}x^{5}\). Je la désignerai par \(\Pi(u,\penalty300  v,\penalty300  \alpha,\penalty300  \beta)\), lorsqu'on y aura fait les substitutions \(x=\lambda_{0}(u, v)\), \(y=\lambda_{1}(u, v)\), les nouvelles variables \(u\) et \(v\) étant comme à l'ordinaire
\[u=\int_{0}^{x}\frac{dx}{\Delta x}+\int_{0}^{y}\frac{dy}{\Delta y}, \quad v=\int_{0}^{x}\frac{xdx}{\Delta x}+\int_{0}^{y}\frac{ydy}{\Delta y},\]
et de même \(a=\lambda_{0}(\alpha, \beta)\), \(b=\lambda_{1}(\alpha, \beta)\). On aura alors les expressions suivantes des coefficients différentiels
\[\begin{aligned} \frac{d\Pi}{du}&=\Delta a\frac{x+y-a}{(a-x)(a-y)}+\Delta b\frac{x+y-b}{(b-x)(b-y)}, \\ \frac{d\Pi}{dv}&=-\frac{\Delta a}{(a-x)(a-y)}-\frac{\Delta b}{(b-x)(b-y)}. \end{aligned}\] \NFolio{HM43}{31}J'introduirai pareillement les variables \(u\) et \(v\) dans les fonctions de seconde espèce, savoir:
\[\int\left(\frac{x^{2}dx}{\Delta x}+\frac{y^{2}dy}{\Delta y}\right) \text{ et } \int\left(\frac{x^{3}dx}{\Delta x}+\frac{y^{3}dy}{\Delta y}\right);\]
elles deviendront respectivement
\[\begin{gathered} \int[(\lambda_{0}+\lambda_{1})dv-\lambda_{0}\lambda_{1}du], \\ \int[(\lambda_{0}^{2}+\lambda_{0}\lambda_{1}+\lambda_{1}^{2})dv-\lambda_{0}\lambda_{1}(\lambda_{0}+\lambda_{1})du]. \end{gathered}\]
Cela posé, la première étant désignée pour un instant par \((u, v)_{1}\), et la seconde par \((u, v)_{2}\), je ferai
\[E_{1}(u, v)=2p_{4}(u, v)_{1}+3p_{5}(u, v)_{2} \text{ et } E_{2}(u, v)=p_{5}(u, v)_{1};\]
on aura alors le théorème exprimé par l'égalité suivante:
\[\EqKey{or-eq-48-1}\begin{aligned} &2\Pi(u, v, \alpha, \beta)-2\Pi(\alpha, \beta, u, v) \\ &\quad =p_{3}(\alpha v-\beta u)+\alpha E_{1}(u, v)+\beta E_{2}(u, v)-uE_{1}(\alpha, \beta)-vE_{2}(\alpha, \beta), \end{aligned} \tag{1}\]
de laquelle se tirent les valeurs des fonctions complètes. Prenons en effet pour \(u\) et \(v\) deux demi-périodes simultanées \(i\), \(j\), les valeurs correspondantes de \(x\) et \(y\) donneront \(\Delta(x)=0\), \(\Delta(y)=0\); ainsi l'on aura
\[2\Pi(i, j, \alpha, \beta)=p_{3}(\alpha j-\beta i)+\alpha E_{1}(i, j)+\beta E_{2}(i, j)-iE_{1}(\alpha, \beta)-jE_{2}(\alpha, \beta).\]
On remarque sur cette expression un singulier genre de discontinuité de la fonction \(\Pi\). En effet, les arguments \(u\), \(v\), étant quelconques, il est hors de doute que l'on peut, sans altérer sa valeur, ajouter les périodes simultanées aux arguments \(\alpha\), \(\beta\); mais si l'on suppose \(u=i\), \(v=j\), la fonction deviendra uniquement périodique pour ces indices; c'est ce que l'on vérifie aisément sur la valeur précédente.

L'égalité \Go{or-eq-48-1}{(1)} peut être transformée en une autre plus simple. Posons
\[Z_{1}(u, v)=E_{1}(u, v)-Au-Bv, \quad Z_{2}(u, v)=E_{2}(u, v)-A'u-B'v\]
et déterminons \(A\), \(B\), \(A'\), \(B'\), par les conditions
\[\begin{aligned} Ai+Bj&=E_{1}(i, j), & Ai'+Bj'&=E_{1}(i', j'), \\ A'i+B'j&=E_{2}(i, j), & A'i'+B'j'&=E_{2}(i', j'), \end{aligned}\] \NFolio{HM43}{32}\(i'\), \(j'\) désignant deux autres demi-périodes simultanées. Faisons en outre
\[\Phi(u, v, \alpha, \beta)=2\Pi(u, v, \alpha, \beta)+uZ_{1}(\alpha, \beta)+vZ_{2}(\alpha, \beta)-c(\alpha v-\beta u),\]
\(c\) étant une constante dont la valeur est \(c=p_{3}+B-A'\), il viendra
\[\EqKey{or-eq-49-2}\Phi(u, v, \alpha, \beta)-\Phi(\alpha, \beta, u, v)=-c(\alpha v-\beta u). \tag{2}\]
Dans le théorème exprimé par cette égalité, la fonction \(\Phi\), comme il est aisé de voir, jouira de la propriété que
\[\begin{aligned} \Phi(u+2i, v+2j, \alpha, \beta)&=\Phi(u, v, \alpha, \beta), \\ \Phi(u+2i', v+2j', \alpha, \beta)&=\Phi(u, v, \alpha, \beta); \end{aligned}\]
ainsi on obtiendrait une fonction séparément périodique en \(u\) et en \(v\), en prenant
\[\Psi(u, v, \alpha, \beta)=\Phi\left(\frac{iu+i'v}{\pi}, \frac{ju+j'v}{\pi}, \alpha, \beta\right).\]
Peut-être cela conduira-t-il à un développement de la fonction \(\Psi\) de la forme \(\Sigma a_{m,n}e^{\sqrt{-1}(mu+nv)}\). J'ai remarqué à ce sujet que, le théorème d'Abel permettant d'exprimer algébriquement
\[\lambda_{0}\left(\frac{iu+i'v}{\pi}, \frac{ju+j'v}{\pi}\right), \quad \lambda_{1}\left(\frac{iu+i'v}{\pi}, \frac{ju+j'v}{\pi}\right),\]
au moyen de
\[\lambda_{0}\left(\frac{iu}{\pi}, \frac{ju}{\pi}\right), \quad \lambda_{1}\left(\frac{iu}{\pi}, \frac{ju}{\pi}\right), \text{ et } \lambda_{0}\left(\frac{i'v}{\pi}, \frac{j'v}{\pi}\right), \quad \lambda_{1}\left(\frac{i'v}{\pi}, \frac{j'v}{\pi}\right),\]
on obtenait un nouveau genre de réduction des fonctions de deux variables à des fonctions algébriques de fonctions d'une variable, parfaitement analogue à celui que vous m'avez fait, Monsieur, l'honneur de m'écrire; mais ce cas particulier, auquel j'ai été ainsi amené, ne m'a point semblé moins difficile à traiter que le cas général.

Quoi qu'il en soit, le théorème d'Abel donnera, pour l'addition des arguments dans la fonction \(\Pi\), l'égalité
\[\begin{aligned} &\Pi(u+u', v+v', \alpha, \beta) \\ &\quad =\Pi(u, v, \alpha, \beta)+\Pi(u', v', \alpha, \beta)+\log f(u, v, u', v', \alpha, \beta), \end{aligned}\] \NFolio{HM43}{33}et l'on aura de même \Fn{La fonction désignée ici par \(f\) est le carré de la précédente. E. P.}
\[\EqKey{or-eq-50-3}\begin{aligned} &\Phi(u+u', v+v', \alpha, \beta) \\ &\quad =\Phi(u, v, \alpha, \beta)+\Phi(u', v', \alpha, \beta)+\log f(u, v, u', v', \alpha, \beta). \end{aligned} \tag{3}\]
L'égalité \Go{or-eq-49-2}{(2)}, au moyen de laquelle on peut faire l'échange simultané des arguments \(u\), \(v\) et \(\alpha\), \(\beta\), nous donnera le théorème correspondant:
\[\begin{aligned} &\Phi(\alpha, \beta, u+u', v+v') \\ &\quad =\Phi(\alpha, \beta, u, v)+\Phi(\alpha, \beta, u', v')+\log f(u, v, u', v', \alpha, \beta), \end{aligned}\]
auquel on pourrait arriver aussi par une voie directe. Cela posé, je mets dans l'équation \Go{or-eq-50-3}{(3)}, à la place de \(u\), \(u'\), \(v\), \(v'\) respectivement, \(i+u\), \(i+u'\), \(j+v\), \(j+v'\); il viendra
\[\begin{aligned} &\Phi(u+u'+2i, v+v'+2j, \alpha, \beta) \\ &\quad =\Phi(u+i, v+j, \alpha, \beta)+\Phi(u'+i, v'+j, \alpha, \beta) \\ &\qquad +\log f(u+i, v+j, u'+i, v'+j, \alpha, \beta), \end{aligned}\]
ou bien
\[\begin{aligned} &\Phi(u+u', v+v', \alpha, \beta) \\ &\quad =\Phi(u+i, v+j, \alpha, \beta)+\Phi(u'+i, v'+j, \alpha, \beta) \\ &\qquad +\log f(u+i, v+j, u'+i, v'+j, \alpha, \beta). \end{aligned}\]

Cela étant, je fais \(\alpha=u-u'\), \(\beta=v-v'\), ce qui donne
\[\begin{aligned} &\Phi(u+u', v+v', u-u', v-v') \\ &\quad =\Phi(u+i, v+j, u-u', v-v')+\Phi(u'+i, v'+j, u-u', v-v') \\ &\qquad +\log f(u+i, v+j, u'+i, v'+j, u-u', v-v'). \end{aligned}\]

Je change ensuite \(u'\), \(v'\) en \(-u'\), \(-v'\). Comme la fonction \(\Phi\) change de signe avec les deux arguments \(u\), \(v\), le terme \(\Phi(-u'+i, -v'+j, \ldots)\) pourra s'écrire \(-\Phi(u'-i, v'-j, \ldots)\), et, en ajoutant aux deux premiers arguments leurs périodes \(2i\), \(2j\), \(-\Phi(u'+i, v'+j, \ldots)\), de sorte qu'il viendra
\[\begin{aligned} &\Phi(u-u', v-v', u+u', v+v') \\ &\quad =\Phi(u+i, v+j, u+u', v+v')-\Phi(u'+i, v'+j, u+u', v+v') \\ &\qquad +\log f(u+i, v+j, i-u', j-v', u+u', v+v'). \end{aligned}\]
En ajoutant membre à membre les deux dernières égalités, et \NFolio{HM43}{34}développant dans le second membre par le théorème sur l'addition des deux derniers arguments, il viendra
\[\begin{aligned} &\Phi(u+u', v+v', u-u', v-v')+\Phi(u-u', v-v', u+u', v+v') \\ &\quad =2\Phi(u+i, v+j, u, v)-2\Phi(u'+i, v'+j, u', v')+\text{fonct. log}^{\text{e}}. \end{aligned}\]
Enfin, si l'on applique au premier membre le théorème
\[\Phi(u, v, \alpha, \beta)-\Phi(\alpha, \beta, u, v)=-c(\alpha v-\beta u),\]
on obtiendra l'égalité
\[\begin{aligned} &\Phi(u+u', v+v', u-u', v-v') \\ &\quad =\Phi(u+i, v+j, u, v)-\Phi(u'+i, v'+j, u', v') \\ &\qquad -c(uv'-u'v)+\text{une fonct. log}^{\text{e}}, \end{aligned}\]
par laquelle la réduction des fonctions elliptiques de troisième espèce est étendue aux fonctions abéliennes.

Mais j'ai entrevu un autre genre de démonstration, fondée sur des considérations toutes différentes, et dont je vais essayer de donner l'idée en l'appliquant aux fonctions elliptiques.

Soit, comme à l'ordinaire,
\[\Delta(x)=\sqrt{[(1-x^{2})(1-\varkappa^{2}x^{2})]};\]
posons
\[z=\int_{0}^{x}\frac{\Delta(a)dx}{(x-a)\Delta(x)},\]
on trouvera facilement
\[\Delta(a)\frac{dz}{da}=\varkappa^{2}\int_{0}^{x}\frac{x^{2}-a^{2}}{\Delta(x)}dx-\frac{\Delta(x)}{x-a}-\frac{1}{a},\]
et, en différentiant de nouveau par rapport à \(a\),
\[\frac{d\left(\Delta(a)\frac{dz}{da}\right)}{da}=-2a\varkappa^{2}\int_{0}^{x}\frac{dx}{\Delta x}-\frac{\Delta(x)}{(x-a)^{2}}+\frac{1}{a^{2}}.\]
D'ailleurs on a immédiatement
\[\Delta(x)\frac{dz}{dx}=\frac{\Delta(a)}{x-a}, \quad \frac{d\left[\Delta(x)\frac{dz}{dx}\right]}{dx}=-\frac{\Delta(a)}{(x-a)^{2}};\]
on en conclut cette équation
\[\frac{d\left[\Delta(a)\frac{dz}{da}\right]}{da}\Delta(a)=\frac{d\left[\Delta(x)\frac{dz}{dx}\right]}{dx}\Delta(x)-2a\varkappa^{2}\Delta(a)\int_{0}^{x}\frac{dx}{\Delta(x)}+\frac{\Delta(a)}{a^{2}}.\]

\NFolio{HM43}{35}En prenant pour variables indépendantes les arguments \(\xi\) et \(\alpha\) des fonctions
\[x=\operatorname{sin\,am}(\xi), \quad a=\operatorname{sin\,am}(\alpha),\]
et mettant \(\Delta[\operatorname{am}(\alpha)]\) au lieu de \(\Delta[\operatorname{sin\,am}(\alpha)]\), il viendra
\[\frac{d^{2}z}{d\alpha^{2}}=\frac{d^{2}z}{d\xi^{2}}-2\varkappa^{2}\xi\operatorname{sin\,am}(\alpha)\Delta[\operatorname{am}(\alpha)]+\frac{\Delta[\operatorname{am}(\alpha)]}{\operatorname{sin^{2}am}(\alpha)}.\]

Soit
\[E(\alpha)=\int_{0}^{\alpha}\operatorname{sin^{2}am}(\alpha)d\alpha \text{ et } z=-\varkappa^{2}\xi E(\alpha)-\int\frac{d\alpha}{\operatorname{sin\,am}(\alpha)}+u;\]
on aura
\[\frac{d^{2}u}{d\alpha^{2}}=\frac{d^{2}u}{d\xi^{2}}, \text{ donc } u=F(\alpha+\xi)+f(\alpha-\xi).\]
Considérons donc l'égalité
\[\begin{aligned} u=&\int_{0}^{\xi}\frac{\Delta[\operatorname{am}(\alpha)]d\xi}{\operatorname{sin\,am}(\xi)-\operatorname{sin\,am}(\alpha)}+\varkappa^{2}\xi E(\alpha) \\ &+\int\frac{d\alpha}{\operatorname{sin\,am}(\alpha)}=F(\alpha+\xi)+f(\alpha-\xi). \end{aligned}\]

En faisant \(\xi=0\), on a
\[F(\alpha)+f(\alpha)=\int\frac{d\alpha}{\operatorname{sin\,am}(\alpha)};\]
on trouverait de même, pour \(\alpha=0\),
\[F(\xi)+f(-\xi)=\int\frac{d\xi}{\operatorname{sin\,am}(\xi)},\]
donc
\[F(\alpha)+f(\alpha)=F(\alpha)+f(-\alpha) \text{ ou } f(\alpha)=f(-\alpha).\]

Je m'arrête un instant à cette remarque; car, sans aller plus loin, on peut tirer de là les théorèmes fondamentaux des fonctions elliptiques. En effet, en différentiant par rapport à \(\xi\), il vient
\[\frac{\Delta[\operatorname{am}(\alpha)]}{\operatorname{sin\,am}(\xi)-\operatorname{sin\,am}(\alpha)}+\varkappa^{2}E(\alpha)=F'(\alpha+\xi)-f'(\alpha-\xi).\]
Faisant successivement \(\xi=x+a\), \(\xi=x-a\), et retranchant on obtient l'égalité
\[\begin{aligned} &\frac{\Delta[\operatorname{am}(\alpha)]}{\operatorname{sin\,am}(x+a)-\operatorname{sin\,am}(\alpha)}-\frac{\Delta[\operatorname{am}(\alpha)]}{\operatorname{sin\,am}(x-a)-\operatorname{sin\,am}(\alpha)} \\ &\quad =F'(\alpha+x+a)-F'(\alpha+x-a)-f'(\alpha-x-a)+f'(\alpha-x+a). \end{aligned}\] \NFolio{HM43}{36}Or la fonction \(f'(x)\) étant impaire, on voit immédiatement que le second membre est symétrique par rapport à \(x\) et \(\alpha\); on aura donc
\[\begin{aligned} &\frac{\Delta[\operatorname{am}(\alpha)]}{\operatorname{sin\,am}(x+a)-\operatorname{sin\,am}(\alpha)}-\frac{\Delta[\operatorname{am}(\alpha)]}{\operatorname{sin\,am}(x-a)-\operatorname{sin\,am}(\alpha)} \\ &=\frac{\Delta[\operatorname{am}(x)]}{\operatorname{sin\,am}(\alpha+a)-\operatorname{sin\,am}(x)}-\frac{\Delta[\operatorname{am}(x)]}{\operatorname{sin\,am}(\alpha-a)-\operatorname{sin\,am}(x)}. \end{aligned}\]
De là se tire le théorème d'Euler sur l'addition des fonctions elliptiques. Soit en effet \(\alpha=0\), on aura
\[\begin{aligned} &\frac{1}{\operatorname{sin\,am}(x+a)}-\frac{1}{\operatorname{sin\,am}(x-a)} \\ &\quad =\frac{\Delta[\operatorname{am}(x)]}{\operatorname{sin\,am}(a)-\operatorname{sin\,am}(x)}+\frac{\Delta[\operatorname{am}(x)]}{\operatorname{sin\,am}(a)+\operatorname{sin\,am}(x)} \\ &\quad =\frac{2\operatorname{sin\,am}(a)\Delta[\operatorname{am}(x)]}{\operatorname{sin^{2}am}(a)-\operatorname{sin^{2}am}(x)}, \end{aligned}\]
et permutant \(x\) et \(a\)
\[\frac{1}{\operatorname{sin\,am}(x+a)}+\frac{1}{\operatorname{sin\,am}(x-a)}=\frac{2\operatorname{sin\,am}(x)\Delta[\operatorname{am}(a)]}{\operatorname{sin^{2}am}(x)-\operatorname{sin^{2}am}(a)};\]
donc, en ajoutant membre à membre
\[\frac{1}{\operatorname{sin\,am}(x+a)}=\frac{\operatorname{sin\,am}(x)\Delta[\operatorname{am}(a)]-\operatorname{sin\,am}(a)\Delta[\operatorname{am}(x)]}{\operatorname{sin^{2}am}(x)-\operatorname{sin^{2}am}(a)};\]
ce qui se ramène sans difficulté à la formule connue. De la même source on tire encore le théorème sur l'addition des arguments dans la fonction de troisième espèce, en opérant ainsi que je l'ai fait dans une lettre adressée à M. Liouville, imprimée déjà dans les \emph{Comptes rendus}, et qui paraîtra de nouveau dans le prochain numéro du \emph{Journal de Mathématiques}. Il ne serait pas difficile d'arriver à la forme que vous prenez ordinairement, Monsieur, pour les fonctions de troisième espèce; il suffirait pour cela de partir de la formule suivante, que l'on démontrerait comme précédemment; savoir, \(i\) étant une quelconque des quantités qui donnent \(\operatorname{sin\,am}(u+i)=\operatorname{sin\,am}(u-i)\):
\[\begin{aligned} &\frac{\Delta[\operatorname{am}(\alpha+i)]}{\operatorname{sin\,am}(x+a)-\operatorname{sin\,am}(\alpha+i)}-\frac{\Delta[\operatorname{am}(\alpha+i)]}{\operatorname{sin\,am}(x-a)-\operatorname{sin\,am}(\alpha+i)} \\ &=\frac{\Delta[\operatorname{am}(x+i)]}{\operatorname{sin\,am}(\alpha+a)-\operatorname{sin\,am}(x+i)}-\frac{\Delta[\operatorname{am}(x+i)]}{\operatorname{sin\,am}(\alpha-a)-\operatorname{sin\,am}(x+i)}, \end{aligned}\]
et de prendre \(i\) tel que \(\frac{1}{\operatorname{sin\,am}(i)}=0\).

\NFolio{HM43}{37}Mais je reviens à l'égalité
\[\int_{0}^{\xi}\frac{\Delta[\operatorname{am}(\alpha)]d\xi}{\operatorname{sin\,am}(\xi)-\operatorname{sin\,am}(\alpha)}+\varkappa^{2}\xi E(\alpha)+\int\frac{d\alpha}{\operatorname{sin\,am}(\alpha)}=F(\alpha+\xi)+f(\alpha-\xi).\]
Changeons \(\alpha\) en \(-\alpha\), puis retranchons membre à membre, il viendra
\[\begin{aligned} &\int_{0}^{\xi}\frac{2\operatorname{sin\,am}(\alpha)\Delta[\operatorname{am}(\alpha)]d\xi}{\operatorname{sin^{2}am}(\xi)-\operatorname{sin^{2}am}(\alpha)}+2\varkappa^{2}\xi E(\alpha) \\ &\quad =F(\alpha+\xi)+f(\alpha-\xi)-F(\xi-\alpha)-f(-\xi-\alpha). \end{aligned}\]
Le second membre pourra encore évidemment être représenté par \(F(\alpha+\xi)+f(\alpha-\xi)\), et puisque le premier s'annule pour \(\xi=0\), et \(\alpha=0\), par \(F(\xi+\alpha)-F(\xi-\alpha)\), \(F\) étant une fonction paire. Pour la déterminer, différentions par rapport à \(\xi\); puis faisons \(\xi=0\), il viendra
\[2F'(\alpha)=-\frac{2\operatorname{sin\,am}(\alpha)\Delta[\operatorname{am}(\alpha)]}{\operatorname{sin^{2}am}(\alpha)}+2\varkappa^{2}E(\alpha),\]
d'où, en posant \(Z(\alpha)=\int E(\alpha)d\alpha\):
\[F(\alpha)=-\frac{1}{2}\log\operatorname{sin^{2}am}(\alpha)+\varkappa^{2}Z(\alpha);\]
il vient donc cette égalité
\[\begin{aligned} &\int_{0}^{\xi}\frac{2\operatorname{sin\,am}(\alpha)\Delta[\operatorname{am}(\alpha)]d\xi}{\operatorname{sin^{2}am}(\xi)-\operatorname{sin^{2}am}(\alpha)} \\ &\quad =-2\varkappa^{2}\xi E(\alpha)+\frac{1}{2}\log\frac{\operatorname{sin^{2}am}(\xi-\alpha)}{\operatorname{sin^{2}am}(\xi+\alpha)}-\varkappa^{2}[Z(\xi-\alpha)-Z(\xi+\alpha)], \end{aligned}\]
de laquelle se conclut sans peine tout le reste de cette recherche.

\selectlanguage{french}\frenchspacing\NoAutoSpacing
\UnitStart{2}{No. 2}{2. Lettres à Jacobi, théorie des nombres (1850)}
\Source{\emph{J.~reine angew.\ Math.} 40 (1850), pp.~261--315; \emph{\OE uvres}~I, pp.~100--163}
\PaperTitle{\NFolio{HM50}{100}LETTRES DE M. HERMITE A M. JACOBI SUR DIFFÉRENTS OBJETS DE LA THÉORIE DES NOMBRES.}
\Center{\emph{Opuscula mathematica de Jacobi}, tome II, et \emph{Journal de Crelle}, tome 40.}
\Head{\HeadMark{2-h61}{Première Lettre}Première Lettre.}
Près de deux années se sont écoulées, sans que j'aie encore répondu à la lettre pleine de bonté que vous m'avez fait l'honneur de m'écrire \Fn{Cette lettre, imprimée dans le \emph{Journal de Liouville}, Vol. XI, p. 97, et dans le premier Volume des \emph{Opuscula mathematica}, p. 357, porte la date du 6 août 1845. \Name{Jacobi}.}. Aujourd'hui je viens vous supplier de me pardonner ma longue négligence et vous exprimer toute la joie que j'ai ressentie en me voyant une place dans le recueil de vos Œuvres. Depuis longtemps éloigné du travail, j'ai été bien touché d'un tel témoignage de votre bienveillance; permettez-moi, Monsieur, de croire qu'elle ne m'abandonnera pas; elle me devient encore en quelque sorte d'un plus grand prix en me sentant, après un long intervalle, ramené de nouveau à l'étude, sur la voie de quelques-unes de vos pensées.

J'ai cru voir l'origine de belles et importantes questions d'Analyse dans cette partie de votre Mémoire: \emph{De functionibus quadrupliciter periodicis}, etc., où vous établissez l'impossibilité d'une fonction à trois périodes imaginaires. L'algorithme si singulier, \NFolio{HM50}{101}par lequel vous réduisez à un degré de petitesse arbitraire les deux expressions
\[ma+m'a'+m''a'', \quad mb+m'b'+m''b'',\]
n'est-il pas le premier exemple d'un mode nouveau d'approximation, où les principales questions de la théorie des fractions continues viennent se représenter, sous un point de vue plus étendu?

Par exemple, étant données deux irrationnelles \(A\), \(B\), on pourra déterminer, lorsqu'elle existe, toute relation linéaire telle que
\[Aa+Bb+c=0,\]
où \(a\), \(b\), \(c\) sont entiers. Qu'on prenne, en effet,
\[mA-m'=\alpha, \quad mB-m''=\beta,\]
\(\alpha\) et \(\beta\) pourront devenir aussi petits que l'on voudra; d'ailleurs on en conclura
\[a\alpha+b\beta=m(Aa+Bb)-am'-bm''=-(am'+bm''+cm).\]
Le second membre de cette égalité est un nombre entier, donc \(a\alpha+b\beta\) ne pourra diminuer au delà de l'unité sans se réduire à zéro. Ainsi le calcul des nombres, \(m\), \(m'\), \(m''\), poussé à cette limite, il n'y aura plus qu'à convertir \(\frac{\beta}{\alpha}\) en fraction continue pour obtenir la relation cherchée.

Cherchant à appliquer le nouvel algorithme aux irrationnelles définies par des équations du troisième degré à coefficients entiers, j'ai vu s'offrir quelques questions d'une grande étendue auxquelles je me suis principalement appliqué, et qui m'ont amené à considérer la méthode d'approximation que je me proposais d'étudier, sous un point de vue bien éloigné de son origine. C'est dans quelques propriétés très élémentaires des formes quadratiques, à un nombre quelconque de variables, que j'ai rencontré les principes d'Analyse dont je vous demande la permission de vous entretenir.

J'ai tiré de ces principes une démonstration de votre beau théorème sur la décomposition des nombres premiers \(5m+1\), en quatre facteurs complexes, formés des racines cinquièmes de l'unité. Je ne sais, Monsieur, s'il me sera donné de vous suivre dans les nouvelles régions de l'Arithmétique transcendante dont \NFolio{HM50}{102}vous avez ainsi ouvert la voie. Jusqu'ici j'ai eu plutôt en vue, dans cette recherche, l'application qui s'offre d'elle-même à la théorie de la division des fonctions abéliennes dépendant de l'intégrale \(\int\frac{dx}{\sqrt{1-x^{5}}}\). Peut-être, d'ailleurs, trouvera-t-on là des éléments nouveaux pour cette question si difficile des lois de réciprocité des résidus de cinquième puissance, sur laquelle vous avez le premier appelé l'attention des géomètres.

Tout polynome homogène du second degré à \(n+1\) variables,
\[f(x_{0}, x_{1}, \ldots, x_{n}),\]
peut être mis sous la forme
\[f=\frac{1}{2}\frac{df}{dx_{0}}x_{0}+\frac{1}{2}\frac{df}{dx_{1}}x_{1}+\ldots+\frac{1}{2}\frac{df}{dx_{n}}x_{n}.\]

Si l'on pose
\[\frac{1}{2}\frac{df}{dx_{0}}=X_{0}, \quad \frac{1}{2}\frac{df}{dx_{1}}=X_{1}, \quad \ldots, \quad \frac{1}{2}\frac{df}{dx_{n}}=X_{n},\]
en nommant \(D\) le déterminant relatif à ce système d'équations linéaires, la substitution des variables \(X_{0}\), \(X_{1}\), \(\ldots\), \(X_{n}\) conduira à un nouveau polynome que je représenterai ainsi, savoir
\[\frac{F(X_{0}, X_{1}, \ldots, X_{n})}{D}.\]

Cela étant, je nommerai \(D\) le déterminant de \(f\), et \(F\) la forme adjointe à \(f\); on trouve ensuite aisément \emph{que la forme adjointe à \(F\), sera \(D^{n-1}f\).}

La notion des formes adjointes donne le théorème suivant:

\emph{Si la forme \(f\), à \(n+1\) variables \(x_{0}\), \(x_{1}\), \(\ldots\), \(x_{n}\), se change par la substitution}
\[\begin{array}{l} \alpha y_{0}+\alpha'y_{1}+\alpha''y_{2}+\ldots+\alpha^{(n-1)}y_{n-1}-x_{0}=0, \\ \beta y_{0}+\beta'y_{1}+\beta''y_{2}+\ldots+\beta^{(n-1)}y_{n-1}-x_{1}=0, \\ \hdotsfor{1}, \\ \lambda y_{0}+\lambda'y_{1}+\lambda''y_{2}+\ldots+\lambda^{(n-1)}y_{n-1}-x_{n}=0, \end{array}\]
\emph{en la forme \(g\), qui n'en renferme plus que \(n\), le déterminant relatif à \(g\) s'obtiendra par la forme adjointe \(F\), en donnant aux variables \(X_{0}\), \(X_{1}\), \(\ldots\), \(X_{n}\), respectivement, les valeurs} \NFolio{HM50}{103}\emph{représentées par les coefficients des termes \(x_{0}\), \(x_{1}\), \(\ldots\), \(x_{n}\) dans le déterminant de la substitution, ces derniers termes étant regardés comme une \((n+1)^{\text{ième}}\) colonne de coefficients.}

Un autre théorème essentiel, dans mon analyse, se fonde sur la proposition, aisée à démontrer, qu'étant donnée une forme binaire \((a, b, a')\) de déterminant négatif \(-D\), et dont les coefficients ne sont plus entiers, mais des quantités quelconques, l'on peut toujours trouver deux nombres entiers premiers entre eux, \(\alpha\), \(\beta\), tels qu'on ait
\[a\alpha^{2}+2b\alpha\beta+a'\beta^{2}<\sqrt{\frac{4}{3}D}.\]

Quant aux formes de déterminant positif \(D\), on obtient dans tous les cas la limite inférieure
\[a\alpha^{2}+2b\alpha\beta+a'\beta^{2}<\sqrt{D}.\]

Soit actuellement \(f(x_{0},\penalty300  x_{1},\penalty300  \ldots,\penalty300  x_{n})\) une forme quelconque à \(n+1\) variables, dont les coefficients soient entiers ou irrationnels, et dont le déterminant soit \(D\) en valeur absolue; \emph{je dis qu'on pourra toujours trouver \(n+1\) nombres entiers, \(\alpha\), \(\beta\), \(\gamma\), \(\ldots\), \(\lambda\), tels qu'on ait}
\[f(\alpha, \beta, \gamma, \ldots, \lambda)<\left(\frac{4}{3}\right)^{\frac{1}{2}n}\sqrt[n+1]{D}.\]

Supposons que ce théorème soit vrai pour les formes de \(n\) variables, on pourra démontrer qu'il est vrai aussi pour les formes de \(n+1\) variables; il sera donc vrai, en général, puisqu'il a lieu pour les formes binaires. Cette démonstration se base sur le lemme:

\emph{Que l'on peut toujours déterminer \(n\) colonnes de \(n+1\) nombres entiers telles qu'en ajoutant une \((n+1)^{\text{ième}}\) colonne et formant le déterminant, les coefficients multipliés dans ce déterminant par les différents termes de la \((n+1)^{\text{ième}}\) colonne soient des nombres entiers donnés.}

En effet, étant proposés \(n+1\) nombres entiers quelconques,
\[\alpha, \quad \beta, \quad \gamma, \quad \ldots, \quad \varkappa, \quad \lambda,\]
déterminons \(a\), \(b\), \(c\), \(\ldots\), \(k\) d'une part, \(c'\), \(d'\), \(\ldots\), \(k'\) de l'autre, \NFolio{HM50}{104}par les équations
\[a\beta-b\alpha=\alpha_{1}\Sic{7}, \quad c'\gamma-c\pi_{1}=\pi_{2}, \quad \ldots, \quad k'\varkappa-k\pi_{n-2}=\pi_{n-1},\]
où \(\pi_{1}\) désigne le plus grand commun diviseur de \(\alpha\) et \(\beta\), \(\pi_{2}\) le plus grand commun diviseur de \(\gamma\) et \(\pi_{1}\), \(\ldots\), \(\pi_{n-1}\) le plus grand commun diviseur de \(\pi_{n-2}\) et \(\varkappa\), on saura prouver \emph{que le déterminant du système}
\[\begin{array}{ccccccc} (0) & \frac{\beta}{\pi_{1}} & \frac{b\gamma}{\pi_{2}} & \frac{bc\delta}{\pi_{3}} & \frac{bcd\varepsilon}{\pi_{4}} & \ldots & bcd\ldots k.\lambda, \\[7pt] (1) & -\frac{\alpha}{\pi_{1}} & -\frac{a\gamma}{\pi_{2}} & -\frac{ac\delta}{\pi_{3}} & -\frac{acd\varepsilon}{\pi_{4}} & \ldots & -acd\ldots k.\lambda, \\[7pt] (2) & 0 & \frac{\pi_{1}}{\pi_{2}} & \frac{c'\delta}{\pi_{3}} & \frac{c'd\varepsilon}{\pi_{4}} & \ldots & c'd\ldots k.\lambda, \\[7pt] (3) & 0 & 0 & -\frac{\pi_{2}}{\pi_{3}} & -\frac{d'\varepsilon}{\pi_{4}} & \ldots & -d'\ldots k.\lambda, \\[7pt] \ldots & . & . & \ldots & \ldots & \ldots & \ldots, \\ (n) & 0 & 0 & 0 & 0 & \ldots & (-1)^{n}\pi_{n-1}, \end{array}\]
\emph{est} \Fn{Il faudrait mettre \((-1)^{\frac{n(n+1)}{2}}\) devant la somme ci-dessus, mais ce facteur est sans importance pour la suite. E. P.}
\[\alpha(0)+\beta(1)+\gamma(2)+\ldots+\lambda(n).\]

Ce lemme, joint au théorème ci-dessus, fait voir que, \emph{si l'on déduit d'une forme \(f\), de \(n+1\) variables, une autre \(f_{0}\) de \(n\) variables, en substituant aux \(n+1\) variables des fonctions linéaires de \(n\) variables affectées de coefficients entiers, on pourra choisir ces fonctions à substituer de manière que le déterminant de \(f_{0}\) devienne}
\[F(\alpha, \beta, \ldots, \lambda),\]
\emph{\(F\) étant la forme adjointe de \(f\) et \(\alpha\), \(\beta\), \(\ldots\), \(\lambda\) des entiers donnés à l'arbitraire.}

L'adjointe de \(F\) étant \(D^{n-1}f\), on pourra donc aussi déduire de \(F\) une forme de \(n\) variables \(F_{0}\) dont le déterminant sera
\[D^{n-1}f(\alpha, \beta, \ldots, \lambda),\]
\(\alpha\), \(\beta\), \(\ldots\), \(\lambda\) étant des entiers donnés quelconques. Donc, dans l'hypothèse admise pour des formes de \(n\) variables, la forme \(F_{0}\) et, \NFolio{HM50}{105}par suite, la forme \(F\) elle-même pourront prendre une valeur moindre que
\[\left(\frac{4}{3}\right)^{\frac{1}{2}(n-1)}\sqrt[n]{D^{n-1}f(\alpha, \beta, \ldots, \lambda)},\]
valeur que je désignerai par \(F(\alpha_{0},\penalty300  \beta_{0},\penalty300  \ldots,\penalty300  \lambda_{0})\). On prouve de la même manière que \(f\) pourra prendre une valeur moindre que
\[\left(\frac{4}{3}\right)^{\frac{1}{2}(n-1)}\sqrt[n]{F(\alpha_{0}, \beta_{0}, \ldots, \lambda_{0})},\]
valeur que je désignerai par \(f(\alpha',\penalty300  \beta',\penalty300  \ldots,\penalty300  \lambda')\). On aura donc
\[\begin{aligned} f(\alpha', \beta', \ldots, \lambda')&<\left(\frac{4}{3}\right)^{\frac{1}{2}(n-1)}\sqrt[n]{F(\alpha_{0}, \beta_{0}, \ldots, \lambda_{0})}, \\ F(\alpha_{0}, \beta_{0}, \ldots, \lambda_{0})&<\left(\frac{4}{3}\right)^{\frac{1}{2}(n-1)}\sqrt[n]{D^{n-1}f(\alpha, \beta, \ldots, \lambda)}, \end{aligned}\]
et, par suite,
\[f(\alpha', \beta', \ldots, \lambda')<\left(\frac{4}{3}\right)^{\frac{n^{2}-1}{2n}}\sqrt[n^{2}]{D^{n-1}f(\alpha, \beta, \ldots, \lambda)}.\]

En continuant de la même manière, et en posant
\[\begin{gathered} f(\alpha^{(i)}, \beta^{(i)}, \ldots, \lambda^{(i)})=f^{(i)}, \quad f(\alpha, \beta, \ldots, \lambda)=f^{(0)}, \\ \left(\frac{4}{3}\right)^{\frac{n^{2}-1}{2n}}\sqrt[n^{2}]{D^{n-1}}=l, \end{gathered}\]
on trouvera successivement
\[f'<l\sqrt[n^{2}]{f^{(0)}}, \quad f''<l\sqrt[n^{2}]{f'}, \quad \ldots, \quad f^{(m)}<l\sqrt[n^{2}]{f^{(m-1)}},\]
d'où suit
\[f^{(m)}<l^{1+\frac{1}{n^{2}}+\frac{1}{n^{4}}+\ldots+\frac{1}{n^{2(m-1)}}}\sqrt[n^{2m}]{f^{(0)}}.\]

On pourra donc, en prenant \(m\) assez grand, parvenir à une valeur de \(f\),
\[f^{(m)}<l^{\frac{n^{2}}{n^{2}-1}} \text{ ou } f^{(m)}<\left(\frac{4}{3}\right)^{\frac{1}{2}n}\sqrt[n+1]{D},\]
ce qu'il fallait démontrer \Fn{M. Hermite fait dans le post-scriptum quelques observations complémentaires sur cette démonstration. Remarquons que, s'il s'agit d'une forme indéfinie dont les coefficients ne sont pas entiers, la démonstration n'exclut pas que la forme puisse se rapprocher indéfiniment de la limite indiquée, en lui restant supérieure; mais on est certain que le minimum de la forme est aussi voisin de \(\left(\frac{4}{3}\right)^{\frac{n}{2}}\sqrt[n+1]{D}\) que l'on veut. E. P.}.

\NFolio{HM50}{106}De nombreuses questions me semblent dépendre des résultats précédents. Voici, en premier lieu, comment j'ai essayé d'y ramener votre nouveau mode d'approximation:

\(A\) et \(B\) étant les quantités données, je considère la forme ternaire
\[f=(x'-Ax)^{2}+(x''-Bx)^{2}+\frac{x^{2}}{\Delta},\]
dont le déterminant est une quantité positive quelconque \(\frac{1}{\Delta}\). Pour toutes les valeurs de \(\Delta\), on saura déterminer trois nombres entiers, \(m\), \(m'\), \(m''\), tels qu'on ait
\[(m'-Am)^{2}+(m''-Bm)^{2}+\frac{m^{2}}{\Delta}<\frac{4}{3}\frac{1}{\sqrt[3]{\Delta}},\]
et, par suite,
\[m'-Am<\frac{2}{\sqrt{3}}\frac{1}{\sqrt[6]{\Delta}}, \quad m''-Bm<\frac{2}{\sqrt{3}}\frac{1}{\sqrt[6]{\Delta}}, \quad m<\frac{2}{\sqrt{3}}\sqrt[3]{\Delta}.\]

Les deux premières relations font voir qu'on peut rendre simultanément d'un degré de petitesse arbitraire, \(m'-Am\), \(m''-Bm\); la troisième donne la mesure précise de l'ordre d'approximation des fractions \(\frac{m'}{m}\), \(\frac{m''}{m}\), en montrant que l'erreur est proportionnelle à \(\frac{1}{m\sqrt{m}}\). Enfin, la forme adjointe de \(f\) étant
\[(x+Ax'+Bx'')^{2}+\frac{x'^{2}+x''^{2}}{\Delta},\]
le calcul conduit encore à une suite de nombres entiers, tels que \(\alpha\), \(\beta\), \(\gamma\) qui rendent la fonction linéaire \(A\alpha+B\beta+\gamma\) de l'ordre \(\frac{1}{\alpha^{2}}\) ou \(\frac{1}{\beta^{2}}\), et l'on démontre que, s'il existe une relation telle que \(Aa+Bb+c=0\), \(a\), \(b\), \(c\) étant entiers, on verra la fonction \(Aa+Bb+c\) s'offrir nécessairement à partir d'une certaine valeur de \(\Delta\), puis se reproduire indéfiniment, pour toutes les valeurs plus grandes.

\NFolio{HM50}{107}Voici d'autres conséquences:

Soit
\[F(x)=x^{n}+Ax^{n-1}+\ldots+Kx+L=0\]
une équation quelconque irréductible à coefficients entiers et dont \(\alpha\), \(\beta\), \(\ldots\), \(\lambda\) soient les racines; si la congruence \(F(x)\equiv 0\) admet une solution \(x\equiv a\) pour un certain module \(N\), en posant
\[\varphi(\alpha)=Nx_{0}+(\alpha-a)x_{1}+(\alpha^{2}-a^{2})x_{2}+\ldots+(\alpha^{n-1}-a^{n-1})x_{n-1},\]
\(x_{0}\), \(x_{1}\), \(\ldots\) désignant des entiers, la forme
\[\mathfrak{f}=\varphi(\alpha)\varphi(\beta)\ldots\varphi(\lambda)\]
représentera toujours des nombres entiers multiples de \(N\): or je dis qu'on pourra trouver une infinité de systèmes de valeurs de \(x_{0}\), \(x_{1}\), \(\ldots\), \(x_{n-1}\) pour lesquelles on ait
\[\mathfrak{f}=MN,\]
l'entier \(M\) étant au-dessous de la limite,
\[\left(\frac{4}{3}\right)^{\frac{1}{4}n(n-1)}\left(\frac{\Delta}{n^{n}}\right)^{\frac{1}{2}},\]
dans laquelle \(\Delta\) représente le produit des \(n(n-1)\) différences des racines \(\alpha\), \(\beta\), \(\ldots\), \(\lambda\) prises deux à deux.

Supposons en premier lieu, les racines \(\alpha\), \(\beta\), \(\ldots\), \(\lambda\) réelles; je considère la forme quadratique à \(n\) variables
\[f=D_{0}\varphi^{2}(\alpha)+D_{1}\varphi^{2}(\beta)+\ldots+D_{n-1}\varphi^{2}(\lambda),\]
où \(D_{0}\), \(D_{1}\), \(\ldots\), \(D_{n-1}\) sont essentiellement positifs: soit \(D\) le déterminant de \(f\), on saura trouver pour \(x_{0}\), \(x_{1}\), \(\ldots\), \(x_{n-1}\), un système de valeurs entières telles qu'on ait
\[f=\omega\left(\frac{4}{3}\right)^{\frac{1}{2}(n-1)}\sqrt[n]{D},\]
\(\omega\) étant moindre que l'unité. Or le produit des quantités positives \(D_{0}\varphi^{2}\alpha\), \(D_{1}\varphi^{2}\beta\), \(\ldots\) ne pourra jamais dépasser son maximum \(\left(\frac{f}{n}\right)^{n}\), correspondant au cas où elles sont toutes égales; on aura \NFolio{HM50}{108}donc
\[D_{0}D_{1}\ldots D_{n-1}\mathfrak{f}^{2}<\left(\frac{4}{3}\right)^{\frac{1}{2}n(n-1)}\frac{D}{n^{n}}.\]
Il faut ici obtenir \(D\), qui est le déterminant relatif au système des équations linéaires dont les premiers membres seraient
\[\frac{1}{2}\frac{df}{dx_{0}}, \quad \frac{1}{2}\frac{df}{dx_{1}}, \quad \ldots, \quad \frac{1}{2}\frac{df}{dx_{n-1}}.\]
Or on trouve sans difficulté
\[D=\Delta D_{0}D_{1}\ldots D_{n-1}N^{2},\]
ce qui conduit à la limite annoncée.

Comme il ne reste dans le résultat aucune trace des quantités \(D_{0}\), \(D_{1}\), \(\ldots\), \(D_{n-1}\), il suit qu'en leur attribuant toutes les valeurs possibles, \emph{les mêmes multiples de \(N\) se reproduiront nécessairement une infinité de fois, pour une infinité de systèmes de valeurs distinctes de \(x_{0}\), \(x_{1}\), \(\ldots\), \(x_{n-1}\).}

Si l'équation proposée, \(F(x)=0\), n'a plus toutes ses racines réelles, on fera correspondre dans la forme \(f\), à chaque couple de racines conjuguées \(\alpha\), \(\beta\), le produit \(D_{0}\varphi(\alpha)\varphi(\beta)\), au lieu de \(D_{0}\varphi^{2}(\alpha)+D_{1}\varphi^{2}(\beta)\). Dans le cas où toutes les racines seraient imaginaires, ce qui suppose le degré un nombre pair \(n=2\mu\), on sera conduit de la sorte à la forme
\[f=D_{0}\varphi(\alpha)\varphi(\beta)+D_{1}\varphi(\gamma)\varphi(\delta)+\ldots+D_{\mu-1}\varphi(\varkappa)\varphi(\lambda).\]

Le déterminant s'obtient aussi dans ce cas aisément, et l'on trouve
\[D=(D_{0}D_{1}\ldots D_{\mu-1})^{2}\frac{\Delta}{2^{n}}N^{2}.\]
Comme on a, d'ailleurs,
\[D_{0}D_{1}\ldots D_{\mu-1}\mathfrak{f}<\left(\frac{f}{\mu}\right)^{\mu}\]
et
\[f=\omega\left(\frac{4}{3}\right)^{\frac{1}{2}(n-1)}\sqrt[n]{D},\]
on en tire la limite
\[M<\left(\frac{4}{3}\right)^{\frac{1}{4}n(n-1)}\left(\frac{\Delta}{n^{n}}\right)^{\frac{1}{2}},\] \NFolio{HM50}{109}qui ne diffère pas de celle que nous venons d'obtenir dans le cas des racines réelles.

Supposons que l'équation proposée soit
\[\frac{x^{p}-1}{x-1}=0,\]
qui donne lieu à une congruence soluble pour tout module premier \(N=kp+1\); \(\Delta\) sera alors \(p^{p-2}\). Ainsi dans le cas de \(p=5\), on aura la limite
\[\left(\frac{4}{3}\right)^{3}\left(\frac{5^{3}}{4^{4}}\right)^{\frac{1}{2}}\]
laquelle est \(>1\) mais \(<2\), donc on aura précisément
\[\mathfrak{f}=N.\]
C'est, comme vous voyez, Monsieur, la démonstration de votre théorème.

Mais il y a plus. Prenant \(p=7\), on trouve l'expression
\[\left(\frac{4}{3}\right)^{\frac{15}{2}}\left(\frac{7^{5}}{6^{6}}\right)^{\frac{1}{2}},\]
qui est moindre que 6. Or, la forme \(\mathfrak{f}\) étant toujours \(\equiv 0\) ou 1 suivant le module 7, on ne pourra avoir encore dans ce cas que \(\mathfrak{f}=N\).

Considérons, en second lieu, l'équation \(F(z)=0\), qui a pour racines les \(\frac{1}{2}(p-1)\) périodes de deux racines de \(\frac{x^{p}-1}{x-1}=0\); on aura la proposition que la congruence \(F(z)\equiv 0\) est résoluble pour tout module premier \(N=kp-1\). On trouvera alors
\[\Delta=p^{\frac{1}{2}(p-3)},\]
d'où l'on tirera comme ci-dessus la limite de \(M\). Dans le cas de \(p=7\), \(n=3\), il vient
\[M<\left(\frac{4}{3}\right)^{\frac{3}{2}}\left(\frac{7^{2}}{3^{3}}\right)^{\frac{1}{2}}\]
et, par suite, \(M<3\). Or il est facile de voir que suivant le module 7 la forme \(\mathfrak{f}\) est toujours \(\equiv 0\), 1, ou \(-1\). On ne peut donc admettre que \(M=1\).

\NFolio{HM50}{110}De là résulte ce théorème:

\emph{Que tout nombre premier \(7m-1\) est décomposable en trois facteurs complexes formés des racines de l'équation}
\[z^{3}+z^{2}-2z-1=0.\]

En réfléchissant aux questions précédentes j'ai été conduit à m'occuper de la théorie de la \emph{réduction} des formes quadratiques à un nombre quelconque de variables, qui m'a semblé devoir être introduite dans l'étude des expressions telles que \(\mathfrak{f}\). De même que pour les formes binaires, on obtient ce résultat que, pour un déterminant donné, elles se laissent distribuer en un nombre toujours fini de classes. La méthode de réduction devra reposer encore sur l'emploi de substitutions linéaires à coefficients entiers, et au déterminant \(\pm 1\), par lesquelles une forme donnée est changée en une autre entièrement équivalente et de même déterminant. Voici quelques réflexions sur ce sujet.

Soient d'abord
\[\begin{array}{l} x_{0}=\alpha X_{0}+\alpha'X_{1}+\alpha''X_{2}+\ldots+\alpha^{(n)}X_{n}, \\ x_{1}=\beta X_{0}+\beta'X_{1}+\beta''X_{2}+\ldots+\beta^{(n)}X_{n}, \\ \hdotsfor{1}, \\ x_{n}=\lambda X_{0}+\lambda'X_{1}+\lambda''X_{2}+\ldots+\lambda^{(n)}X_{n} \end{array}\]
les substitutions qui changent \(f(x_{0},\penalty300  x_{1},\penalty300  \ldots,\penalty300  x_{n})\) en la forme équivalente et de même déterminant \(F(X_{0},\penalty300  X_{1},\penalty300  \ldots,\penalty300  X_{n})\). Nommons
\[g(y_{0}, y_{1}, \ldots, y_{n}), \quad G(Y_{0}, Y_{1}, \ldots, Y_{n}),\]
les formes adjointes respectivement à \(f\) et \(F\); par la définition même donnée ci-dessus des formes adjointes, on prouve très facilement que l'on aura
\[g(y_{0}, y_{1}, \ldots, y_{n})=G(Y_{0}, Y_{1}, ..,,\Sic{8} Y_{n}),\]
en posant
\[\begin{array}{l} Y_{0}=\alpha y_{0}+\beta y_{1}+\ldots+\lambda y_{n}, \\ Y_{1}=\alpha'y_{0}+\beta'y_{1}+\ldots+\lambda'y_{n}, \\ \hdotsfor{1}, \\ Y_{n}=\alpha^{(n)}y_{0}+\beta^{(n)}y_{1}+\ldots+\lambda^{(n)}y_{n}. \end{array}\]

Il suit de cette proposition que, si dans la forme \(f\) on change seulement les \(n\) variables \(x_{1}\), \(x_{2}\), \(\ldots\), \(x_{n}\) en d'autres \(X_{1}\), \(X_{2}\), \(\ldots\), \(X_{n}\), \NFolio{HM50}{111}pour obtenir la transformation correspondante de la forme adjointe, on aura à changer seulement les \(n\) variables \(y_{1}\), \(y_{2}\), \(\ldots\), \(y_{n}\) en d'autres \(Y_{1}\), \(Y_{2}\), \(\ldots\), \(Y_{n}\), et réciproquement. D'où l'on voit \emph{qu'en changeant dans la forme adjointe les \(n\) variables \(y_{1}\), \(y_{2}\), \(\ldots\), \(y_{n}\) en d'autres \(Y_{1}\), \(Y_{2}\), \(\ldots\), \(Y_{n}\) par la transformation correspondante de la forme proposée, le coefficient de \(x_{0}^{2}\) ne sera pas altéré.}

Changeant au contraire, dans la forme proposée, la seule variable \(x_{0}\) en \(X\) par la substitution
\[x_{0}=X+\alpha'x_{1}+\alpha''x_{2}+\ldots+\alpha^{(n)}x_{n},\]
les substitutions correspondantes à faire dans la forme adjointe seront
\[y_{1}=Y_{1}-\alpha'y_{0}, \quad y_{2}=Y_{2}-\alpha''y_{0}, \quad \ldots, \quad y_{n}=Y_{n}-\alpha^{(n)}y_{0}.\]
D'où l'on voit \emph{qu'en changeant, dans la forme proposée, la seule variable \(x_{0}\) par la transformation correspondante de la forme adjointe ne seront altérés que les termes multipliés par \(y_{0}\)} et \(y_{0}^{2}\).

Voici le résultat que j'ai obtenu au moyen de ces lemmes:

\emph{Nommons} réduite \emph{une forme}
\[F(X_{0}, X_{1}, \ldots, X_{n})\]
\emph{du déterminant \(D\), telle, en premier lieu, qu'en faisant}
\[\frac{1}{2}\frac{dF}{dX_{0}}=AX_{0}+BX_{1}+CX_{2}+\ldots+LX_{n}\]
\emph{on ait} \Fn{Ces inégalités et, en général, celles que l'on rencontrera dans les questions de réduction sont relatives aux valeurs absolues, et \(D\) représente la valeur absolue du discriminant de la forme. E. P.}
\[A<\left(\frac{4}{3}\right)^{\frac{1}{2}n}\sqrt[n+1]{D}, \quad B<\frac{1}{2}A, \quad C<\frac{1}{2}A, \quad \ldots, \quad L<\frac{1}{2}A,\]
\emph{telle encore que la forme adjointe à \(F\), \(G(Y_{0},\penalty300  Y_{1},\penalty300  \ldots,\penalty300  Y_{n})\), représente pour \(Y_{0}=0\), elle aussi, une forme réduite: si l'on sait ramener les formes d'ordre \(n\) à des formes équivalentes} \NFolio{HM50}{112}\emph{réduites, on saura aussi ramener à des formes équivalentes réduites les formes d'ordre \(n+1\).}

En effet, lorsqu'on se propose de changer la forme donnée \(f\) dans une autre équivalente \(f_1(x_0',\penalty300  x_1',\penalty300  \ldots,\penalty300  x_n')\), au moyen de la substitution,
\[\begin{array}{l} x_0=\alpha x_0'+\alpha' x_1'+\ldots+\alpha^{(n)}x_n', \\ x_1=\beta x_0'+\beta' x_1'+\ldots+\beta^{(n)}x_n', \\ \hdotsfor{1}, \\ x_n=\lambda x_0'+\lambda' x_1'+\ldots+\lambda^{(n)}x_n', \end{array}\]
on peut prendre pour \(\alpha\), \(\beta\), \(\ldots\), \(\lambda\) des entiers quelconques sans commun diviseur, puisqu'on sera toujours maître de déterminer les autres nombres \(\alpha'\), \(\beta'\), \(\ldots\), \(\lambda'\), \(\alpha''\), \(\beta''\), \(\ldots\), de manière que le déterminant des \((n+1)^2\) coefficients soit égal à \(\pm 1\)\Fn{M. Hermite avait ajouté à sa Lettre la résolution la plus générale de ce problème, publiée depuis dans le \emph{Journal de Liouville}, vol. XIV, p. 21.}. Prenons donc pour \(\alpha\), \(\beta\), \(\ldots\), \(\lambda\) les entiers sans commun diviseur par lesquels on peut satisfaire à l'inégalité
\[f(\alpha, \beta, \ldots, \lambda)<\left(\frac{4}{3}\right)^{\frac{1}{2}n}\sqrt[n+1]{D},\]
en nommant \(A\) le coefficient de \(x_0'^2\) dans la transformée \(f_1\), on aura
\[A=f(\alpha, \beta, \ldots, \lambda)\]
et, par suite,
\[A<\left(\frac{4}{3}\right)^{\frac{1}{2}n}\sqrt[n+1]{D}.\]

La forme \(f(x_0,\penalty300  x_1,\penalty300  \ldots,\penalty300  x_n)\) étant transformée dans la forme équivalente \(f_1(x_0',\penalty300  x_1',\penalty300  \ldots,\penalty300  x_n')\), supposons en même temps la forme adjointe à \(f\),
\[g(y_0, y_1, \ldots, y_n)\]
transformée dans l'adjointe à \(f_1\),
\[g_1(Y_0, y_1', y_2', \ldots, y_n').\]
Faisons ensuite dans cette dernière \(Y_0=0\), et ramenons la forme d'ordre \(n\),
\[g_1(0, y_1', y_2', \ldots, y_n'),\] \NFolio{HM50}{113}à une forme équivalente réduite aux variables \(y_1''\), \(y_2''\), \(\ldots\), \(y_n''\). Supposons que par la même substitution la forme \(g_1(Y_0,\penalty300  y_1',\penalty300  y_2',\penalty300  \ldots,\penalty300  y_n')\) soit changée en \(g_2(Y_0,\penalty300  y_1'',\penalty300  y_2'',\penalty300  \ldots,\penalty300  y_n'')\); cette forme représentera, pour \(Y_0=0\), la forme réduite d'ordre \(n\). Transformons en même temps la forme \(f_1(x_0',\penalty300  x_1',\penalty300  \ldots,\penalty300  x_n')\), dont \(g_1\) est l'adjointe, dans la forme \(f_2(x_0',\penalty300  X_1,\penalty300  X_2,\penalty300  \ldots,\penalty300  X_n)\), dont l'adjointe est \(g_2\). De ce qu'on a remarqué ci-dessus il suit que, par cette dernière transformation, le coefficient de \(x_0'^2\), \(A\), ne sera pas altéré. Enfin, faisons
\[\begin{aligned} &x_0'=X_0+m_1X_1+m_2X_2+\ldots+m_nX_n, \\ &y_1''=Y_1-m_1Y_0,\quad y_2''=Y_2-m_2Y_0,\quad \ldots,\quad y_n''=Y_n-m_nY_0, \end{aligned}\]
et supposons que par ces substitutions \(f_2\) et \(g_2\) soient changées respectivement en
\[F(X_0, X_1, X_2, \ldots, X_n)\text{ et }G(Y_0, Y_1, Y_2, \ldots, Y_n);\]
le coefficient de \(X_0^2\) dans \(F\) sera encore \(A\) et la forme \(G\) représentera encore pour \(Y_0=0\) la réduite d'ordre \(n\). Or, posant
\[\begin{aligned} \frac{1}{2}\frac{\partial f_2}{\partial x_0'}&=Ax_0'+bX_1+cX_2+\ldots+lX_n, \\ \frac{1}{2}\frac{\partial F}{\partial X_0}&=AX_0+BX_1+CX_2+\ldots+LX_n, \end{aligned}\]
on aura
\[\frac{\partial f_2}{\partial x_0'}=\frac{\partial F}{\partial X_0}\]
et, par suite,
\[B=b+m_1A,\quad C=c+m_2A,\quad \ldots,\quad L=l+m_nA.\]
Donc, \(m_1\), \(m_2\), \(\ldots\), \(m_n\) pouvant être des entiers quelconques, on saura les déterminer de manière qu'on ait
\[B<\frac{1}{2}A,\quad C<\frac{1}{2}A,\quad \ldots,\quad L<\frac{1}{2}A,\]
et l'on aura satisfait à toutes les conditions.

Je remarquerai à présent \emph{qu'étant donnés}
\[\frac{\partial F}{\partial X_0}\text{ et }G(0, Y_1, Y_2, \ldots, Y_n),\]
\emph{en même temps que le déterminant \(D\) de \(F\), on connaîtra la forme \(G(Y_0,\penalty300  Y_1,\penalty300  \ldots,\penalty300  Y_n)\) et, par suite, \(F(X_0,\penalty300  X_1,\penalty300  \ldots,\penalty300  X_n)\).}

\NFolio{HM50}{114}En effet, soit
\[\begin{array}{rl} F=&X_0(AX_0+BX_1+CX_2+\ldots+LX_n) \\ &+X_1(BX_0+B'X_1+C'X_2+\ldots+L'X_n) \\ &+X_2(CX_0+C'X_1+C''X_2+\ldots+L''X_n) \\ &\hdotsfor{1}, \\ &+X_n(LX_0+L'X_1+L''X_2+\ldots+L^{(n)}X_n), \\ G=&Y_0[(A)Y_0+(B)Y_1+\ldots+(L)Y_n] \\ &+Y_1[(B)Y_0+(B')Y_1+\ldots+(L')Y_n] \\ &\hdotsfor{1}, \\ &+Y_n[(L)Y_0+(L')Y_1+\ldots+(L^{(n)})Y_n]; \end{array}\]
on aura
\[\begin{array}{l} A(A)+B(B)+C(C)+\ldots+L(L)=D, \\ A(B)+B(B')+C(C')+\ldots+L(L')=0, \\ A(C)+B(C')+C(C'')+\ldots+L(L'')=0, \\ \hdotsfor{1}, \\ A(L)+B(L')+C(L'')+\ldots+L(L^{(n)})=0. \end{array}\]
Or, étant donnés \(\frac{\partial F}{\partial X_0}\) et \(G(0,\penalty300  Y_1,\penalty300  \ldots,\penalty300  Y_n)\), on connaîtra
\[A,\quad B,\quad C,\quad \ldots,\quad L\]
et tous les \(n^2\) coefficients \((B')\), \((C')\), \(\ldots\), d'où l'on déduira, par les \(n\) dernières équations, les valeurs des coefficients
\[(B),\quad (C),\quad \ldots,\quad (L),\]
et par la première, \(D\) étant aussi donné, celle du coefficient \((A)\). On connaîtra donc tous les coefficients de \(G(Y_0,\penalty300  Y_1,\penalty300  \ldots,\penalty300  Y_n)\) et, par suite, ceux de \(F(X_0,\penalty300  X_1,\penalty300  \ldots,\penalty300  X_n)\).

Par ce qui précède on prouve aisément que \emph{les formes d'un ordre quelconque, attachées à un même déterminant, peuvent être ramenées à un nombre fini d'entre elles}\Fn{M. Hermite suppose ici implicitement qu'il s'agit de formes à coefficients entiers. E. P.}. Et d'abord il suit des conditions ci-dessus que les coefficients \(A\), \(B\), \(\ldots\), \(L\) ne pourront prendre qu'un nombre fini de valeurs, ensuite le déterminant de la forme \(G(0,\penalty300  Y_1,\penalty300  Y_2,\penalty300  \ldots,\penalty300  Y_n)\) étant \(D^{n-1}A\), s'il est démontré que les formes d'ordre \(n\) d'un même déterminant peuvent être ramenées à un nombre fini d'entre elles, on n'aura pour chaque valeur de \(A\) qu'un nombre limité de formes \(G(0,\penalty300  Y_1,\penalty300  Y_2,\penalty300  \ldots,\penalty300  Y_n)\). \NFolio{HM50}{115}Or, par les nombres \(A\), \(B\), \(\ldots\), \(L\) et la forme \(G(0,\penalty300  Y_1,\penalty300  Y_2,\penalty300  \ldots,\penalty300  Y_n)\), étant déterminée la forme d'ordre \(n+1\), \(F(X_0,\penalty300  X_1,\penalty300  \ldots,\penalty300  X_n)\), ces formes aussi seront en nombre fini. Ainsi, la proposition étant admise pour les formes d'ordre \(n\), elle sera démontrée pour les formes d'ordre \(n+1\). Elle est donc vraie en général, puisqu'elle a lieu pour les formes binaires.

Vous voyez, Monsieur, que j'omets tout à fait le cas important où l'on a \(A=0\); mais cette circonstance n'est point à considérer, lorsqu'on se propose seulement de poursuivre les rapports que j'ai essayé d'établir entre les formes quadratiques définies et les expressions désignées ci-dessus par \(\mathfrak{f}\). Les résultats précédents me semblent alors ouvrir un vaste champ de recherches, mais dans lequel je n'ai presque fait jusqu'ici qu'entrevoir une longue série de questions et de problèmes difficiles à résoudre.

Convenons d'abord des notations suivantes, savoir:
\[\mathfrak{f}=f(\omega_0)f(\omega_1)\ldots f(\omega_n),\]
en prenant
\[f(\omega)=x_0\varphi_0(\omega)+x_1\varphi_1(\omega)+\ldots+x_n\varphi_n(\omega),\]
\(\varphi_i(\omega)\) désignant la fonction à coefficients entiers
\[a_i+b_i\omega+c_i\omega^2+\ldots+l_i\omega^n,\]
et les quantités \(\omega_0\), \(\omega_1\), \(\ldots\), \(\omega_n\) étant toujours les racines d'une même équation irréductible à coefficients entiers et dont celui de la plus haute puissance est l'unité. Je considère ensuite (dans le cas où toutes les racines sont réelles) la forme quadratique définie, d'ordre \(n+1\),
\[\mathrm{f}=D_0f^2(\omega_0)+D_1f^2(\omega_1)+\ldots+D_nf^2(\omega_n),\]
où \(D_0\), \(D_1\), \(\ldots\), \(D_n\) sont supposés essentiellement positifs. En nommant \(\Omega\) le produit des \(n(n+1)\) différences des racines \(\omega\) prises deux à deux, et \(\Delta\) le déterminant du système
\[\begin{array}{llll} a_0,&a_1,&\ldots,&a_n, \\ b_0,&b_1,&\ldots,&b_n, \\ \ldots&\ldots&\ldots&\ldots, \\ l_0,&l_1,&\ldots,&l_n, \end{array}\]
on trouvera, pour le déterminant de \(\mathrm{f}\), l'expression
\[D=D_0D_1\ldots D_n\Delta^2\Omega.\]

\NFolio{HM50}{116}Cela posé, faisons la substitution
\[\begin{array}{l} x_0=\alpha X_0+\alpha' X_1+\ldots+\alpha^{(n)}X_n, \\ x_1=\beta X_0+\beta' X_1+\ldots+\beta^{(n)}X_n, \\ \hdotsfor{1}, \\ x_n=\lambda X_0+\lambda' X_1+\ldots+\lambda^{(n)}X_n, \end{array}\]
les coefficients étant déterminés par la méthode exposée tout à l'heure, de manière à réduire la forme adjointe à \(\mathrm{f}\). En posant, pour abréger,
\[\begin{aligned} \Phi_i(\omega)&=\alpha^{(i)}\varphi_0(\omega)+\beta^{(i)}\varphi_1(\omega)+\ldots+\lambda^{(i)}\varphi_n(\omega), \\ \mathcal{F}(\omega)&=X_0\Phi_0(\omega)+X_1\Phi_1(\omega)+\ldots+X_n\Phi_n(\omega), \end{aligned}\]
la forme quadratique \(\mathrm{f}\) deviendra, d'une part,
\[F=D_0\mathcal{F}^2(\omega_0)+D_1\mathcal{F}^2(\omega_1)+\ldots+D_n\mathcal{F}^2(\omega_n),\]
et la forme \(\mathfrak{f}\), de l'autre,
\[\mathfrak{F}=\mathcal{F}(\omega_0)\mathcal{F}(\omega_1)\ldots\mathcal{F}(\omega_n).\]

Or voici le dernier résultat auquel je suis arrivé, et qui me paraît appeler bien des recherches après lui:

\emph{Les substitutions en nombre infini, correspondantes à tous les systèmes possibles de valeurs des quantités \(D_0\), \(D_1\), \(\ldots\), \(D_n\), ne conduiront jamais qu'à un nombre essentiellement limité de formes \(\mathfrak{F}\).}

De là se tire aussi toute la théorie de la réduction des formes \(\mathfrak{f}\).

Je me suis principalement fondé sur la proposition suivante:

\emph{Étant donnée une forme quadratique \(f\) d'ordre \(n+1\), de déterminant \(D\), réduite d'après la méthode ci-dessus, soient}
\[(a),\quad (a'),\quad (a''),\quad \ldots,\quad (a^{(n)})\]
\emph{les coefficients des carrés dans la forme adjointe \(g\); on aura d'abord}
\[(a^{(n)})<\left(\frac{4}{3}\right)^{\frac{1}{2}n}\sqrt[n+1]{D^n},\] \NFolio{HM50}{117}\emph{puis, pour toutes les valeurs \(i=1,\penalty300  2,\penalty300  \ldots,\penalty300  n\),}
\[(a^{(n)})^i(a^{(n-i)})<\mu\sqrt[n+1]{D^{n(i+1)}},\]
\emph{\(\mu\) étant un facteur numérique dépendant uniquement de \(n\) et \(i\).}

Je vais prendre les formes \emph{ternaires} pour exemple de la méthode qui donne ce résultat.

Soit
\[ax_0^2+2bx_0x_1+2cx_0x_2+\ldots\]
la forme réduite donnée, et
\[(a)y_0^2+(a')y_1^2+(a'')y_2^2+2(b)y_0y_1+2(c)y_0y_2+2(c')y_1y_2\]
son adjointe \(g\); la théorie générale donne, en premier lieu, les relations
\[a<\frac{4}{3}\sqrt[3]{D},\quad b<\frac{1}{2}a,\quad c<\frac{1}{2}a;\]
ensuite, pour \(y_0=0\), \(g\) doit devenir une forme binaire réduite. Cette dernière étant représentée par
\[(a')y_1^2+2(c')y_1y_2+(a'')y_2^2,\]
son déterminant, comme on le sait, est \(aD\); on a donc encore
\[(a'')<\sqrt{\frac{4}{3}aD},\quad (a')(a'')<\frac{4}{3}aD,\quad (c')<\frac{1}{2}(a'').\]
Or, des relations
\[\begin{array}{l} a(a)+b(b)+c(c)=D, \\ a(b)+b(a')+c(c')=0, \\ a(c)+b(c')+c(a'')=0, \end{array}\]
on déduit sans difficulté
\[(c)<\frac{3}{4}(a''),\quad (b)(a'')<aD,\quad (c)(a'')<aD.\]
Donc, après avoir multiplié les deux membres de la première équation par \((a'')^2\) et divisé par \(a\), on obtient
\[(a)(a'')^2<\frac{4}{3}D^2+aD\sqrt{\frac{4}{3}aD},\]
et enfin, en remplaçan\Sic{9} \(a\) par sa limite supérieure,
\[(a)(a'')^2<\frac{28}{9}D^2.\]

\NFolio{HM50}{118}La propriété énoncée ci-dessus des formes réduites, qui m'a longtemps échappé, donne lieu à beaucoup d'autres conséquences que je suis forcé d'omettre. Seulement, j'observerai encore qu'en prenant pour point de départ \(g\) au lieu de \(f\), et nommant \(a^{(i)}\) les coefficients des carrés dans cette dernière forme, on serait arrivé pour les formes ternaires aux relations
\[a''<\frac{4}{3}\sqrt[3]{D},\quad a'a''<\left(\frac{4}{3}\right)^2\sqrt[3]{D}^2,\quad aa''^2<\frac{28}{9}D,\]
et l'on trouverait dans le cas général
\[a^{(n)}<\left(\frac{4}{3}\right)^{\frac{1}{2}n}\sqrt[n+1]{D},\quad a^{(n)^{i}}a^{(n-i)}<\mu\sqrt[n+1]{D^{i+1}},\]
d'où l'on tire encore
\[a^{(n)^{n}}a^{(n-i)}<\nu D.\]

Appliquons maintenant ces résultats à la forme quadratique
\[F=D_0\mathcal{F}^2(\omega_0)+D_1\mathcal{F}^2(\omega_1)+\ldots+D_n\mathcal{F}^2(\omega_n),\]
dont le déterminant a pour valeur
\[D=D_0D_1\ldots D_n\Delta^2\Omega.\]
Il est aisé de voir qu'on aura
\[a^{(i)}=D_0\Phi_i^2(\omega_0)+D_1\Phi_i^2(\omega_1)+\ldots+D_n\Phi_i^2(\omega_n),\]
donc, en premier lieu,
\[D_0D_1\ldots D_n\Phi_n^2(\omega_0)\Phi_n^2(\omega_1)\ldots\Phi_n^2(\omega_n)<a^{(n)^{n+1}},\]
d'où
\[\Phi_n(\omega_0)\Phi_n(\omega_1)\ldots\Phi_n(\omega_n)<\mu\Delta\Omega^{\frac{1}{2}},\]
ce qui reproduit une conséquence obtenue précédemment. Secondement, faisons abstraction, dans \(a^{(n)}\), du terme \(D_k\Phi_n^2(\omega_k)\); il est clair qu'on aura
\[\begin{gathered} D_0D_1\ldots D_{k-1}D_{k+1}\ldots D_n,\Sic{10} \\ \Phi_n^2(\omega_0)\Phi_n^2(\omega_1)\ldots\Phi_n^2(\omega_{k-1})\Phi_n^2(\omega_{k+1})\ldots\Phi_n(\omega_n)\Sic{11}<(a^{(n)})^n; \end{gathered}\]
donc combinant cette inégalité avec la suivante
\[D_k\Phi_i(\omega_k)\Sic{12}<a^{(i)},\] \NFolio{HM50}{119}et posant, pour abréger,
\[\Psi_i(\omega_k)=\Phi_i(\omega_k)\Phi_n(\omega_0)\Phi_n(\omega_1)\ldots\Phi_n(\omega_{k-1})\Phi_n(\omega_{k+1})\ldots\Phi_n(\omega_n),\]
il viendra
\[D_0D_1\ldots D_n\Psi_i^2(\omega_k)<(a^{(n)})^n(a^{(i)})<\nu D,\]
d'où
\[\Psi_i(\omega_k)<\nu\Delta\Omega^{\frac{1}{2}}.\]

Or \(\Psi_i(\omega)\) est, comme on le voit aisément, un polynome entier en \(\omega\). Les diverses valeurs de ce polynome correspondantes aux diverses racines \(\omega_0\), \(\omega_1\), \(\ldots\), \(\omega_n\) étant toutes finies et même proportionnelles à \(\Delta\Omega^{\frac{1}{2}}\), il en sera de même de tous ses coefficients qui sont des nombres entiers; de là suit immédiatement le résultat que je voulais obtenir.

On peut mettre en effet \(\mathcal{F}(\omega_k)\) sous la forme
\[\mathcal{F}(\omega_k)=\Phi_n(\omega_k)\left[X_n+X_{n-1}\frac{\Phi_{n-1}(\omega_k)}{\Phi_n(\omega_k)}+\ldots+X_i\frac{\Phi_i(\omega_k)}{\Phi_n(\omega_k)}+\ldots\right],\]
ou bien
\[\mathcal{F}(\omega_k)=\Phi_n(\omega_k)\left[X_n+X_{n-1}\frac{\Psi_{n-1}(\omega_k)}{\Psi_n(\omega_k)}+\ldots+X_i\frac{\Psi_i(\omega_k)}{\Psi_n(\omega_k)}+\ldots\right].\]
Donc, toutes les formes \(\mathfrak{f}\) en nombre infini, qui correspondent à une même valeur du déterminant \(\Delta\), peuvent être ramenées par les substitutions précédentes à un nombre d'entre elles essentiellement limité, car les combinaisons de toutes les valeurs entières possibles pour les coefficients des polynomes \(\Psi_i(\omega)\) sont en nombre fini. Enfin, ces dernières formes, qu'on peut nommer \emph{réduites}, se représenteront elles-mêmes une infinité de fois en employant successivement les diverses substitutions qui correspondent à tous les systèmes de valeurs imaginables des quantités positives \(D_0\), \(D_1\), \(\ldots\), \(D_n\).

Dans le cas spécial des formes \(\mathfrak{f}\) que j'ai d'abord considéré pour démontrer votre théorème sur les nombres premiers \(5m+1\), on démontre facilement que les polynomes \(\Psi_i(\omega)\) contiennent tous en facteur le nombre \(N\); c'est donc uniquement de \(\Omega\) que dépendront les limites des coefficients dans les formes réduites. On entrevoit ainsi la possibilité d'obtenir, par exemple, tout ce qui se rattache à la représentation des nombres premiers \(11m+1\), \NFolio{HM50}{120}par des facteurs complexes formés des racines onzièmes de l'unité, en opérant non plus sur chaque nombre donné, mais en général sur les racines de l'équation \(x^{11}=1\).

Mais j'ai hâte, Monsieur, de finir cette longue lettre, où il n'y a plus place pour la théorie des fonctions elliptiques. Je n'ai pu jusqu'ici faire à mon gré cette recherche de l'ensemble des transformations de la fonction \(\Theta\), ni retrouver ce résultat si remarquable de la réduction du module \(q\) à la limite \(e^{-\pi\sqrt{\frac{3}{4}}}\), dont vous m'avez parlé dans votre lettre. Oserais-je vous demander quelques éclaircissements sur ce point? M. Borchardt a eu la bonté de me mettre un peu sur la voie pour déduire les propriétés des fonctions \(\Theta\) de la multiplication des quatre séries \(\Sigma e^{-(ax+ib)^2}\), mais je ne sais si je pourrai marcher bien loin. Permettez-moi, Monsieur, de vous prier de me rappeler à son souvenir; j'ai entendu M. Sturm parler avec de grands éloges de son Mémoire publié par M. Liouville.

Ayez la bonté, si vous le jugez convenable, de faire paraître dans le \emph{Journal de M. Crelle} quelques-uns des résultats précédents; j'essayerai ensuite de les développer plus complètement.

\emph{P.-S.} J'aperçois à l'instant que l'algorithme indiqué pour déterminer les nombres entiers \(\alpha\), \(\beta\), \(\ldots\), \(\lambda\), tels qu'on ait
\[f(\alpha, \beta, \ldots, \lambda)<\left(\frac{4}{3}\right)^{\frac{1}{2}n}\sqrt[n+1]{D},\]
peut être présenté d'une manière bien plus précise.

En premier lieu, pour les formes \emph{binaires} de déterminant \(-D\), « on ne peut objecter que les opérations continuent à l'infini, car on verrait s'offrir une infinité de quantités \(a\), \(a'\), \(a''\), \(\ldots\) liées par les relations \(a>a'>a'', \ldots\) et, par conséquent, différentes. Mais à chacune d'elles correspondent deux nombres entiers \(\alpha^{(m)}\), \(\beta^{(m)}\) qui donnent, par exemple,
\[a^{(m)}=a\alpha^{(m)^{2}}+2b\alpha^{(m)}\beta^{(m)}+a'\beta^{(m)^{2}}.\]
Ces nombres sont essentiellement limités, donc il faudrait qu'une même combinaison \(\alpha\), \(\beta\) se produisît dans le cours du calcul une infinité de fois, ce qui conduirait à supposer égaux, contre l'hypothèse, une infinité de termes de la suite \(a\), \(a'\), \(a''\), \(\ldots\). »

Pour les formes \emph{ternaires}: « désignant, pour abréger,
\[f[\alpha^{(m)}, \beta^{(m)}, \gamma^{(m)}]\text{ par }f^{(m)},\] \NFolio{HM50}{121}on voit naître de la continuation du calcul précédemment proposé une suite de quantités, \(f\), \(f'\), \(f''\), \(\ldots\) liées par les relations
\[f'<\sqrt[4]{\left(\frac{4}{3}\right)^3Df},\quad f''<\sqrt[4]{\left(\frac{4}{3}\right)^3Df'},\quad \ldots.\]
Or, on obtiendra la limite annoncée dès qu'il se présentera une valeur \(f^{(m+1)}\) égale ou supérieure à la précédente \(f^{(m)}\). En effet, de
\[f^{(m+1)}>f^{(m)}\Sic{13}\text{ et }f^{(m+1)}<\sqrt[4]{\left(\frac{4}{3}\right)^3Df^{(m)}}\]
on déduit aisément
\[f^{(m)}<\frac{4}{3}\sqrt[3]{D}.\]
D'ailleurs, on ne peut admettre, dans le cas d'une forme définie, que les opérations se prolongent indéfiniment, car, les nombres \(\alpha^{(m)}\), \(\beta^{(m)}\), \(\gamma^{(m)}\) étant essentiellement limités, on verrait se reproduire une infinité de fois une même combinaison de ces nombres entiers, ce qui ramènerait les mêmes termes dans la suite \(f\), \(f'\), \(f''\), contrairement à l'hypothèse. Si la forme \(f\) est indéfinie, mais à coefficients entiers (seul cas dont j'aurai besoin plus tard), la même conclusion subsiste, puisqu'une suite de nombres entiers décroissants ne peut aller à l'infini. »

Pour les formes \emph{quaternaires}: « Or ici se représentent les mêmes considérations que dans le cas des formes ternaires; dès que le calcul conduira à un terme \(f^{(m+1)}\) égal ou supérieur au précédent, on obtiendra la limite annoncée, car de
\[f^{(m+1)}\geqq f^{(m)}\text{ et }f^{(m+1)}<\sqrt[9]{\left(\frac{4}{3}\right)^{12}D^2f^{(m)}}\]
on déduit
\[f^{(m)}<\left(\frac{4}{3}\right)^{\frac{3}{2}}\sqrt[4]{D}.\]
D'ailleurs les opérations s'arrêteront toujours, quels que soient les coefficients, si l'on opère sur une forme définie, et la même chose aura lieu pour une forme, même indéfinie, mais à coefficients entiers. »

\NFolio{HM50}{122}\Head{\HeadMark{2-h128}{Deuxième Lettre}Deuxième Lettre.}
Permettez-moi de venir encore vous soumettre ce qu'il m'est arrivé de rencontrer, sur la théorie des formes quadratiques, depuis que j'ai eu l'honneur de vous écrire. J'avais ébauché bien à la hâte, dans ma lettre, la démonstration de cette propriété générale des formes de même déterminant de se laisser distribuer en un nombre fini de classes; depuis, j'ai été amené à une méthode de réduction plus simple et surtout plus analogue à l'algorithme de Lagrange pour les formes binaires. Soyez assez bon, Monsieur, pour me pardonner s'il m'arrive ainsi de vous entretenir de choses que je n'ai pas encore suffisamment mûries; en présence d'une théorie d'une immense étendue, je cède au plaisir de vous communiquer quelques résultats placés à l'abord de questions difficiles et qui peut-être seront au-dessus de mes forces. Aussi me suis-je borné, comme application de ma nouvelle méthode de réduction, à calculer les formes définies réduites de déterminant 1, à 3, 4, 5, 6 et 7 variables, et j'ai trouvé, comme dans le cas des formes binaires, une seule classe, représentée par une somme de 3, 4, 5, 6 et 7 carrés. L'idée principale de cette méthode consiste dans l'introduction de certaines formes liées intimement, comme je suis parvenu à le reconnaître, aux formes adjointes de M. Gauss, mais qu'il me semble indispensable de considérer d'une manière explicite. En représentant par
\[f(x_0, x_1, x_2, \ldots, x_n)=\sum_{0}^{n}{}_{j}\sum_{0}^{n}{}_{i}a_{i,j}x_ix_j,\]
sous la condition
\[a_{i,j}=a_{j,i},\]
une forme quelconque d'ordre \(n+1\) (c'est-à-dire à \(n+1\) indéterminées), je les définis de la manière suivante:
\[g(y_1, y_2, y_3, \ldots, y_n)=\sum_{1}^{n}{}_{j}\sum_{1}^{n}{}_{i}b_{i,j}y_iy_j,\]
en prenant
\[b_{i,j}=a_{0,0}a_{i,j}-a_{0,i}a_{0,j},\] \NFolio{HM50}{123}et voici le théorème auquel elles donnent lieu:

\emph{Si la substitution}
\[\EqKey{or-eq-130-1}\left\{\begin{array}{rl} x_0=&X_0+M_1X_1+M_2X_2+\ldots+M_nX_n, \\ x_1=&\phantom{X_0+{}}m_1X_1+m_2X_2+\ldots+m_nX_n, \\ x_2=&\phantom{X_0+{}}n_1X_1+n_2X_2+\ldots+n_nX_n, \\ \hdotsfor{2}, \\ x_n=&\phantom{X_0+{}}t_1X_1+t_2X_2+\ldots+t_nX_n \end{array}\right. \tag{1}\]
\emph{change \(f(x_0,\penalty300  x_1,\penalty300  \ldots,\penalty300  x_n)\) en \(F(X_0,\penalty300  X_1,\penalty300  \ldots,\penalty300  X_n)\), en nommant \(G(Y_1,\penalty300  Y_2,\penalty300  \ldots,\penalty300  Y_n)\) la forme d'ordre \(n\) déduite de \(F\), comme \(g\) l'est de \(f\), on aura}
\[g(y_1, y_2, \ldots, y_n)=G(Y_1, Y_2, \ldots, Y_n),\]
\emph{en posant}
\[\EqKey{or-eq-130-2}\left\{\begin{array}{rl} y_1=&m_1Y_1+m_2Y_2+\ldots+m_nY_n, \\ y_2=&n_1Y_1+n_2Y_2+\ldots+n_nY_n, \\ \hdotsfor{2}, \\ y_n=&t_1Y_1+t_2Y_2+\ldots+t_nY_n. \end{array}\right. \tag{2}\]

Pour abréger, je nommerai \(g\) la \emph{forme dérivée} de \(f\), et \Go{or-eq-130-2}{(2)} la substitution dérivée de \Go{or-eq-130-1}{(1)}. On trouve aisément que \(g\) est définie et positive, si \(f\) est elle-même définie et positive, que le déterminant de \(g\) est
\[D_0=a_{0,0}^{n-1}D,\]
\(D\) étant le déterminant de \(f\), et enfin que l'équivalence de \(f\) et \(F\) entraîne celle de \(g\) et \(G\), la seule condition pour cela étant que le déterminant relatif aux équations \Go{or-eq-130-2}{(2)} soit en valeur absolue l'unité.

De là se tire une conséquence importante; concevons que la substitution dérivée soit prise de telle sorte que \(G\) devienne une forme réduite de son ordre, les coefficients \(M_1\), \(M_2\), \(\ldots\), \(M_n\) resteront encore arbitraires; or, je dis qu'en posant
\[F(X_0, X_1, X_2, \ldots, X_n)=\sum_{0}^{n}{}_{i}\sum_{0}^{n}{}_{j}A_{i,j}X_iX_j,\]
on pourra les déterminer de manière à remplir la condition
\[A_{0,i}<\frac{1}{2}A_{0,0}\]
pour \(i=1,\penalty300  2,\penalty300  \ldots,\penalty300  n\). Cela résulte, en effet, de la valeur suivante:
\[A_{0,i}=M_ia_{0,0}+m_ia_{0,1}+n_ia_{0,2}+\ldots+t_ia_{0,n},\] \NFolio{HM50}{124}qu'il est facile d'obtenir, et on a d'ailleurs \(a_{0,0}=A_{0,0}\). Il est essentiel d'observer qu'au lieu de \(a_{0,0}\), qui se conserve en passant de \(f\) à \(F\), on aurait pu employer, dans ce qui précède, aussi bien l'un quelconque des coefficients \(a_{\mu,\mu}\) des carrés des variables. Soit donc, pour plus de clarté, \(g_\mu\) la forme dérivée composée avec ce coefficient; on pourra énoncer la proposition suivante:

\emph{Toute forme}
\[f=\Sigma\Sigma a_{i,j}x_ix_j\]
\emph{peut être transformée en une autre équivalente}
\[f'=\Sigma\Sigma a_{i,j}'x_ix_j,\]
\emph{telle qu'ayant, par exemple,}
\[a_{\mu,\mu}'=a_{\mu,\mu},\]
\emph{la dérivée \(g_\mu'\) soit une forme réduite de son ordre, et que la condition}
\[a_{\mu,i}'<\frac{1}{2}a_{\mu,\mu}'\]
\emph{soit remplie pour toutes les valeurs de \(i\) autres que \(i=\mu\).}

C'est là-dessus que se fonde l'algorithme de réduction des formes définies, quelle que soit la nature de leurs coefficients, entiers ou irrationnels, mais voici d'abord le but des opérations. Supposons que, précédemment, on ait choisi pour \(a_{\mu,\mu}\) le plus petit des coefficients \(a_{i,i}\); deux cas peuvent se présenter: ou bien \(a_{\mu,\mu}'=a_{\mu,\mu}\) restera encore la plus petite des quantités \(a_{i,i}'\) dans la transformée \(f'\), ou bien il s'offrira un autre coefficient \(a_{\mu',\mu'}'<a_{\mu,\mu}'\). Or, dans le premier cas, toutes les autres conditions étant d'ailleurs remplies, \(f'\) sera ce que je nomme \emph{une forme réduite}. Mais, si c'est le second qui se présente, on poursuivra les opérations en partant de \(f'\), comme tout à l'heure en partant de \(f\), et, en général, on déduira successivement les unes des autres une suite de transformées
\[f,\quad f',\quad f'',\quad \ldots,\quad f^{(k)},\]
toutes équivalentes et telles que
\[a_{\mu,\mu},\quad a_{\mu',\mu'}',\quad a_{\mu'',\mu''}'',\quad \ldots,\quad a_{\mu^{(k)},\mu^{(k)}}^{(k)},\]
désignant respectivement les plus petits des coefficients
\[a_{i,i},\quad a_{i,i}',\quad a_{i,i}'',\quad \ldots,\quad a_{i,i}^{(k)},\] \NFolio{HM50}{125}on ait
\[\begin{gathered} a_{\mu,\mu}>a_{\mu',\mu'}'>a_{\mu'',\mu''}''\ldots>a_{\mu^{(k)},\mu^{(k)}}^{(k)}, \\ a_{\mu,i}'<\frac{1}{2}a_{\mu,\mu}',\quad a_{\mu',i}''<\frac{1}{2}a_{\mu',\mu'}'',\quad \ldots,\quad a_{\mu^{(k-1)},i}^{(k)}<a_{\mu^{(k-1)},\mu^{(k-1)}}^{(k)}\Sic{14}, \end{gathered}\]
et que d'ailleurs les diverses dérivées
\[g_\mu,\quad g_{\mu'}',\quad g_{\mu''}'',\quad \ldots,\quad g_{\mu^{(k)}}^{(k)}\]
soient des formes réduites de leur ordre.

Or je dis qu'un tel système d'opérations ne peut se prolonger à l'infini, et qu'on obtiendra nécessairement une transformée
\[\mathfrak{F}=\Sigma\Sigma\mathfrak{A}_{i,j}x_ix_j\]
devant être considérée comme une forme réduite. En effet, partant d'une forme \emph{définie} \(f\), les quantités \(a_{\mu,\mu}\), \(a_{\mu',\mu'}'\) seront des valeurs de \(f\), en supposant aux indéterminées des valeurs entières, et l'on ne saurait former qu'un nombre limité de ces valeurs restant toujours inférieures à un certain maximum; donc on ne peut admettre l'hypothèse d'une infinité de quantités de cette sorte, continuellement décroissantes et, par conséquent, inégales.

Je vais maintenant faire voir que tous les coefficients \(\mathfrak{A}_{i,j}\), d'une forme définie réduite \(\mathfrak{F}\), ne peuvent excéder certaines limites, qui dépendent du déterminant et du nombre des indéterminées. Pour cela, il faut d'abord établir la condition suivante:
\[\mathfrak{A}_{0,0}\mathfrak{A}_{1,1}\mathfrak{A}_{2,2}\ldots\mathfrak{A}_{n,n}<\left(\frac{4}{3}\right)^{\frac{1}{2}n(n+1)}D,\]
qui est l'extension d'une relation obtenue dans la théorie des formes binaires.

Supposons qu'elle soit admise pour les formes réduites d'ordre \(n\), et désignons par exemple par \(\mathfrak{A}_{0,0}\) le plus petit des coefficients \(\mathfrak{A}_{i,i}\); la dérivée
\[\mathfrak{G}=\sum_{1}^{n}{}_{j}\sum_{1}^{n}{}_{i}\mathfrak{B}_{i,j}x_ix_j\]
étant une forme réduite de cet ordre, et son déterminant ayant pour valeur
\[D_0=\mathfrak{A}_{0,0}^{n-1}D,\] \NFolio{HM50}{126}on devra avoir
\[\EqKey{or-eq-137-3}\mathfrak{B}_{1,1}\mathfrak{B}_{2,2}\mathfrak{B}_{3,3}\ldots\mathfrak{B}_{n,n}<\left(\frac{4}{3}\right)^{\frac{1}{2}n(n-1)}\mathfrak{A}_{0,0}^{n-1}D. \tag{3}\]
Or la valeur générale
\[\EqKey{or-eq-137-4}\mathfrak{B}_{i,j}=\mathfrak{A}_{0,0}\mathfrak{A}_{i,j}-\mathfrak{A}_{0,i}\mathfrak{A}_{0,j} \tag{4}\]
donne, lorsque les deux indices sont égaux,
\[\mathfrak{B}_{i,i}=\mathfrak{A}_{0,0}\mathfrak{A}_{i,i}-\mathfrak{A}_{0,i}^2,\]
de sorte que les quantités positives \(\mathfrak{B}_{i,i}\) peuvent être considérées comme les déterminants, changés de signes, d'autant de formes binaires \((\mathfrak{A}_{0,0},\penalty300  \mathfrak{A}_{0,i},\penalty300  \mathfrak{A}_{i,i})\) toutes réduites, car on a à la fois
\[\mathfrak{A}_{0,0}<\mathfrak{A}_{i,i}\text{ et }\mathfrak{A}_{0,i}<\frac{1}{2}\mathfrak{A}_{0,0},\]
donc, on peut poser
\[\mathfrak{A}_{0,0}\mathfrak{A}_{i,i}<\frac{4}{3}\mathfrak{B}_{i,i};\]
de là on conclut, l'inégalité subsistant pour toutes les valeurs de \(i\),
\[\mathfrak{A}_{0,0}^n\mathfrak{A}_{1,1}\mathfrak{A}_{2,2}\ldots\mathfrak{A}_{n,n}<\left(\frac{4}{3}\right)^n\mathfrak{B}_{1,1}\mathfrak{B}_{2,2}\ldots\mathfrak{B}_{n,n},\]
et enfin d'après la relation \Go{or-eq-137-3}{(3)}
\[\mathfrak{A}_{0,0}\mathfrak{A}_{1,1}\mathfrak{A}_{2,2}\ldots\mathfrak{A}_{n,n}<\left(\frac{4}{3}\right)^{\frac{1}{2}n(n+1)}D.\]
Cette condition est par là démontrée dans toute sa généralité puisqu'elle a lieu pour les formes binaires.

Comme conséquence immédiate, on voit que les quantités \(\mathfrak{A}_{i,i}\), \(\mathfrak{A}_{0,i}\) sont nécessairement limitées, et il en est de même encore du déterminant \(D_0\) de la dérivée, qui a pour valeur \(\mathfrak{A}_{0,0}^{n-1}D\). Cela posé, admettons que les formes réduites d'ordre \(n\) aient tous leurs coefficients limités; je dis que la même chose aura lieu pour les formes d'ordre \(n+1\). En effet, toutes les quantités \(\mathfrak{B}_{i,j}\) devront se trouver finies; donc, d'après la relation \Go{or-eq-137-4}{(4)}, qui donne
\[\mathfrak{A}_{i,j}=\frac{\mathfrak{B}_{i,j}+\mathfrak{A}_{0,i}\mathfrak{A}_{0,j}}{\mathfrak{A}_{0,0}},\]
il en sera de même en général pour \(\mathfrak{A}_{i,j}\). Or, la proposition à laquelle je voulais arriver résulte immédiatement de là, puisqu'elle \NFolio{HM50}{127}a lieu pour les formes binaires, et, dans le cas des coefficients \emph{entiers}, elle donne ce théorème\Fn{La démonstration suppose essentiellement que \(\mathfrak{A}_{0,0}\) ne peut être nul, c'est-à-dire que la forme ne peut représenter zéro. Au reste, M. Hermite avait signalé ce cas d'exception dans une méthode de réduction analogue qui figure dans la Lettre précédente. E. P.}:

\emph{Les formes définies ou indéfinies, réduites pour un déterminant donné, sont en nombre fini.}

Maintenant, voici une remarque essentielle pour l'application des principes précédents au calcul de ces formes.

Soient toujours \(D\) le déterminant donné, et
\[\mathcal{F}=\Sigma\Sigma\mathfrak{A}_{i,j}x_ix_j\]
l'une quelconque des formes définies réduites pour ce déterminant; la relation
\[\mathfrak{A}_{0,0}\mathfrak{A}_{1,1}\mathfrak{A}_{2,2}\ldots\mathfrak{A}_{n,n}<\left(\frac{4}{3}\right)^{\frac{1}{2}n(n+1)}D\]
donne d'abord la limite
\[\mathfrak{A}_{0,0}<\left(\frac{4}{3}\right)^{\frac{1}{2}n}\sqrt[n+1]{D}\]
pour le plus petit des coefficients \(\mathfrak{A}_{i,i}\).

Soit encore
\[\mathfrak{G}=\Sigma\Sigma\mathfrak{B}_{i,j}x_ix_j\]
la dérivée réduite, composée avec \(\mathfrak{A}_{0,0}\) et dont le déterminant est
\[D_0=\mathfrak{A}_{0,0}^{n-1}D.\]
En désignant par \(\mathfrak{B}_{\mu,\mu}\) le plus petit des coefficients \(\mathfrak{B}_{i,i}\), on aura de même
\[\mathfrak{B}_{\mu,\mu}<\left(\frac{4}{3}\right)^{\frac{1}{2}(n-1)}\sqrt[n]{D_0}.\]
Mais, d'après ce que j'ai observé ci-dessus, \(\mathfrak{B}_{\mu,\mu}\) peut être considéré comme le déterminant changé de signe de la forme binaire réduite \((\mathfrak{A}_{0,0},\penalty300  \mathfrak{A}_{0,\mu},\penalty300  \mathfrak{A}_{\mu,\mu})\), donc on aura:

\NFolio{HM50}{128}1° Si \(\mathfrak{A}_{0,0}\) est pair,
\[\mathfrak{B}_{\mu,\mu}\geqq\mathfrak{A}_{0,0}^2-\left(\frac{1}{2}\mathfrak{A}_{0,0}\right)^2\text{ ou }\geqq\frac{3}{4}\mathfrak{A}_{0,0}^2;\]

2° Si \(\mathfrak{A}_{0,0}\) est impair,
\[\mathfrak{B}_{\mu,\mu}\geqq\mathfrak{A}_{0,0}^2-\left[\frac{1}{2}(\mathfrak{A}_{0,0}-1)\right]^2.\]
Or, en général, soient \(\mathfrak{F}\), \(\mathfrak{G}\), \(\mathfrak{N}\), \(\mathfrak{R}\), \(\ldots\) la suite des formes d'ordre \(n+1\), \(n\), \(n-1\), \(n-2\), \(\ldots\), qu'on obtient en prenant, pour \(\mathfrak{G}\), la dérivée réduite de \(\mathfrak{F}\), pour \(\mathfrak{N}\), la dérivée réduite de \(\mathfrak{G}\), pour \(\mathfrak{R}\), la dérivée réduite de \(\mathfrak{N}\), \(\ldots\). Nommons respectivement \(\mathfrak{A}\), \(\mathfrak{B}\), \(\mathfrak{C}\), \(\mathfrak{D}\), \(\ldots\) les plus petits coefficients des carrés des variables dans ces formes, et \(D\), \(D_0\), \(D_{01}\), \(D_{02}\), \(\ldots\) leurs divers déterminants. On aura d'abord
\[D_0=\mathfrak{A}^{n-1}D,\quad D_{01}=\mathfrak{B}^{n-2}D_0,\quad D_{02}=\mathfrak{C}^{n-3}D_{01},\quad \ldots,\]
puis on obtiendra la série des limites supérieures
\[\mathfrak{A}<\left(\frac{4}{3}\right)^{\frac{1}{2}n}\sqrt[n+1]{D},\quad \mathfrak{B}<\left(\frac{4}{3}\right)^{\frac{1}{2}(n-1)}\sqrt[n]{D_0},\quad \mathfrak{C}<\left(\frac{4}{3}\right)^{\frac{1}{2}(n-2)}\sqrt[n-1]{D_{01}},\quad \ldots,\]
et, suivant les deux cas, l'une ou l'autre des limites inférieures suivantes:
\[\mathfrak{B}\geqq\frac{3}{4}\mathfrak{A}^2,\quad \mathfrak{C}\geqq\frac{3}{4}\mathfrak{B}^2,\quad \mathfrak{D}\geqq\frac{3}{4}\mathfrak{C}^2,\quad \ldots,\]
ou
\[\mathfrak{B}\geqq\mathfrak{A}^2-\left[\frac{1}{2}(\mathfrak{A}-1)\right]^2,\quad \mathfrak{C}\geqq\mathfrak{B}^2-\left[\frac{1}{2}(\mathfrak{B}-1)\right]^2,\quad \mathfrak{D}\geqq\mathfrak{C}^2-\left[\frac{1}{2}(\mathfrak{C}-1)\right]^2,\quad \ldots.\]

L'exemple des formes de déterminant 1, que je vais traiter, montrera l'utilité de ces formules. Dans ce cas, on a en général
\[\mathfrak{A}<\left(\frac{4}{3}\right)^{\frac{1}{2}n},\]
ainsi depuis les formes binaires jusqu'aux formes quinaires inclusivement, \(\mathfrak{A}<2\), donc \(\mathfrak{A}=1\), et, depuis les formes à six indéterminées jusqu'à celles qui n'en comprennent pas plus de huit, \(\mathfrak{A}<3\), donc \(\mathfrak{A}=1\) ou \(\mathfrak{A}=2\). Or on va voir que cette seconde valeur doit être rejetée jusqu'à \(n=7\) inclusivement.

Considérons d'abord les formes à \emph{six} indéterminées; on trouve:

1° Pour \(\mathfrak{A}\) la limite supérieure
\[\left(\frac{4}{3}\right)^{\frac{5}{2}}=2,05\ldots,\quad\text{ donc }\mathfrak{A}=2;\]

\NFolio{HM50}{129}2° Pour \(\mathfrak{B}\) la limite supérieure
\[\left(\frac{4}{3}\right)^2\sqrt[5]{2^4}=3,09\ldots,\quad\text{ donc }\mathfrak{B}=3;\]

3° Pour \(\mathfrak{C}\) la limite supérieure
\[\left(\frac{4}{3}\right)^{\frac{3}{2}}\sqrt[4]{2^43^3}=7,01\ldots,\quad\text{ donc }\mathfrak{C}=7.\]

Il est inutile d'aller plus loin, puisque la valeur de \(\mathfrak{C}\) est en contradiction avec la limite
\[\mathfrak{C}\geqq\mathfrak{B}^2-\left[\frac{1}{2}(\mathfrak{B}-1)\right]^2;\]
il faut donc exclure déjà dans ce cas la valeur \(\mathfrak{A}=2\).

Passons aux formes à \emph{sept} indéterminées; il viendra:

1° Pour \(\mathfrak{A}\) la limite supérieure
\[\left(\frac{4}{3}\right)^3=2,36\Sic{15}\ldots,\quad\text{ donc }\mathfrak{A}=2;\]

2° Pour \(\mathfrak{B}\) la limite supérieure
\[\left(\frac{4}{3}\right)^{\frac{5}{2}}\sqrt[6]{2^5}=3,65\ldots,\quad\text{ donc }\mathfrak{B}=3;\]

3° Pour \(\mathfrak{C}\) la limite supérieure
\[\left(\frac{4}{3}\right)^2\sqrt[5]{2^53^4}=7,50\ldots,\quad\text{ donc }\mathfrak{C}=7\FnM{or1};\]\FnT{or1}{M. Stouff, en reprenant le calcul indiqué, trouve 8,56 au lieu de 7,50 et, par suite, \(\mathfrak{C}=8\), et il n'y a pas de contradiction avec la limite inférieure, qui est aussi égale à 8. Le théorème énoncé par M. Hermite resterait donc douteux pour les formes à \emph{sept} indéterminées; il est cependant exact, comme l'a vérifié M. Stouff en utilisant un résultat de MM. Korkine et Zolotareff. E. P.}
pour la même raison que précédemment, \(\mathfrak{A}=2\) doit encore être rejeté.

Donc, comme dans les cas précédents, il n'existe que la seule valeur \(\mathfrak{A}=1\)\Fn{M. Hermite arrivait encore au même résultat pour les formes à \emph{huit} indéterminées, mais il y avait une lacune dans sa discussion, et le résultat n'est pas exact. Aussi avons-nous supprimé cette partie du texte et, dans les lignes qui suivent, remplacé 8 par 7. E. P.}, et voici maintenant les conséquences qui s'en déduisent:

En premier lieu, pour toutes les formes définies de déterminant \NFolio{HM50}{130}1, dont le nombre des indéterminées ne surpasse pas 7, la dérivée réduite a encore l'unité pour déterminant. Soit donc
\[\mathfrak{F}=\Sigma\Sigma\mathfrak{A}_{i,j}x_ix_j\text{ et }\mathfrak{G}=\Sigma\Sigma\mathfrak{B}_{i,j}x_ix_j\]
une forme et sa dérivée réduites, toutes deux ayant l'unité pour déterminant. Admettons que, pour les formes \(\mathfrak{G}\), dont l'ordre est inférieur d'une unité, on ait
\[\mathfrak{B}_{i,i}=1\text{ et }\mathfrak{B}_{i,j}=0\]
lorsque \(i\) est différent de \(j\); les deux conditions
\[\mathfrak{A}_{0,0}=1,\quad \mathfrak{A}_{0,i}<\frac{1}{2}\mathfrak{A}_{0,0}\]
donneront d'abord
\[\mathfrak{A}_{0,i}=0,\]
et l'équation
\[\mathfrak{B}_{i,j}=\mathfrak{A}_{0,0}\mathfrak{A}_{i,j}-\mathfrak{A}_{0,i}\mathfrak{A}_{0,j}\]
conduira successivement, pour \(i=j\) et \(i\) différent de \(j\), aux deux valeurs
\[\mathfrak{A}_{i,i}=1,\quad \mathfrak{A}_{i,j}=0.\]

Or les formes définies binaires réduites offrant la seule classe \(x^2+y^2\) de déterminant 1, on en conclut que, pour les formes ternaires, quaternaires, etc., jusqu'à celle de sept indéterminées, il n'existera pareillement qu'une seule classe représentée successivement par une somme de 3, 4, \(\ldots\), 7 carrés.

Je n'essayerai pas, Monsieur, de vous développer encore d'autres applications particulières de ma méthode de réduction. Au reste, les formes réduites auxquelles on est ainsi conduit, pour un déterminant donné, n'offrent plus ce caractère, propre aux formes binaires, de ne pouvoir être équivalentes entre elles, à moins d'être identiques, aux signes près de certains coefficients; seulement, on peut démontrer que la limite du nombre des formes réduites équivalentes ne dépend que du nombre des indéterminées, et nullement de la valeur particulière du déterminant. Mais permettez-moi, Monsieur, de revenir un instant sur les circonstances remarquables \NFolio{HM50}{131}auxquelles donne lieu la réduction des formes dont les coefficients dépendent de racines d'équations algébriques à coefficients entiers. Peut-être parviendra-t-on à déduire de là un système complet de caractères pour chaque espèce de ce genre de quantités, analogue par exemple à ceux que donne la théorie des fractions continues pour les racines des équations du second degré. On ne peut du moins faire concourir trop d'éléments pour jeter quelque lumière sur cette variété infinie des irrationnelles algébriques, dont les symboles d'extraction de racines ne nous représentent que la plus faible partie. Ici, comme dans la théorie des transcendantes, il a été facile de trouver à une longue suite de notions analytiques de plus en plus complexes une origine commune, une définition unique et complète où n'entrent que les premiers éléments du calcul; mais quelle tâche immense, pour la théorie des nombres et le calcul intégral, de pénétrer dans la nature d'une telle multiplicité d'êtres de raison, en les classant en groupes irréductibles entre eux, de les constituer tous individuellement par des définitions caractéristiques et élémentaires!

L'exemple le plus simple auquel puisse s'appliquer ma méthode de réduction est celui des racines cubiques des nombres entiers. En désignant donc par \(\alpha\) la valeur réelle, et par \(\beta\) et \(\gamma\) les deux valeurs imaginaires de \(\sqrt[3]{A}\), on sera conduit, d'après le point de vue auquel je me suis placé, à réduire pour toutes les valeurs de la quantité \(\Delta\), croissantes depuis zéro jusqu'à l'infini, la forme ternaire
\[f=(x+\alpha y+\alpha^2z)^2+\Delta(x+\beta y+\beta^2z)(x+\gamma y+\gamma^2z),\]
dont le déterminant \(D=\frac{27}{4}\Delta^2A^2\). Soit, dans l'hypothèse d'une valeur donnée quelconque de \(\Delta\), que je représenterai par \(\Delta_0\), la substitution correspondante
\[\begin{aligned} x&=mX+nY+pZ, \\ y&=m'X+n'Y+p'Z, \\ z&=m''X+n''Y+p''Z, \end{aligned}\]
en posant, pour abréger,
\[\begin{array}{lll} M(\alpha)=m+\alpha m'+\alpha^2m'',&N(\alpha)=n+\alpha n'+\alpha^2n'',&P(\alpha)=p+\alpha p'+\alpha^2p\Sic{16}, \\ M(\beta)=m+\beta m'+\beta^2m'',&N(\beta)=n+\beta n'+\beta^2n'',&P(\beta)=p+\beta p'+\beta^2p'', \\ M(\gamma)=m+\gamma m'+\gamma^2m'',&N(\gamma)=n+\gamma n'+\gamma^2n''&P(\gamma)=p+\gamma p'+\gamma^2p'', \end{array}\] \NFolio{HM50}{132}\(f\) deviendra
\[\begin{aligned} F&=[XM(\alpha)+YN(\alpha)+ZP(\alpha)]^2 \\ &\quad+\Delta[XM(\beta)+YN(\beta)+ZP(\beta)][XM(\gamma)+YN(\gamma)+ZP(\gamma)]. \end{aligned}\]
Soit encore
\[\EqKey{or-eq-159-1}\left\{\begin{aligned} \mathfrak{M}&=M^2(\alpha)+\Delta M(\beta)M(\gamma), \\ \mathfrak{N}&=N^2(\alpha)+\Delta N(\beta)N(\gamma), \\ \mathfrak{P}&=P^2(\alpha)+\Delta P(\beta)P(\gamma); \end{aligned}\right. \tag{1}\]
on aura, d'après le caractère principal des formes définies réduites,
\[\mathfrak{M}\mathfrak{N}\mathfrak{P}<\left(\frac{4}{3}\right)^3D\text{ ou }<(4A\Delta)^2,\]
d'où, en supposant \(\mathfrak{M}<\mathfrak{N}<\mathfrak{P}\),
\[\EqKey{or-eq-159-2}\mathfrak{M}<(4A\Delta)^{\frac{2}{3}},\quad \mathfrak{M}^2\mathfrak{N}<(4A\Delta)^2,\quad \mathfrak{M}^2\mathfrak{P}<(4A\Delta)^2. \tag{2}\]
Or de là résultent plusieurs propriétés essentielles que je vais d'abord établir.

En premier lieu, le nombre entier
\[\Omega=M(\alpha)M(\beta)M(\gamma)\]
vérifie la condition
\[\Omega<\left(\frac{4}{3}\right)^{\frac{3}{2}}A;\]
car, d'après la première des équations \Go{or-eq-159-1}{(1)}, le produit des deux facteurs \(M(\alpha)\), \(\Delta M(\beta)M(\gamma)\) ne peut dépasser son maximum
\[\frac{2}{3}\mathfrak{M}\sqrt{\left(\frac{1}{3}\mathfrak{M}\right)},\]
d'où se tire la limite indiquée.

Secondement, les deux polynomes à coefficients entiers, savoir:
\[\Phi(\alpha)=N(\alpha)M(\beta)M(\gamma),\quad \Psi(\alpha)=P(\alpha)M(\beta)M(\gamma),\]
qui sont respectivement de la forme
\[\Phi(\alpha)=\varphi+\alpha\varphi'+\alpha^2\varphi'',\quad \Psi(\alpha)=\psi+\alpha\psi'+\alpha^2\psi'',\]
ont de même leurs coefficients limités. En effet, on a, d'après les relations \Go{or-eq-159-1}{(1)},
\[N(\alpha)<\sqrt{\mathfrak{N}},\quad \Delta M(\beta)M(\gamma)<\mathfrak{M},\] \NFolio{HM50}{133}donc
\[\Delta\Phi(\alpha)<\mathfrak{M}\sqrt{\mathfrak{N}},\]
et, par la seconde des équations \Go{or-eq-159-2}{(2)},
\[\Phi(\alpha)<4A,\]
et l'on aura de même
\[\Psi(\alpha)<4A.\]
Soit ensuite, puisque \(\beta\) et \(\gamma\) sont deux imaginaires conjuguées,
\[\Phi(\beta)=\rho e^{\theta\sqrt{-1}},\quad \Phi(\gamma)=\rho e^{-\theta\sqrt{-1}},\]
d'où
\[\rho^2=\Phi(\beta)\Phi(\gamma)=N(\beta)N(\gamma)M^2(\alpha)M(\beta)M(\gamma).\]
La seconde des équations \Go{or-eq-159-1}{(1)} donne d'abord
\[\Delta N(\beta)N(\gamma)<\mathfrak{N};\]
on tire ensuite de la première
\[M^2(\alpha)\Delta M(\beta)M(\gamma)<\frac{1}{4}\mathfrak{M}^2,\]
et l'on en conclut la limite
\[\rho<2A.\]
Ainsi on peut poser, en désignant par \(\varepsilon\) et \(\eta\) des quantités comprises entre \(+1\) et \(-1\),
\[\begin{aligned} \Phi(\alpha)&=\varphi+\alpha\varphi'+\alpha^2\varphi''=4A\varepsilon, \\ \Phi(\beta)&=\varphi+\beta\varphi'+\beta^2\varphi''=2A\eta e^{\theta\sqrt{-1}}, \\ \Phi(\gamma)&=\varphi+\gamma\varphi'+\gamma^2\varphi''=2A\eta e^{-\theta\sqrt{-1}}, \end{aligned}\]
d'où
\[\begin{aligned} 3\varphi&=4A(\varepsilon+\eta\cos\theta), \\ 3\varphi'&=4\sqrt[3]{A^2}\left[\varepsilon+\eta\cos\left(\theta+\frac{2}{3}\pi\right)\right], \\ 3\varphi''&=4\sqrt[3]{A}\left[\varepsilon+\eta\cos\left(\theta-\frac{2}{3}\pi\right)\right]; \end{aligned}\]
donc
\[\varphi<\frac{8}{3}A,\quad \varphi'<\frac{8}{3}\sqrt[3]{A^2},\quad \varphi''<\frac{8}{3}\sqrt[3]{A},\]
et l'on obtiendrait des limites semblables pour les coefficients du polynome \(\Psi\), lesquels donnent lieu d'ailleurs à la condition remarquable
\[\varphi'\psi''-\varphi''\psi'=\pm\Omega.\]

Cela posé, d'apèrs\Sic{17} tout ce qui vient d'être établi, nous représenterons la transformée déduite de la substitution effectuée dans \(f\), \NFolio{HM50}{134}non plus par \(F\), mais par \(\frac{F}{M^2(\alpha)}=\mathfrak{F}\), forme évidemment réduite en même temps que \(F\) et que j'écrirai ainsi
\[\begin{aligned} \mathfrak{F}&=\left[X+\frac{N(\alpha)}{M(\alpha)}Y+\frac{P(\alpha)}{M(\alpha)}Z\right]^2 \\ &\quad+\Delta\frac{M(\beta)M(\gamma)}{M^2(\alpha)}\left[X+\frac{N(\beta)}{M(\beta)}Y+\frac{P(\beta)}{M(\beta)}Z\right]\left[X+\frac{N(\gamma)}{M(\gamma)}Y+\frac{P(\gamma)}{M(\gamma)}Z\right], \end{aligned}\]
ou bien
\[\begin{aligned} \mathfrak{F}&=\left[X+\frac{\Phi(\alpha)}{\Omega}Y+\frac{\Psi(\alpha)}{\Omega}Z\right]^2 \\ &\quad+\frac{\Delta\Omega}{M^3(\alpha)}\left[X+\frac{\Phi(\beta)}{\Omega}Y+\frac{\Psi(\beta)}{\Omega}Z\right]\left[X+\frac{\Phi(\gamma)}{\Omega}Y+\frac{\Psi(\gamma)}{\Omega}Z\right]. \end{aligned}\]
Or, \(\Delta\) croissant d'une manière continue à partir de \(\Delta_0\), nommons \(\Delta_1\), \(\Delta_2\), \(\Delta_3\), \(\ldots\) la série des valeurs auxquelles viennent successivement correspondre des formes réduites distinctes \(\mathfrak{F}\), \(\mathfrak{F}_1\), \(\mathfrak{F}_2\), \(\mathfrak{F}_3\), \(\ldots\). Toutes ces formes seront comprises dans le même type que \(\mathfrak{F}\), mais on peut concevoir que l'une quelconque d'entre elles soit obtenue au moyen de la précédente, en y introduisant la valeur de \(\Delta\), à partir de laquelle elle cesse d'être une forme réduite, puis lui appliquant la méthode générale de réduction. En procédant ainsi, le calcul relatif à la série entière des valeurs de \(\Delta\), est ramené à un nombre limité d'opérations. En effet, le nombre entier désigné d'une manière générale par \(\Omega\), et les coefficients entiers des polynomes \(\Phi\) et \(\Psi\) ayant des limites finies, on arrivera nécessairement à deux valeurs de \(\Delta\), \(\Delta_i\) et \(\Delta_{i'}\), auxquelles correspondront deux formes, \(\mathfrak{F}_i\), \(\mathfrak{F}_{i'}\), qui représenteront absolument la même combinaison de ces quantités. Faisant donc croître \(\Delta\), dans \(\mathfrak{F}_{i'}\), à partir de la limite \(\Delta_{i'}\), on verra se reproduire, dans le même ordre, les divers termes \(\mathfrak{F}_{i+1}\), \(\mathfrak{F}_{i+2}\), \(\ldots\) de la suite obtenue pour le premier intervalle de \(\Delta_i\) à \(\Delta_{i'}\), et, jusqu'à la limite extrême des valeurs de \(\Delta\), l'ensemble des formes réduites sera cette série d'un nombre fini de formes, reproduite une infinité de fois.

En la considérant d'ailleurs dans l'ordre inverse, elle offrirait le résultat d'un système d'opérations où l'on aurait fait décroître la quantité \(\Delta\) d'une manière continue depuis \(\Delta_{i'}\) jusqu'à \(\Delta_i\); l'ensemble des formes correspondantes aux valeurs indéfiniment décroissantes de \(\Delta\) sera donc encore la même suite prolongée à l'infini dans un sens opposé.

\NFolio{HM50}{135}Si ce n'est pas trop présumer de votre indulgence et si j'avais réussi à vous intéresser un peu à ces recherches, je m'estimerais bien heureux de vous adresser encore ce qu'il pourra m'arriver de rencontrer dans la même voie. Après avoir prouvé que les propriétés précédentes sont caractéristiques pour les racines de toutes les équations du troisième degré à coefficients entiers, je me suis arrêté à quelques recherches sur l'équation \(M(\alpha)M(\beta)M(\gamma)=1\) dont je pense obtenir la solution complète. Mais je désirerais surtout pouvoir vous soumettre un Travail sur les équations modulaires, dans lequel j'ai établi une proposition énoncée dans les \emph{Œuvres posthumes de Galois}, imprimées dans le \emph{Journal de Mathématiques}, et qui consiste en ce que les équations modulaires du sixième, huitième et douzième degré peuvent être abaissées respectivement au cinquième, septième et onzième degré. Je me suis proposé en même temps de retrouver ces relations si singulières que vous avez le premier découvertes entre les racines \(M\), \(M'\), \(M''\), \(\ldots\) de l'équation \(F(k, M)=0\), mais je n'ai pu y réussir malgré tous mes efforts. Ces premières propriétés d'irrationnelles algébriques, non exprimables par radicaux, me paraissent du plus grand intérêt; comme les propriétés des racines des équations relatives à la division du cercle, elles serviront de point de départ pour pénétrer plus avant dans la théorie générale des équations. Ne publierez-vous donc pas un jour, Monsieur, les principes si cachés qui vous ont conduit à ces beaux théorèmes? Il me semble que ce serait encore une voie nouvelle que vous ouvririez aux recherches des géomètres, dans une des théories les plus vastes et les plus difficiles.

\NFolio{HM50}{136}\Head{\HeadMark{2-h165}{Troisième Lettre}Troisième Lettre.}
Je dois à l'obligeance de M. Borchardt d'avoir reçu votre dernière Lettre qui m'a été bien précieuse, en portant à ma connaissance l'écrit de M. Gauss sur les formes quadratiques ternaires. Permettez-moi de vous remercier aussi de toutes les autres indications que vous avez eu la bonté de me donner, mais dont mon ignorance de la langue allemande m'empêche malheureusement de profiter comme je le souhaiterais. C'est M. Borchardt lui-même qui a bien voulu me traduire l'article de M. Gauss, mais jusqu'ici je n'ai pu trouver personne pour me continuer le même service, et, à mon grand regret, je reste complètement étranger aux travaux de M. Kummer sur les nombres complexes, qui m'intéresseraient vivement.

Comme vous le savez, Monsieur, le but de mes premières recherches avait été d'examiner le nouveau mode d'approximation que vous avez donné en établissant l'impossibilité d'une fonction à trois périodes imaginaires. Ce n'est que longtemps après que j'ai vu comment cette question, et une infinité d'autres du même genre, dépendaient de la réduction des formes quadratiques. Mais, une fois arrivé à ce point de vue, les problèmes si vastes que j'avais cru me proposer m'ont semblé peu de chose à côté des grandes questions de la théorie des formes, considérée d'une manière générale. Dans cette immense étendue de recherches qui nous a été ouverte par M. Gauss, l'Algèbre et la Théorie des nombres me paraissent devoir se confondre dans un même ordre de notions analytiques, dont nos connaissances actuelles ne nous permettent pas encore de nous faire une juste idée. Peut-être, cependant, doit-on entrevoir qu'il appartiendra à cette partie de la science, constituée ainsi sur ses véritables bases, d'offrir le tableau de tous les éléments, en nombre fini ou illimité, dont dépendent les racines des équations algébriques, séparées en types irréductibles et classés suivant leurs rapports naturels.

Je ne sais si j'aurai réussi à faire un premier pas vers un but si éloigné, en donnant une méthode pour la réduction des formes binaires \NFolio{HM50}{137}de degré quelconque\Fn{\emph{Journal de Crelle}, t. 36, p. 357, et p. 84 de ce Volume.}. J'essayerai plus tard de poursuivre, sous ce point de vue, les conséquences des résultats que j'ai obtenus, mais, jusqu'à présent, j'ai été plutôt préoccupé de la recherche des principes propres à la réduction des formes les plus générales composées d'un nombre quelconque de variables, question capitale et qui peut-être sera bien au-dessus de mes forces. Voici néanmoins sur ce sujet un premier théorème destiné à présenter, dans le sens le plus étendu, la notion des formes adjointes de M. Gauss.

\emph{Soit}
\[\EqKey{or-eq-169-1}X=f(x_1, x_2, \ldots, x_n) \tag{1}\]
\emph{l'expression générale d'une fonction homogène du \(m^{\text{ième}}\) degré à \(n\) variables. Faisons}
\[\EqKey{or-eq-169-2}\frac{dX}{dx_1}=y_1,\quad \frac{dX}{dx_2}=y_2,\quad \ldots,\quad \frac{dX}{dx_n}=y_n; \tag{2}\]
\emph{par l'élimination de \(x_1\), \(x_2\), \(\ldots\), \(x_n\) on arrivera à une équation}
\[\pi(X, y_1, y_2, \ldots, y_n)=0. \tag{3}\]

Cela étant, les coefficients des diverses puissances de \(X\) seront ce que j'appellerai les \emph{formes des divers degrés adjointes à \(f(x_1,\penalty300  x_2,\penalty300  \ldots,\penalty300  x_n)\)}, et je les désignerai généralement, en supposant égal à l'unité le coefficient de la puissance la plus élevée de \(X\), par
\[g(y_1, y_2, \ldots, y_n).\]
Or on aura le théorème suivant, comme conséquence immédiate de la définition qu'on vient de proposer:

\emph{La fonction homogène}
\[f(x_1, x_2, \ldots, x_n)\]
\emph{devenant}
\[F(X_1, X_2, \ldots, X_n),\]
\emph{par la substitution}
\[\begin{array}{l} x_1=a_1X_1+a_2X_2+\ldots+a_nX_n, \\ x_2=b_1X_1+b_2X_2+\ldots+b_nX_n, \\ \hdotsfor{1}, \\ x_n=l_1X_1+l_2X_2+\ldots+l_nX_n, \end{array}\] \NFolio{HM50}{138}\emph{si l'on désigne par \(G\) la forme adjointe, composée avec les coefficients de \(F\), comme \(g\) est composée avec les coefficients de \(f\), on aura}
\[g(y_1, y_2, \ldots, y_n)=G(Y_1, Y_2, \ldots, Y_n),\]
\emph{en prenant}
\[\begin{array}{l} Y_1=a_1y_1+b_1y_2+\ldots+l_1y_n, \\ Y_2=a_2y_1+b_2y_2+\ldots+l_2y_n, \\ \hdotsfor{1}, \\ Y_n=a_ny_1+b_ny_2+\ldots+l_ny_n. \end{array}\]

Mais il importait surtout d'obtenir le résultat général de l'élimination des variables \(x_1\), \(x_2\), \(\ldots\), \(x_n\), entre les équations \Go{or-eq-169-1}{(1)} et \Go{or-eq-169-2}{(2)}. Voici comment on peut y parvenir:

Soit
\[\varphi=X^{m-1}f(x_1, x_2, \ldots, x_n)-\frac{(x_1y_1+x_2y_2+\ldots+x_ny_n)^m}{m^m}\]
une nouvelle fonction homogène du \(m^{\text{ième}}\) degré de \(x_1\), \(x_2\), \(\ldots\), \(x_n\); j'observe que, au moyen des équations proposées, les suivantes ont lieu, savoir:
\[\varphi=0\]
et
\[\frac{d\varphi}{dx_1}=0,\quad \frac{d\varphi}{dx_2}=0,\quad \ldots,\quad \frac{d\varphi}{dx_n}=0.\]
Elles se réduisent en effet à des identités, en mettant à la place de \(X\), d'une part, et de \(y_1\), \(y_2\), \(\ldots\), \(y_n\), de l'autre, leurs valeurs en \(x_1\), \(x_2\), \(\ldots\), \(x_n\), telles que les donnent les équations \Go{or-eq-169-1}{(1)} et \Go{or-eq-169-2}{(2)}. Donc la question est ramenée à l'élimination de \(x_1\), \(x_2\), \(\ldots\), \(x_n\) entre les équations homogènes
\[\frac{d\varphi}{dx_1}=0,\quad \frac{d\varphi}{dx_2}=0,\quad \ldots,\quad \frac{d\varphi}{dx_n}=0,\]
car l'équation \(\varphi=0\) rentre dans celles-là, et on peut l'omettre.

Ainsi, représentant la forme \(f\) par la somme des valeurs du produit
\[x_1^{i_1}x_2^{i_2}\ldots x_n^{i_n}A_{i_1,i_2,\ldots,i_n},\]
lorsqu'on attribue aux quantités \(i\) tous les systèmes de valeurs entières et positives qui vérifient la condition
\[i_1+i_2+\ldots+i_n=m,\] \NFolio{HM50}{139}et désignant par
\[\mathfrak{F}=0\]
la relation entre les coefficients \(A\) qui résulte de l'élimination de \(x_1\), \(x_2\), \(\ldots\), \(x_n\) entre les équations
\[\frac{df}{dx_1}=0,\quad \frac{df}{dx_2}=0,\quad \ldots,\quad \frac{df}{dx_n}=0,\]
on aura le théorème suivant:

\emph{L'équation}
\[\Pi(X, y_1, y_2, \ldots, y_n)=0\]
\emph{s'obtiendra en remplaçant \(A_{i_1,i_2,\ldots,i_n}\), dans}
\[\mathfrak{F}=0,\]
\emph{par}
\[X^{m-1}A_{i_1,i_2,\ldots,i_n}-(i_1, i_2, \ldots, i_n)\frac{y_1^{i_1}y_2^{i_2}\ldots y_n^{i_n}}{m^m},\]
\emph{\((i_1,\penalty300  i_2,\penalty300  \ldots,\penalty300  i_n)\) étant le coefficient numérique de \(y_1^{i_1}y_2^{i_2}\ldots y_n^{i_n}\) dans le développement de la puissance polynomiale}
\[(y_1+y_2+\ldots+y_n)^m.\]

On observera seulement qu'il y aura lieu de supprimer comme facteur étranger une certaine puissance de \(X\), ce qui n'altère en rien la forme analytique du résultat que je viens d'obtenir.

L'application aux formes quadratiques est bien simple. La forme proposée étant
\[f=\sum_{1}^{n}{}_{i}\sum_{1}^{n}{}_{j}a_{i,j}x_ix_j,\]
sous la condition ordinaire
\[a_{i,j}=a_{j,i},\]
la forme adjointe \(g\) sera
\[g=\sum_{1}^{n}{}_{i}\sum_{1}^{n}{}_{j}\frac{dD}{da_{i,j}}y_iy_j,\]
\(D\) étant le déterminant de la forme \(f\).

Je prendrai encore comme exemple les formes cubiques binaires
\[f=ax^3+3bx^2y+3cxy^2+ey^3.\] \NFolio{HM50}{140}Dans ce cas, l'expression désignée par \(\mathfrak{F}\) coïncide avec le déterminant unique de la forme, tel que je l'ai obtenu dans la théorie de la réduction, et le coefficient du second terme de l'équation en \(X\) donne la forme adjointe
\[\begin{aligned} &\frac{1}{\mathfrak{F}}\left(\frac{d\mathfrak{F}}{da}x^3+\frac{d\mathfrak{F}}{db}x^2y+\frac{d\mathfrak{F}}{dc}xy^2+\frac{d\mathfrak{F}}{de}y^3\right) \\ &\quad=\frac{1}{\mathfrak{F}}\Sic{18}[(ae^2-3bce+2c^3)x^3-3(ace-2b^2e+bc^2)x^2y \\ &\quad\quad+3(2ac^2-abe-b^2c)xy^2-(3abc-a^2e-2b^3)y^3]. \end{aligned}\]

En étudiant cette forme que je trouve dans un des Mémoires de M. Eisenstein, j'ai reconnu qu'elle se déduisait de \(f\), en y remplaçant les variables par les deux expressions linéaires
\[\frac{d\Phi}{dx},\quad \frac{d\Phi}{dy},\]
\(\Phi\) étant l'expression quadratique
\[(ac-b^2)y^2-(ae-bc)xy+(be-c^2)x^2,\]
considérée encore par M. Eisenstein, et par moi-même dans la Note du \emph{Journal de Crelle}, sous la forme
\[(\alpha-\beta)^2(y-\gamma x)^2+(\beta-\gamma)^2(y-\alpha x)^2+(\gamma-\alpha)^2(y-\beta x)^2,\]
\(\alpha\), \(\beta\), \(\gamma\) étant les racines de l'équation
\[ax^3+3bx^2+3cx+e=0.\]

Maintenant, Monsieur, je reviens à la théorie des formes quadratiques, pour essayer de vous compléter quelques points de la dernière Lettre que j'ai eu l'honneur de vous écrire. Et d'abord, j'ai dû reconnaître que ce qu'on devait se proposer avant tout, dans la théorie de la réduction, était de découvrir les valeurs entières des indéterminées pour lesquelles une forme définie donnée était \emph{la plus petite possible}. De là, en effet, se tireraient les conséquences suivantes:

1° En cherchant la série des \emph{minima} de la forme binaire
\[(y-ax)^2+\frac{x^2}{\Delta},\] \NFolio{HM50}{141}pour toutes les valeurs positives de la quantité \(\Delta\) croissant d'une manière continue de zéro à l'infini, \emph{les diverses fractions \(\frac{y}{x}\) représenteraient l'ensemble des réduites de la fraction continue équivalente à \(a\).}

2° En cherchant de même la série des \emph{minima} de la forme ternaire
\[A(z-ax)^2+B(y-bx)^2+\frac{x^2}{\Delta},\]
où \(A\) et \(B\) sont deux quantités positives quelconques, \(a\) et \(b\) deux quantités réelles, \emph{toutes les fractions \(\frac{z}{x}\), \(\frac{y}{x}\) auraient ce caractère essentiel qu'en choisissant un dénominateur \(x_0\) moindre que \(x\), deux autres fractions, \(\frac{z_0}{x_0}\), \(\frac{y_0}{x_0}\), donneraient nécessairement}
\[A(z_0-ax_0)^2+B(y_0-bx_0)^2>A(z-ax)^2+B(y-bx)^2.\]
Car, si cette inégalité n'avait pas lieu, l'expression
\[A(z_0-ax_0)^2+B(y_0-bx_0)^2+\frac{x_0^2}{\Delta}\]
serait moindre que
\[A(z-ax)^2+B(y-bx)^2+\frac{x^2}{\Delta};\]
donc cette dernière ne serait pas, comme on l'a supposé, un \emph{minimum.}

Cela étant, si l'on observe qu'on peut toujours faire
\[A(z-ax)^2+B(y-bx)^2+\frac{x^2}{\Delta}<\sqrt[3]{\frac{2AB}{\Delta}},\]
et \emph{a fortiori}
\[A(z-ax)^2+B(y-bx)^2<\sqrt[3]{\frac{2AB}{\Delta}},\]
on voit que, en faisant croître continuellement \(\Delta\), la série des fractions \(\frac{z}{x}\), \(\frac{y}{x}\) converge indéfiniment vers les limites \(a\) et \(b\), et que, pour chaque approximation, la somme des carrés des erreurs \(z-ax\), \(y-bx\), multipliés par les constantes \(A\) et \(B\), est un \emph{minimum}, c'est-à-dire que cette somme augmente, si le dénominateur commun \(x\) diminue.

\NFolio{HM50}{142}Ce qui précède indique suffisamment une infinité d'autres conséquences analogues, qui toutes viennent dépendre de la recherche difficile d'une limite précise du \emph{minimum} d'une forme définie quelconque. Là-dessus je ne puis former qu'une conjecture. Mes premières recherches, dans le cas d'une forme à \(n\) variables de déterminant \(D\), m'avaient donné la limite
\[\left(\frac{4}{3}\right)^{\frac{1}{2}(n-1)}\sqrt[n]{D};\]
je suis porté à présumer, mais sans pouvoir le démontrer, que le coefficient numérique \(\left(\frac{4}{3}\right)^{\frac{1}{2}(n-1)}\) doit être remplacé par \(\frac{2}{\sqrt[n]{(n+1)}}\).

Comme application des mêmes principes, je considérerai encore la question suivante:

\emph{Étant donnée une expression imaginaire \(a+b\sqrt{-1}\): déterminer les entiers complexes}
\[x+y\sqrt{-1},\quad t+u\sqrt{-1},\]
\emph{pour lesquels la norme de}
\[(x+y\sqrt{-1})(a+b\sqrt{-1})-(t+u\sqrt{-1})\]
\emph{soit la plus petite possible, sous la condition que \(x^2+y^2\) soit au-dessous d'une certaine limite.}

On cherchera les minima successifs de la forme à \emph{quatre} variables
\[f=(ax-by-t)^2+(ay+bx-u)^2+\frac{x^2+y^2}{\Delta},\]
pour toutes les valeurs de \(\Delta\); les diverses fractions complexes
\[\frac{t+u\sqrt{-1}}{x+y\sqrt{-1}},\]
auxquelles on parviendra ainsi, jouiront de cette propriété caractéristique \emph{que le module de la différence}
\[a+b\sqrt{-1}-\frac{t+u\sqrt{-1}}{x+y\sqrt{-1}}\] \NFolio{HM50}{143}\emph{croîtra nécessairement en prenant toute autre fraction dont le dénominateur aurait un module moindre.}

Mais une autre propriété de ces fractions les rapprochera encore davantage des réduites de la théorie des fractions continues.

Soient
\[\frac{t+u\sqrt{-1}}{x+y\sqrt{-1}},\quad \frac{t_0+u_0\sqrt{-1}}{x_0+y_0\sqrt{-1}},\]
deux fractions différentes qui correspondent à deux \emph{minima} consécutifs de la forme \(f\), de sorte que les deux valeurs de \(\Delta\) qui ont donné lieu à ces deux fractions soient \emph{infiniment peu} différentes l'une de l'autre. Alors, en observant que le déterminant de \(f\) est en général \(\frac{1}{\Delta^2}\), le premier minimum donnera, en admettant la conjecture ci-dessus,
\[(ax-by-t)^2+(ay+bx-u)^2+\frac{x^2+y^2}{\Delta}<\frac{2}{\sqrt[4]{5}}\frac{1}{\sqrt{\Delta}},\]
et le second
\[(ax_0-by_0-t_0)^2+(ay_0+bx_0-u_0)^2+\frac{x_0^2+y_0^2}{\Delta+\omega}<\frac{2}{\sqrt[4]{5}}\frac{1}{\sqrt{\Delta+\omega}},\]
\(\omega\) désignant une quantité aussi petite qu'on voudra. Cela posé, multiplions ces deux inégalités, membre à membre; on trouvera, en employant une formule bien connue\Fn{La formule d'Euler, qui donne sous la forme d'une somme de quatre carrés le produit de deux sommes de quatre carrés, suit immédiatement de ce que le produit des deux déterminants \((ad-bc)\), \((a'd'-b'c')\) est le déterminant du système \[\begin{bmatrix} aa'+bc',&ab'+bd' \\ ca'+dc',&cb'+dd' \end{bmatrix}.\] En effet, il suffit de supposer \[\begin{array}{llll} a=p+q\sqrt{-1},&b=r+s\sqrt{-1},&c=-r+s\sqrt{-1},&d=p-q\sqrt{-1}, \\ a'=p'+q'\sqrt{-1},&b'=r'+s'\sqrt{-1},&c'=-r'+s'\sqrt{-1},&d'=p'-q'\sqrt{-1} \end{array}\] pour obtenir \[\begin{aligned} &(p^2+q^2+r^2+s^2)(p'^2+q'^2+r'^2+s'^2) \\ &\quad=(pp'-qq'-rr'-ss')^2+(pq'+qp'+rs'-sr')^2 \\ &\quad\quad+(pr'-qs'+rp'+sq')^2+(ps'+qr'+p's-q'r)^2. \end{aligned}\] Celle de Lagrange vient en mettant \(q\sqrt{A}\), \(r\sqrt{B}\), \(s\sqrt{AB}\), \(\ldots\) au lieu de \(q\), \(r\), \(s\), \(\ldots\).},
\[\begin{aligned} &\left\{(ax-by-t)(ax_0-by_0-t_0)+(ay+bx-u)(ay_0+bx_0-u_0)+\frac{xx_0+yy_0}{\sqrt{\Delta(\Delta+\omega)}}\right\}^2 \\ +&\left\{-(ax-by-t)(ay_0+bx_0-u_0)+(ax_0-by_0-t_0)(ay+bx-u)+\frac{yx_0-y_0x}{\sqrt{\Delta(\Delta+\omega)}}\right\}^2 \\ +&\left\{\frac{(\sqrt{\Delta+\omega}-\sqrt{\Delta})[a(yy_0-xx_0)+b(x_0y+xy_0)+t_0x-u_0y]+\sqrt{\Delta}(uy_0-u_0y+t_0x-x_0t)}{\sqrt{\Delta(\Delta+\omega)}}\right\}^2 \\ +&\left\{\frac{(\sqrt{\Delta+\omega}-\sqrt{\Delta})[a(yx_0+xy_0)+b(xx_0-yy_0)-t_0y-u_0x]+\sqrt{\Delta}(ty_0-t_0y+ux_0-u_0x)}{\sqrt{\Delta(\Delta+\omega)}}\right\}^2 \\ &\quad<\frac{4}{\sqrt{5}}\frac{1}{\sqrt{\Delta(\Delta+\omega)}}; \end{aligned}\]
d'où, en négligeant les deux premiers carrés et introduisant la \NFolio{HM50}{144}condition que \(\omega\) est infiniment petit,
\[(uy_0-u_0y+t_0x-x_0t)^2+(ty_0-t_0y+ux_0-u_0x)^2<\frac{4}{\sqrt{5}},\]
et, par conséquent,
\[(uy_0-u_0y+t_0x-x_0t)^2+(ty_0-t_0y+ux_0-u_0x)^2=1.\]
Ainsi, la norme du numérateur de la différence de deux fractions complexes consécutives est l'\emph{unité;} on eût obtenu l'\emph{unité} ou le nombre \emph{deux}, en employant dans l'expression du minimum de \(f\) le facteur \(\left(\frac{4}{3}\right)^{\frac{3}{2}}\) au lieu du coefficient hypothétique \(\frac{2}{\sqrt[4]{5}}\)\Fn{M. Hermite a repris cette question dans un Mémoire ultérieur en se servant des formes quadratiques binaires à indéterminées conjuguées, et démontré rigoureusement que la norme est bien égale à \emph{un}. \NPar On doit remarquer que la limite hypothétique \(\frac{2}{\sqrt[n]{n+1}}\sqrt[n]{D}\) admise par M. Hermite est trop faible. Pour \(n=4\), elle ne donne déjà plus la limite supréieure\Sic{19} du minimum. En effet, cette limite est alors, d'après MM. Korkine et Zolotareff, \(\sqrt{2}\sqrt[4]{D}\), et c'est là une limite précise que l'on ne peut abaisser. Comme \(\sqrt{2}\) surpasse \(\frac{2}{\sqrt[4]{5}}\), la limite hypothétique est trop faible. Si l'on reprend le calcul ci-dessus, en remplaçant \(\frac{2}{\sqrt[4]{5}}\) par \(\sqrt{2}\), on retrouve d'ailleurs le résultat de M. Hermite, qui se trouve alors aussi complètement établi par cette voie. E. P.}.

La méthode précédente s'applique encore aux nombres complexes \(x+y\sqrt{-n}\), dont la théorie est plus difficile et sur laquelle \NFolio{HM50}{145}je me propose de revenir. Mais ce n'est qu'au moyen de la réduction de formes de degrés plus élevés qu'on pourra résoudre les questions analogues à la précédente, dans lesquelles entreraient les nombres complexes \emph{réels} \(x+y\sqrt{n}\) et ceux qui dépendent d'irrationnelles numériques plus compliquées que les radicaux carrés.

Voici maintenant une autre série de questions importantes dont la solution dépend encore de la recherche du minimum d'une forme quadratique et qu'on peut comprendre dans cet énoncé général:

\emph{Trouver, en nombres entiers, le minimum du produit d'un certain nombre de fonctions linéaires et homogènes, à coefficients réels ou imaginaires.}

Nommons
\[f_1,\quad f_2,\quad \ldots,\quad f_n\]
les fonctions linéaires à coefficients réels,
\[g_1,\quad g_2,\quad \ldots,\quad g_{n'};\quad h_1,\quad h_2,\quad \ldots,\quad h_{n'}\]
les fonctions à coefficients imaginaires, \(g_i\) et \(h_i\) étant des fonctions conjuguées. Si l'on suppose que leur produit prenne la plus petite valeur possible en attribuant aux indéterminées les valeurs entières \(x=x_0\), \(y=y_0\), \(\ldots\), et qu'on désigne alors par
\[f_1^0,\quad f_2^0,\quad \ldots,\quad f_n^0\]
ce que deviennent les facteurs linéaires réels, et de même par
\[g_1^0,\quad h_1^0;\quad g_2^0,\quad h_2^0;\quad \ldots,\quad g_{n'}^0,\quad h_{n'}^0,\]
les diverses couples de facteurs conjugués, \emph{je dis que la forme quadratique}
\[\left(\frac{f_1}{f_1^0}\right)^2+\left(\frac{f_2}{f_2^0}\right)^2+\ldots+\left(\frac{f_n}{f_n^0}\right)^2+2\frac{g_1h_1}{g_1^0h_1^0}+2\frac{g_2h_2}{g_2^0h_2^0}+\ldots+2\frac{g_{n'}h_{n'}}{g_{n'}^0h_{n'}^0}\]
\emph{sera elle-même la plus petite possible pour \(x=x_0\), \(y=y_0\), \(\ldots\).}

Supposons, en effet, qu'on puisse avoir
\[\left(\frac{f_1}{f_1^0}\right)^2+\left(\frac{f_2}{f_2^0}\right)^2+\ldots+\left(\frac{f_n}{f_n^0}\right)^2+2\frac{g_1h_1}{g_1^0h_1^0}+2\frac{g_2h_2}{g_2^0h_2^0}+\ldots+2\frac{g_{n'}h_{n'}}{g_{n'}^0h_{n'}^0}=M,\] \NFolio{HM50}{146}\(M\) étant moindre que \(n+2n'\); comme le produit des facteurs
\[\EqKey{or-eq-194-a}\left(\frac{f_1}{f_1^0}\right)^2\left(\frac{f_2}{f_2^0}\right)^2\ldots\left(\frac{f_n}{f_n^0}\right)^2\left(\frac{g_1h_1}{g_1^0h_1^0}\right)^2\left(\frac{g_2h_2}{g_2^0h_2^0}\right)^2\ldots\left(\frac{g_{n'}h_{n'}}{g_{n'}^0h_{n'}^0}\right)^2 \tag{a}\]
sera toujours inférieur à son \emph{maximum}
\[\left(\frac{M}{n+2n'}\right)^{n+2n'},\]
la supposition de \(M<n+2n'\) conduirait à
\[f_1f_2\ldots f_n.g_1h_1.g_2h_2\ldots g_{n'}h_{n'}<f_1^0f_2^0\ldots f_n^0.g_1^0h_1^0.g_2^0h_2^0\ldots g_{n'}^0h_{n'}^0,\]
et, par suite, le produit des facteurs linéaires ne serait pas, contre l'hypothèse, le plus petit possible pour \(x=x_0\), \(y=y_0\), \(\ldots\). J'ajoute qu'en faisant \(M=n+2n'\) le produit \Go{or-eq-194-a}{(\(a\))} ne pourra atteindre son maximum ou l'unité qu'autant qu'on aura
\[\begin{array}{llll} \left(\frac{f_1}{f_1^0}\right)^2=1,&\left(\frac{f_2}{f_2^0}\right)^2=1,&\ldots,&\left(\frac{f_n}{f_n^0}\right)^2=1, \\[7pt] \frac{g_1h_1}{g_1^0h_1^0}=1,&\frac{g_2h_2}{g_2^0h_2^0}=1,&\ldots,&\frac{g_{n'}h_{n'}}{g_{n'}^0h_{n'}^0}=1. \end{array}\]

Nous voici donc encore conduit, comme vous le voyez, Monsieur, à cette recherche singulière \emph{de tous les minima, d'une forme quadratique, correspondant aux divers systèmes de valeurs de plusieurs paramètres qu'il faudra supposer passer par tous les états possibles de grandeur.} Telle est du moins la voie qui nous est ouverte, par l'analyse précédente, pour la solution de nombreuses questions, parmi lesquelles je choisirai celle-ci:

\emph{\(\varphi(\alpha)\) désignant un nombre entier complexe, composé avec une racine \(\alpha\) de l'équation \(F(x)=0\) à coefficients entiers, celui du premier terme étant l'unité, trouver toutes les solutions de l'équation}
\[\text{Norme }\varphi(\alpha)=1.\]

Soit \(M\) un \emph{minimum} d'une quelconque des formes définies
\[\begin{aligned} \Phi&=\left[\frac{\varphi(\alpha_1)}{A_1}\right]^2+\left[\frac{\varphi(\alpha_2)}{A_2}\right]^2+\ldots+\left[\frac{\varphi(\alpha_n)}{A_n}\right]^2 \\ &\quad+2\frac{\varphi(\beta_1)\varphi(\gamma_1)}{K_1^2}+2\frac{\varphi(\beta_2)\varphi(\gamma_2)}{K_2^2}+\ldots+2\frac{\varphi(\beta_{n'})\varphi(\gamma_{n'})}{K_{n'}^2}, \end{aligned}\] \NFolio{HM50}{147}dans lesquelles \(\alpha_1\), \(\alpha_2\), \(\ldots\), \(\alpha_n\) désignent les racines réelles, et \(\beta_1\), \(\gamma_1\); \(\beta_2\), \(\gamma_2\); \(\ldots\); \(\beta_{n'}\), \(\gamma_{n'}\) les couples des racines imaginaires de l'équation \(F(x)=0\). En faisant, pour abréger, \(n+2n'=m\), on déduira de la limite
\[M<\left(\frac{4}{3}\right)^{\frac{1}{2}(m-1)}\sqrt[m]{D},\]
où \(D\) est le déterminant de \(\Phi\), la relation suivante:
\[\text{Norme }\varphi^2(\alpha)<\left(\frac{4}{3}\right)^{\frac{1}{2}m(m-1)}\frac{\Delta}{m^m},\]
dans laquelle \(\Delta\) représente la valeur absolue de l'expression
\[F'(\alpha_1)F'(\alpha_2)\ldots F'(\beta_{n'})F'(\gamma_{n'}),\]
et où n'entrent plus les valeurs de \(A_1\), \(A_2\), \(\ldots\), \(K_1\), \(K_2\), \(\ldots\).

Donc, quelles que soient les quantités \(A_1\), \(A_2\), \(\ldots\), \(K_{n'}\), le minimum de \(\Phi\) conduit à une valeur toujours limitée pour la norme de \(\varphi(\alpha)\); mais ce qui a été établi précédemment fait voir, de plus, qu'en faisant passer \(A_1\), \(A_2\), \(\ldots\), \(K_1\), \(K_2\), \(\ldots\) par tous les états possibles de grandeur, on obtiendra nécessairement toutes les \emph{unités complexes}, toutes les solutions de l'équation
\[\text{Norme }\varphi(\alpha)=1.\]

Considérons une solution particulière telle que \(N\varphi_0(\alpha)=1\), elle sera donnée, par le minimum de \(\varphi\Sic{20}\), dans l'hypothèse suivante:
\[\begin{aligned} \Phi&=\left[\frac{\varphi(\alpha_1)}{\varphi_0(\alpha_1)}\right]^2+\left[\frac{\varphi(\alpha_2)}{\varphi_0(\alpha_2)}\right]^2+\ldots+\left[\frac{\varphi(\alpha_n)}{\varphi_0(\alpha_n)}\right]^2 \\ &\quad+2\frac{\varphi(\beta_1)\varphi(\gamma_1)}{\varphi_0(\beta_1)\varphi_0(\gamma_1)}+\ldots+2\frac{\varphi(\beta_{n'})\varphi(\gamma_{n'})}{\varphi_0(\beta_{n'})\varphi_0(\gamma_{n'})}. \end{aligned}\]
Mais ne pourrait-il pas exister deux ou plusieurs autres représentations distinctes du même \emph{minimum} et conduisant, par suite, à de nouvelles solutions?

Observons, à cet effet, qu'on a les conditions
\[\begin{gathered} \left[\frac{\varphi(\alpha_1)}{\varphi_0(\alpha_1)}\right]^2=1,\quad \left[\frac{\varphi(\alpha_2)}{\varphi_0(\alpha_2)}\right]^2=1,\quad \ldots,\quad \left[\frac{\varphi(\alpha_n)}{\varphi_0(\alpha_n)}\right]^2=1, \\ \frac{\varphi(\beta_1)\varphi(\gamma_1)}{\varphi_0(\beta_1)\varphi_0(\gamma_1)}=1,\quad \ldots,\quad \frac{\varphi(\beta_{n'})\varphi(\gamma_{n'})}{\varphi_0(\beta_{n'})\varphi_0(\gamma_{n'})}=1, \end{gathered}\]
déjà établies précédemment, de sorte qu'en supposant l'équation \NFolio{HM50}{148}\(F(x)=0\) irréductible, si l'on prend \(\varphi(\alpha_1)=\varphi_0(\alpha_1)\), la même équation aura lieu pour toute autre racine réelle ou imaginaire, et il en serait de même en partant de la condition \(\varphi(\alpha_1)=-\varphi_0(\alpha_1)\). Or, le premier cas conduit nécessairement à \(x=x_0\), \(y=y_0\), \(\ldots\), et le second à \(x=-x_0\), \(y=-y_0\), \(\ldots\).

Mais, si toutes les racines étaient imaginaires, la démonstration serait en défaut; dans ce cas, on est conduit à détacher de l'ensemble général des solutions un certain nombre d'entre elles qui offrent ce caractère singulier de donner lieu \emph{à des entiers complexes dont le module analytique est l'unité.} Ainsi du minimum de la forme
\[\Phi=\frac{\varphi(\beta_1)\varphi(\gamma_1)}{\varphi_0(\beta_1)\varphi_0(\gamma_1)}+\frac{\varphi(\beta_2)\varphi(\gamma_2)}{\varphi_0(\beta_2)\varphi_0(\gamma_2)}+\ldots+\frac{\varphi(\beta_{n'})\varphi(\gamma_{n'})}{\varphi_0(\beta_{n'})\varphi_0(\gamma_{n'})}\]
on déduira non seulement
\[\varphi(\beta_1)=\varphi_0(\beta_1),\quad \varphi(\gamma_1)=\varphi_0(\gamma_1),\quad \ldots,\quad \varphi(\beta_{n'})=\varphi_0(\beta_{n'}),\quad \varphi(\gamma_{n'})=\varphi_0(\gamma_{n'}),\]
mais encore
\[\begin{gathered} \varphi(\beta_1)=\varphi_0(\beta_1)\psi(\beta_1),\quad \varphi(\gamma_1)=\varphi_0(\gamma_1)\psi(\gamma_1),\quad \ldots, \\ \varphi(\beta_{n'})=\varphi_0(\beta_n\Sic{21})\psi(\beta_{n'}),\quad \varphi(\gamma_{n'})=\varphi_0(\gamma_{n'})\psi(\gamma_{n'}), \end{gathered}\]
les nombres entiers complexes \(\psi\) satisfaisant aux conditions suivantes:
\[\psi(\beta_1)\psi(\gamma_1)=1,\quad \psi(\beta_2)\psi(\gamma_2)=1,\quad \ldots,\quad \psi(\beta_{n'})\psi(\gamma_n\Sic{22})=1,\]
et l'on pourra en faire abstraction puisqu'ils peuvent être déterminés d'avance. J'ai trouvé, du moins, \emph{qu'ils ne pouvaient être que de cette forme, savoir:}
\[\psi=e^{\frac{2k\pi}{l}\sqrt{-1}},\]
\emph{\(k\) et \(l\) étant entiers.} Le dénominateur \(l\) est sans doute égal au nombre \(2n'+1\), mais je n'ai pu encore suffisamment approfondir toutes ces circonstances qui me paraissent bien singulières.

Quoi qu'il en soit, les considérations qui précèdent établissent qu'on n'aura jamais à rechercher qu'une seule représentation, en nombres entiers, de chacun des minima distincts, donnant lieu à une unité complexe, qu'offrira la forme \(\Phi\), lorsque les quantités
\[A_1,\quad A_2,\quad \ldots,\quad A_n,\quad K_1,\quad K_2,\quad \ldots,\quad K_{n'}\] \NFolio{HM50}{149}passeront par tous les états possibles de grandeur. Mais, une fois amenés à cette nouvelle recherche, il faut recourir à la théorie de la \emph{réduction} des formes quadratiques quelconques. Je vais, avant tout, définir \emph{ce que j'appelle réduire une forme donnée}\Fn{Il est clair, d'après les opérations indiquées, qu'il s'agit seulement ici de formes définies. E. P.}.

Soient \(f\) cette forme, et \(f'\), \(f''\), \(\ldots\) la série entière de toutes celles qui lui sont équivalentes, et que je représenterai, d'une manière générale, par
\[f=\sum_{1}^{n}{}_{j}\sum_{1}^{n}{}_{i}a_{j,i}x_ix_j,\]
en supposant que les coefficients des carrés, rangés par ordre croissant de grandeur, soient
\[a_{1,1},\quad a_{2,2},\quad \ldots,\quad a_{n,n}.\]

Cela étant, nous subdiviserons, progressivement, l'ensemble de toutes les formes équivalentes, en réunissant dans un même groupe:

1° Toutes les formes où \(a_{1,1}\) a la plus petite valeur possible;

2° Parmi celles-ci, toutes celles où \(a_{2,2}\) est également un minimum;

3° Parmi les précédentes, celles où \(a_{3,3}\) est encore un minimum; et ainsi de suite, de telle sorte qu'après avoir épuisé la série \(a_{1,1}\), \(a_{2,2}\), \(\ldots\), \(a_{n,n}\) on arrive à \emph{une} ou \emph{plusieurs} formes dont les coefficients des carrés sont nécessairement les mêmes.

Ces formes offrent un caractère essentiel qui consiste en ce que toutes les expressions quadratiques
\[(a_{i,i}, a_{i,j}, a_{j,j})\]
sont réduites. On peut établir qu'on a la limite
\[a_{1,1}a_{2,2}\ldots a_{n,n}<\mu D,\]
\(\mu\) étant un coefficient numérique ne dépendant que du nombre \(n\) des variables; mais je ne m'arrêterai pas à la démonstration.

Revenons au dernier groupe de formes équivalentes auquel nous venons de parvenir, il pourra être subdivisé de nouveau, d'après la \NFolio{HM50}{150}grandeur des déterminants
\[A_{i,j}=a_{i,i}a_{j,j}-a_{i,j}^2,\]
en réunissant ensemble:

1° Toutes les formes où \(A_{1,2}\) sera le plus petit possible;

2° Parmi ces dernières, toutes celles où \(A_{1,3}\) est également un minimum;

3° Parmi les précédentes, celles où \(A_{1,4}\) est encore un minimum; et ainsi de suite, de telle sorte qu'après avoir épuisé la série
\[A_{1,2},\quad A_{1,3},\quad \ldots,\quad A_{1,n},\]
on passe à la suivante
\[A_{2,3},\quad A_{2,4},\quad \ldots,\quad A_{2,n},\]
puis à celle-ci
\[A_{3,4},\quad A_{3,5},\quad \ldots,\quad A_{3,n},\]
et l'on continuera jusqu'à ce qu'on soit arrivé, en dernière analyse, à une ou à plusieurs formes offrant des valeurs numériques égales, pour toutes les quantités \(A_{i,j}\).

Mais il est évident qu'alors les valeurs \emph{absolues} des coefficients \(a_{i,j}\) sont pareillement les mêmes. Or la forme unique qu'il faudra définitivement choisir pour réduire\Sic{23} s'obtiendra par la considération des déterminants ternaires
\[A_{i,j,k}=a_{i,i}a_{j,j}a_{k,k}+2a_{i,j}a_{i,k}a_{j,k}-a_{i,i}a_{j,k}^2-a_{j,j}a_{i,k}^2-a_{k,k}a_{i,j}^2,\]
en opérant comme on a fait précédemment avec les fonctions \(A_{i,j}\). Les formes réunies en dernier lieu, offrant les mêmes valeurs des diverses expressions \(A_{i,j,k}\), deviendront \emph{identiques}\Fn{Si certains des coefficients \(a_{1i}\) (\(i=2,\penalty300  3,\penalty300  \ldots,\penalty300  n\)) étaient nuls, on n'obtiendrait pas nécessairement ainsi l'identité des deux formes, mais il est facile de combler cette lacune de manière à avoir toujours une réduite unique. E. P.}, en rendant positifs par exemple, comme cela est toujours possible, tous les coefficients \(a_{1,i}\).

\emph{Réduire} une forme donnée \(f\), ce sera donc chercher la transformation de cette forme en la réduite équivalente telle qu'elle vient d'être définie. Cette réduite, comme vous le voyez, Monsieur, n'est pas celle à laquelle conduit la méthode que j'ai eu l'honneur de vous soumettre dans ma dernière Lettre. Il y aura donc lieu d'espérer \NFolio{HM50}{151}une nouvelle substitution, mais jusqu'ici je n'ai vu d'autre moyen à employer que celui qui est indiqué par l'analyse précédente et qui consiste à former la série entière des formes aux plus petits coefficients des carrés. Seulement, il est facile de démontrer \emph{que leur nombre a une limite indépendante du déterminant et qui est fonction uniquement du nombre des indéterminées.}

Dans le cas des formes ternaires, les réduites jouissent d'une propriété qui mérite peut-être d'être remarquée, \emph{car elle ne me paraît pas s'étendre aux formes contenant un plus grand nombre de variables.} Elle consiste en ce que \emph{toute forme ternaire réduite \(\varphi(x, y, z)\) prend une valeur moindre, en diminuant celle des variables dont la valeur absolue est plus grande.}

Soit
\[\varphi=ax^2+a'y^2+a''z^2+2byz+2b'xz+2b''xy.\]
En supposant quelconques les signes des coefficients \(b\), \(b'\), \(b''\), on peut admettre que les indéterminées sont positives. Or, en supposant \(x\geqq y\), \(x>z\), on prouve aisément la proposition énoncée\Fn{Il peut y avoir un cas d'exception, auquel ne s'applique pas d'ailleurs la démonstration de M. Hermite; c'est celui dans lequel les trois variables ont leurs valeurs absolues égales à l'unité. E. P.}, dans chacun des quatre cas qu'offrent les signes de \(b'\) et \(b''\), au moyen des équations identiques
\[\begin{aligned} &\varphi(x-1, y, z)-\varphi(x, y, z) \\ &\quad=-2(x-1)(a+b''+b')+2b''(x-y-1)+2b'(x-z-1)-a \\ &\quad=-2(x-1)(a+b')-2b''y+2b'(x-z-1)-a \\ &\quad=-2(x-1)(a+b'')+2b''(x-y-1)-2b'z-a \\ &\quad=-2(x-1)a-2b''y-2b'z-a, \end{aligned}\]
les quatre expressions précédentes correspondant aux quatre cas
\[\begin{array}{l} b':{-}{-}{+}{+}, \\ b'':{-}{+}{-}{+}. \end{array}\]

Je reviens maintenant à la recherche de toutes les représentations distinctes des divers \emph{minima} de la forme quadratique
\[\begin{aligned} \Phi&=\left[\frac{\varphi(\alpha_1)}{A_1}\right]^2+\left[\frac{\varphi(\alpha_2)}{A_2}\right]^2+\ldots+\left[\frac{\varphi(\alpha_n)}{A_n}\right]^2 \\ &\quad+2\frac{\varphi(\beta_1)\varphi(\gamma_1)}{K_1^2}+2\frac{\varphi(\beta_2)\varphi(\gamma_2)}{K_2^2}+\ldots+2\frac{\varphi(\beta_{n'})\varphi(\gamma_{n'})}{K_{n'}^2}, \end{aligned}\] \NFolio{HM50}{152}correspondant à tous les systèmes possibles de valeurs de \(A_1\), \(A_2\), \(\ldots\), \(K_1\), \(K_2\), \(\ldots\).

Dans cette forme, les quantités \(\varphi(\alpha)\) sont les valeurs d'une expression telle que
\[x_0+\alpha x_1+\alpha^2x_2+\ldots+\alpha^{m-1}x_{m-1},\]
en supposant \(\alpha\), l'une quelconque des racines de l'équation,
\[F(x)=0,\]
dont le degré \(n+2n'\) est toujours désigné par \(m\). Cela posé, soit pour un système déterminé de valeurs des quantités \(A\) et \(K\),
\[\begin{array}{rl} x_0=&a_0y_0+a_1y_1+\ldots+a_{m-1}y_{m-1}, \\ x_1=&b_0y_0+b_1y_1+\ldots+b_{m-1}y_{m-1}, \\ \hdotsfor{2}, \\ x_{m-1}=&l_0y_0+l_1y_1+\ldots+l_{m-1}y_{m-1}, \end{array}\]
la substitution propre à réduire \(\Phi\). En posant, pour abréger,
\[\begin{aligned} (\alpha)_i&=a_i+\alpha b_i+\alpha^2c_i+\ldots+\alpha^{m-1}l_i, \\ \psi(\alpha)&=y_0(\alpha)_0+y_1(\alpha)_1+\ldots+y_{m-1}(\alpha)_{m-1}, \end{aligned}\]
la transformée réduite sera
\[\begin{aligned} \Psi&=\left[\frac{\psi(\alpha_1)}{A_1}\right]^2+\left[\frac{\psi(\alpha_2)}{A_2}\right]^2+\ldots+\left[\frac{\psi(\alpha_n)}{A_n}\right]^2 \\ &\quad+2\frac{\psi(\beta_1)\psi(\gamma_1)}{K_1^2}+2\frac{\psi(\beta_2)\psi(\gamma_2)}{K_2^2}+\ldots+2\frac{\psi(\beta_{n'})\psi(\gamma_{n'})}{K_{n'}^2}. \end{aligned}\]
Mais on peut l'écrire d'une autre manière.

Soit \(y_0\) celle des indéterminées dont le carré a le plus petit coefficient, et posons
\[N=(\alpha_1)_0(\alpha_2)_0\ldots(\alpha_n)_0(\beta_1)_0(\gamma_1)_0\ldots(\beta_{n'})_0(\gamma_{n'})_0,\]
il est clair que, \(\alpha\) désignant l'une quelconque des racines, \(\frac{N}{(\alpha)_0}\) sera un polynome à coefficients entiers en \(\alpha\), et qu'il en sera de même de
\[\frac{N}{(\alpha)_0}(\alpha)_i,\]
que je désignerai par \(\psi_i(\alpha)\). Or, de la valeur-limite du produit des coefficients des carrés des indéterminées dans toute forme réduite, telle qu'elle a été indiquée plus haut, on déduit facilement, \emph{que} \NFolio{HM50}{153}\emph{tous ces polynomes \(\psi_i(\alpha)\) ont pour coefficients des nombres entiers ayant aussi des limites finies.} Il en est de même d'ailleurs de \(N\), comme on l'a vu précédemment d'une manière spéciale. Donc, transformant ainsi les fonctions \(\psi(\alpha)\), savoir:
\[\psi(\alpha)=\frac{(\alpha)_0}{N}[y_0N+y_1\psi_1(\alpha)+y_2\psi_2(\alpha)+\ldots+y_{m-1}\psi_{m-1}(\alpha)],\]
et posant
\[\begin{gathered} \chi(\alpha)=y_0N+y_1\psi_1(\alpha)+y_2\psi_2(\alpha)+\ldots+y_{m-1}\psi_{m-1}(\alpha), \\ \frac{(\alpha_i)_0}{NA_i}=\frac{1}{A_i'},\quad \frac{(\beta_i)_0(\gamma_i)_0}{N^2K_i^2}=\frac{1}{K_i'^2}, \end{gathered}\]
l'expression de \(\psi\Sic{24}\) devient
\[\Psi=\left[\frac{\chi(\alpha_1)}{A_1'}\right]^2+\left[\frac{\chi(\alpha_2)}{A_2'}\right]^2+\ldots+\left[\frac{\chi(\alpha_n)}{A_n'}\right]^2+2\frac{\chi(\beta_1)\chi(\gamma_1)}{K_1'^2}+\ldots,\]
et c'est là \emph{le type analytique}\Fn{D'après M. Hermite deux de ces types sont les mêmes lorsqu'ils ne diffèrent entre eux que par rapport aux quantités \(A'\) et \(K'\). \Name{Jacobi}.} auquel je voulais arriver pour y rapporter toute forme réduite. Le nombre de ces types, comme on le voit d'après le caractère des fonctions \(\chi(\alpha)\), est essentiellement \emph{fini}, et c'est là un résultat qui ouvre la voie à un nouvel ordre de recherches destinées, si je ne m'abuse étrangement, à jeter un grand jour sur la nature si inconnue des irrationnelles algébriques.

Et d'abord, \emph{on en déduit immédiatement une démonstration directe de la possibilité de l'équation que je me suis proposé de résoudre, savoir}
\[\text{Norme }\varphi(\alpha)=1.\]

En effet, on a pour cela le théorème: \emph{Que lorsqu'une substitution}
\[\begin{array}{rl} x_0=&p_0y_0+p_1y_1+\ldots+p_{m-1}y_{m-1}, \\ x_1=&q_0y_0+q_1y_1+\ldots+q_{m-1}y_{m-1}, \\ \hdotsfor{2}, \\ x_{m-1}=&s_0y_0+s_1y_1+\ldots+s_{m-1}y_{m-1}, \end{array}\]
\emph{correspondant à un système différent de valeurs de \(A_1\), \(A_2\), \(\ldots\), \(K_1\), \(K_2\), \(\ldots\), conduit au même type réduit \(\Psi\), le nombre entier} \NFolio{HM50}{154}\emph{complexe représenté par le déterminant des quantités}
\[\begin{array}{llll} (\alpha)_0&(\alpha)_1&\ldots&(\alpha)_{m-1}, \\ q_0&q_1&\ldots&q_{m-1}, \\ r_0&r_1&\ldots&r_{m-1}, \\ \hdotsfor{4}, \\ s_0&s_1&\ldots&s_{m-1}, \end{array}\]
\emph{aura pour norme l'unité.}

J'ai trouvé aussi: \emph{qu'il suffisait d'obtenir le système des substitutions propres à réduire la forme \(\Phi\) dans un intervalle fini des quantités \(A\) et \(K\), les substitutions correspondant à toutes les autres valeurs de ces mêmes quantités se déduisant de celles-là.}

De là on déduit que toutes les solutions de l'équation
\[\text{Norme }\varphi(\alpha)=1\]
peuvent s'obtenir par un nombre \emph{limité} d'entre elles, convenablement choisies, mais d'autres considérations mènent à la même conséquence. Je vais les indiquer en restant dans le cas particulier qui me les a fait découvrir.

Désignons par \(\alpha\) la racine réelle, et par \(\beta\) et \(\gamma\) les deux racines imaginaires de l'équation du troisième degré à coefficients entiers
\[x^3+Ax^2+Bx+C=0.\]
Soient aussi \(\varphi\) et \(\psi\) deux unités complexes de la forme
\[x+\alpha y+\alpha^2z,\]
je dis \emph{que de ces deux unités en résulte une troisième dont elles sont l'une et l'autre des puissances entières.}

Posons, en effet,
\[\Phi=\varphi^m\psi^n,\quad \Psi=\varphi^{m_0}\psi^{n_0},\]
\(m\), \(n\), \(m_0\), \(n_0\) étant quatre nombres entiers tels que
\[mn_0-nm_0=1,\]
on aura réciproquement
\[\varphi=\Phi^{n_0}\Psi^{-n},\quad \psi=\Psi^m\Phi^{-m_0}.\]
De deux choses l'une: ou l'on pourra faire par exemple \(\Phi=1\), et le théorème est démontré: ou bien au moins \(\Phi=\psi^{\frac{\varepsilon}{n}}\), \(\varepsilon\) étant \NFolio{HM50}{155}moindre que l'unité et \(n\) pouvant prendre une infinité de valeurs différentes. Or, ayant toujours norme \(\Phi=1\), on conclurait qu'il existe une infinité de solutions de cette équation dans lesquelles la valeur de l'unité complexe réelle et celle du module analytique des deux unités conjuguées imaginaires seraient aussi voisines du nombre 1 qu'on le voudrait, ce qui est absurde.

Une méthode toute semblable m'a conduit à démontrer que, dans le cas des \emph{trois racines réelles}, toutes les unités sont les produits des puissances de \emph{deux} d'entre elles qui ne sont pas réductibles l'une et l'autre aux puissances entières d'une troisième, et il ne me paraît pas difficile d'étendre les mêmes considérations au cas le plus général.

\ShortRule
\Head{\HeadMark{2-h228}{Quatrième Lettre}Quatrième Lettre.}
La dernière Lettre que j'ai eu l'honneur de vous écrire était à peine partie que j'ai eu communication, par M. Liouville, d'une Note tirée des \emph{Comptes rendus} de votre Académie, et dans laquelle vous traitez de la réduction des formes quadratiques, à coefficients entiers, sous un point de vue qui ne se serait jamais présenté à mon esprit et qui m'a vivement intéressé. Le résultat plein d'élégance auquel vous arrivez par une méthode si simple m'a fait rechercher si, dans ce nouveau type de formes réduites, il y avait encore possibilité d'obtenir \emph{des limitations des coefficients, fonctions seulement du déterminant.}

En particulier, j'ai considéré les formes définies ternaires
\[f=ax^2+a'y^2+a''z^2+2byz+2b'xz+2b''xy,\]
dans lesquelles, d'après le principe de votre méthode, il faut faire par exemple
\[x=\frac{b}{\omega}\xi+\beta\eta,\quad y=-\frac{b'}{\omega}\xi+\beta'\eta,\]
\(\omega\) désignant le plus grand commun diviseur de \(b\) et \(b'\), déterminé par l'équation
\[\omega=b\beta'+b'\beta.\] \NFolio{HM50}{156}On obtient ainsi la transformée
\[\mathfrak{A}\xi^2+\mathfrak{A}'\eta^2+a''z^2+2\mathfrak{B}\xi\eta+2\omega\eta z,\]
où l'un des rectangles des indéterminées a disparu.

Cela posé, \emph{si les coefficients de la forme proposée sont limités, au moyen du déterminant} \(D\), \emph{il en sera de même des coefficients de la transformée.} En particulier, \(\mathfrak{A}\) peut s'écrire
\[\mathfrak{A}=\frac{1}{\omega^2}(ab^2+a'b'^2-2bb'b'')=\frac{1}{\omega^2}(aa'a''-a''b''^2-D),\]
donc
\[\mathfrak{A}<\frac{aa'a''}{\omega^2}.\]
Or on peut ensuite supposer
\[2\mathfrak{B}<\mathfrak{A},\]
en déterminant convenablement \(\beta\) et \(\beta'\) dans l'équation
\[\omega=b\beta'+\beta b'\]
ou, ce qui est au fond la même chose, en changeant dans la transformée \(\xi\) en \(\xi+m\eta\). Quant à la limite du dernier coefficient \(\mathfrak{A}'\), elle se tire de l'équation
\[\mathfrak{A}\mathfrak{A}'-\mathfrak{B}^2=aa'-b''^2.\]

En revenant aux premières considérations qui m'avaient fait entrevoir, il y a longtemps, l'importance de la recherche du minimum des formes à un nombre quelconque de variables, j'ai été conduit à présenter de la manière suivante les idées que vous avez le premier émises sur l'impossibilité de certaines fonctions périodiques.

Soient, pour les fonctions d'une seule variable,
\[a+b\sqrt{-1},\quad a'+b'\sqrt{-1},\quad a''+b''\sqrt{-1}\]
trois indices quelconques de périodicité, je considère la forme définie ternaire
\[f=(ax+a'y+a''z)^2+(bx+b'y+b''z)^2+\frac{z^2}{\Delta^2},\]
dont le déterminant
\[D=\left(\frac{ab'-ba'}{\Delta}\right)^2.\] \NFolio{HM50}{157}Si \(ab'-ba'\) n'est pas nul, et que les deux équations
\[ax+a'y+a''z=0,\quad bx+b'y+b''z=0\]
ne puissent être vérifiées pour des valeurs entières de \(x\), \(y\) et \(z\), la fonction sera impossible. Car pouvant faire, pour toute valeur de \(\Delta\),
\[f<\sqrt[3]{2D}\]
et, \emph{a fortiori},
\[(ax+a'y+a''z)^2+(bx+b'y+b''z)^2<\sqrt[3]{2D},\]
on déduirait des indices proposés une période dont le module serait infiniment petit. Mais cette conclusion n'a plus lieu si \(ab'-ba'=0\). Alors je considère la forme binaire
\[f=(ax+a'y)^2+(bx+b'y)^2+\frac{y^2}{\Delta^2},\]
dont le déterminant, dans l'hypothèse admise, se trouve être
\[D=\frac{a^2+b^2}{\Delta^2}.\]
Or il est maintenant facile de prouver \emph{que lorsque \(ab'-ba'=0\)} l'on ne peut même admettre les deux périodes
\[a+b\sqrt{-1}\quad\text{ et }\quad a'+b'\sqrt{-1},\]
si on les suppose irréductibles, c'est-à-dire si les équations
\[ax+a'y=0,\quad bx+b'y=0\]
ne peuvent avoir lieu en nombres entiers. On peut faire, en effet, pour toute valeur de \(\Delta\),
\[f<\sqrt{\frac{4}{3}D},\]
et, \emph{a fortiori},
\[(ax+a'y)^2+(bx+b'y)^2<\sqrt{\frac{4}{3}D},\]
ce qui conduit de nouveau à une période infiniment petite.

Les fonctions de plusieurs variables à périodes coexistantes que vous avez introduites le premier dans l'analyse, peuvent être traitées par les mêmes principes.

\NFolio{HM50}{158}Soient
\[a_i+b_i\sqrt{-1},\quad c_i+d_i\sqrt{-1},\quad \ldots,\quad k_i+l_i\sqrt{-1},\]
\(n\) indices simultanés de périodicité correspondant, respectivement, aux variables
\[x,\quad y,\quad \ldots,\quad u,\]
dans une fonction telle que \(\mathfrak{F}(x,\penalty300 y,\penalty300 \ldots,\penalty300 u)\), je dis \emph{que si le nombre de ces groupes d'indices, supposés irréductibles, surpasse \(2n\), la fonction proposée sera impossible, dans ce sens qu'on sera forcé d'admettre un groupe d'indices simultanés infiniment petits.}

Faisons, pour abréger,
\[\begin{aligned}\mathfrak{A}&=a_1x_1+a_2x_2+\ldots+a_{2n+1}x_{2n+1},\\ \mathfrak{B}&=b_1x_1+b_2x_2+\ldots+b_{2n+1}x_{2n+1},\\ \hdotsfor{2},\\ \mathfrak{K}&=k_1x_1+k_2x_2+\ldots+k_{2n+1}x_{2n+1},\\ \mathfrak{L}&=l_1x_1+l_2x_2+\ldots+l_{2n+1}x_{2n+1},\end{aligned}\]
le déterminant \(D\) de la forme
\[f=\mathfrak{A}^2+\mathfrak{B}^2+\ldots+\mathfrak{K}^2+\mathfrak{L}^2+\frac{x_{2n+1}^2}{\Delta^2}\]
sera, comme on le trouve aisément,
\[D=\frac{1}{\Delta^2}\text{ dét. }\left\{\begin{matrix}a_1&b_1&\ldots&k_1&l_1\\ a_2&b_2&\ldots&k_2&l_2\\ \ldots&\ldots&\ldots&\ldots&\ldots\\ a_{2n}&b_{2n}&\ldots&k_{2n}&l_{2n}\end{matrix}\right\}^2,\]
et la conséquence que je voulais obtenir découle, comme précédemment, de la relation
\[f<\left(\frac{4}{3}\right)^n\sqrt[2n+1]{D},\]
à laquelle on peut toujours satisfaire quelque grand que soit \(\Delta\).

Si l'on suppose que le déterminant qui entre dans l'expression de \(D\) s'évanouisse, la démonstration n'est plus applicable, mais la proposition n'en a pas moins lieu, et l'on obtient ainsi le premier terme d'une série de nouveaux cas d'impossibilité dont voici les conditions analytiques.

\NFolio{HM50}{159}Soit, pour abréger,
\[\begin{aligned}\mathfrak{A}_i&=a_1x_1+a_2x_2+\ldots+a_{2n+1-i}x_{2n+1-i},\\ \mathfrak{B}_i&=b_1x_1+b_2x_2+\ldots+b_{2n+1-i}x_{2n+1-i},\\ \hdotsfor{2},\\ \mathfrak{K}_i&=k_1x_1+k_2x_2+\ldots+k_{2n+1-i}x_{2n+1-i},\\ \mathfrak{L}_i&=l_1x_1+l_2x_2+\ldots+l_{2n+1-i}x_{2n+1-i},\end{aligned}\]
et soit \(D_i\) le déterminant de la forme
\[f_i=\mathfrak{A}_i^2+\mathfrak{B}_i^2+\ldots+\mathfrak{K}_i^2+\mathfrak{L}_i^2+\frac{x_{2n+1-i}^2}{\Delta^2}.\]
Si l'on suppose \(D_{i-1}\) nul, on trouve que \(\Delta^2D_i\) s'obtient en faisant la somme des carrés de tous les déterminants que fournit le système
\[\begin{matrix}a_1,&b_1,&\ldots,&k_1,&l_1,\\ a_2,&b_2,&\ldots,&k_2,&l_2,\\ \ldots,&\ldots,&\ldots,&\ldots,&\ldots,\\ a_{2n-i},&b_{2n-i},&\ldots,&k_{2n-i},&l_{2n-i},\end{matrix}\]
en employant, d'une manière quelconque, \(2n-i\) lignes verticales. Or, toute fonction périodique de \(n\) variables sera impossible lorsque, ayant \(2n-i\) groupes de périodes simultanées irréductibles, savoir:
\[\left\{a_\mu+b_\mu\sqrt{-1},\ c_\mu+d_\mu\sqrt{-1},\ \ldots,\ k_\mu+l_\mu\sqrt{-1}\right\}_{\mu=1}^{\mu=2n-i},\]
le déterminant \(D_i\) de la forme \(f_i\), composé avec ces indices, s'annulera. En effet, on arrivera à un système de périodes simultanées infiniment petites, en considérant dans la série des formes
\[f_{i+1},\quad f_{i+2},\quad \ldots,\quad f_{2n-1},\]
la première de celles dont le déterminant ne s'évanouit point. La dernière d'ailleurs est dans ce cas, car on trouve aisément
\[D_{2n-1}=\frac{1}{\Delta^2}(a_1^2+b_1^2+\ldots+k_1^2+l_1^2).\]

L'analyse que je viens d'employer s'applique à une question bien différente, \emph{à la théorie des unités complexes les plus générales}, et donne ce théorème:

\emph{Soit \(m'\) le nombre des racines réelles et des} couples \emph{de racines imaginaires d'une équation irréductible à coefficients} \NFolio{HM50}{160}\emph{entiers et dont le premier coefficient est l'unité, si l'on a \(m'\) unités complexes quelconques, formées avec les racines de cette équation, elles peuvent toujours s'exprimer par les produits des puissances entières, positives ou négatives, de \(m'-1\) autres convenablement choisies}\Fn{Le théorème complet, savoir: \emph{Qu'il y a effectivement, dans tous les cas, \(m'-1\) unités complexes indépendantes par les produits des puissances desquelles on peut représenter toutes les autres}, est un des plus importants, mais aussi un des plus épineux de la Science des nombres. La démonstration rigoureuse de ce théorème a été donnée par M. Lejeune-Dirichlet dans les \emph{Comptes rendus mensuels de l'Académie de Berlin} du 30 mars 1846. \emph{Voir} aussi ceux d'octobre 1841 et d'avril 1842, et une Lettre du même auteur à M. Liouville. (\emph{Journal de Mathématiques}, t. V; 1840.) \Name{Jacobi.}}.

Nommons
\[\alpha_1,\quad \alpha_2,\quad \ldots,\quad \alpha_n\]
les racines réelles de l'équation proposée, et
\[\beta_1,\gamma_1;\quad \beta_2,\gamma_2;\quad \ldots;\quad \beta_{n'},\gamma_{n'}\]
les divers couples de ses racines imaginaires. Soit encore
\[\varphi_i(\alpha)=a_i+\alpha b_i+\alpha^2c_i+\ldots+\alpha^{m-1}l_i\]
une unité complexe quelconque, et
\[\begin{gathered}\log\varphi_i^2(\alpha)=(\alpha)_i,\\ \log\varphi_i(\beta)\varphi_i(\gamma)=(\beta,\gamma)_i,\\ \begin{aligned}F(\alpha)&=x_1(\alpha)_1+x_2(\alpha)_2+\ldots+x_{m'}(\alpha)_{m'},\\ F(\beta,\gamma)&=x_1(\beta,\gamma)_1+x_2(\beta,\gamma)_2+\ldots+x_{m'}(\beta,\gamma)_{m'};\end{aligned}\end{gathered}\]
je dis qu'il est toujours possible de déterminer, pour \(x_1\), \(x_2\), \(\ldots\), \(x_{m'}\), un système de valeurs entières, positives ou négatives, telles qu'on ait
\[\EqKey{or-eq-241-1}F(\alpha)=0\quad\text{ ou }\quad\varphi_1^{2x_1}(\alpha)\varphi_2^{2x_2}(\alpha)\ldots\varphi_{m'}^{2x_{m'}}(\alpha)=1.\tag{1}\]
Cette condition d'ailleurs aura nécessairement lieu à la fois pour toutes les racines, réelles ou imaginaires, puisqu'elles appartiennent, par hypothèse, à une équation irréductible.

Supposons, en effet, l'équation \Go{or-eq-241-1}{(1)} impossible, et voyons quelles conséquences vont s'ensuivre.

\NFolio{HM50}{161}En premier lieu, deux systèmes distincts de valeurs entières des indéterminées, \(x_1\), \(x_2\), \(\ldots\), \(x_{m'}\), ne donneront jamais la même valeur de \(F(\alpha)\). Car, ayant, par exemple,
\[x_1(\alpha)_1+x_2(\alpha)_2+\ldots+x_{m'}(\alpha)_{m'}=y_1(\alpha)_1+y_2(\alpha)_2+\ldots+y_{m'}(\alpha)_{m'},\]
on en déduirait
\[(x_1-y_1)(\alpha)_1+(x_2-y_2)(\alpha)_2+\ldots+(x_{m'}-y_{m'})(\alpha)_{m'}=0,\]
c'est-à-dire une solution de l'équation \Go{or-eq-241-1}{(1)}, ce qui est contre l'hypothèse admise.

Cela posé, je considère la forme quadratique
\[\begin{aligned}\mathbf{F}=F^2(\beta_1,\gamma_1)&+F^2(\beta_2,\gamma_2)+\ldots+F^2(\beta_{n'},\ {}_{n'}\Sic{25})\\ &+F^2(\alpha_1)+F^2(\alpha_2)+\ldots+F^2(\alpha_{n-1})+\frac{x_{m'}^2}{\Delta^2},\end{aligned}\]
dont le déterminant est
\[D=\frac{1}{\Delta^2}\text{ dét. }\left\{\begin{matrix}(\alpha_1)_1&(\alpha_1)_2&\ldots&(\alpha_1)_{m'-1}\\ (\alpha_2)_1&(\alpha_2)_2&\ldots&(\alpha_2)_{m'-1}\\ \ldots&\ldots&\ldots&\ldots\\ (\alpha_{n-1})_1&(\alpha_{n-1})_2&\ldots&(\alpha_{n-1})_{m'-1}\\ (\beta_1,\gamma_1)_1&(\beta_1,\gamma_1)_2&\ldots&(\beta_1,\gamma_1)_{m'-1}\\ (\beta_2,\gamma_2)_1&(\beta_2,\gamma_2)_2&\ldots&(\beta_2,\gamma_2)_{m'-1}\\ \ldots&\ldots&\ldots&\ldots\\ (\beta_{n'},\gamma_{n'})_1&(\beta_{n'},\gamma_{n'})_2&\ldots&(\beta_{n'},\gamma_{n'})_{m'-1}\end{matrix}\right\}^2\]
et je le supposerai d'abord différent de zéro.

Dans ce cas, si je cherche les minima de la forme \(\mathbf{F}\), pour des valeurs indéfiniment croissantes de \(\Delta\), il est clair qu'en posant
\[F(\alpha)=\log\Phi^2(\alpha)\]
et, par suite,
\[F(\beta,\gamma)=\log\Phi(\beta)\Phi(\gamma),\]
j'obtiendrai une infinité d'unités complexes, \(\Phi(\alpha)\), toutes différentes, d'après la remarque précédemment faite, et dont les valeurs absolues réelles, ainsi que les modules des valeurs imaginaires, seront aussi voisins de l'unité qu'on voudra. Or on aurait de la sorte \(m'\) fonctions linéaires et homogènes, à \(m'\) indéterminées entières, qui seraient susceptibles de prendre une infinité de valeurs \NFolio{HM50}{162}numériques inégales et comprises dans un intervalle limité, ce qui est absurde.

Lorsque le déterminant \(D\) sera différent de zéro, on peut donc satisfaire par des nombres entiers à l'équation
\[x_1(\alpha)_1+x_2(\alpha)_2+\ldots+x_{m'}(\alpha)_{m'}=0.\]
Cela posé, je fais
\[\begin{aligned}y_1(\alpha)_1+y_2(\alpha)_2+\ldots+y_{m'}(\alpha)_{m'}&=\log Y\Sic{26}(\alpha),\\ z_1(\alpha)_1+z_2(\alpha)_2+\ldots+z_{m'}(\alpha)_{m'}&=\log Z(\alpha),\\ \hdotsfor{2},\\ v_1(\alpha)_1+v_2(\alpha)_2+\ldots+v_{m'}(\alpha)_{m'}&=\log V(\alpha),\end{aligned}\]
les nombres entiers \(y\), \(z\), \(\ldots\), \(v\) étant pris de manière que le déterminant relatif à ces équations linéaires et à la précédente soit l'unité. Il est clair qu'on pourra tirer de là les valeurs des \(m'\) unités \(\varphi_i(\alpha)\), exprimées par les produits des puissances entières de \(Y(\alpha)\), \(Z(\alpha)\), \(\ldots\), \(V(\alpha)\), qui représentent d'autres unités complexes, au nombre seulement de \(m'-1\).

Il me reste à examiner le cas où le déterminant de la forme \(\mathbf{F}\) est supposé s'évanouir. Soit alors
\[\begin{aligned}F_i(\alpha)&=x_1(\alpha)_1+x_2(\alpha)_2+\ldots+x_{m'-i}(\alpha)_{m'-i},\\ F_i(\beta,\gamma)&=x_1(\beta,\gamma)_1+x_2(\beta,\gamma)_2+\ldots+x_{m'-i}(\beta,\gamma)_{m'-i},\end{aligned}\]
et soit \(D_i\) le déterminant de la forme
\[\begin{aligned}\mathbf{F}_i=F_i^2(\beta_1,\gamma_1)&+F_i^2(\beta_2,\gamma_2)+\ldots+F_i^2(\beta_{n'},\gamma_{n'})\\ &+F_i^2(\alpha_1)+F_i^2(\alpha_2)+\ldots+F_i^2(\alpha_{n-1})+\frac{x_{m'-i}^2}{\Delta^2}.\end{aligned}\]
Si l'on suppose \(D_{i-1}\) nul, on trouve, tout à fait comme précédemment, que \(\Delta^2D_i\) s'obtient en faisant la somme des carrés des divers déterminants que fournit le système
\[\begin{matrix}(\alpha_1)_1&(\alpha_2)_1&\ldots&(\alpha_{n-1})_1&(\beta_1,\gamma_1)_1&(\beta_2,\gamma_2)_1&\ldots&(\beta_{n'},\gamma_{n'})_1\\ (\alpha_1)_2&(\alpha_2)_2&\ldots&(\alpha_{n-1})_2&(\beta_1,\gamma_1)_2&(\beta_2,\gamma_2)_2&\ldots&(\beta_{n'},\gamma_{n'})_2\\ \ldots&\ldots&\ldots&\ldots&\ldots&\ldots&\ldots&\ldots\\ (\alpha_1)_{m'-1-i}&(\alpha_2)_{m'-1-i}&\ldots&(\alpha_{n-1})_{m'-1-i}&(\beta_1,\gamma_1)_{m'-1-i}&(\beta_2,\gamma_2)_{m'-1-i}&\ldots&(\beta_{n'},\gamma_{n'})_{m'-1-i},\end{matrix}\]
en employant \(m'-1-i\) lignes verticales. Considérant donc dans la série des formes
\[\mathbf{F}_1,\quad \mathbf{F}_2,\quad \ldots,\quad \mathbf{F}_{m'-2},\] \NFolio{HM50}{163}la première de celles dont le déterminant ne s'évanouit point [et la dernière est toujours dans ce cas\Fn{Il faudrait excepter le cas où les unités complexes considérées auraient leurs modules analytiques égaux à l'unité. E. P.}], on obtiendra absolument les mêmes résultats que ceux auxquels nous sommes parvenus tout à l'heure, puisque le déterminant \(D_i\) devient d'une petitesse arbitraire pour des valeurs suffisamment grandes de \(\Delta\).

Je ne sais, Monsieur, si ces résultats et la méthode que j'ai employée sont connus, et nommément s'ils se trouvent déjà dans les travaux de M. Kummer, que vous avez eu la bonté de m'indiquer. M. Liouville sans doute les publierait de suite dans son Journal, si nous pouvions trouver un traducteur, et ce serait pour moi en particulier un grand plaisir de prendre connaissance de ces recherches d'après ce que vous m'en avez écrit. L'introduction du nombre complexe, auquel M. Kummer donne le nom \emph{d'idéal}, m'intéresserait surtout au plus haut degré.

\emph{P. S.} L'expression des unités complexes au moyen d'un nombre déterminé d'entre elles donne lieu à une remarque essentielle et que j'ai omise, lorsque les racines qui entrent dans leur composition sont toutes imaginaires. L'analyse que j'ai employée conduit alors de nouveau à isoler celle de ces unités dont le module analytique est \emph{un}, si toutefois il en existe. C'est au reste le même résultat auquel je suis parvenu par une tout autre voie dans ma dernière Lettre.

\selectlanguage{french}\frenchspacing\NoAutoSpacing
\UnitStart{3}{No. 3}{3. Formes quadratiques, I (1854)}
\Source{\emph{J.~reine angew.\ Math.} 47 (1854), pp.~313--342; \emph{\OE uvres}~I, pp.~200--233}
\PaperTitle{\NFolio{HM54}{200}SUR LA THÉORIE DES FORMES QUADRATIQUES.}
\Center{\emph{Journal de Crelle}, Tome 47.}
\Head{\HeadMark{3-h251}{PREMIER MÉMOIRE}PREMIER MÉMOIRE.}
La méthode que j'ai exposée dans un précédent article, pour obtenir toutes les transformations en elle-même d'une forme ternaire indéfinie, exige, comme élément analytique essentiel, la connaissance des systèmes d'entiers qui rendent positive la forme adjointe. La nature d'une pareille condition fait bien voir que les transformations \emph{semblables} d'une forme indéfinie impliquent nécessairement dans leurs expressions un nombre \emph{infini} d'entiers arbitraires. Les considérations que nous développerons ici montreront même la possibilité de donner aux formules de transformations une expression qui offre explicitement un nombre infini d'entiers indéterminés. Nous insistons sur ce point, parce qu'il nous semble caractéristique dans la théorie des formes quadratiques. D'autres formes donneront lieu, en effet, à un nombre pareillement infini de substitutions semblables, mais toutes ces substitutions s'expriment avec un nombre essentiellement limité d'entiers arbitraires. Telles sont les formes du \(n^{\text{ième}}\) degré, décomposables en \(n\) facteurs linéaires, pour lesquelles on a la proposition suivante:

\emph{Soit \(a\) le nombre des facteurs linéaires réels, \(b\) le nombre des couples de facteurs imaginaires conjugués et \(\omega+1\) la somme de ces nombres: toutes les substitutions semblables seront données symboliquement par la formule}
\[S_1^{m_1}S_2^{m_2}S_3^{m_3}\ldots S_\omega^{m_\omega},\] \NFolio{HM54}{201}\emph{où \(m_1\), \(m_2\), \(\ldots\) sont des entiers arbitraires et \(S_1\), \(S_2\), \(\ldots\), \(\omega\) substitutions telles qu'aucune d'elles ne puisse s'exprimer par les produits des puissances des autres.}

On peut encore démontrer, par rapport à ces formes, qu'en nommant \(S\) et \(T\) deux substitutions semblables quelconques, on a toujours
\[ST=TS.\]

Au contraire, dans la théorie des formes ternaires indéfinies, une pareille relation n'existe qu'autant que \(S\) et \(T\) sont les puissances d'une même substitution, auquel cas la relation proposée se vérifie d'elle-même. Nous rappellerons encore que la connaissance d'une transformation semblable d'une forme quadratique ternaire ne définit pas complètement cette forme, de sorte qu'une substitution donnée change en elles-mêmes une infinité de formes ternaires distinctes. Par le théorème suivant on verra, au contraire, comment une forme décomposable en facteurs linéaires est connue, à un facteur près, lorsqu'on donne une de ces transformations en elle-même.

Désignons cette substitution par \(\Sigma\), et concevons qu'on forme \(\Sigma^2\), \(\Sigma^3\), \(\ldots\), \(\Sigma^i\) en représentant par cette notation la même substitution, prise \(2\), \(3\), \(\ldots\), \(i\) fois de suite, et, pour fixer les idées, supposons la substitution \(\Sigma\) donnée par les formules
\[\begin{aligned}x&=aX+a'Y+\ldots+a^{(n-1)}U,\\ y&=bX+b'Y+\ldots+b^{(n-1)}U,\\ \hdotsfor{2},\\ u&=kX+k'Y+\ldots+k^{(n-1)}U,\end{aligned}\]
et la substitution \(\Sigma^i\) par les suivantes
\[\begin{aligned}x_i&=a_iX+a_i'Y+\ldots+a_i^{(n-1)}U,\\ y_i&=b_iX+b_i'Y+\ldots+b_i^{(n-1)}U,\\ \hdotsfor{2},\\ u_i&=k_iX+k_i'Y+\ldots+k_i^{(n-1)}U.\end{aligned}\]
En formant le déterminant du système
\[\begin{vmatrix}X&Y&\ldots&U\\ x&y&\ldots&u\\ x_2&y_2&\ldots&u_2\\ \ldots&\ldots&\ldots&\ldots\\ x_{n-1}&y_{n-1}&\ldots&u_{n-1}\end{vmatrix},\] \NFolio{HM54}{202}on aura, à un facteur numérique près, la forme en \(X\), \(Y\), \(\ldots\), \(U\), décomposable en facteurs linéaires, et que la susbtitution\Sic{27} \(\Sigma\) change en elle-même. Je me réserve de démontrer prochainement ces théorèmes, sur la forme décomposable en facteurs. Le dernier exige qu'aucune puissance de la substitution \(\Sigma\) ne puisse donner la substitution identique
\[x=X,\quad y=Y,\quad \ldots,\quad u=U.\]

Ces exemples de la grande différence que l'on doit établir entre la théorie des formes quadratiques et celle des formes décomposables en facteurs, au point de vue de la recherche des substitutions semblables, ajoutent encore, ce me semble, à l'intérêt de la question difficile que nous avons abordée pour le cas des formes ternaires. En se bornant d'abord en quelque sorte au point de vue algébrique, on est conduit à plusieurs théorèmes qui nous ont paru dignes d'intérêt, et que nous exposerons avec détail. Nous donnerons ensuite un nouveau développement aux considérations arithmétiques déjà présentées dans notre premier article.

\ShortRule
\Head{\HeadMark{3-h259}{PREMIÈRE PARTIE. I}PREMIÈRE PARTIE.\NL I.}
L'analyse que j'ai exposée précédemment dans le \emph{Journal de Crelle} donne sous la forme suivante, au moyen de trois indéterminées \(\lambda\), \(\mu\), \(\nu\), l'expression de toutes les substitutions qui changent en elle-même une forme quadratique ternaire. Posons, en conservant les mêmes notations,
\[\begin{aligned}f&=ax^2+a'y^2+a''z^2+2byz+2b'xz+2b''xy=\begin{pmatrix}a,&a',&a''\\ b,&b',&b''\end{pmatrix},\\ \Delta&=ab^2+a'b'^2+a''b''^2-2bb'b''-aa'a'',\end{aligned}\]
et représentons la forme adjointe par
\[g=\begin{pmatrix}b^2-a'a'',&b'^2-aa'',&b''^2-aa'\\ ab-b'b'',&a'b'-bb'',&a''b''-bb'\end{pmatrix}.\]
Nous aurons souvent besoin d'employer la valeur de \(g\) lorsqu'on \NFolio{HM54}{203}met \(\lambda\), \(\mu\), \(\nu\) pour la première, la deuxième et la troisième indéterminée; nous la désignerons par \(\gamma\), de sorte que
\[\gamma=g(\lambda,\mu,\nu),\]
et nous posons enfin
\[\Pi=\lambda X+\mu Y+\nu Z.\]

Cela étant, on aura identiquement
\[f(x,y,z)=f(X,Y,Z),\]
en prenant
\[\EqKey{or-eq-261-1}\left\{\begin{aligned}(1-\gamma)x&=(1+\gamma)X+\mu\frac{df}{dZ}-\nu\frac{df}{dY}-\frac{d\gamma}{d\lambda}\Pi,\\ (1-\gamma)y&=(1+\gamma)Y+\nu\frac{df}{dX}-\lambda\frac{df}{dZ}-\frac{d\gamma}{d\mu}\Pi,\\ (1-\gamma)z&=(1+\gamma)Z+\lambda\frac{df}{dY}-\mu\frac{df}{dX}-\frac{d\gamma}{d\nu}\Pi.\end{aligned}\right.\tag{1}\]
On peut le démontrer directement de la manière suivante:

Déduisons en premier lieu des formules \Go{or-eq-261-1}{(1)} les valeurs des trois fonctions linéaires \(\frac{df}{dx}\), \(\frac{df}{dy}\), \(\frac{df}{dz}\); on trouvera sans peine
\[\EqKey{or-eq-262-2}\left\{\begin{aligned}(1-\gamma)\frac{df}{dx}&=(1+\gamma)\frac{df}{dX}+2\left(Y\frac{d\gamma}{d\nu}-Z\frac{d\gamma}{d\mu}\right)-4\lambda\Delta\Pi,\\ (1-\gamma)\frac{df}{dy}&=(1+\gamma)\frac{df}{dY}+2\left(Z\frac{d\gamma}{d\lambda}-X\frac{d\gamma}{d\nu}\right)-4\mu\Delta\Pi,\\ (1-\gamma)\frac{df}{dz}&=(1+\gamma)\frac{df}{dZ}+2\left(X\frac{d\gamma}{d\mu}-Y\frac{d\gamma}{d\lambda}\right)-4\nu\Delta\Pi,\end{aligned}\right.\tag{2}\]
et nous allons en conclure l'identité
\[(1-\gamma)^2\left(x\frac{df}{dx}+y\frac{df}{dy}+z\frac{df}{dz}\right)=(1-\gamma)^2\left(X\frac{df}{dX}+Y\frac{df}{dY}+Z\frac{df}{dZ}\right).\]
Multipliant à cet effet, membre à membre, les deux premières équations de \Go{or-eq-261-1}{(1)} et \Go{or-eq-262-2}{(2)}, nous disposerons de la manière suivante les divers termes du produit
\[\begin{aligned}(1-\gamma)^2x\frac{df}{dx}=2(1+\gamma)X&\left(Y\frac{d\gamma}{d\nu}-Z\frac{d\gamma}{d\mu}\right)+(1+\gamma)\frac{df}{dX}\left(\mu\frac{df}{dZ}-\nu\frac{df}{dY}\right)\\ &-4\lambda\Pi\Delta\left(\mu\frac{df}{dZ}-\nu\frac{df}{dY}\right)-2\frac{d\gamma}{d\lambda}\Pi\left(Y\frac{d\gamma}{d\nu}-Z\frac{d\gamma}{d\mu}\right)\\ &+(1+\gamma)^2X\frac{df}{dX}+2\left(\mu\frac{df}{dZ}-\nu\frac{df}{dY}\right)\left(Y\frac{d\gamma}{d\nu}-Z\frac{d\gamma}{d\mu}\right)\\ &+4\lambda\frac{d\gamma}{d\lambda}\Delta\Pi^2-4(1+\gamma)\Delta\lambda X\Pi-(1+\gamma)\frac{d\gamma}{d\lambda}\frac{df}{dX}\Pi,\end{aligned}\] \NFolio{HM54}{204}et nous concevons qu'on ait opéré de même pour les produits
\[(1-\gamma)^2y\frac{df}{dy},\quad (1-\gamma)^2z\frac{df}{dz}.\]

Or, en ajoutant membre à membre les équations ainsi formées, on va voir se présenter diverses sommes partielles de termes dont l'évaluation est très facile. Considérons d'abord le premier terme mis en évidence dans \((1-\gamma)^2x\frac{df}{dx}\), savoir:
\[2(1+\gamma)X\left(Y\frac{d\gamma}{d\nu}-Z\frac{d\gamma}{d\mu}\right);\]
ses analogues dans les valeurs de
\[(1-\gamma)^2y\frac{df}{dy}\quad\text{ et }\quad(1-\gamma)^2z\frac{df}{dz}\]
seront
\[2(1+\gamma)Y\left(Z\frac{d\gamma}{d\lambda}-X\frac{d\gamma}{d\nu}\right)\quad\text{ et }\quad 2(1+\gamma)Z\left(X\frac{d\gamma}{d\mu}-Y\frac{d\gamma}{d\lambda}\right),\]
et leur somme, que nous désignerons par le signe \(\Sigma\) mis devant le premier terme, s'exprime évidemment par un déterminant à trois colonnes, de sorte qu'on a
\[\Sigma2(1+\gamma)X\left(Y\frac{d\gamma}{d\nu}-Z\frac{d\gamma}{d\mu}\right)=2(1+\gamma)\begin{vmatrix}X,&X,&\frac{d\gamma}{d\lambda}\\[7pt] Y,&Y,&\frac{d\gamma}{d\mu}\\[7pt] Z,&Z,&\frac{d\gamma}{d\nu}\end{vmatrix}=0,\]
puisque deux colonnes du déterminant sont identiques. Or, on trouvera de même
\[\Sigma(1+\gamma)\frac{df}{dX}\left(\mu\frac{df}{dZ}-\nu\frac{df}{dY}\right)=(1+\gamma)\begin{vmatrix}\frac{df}{dX},&\frac{df}{dX},&\lambda\\[7pt] \frac{df}{dY},&\frac{df}{dY},&\mu\\[7pt] \frac{df}{dZ},&\frac{df}{dZ},&\nu\end{vmatrix}=0,\]
\[\Sigma4\lambda\Pi\Delta\left(\mu\frac{df}{dZ}-\nu\frac{df}{dY}\right)=4\Pi\Delta\begin{vmatrix}\lambda,&\lambda,&\frac{df}{dX}\\[7pt] \mu,&\mu,&\frac{df}{dY}\\[7pt] \nu,&\nu,&\frac{df}{dZ}\end{vmatrix}=0\] \NFolio{HM54}{205}et
\[\Sigma\Pi\frac{d\gamma}{d\lambda}\left(Y\frac{d\gamma}{d\nu}-Z\frac{d\gamma}{d\mu}\right)=\Pi\begin{vmatrix}\frac{d\gamma}{d\lambda},&\frac{d\gamma}{d\lambda},&X\\[7pt] \frac{d\gamma}{d\mu},&\frac{d\gamma}{d\mu},&Y\\[7pt] \frac{d\gamma}{d\nu},&\frac{d\gamma}{d\nu},&Z\end{vmatrix}=0.\]
Maintenant, il est à évaluer cinq autres sommes partielles dont aucune ne s'évanouit plus. On a d'abord
\[\Sigma(1+\gamma)^2X\frac{df}{dX}=(1+\gamma)^2\left(X\frac{df}{dX}+Y\frac{df}{dY}+Z\frac{df}{dZ}\right).\]
Pour calculer ensuite
\[\Sigma2\left(\mu\frac{df}{dZ}-\nu\frac{df}{dY}\right)\left(Y\frac{d\gamma}{d\nu}-Z\frac{d\gamma}{d\mu}\right),\]
on emploiera une formule élémentaire de la théorie des déterminants qui exprime une somme de produits de déterminants à deux colonnes par un déterminant qui est lui-même à deux colonnes. En ayant aussi égard à la relation suivante, qui est facile à démontrer,
\[\frac{d\gamma}{d\lambda}\frac{df}{dX}+\frac{d\gamma}{d\mu}\frac{df}{dY}+\frac{d\gamma}{d\nu}\frac{df}{dZ}=4\Delta(\lambda X+\mu Y+\nu Z),\]
on trouvera
\[\Sigma2\left(\mu\frac{df}{dZ}-\nu\frac{df}{dY}\right)\left(Y\frac{d\gamma}{d\nu}-Z\frac{d\gamma}{d\mu}\right)=8\Delta\Pi^2-4\gamma\left(X\frac{df}{dX}+Y\frac{df}{dY}+Z\frac{df}{dZ}\right);\]
enfin, il viendra immédiatement
\[\begin{aligned}\Sigma4\lambda\frac{d\gamma}{d\lambda}\Delta\Pi^2&=8\gamma\Delta\Pi^2,\\ \Sigma4(1+\gamma)\Delta\lambda X\Pi&=4(1+\gamma)\Delta\Pi^2,\\ \Sigma(1+\gamma)\frac{d\gamma}{d\lambda}\frac{df}{dX}\Pi&=4(1+\gamma)\Delta\Pi^2,\end{aligned}\]
et, en ajoutant et réduisant, on obtiendra finalement, comme nous l'avons annoncé,
\[(1-\gamma)^2\left(X\frac{df}{dX}+Y\frac{df}{dY}+Z\frac{df}{dZ}\right),\]
de sorte qu'on a identiquement
\[f(x,y,z)=f(X,Y,Z).\]

\NFolio{HM54}{206}Nous allons maintenant donner quelques conséquences de ces formules que nous venons de démontrer, pour la transformation en elle-même d'une forme ternaire.

\Head{II.}
La première de ces conséquences est le théorème exprimé par l'égalité
\[\lambda x+\mu y+\nu z=\lambda X+\mu Y+\nu Z,\]
et que nous avons précédemment fait connaître. Nous y joindrons la remarque suivante:

Selon que la substitution par laquelle \(f\) se change en elle-même est au déterminant \(+1\) ou \(-1\), il existe une fonction linéaire que la même substitution reproduit identiquement ou reproduit changée de signe.

\Head{III.}
En mettant en évidence les indéterminées \(X\), \(Y\), \(Z\), dans les formules \Go{or-eq-261-1}{(1)}, de sorte qu'elles deviennent
\[\begin{aligned}x&=aX+a'Y+a''Z,\\ y&=bX+b'Y+b''Z,\\ z&=cX+c'Y+c''Z,\end{aligned}\]
les racines de l'équation du troisième degré que l'on forme en égalant à zéro le déterminant du système
\[\begin{vmatrix}a-t&a'&a''\\ b&b'-t&b''\\ c&c'&c''-t\end{vmatrix}\]
seront
\[t=1,\quad t=\frac{1-\sqrt{\gamma}}{1+\sqrt{\gamma}},\quad t=\frac{1+\sqrt{\gamma}}{1-\sqrt{\gamma}}.\]
Ainsi l'on voit que cette équation est \emph{réciproque}, comme nous l'avons déjà dit.

\NFolio{HM54}{207}\Head{\SecKey{3-i270}IV.}
En formant l'expression
\[x+\frac{1}{2}\left(\nu\frac{df}{dy}-\mu\frac{df}{dz}\right),\]
on trouvera qu'elle reproduit une expression de même nature en \(X\), \(Y\), \(Z\), mais où les signes de \(\mu\) et \(\nu\) sont changés, de sorte qu'on obtient
\[x+\frac{1}{2}\left(\nu\frac{df}{dy}-\mu\frac{df}{dz}\right)=X-\frac{1}{2}\left(\nu\frac{df}{dY}-\mu\frac{df}{dZ}\right),\]
et l'on trouvera de même
\[\begin{aligned}y+\frac{1}{2}\left(\lambda\frac{df}{dz}-\nu\frac{df}{dx}\right)&=Y-\frac{1}{2}\left(\lambda\frac{df}{dZ}-\nu\frac{df}{dX}\right),\\ z+\frac{1}{2}\left(\mu\frac{df}{dx}-\lambda\frac{df}{dy}\right)&=Z-\frac{1}{2}\left(\mu\frac{df}{dX}-\lambda\frac{df}{dY}\right).\end{aligned}\]

Ces formules montrent qu'en désignant par \(S\) la substitution \Go{or-eq-261-1}{(1)}, \(S^{-1}\) se déduira immédiatement de \(S\), en y changeant \(\lambda\), \(\mu\), \(\nu\) de signe.

\Head{\SecKey{3-i273}V.}
Faisons suivre \(S\) d'une nouvelle substitution \(S'\), où l'on aurait mis \(\lambda'\), \(\mu'\), \(\nu'\) au lieu de \(\lambda\), \(\mu\), \(\nu\). La substitution composée \(SS'\) changeant \(f\) en elle-même sera nécessairement comprise dans la même forme analytique que \(S\) et \(S'\), et devra se déduire des formules \Go{or-eq-261-1}{(1)}, en mettant au lieu de \(\lambda\), \(\mu\), \(\nu\) des quantités \(\mathfrak{L}\), \(\mathfrak{M}\), \(\mathfrak{N}\), fonctions de \(\lambda\), \(\mu\), \(\nu\) et de \(\lambda'\), \(\mu'\), \(\nu'\). Or voici l'expression de ces quantités:

Posons
\[\begin{gathered}l=\mu\nu'-\nu\mu',\quad m=\nu\lambda'-\lambda\nu',\quad n=\lambda\mu'-\mu\lambda',\\ \begin{aligned}L&=al+b''m+b'n=\frac{1}{2}\frac{df}{dl},\\ M&=b''l+a'm+bn=\frac{1}{2}\frac{df}{dm},\\ N&=b'l+bm+a''n=\frac{1}{2}\frac{df}{dn},\end{aligned}\end{gathered}\]
et
\[\Gamma=\frac{1}{2}\left(\lambda'\frac{d\gamma}{d\lambda}+\mu'\frac{d\gamma}{d\mu}+\nu'\frac{d\gamma}{d\nu}\right),\] \NFolio{HM54}{208}on aura
\[\begin{aligned}\mathfrak{L}&=\frac{\lambda+\lambda'+L}{1+\Gamma},\\ \mathfrak{M}&=\frac{\mu+\mu'+M}{1+\Gamma},\\ \mathfrak{N}&=\frac{\nu+\nu'+N}{1+\Gamma}.\end{aligned}\]
Ainsi, les fonctions linéaires que les substitutions \(S\) et \(S'\) changent en elles-mêmes étant
\[\lambda x+\mu y+\nu z\quad\text{ et }\quad\lambda'x+\mu'y+\nu'z,\]
la fonction linéaire que reproduit la substitution composée \(SS'\) sera
\[\mathfrak{L}x+\mathfrak{M}y+\mathfrak{N}z,\]
ou, en omettant le facteur numérique \(\frac{1}{1+\Gamma}\),
\[(\lambda x+\mu y+\nu z)+(\lambda'x+\mu'y+\nu'z)+(Lx+My+Nz).\]
C'est ce qu'on peut, comme on va voir, établir directement.

D'après le théorème \Go{or-3-i270}{(IV)} définissons la substitution \(S\) par les équations
\[\EqKey{or-eq-276-3}\left\{\begin{aligned}x+\frac{1}{2}\left(\nu\frac{df}{dy}-\mu\frac{df}{dz}\right)&=X-\frac{1}{2}\left(\nu\frac{df}{dY}-\mu\frac{df}{dZ}\right),\\ y+\frac{1}{2}\left(\lambda\frac{df}{dz}-\nu\frac{df}{dx}\right)&=Y-\frac{1}{2}\left(\lambda\frac{df}{dZ}-\nu\frac{df}{dX}\right),\\ z+\frac{1}{2}\left(\mu\frac{df}{dx}-\lambda\frac{df}{dy}\right)&=Z-\frac{1}{2}\left(\mu\frac{df}{dX}-\lambda\frac{df}{dY}\right),\end{aligned}\right.\tag{3}\]
et la substitution \(S'\) par les relations analogues
\[\EqKey{or-eq-276-4}\left\{\begin{aligned}X+\frac{1}{2}\left(\nu'\frac{df}{dY}-\mu'\frac{df}{dZ}\right)&=U-\frac{1}{2}\left(\nu'\frac{df}{dV}-\mu'\frac{df}{dW}\right),\\ Y+\frac{1}{2}\left(\lambda'\frac{df}{dZ}-\nu'\frac{df}{dX}\right)&=V-\frac{1}{2}\left(\lambda'\frac{df}{dW}-\nu'\frac{df}{dU}\right),\\ Z+\frac{1}{2}\left(\mu'\frac{df}{dX}-\lambda'\frac{df}{dY}\right)&=W-\frac{1}{2}\left(\mu'\frac{df}{dU}-\lambda'\frac{df}{dV}\right),\end{aligned}\right.\tag{4}\]
de sorte que \(SS'\) s'obtienne, en éliminant \(X\), \(Y\), \(Z\), et exprimant \(x\), \(y\), \(z\) en \(U\), \(V\), \(W\).

\NFolio{HM54}{209}Posons ensuite, pour abréger,
\[\begin{aligned}\pi&=\lambda x+\mu y+\nu z,&\varpi&=\lambda X+\mu Y+\nu Z,&\Pi&=\lambda U+\mu V+\nu W,\\ \pi'&=\lambda'x+\mu'y+\nu'z,&\varpi'&=\lambda'X+\mu'Y+\nu'Z,&\Pi'&=\lambda'U+\mu'V+\nu'W,\\ \varphi&=Lx+My+Nz,&\psi&=LX+MY+NZ,&\Phi&=LU+MV+NW;\end{aligned}\]
nous obtiendrons immédiatement la relation
\[\pi'+\varphi=\varpi'-\psi,\]
en ajoutant les équations \Go{or-eq-276-3}{(3)} respectivement multipliées, la première par \(\lambda'\), la seconde par \(\mu'\) et la troisième par \(\nu'\). Si l'on opère de même sur les équations \Go{or-eq-276-4}{(4)} avec \(\lambda\), \(\mu\), \(\nu\), il viendra
\[\varpi-\psi=\Pi+\Phi.\]
Or on a à la fois
\[\begin{aligned}\pi&=\varpi,\\ \varpi'&=\Pi';\end{aligned}\]
on en conclut la relation proposée, savoir:
\[\pi+\pi'+\varphi=\Pi+\Pi'+\Phi.\]

\Head{VI.}
La substitution composée \(SS'\) peut être définie par trois relations linéaires entre \(\pi\), \(\pi'\), \(\varphi\) et \(\Pi\), \(\Pi'\), \(\Phi\). Posons, à cet effet,
\[\gamma'=g(\lambda',\mu',\nu')\]
et
\[\begin{aligned}(1-\gamma')\pi&=p,&(1-\gamma)\Pi'&=-P,\\ (1-\gamma)\pi'+2(1+\Gamma)\pi&=q,&(1-\gamma')\Pi+2(1+\Gamma)\Pi'&=-Q,\\ 2(\pi+\pi'+\varphi)&=r,&2(\Pi+\Pi'+\Phi)&=-R;\end{aligned}\]
on aura les équations suivantes:
\[\begin{aligned}p&=Q-R,\\ q&=P-R,\\ r&=-R.\end{aligned}\]

Nous remarquerons encore le résultat de la substitution des \NFolio{HM54}{210}variables \(\pi\), \(\pi'\), \(\varphi\) aux variables \(x\), \(y\), \(z\) dans la forme ternaire proposée. En posant en premier lieu
\[\begin{aligned}\lambda x+\mu y+\nu z&=\pi,\\ \lambda'x+\mu'y+\nu'z&=\pi',\\ Lx+My+Nz&=\varphi,\end{aligned}\]
on a identiquement
\[f(x,y,z)f(l,m,n)=\varphi^2-\gamma'\pi^2+2\Gamma\pi\pi'-\gamma\pi^2\Sic{28}.\]
On trouvera encore
\[g(x,y,z)=\Delta f(l,m,n)\zeta^2+\gamma\xi^2+2\Gamma\xi\eta+\gamma'\eta^2,\]
en employant la substitution transposée
\[\begin{aligned}x&=\lambda\xi+\lambda'\eta+L\zeta,\\ y&=\mu\xi+\mu'\eta+M\zeta,\\ z&=\nu\xi+\nu'\eta+N\zeta.\end{aligned}\]
D'ailleurs, la forme
\[\begin{vmatrix}\gamma,&\gamma',&\Delta f(l,m,n)\\ 0,&0,&\Gamma\end{vmatrix}\]
est l'adjointe de
\[\begin{vmatrix}-\gamma',&-\gamma,&1\\ 0,&0,&\Gamma\end{vmatrix}.\]

\Head{\SecKey{3-i281}VII.}
Les propositions précédentes peuvent être présentées sous un autre point de vue, comme se rattachant à la théorie de la composition des formes. Elles nous semblent offrir, en effet, les premiers exemples de l'extension de la théorie, donnée par M. Gauss pour les formes binaires, aux formes quadratiques d'un plus grand nombre d'indéterminées. Concevons qu'au lieu des formules \Go{or-eq-261-1}{(1)} on prenne les suivantes, où l'on a supprimé le dénominateur et introduit une nouvelle indéterminée \(\rho\), de sorte qu'elles deviennent homogènes relativement à \(\lambda\), \(\mu\), \(\nu\), \(\rho\), savoir:
\[\begin{aligned}x&=(\rho^2+\gamma)X+\rho\left(\mu\frac{df}{dZ}-\nu\frac{df}{dY}\right)-\frac{d\gamma}{d\lambda}\Pi,\\ y&=(\rho^2+\gamma)Y+\rho\left(\nu\frac{df}{dX}-\lambda\frac{df}{dZ}\right)-\frac{d\gamma}{d\mu}\Pi,\\ z&=(\rho^2+\gamma)Z+\rho\left(\lambda\frac{df}{dY}-\mu\frac{df}{dX}\right)-\frac{d\gamma}{d\nu}\Pi;\end{aligned}\] \NFolio{HM54}{211}on aura
\[f(x,y,z)=f(X,Y,Z)[\rho^2-g(\lambda,\mu,\nu)]^2.\]
Ainsi toute forme ternaire est composée d'elle-même et du carré de la forme quaternaire \(\rho^2-g(\lambda,\mu,\nu)\). Nous joindrons à ce théorème les résultats suivants, qui dépendent des mêmes principes. Faisons, pour abréger,
\[\begin{aligned}\xi&=\mu Z-\nu Y,\\ \eta&=\nu X-\lambda Z,\\ \zeta&=\lambda Y-\mu X,\\ \mathfrak{G}&=\lambda\frac{dg}{dX}+\mu\frac{dg}{dY}+\nu\frac{dg}{dZ};\end{aligned}\]
la substitution
\[\begin{aligned}x&=(\rho^2+\gamma)X+\rho\frac{df}{d\xi}-\lambda\mathfrak{G},\\ y&=(\rho^2+\gamma)Y+\rho\frac{df}{d\eta}-\mu\mathfrak{G},\\ z&=(\rho^2+\gamma)Z+\rho\frac{df}{d\zeta}-\nu\mathfrak{G}\end{aligned}\]
donnera identiquement
\[g(x,y,z)=g(X,Y,Z)[\rho^2-g(\lambda,\mu,\nu)]^2.\]
Soit encore
\[\begin{gathered}\mathfrak{F}=\lambda\frac{df}{dX}+\mu\frac{df}{dY}+\nu\frac{df}{dZ},\\ \varphi=f(\lambda,\mu,\nu).\end{gathered}\]
En posant
\[\begin{aligned}x&=(\varphi+\Delta\rho^2)X+\rho\frac{dg}{d\xi}-\lambda\mathfrak{F},\\ y&=(\varphi+\Delta\rho^2)Y+\rho\frac{dg}{d\eta}-\mu\mathfrak{F},\\ z&=(\varphi+\Delta\rho^2)Z+\rho\frac{dg}{d\zeta}-\nu\mathfrak{F},\end{aligned}\]
on aura
\[f(x,y,z)=f(X,Y,Z)[\Delta\rho^2-f(\lambda,\mu,\nu)]^2.\]

Ce dernier résultat, conséquence immédiate du précédent, offre sous une forme analytique nouvelle les expressions générales des substitutions semblables pour les formes ternaires; on les déduira sans peine, d'ailleurs, des formules \Go{or-eq-261-1}{(1)}. Enfin, on trouvera
\[g(x,y,z)=g(X,Y,Z)[\Delta\rho^2-f(\lambda,\mu,\nu)]^2,\] \NFolio{HM54}{212}en employant la substitution
\[\begin{aligned}x&=(\varphi+\Delta\rho^2)X+\rho\left(\mu\frac{dg}{dZ}-\nu\frac{dg}{dY}\right)-\frac{d\varphi}{d\lambda}\Pi,\\ y&=(\varphi+\Delta\rho^2)Y+\rho\left(\nu\frac{dg}{dX}-\lambda\frac{dg}{dZ}\right)-\frac{d\varphi}{d\mu}\Pi,\\ z&=(\varphi+\Delta\rho^2)Z+\rho\left(\lambda\frac{dg}{dY}-\mu\frac{dg}{dX}\right)-\frac{d\varphi}{d\nu}\Pi.\end{aligned}\]

\Head{\SecKey{3-i284}\HeadMark{3-h284}{VIII}VIII.}
L'étude des formes quaternaires de déterminant carré, qui viennent se présenter dans les théorèmes précédents, savoir:
\[\rho^2-g(\lambda,\mu,\nu)\quad\text{ et }\quad\Delta\rho^2-f(\lambda,\mu,\nu),\]
conduira à d'importantes notions arithmétiques. Dans un autre travail nous essayerons d'approfondir la nature de ces formes, qui nous paraissent devoir offrir une nouvelle application de l'idée ingénieuse des \emph{nombres idéaux} de M. Kummer. Elles donnent lieu effectivement aux théorèmes de composition que nous allons énoncer, et dont on trouvera sans peine la démonstration par ce qui précède. Posons
\[\begin{aligned}\mathfrak{L}&=\lambda\rho'+\lambda'\rho+L,\\ \mathfrak{M}&=\mu\rho'+\mu'\rho+M,\\ \mathfrak{N}&=\nu\rho'+\nu'\rho+N,\\ \mathfrak{R}&=\rho\rho'+\Gamma,\end{aligned}\]
où \(L\), \(M\), \(N\), \(\Gamma\) ont la signification donnée (§ \Go{or-3-i273}{V}). On aura identiquement
\[\mathfrak{R}^2-g(\mathfrak{L},\mathfrak{M},\mathfrak{N})=[\rho^2-g(\lambda,\mu,\nu)][\rho'^2-g(\lambda',\mu',\nu')].\]

En second lieu, faisons
\[\begin{aligned}\mathfrak{L}&=\lambda\rho'+\frac{1}{2}\left(\mu'\frac{df}{d\nu}-\nu'\frac{df}{d\mu}\right)+\frac{1}{2}\frac{dg}{d\lambda'}\rho,\\ \mathfrak{M}&=\mu\rho'+\frac{1}{2}\left(\nu'\frac{df}{d\lambda}-\lambda'\frac{df}{d\nu}\right)+\frac{1}{2}\frac{dg}{d\mu'}\rho,\\ \mathfrak{N}&=\nu\rho'+\frac{1}{2}\left(\lambda'\frac{df}{d\mu}-\mu'\frac{df}{d\lambda}\right)+\frac{1}{2}\frac{dg}{d\nu'}\rho,\\ \mathfrak{R}&=\rho\rho'+\lambda\lambda'+\mu\mu'+\nu\nu';\end{aligned}\] \NFolio{HM54}{213}on aura
\[\Delta\mathfrak{R}^2-f(\mathfrak{L},\mathfrak{M},\mathfrak{N})=[\Delta\rho^2-f(\lambda,\mu,\nu)][\rho'^2-g(\lambda',\mu',\nu')].\]

Ces deux théorèmes comprennent, comme cas particuliers, ceux d'Euler et de Lagrange, sur le produit de deux sommes de quatre carrés, ou de deux fonctions de la forme
\[x^2+ay^2+bz^2+abu^2.\]

\Head{\SecKey{3-i288}IX.}
Nous avons déjà dit qu'en désignant par \(S\) et \(S'\) deux substitutions semblables quelconques on ne pouvait avoir la relation
\[SS'=S'S\]
qu'en supposant \(S\) et \(S'\) exprimables par les puissances d'une même substitution. C'est ce qu'on peut établir de la manière suivante:

D'après le théorème du § V, si l'on désigne par \(\lambda\), \(\mu\), \(\nu\); \(\lambda'\), \(\mu'\), \(\nu'\) les quantités qui déterminent les substitutions \(S\) et \(S'\), et par \(\mathfrak{L}\), \(\mathfrak{M}\), \(\mathfrak{N}\) celles qui déterminent la substitution composée \(S\), \(S'\)\Sic{29}, on aura
\[\begin{aligned}\mathfrak{L}&=\frac{\lambda+\lambda'+L}{1+\Gamma},\\ \mathfrak{M}&=\frac{\mu+\mu'+M}{1+\Gamma},\\ \mathfrak{N}&=\frac{\nu+\nu'+N}{1+\Gamma}.\end{aligned}\]
Cela étant, si l'on permute simultanément \(\lambda\) et \(\lambda'\), \(\mu\) et \(\mu'\), \(\nu\) et \(\nu'\) de manière à obtenir les quantités analogues à \(\mathfrak{L}\), \(\mathfrak{M}\), \(\mathfrak{N}\) pour la substitution \(S'S\), on trouvera immédiatement que ces quantités ne diffèrent des précédentes que par les signes de \(L\), \(M\), \(N\). La condition \(SS'=S'S\) entraîne donc les relations
\[L=0,\quad M=0,\quad N=0\]
et, par suite, celles-ci:
\[l=0,\quad m=0,\quad n=0,\]
puisque le déterminant relatif aux trois fonctions linéaires \(L\), \(M\), \(N\) \NFolio{HM54}{214}est essentiellement différent de zéro. Or les valeurs de \(l\), \(m\), \(n\) font voir que \(\lambda\), \(\mu\), \(\nu\) sont aussi respectivement proportionnelles à \(\lambda'\), \(\mu'\), \(\nu'\); la proposition annoncée revient donc à celle-ci:

\emph{Toutes les substitutions semblables où \(\lambda\), \(\mu\), \(\nu\) sont proportionnels à trois nombres constants se réduisent aux puissances d'une seule substitution.}

Pour le faire voir, observons en premier lieu que ces quantités \(\lambda\), \(\mu\), \(\nu\) ont nécessairement des valeurs \emph{rationnelles}, si la substitution est à coefficients entiers. Nous pouvons donc supposer en général
\[\lambda=k\alpha,\quad \mu=k\beta,\quad \nu=k\gamma,\]
\(\lambda\), \(\mu\), \(\nu\)\Sic{30} étant trois entiers constants sans diviseurs communs, et \(k\) un facteur rationnel arbitraire. Cela posé, prenons six autres membres\Sic{31} \(\alpha'\), \(\beta'\), \(\gamma'\); \(\alpha''\), \(\beta''\), \(\gamma''\), de telle sorte que le déterminant du système
\[\begin{vmatrix}\alpha&\beta&\gamma\\ \alpha'&\beta'&\gamma'\\ \alpha''&\beta''&\gamma''\end{vmatrix}\]
soit l'unité; en faisant
\[\begin{aligned}\alpha x+\beta y+\gamma z&=u,\\ \alpha'x+\beta'y+\gamma'z&=v,\\ \alpha''x+\beta''y+\gamma''z&=w,\end{aligned}\]
la forme ternaire proposée \(f(x,y,z)\) se changera en une forme équivalente que nous désignerons par \(F(u,v,w)\) et dont les substitutions semblables se déduiront immédiatement de celles de la proposée. Désignons, en effet, spécialement par \(S\) les transformations semblables de \(f\), où \(\alpha\), \(\beta\), \(\gamma\) sont supposés constants; \(k\) étant seul variable, les transformations semblables correspondantes de \(F\) seront données par la formule symbolique
\[\Sigma S\Sigma^{-1},\]
où \(\Sigma\) est la substitution employée ci-dessus, entre les variables \(x\), \(y\), \(z\) et \(u\), \(v\), \(w\). Or il suffira de prouver que \(\Sigma S\Sigma^{-1}\) est de la forme \(T^n\); car de l'équation
\[\Sigma S\Sigma^{-1}=T^n\]
on tirera, comme on le voit, bien facilement
\[S=\Sigma^{-1}T^n\Sigma=(\Sigma^{-1}T\Sigma)^n.\]

\NFolio{HM54}{215}Or, comme nous l'avons remarqué dans notre premier article, les transformations semblables de \(F(u,v,w)\), données par la formule \(\Sigma S\Sigma^{-1}\), sont caractérisées en ce que la fonction linéaire que ces transformations reproduisent est simplement la variable \(u\). Appliquant donc cette forme \(F\) aux formules générales \Go{or-eq-261-1}{(1)}, nous y devrons faire \(\mu\) et \(\nu\) nuls, pour en déduire l'expression particulière des transformations \(\Sigma S\Sigma^{-1}\). On trouvera ainsi, en supposant \(F(u,\penalty300 v,\penalty300 w)=\begin{pmatrix}A,\penalty300 &A',\penalty300 &A''\\ B,\penalty300 &B',\penalty300 &B''\end{pmatrix}\) et l'adjointe \(=\begin{pmatrix}\mathfrak{A},\penalty300 &\mathfrak{A}',\penalty300 &\mathfrak{A}''\\ \mathfrak{B},\penalty300 &\mathfrak{B}',\penalty300 &\mathfrak{B}''\end{pmatrix}\),
\[\begin{aligned}u&=U,\\ v&=\frac{(1-2B\lambda+\mathfrak{A}\lambda^2)V-2A''\lambda W-2(B'\lambda+\mathfrak{B}''\lambda^2)U}{1-\mathfrak{A}\lambda^2},\\ w&=\frac{2A'\lambda V+(1+2B\lambda+\mathfrak{A}\lambda^2)W+2(B''\lambda-\mathfrak{B}'\lambda^2)U}{1-\mathfrak{A}\lambda^2};\end{aligned}\]
et c'est là le type des substitutions que nous devons ramener à la forme \(T^n\). Observons à cet effet qu'en y supposant nulles les variables \(u\) et \(U\), elles doivent fournir les substitutions semblables de la forme binaire
\[A'v^2+2Bvw+A''w^2.\]
Cela nous conduit à faire
\[\frac{1+\mathfrak{A}\lambda^2}{1-\mathfrak{A}\lambda^2}=p,\quad\frac{2\lambda}{1-\mathfrak{A}\lambda^2}=q,\]
\(p\) et \(q\) vérifiant l'équation
\[p^2-\mathfrak{A}q^2=1.\]
Or il vient ainsi
\[\begin{aligned}u&=U,\\ v&=(p-Bq)V-A''qW-\left(B'q+\frac{(p-1)\mathfrak{B}''}{\mathfrak{A}}\right)U,\\ w&=A'qV+(p+Bq)W+\left(B''q-\frac{(p-1)\mathfrak{B}'}{\mathfrak{A}}\right)U;\end{aligned}\]
d'où l'on tire
\[\begin{aligned}&\mathfrak{A}w-\mathfrak{B}'u+(B''u+A'v+Bw)\sqrt{\mathfrak{A}}\\ &\quad=(p+q\sqrt{\mathfrak{A}})[\mathfrak{A}W-\mathfrak{B}'U+(B''U+A'V+BW)\sqrt{\mathfrak{A}}]\end{aligned}\]
et
\[\begin{aligned}&\mathfrak{A}w-\mathfrak{B}'u-(B''u+A'v+Bw)\sqrt{\mathfrak{A}}\\ &\quad=(p-q\sqrt{\mathfrak{A}})[\mathfrak{A}W-\mathfrak{B}'U-(B''U+A'V+BW)\sqrt{\mathfrak{A}}].\end{aligned}\] \NFolio{HM54}{216}Mais on sait qu'on peut faire
\[p+q\sqrt{\mathfrak{A}}=(P+Q\sqrt{\mathfrak{A}})^n,\]
les entiers \(P\) et \(Q\) étant les moindres nombres qui vérifient la condition
\[P^2-\mathfrak{A}Q^2=1.\]
La substitution considérée étant donc définie par les équations
\[u=U,\]
\[\begin{aligned}&\mathfrak{A}w-\mathfrak{B}'u+(B''u+A'v+Bw)\sqrt{\mathfrak{A}}\\ &\quad=(P+Q\sqrt{\mathfrak{A}})^n[\mathfrak{A}W-\mathfrak{B}'U+(B''U+A'V+BW)\sqrt{\mathfrak{A}}],\\ &\mathfrak{A}w-\mathfrak{B}'u-(B''u+A'v+Bw)\sqrt{\mathfrak{A}}\\ &\quad=(P-Q\sqrt{\mathfrak{A}})^n[\mathfrak{A}W-\mathfrak{B}'U-(B''U+A'V+BW)\sqrt{\mathfrak{A}}],\end{aligned}\]
il est évident qu'elle résulte de la substitution particulière pour laquelle \(n=1\), prise \(n\) fois successivement.

\Head{X.}
L'expression générale des transformations semblables donnée au § I peut être présentée sous une forme analytique bien différente, en cherchant à mettre en évidence les fonctions qui se reproduisent à un facteur constant près, comme nous venons d'être conduit à le faire. On y parvient aisément de la manière suivante:

Désignons par \(\lambda'\), \(\mu'\), \(\nu'\) trois quantités entièrement arbitraires, et employons les mêmes notations qu'au § V, pour désigner des expressions analytiques de même forme, savoir:
\[\begin{aligned}\pi&=\lambda x+\mu y+\nu z,&\Pi&=\lambda X+\mu Y+\nu Z,\\ \pi'&=\lambda'x+\mu'y+\nu'z,&\Pi'&=\lambda'X+\mu'Y+\nu'Z,\\ \varphi&=Lx+My+Nz,&\Phi&=LX+MY+NZ;\end{aligned}\]
nous trouverons d'abord, en ajoutant les équations \Go{or-eq-261-1}{(1)}, après les avoir respectivement multipliées par \(\lambda'\), \(\mu'\), \(\nu'\),
\[(1-\gamma)\pi'=(1+\gamma)\Pi'-2\Phi-2\Gamma\Pi.\]

\NFolio{HM54}{217}En second lieu, nous déduirons des équations \Go{or-eq-262-2}{(2)} les suivantes:
\[\begin{aligned}(1-\gamma)\left(\mu\frac{df}{dz}-\nu\frac{df}{dy}\right)&=(1+\gamma)\left(\mu\frac{df}{dZ}-\nu\frac{df}{dY}\right)+4\gamma X-2\frac{d\gamma}{d\lambda}\Pi,\\ (1-\gamma)\left(\nu\frac{df}{dx}-\lambda\frac{df}{dz}\right)&=(1+\gamma)\left(\nu\frac{df}{dX}-\lambda\frac{df}{dZ}\right)+4\gamma Y-2\frac{d\gamma}{d\mu}\Pi,\\ (1-\gamma)\left(\lambda\frac{df}{dy}-\mu\frac{df}{dx}\right)&=(1+\gamma)\left(\lambda\frac{df}{dY}-\mu\frac{df}{dX}\right)+4\gamma Z-2\frac{d\gamma}{d\nu}\Pi.\end{aligned}\]
Puis, en les ajoutant après les avoir multipliées, la première par \(\lambda'\), la seconde par \(\mu'\), la troisième par \(\nu'\), il viendra
\[(1-\gamma)\varphi=(1+\gamma)\Phi-2\gamma\Pi'+2\Gamma\Pi.\]
Ainsi, l'introduction des quantités arbitraires \(\lambda'\), \(\mu'\), \(\nu'\) nous conduit à cette transformation remarquable des équations \Go{or-eq-261-1}{(1)}, savoir:
\[\begin{aligned}\pi&=\Pi,\\ (1-\gamma)\pi'&=-2\Gamma\Pi+(1+\gamma)\Pi'-2\Phi,\\ (1-\gamma)\varphi&=2\Gamma\Pi-2\gamma\Pi'+(1+\gamma)\Phi;\end{aligned}\]
et nous en conclurons en dernier lieu les relations suivantes, auxquelles nous voulions parvenir et qu'on vérifiera facilement:
\[\begin{aligned}\pi&=\Pi,\\ \gamma\pi'-\Gamma\pi+\varphi\sqrt{\gamma}&=\frac{1-\sqrt{\gamma}}{1+\sqrt{\gamma}}(\gamma\Pi'-\Gamma\Pi+\Phi\sqrt{\gamma}),\\ \gamma\pi'-\Gamma\pi-\varphi\sqrt{\gamma}&=\frac{1+\sqrt{\gamma}}{1-\sqrt{\gamma}}(\gamma\Pi'-\Gamma\Pi-\Phi\sqrt{\gamma}).\end{aligned}\]

Il est digne de remarque que les coefficients de la forme ternaire, les quantités \(\lambda\), \(\mu\), \(\nu\), qui définissent la substitution par laquelle cette forme se change en elle-même, et enfin les quantités entièrement arbitraires \(\lambda'\), \(\mu'\), \(\nu'\) ne figurent plus dans les coefficients de ces nouvelles relations que par les deux constantes \(\gamma\) et \(\Gamma\).

\Head{XI.}
Les théorèmes de compositions relatifs aux formes quaternaires
\[\rho^2-g(\lambda,\mu,\nu)\quad\text{ et }\quad\Delta\rho^2-f(\lambda,\mu,\nu),\]
donnés au § \Go{or-3-i284}{VIII}, ont été déduits des expressions générales pour \NFolio{HM54}{218}les transformations semblables des formes ternaires. Réciproquement, on peut obtenir ces expressions générales comme conséquence des théorèmes du § \Go{or-3-i284}{VIII} par la méthode suivante:

Considérons le produit des trois facteurs
\[[\rho^2-g(\lambda,\mu,\nu)][\rho'^2-g(\lambda',\mu',\nu')][\rho''^2-g(\lambda'',\mu'',\nu'')],\]
mis sous la forme
\[\mathfrak{R}^2-g(\mathfrak{L},\mathfrak{M},\mathfrak{N}).\]
Pour obtenir les valeurs de \(\mathfrak{L}\), \(\mathfrak{M}\), \(\mathfrak{N}\), \(\mathfrak{R}\) nous poserons
\[\delta=\begin{vmatrix}\lambda&\lambda'&\lambda''\\ \mu&\mu'&\mu''\\ \nu&\nu'&\nu''\end{vmatrix},\quad\begin{aligned}l&=\mu'\nu''-\nu'\mu'',&l'&=\mu''\nu-\nu''\mu,&l''&=\mu\nu'-\nu\mu',\\ m&=\nu'\lambda''-\lambda'\nu'',&m'&=\nu''\lambda-\lambda''\nu,&m''&=\nu\lambda'-\lambda\nu',\\ n&=\lambda'\mu''-\mu'\lambda'',&n'&=\lambda''\mu-\mu''\lambda,&n''&=\lambda\mu'-\mu\lambda';\end{aligned}\]
\[\begin{aligned}L&=\frac{1}{2}\frac{df}{dl},&L'&=\frac{1}{2}\frac{df'}{dl'},&L''&=\frac{1}{2}\frac{df''}{dl''},\\ M&=\frac{1}{2}\frac{df}{dm},&M'&=\frac{1}{2}\frac{df'}{dm'},&M''&=\frac{1}{2}\frac{df''}{dm''},\\ N&=\frac{1}{2}\frac{df}{dn},&N'&=\frac{1}{2}\frac{df'}{dn'},&N''&=\frac{1}{2}\frac{df''}{dn''};\end{aligned}\]
\[\begin{aligned}\Gamma&=\frac{1}{2}\left(\lambda''\frac{d\gamma'}{d\lambda'}+\mu''\frac{d\gamma'}{d\mu'}+\nu''\frac{d\gamma'}{d\nu'}\right),\\ \Gamma'&=\frac{1}{2}\left(\lambda\frac{d\gamma''}{d\lambda''}+\mu\frac{d\gamma''}{d\mu''}+\nu\frac{d\gamma''}{d\nu''}\right),\\ \Gamma''&=\frac{1}{2}\left(\lambda'\frac{d\gamma}{d\lambda}+\mu'\frac{d\gamma}{d\mu}+\nu'\frac{d\gamma}{d\nu}\right),\end{aligned}\]
où l'on a mis, pour abréger,
\[f,\ f',\ f'';\quad\gamma,\ \gamma',\ \gamma''\]
pour
\[f(l,m,n),\ f(l',m',n'),\ f(l'',m'',n'');\quad g(\lambda,\mu,\nu),\ g(\lambda',\mu',\nu'),\ g(\lambda'',\mu'',\nu'').\]
Cela étant, on aura les expressions suivantes:
\[\begin{aligned}\mathfrak{L}&=(\rho\rho'\lambda''+\rho'\rho''\lambda+\rho''\rho\lambda')+(\rho L-\rho'L'+\rho''L'')+(\lambda\Gamma-\lambda'\Gamma'+\lambda''\Gamma''),\\ \mathfrak{M}&=(\rho\rho'\mu''+\rho'\rho''\mu+\rho''\rho\mu')+(\rho M-\rho'M'+\rho''M'')+(\mu\Gamma-\mu'\Gamma'+\mu''\Gamma''),\\ \mathfrak{N}&=(\rho\rho'\nu''+\rho'\rho''\nu+\rho''\rho\nu')+(\rho N-\rho'N'+\rho''N'')+(\nu\Gamma-\nu'\Gamma'+\nu''\Gamma''),\\ \mathfrak{R}&=(\rho\rho'\rho''+\rho\Gamma+\rho'\Gamma'+\rho''\Gamma''+\Delta\delta).\end{aligned}\]
Maintenant faisons
\[\lambda''=-\lambda,\quad\mu''=-\mu,\quad\nu''=-\nu,\quad\rho''=\rho;\] \NFolio{HM54}{219}on aura
\[\begin{aligned}L&=L'',&L'&=0,\\ \Gamma&=-\Gamma'',&\Gamma'&=-g(\lambda,\mu,\nu);\end{aligned}\]
et, le déterminant \(\delta\) s'évanouissant, la valeur de \(\mathfrak{R}\) deviendra
\[\mathfrak{R}=\rho'[\rho^2-g(\lambda,\mu,\nu)].\]
L'équation
\[\mathfrak{R}^2-g(\mathfrak{L},\mathfrak{M},\mathfrak{N})=[\rho^2-g(\lambda,\mu,\nu)][\rho'^2-g(\lambda',\mu',\nu')][\rho''^2-g(\lambda'',\mu'',\nu'')]\]
se réduisant donc à la suivante:
\[\rho'^2[\rho^2-g(\lambda,\mu,\nu)]^2-g(\mathfrak{L},\mathfrak{M},\mathfrak{N})=[\rho^2-g(\lambda,\mu,\nu)]^2[\rho'^2-g(\lambda',\mu',\nu')],\]
donnera
\[g(\mathfrak{L},\mathfrak{M},\mathfrak{N})=g(\lambda',\mu',\nu')[\rho^2-g(\lambda,\mu,\nu)]^2,\]
et l'on en conclura
\[g\left(\frac{\mathfrak{L}}{\mathfrak{R}},\frac{\mathfrak{M}}{\mathfrak{R}},\frac{\mathfrak{N}}{\mathfrak{R}}\right)=g\left(\frac{\lambda'}{\rho'},\frac{\mu'}{\rho'},\frac{\nu'}{\rho'}\right).\]
D'ailleurs on obtient pour \(\mathfrak{L}\), \(\mathfrak{M}\), \(\mathfrak{N}\) les expressions suivantes:
\[\begin{aligned}\mathfrak{L}&=(\rho^2+\gamma)\lambda'+2\rho L-2\lambda\Gamma'',\\ \mathfrak{M}&=(\rho^2+\gamma)\mu'+2\rho M-2\mu\Gamma'',\\ \mathfrak{N}&=(\rho^2+\gamma)\nu'+2\rho N-2\nu\Gamma'';\end{aligned}\]
de sorte que l'on retrouve ainsi l'un des théorèmes donnés au § \Go{or-3-i281}{VII}. Mais il y a une autre conséquence à déduire des considérations précédentes.

Nommons respectivement \(S\), \(S'\), \(S''\) les transformations semblables de la forme ternaire \(f\), qui sont définies par les quantités \(\frac{\lambda}{\rho}\), \(\frac{\mu}{\rho}\), \(\frac{\nu}{\rho}\); \(\frac{\lambda'}{\rho'}\), \(\frac{\mu'}{\rho'}\), \(\frac{\nu'}{\rho'}\); \(\frac{\lambda''}{\rho''}\), \(\frac{\mu''}{\rho''}\), \(\frac{\nu''}{\rho''}\); les quantités analogues par lesquelles sera déterminée la substitution composée \(SS'S''\) seront évidemment \(\frac{\mathfrak{L}}{\mathfrak{R}}\), \(\frac{\mathfrak{M}}{\mathfrak{R}}\), \(\frac{\mathfrak{N}}{\mathfrak{R}}\). Or l'hypothèse admise précédemment, savoir:
\[\frac{\lambda''}{\rho''}=-\frac{\lambda}{\rho},\quad\frac{\mu''}{\rho''}=-\frac{\mu}{\rho},\quad\frac{\nu''}{\rho''}=-\frac{\nu}{\rho},\]
revient à supposer la substitution \(S''\) l'inverse de la substitution \(S\) (\emph{voir} § \Go{or-3-i270}{IV}): donc toute substitution, telle que
\[SS'S^{-1},\] \NFolio{HM54}{220}se tire de \(S'\), en y remplaçant \(\frac{\lambda'}{\rho'}\), \(\frac{\mu'}{\rho'}\), \(\frac{\nu'}{\rho'}\) par trois fonctions linéaires de ces quantités qui donnent précisément une transformation en elle-même de la forme adjointe.

\ShortRule
\Head{\HeadMark{3-h304}{SECONDE PARTIE}SECONDE PARTIE.}
Nous venons de résumer tout ce que nous avons pu jusqu'à présent tirer de l'étude algébrique des formules générales de substitution par lesquelles une forme ternaire quelconque se change en elle-même. Si nous nous sommes un peu étendus sur ces considérations, c'est dans l'espoir de les lier un jour par de nouvelles recherches à l'étude arithmétique des substitutions semblables, que nous avons entreprises\Sic{32} sous un point de vue si différent en le faisant dépendre de la réduction continuelle d'une forme ternaire définie à paramètres variables. Afin qu'on puisse mieux saisir ce qu'il y a de général dans ce point de vue, nous réunirons ici les deux questions de l'équivalence des formes décomposables en facteurs linéaires, et de l'équivalence des formes quadratiques indéfinies, traitées par le même principe arithmétique. Dans d'autres Mémoires nous donnerons les démonstrations des théorèmes que nous allons énoncer, désirant surtout en ce moment appeler l'attention du lecteur sur l'identité de la méthode appliquée à des genres de formes d'une nature si différente.

\Head{I.}
Deux formes sont dites \emph{équivalentes} lorsqu'on peut obtenir l'une d'elles en faisant dans l'autre une substitution linéaire et homogène, à coefficients entiers et au déterminant \emph{un}. C'est en cela du moins que consiste l'\emph{équivalence arithmétique}. En admettant des quantités quelconques pour les coefficients de la substitution, on aura la notion de ce qu'on peut appeler l'\emph{équivalence algébrique}. Dans le cas des formes quadratiques à un nombre quelconque \(n\) d'indéterminées, et des formes du \(n^{\text{ième}}\) degré, décomposables en \NFolio{HM54}{221}\(n\) facteurs linéaires, un seul et même fait analytique très simple déroule\Sic{33} de cette notion. Ces formes, en effet, sont toujours algébriquement équivalentes; les premières comme réductibles à une somme de \(n\) carrés \(x_0^2+x_1^2+\ldots+x_{n-1}^2\), les secondes comme réductibles à un produit de \(n\) variables \(x_0\), \(x_1\), \(x_2\), \(\ldots\), \(x_{n-1}\). De là résulte, pour ces deux genres de formes, l'existence d'un seul \emph{invariant}, c'est-à-dire d'une seule fonction des coefficients, qui la\Sic{34} reproduit dans une transformée obtenue par une substitution algébrique, multipliée par une puissance donnée du déterminant de cette substitution. S'il s'agit d'une forme quadratique à \(n\) indéterminées \(f(x_0,\penalty300 x_1,\penalty300 \ldots,\penalty300 x_{n-1})\), nous définirons cet invariant comme le déterminant du système linéaire
\[\frac{1}{2}\frac{df}{dx_0},\quad\frac{1}{2}\frac{df}{dx_1},\quad\frac{1}{2}\frac{df}{dx_2},\quad\ldots,\quad\frac{1}{2}\frac{df}{dx_{n-1}}.\]

Pour une forme décomposable en facteurs linéaires
\[F=u_0u_1u_2\ldots u_{n-1},\]
où l'on suppose
\[u_i=a_ix_0+b_ix_1+c_ix_2+\ldots+k_ix_{n-1},\]
nous le définirons comme le carré du déterminant relatif aux fonctions
\[u_0,\quad u_1,\quad u_2,\quad\ldots,\quad u_{n-1}.\]

Dans ces deux cas l'invariant, que nous désignerons par \(\Delta\), se reproduira dans toute transformée, multiplié par le carré du déterminant de la substitution.

\Head{II.}
On peut particulariser la nature de l'équivalence algébrique de deux formes, en exigeant que les coefficients de la substitution soient des quantités réelles. Sous ce point de vue, les formes dont nous nous occupons n'offrent plus une seule espèce chacune, et, en supposant leurs coefficients des quantités réelles, on a les propositions suivantes:

1° Les formes du \(n^{\text{ième}}\) degré, décomposables en \(n\) facteurs linéaires, sont réductibles par des substitutions algébriques réelles, \NFolio{HM54}{222}à \(\frac{1}{2}(n+1)\) ou \(\frac{1}{2}(n+2)\) types distincts, suivant que \(n\) est \emph{impair} ou \emph{pair}. L'un de ces types est encore le produit \(x_0x_1\ldots x_{n-1}\) des variables, et les autres s'obtiendront en groupant deux à deux les indéterminées, et remplaçant successivement le produit des indéterminées d'un même groupe par la somme de leurs carrés. Nous les nommerons en général \emph{types factoriels}, et le nombre des facteurs d'un type, qui seront formés d'une somme de deux carrés, sera l'\emph{indice} de ce type.

2° Les formes quadratiques à \(n\) indéterminées sont réductibles par des substitutions réelles à \(n+1\) types distincts, dont l'un est la somme \(x_0^2+x_1^2+\ldots+x_{n-1}^2\) des carrés des indéterminées, les autres s'en déduisant en faisant précéder du signe \emph{moins} le carré de l'une, de deux, etc. ou de toutes les indéterminées. Nous nommerons \emph{indice} d'un type quadratique le nombre des carrés qui sont ainsi précédés du signe \emph{moins}.

La proposition relative à l'équivalence réelle des formes décomposables en facteurs revient à la notion élémentaire des racines réelles ou imaginaires des équations algébriques; celle qui concerne les formes quadratiques, à la distinction géométrique des diverses courbes ou surfaces du second degré, dans les cas de trois ou quatre indéterminées.

\Head{III.}
Les considérations précédentes impliquent ce théorème: \emph{que deux types différents ne peuvent être identifiés par aucune substitution réelle}; elles conduisent aussi à la recherche des conditions qui doivent être remplies par une forme pour qu'elle soit réductible à un type donné. Pour les formes quadratiques, M. Cauchy a donné l'expression suivante de ces conditions. Soient \(f(x_0,\penalty300 x_1,\penalty300 \ldots,\penalty300 x_{n-1})\) la forme proposée, \(\Delta_i\) l'invariant de la forme à \(i\) indéterminées, qu'on obtient en faisant
\[x_i=0,\quad x_{i+1}=0,\quad x_{i+2}=0,\quad\ldots,\quad x_{n-1}=0;\]
le nombre des termes négatifs de la suite
\[\Delta_1,\quad\frac{\Delta_2}{\Delta_1},\quad\frac{\Delta_3}{\Delta_2},\quad\ldots,\quad\frac{\Delta_n}{\Delta_{n-1}}\] \NFolio{HM54}{223}donnera immédiatement l'indice du type auquel appartient la forme proposée. Le premier terme \(\Delta_1\) est le coefficient de \(x_0^2\), et il faut remarquer que, si l'une des quantités \(\Delta\), \(\Delta_i\), par exemple, vient à s'évanouir, on devra considérer les deux termes \(\frac{\Delta_{i-1}}{\Delta_i}\) et \(\frac{\Delta_i}{\Delta_{i+1}}\)\Sic{35} comme donnant, l'un un signe \emph{plus} et l'autre un signe \emph{moins}. Remarquons qu'en appliquant la même règle à une transformée de \(f\) les quantités \(\Delta_1\), \(\Delta_2\), \(\ldots\) changent toutes en général, mais de manière que le nombre des termes positifs et négatifs de la nouvelle suite soit exactement le nombre des termes positifs et négatifs de l'ancienne.

\Head{IV.}
Un premier point de contact entre la théorie des formes décomposables en facteurs et la théorie des formes quadratiques consiste en ce que la connaissance des caractères propres aux divers types quadratiques, que fournit si simplement la méthode de M. Cauchy, suffit pour arriver à la distinction des types factoriels. Soit, en effet,
\[F=u_0u_1\ldots u_{n-1}\]
la forme proposée, \(u_i\) désignant la même chose qu'au § I; il est aisé de voir que les coefficients de la forme quadratique
\[\varphi=\left(\frac{u_0}{a_0}\right)^2+\left(\frac{u_1}{a_1}\right)^2+\left(\frac{u_2}{a_2}\right)^2+\ldots+\left(\frac{u_{n-1}}{a_{n-1}}\right)^2\]
s'exprimeront rationnellement par ceux de \(F\). \emph{Or le type factoriel de} \(F\) \emph{et le type quadratique de \(\varphi\) ont précisément même indice.} Alors, si\Sic{36} l'un des deux détermine l'autre, j'ajouterai la remarque suivante:

Soit \(\omega\) une fonction rationnelle quelconque des quantités
\[\frac{b}{a},\quad\frac{c}{a},\quad\ldots,\quad\frac{k}{a},\]
et faisons
\[\omega_i=\theta\left(\frac{b_i}{a_i},\frac{c_i}{a_i},\ldots,\frac{k_i}{a_i}\right);\]
quelle que soit l'indéterminée \(z\), les coefficients de la forme
\[f=\frac{1}{z-\omega_0}\left(\frac{u_0}{a_0}\right)^2+\frac{1}{z-\omega_1}\left(\frac{u_1}{a_1}\right)^2+\frac{1}{z-\omega_2}\left(\frac{u_2}{a_2}\right)^2+\ldots+\frac{1}{z-\omega_{n-1}}\left(\frac{u_{n-1}}{a_{n-1}}\right)^2\] \NFolio{HM54}{224}s'exprimeront encore rationnellement par ceux de \(F\), où l'indice du type quadratique auquel appartient cette nouvelle forme sera l'indice du type factoriel de \(F\), augmenté du nombre des quantités \(\omega\) qui sont supérieures à \(z\). Ainsi le nombre des quantités \(\omega\) qui sont comprises entre deux limites \(z_0\) et \(z_1\) sera déterminé par la différence entre l'indice du type quadratique \(f\) pour \(z=z_0\) et l'indice du type quadratique de la même forme pour \(z=z_1\).

\Head{\SecKey{3-i320}V.}
Arrivons maintenant à la question de l'équivalence arithmétique de deux formes décomposables en facteurs, et des transformations semblables de ces formes. Cette recherche, que nous allons rapprocher de celle qui est relative aux formes quadratiques indéfinies, repose sur les principes suivants:

Désignons par \(\operatorname{mod}^2u\) le carré du module d'un facteur linéaire quelconque de \(F\), c'est-à-dire le carré de ce facteur, s'il est \emph{réel}, ou le produit qu'on obtient en le multipliant par le facteur conjugué s'il est \emph{imaginaire}. Nous considérons en même temps avec \(F\) la forme quadratique définie
\[\varphi=\lambda_0^2\operatorname{mod}^2u_0+\lambda_1^2\operatorname{mod}^2u_1+\lambda_2^2\operatorname{mod}^2u_2+\ldots+\lambda_{n-1}^2\operatorname{mod}^2u_{n-1},\]
où les quantités \(\lambda\) sont des indéterminées réelles quelconques auxquelles nous donnerons le nom d'\emph{arguments}, et nous aurons les propositions qui suivent:

1° Concevant qu'on calcule toutes les substitutions propres à réduire \(\varphi\), pour toutes les valeurs des arguments, et qu'on fasse chacune de ces substitutions dans \(F\), on obtiendra ainsi une infinité de transformées dont nous désignerons l'ensemble par le symbole \((F)\). Cela étant, si l'on opère de même sur une autre forme \(F'\), et que \(F\) et \(F'\) soient arithmétiquement équivalentes, \((F)\) et \((F')\) seront \emph{identiques}. L'opération de réduction est faite ici dans le sens que je lui ai donné dans la troisième de mes Lettres à M. Jacobi sur la théorie des nombres.

2° En supposant entiers les coefficients de \(F\), ceux des formes contenues dans \((F)\) le seront pareillement, et auront des limites \NFolio{HM54}{225}déterminées par une seule fonction des coefficients de \(F\), à savoir l'invariant \(\Delta\).

3° Si l'on désigne par \(\mathfrak{F}\) l'une des formes de \((F)\), il n'y aura aucune transformation semblable de \(\mathfrak{F}\) qui ne soit donnée par le calcul arithmétique de \((F)\) tel que nous l'avons défini.

4° Toutes les formes \(F\), à coefficients entiers et de même invariant \(\Delta\), sont réductibles à un nombre fini de classes distinctes. Une application de cette dernière conséquence, que nous allons indiquer en peu de mots, conduit à une notion importante sur les racines des équations à coefficients entiers.

Soit
\[\alpha x^n+\beta x^{n-1}+\ldots+\delta x+\varepsilon=\alpha(x-a_0)(x-a_1)\ldots(x-a_{n-1})=0\]
une équation à coefficients entiers de degré \(n\). Représentons par \(\Delta\) cette fonction entière des coefficients \(\alpha\), \(\beta\), \(\ldots\) à laquelle les Géomètres anglais ont donné le nom de \emph{discriminant}, et qu'on peut définir ainsi
\[\Delta=\alpha^{2(n-1)}(a_0-a_1)^2(a_1-a_2)^2\ldots(a_{n-2}-a_{n-1})^2,\]
le second membre renfermant le produit des carrés des différences des racines prises deux à deux. Si l'on pose
\[u_i=x_0+a_ix_1+a_i^2x_2+\ldots+a_i^{n-1}x_{n-1},\]
et qu'on considère la forme
\[F=\alpha^{n-1}u_0u_1u_2\ldots u_{n-1},\]
les coefficients de cette forme seront tous entiers; et, d'après la définition que nous avons donnée, son invariant reproduira précisément le discriminant \(\Delta\). Observant donc que deux équations différentes, donnant lieu à des formes \(F\) arithmétiquement équivalentes, sont réductibles l'une à l'autre par une substitution rationnelle, on arrivera à ce théorème:

\emph{Les équations numériques, en nombre infini, pour lesquelles le discriminant a une même valeur, ne contiennent qu'un nombre essentiellement limité d'irrationnalités distinctes.}

\NFolio{HM54}{226}\Head{\SecKey{3-i329}VI.}
Considérons actuellement une forme quadratique quelconque \emph{indéfinie} et à \(n\) indéterminées. Cette forme appartiendra à un type d'indice \(i\), différent de zéro; de sorte qu'on pourra trouver d'une infinité de manières \(n\) fonctions linéaires réelles, \(u_0\), \(u_1\), \(\ldots\), \(u_{n-1}\), telles qu'on ait
\[F=-u_0^2-u_1^2-\ldots-u_{i-1}^2+u_i^2+u_{i+1}^2+\ldots+u_{n-1}^2.\]

Supposons d'abord connu un seul système de pareilles fonctions: tous les autres s'obtiendront en posant
\[\begin{aligned}&-u_0^2-u_1^2-\ldots-u_{i-1}^2+u_i^2+u_{i+1}^2+\ldots+u_{n-1}^2\\ =&-U_0^2-U_1^2-\ldots-U_{i-1}^2+U_i^2+U_{i+1}^2+\ldots+U_{n-1}^2\end{aligned}\]
et en déterminant l'expression la plus générale des quantités \(U\) par les quantités \(u\). Cela revient à la recherche algébrique des substitutions semblables du type quadratique d'indice \(i\). Or la méthode donnée dans mon premier article sur les formes ternaires s'applique à des formes d'un nombre quelconque d'indéterminées, et conduira à exprimer rationnellement cette substitution au moyen de \(\frac{1}{2}n(n-1)\) quantités arbitraires\Fn{On pourrait, sans recourir à ma théorie, déduire ces expressions de celles qu'a données M. Cayley, pour le type d'indice zéro. Voyez, dans le \emph{Journal de Crelle}, le beau Mémoire, sur les déterminants gauches, du savant géomètre anglais.}. Nous leur donnerons le nom d'\emph{arguments}, car on va voir qu'elles jouent le même rôle que les quantités \(\lambda\) du § \Go{or-3-i320}{V}.

En effet, nous considérons, en même temps que la forme indéfinie proposée \(F\), la forme définie
\[\varphi=U_0^2+U_1^2+U_2^2+\ldots+U_{n-1}^2,\]
et nous aurons les propositions suivantes:

1° Concevant qu'on calcule toutes les substitutions propres à réduire \(\varphi\), pour toutes les valeurs des arguments, et qu'on fasse chacune de ces substitutions dans \(F\), on obtiendra ainsi une infinité \NFolio{HM54}{227}de transformées dont nous désignerons l'ensemble par le symbole \((F)\). Cela fait, si deux formes \(F\) et \(F'\) sont arithmétiquement équivalentes, \((F)\) et \((F')\) seront identiques.

2° En supposant entiers les coefficients de \(F\), ceux des formes contenues dans \((F)\) le seront pareillement, et auront des limites déterminées par une seule fonction des coefficients de \(F\), l'invariant \(\Delta\). Un exemple des limitations de ces coefficients a été donné dans mon premier article, pour le cas des formes ternaires.

3° Si l'on désigne par \(\mathfrak{F}\) l'une des formes de \((F)\), il n'y aura aucune transformation de \(\mathfrak{F}\) en elle-même qui ne soit donnée par le calcul arithmétique de \((F)\), tel qu'il a été défini.

4° Toutes les formes quadratiques à coefficients entiers, qui appartiennent au même type et ont même invariant \(\Delta\), sont réductibles à un nombre fini de classes distinctes.

Depuis l'année 1847, où je rencontrais les principes de la réduction des formes définies, j'ai cherché à plusieurs reprises la démonstration rigoureuse de ce dernier théorème, et je ne suis parvenu qu'après bien des efforts à la théorie qu'on vient de voir. Il me reste à montrer comment, pour les formes binaires de déterminant positif qui appartiennent en même temps aux formes quadratiques indéfinies et aux formes décomposables en facteurs linéaires, on est conduit au même résultat en appliquant les principes relatifs à ces deux cas.

Ayant fait
\[F=Ax^2+2Bxy+Cy^2=(ax+by)(a'x+b'y)=uu',\]
nous aurons d'abord cette expression par le type quadratique binaire d'indice \emph{un}, savoir:
\[F=\nu^2-\nu'^2,\]
en posant
\[u+u'=2\nu,\quad u-u\Sic{37}=2\nu'.\]
Soient ensuite
\[U=\alpha\nu+\alpha'\nu',\quad U'=\beta\nu+\beta'\nu',\]
et déterminons les constantes \(\alpha\), \(\alpha'\), \(\beta\), \(\beta'\) de manière à obtenir identiquement
\[U^2-U'^2=\nu^2-\nu'^2.\] \NFolio{HM54}{228}On posera pour cela
\[\alpha^2-\beta^2=1,\quad\alpha\alpha'-\beta\beta'=0,\quad\alpha'^2-\beta'^2=-1,\]
d'où il sera facile de conclure
\[\beta^2=\alpha'^2,\quad\beta'^2=\alpha^2.\]
Or la forme définie \(\varphi\) étant
\[\varphi=U^2+U'^2=(\alpha\nu+\alpha'\nu')^2+(\beta\nu+\beta'\nu\Sic{38})^2,\]
elle deviendra par ces relations
\[\begin{aligned}\varphi&=(\alpha^2+\beta^2)\nu^2+2(\alpha\alpha'+\beta\beta')\nu\nu'+(\alpha'^2+\beta'^2)\nu'\Sic{39}\\ &=(\alpha^2+\alpha'^2)(\nu^2+\nu'^2)+4\alpha\alpha'\nu\nu'.\end{aligned}\]
Remettant maintenant au lieu de \(\nu\) et \(\nu'\) leurs valeurs en \(u\) et \(u'\), il viendra
\[\varphi=\frac{1}{2}(\alpha^2+\alpha'^2)(u^2+u'^2)+\alpha\alpha'(u^2-u'^2)=\frac{1}{2}(\alpha+\alpha')^2u^2+\frac{1}{2}(\alpha-\alpha')^2u'^2;\]
ce qui est précisément la forme quadratique définie à laquelle on serait amené, d'après le § V, en considérant \(F\) comme appartenant aux formes décomposables en facteurs linéaires. (Je reprendrai, dans un Mémoire spécial, la distribution en périodes des formes de déterminant positif, pour compléter et mettre fin en quelques points à ce que j'en ai déjà dit dans un Mémoire sur l'introduction des variables continues dans la théorie des nombres.)

\Head{VII.}
Pour compléter ce qui nous reste à dire des principes communs à ces deux grandes théories arithmétiques des formes quadratiques à un nombre quelconque d'indéterminées, et des formes décomposables en facteurs linéaires, nous allons exposer comment on doit concevoir l'opération de la réduction continuelle de l'une en\Sic{40} l'autre des formes précédemment désignés, par\Sic{41} \(\varphi\). Nommons \(\mathfrak{F}\), \(\mathfrak{F}'\), \(\mathfrak{F}''\), \(\ldots\) la série des formes contenues dans \((F)\), \(F\) désignant soit une forme quadratique, soit une forme à facteurs linéaires, et \(S\), \(S'\), \(S''\), \(\ldots\) les substitutions par lesquelles on les a respectivement tirées de \(F\). \NFolio{HM54}{229}En effectuant chacune de ces substitutions dans \(\varphi\) on aura les transformées correspondantes \(\Phi\), \(\Phi'\), \(\Phi''\), \(\ldots\), qui seront réduites pour certaines valeurs de leurs arguments. Or, il est très facile de voir, pour l'une et l'autre des formes \(\varphi\), que toute transformée telle que \(\Phi\) peut s'obtenir directement par \(\mathfrak{F}\), d'après le mode même de formation de \(\varphi\) au moyen de \(F\). Maintenant, pour arriver à saisir l'enchaînement de ces opérations arithmétiques de réduction continuelle, lorsque les arguments prennent toutes les valeurs possibles, nous observerons que, au lieu d'opérer toujours sur cette même forme \(\varphi\), pour en déduire successivement \(\Phi\), \(\Phi'\), \(\Phi''\), \(\ldots\), on peut concevoir l'une quelconque de ces formes, obtenue au moyen d'une autre précédemment réduite, en y introduisant les valeurs des arguments pour lesquelles elle a cessé de l'être, et lui appliquant alors la méthode générale de réduction.

Or ici est l'origine d'une notion importante, que nous allons présenter d'abord, dans le cas particulier de deux arguments variables. Imaginons que ces deux arguments soient les coordonnées d'un point rapporté sur un plan à deux axes fixes, de sorte qu'à tout point de ce plan corresponde une forme \(\varphi\) entièrement déterminée. Indépendamment de toute connaissance sur la nature analytique des conditions que doivent remplir les coefficients d'une forme réduite, on peut concevoir l'existence d'une courbe séparant les points du plan auxquels correspond une forme \(\Phi\), toujours réduite, de ceux auxquels correspond une forme qui ne l'est plus. Cela posé, soient, à une distance infiniment voisine de cette courbe, \(\Sigma'\), \(\Sigma''\), \(\Sigma'''\), \(\ldots\), les diverses substitutions qu'il faudra successivement employer pour réduire de nouveau \(\Phi\); nous nommerons \emph{réduites adjacentes} à \(\Phi\) les transformées \(\Phi'\), \(\Phi''\), \(\Phi'''\), \(\ldots\) qu'on obtiendra en faisant ces substitutions dans \(\Phi\). Et, si l'on appelle \(\mathfrak{F}\) la forme de \((F)\) à laquelle \(\Phi\) correspond, nous donnerons le nom de \emph{formes contiguës} à \(\mathfrak{F}\), aux transformées \(\mathfrak{F}'\), \(\mathfrak{F}''\), \(\mathfrak{F}'''\), \(\ldots\), qui en résultent par les substitutions \(\Sigma'\), \(\Sigma''\), \(\Sigma'''\), \(\ldots\). Dans le cas général, considérons l'ensemble des valeurs des arguments pour lesquelles une forme \(\Phi\) est réduite, ces valeurs étant telles que cette forme cesse de l'être lorsqu'elles subissent une variation infiniment petite. Nommons encore \(\Sigma'\), \(\Sigma''\), \(\ldots\) la \emph{totalité} des substitutions propres à réduire \(\Phi\) de nouveau, dans cette hypothèse d'un changement infiniment petit dans les arguments: les réduites adjacentes \NFolio{HM54}{230}seront les transformées \(\Phi'\), \(\Phi''\), \(\ldots\) qui résultent de \(\Phi\) par les substitutions \(\Sigma'\), \(\Sigma''\), \(\ldots\); et, en nommant \(\mathfrak{F}\) la forme correspondante de \(\Phi\) dans \((F)\), ses contiguës seront les transformées \(\mathfrak{F}'\), \(\mathfrak{F}''\), \(\ldots\) qui s'en déduisent par les mêmes substitutions.

Cette notion des réduites adjacentes conduit à imaginer la disposition graphique suivante du calcul arithmétique de la réduction continuelle de \(\varphi\):

Ayant représenté par les désignations abrégées \(\Phi\), \(\Phi'\), \(\Phi''\), \(\ldots\) la série indéfinie des réduites quadratiques qui correspondent chacune à une forme de \((F)\), nous concevrons qu'on fasse avec toutes ces formes un tableau dans lequel chacune d'elles sera immédiatement environnée de toutes celles qui lui sont adjacentes, et auxquelles on la joindra par autant de traits. De la sorte toute forme \(\Phi\) se trouvera réunie par deux traits à une autre \(\Phi'\); car \(\Phi\) ayant pour adjacente \(\Phi'\), réciproquement \(\Phi'\) aura pour adjacente \(\Phi\). Maintenant, si l'on place sur chaque double trait une désignation abrégée de la substitution par laquelle l'une des deux formes dépend de son adjacente, on aura la réunion de tous les éléments du calcul arithmétique dont nous avons essayé de donner une image claire et sensible.

On pourra encore, dans le tableau ainsi obtenu, remplacer chaque réduite quadratique par la forme \(\mathfrak{F}\) qui lui correspond dans \((F)\); en conservant d'ailleurs toutes les indications de substitutions. De là résultera une disposition par groupes de formes contiguës, dont on va voir l'usage dans la démonstration du théorème suivant.

\Head{\HeadMark{3-h345}{VIII}VIII.}
\emph{Lorsque les coefficients de la forme} \(F\) \emph{sont entiers, que cette forme soit quadratique ou décomposable en facteurs linéaires, il existe un nombre fini de substitutions semblables, telles qu'on peut exprimer, par les produits des puissances de ces substitutions, toutes les transformations de cette forme en elle-même.}

Je dis en premier lieu qu'il suffit d'établir ce théorème pour une forme déterminée \(\mathfrak{F}\), de l'ensemble \((F)\). Supposons, en effet, que \(F\) \NFolio{HM54}{231}se change en \(\mathfrak{F}\) par la substitution \(\Sigma\), en désignant indéfiniment par \(S\) les substitutions semblables de \(\mathfrak{F}\): toutes les substitutions de même nature relativement à \(F\) seront données, comme on sait, par la formule \(\Sigma S\Sigma^{-1}\). Cela posé, admettons que \(S\) s'exprime par le produit de diverses substitutions \(S'\), \(S''\), \(S'''\), \(\ldots\), de sorte qu'on ait par exemple
\[S=S'S''S'''.\]
En posant
\[T=\Sigma S\Sigma^{-1},\quad T'=\Sigma S'\Sigma^{-1},\quad T''=\Sigma S''\Sigma^{-1},\quad T'''=\Sigma S'''\Sigma^{-1},\]
on vérifiera de suite la relation
\[T=T'T''T'''.\]
On voit par là comment à toute expression de la substitution \(S\), par un produit d'autres substitutions, correspond une expression toute semblable pour la substitution \(T\).

Cela posé, soit \(\Phi\) la forme quadratique qui correspond à \(\mathfrak{F}\). Cette forme sera réduite pour certaines valeurs de ses arguments; mais, en les faisant varier de nouveau, et considérant l'ensemble des substitutions qui se présentent successivement pour la réduire, nous avons fait la remarque (§ \Go{or-3-i320}{V} et \Go{or-3-i329}{VI}, 3°) qu'il n'y avait aucune transformation de \(\mathfrak{F}\) en elle-même qui ne soit comprise dans cet ensemble de substitutions. En partant de cette proposition, qui est fondamentale pour ce que nous allons avoir à dire, nous raisonnons comme il suit.

Supposons formé le tableau complet des formes de \((F)\), disposé par groupes de formes contiguës, ainsi qu'on l'a expliqué plus haut. En vertu du second théorème des § \Go{or-3-i320}{V} et \Go{or-3-i329}{VI}, ce tableau renfermera, répétées une infinité de fois chacune, un nombre essentiellement limité de formes différentes. Ainsi il s'agit de saisir, en général, par quel enchaînement de substitutions on peut toujours lier deux transformées identiques occupant dans le tableau deux places distinctes.

Pour y parvenir, nous concevrons qu'on groupe les formes du tableau de la manière suivante:

Partant d'abord de \(\mathfrak{F}\), nous la joindrons à toutes ses contiguës, pour en faire un \emph{premier} groupe \((A)\). Ensuite nous regarderons la totalité des formes contiguës à \((A)\) comme formant, d'une part, \NFolio{HM54}{232}(A) lui-même, et de l'autre un \emph{second} groupe (B). Nous continuerons de même en regardant les formes contiguës à (A) et (B) comme formant, d'une part, (A) et (B) et, de l'autre, un \emph{troisième} groupe (C). Enfin, ayant en général obtenu les groupes (A), (B), (C), \(\ldots\), (K), le suivant (L) sera défini comme réunissant les formes qui, sans appartenir aux groupes précédents, leurs\Sic{42} sont contiguës.

Cela posé, j'observe que si deux formes égales à \(\mathfrak{F}\) se présentent à deux places différentes dans le tableau général, et qu'on les prenne l'une et l'autre pour points de départ d'une disposition par groupes, on arrivera identiquement aux mêmes résultats. On se rappelle, en effet, que toute forme quadratique \(\Phi\) se déduit directement de sa correspondante \(\mathfrak{F}\), dans l'ensemble (F); de sorte que deux transformées égales dans (F) ramènent des formes quadratiques offrant les mêmes fonctions des arguments et, par suite, les mêmes opérations de réductions successives.

Cela étant, considérons les groupes successifs dans lesquels on retrouve la forme \(\mathfrak{F}\), qui a été prise pour point de départ. Autant de fois cette forme se trouvera reproduite dans un groupe, autant on aura de transformations en elle-même. Nommons \(S\), \(S'\), \(S''\), \(\ldots\) ces substitutions. De ce que nous avons dit précédemment résulte que ce sera toujours l'une de ces substitutions qu'il faudra employer pour passer de \(\mathfrak{F}\) (quelle que soit sa place dans le tableau) à la même forme placée dans le groupe le plus voisin. Donc, de proche en proche, on voit que la substitution à faire pour passer généralement de \(\mathfrak{F}\) à la même forme, placée en tout autre point, résultera nécessairement de la combinaison successive des substitutions \emph{fondamentales} \(S\), \(S'\), \(S''\), \(\ldots\).

\Head{IX.}
Il est possible de réduire \emph{de moitié} le nombre de ces substitutions fondamentales; car on démontre immédiatement, comme conséquence de la manière dont elles ont été obtenues, qu'on y trouve simultanément \(S\) et \(S^{-1}\), \(S'\) et \(S'^{-1}\), \(\ldots\). Mais c'est seulement pour les formes décomposables en facteurs linéaires que j'ai pu obtenir l'expression du nombre des substitutions fondamentales, entièrement indépendantes. Il est alors le même que celui des arguments \NFolio{HM54}{233}essentiellement distincts dans la forme quadratique \(\varphi\), c'est-à-dire, comme nous l'avons annoncé au commencement de ce Mémoire, la somme diminuée d'une unité du nombre des facteurs linéaires \emph{réels} et du nombre des couples de facteurs \emph{imaginaires} conjugués. La démonstration de ce théorème \Fn{Il ne semble pas que M. Hermite soit jamais revenu sur ce théorème, qui présente une grande analogie avec le théorème de Dirichlet sur le nombre des unités complexes fondamentales dans un corps algébrique. E. P.} sera pour nous l'objet d'un Mémoire particulier, dans lequel nous montrerons comment nos principes s'appliquent à l'étude des équations algébriques dont les coefficients sont des nombres entiers. Nous terminerons en remarquant que la présence d'un nombre illimité d'entiers arbitraires dans les transformations semblables des formes ternaires résulte des considérations précédentes. Car en supposant, pour fixer les idées, deux substitutions fondamentales \(S\) et \(S'\), l'expression générale des transformations semblables serait de la forme
\[S^{m} S'^{n} S^{p} S'^{q}\ldots,\]
\(m\), \(n\), \(p\), \(q\) étant des entiers positifs ou négatifs. Or aucune réduction ne saurait avoir lieu entre les nombres \(m\), \(n\), \(\ldots\), à cause de l'impossibilité de permuter deux substitutions distinctes, comme nous l'avons démontrée (§ \Go{or-3-i288}{IX}, \(1^{\text{re}}\) partie).

\Right{Paris, juin 1853.}
\selectlanguage{french}\frenchspacing\NoAutoSpacing
\UnitStart{4}{No. 4}{4. Formes quadratiques, II (1854)}
\Source{\emph{J.~reine angew.\ Math.} 47 (1854), pp.~343--368; \emph{\OE uvres}~I, pp.~234--263}
\PaperTitle{\NFolio{HM54}{234}SUR LA THÉORIE DES FORMES QUADRATIQUES.}
\Center{\emph{Journal de Crelle}, Tome 47.}
\Head{\HeadMark{4-h358}{SECOND MÉMOIRE}SECOND MÉMOIRE.}
On sait avec quelle facilité on a pu étendre aux \emph{nombres complexes} de la forme \(a+b\sqrt{-1}\) la plupart des notions arithmétiques fondamentales relatives aux nombres \emph{entiers} réels. Ainsi, des propositions élémentaires qui se rapportent à la divisibilité, on est parvenu rapidement jusqu'à ces propriétés plus profondes et plus cachées qui reposent sur la considération des formes quadratiques, sans rien changer d'essentiel aux principes des méthodes propres aux nombres réels. Il est cependant certaines circonstances où cette extension paraît exiger des principes nouveaux, et où l'on se trouve amené à suivre, dans plusieurs directions différentes, l'analogie entre les deux ordres de considérations arithmétiques. Nous nous proposons d'en offrir ici un exemple, auquel nous avons été conduit en étudiant la représentation d'un nombre par une \emph{somme de quatre carrés}. Voici d'abord la méthode nouvelle que nous avons suivie dans cette question.

\Head{I.}
Désignons par \(A\) un nombre entier \emph{impair} ou \emph{impairement pair;} nous commencerons par établir la possibilité de la congruence
\[x^{2}+y^{2}+1\equiv 0 \quad \ModB{\mon{A}}.\]

A cet effet, soit d'abord
\[A\equiv\varepsilon \quad \ModB{\mon{4}},\] \NFolio{HM54}{235}\(\varepsilon\) représentant \(+1\) ou \(-1\). La progression arithmétique ayant pour terme général
\[4Az+2\varepsilon A-1\]
ne contiendra que des nombres \(\equiv 1 \ModB{\mon{4}}\), puisque
\[2\varepsilon A-1\equiv 2\varepsilon^{2}-1\equiv 1 \quad \ModB{\mon{4}}.\]
J'observe ensuite que le premier terme, \(2\varepsilon A-1\), et la raison \(4A\) sont premiers entre eux, car on a identiquement
\[4AA-(2\varepsilon A-1)(2\varepsilon A+1)=1.\]
Donc, d'après le théorème démontré par M. Dirichlet, cette progression contiendra une infinité de nombres premiers qui seront \(\equiv 1 \ModB{\mon{4}}\), et, par suite, décomposables en \emph{deux carrés}. On pourra faire ainsi, pour une infinité de valeurs de \(z\),
\[4Az+2\varepsilon A-1=x^{2}+y^{2},\]
d'où l'on conclura
\[x^{2}+y^{2}+1\equiv 0 \quad \ModB{\mon{A}}.\]

Soit, en second lieu,
\[A\equiv 2 \quad \ModB{\mon{4}}.\]
Tout ce qui précède subsistera relativement à la nouvelle progression ayant pour terme général
\[2Az+A-1.\]
Ainsi, la possibilité de la congruence
\[x^{2}+y^{2}+1\equiv 0 \quad \ModB{\mon{A}}\]
se trouve établie, pour tout module \emph{impair} ou double d'un nombre \emph{impair}.

\Head{II.}
Considérons maintenant la forme quadratique définie à quatre indéterminées
\[f=(Ax+\alpha z+\beta u)^{2}+(Ay+\alpha u-\beta z)^{2}+z^{2}+u^{2},\]
où les nombres entiers \(\alpha\) et \(\beta\) satisfont à la condition
\[\alpha^{2}+\beta^{2}+1\equiv 0 \quad \Mod{A}.\] \NFolio{HM54}{236}L'invariant \(\Delta\) de cette forme sera, en valeur absolue, \(A^{4}\); car il s'obtiendra en multipliant l'invariant de
\[X^{2}+Y^{2}+Z^{2}+U^{2},\]
qui est l'\emph{unité}, par le carré du déterminant de la substitution linéaire
\[\begin{aligned} Ax+\alpha z+\beta u&=X, \\ Ay+\alpha u-\beta z&=Y, \\ z&=Z, \\ u&=U; \end{aligned}\]
et l'on trouve bien facilement que ce déterminant est \(A^{2}\). Cela étant, cherchons, pour des valeurs entières des indéterminées, le \emph{minimum} de cette forme. D'après un théorème que j'ai donné en général (\emph{voir} mes Lettres à M. Jacobi), il sera au-dessous de la limite \(\left(\frac{4}{3}\right)^{\frac{3}{2}}\sqrt[4]{\Delta}\), et, par suite, d'après la valeur de \(\Delta\), moindre que \(2A\). Mais il est aisé de reconnaître que les nombres représentables par \(f\) sont nécessairement \(\equiv 0 \ModB{\mon{A}}\); donc ce minimum ne peut qu'être \(A\) lui-même, qui se trouvera ainsi décomposé en une somme de quatre carrés.

\Head{III.}
On peut rapprocher la démonstration précédente des méthodes relatives à la représentation des nombres par les formes quadratiques binaires, en la présentant sous le point de vue suivant. La forme
\[\frac{1}{A}f=A(x^{2}+y^{2})+2\alpha(zx+yu)+2\beta(xu-zy)+\frac{\alpha^{2}+\beta^{2}+1}{A}(z^{2}+u^{2})\]
a ses coefficients entiers, et pour invariant l'\emph{unité}. Elle est donc équivalente à
\[X^{2}+Y^{2}+Z^{2}+U^{2},\]
réduite unique qu'on obtient pour les formes quaternaires définies dont l'invariant est \emph{un}. Soit donc
\[\begin{aligned} X&=mx+m'y+m''z+m'''u, \\ Y&=nx+n'y+n''z+n'''u, \\ Z&=px+p'y+p''z+p'''u, \\ U&=qx+q'y+q''z+q'''u \end{aligned}\] \NFolio{HM54}{237}une transformation de l'une de ces formes dans l'autre: on trouvera, en comparant les coefficients de \(x^{2}\) et \(y^{2}\), les représentations suivantes du nombre \(A\), par une somme de quatre carrés:
\[\begin{aligned} A&=m^{2}+n^{2}+p^{2}+q^{2}, \\ A&=m'^{2}+n'^{2}+p'^{2}+q'^{2}. \end{aligned}\]
Pour décomposer en deux carrés un nombre \(A\), relativement auquel \(-1\) est résidu quadratique, il faudrait de même considérer la forme
\[Ax^{2}+2\alpha xy+\frac{\alpha^{2}+1}{A}y^{2},\]
où l'on suppose
\[\alpha^{2}+1\equiv 0 \quad \ModB{\mon{A}},\]
et la substitution qui la lie à sa réduite \(X^{2}+Y^{2}\). Mais les considérations suivantes rattacheront à un ordre d'idées plus générales l'analogie que nous indiquons entre ces deux questions.

\Head{IV.}
Représentons par \(v\) et \(w\) les variables \emph{imaginaires}
\[x+y\sqrt{-1}, \quad z+u\sqrt{-1},\]
et par \(v_0\) et \(w_0\) leurs \emph{conjuguées}
\[x-y\sqrt{-1}, \quad z-u\sqrt{-1}.\]
Soit de même
\[\begin{aligned} V&=X+Y\sqrt{-1}, & W&=Z+U\sqrt{-1}, \\ V_0&=X-Y\sqrt{-1}, & W_0&=Z-U\sqrt{-1}, \end{aligned}\]
on pourra distinguer dans l'ensemble des substitutions réelles entre les deux groupes de variables \(x\), \(y\), \(z\), \(u\) d'une part, \(X\), \(Y\), \(Z\), \(U\) de l'autre, celles qui sont exprimables ainsi:
\[\begin{aligned} v&=aV+bW, & w&=cV+dW, \\ v_0&=a_0V_0+b_0W_0, & w_0&=c_0V_0+d_0W_0, \end{aligned}\]
où \(a\), \(b\), \(c\), \(d\) sont encore des quantités imaginaires quelconques, et \(a_0\), \(b_0\), \(c_0\), \(d_0\) leurs conjuguées respectives. On obtient de la \NFolio{HM54}{238}sorte une classe parfaitement définie de substitutions réelles, par rapport auxquelles on peut se poser les questions fondamentales de la comparaison des formes quaternaires: les deux problèmes de l'équivalence algébrique, de l'équivalence arithmétique et de la représentation des nombres par ces formes. Pour l'objet que nous avons en vue en ce moment, nous nous bornerons aux formes quadratiques suivantes:
\[f=Avv_0+Bvw_0+B_0wv_0+Cww_0,\]
dans lesquelles les coefficients extrêmes \(A\) et \(C\) sont supposés réels, tandis que les coefficients moyens \(B\), \(B_0\) sont des quantités imaginaires conjuguées. Considérées par rapport aux variables primitives \(x\), \(y\), \(z\), \(u\), ces formes sont entièrement réelles, mais leur étude, au point de vue des substitutions que nous avons précédemment définies, repose essentiellement sur l'emploi des nombres complexes. On est alors conduit à leur attribuer un mode d'existence singulièrement analogue à celui des formes quadratiques binaires, bien qu'elles contiennent essentiellement quatre indéterminées.

Les considérations suivantes, que nous présentons comme une première esquisse d'une théorie vaste et féconde sur laquelle nous reviendrons à l'avenir, offriront plusieurs exemples de cette étroite analogie avec les formes binaires; mais on y verra en même temps le germe de notions arithmétiques toutes nouvelles, qui méritent peut-être de fixer un instant l'attention des Géomètres.

\Head{V.}
Le fait algébrique, sur lequel repose en entier la théorie des formes
\[f=Avv_0+Bvu_0+B_0uv_0+Cuu_0,\]
consiste en ce que la substitution
\[\EqKey{or-eq-372-1}\left\{\begin{aligned} v&=aV+bU, & v_0&=a_0V_0+b_0U_0, \\ u&=cV+dU, & u_0&=c_0V_0+d_0U_0 \end{aligned}\right. \tag{1}\]
conduit à une transformée semblable
\[F=\mathfrak{A}VV_0+\mathfrak{B}VU_0+\mathfrak{B}_0UV_0+\mathfrak{C}UU_0,\] \NFolio{HM54}{239}dans laquelle les coefficients extrêmes \(\mathfrak{A}\) et \(\mathfrak{C}\) sont \emph{réels} comme \(A\) et \(C\), les coefficients moyens \(\mathfrak{B}\) et \(\mathfrak{B}_0\) étant des quantités \emph{imaginaires} conjuguées comme \(B\) et \(B_0\). On a, en effet,
\[\begin{aligned} \mathfrak{A}&=Aaa_0+Bac_0+B_0a_0c+Ccc_0=f(a,c;a_0,c_0), \\ \mathfrak{B}&=Aab_0+Bad_0+B_0cb_0+Ccd_0=a\frac{\partial f}{\partial b}+c\frac{\partial f}{\partial d}, \\ \mathfrak{B}_0&=Aa_0b+B_0a_0d+Bc_0b+Cc_0d=a_0\frac{\partial f}{\partial b_0}+c_0\frac{\partial f}{\partial d_0}, \\ \mathfrak{C}&=Abb_0+Bbd_0+B_0b_0d+Cdd_0=f(b,d;b_0,d_0), \end{aligned}\]
et ce que nous disons résulte immédiatement de ces formules. On en tire ensuite les conséquences suivantes:

1° On a le théorème
\[\mathfrak{B}\mathfrak{B}_0-\mathfrak{A}\mathfrak{C}=(ad-bc)(a_0d_0-b_0c_0)(BB_0-AC).\]
Ainsi l'expression \(BB_0-AC\) jouera dans notre théorie le rôle d'\emph{invariant}. Nous la désignerons par \(\Delta\).

2° Nommant \(m\) et \(n\) deux constantes imaginaires quelconques, \(m_0\) et \(n_0\) leurs conjuguées, et posant
\[\begin{aligned} m\frac{df}{dv}+n\frac{df}{du}&=V\Sic{43}, & m_0\frac{df}{dv_0}+n_0\frac{df}{du_0}&=V_0\Sic{44}, \\ nv-mu&=U, & n_0v_0-m_0u_0&=U_0, \end{aligned}\]
ce qui sera une substitution comprise dans la forme analytique générale des substitutions \Go{or-eq-372-1}{(1)}, je dis qu'on aura
\[f(v,u;v_0,u_0)f(m,n;m_0,n_0)=VV_0-\Delta UU_0.\]

Effectivement, cette relation n'est autre que celle du théorème précédent, dans laquelle on a mis \(v\) et \(u\) au lieu de \(a\) et \(c\), \(m\) et \(n\) au lieu de \(b\) et \(d\). Nous allons voir qu'elle donne tout ce qui concerne l'équivalence algébrique des formes \(f\).

Supposons d'abord \(\Delta\) \emph{positif}, et mettons \(V\sqrt{\Delta}\) au lieu de \(V\), il faudra au lieu de \(V_0\) prendre \(V_0\sqrt{\Delta}\), et alors la forme \(f\) deviendra
\[\frac{\Delta(VV_0-UU_0)}{f(m,n;m_0,n_0)}.\]
Mais, si \(\Delta\) est \emph{négatif}, en remplaçant \(V\) par \(V\sqrt{\Delta}\), il faudra \NFolio{HM54}{240}mettre \(-V_0\sqrt{\Delta}\) pour la quantité conjuguée, et alors \(f\) deviendra
\[\frac{-\Delta(VV_0+UU_0)}{f(m,n;m_0,n_0)}.\]
Enfin, par une nouvelle substitution qui consistera à multiplier \(V\) et \(U\) d'une part, \(V_0\) et \(U_0\) de l'autre, par un facteur et son conjugué, on obtiendra, au lieu des deux formes précédentes, celles-ci:
\[\pm(VV_0-UU_0), \quad \pm(VV_0+UU_0).\]
Nous en conclurons ce théorème:

\emph{Les formes \(f\) peuvent toujours par les substitutions} \Go{or-eq-372-1}{(1)} \emph{être ramenées à l'un des trois types quadratiques quaternaires, d'indice} zéro, \emph{d'indice} deux \emph{ou d'indice} quatre.

\Head{\SecKey{4-i378}VI.}
Ce qui précède montre que les formes \(f\) sont \emph{définies} ou \emph{indéfinies}, suivant que \(\Delta\) est \emph{négatif} ou \emph{positif}. Nous pourrions aussi en conclure que, relativement aux substitutions \Go{or-eq-372-1}{(1)}, elles ne sauraient avoir d'autre invariant que la fonction \(\Delta\) ou ses puissances. Mais, pour abréger, nous arrivons immédiatement aux principes relatifs à la représentation des nombres.

Rappelons d'abord qu'en désignant par \(m\) et \(n\) deux entiers complexes sans diviseurs communs, on peut toujours trouver deux autres nombres complexes \(\mu\) et \(\nu\), tels qu'on ait
\[m\nu-n\mu=1.\]
Car, si l'on cherche par le procédé de M. Dirichlet le plus grand commun diviseur entre \(m\) et \(n\), il est aisé de voir qu'un reste de rang quelconque dans cette opération s'exprime toujours par une somme de multiples complexes des nombres \(m\) et \(n\). Le dernier de ces restes ayant, dans le cas présent, l'\emph{unité} pour norme, pourra donc s'obtenir sous la même forme; d'où se conclut de suite la possibilité de la relation proposée. Cela étant, nous aurons les théorèmes qui suivent:

1° \emph{Si un nombre \(M\) peut être représenté par la forme \(f\), de manière que les valeurs complexes des indéterminées \(v\) et \(u\),} \NFolio{HM54}{241}\emph{\(v_0\) et \(u_0\) soient premières entre elles, l'invariant \(\Delta\) sera congru suivant le module \(M\) à la somme de deux carrés.}

Supposant en effet
\[M=f(m,n;m_0,n_0),\]
et déterminant \(\mu\) et \(\nu\) par la relation
\[m\nu-n\mu=1,\]
l'équation déjà considérée
\[\begin{aligned} &f(m,n;m_0,n_0)f(\mu,\nu;\mu_0,\nu_0) \\ &\quad=\left(m\frac{df}{d\mu}+n\frac{df}{d\nu}\right)\left(m_0\frac{df}{d\mu_0}+n_0\frac{df}{d\nu_0}\right)-\Delta(m\nu-n\mu)(m_0\nu_0-n_0\mu_0) \end{aligned}\]
donnera
\[\Delta\equiv\left(m\frac{df}{d\mu}+n\frac{df}{d\nu}\right)\left(m_0\frac{df}{d\mu_0}+n_0\frac{df}{d\nu_0}\right) \quad \ModB{\mon{M}}.\]
Or le second membre, étant la norme de l'expression \(m\frac{df}{d\mu}+n\frac{df}{d\nu}\), est une somme de deux carrés.

Nous voyons par là qu'à toute représentation propre de \(M\) par la forme \(f\) est attachée une solution de la congruence
\[x^{2}+y^{2}\equiv\Delta \quad \ModB{\mon{M}}\]
en prenant
\[x+y\sqrt{-1}=m\frac{df}{d\mu}+n\frac{df}{d\nu}.\]
D'ailleurs, quels que soient \(\mu\) et \(\nu\) dans la relation \(m\nu-n\mu=1\), les diverses valeurs qui en résulteront pour \(x\) et \(y\) seront congrues suivant le module \(M\).

2° \emph{Si le nombre \(M\) peut être représenté par \(f\), en donnant aux indéterminées \(v\) et \(u\) les valeurs premières entre elles \(m\) et \(n\), et à leurs conjuguées les valeurs \(m_0\), \(n_0\), et que le nombre complexe}
\[x+y\sqrt{-1}\]
\emph{soit la valeur de l'expression}
\[m\frac{df}{d\mu}+n\frac{df}{d\nu},\]
\emph{les deux formes}
\[f \text{ et } F=MVV_0+(x+y\sqrt{-1})VU_0+(x-y\sqrt{-1})UV_0+\frac{x^{2}+y^{2}-\Delta}{M}UU_0\] \NFolio{HM54}{242}\emph{seront arithmétiquement équivalentes par la substitution}
\[\begin{aligned} v&=mV+\mu U, & v_0&=m_0V_0+\mu_0U_0, \\ u&=nV+\nu U, & u_0&=n_0V_0+\nu_0U_0, \end{aligned}\]
\emph{où les entiers complexes \(m\), \(n\), \(\mu\), \(\nu\) vérifieront la relation}
\[m\nu-n\mu=1.\]

3° On remarquera la complète identité des théorèmes qui précèdent avec ceux des paragraphes \textbf{154}, \textbf{155} et \textbf{168} de l'Ouvrage de M. Gauss. Il en résulte qu'il n'est aucune représentation propre de \(M\) par la forme \(f\) qui ne puisse s'obtenir en calculant toutes les expressions
\[F=MVV_0+(x+y\sqrt{-1})VU_0+(x-y\sqrt{-1})V_0U+\frac{x^{2}+y^{2}-\Delta}{M}UU_0\]
composées avec le nombre \(M\) et les entiers complexes \(x+y\sqrt{-1}\), solutions de la congruence
\[x^{2}+y^{2}\equiv\Delta \quad \ModB{\mon{M}},\]
et cherchant ensuite les transformations de \(f\) en chacune de ces formes. Et toutes ces représentations seront distinctes, si les formules de transformation sont comme ci-dessus:
\[\begin{aligned} v&=mV+\mu U, & v_0&=m_0V_0+\mu_0U_0, \\ u&=nV+\nu U, & u_0&=n_0V_0+\nu_0U_0, \end{aligned}\]
les entiers \(m\), \(n\), \(\mu\), \(\nu\) vérifiant toujours la condition
\[m\nu-n\mu=+1.\]

\Head{VII.}
Après avoir fondé sur des principes identiques à ceux de M. Gauss, pour les formes binaires, les éléments de notre théorie, nous pourrons cependant voir se présenter déjà deux notions arithmétiques nouvelles et qui lui sont entièrement propres. La première consiste dans les divers ordres d'équivalence auxquels conduisent les substitutions
\[\begin{aligned} v&=mV+\mu U, & v_0&=m_0V_0+\mu_0U_0, \\ u&=nV+\nu U, & u_0&=n_0V_0+\nu_0U_0, \end{aligned}\] \NFolio{HM54}{243}d'après les conditions
\[\begin{aligned} m\nu-n\mu&=+1, \\ m\nu-n\mu&=-1, \\ m\nu-n\mu&=+\sqrt{-1}, \\ m\nu-n\mu&=-\sqrt{-1}. \end{aligned}\]

Nous réservons pour un autre Mémoire l'étude approfondie des trois ordres d'équivalence \emph{impropre}. La seconde, que nous voulons étudier dès à présent, consiste dans la forme nouvelle que vient prendre ici le caractère quadratique d'un nombre par rapport à un autre; car, au lieu de la congruence
\[x^{2}\equiv\Delta \quad \ModB{\mon{M}}\]
de la théorie des formes binaires, nous avons la suivante:
\[x^{2}+y^{2}\equiv\Delta \quad \ModB{\mon{M}}.\]
Pour plus de généralité, nous considérerons l'équation
\[x^{2}+Ay^{2}\equiv\Delta \quad \ModB{\mon{M}},\]
qui se présenterait dans la théorie des formes analogues à \(f\), mais où l'on introduirait des nombres complexes \(x+y\sqrt{-A}\) au lieu des nombres \(x+y\sqrt{-1}\). La possibilité de la résolution, et, ce qui est plus difficile, la recherche du nombre total des solutions, reposent sur les lemmes suivants:

1° \emph{Une congruence à un nombre quelconque d'inconnues, et dont le module est un nombre composé, peut toujours être ramenée au cas où le module est premier, ou une puissance d'un nombre premier.}

Soit, pour fixer les idées, \(\varphi(x,y)\) une fonction entière et à coefficients entiers de deux inconnues \(x\) et \(y\), et considérons le cas de la congruence
\[\varphi(x,y)\equiv 0 \quad \ModB{\mon{M}}.\]
Si l'on nomme ses diverses solutions
\[\begin{aligned} x&=x_1, & y&=y_1, \\ x&=x_2, & y&=y_2, \\ &\ldots, & &\ldots, \\ x&=x_{\mu}, & y&=y_{\mu}, \end{aligned}\] \NFolio{HM54}{244}tous les systèmes de nombres entiers qui rendent la fonction \(\varphi\) divisible par \(M\) seront renfermés dans les formules
\[\EqKey{or-eq-390-A}\left\{\begin{aligned} x&=x_1+MX, & y&=y_1+MY, \\ x&=x_2+MX, & y&=y_2+MY, \\ &\ldots, & &\ldots, \\ x&=x_{\mu}+MX, & y&=y_{\mu}+MY. \end{aligned}\right. \tag{A}\]
On aura pareillement tous les systèmes qui rendent la fonction \(\varphi\) divisible par un autre entier \(M'\), au moyen des solutions de la congruence
\[\varphi(x,y)\equiv 0 \quad \ModB{\mon{M'}},\]
que nous représenterons par
\[\left\{\begin{aligned} x&=x_1', & y&=y_1', \\ x&=x_2', & y&=y_2', \\ &\ldots, & &\ldots, \\ x&=x_{\mu'}', & y&=y_{\mu'}'. \end{aligned}\right. \tag{$A'$}\]

Cela posé, s'il est possible de rendre la fonction \(\varphi\) divisible à la fois par \(M\) et \(M'\), il faudra que l'un des systèmes \Go{or-eq-390-A}{(A)}, par exemple
\[x=x_k+MX, \quad y=y_k+MY,\]
coïncide avec l'un des systèmes semblables déduit des formules (A'), par exemple
\[x=x_{k'}'+M'X', \quad y=y_{k'}'+M'Y'.\]
D'ailleurs, si l'on peut obtenir simultanément
\[x_k+MX=x_{k'}'+M'X', \quad y_k+MY=y_{k'}'+M'Y'\]
pour des valeurs entières de \(X\), \(X'\), \(Y\), \(Y'\), on rendra la fonction \(\varphi\) divisible à la fois par \(M\) et \(M'\), et, conséquemment, s'ils sont premiers entre eux, par leur produit. Or, en nous plaçant dans ce cas, on pourra déterminer deux nombres entiers \(M_0\), \(M_0'\), de manière à avoir
\[MM_0-M'M_0'=1,\]
et, si l'on fait
\[\begin{aligned} X&=(x_{k'}'-x_k)M_0+\xi M', & Y&=(y_{k'}'-y_k)M_0+\eta M', \\ X'&=(x_{k'}'-x_k)M_0'+\xi M, & Y'&=(y_{k'}'-y_k)M_0'+\eta M. \end{aligned}\] \NFolio{HM54}{245}on trouvera, quels que soient les entiers arbitraires \(\xi\) et \(\eta\),
\[x_k+MX=x_{k'}'+M'X' \text{ et } y_k+MY=y_{k'}'+M'Y'.\]
Ce qui précède subsistant évidemment, quel que soit le nombre des inconnues de la congruence, montre, comme nous l'avons annoncé, qu'il suffit de savoir la résoudre lorsque le module est premier, ou une puissance d'un nombre premier.

2° \emph{Si l'on désigne par \(\mu\) et \(\mu'\) les nombres de solutions de la congruence}
\[\varphi(x,y)\equiv 0\]
\emph{pour les modules \(M\) et \(M'\), qu'on suppose essentiellement premiers entre eux, \(\mu\mu'\) sera le nombre des solutions de la congruence}
\[\varphi(x,y)\equiv 0 \quad \ModB{\mon{MM'}}.\]

Il résulte en effet des valeurs qu'on vient d'obtenir pour \(X\), \(X'\), \(Y\), \(Y'\) les relations
\[\left.\begin{aligned} x_k+MX=x_{k'}'+M'X'&\equiv x_{k'}'MM_0-x_kM'M_0' \\ y_k+MY=y_{k'}'+M'Y'&\equiv y_{k'}'MM_0-y_kM'M_0' \end{aligned}\right\} \quad \ModB{\mon{MM'}},\]
de sorte qu'en combinant les \(\mu\) formules \Go{or-eq-390-A}{(A)} avec les \(\mu'\) formules (A'), on aura les \(\mu\mu'\) systèmes de nombres
\[x=x_{k'}'MM_0-x_kM'M_0', \quad y=y_{k'}'MM_0-y_kM'M_0',\]
qui offriront des solutions de la congruence proposée suivant le module \(MM'\). Or je dis qu'on n'aura jamais \emph{à la fois}
\[\left.\begin{aligned} x_{k'}'MM_0-x_kM'M_0'&\equiv x_{i'}'MM_0-x_iM'M_0' \\ y_{k'}'MM_0-y_kM'M_0'&\equiv y_{i'}'MM_0-y_iM'M_0' \end{aligned}\right\} \quad \ModB{\mon{MM'}};\]
car, suivant le module \(M\) d'abord, en observant que \(M'M_0'\equiv -1\), on en conclurait
\[\begin{aligned} x_k&\equiv x_i, \\ y_k&\equiv y_i, \end{aligned}\]
et ensuite, suivant le module \(M'\), les mêmes relations donneraient
\[\begin{aligned} x_{k'}'&\equiv x_{i'}', \\ y_{k'}'&\equiv y_{i'}'. \end{aligned}\] \NFolio{HM54}{246}On voit qu'on n'aurait pas opéré, comme il faut le supposer, sur deux systèmes \((x_k,y_k)\), \((x_{k'}',y_{k'}')\), et \((x_i,y_i)\), \((x_{i'}',y_{i'}')\) distincts l'un de l'autre.

3° \emph{En supposant la congruence \(\varphi(x,y)\equiv 0\) soluble pour un module premier, \(p\), elle le sera également pour le module \(p^{n}\), si la fonction \(\varphi\) est telle qu'on ne puisse avoir à la fois}
\[\varphi\equiv 0, \quad \frac{d\varphi}{dx}\equiv 0, \quad \frac{d\varphi}{dy}\equiv 0 \quad \ModB{\mon{p}}.\]
\emph{Dans ce cas, en désignant par \(\pi\) le nombre des solutions pour le module \(p\), le nombre des solutions pour le module \(p^{n}\) sera \(p^{n-1}\pi\).}

Représentons indéfiniment par \(x\equiv\xi\), \(y\equiv\eta\) les solutions de la congruence
\[\varphi(x,y)\equiv 0 \quad \ModB{\mon{p^{n}}},\]
tous les systèmes de nombres entiers, rendant la fonction \(\varphi\) divisible par \(p^{n}\), seront compris dans les formules
\[x=\xi+p^{n}X, \quad y=\eta+p^{n}Y.\]
Cela étant, je dis que sous les conditions énoncées il est possible de résoudre la même congruence suivant le module \(p^{n+1}\). Effectivement, on pourra déterminer pour \(X\) et \(Y\) des valeurs telles que
\[\varphi(\xi+p^{n}X,\eta+p^{n}Y)\]
soit divisible par \(p^{n+1}\); car, en développant, on voit qu'il suffira de rendre divisible par \(p\) l'ensemble des termes
\[\frac{1}{p^{n}}\varphi+X\frac{d\varphi}{d\xi}+Y\frac{d\varphi}{d\eta};\]
et cela sera toujours possible, si l'on n'a jamais simultanément
\[\frac{d\varphi}{d\xi}\equiv 0, \quad \frac{d\varphi}{d\eta}\equiv 0 \quad \ModB{\mon{p}}:\]
car l'équation indéterminée
\[\frac{1}{p^{n}}\varphi+X\frac{d\varphi}{d\xi}+Y\frac{d\varphi}{d\eta}=pZ\] \NFolio{HM54}{247}sera alors résoluble en nombres entiers. Soit \(X=X_0\), \(Y=Y_0\), un système quelconque de valeurs pour les inconnues \(X\) et \(Y\), il est aisé de voir que toutes les solutions possibles seront données par les formules
\[\left.\begin{aligned} X&\equiv X_0+t\frac{d\varphi}{d\eta} \\ Y&\equiv Y_0-t\frac{d\varphi}{d\xi} \end{aligned}\right\} \quad \ModB{\mon{p}},\]
et que les valeurs de l'indéterminée \(t\), non congrues suivant le module \(p\), donneront autant de solutions distinctes. De là résulte cette expression des solutions de la congruence
\[\varphi(x,y)\equiv 0 \quad \ModB{\mon{p^{n+1}}};\]
\[\left.\begin{aligned} X\Sic{45}&\equiv\xi+p^{n}\left(X_0+t\frac{d\varphi}{d\eta}\right) \\ Y\Sic{46}&\equiv\eta+p^{n}\left(Y_0-t\frac{d\varphi}{d\xi}\right) \end{aligned}\right\} \quad \ModB{\mon{p^{n+1}}},\]
et comme on peut donner à \(t\) les valeurs \(0\), \(1\), \(2\), \(\ldots\), \(p-1\), on voit qu'en désignant par \(\pi^{(n)}\) le nombre des solutions pour le module \(p^{n}\), le nombre des solutions pour le module \(p^{n+1}\) sera \(\pi^{(n+1)}=p\pi^{(n)}\); d'où l'on conclut, comme nous l'avons annoncé,
\[\pi^{(n)}=p^{n-1}\pi.\]

\Head{\HeadMark{4-h396}{VIII}VIII.}
Les théorèmes précédents conduisent à une expression générale du nombre des solutions de la congruence \(\varphi(x,y)\equiv 0\) suivant un module composé quelconque, lorsqu'on connaît les nombres de solutions pour des modules \emph{premiers}. Soit, en effet,
\[M=p^{n}p_1^{n_1}\ldots p_{\omega}^{n_{\omega}}\]
l'expression du module décomposé en ses facteurs premiers, et \(\pi\), \(\pi_1\), \(\ldots\), \(\pi_{\omega}\) les nombres de solutions de la congruence proposée suivant les modules \(p\), \(p_1\), \(\ldots\), \(p_{\omega}\), on trouvera pour le nombre \(\mu\) des solutions suivant le module \(M\) la valeur suivante:
\[\mu=p^{n-1}\pi\times p_1^{n_1-1}\pi_1\ldots\times p_{\omega}^{n_{\omega}-1}\pi_{\omega}.\] \NFolio{HM54}{248}On aura
\[\mu=M\frac{\pi\pi_1\ldots\pi_{\omega}}{pp_1\ldots p_{\omega}}.\]
Pour des congruences à un nombre \(k\) d'inconnues, on aurait la formule analogue
\[\mu=M^{k-1}\frac{\pi\pi_1\ldots\pi_{\omega}}{(pp_1\ldots p_{\omega})^{k-1}}.\]

Nous allons en faire l'application à la congruence particulière que nous avions principalement en vue, savoir
\[x^{2}+Ay^{2}\equiv\Delta \quad \ModB{\mon{M}}.\]
Alors la détermination des nombres \(\pi\), \(\pi_1\), \(\ldots\) exige qu'on distingue deux cas, suivant que \(-A\) est \emph{non résidu} ou \emph{résidu} de \(p\). Nous allons les traiter successivement.

1° \(-A\) \emph{non résidu de \(p\).} --- Dans ce cas, \(\Delta\) lui-même peut être \emph{résidu} ou \emph{non résidu} de \(p\), de sorte qu'on peut supposer
\[\Delta\equiv a^{2} \text{ ou } \Delta\equiv -Aa^{2} \quad \ModB{\mon{p}};\]
d'où ces deux formes de congruences
\[x^{2}+Ay^{2}\equiv a^{2} \text{ et } x^{2}+Ay^{2}\equiv -Aa^{2} \quad \ModB{\mon{p}}.\]
Or, en faisant dans la première,
\[x\equiv a\xi, \quad y\equiv a\eta \quad \ModB{\mon{p}},\]
et, dans la seconde,
\[x\equiv Aa\eta, \quad y\equiv a\xi \quad \ModB{\mon{p}},\]
elles deviendront respectivement
\[\xi^{2}+A\eta^{2}\equiv 1 \text{ et } \xi^{2}+A\eta^{2}\equiv -1.\]
Cela posé, \(-A\) étant non résidu de \(p\), on aura
\[(\xi+\eta\sqrt{-A})^{p}\equiv\xi-\eta\sqrt{-A} \quad \ModB{\mon{p}},\]
d'où
\[\xi^{2}+A\eta^{2}\equiv(\xi+\eta\sqrt{-A})^{p+1}.\]

Toutes les solutions des congruences proposées seront donc données par les \(p+1\) nombres complexes \(\xi+\eta\sqrt{-A}\), qui satisfont \NFolio{HM54}{249}à l'une ou à l'autre des congruences binomes
\[z^{p+1}\equiv 1 \text{ et } z^{p+1}= -1 \quad \ModB{\mon{p}}.\]

Dans les deux cas le nombre \(\pi\) des solutions de la proposée, suivant le module premier \(p\), suivant lequel \(-A\) est \emph{non résidu}, sera donc
\[\pi=p+1.\]

2° \(-A\) \emph{résidu de \(p\).} --- Nous pouvons ici donner une méthode plus générale, n'exigeant pas comme tout à l'heure que le module soit un nombre premier. Supposant, en effet, \(-A\) \emph{résidu} d'un nombre entier quelconque \(M\), on pourra trouver une représentation propre de ce nombre, ou d'un de ses multiples, par la forme principale, \(x^{2}+Ay^{2}\). Soient \(KM\) ce multiple, \(N\) une valeur de l'expression
\[\sqrt{-A} \quad \ModB{\mon{KM}}\]
et
\[M'=\frac{N^{2}+A}{KM};\]
les deux formes
\[x^{2}+Ay^{2} \text{ et } KMX^{2}+2NXY+M'Y^{2}\]
seront équivalentes. Or, soit
\[\begin{aligned} x&=\alpha X+\beta Y, \\ y&=\gamma X+\delta Y \end{aligned}\]
une transformation de l'une dans l'autre. En effectuant cette substitution dans la congruence proposée, elle deviendra
\[2NXY+M'Y^{2}\equiv\Delta \quad \ModB{\mon{M}}.\]

Cela étant, on voit qu'on peut attribuer à \(Y\) une valeur entière quelconque, mais sans diviseur commun avec le module \(M\), et qu'on trouvera une valeur entière correspondante pour \(X\), par la congruence du premier degré
\[2NXY\equiv\Delta-M'Y^{2} \quad \ModB{\mon{M}}.\]
Cette congruence sera effectivement soluble, si \(2N\) est aussi premier avec \(M\); ce qui revient à supposer le module \emph{impair} et le \NFolio{HM54}{250}nombre \(A\) sans facteurs communs avec ce module, comme on le voit par la condition
\[N^{2}+A\equiv 0 \quad \ModB{\mon{M}}.\]
La congruence proposée admettra donc autant de solutions qu'il y a de nombres moindres que \(M\), et premiers avec \(M\), car on ne pourra jamais avoir
\[\left.\begin{aligned} \alpha X+\beta Y&\equiv\alpha X'+\beta Y' \\ \gamma X+\delta Y&\equiv\gamma X'+\delta Y' \end{aligned}\right\} \quad \ModB{\mon{M}}\]
qu'en supposant à la fois
\[\begin{aligned} X&\equiv X', \\ Y&\equiv Y', \end{aligned}\]
c'est-à-dire qu'aux solutions distinctes de la transformée en \(X\) et \(Y\) correspondent nécessairement des solutions distinctes de la congruence proposée.

Ce qui précède conduit à la valeur suivante du nombre \(\mu\) des solutions pour un module \(M\), par rapport auquel \(-A\) est \emph{résidu}. Supposant
\[M=p^{n}p_1^{n_1}\ldots p_{\omega}^{n_{\omega}},\]
on aura
\[\mu=p^{n-1}(p-1)\times p_1^{n_1-1}(p_1-1)\ldots\times p_{\omega}^{n_{\omega}-1}(p_{\omega}-1).\]

En combinant ensuite ce résultat avec celui qui a été obtenu précédemment pour les modules relativement auxquels \(-A\) est \emph{non résidu}, on arrive à l'expression générale du nombre des solutions que nous voulions obtenir. Si l'on suppose toujours
\[M=p^{n}p_1^{n_1}p_2^{n_2}\ldots p_{\omega}^{n_{\omega}},\]
on trouvera sans peine pour cette expression générale la forme suivante:
\[\mu=\frac{M}{pp_1\ldots p_{\omega}}\left[p-\left(\frac{-A}{p}\right)\right]\left[p_1-\left(\frac{-A}{p_1}\right)\right]\cdots\left[p_{\omega}-\left(\frac{-A}{p_{\omega}}\right)\right],\]
dans laquelle \(\left(\frac{-A}{p}\right)\) est \(+1\) ou \(-1\), suivant que \(-A\) est \emph{résidu} ou \emph{non résidu} du nombre premier \(p\).

\NFolio{HM54}{251}\Head{IX.}
Les principes relatifs à la représentation des nombres par les formes quaternaires, que nous étudions dans ce Mémoire, nous conduisent à la question de l'équivalence arithmétique de ces formes. Dans cette nouvelle recherche, nous pourrons suivre encore longtemps l'analogie qui nous a déjà servi de guide, et l'on va voir s'établir par là de nouveaux rapports entre la théorie des nombres \emph{réels} et celle des nombres \emph{complexes}.

Nous obtiendrons, en effet, pour la réduction des formes \(f\), lorsqu'elles sont définies, des résultats entièrement semblables à ceux qui concernent les formes binaires de déterminant négatif. Puis, en faisant de ces résultats les éléments de principes nouveaux pour l'étude des fonctions homogènes à deux indéterminées et à coefficients complexes, nous donnerons un nouvel exemple de l'identité des méthodes relatives aux nombres réels et aux nombres complexes. Dans ce champ si vaste de recherches, nous nous proposerons surtout de revenir sur l'étude des formes du second degré, qui ont été déjà l'objet d'un Mémoire important de M. Dirichlet. Le travail du savant géomètre laissant de côté la question difficile de la distribution en \emph{périodes} de ces formes de même déterminant, j'essaierai dans un Mémoire spécial de combler cette lacune. On aura d'ailleurs, par ce que nous dirons plus bas des fractions continues complexes, une idée des fractions que nous emploierons.

1° \emph{A toute forme définie à coefficients quelconques}
\[f=Avv_0+Bvu_0+B_0v_0u+Cuu_0\]
\emph{correspond toujours une transformée arithmétiquement équivalente}
\[F=\mathfrak{A}VV_0+\mathfrak{B}VU_0+\mathfrak{B}_0V_0U+\mathfrak{C}UU_0,\]
\emph{telle que \(\mathfrak{A}\) soit non plus grand que \(\mathfrak{C}\), et qu'en faisant}
\[\mathfrak{B}=m+n\sqrt{-1}, \quad \mathfrak{B}_0=m-n\sqrt{-1},\]
\emph{on ait, abstraction faite des signes,}
\[2m\leqq\mathfrak{A}, \quad 2n\leqq\mathfrak{A}.\]

\NFolio{HM54}{252}Concevons qu'on effectue dans \(f\) toutes les substitutions
\[\begin{aligned} v&=aV+bU, & v_0&=a_0V_0+b_0U_0, \\ u&=cV+dU, & u_0&=c_0V_0+d_0U_0, \end{aligned}\]
où \(a\), \(b\), \(c\), \(d\) désignent indéfiniment des entiers complexes au déterminant \(ad-bc\equiv 1\Sic{47}\), et \(a_0\), \(b_0\), \(c_0\), \(d_0\) leurs conjugués respectifs. Cela étant, formons un premier groupe dans l'ensemble des transformées ainsi obtenues, de celles où le coefficient de \(VV_0\) est le plus petit possible; puis, dans ce groupe, considérons toutes celles où le coefficient de \(UU_0\) est lui-même un minimum. Je dis que la forme unique, ou les diverses formes auxquelles on parviendra de la sorte, vérifieront les conditions énoncées.

Supposons, en effet, que l'une d'elles soit
\[F=\mathfrak{A}VV_0+\mathfrak{B}VU_0+\mathfrak{B}_0UV_0+\mathfrak{C}UU_0\]
et qu'on ait
\[\mathfrak{B}=m+n\sqrt{-1}, \quad \mathfrak{B}_0=m-n\sqrt{-1}.\]

Désignons par \(\mu\) et \(\nu\) deux quantités dont la valeur absolue soit l'unité, et qui aient respectivement le même signe que \(m\) et \(n\); si l'on fait dans \(F\) la substitution au déterminant \emph{un}
\[\begin{aligned} V&=V'-\mu U', & V_0&=V_0'-\mu U_0', \\ U&=U', & U_0&=U_0', \end{aligned}\]
on trouvera une transformée
\[F'=\mathfrak{A}'V'V_0'+\mathfrak{B}'V'U_0'+\mathfrak{B}_0'V_0'U'+\mathfrak{C}'U'U_0',\]
dans laquelle
\[\mathfrak{A}'=\mathfrak{A}, \quad \mathfrak{C}'=\mathfrak{A}-2\mu m+\mathfrak{C}.\]
Or il suit, de la manière même dont \(F\) a été définie et obtenue, qu'on aura nécessairement
\[\mathfrak{C}\geqq\mathfrak{A}, \quad \mathfrak{C}'\geqq\mathfrak{C};\]
et cette dernière inégalité revient à
\[2\mu m\leqq\mathfrak{A}.\]

Considérons en second lieu la substitution
\[\begin{aligned} V&=V'+\nu\sqrt{-1}U', & V_0&=V_0'-\nu\sqrt{-1}U_0', \\ U&=U', & U_0&=U_0', \end{aligned}\] \NFolio{HM54}{253}qui est encore au déterminant \emph{un}, on arrivera tout à fait de même à la condition
\[2\nu n\leqq\mathfrak{A}.\]

Ainsi notre théorème est démontré.

Nous donnerons le nom de \emph{réduites} aux formes \(F\), qui vérifient les conditions précédentes, et nous réservons pour la suite de ces recherches la discussion complète des divers cas dans lesquels deux formes réduites sont équivalentes sans être identiques, cette discussion étant intimement liée à celle des divers ordres d'équivalence impropre dont nous avons parlé plus haut.

2° Les conditions qui viennent d'être établies conduisent immédiatement à la suivante:
\[\mathfrak{B}\mathfrak{B}_0<\frac{1}{2}\mathfrak{A}^{2},\]
et \emph{a fortiori}
\[\mathfrak{B}\mathfrak{B}_0<\frac{1}{2}\mathfrak{A}\mathfrak{C}.\]

On en conclut
\[\mathfrak{A}\mathfrak{C}<2(\mathfrak{A}\mathfrak{C}-\mathfrak{B}\mathfrak{B}_0),\]
ou encore
\[\mathfrak{A}\mathfrak{C}<2(AC-BB_0),\]
puisque \(F\) et \(f\) ont même \emph{invariant}. Cette notion d'invariant, si facile à obtenir, est au reste la seule que supposent les théorèmes que nous venons d'établir, et qui donnent lieu à une longue suite de conséquences, comme nous pensons l'avoir déjà montré à propos des formes binaires dans notre Mémoire sur l'introduction des variables continues dans la théorie des nombres. Suivant ici une marche analogue, nous allons traiter en premier lieu les questions relatives à l'approximation des quantités imaginaires quelconques, par des fractions rationnelles complexes.

Considérons, pour cela, la forme suivante:
\[f=(v-au)(v_0-a_0u_0)+\frac{uu_0}{\delta^{2}},\]
dans laquelle \(a\) est une quantité imaginaire, \(a_0\) sa conjuguée, et \(\delta\) une quantité réelle quelconque. Soit
\[F=\mathfrak{A}VV_0+\mathfrak{B}VU_0+\mathfrak{B}_0V_0U+\mathfrak{C}UU_0\]
sa réduite, et
\[\begin{aligned} v&=mV+\mu U, & v_0&=m_0V_0+\mu_0U_0, \\ u&=nV+\nu U, & u_0&=n_0V_0+\nu_0U_0 \end{aligned}\] \NFolio{HM54}{254}la substitution propre à l'obtenir. La condition \(\mathfrak{A}\mathfrak{C}<-2\Delta\) donne pour le coefficient minimum \(\mathfrak{A}\) la limite \(\sqrt{-2\Delta}\). On a, d'ailleurs,
\[\Delta=-\frac{1}{\delta^{2}}, \quad \mathfrak{A}=(m-an)(m_0-a_0n_0)+\frac{nn_0}{\delta^{2}};\]
ainsi, pour une valeur quelconque donnée à \(\delta\), on peut toujours déterminer deux entiers complexes, \(m\) et \(n\), tels qu'on ait
\[(m-an)(m_0-a_0n_0)+\frac{nn_0}{\delta^{2}}<\frac{\sqrt{2}}{\delta}.\]

On tire de là les conséquences suivantes.

\emph{Premièrement}, les expressions
\[(m-an)(m_0-a_0n_0) \text{ et } \frac{nn_0}{\delta^{2}},\]
étant essentiellement positives, on a \emph{a fortiori}
\[\EqKey{or-eq-420-A}(m-an)(m_0-a_0n_0)<\frac{\sqrt{2}}{\delta}, \quad \frac{nn_0}{\delta^{2}}<\frac{\sqrt{2}}{\delta} \text{ ou } nn_0<\delta\sqrt{2}. \tag{A}\]

\emph{Secondement}, le produit des mêmes expressions étant moindre que le carré de leur demi-somme, on aura encore \emph{a fortiori}
\[(m-an)(m_0-a_0n_0)\times\frac{nn_0}{\delta^{2}}<\frac{1}{2\delta^{2}},\]
ou bien
\[(m-an)(m_0-a_0n_0)<\frac{1}{2nn_0},\]
et
\[\EqKey{or-eq-421-B}\left(\frac{m}{n}-a\right)\left(\frac{m_0}{n_0}-a_0\right)<\frac{1}{2n^{2}n_0^{2}}. \tag{B}\]

Or la \emph{première} relation \Go{or-eq-420-A}{(A)} montre qu'étant donnée une quantité imaginaire quelconque \(a\), on peut toujours en approcher par une fraction rationnelle complexe \(\frac{m}{n}\), de telle manière que la norme de \(m-an\) soit moindre que toute quantité donnée.

La \emph{seconde} relation \Go{or-eq-420-A}{(A)} donne l'ordre de grandeur du dénominateur de la fraction lorsqu'on fixe au-dessous de quelle limite doit se trouver la norme de \(m-an\).

La relation \Go{or-eq-421-B}{(B)} donne d'une manière précise la limite de l'erreur \NFolio{HM54}{255}\(\frac{m}{n}-a\), à quelque valeur de \(\delta\) que corresponde l'approximation obtenue.

D'un autre côté, si nous observons que, quel que soit \(\delta\), les entiers complexes \(m\) et \(n\) donnent le minimum de \(f\), nous serons amenés à cette nouvelle conséquence:

\emph{Il n'existe aucun système de deux autres nombres complexes, \(m'\) et \(n'\), tels que, la norme de \(n'\) étant moindre que la norme de \(n\), la norme de \(m'-an'\) soit aussi moindre que celle de \(m-an\).}

Ainsi l'expression \((m-an)(m_0-a_0n_0)\) représente un \emph{minimum} de l'expression \((v-au)(v_0-a_0u_0)\) relativement à toute valeur complexe entière \(n\) dont la norme ne dépasse pas une limite donnée. On peut encore dire que \(\frac{m}{n}\) approche plus de \(a\) que toute fraction dont le dénominateur aurait une norme moindre; car, l'hypothèse
\[n'n_0'<nn_0,\]
entraînant
\[(m'-an')(m_0'-a_0n_0')>(m-an)(m_0-an_0\Sic{48}),\]
on en déduit, en divisant membre à membre les inégalités qui sont de sens contraire,
\[\text{norme }\left(\frac{m'}{n'}-a\right)>\text{ norme }\left(\frac{m}{n}-a\right).\]

Nous pouvons enfin établir d'une manière complète et rigoureuse un théorème sur les fractions \(\frac{m}{n}\), que j'ai déjà donné dans mes Lettres à M. Jacobi sur la théorie des nombres.

Considérons deux minima consécutifs de la forme \(f\), auxquels correspondent les deux systèmes d'entiers complexes
\[v=m, \quad u=n; \quad v=m', \quad u=n';\]
on pourra concevoir deux valeurs infiniment voisines de \(\delta\), auxquelles appartiennent successivement les deux systèmes, de telle sorte qu'en désignant par \(\varepsilon\) une quantité infiniment petite, on ait
\[\begin{aligned} (m-an)(m_0-a_0n_0)+\frac{nn_0}{\delta^{2}}&<\frac{\sqrt{2}}{\delta}, \\ (m'-an')(m_0'-a_0n_0')+\frac{n'n_0'}{(\delta+\varepsilon)^{2}}&<\frac{\sqrt{2}}{\delta+\varepsilon}. \end{aligned}\] \NFolio{HM54}{256}Mettons cette seconde inégalité sous la forme
\[(m'-an')(m_0'-a_0n_0')+\frac{n'n_0'}{\delta^{2}}<\frac{\sqrt{2}}{\delta}+\eta,\]
\(\eta\) étant encore infiniment petit, et multiplions-la membre à membre avec la première. En faisant dans l'équation identique suivante:
\[\begin{aligned} &(MM_0+NN_0)(M'M_0'+N'N_0') \\ &\quad=(MM_0'+NN_0')(M_0M'+N_0N')+(M'N-MN')(M_0'N_0-M_0N_0') \end{aligned}\]
(qu'on trouve en cherchant le produit des déterminants
\[\begin{vmatrix} N & M \\ N' & M' \end{vmatrix} \text{ et } \begin{vmatrix} N_0 & M_0 \\ N_0' & M_0' \end{vmatrix}\]
qui figure dans le second membre):
\[\begin{aligned} M&=m-an, & M_0&=m_0-a_0n_0, \\ M'&=m'-an', & M_0'&=m_0'-a_0n_0'; \\ N&=\frac{n}{\delta}, & N_0&=\frac{n_0}{\delta}, \\ N'&=\frac{n'}{\delta}, & N_0'&=\frac{n_0'}{\delta}, \end{aligned}\]
le produit des premiers membres prendra la forme
\[\text{norme }\left[(m-an)(m_0'-a_0n_0')+\frac{nn_0'}{\delta^{2}}\right]+\frac{1}{\delta^{2}}\text{ norme }(mn'-m'n),\]
le produit des seconds membres étant
\[\frac{2}{\delta^{2}}+\frac{\eta\sqrt{2}}{\delta}.\]
Or, en négligeant \(\eta\) vis-à-vis des quantités finies, on en conclura, après avoir multiplié par \(\delta^{2}\),
\[\text{norme }(mn'-m'n)<2,\]
et, puisque \(m\), \(n\), \(m'\), \(n'\) sont des entiers complexes \Fn{On peut se demander pourquoi M. Hermite ne considère pas comme possible l'égalité norme \((mn'-m'n)=2\). En réalité, cette égalité pourrait avoir lieu, mais alors il serait possible d'introduire une approximation intermédiaire satisfaisant à la condition cherchée. E. P.},
\[\text{norme }(mn'-m'n)=1.\]

\NFolio{HM54}{257}Cette relation entre les fractions qui correspondent à deux approximations consécutives rattache complètement la théorie présente à la théorie élémentaire des fractions continues. Les principes sur lesquels nous nous sommes fondés ont donné bien rapidement, comme on voit, l'extension de cette théorie aux \emph{nombres complexes}. La marche plus naturelle qui consisterait à prendre le point de départ dans le procédé donné par M. Dirichlet pour obtenir le plus grand commun diviseur entre deux quantités complexes serait au contraire sujette à de nombreuses difficultés. Il nous semble particulièrement impossible d'établir simplement, en se plaçant à ce point de vue, les propriétés de minimum des expressions \(m-an\), \(\frac{m}{n}-a\): propriétés caractéristiques du mode d'approximation des quantités réelles par les fractions continues, et que donne tout d'abord notre méthode. Quant au théorème exprimé par la relation
\[(m-an)(m_0-a_0n_0)<\frac{1}{2nn_0},\]
M. Dirichlet l'a donné avec une limite numérique moins précise dans son admirable Mémoire sur la théorie des formes quadratiques à coefficients et indéterminées complexes. Le procédé, si ingénieux et si simple, employé dans cette occasion par l'illustre analyste, tout en conduisant par la voie la plus rapide à un résultat important, ne me semble pas pouvoir donner les rapports qui existent entre deux approximations consécutives, et qu'il faut cependant obtenir pour mettre dans toute son évidence l'analogie entre les nombres réels et les nombres complexes.

3° \emph{Les formes \(f\), à coefficients entiers et de même invariant, peuvent être distribuées en un nombre fini de classes.}

Les limitations données précédemment pour les coefficients des formes réduites font voir, en effet, que le nombre de ces réduites est essentiellement fini pour un invariant donné. On les trouvera toutes d'ailleurs par la méthode suivante:

Soit \(\Delta\) l'invariant proposé, et considérons, pour fixer les idées, seulement les formes \emph{positives}. On prendra pour \(\mathfrak{A}\) tous les nombres entiers réels qui ne surpassent pas \(\sqrt{-2\Delta}\), et à chaque valeur de \(\mathfrak{A}\) on fera correspondre une valeur de \(\mathfrak{B}\), représentée par le nombre \NFolio{HM54}{258}complexe \(x+y\sqrt{-1}\); \(x\), \(y\) constituant une solution de la congruence
\[x^{2}+y^{2}\equiv\Delta \quad \ModB{\mon{\mathfrak{A}}}\]
et tel qu'on ait en valeur absolue
\[2x\leqq\mathfrak{A}, \quad 2y\leqq\mathfrak{A}.\]

Quant à \(\mathfrak{C}\), on le déterminera par la relation
\[\mathfrak{B}\mathfrak{B}_0-\mathfrak{A}\mathfrak{C}=\Delta,\]
qui fournira toujours une valeur entière. Mais s'il arrive qu'on obtienne par là quelques formes dans lesquelles \(\mathfrak{C}\) soit \(<\mathfrak{A}\), elles seront à rejeter, et les autres seront évidemment des formes réduites.

Considérons par exemple le cas de \(\Delta=-1\), on aura la seule valeur \(\mathfrak{A}=1\), d'où \(\mathfrak{B}=0\) et, par suite, \(\mathfrak{C}=1\); ainsi, toutes les formes \(f\) d'invariant \(-1\) sont réductibles par le genre spécial de substitutions que nous considérons ici à la seule forme
\[VV_0+UU_0.\]

Ce résultat va nous conduire très simplement au théorème de Jacobi sur le nombre des représentations d'un nombre entier impair quelconque par une somme de quatre carrés.

\Head{XII\Sic{49}.}
1° \emph{Dans la théorie des formes \(f\) un nombre impair quelconque \(M\) est représentable par la forme \(vv_0+uu_0\).}

Nous avons établi en effet que la congruence
\[x^{2}+y^{2}\equiv -1 \quad \ModB{\mon{M}}\]
est toujours résoluble pour tout module impair. Or toutes les formes
\[F=MVV_0+(x+y\sqrt{-1})VU_0+(x-y\sqrt{-1})V_0U+\frac{x^{2}+y^{2}+1}{M}UU_0,\]
ayant pour invariant \(-1\), seront équivalentes à la réduite unique \(vv_0+uu_0\), que nous avons trouvée dans ce cas. Cela étant, soit
\[\begin{aligned} v&=aV+bU, & v_0&=a_0V_0+b_0U_0, \\ u&=cV+dU, & u_0&=c_0V_0+d_0U_0 \end{aligned}\] \NFolio{HM54}{259}une quelconque des substitutions au déterminant \(ad-bc=1\), qui donnent
\[vv_0+uu_0=MVV_0+(x+y\sqrt{-1})VU_0+(x-y\sqrt{-1})V_0U+\frac{x^{2}+y^{2}+1}{M}UU_0,\]
on trouvera
\[M=aa_0+cc_0;\]
ce qui constitue une représentation de \(M\) par la forme \(vv_0+uu_0\), qui est une somme de quatre carrés quand on la considère par rapport aux variables réelles.

Mais, comme conséquence de la théorie des formes \(f\), cette représentation possède ce caractère tout particulier que les deux entiers complexes \(a\) et \(c\) sont premiers entre eux. Nous sommes amenés par là à cette conclusion \Fn{En réalité M. Hermite n'établit pas la proposition énoncée, car \(a\) et \(c\) étant premiers entre eux, il n'en est pas nécessairement de même pour \(aa_0\) et \(cc_0\). Le théorème est cependant probablement exact. E. P.}:

\emph{Tout nombre impair est décomposable en quatre carrés et, parmi ces décompositions, il en existe toujours de telles que la somme de deux carrés soit sans diviseurs communs avec la somme de deux autres.}

2° Nous allons actuellement nous servir des propositions établies dans ce Mémoire, pour obtenir l'expression générale du nombre de toutes les représentations de cette espèce.

Représentons cette expression par \(\varphi(M)\). Des théorèmes établis (§ \Go{or-4-i378}{VI}) résulte qu'en désignant par \(\mu\) le nombre des solutions de la congruence
\[x^{2}+y^{2}\equiv -1 \quad \ModB{\mon{M}},\]
et par \(\delta\) le nombre des transformations en elle-même de la forme \(vv_0+uu_0\), on aura
\[\varphi(M)=\mu\delta.\]
Or nous établirons dans la suite de ces recherches que \(\delta=8\), de sorte que si l'on fait
\[M=p^{n}p_1^{n_1}\ldots p_{\omega}^{n_{\omega}},\]
on trouvera
\[\varphi(M)=\frac{8M}{pp_1\ldots p_{\omega}}\left[p-\left(\frac{-1}{p}\right)\right]\left[p_1-\left(\frac{-1}{p_1}\right)\right]\cdots\left[p_{\omega}-\left(\frac{-1}{p_{\omega}}\right)\right].\]
Ainsi, dans le cas où \(M\) ne renferme qu'à la première puissance des \NFolio{HM54}{260}nombres premiers \(\equiv -1 \ModB{\mon{4}}\), on aura
\[\left(\frac{-1}{p}\right)=-1, \quad \left(\frac{-1}{p_1}\right)=-1, \quad \ldots,\]
et la formule devenant
\[\varphi(M)=8(p+1)(p_1+1)\ldots(p_{\omega}+1),\]
on voit apparaître la fonction remarquable qui donne la somme de tous les diviseurs de \(M\). Mais alors on reconnaît de suite qu'il ne peut y avoir d'autres décompositions de \(M\) en quatre carrés, que celles qui résultent des représentations propres de \(M\) dans la théorie des formes \(f\) par \(vv_0+uu_0\). Donc, en désignant par \(\Phi(M)\) l'expression générale de toutes les représentations de \(M\) par une somme de quatre carrés, on aura dans ce cas:
\[\Phi(M)=\varphi(M)=8(p+1)(p_1+1)\ldots(p_{\omega}+1),\]
comme Jacobi l'a trouvé par la théorie des fonctions elliptiques.

3° Pour arriver en général à la détermination de \(\Phi(M)\), il nous faut recourir aux représentations impropres de \(M\), par la forme \(vv_0+uu_0\). Ces représentations ont lieu en faisant
\[\begin{aligned} v&=kg, & v_0&=k_0g_0, \\ u&=kh, & u_0&=k_0h_0, \end{aligned}\]
\(k\) étant le plus grand commun diviseur des nombres complexes \(u\) et \(v\). De là résulte
\[M=kk_0(gg_0+hh_0);\]
par conséquent, \(M\) est divisible par \(kk_0\), et la substitution
\[\begin{aligned} v&=g, & v_0&=g_0, \\ u&=h, & u_0&=h_0, \end{aligned}\]
fournit une représentation propre du nombre \(\frac{M}{kk_0}\) par la forme \(vv_0+uu_0\). Ayant ainsi trouvé les valeurs
\[\begin{aligned} v&=g, & v_0&=g_0, \\ u&=h, & u_0&=h_0, \end{aligned}\]
on en déduira celles où \(k\) est le plus grand commun diviseur de \(v\) et \(u\), en prenant
\[\begin{aligned} v&=kg, & v_0&=k_0g_0, \\ u&=kh, & u_0&=k_0h_0. \end{aligned}\] \NFolio{HM54}{261}De là nous pouvons facilement conclure toutes les décompositions possibles d'un nombre en quatre carrés.

Soit, en effet,
\[M=\mathrm{m}^{2}+\mathrm{m}'^{2}+\mathrm{m}''^{2}+\mathrm{m}'''^{2}.\]
Si, par exemple, les deux sommes \(\mathrm{m}^{2}+\mathrm{m}'^{2}\) et \(\mathrm{m}''^{2}+\mathrm{m}'''^{2}\) ont un diviseur commun, on sait par la théorie des formes binaires qu'il sera nécessairement une somme de deux carrés; donc, le plus grand commun diviseur \(m\) sera lui-même de la forme \(m=\alpha^{2}+\beta^{2}\), et la décomposition considérée résultera d'une représentation propre de \(\frac{M}{m}\), par la forme \(vv_0+uu_0\).

4° Ces considérations bien simples nous conduisent à exprimer la fonction \(\Phi(M)\) qui désigne le nombre de toutes les représentations de \(M\) par une somme de quatre carrés au moyen de la fonction \(\varphi(M)\). Soient, en effet, \(m_1\), \(m_2\), \(\ldots\), \(m_i\) les différents diviseurs de \(M\) qui sont décomposables en deux carrés; \(\mu_1\), \(\mu_2\), \(\ldots\), \(\mu_i\) les nombres de représentations de chacun de ces diviseurs par une pareille somme; on aura
\[\Phi(M)=\mu_1\varphi\left(\frac{M}{m_1}\right)+\mu_2\varphi\left(\frac{M}{m_2}\right)+\ldots+\mu_i\varphi\left(\frac{M}{m_i}\right).\]

Cette relation va nous donner le théorème de Jacobi, que nous allons établir dans le cas où les nombres premiers qui divisent \(M\) n'y entrent qu'à la première puissance.

Décomposons à cet effet \(M\) en deux facteurs, \(P\) et \(Q\), le premier formé du produit \(pp_1\ldots p_{\omega}\) des nombres premiers
\[\equiv +1 \quad \ModB{\mon{4}}\]
le second du produit \(qq_1\ldots q_{\varpi}\) des nombres premiers
\[\equiv -1 \quad \ModB{\mon{4}}.\]
Les diviseurs décomposables en deux carrés, et désignés dans la relation précédente par la lettre \(m\), seront, comme on sait, les divers termes du développement
\[(1+p)(1+p_1)\ldots(1+p_{\omega}).\]
Or il résulte de la théorie des formes binaires que, pour un diviseur \NFolio{HM54}{262}\(m\), composé de \(\lambda\) facteurs premiers, le nombre \(\mu\) correspondant sera \(2^{\lambda}\).

L'expression de \(\varphi(M)\)\Sic{50} peut donc s'écrire ainsi
\[\begin{aligned} \Phi(M)=\varphi(M)&+2\left[\varphi\left(\frac{M}{p}\right)+\varphi\left(\frac{M}{p_1}\right)+\ldots+\varphi\left(\frac{M}{p_{\omega}}\right)\right] \\ &+2^{2}\left[\varphi\left(\frac{M}{pp_1}\right)+\varphi\left(\frac{M}{pp_2}\right)+\ldots+\varphi\left(\frac{M}{p_{\omega-1}p_{\omega}}\right)\right] \\ &+2^{3}\left[\varphi\left(\frac{M}{pp_1p_2}\right)+\varphi\left(\frac{M}{pp_1p_3}\right)+\ldots+\varphi\left(\frac{M}{p_{\omega-2}p_{\omega-1}p_{\omega}}\right)\right], \\ \hdotsfor{2} \end{aligned}\]
Cela posé, d'après ce que nous avons obtenu précédemment en général,
\[\varphi(M)=8(p-1)(p_1-1)\ldots(p_{\omega}-1)(q+1)(q_1+1)\ldots(q_{\varpi}+1);\]
d'où l'on conclut les relations
\[\begin{aligned} \varphi\left(\frac{M}{p}\right)&=\frac{\varphi(M)}{p-1}, \\ \varphi\left(\frac{M}{pp_1}\right)&=\frac{\varphi(M)}{(p-1)(p_1-1)}, \\ \varphi\left(\frac{M}{pp_1p_2}\right)&=\frac{\varphi(M)}{(p-1)(p_1-1)(p_2-1)}, \\ \hdotsfor{2}, \end{aligned}\]
de sorte que l'expression de \(\Phi(M)\) prend cette nouvelle forme
\[\begin{aligned} \Phi(M)=\varphi(M)\Bigg[1+2\sum\frac{1}{p-1}&+2^{2}\sum\frac{1}{(p-1)(p_1-1)} \\ &+2^{3}\sum\frac{1}{(p-1)(p_1-1)(p_2-1)}+\ldots\Bigg], \end{aligned}\]
les signes \(\sum\) désignant successivement la somme des quantités \(\frac{1}{p-1}\), la somme de leurs produits deux à deux, trois à trois, etc. Or il est évident qu'on a ainsi le développement du produit
\[\left(1+\frac{2}{p-1}\right)\left(1+\frac{2}{p_1-1}\right)\cdots\left(1+\frac{2}{p_{\omega}-1}\right)\]
qu'on peut ramener à
\[\frac{p+1}{p-1}.\frac{p_1+1}{p_1-1}\cdots\frac{p_{\omega}+1}{p_{\omega}-1}.\]

\NFolio{HM54}{263}Nous obtenons donc, en supprimant le facteur commun \((p-1)(p_1-1)\ldots(p_{\omega}-1)\),
\[\Phi(M)=8(p+1)(p_1+1)\ldots(p_{\omega}+1)(q+1)(q_1+1)\ldots(q_{\varpi}+1);\]
ce qui est précisément le théorème de Jacobi.

Pour le cas plus compliqué où le nombre \(M\) contient des diviseurs premiers à des puissances quelconques, nous remettons à le traiter lorsque nous publierons la suite de ces recherches, dans l'espérance de la présenter d'une manière plus concise et plus élégante que nous ne pourrions le faire maintenant.

\Right{Paris, août 1853.}
\selectlanguage{french}\frenchspacing\NoAutoSpacing
\UnitStart{5}{No. 5}{5. Équation du cinquième degré (1858)}
\Source{\emph{C.~R.\ Acad.\ Sci.\ Paris} 46 (1858), p.~508; \emph{\OE uvres}~II, pp.~5--12}
\PaperTitle{\NFolio{HM58a}{5}SUR LA RÉSOLUTION DE L'ÉQUATION DU CINQUIÈME DEGRÉ.}
\Center{\emph{Comptes rendus de l'Académie des Sciences}, t. XLVI, 1858 (I), p. 508.}
On sait que l'équation générale du cinquième degré peut être ramenée, par une substitution dont les coefficients se déterminent sans employer d'autres irrationnalités que des radicaux carrés et cubiques, à la forme
\[x^{5}-x-a=0.\]
Ce résultat remarquable, dû au géomètre anglais M. Jerrard, est le pas le plus important qui ait été fait dans la théorie algébrique des équations du cinquième degré, depuis qu'Abel a démontré qu'il était impossible de les résoudre par radicaux. Cette impossibilité manifeste en effet la nécessité d'introduire quelque élément analytique nouveau dans la recherche de la solution, et, à ce titre, il semble naturel de prendre comme auxiliaire les racines de l'équation si simple dont nous venons de parler. Toutefois, pour légitimer véritablement son emploi comme élément essentiel de la résolution de l'équation générale, il restait à voir si cette simplicité de forme permettait effectivement d'arriver à quelque notion sur la nature de ses racines, de manière à saisir ce qu'il y a de propre et d'essentiel dans le mode d'existence de ces quantités, dont on ne sait jusqu'ici rien autre chose, si ce n'est qu'elles ne s'expriment point par radicaux. Or il est bien remarquable que l'équation de M. Jerrard se prête avec la plus grande facilité à cette recherche, et soit même, dans le sens que nous allons expliquer, susceptible d'une véritable résolution \NFolio{HM58a}{6}analytique. On peut en effet concevoir la question de la résolution des équations algébriques sous un point de vue différent de celui qui depuis longtemps a été indiqué par la résolution des équations des quatre premiers degrés, et auquel on s'est surtout attaché. Au lieu de chercher à représenter par une formule radicale à déterminations multiples le système des racines si étroitement liées entre elles lorsqu'on les considère comme fonctions des coefficients, on peut, ainsi que l'exemple en a été donné dans le troisième degré, chercher, en introduisant des variables auxiliaires, à obtenir les racines séparément exprimées par autant de fonctions distinctes et uniformes relatives à ces nouvelles variables. Dans le cas dont nous venons de parler, où il s'agit de l'équation
\[x^{3}-3x+2a=0,\]
il suffit, comme on sait, de représenter le coefficient \(a\) par le sinus d'un arc \(\alpha\) pour que les racines se séparent en ces trois fonctions bien déterminées
\[2\sin\frac{\alpha}{3}, \quad 2\sin\frac{\alpha+2\pi}{3}, \quad 2\sin\frac{\alpha+4\pi}{3}.\]
Or c'est un fait tout semblable que nous avons à exposer relativement à l'équation
\[x^{5}-x-a=0.\]
Seulement, au lieu des sinus ou cosinus, ce sont les transcendantes elliptiques qu'il sera nécessaire d'introduire, et nous allons en premier lieu en rappeler les définitions.

Soient \(K\) et \(K'\) les périodes de l'intégrale elliptique
\[\int\frac{d\varphi}{\sqrt{1-k^{2}\sin^{2}\varphi}},\]
c'est-à-dire
\[K=\int_{0}^{\frac{\pi}{2}}\frac{d\varphi}{\sqrt{1-k^{2}\sin^{2}\varphi}}, \quad K'=\int_{0}^{\frac{\pi}{2}}\frac{d\varphi}{\sqrt{1-k'^{2}\sin^{2}\varphi}},\]
et
\[q=e^{-\pi\frac{K'}{K}};\]
la racine quatrième du module et de son complément s'exprime au moyen de \(q\) par ces fonctions dont Jacobi a fait la découverte, \NFolio{HM58a}{7}savoir:
\[\begin{aligned} \sqrt[4]{k}&=\sqrt{2}\sqrt[8]{q}\frac{1-q^{4}-q^{8}+q^{20}+\ldots}{1+q-q^{2}-q^{5}-\ldots}=\sqrt{2}\sqrt[8]{q}\frac{\sum(-1)^{m}q^{6m^{2}+2m}}{\sum(-1)^{\frac{1}{2}m(m+1)}q^{\frac{1}{2}(3m^{2}+m)}}, \\ &=\sqrt{2}\sqrt[8]{q}\frac{1+q^{2}+q^{6}+q^{12}+\ldots}{1+q+q^{3}+q^{6}+\ldots}=\sqrt{2}\sqrt[8]{q}\frac{\sum q^{4m^{2}+2m}}{\sum q^{2m^{2}+m}}, \\ &=\sqrt{2}\sqrt[8]{q}\frac{1-q-q^{3}+q^{6}+\ldots}{1-2q^{2}+2q^{8}-2q^{18}+\ldots}=\sqrt{2}\sqrt[8]{q}\frac{\sum(-1)^{m}q^{2m^{2}+m}}{\sum(-1)^{m}q^{2m^{2}}}, \\ &=\sqrt{2}\sqrt[8]{q}\frac{1+q+q^{3}+q^{6}+\ldots}{1+2q+2q^{4}+2q^{9}+\ldots}=\sqrt{2}\sqrt[8]{q}\frac{\sum q^{2m^{2}+m}}{\sum q^{m^{2}}}; \\ \sqrt[4]{k'}&=\frac{1-q-q^{2}+q^{5}+q^{7}-q^{12}-\ldots}{1+q-q^{2}-q^{5}-q^{7}-q^{12}+\ldots}=\frac{\sum(-1)^{m}q^{\frac{1}{2}(3m^{2}+m)}}{\sum(-1)^{\frac{1}{2}m(m+1)}q^{\frac{1}{2}(3m^{2}+m)}}, \\ &=\frac{1-q-q^{3}+q^{6}+q^{10}-\ldots}{1+q+q^{3}+q^{6}+q^{10}+\ldots}=\frac{\sum(-1)^{m}q^{2m^{2}+m}}{\sum q^{2m^{2}+m}}, \\ &=\frac{1-2q+2q^{4}-2q^{9}+2q^{16}-\ldots}{1-2q^{2}+2q^{8}-2q^{18}+2q^{32}-\ldots}=\frac{\sum(-1)^{m}q^{m^{2}}}{\sum(-1)^{m}q^{2m^{2}}}, \\ &=\frac{1-2q^{2}+2q^{8}-2q^{18}+2q^{32}-\ldots}{1+2q+2q^{4}+2q^{9}+2q^{16}+\ldots}=\frac{\sum(-1)^{m}q^{2m^{2}}}{\sum q^{m^{2}}}. \end{aligned}\]
En posant
\[q=e^{i\pi\omega},\]
nous désignerons \(\sqrt[4]{k}\) par \(\varphi(\omega)\) et \(\sqrt[4]{k'}\) par \(\psi(\omega)\). Relativement à cette variable \(\omega\), on aura ainsi des fonctions affranchies de l'ambiguïté qui tient au facteur \(\sqrt[8]{q}\), et dont je vais en peu de mots indiquer les propriétés fondamentales. Elles découlent des relations \NFolio{HM58a}{8}suivantes, dont la démonstration est immédiate, savoir:
\[\begin{aligned} \varphi^{8}(\omega)+\psi^{8}(\omega)&=1, \\ \varphi\left(-\frac{1}{\omega}\right)&=\psi(\omega), \\ \varphi(\omega+1)&=e^{\frac{i\pi}{8}}\frac{\varphi(\omega)}{\psi(\omega)}, \\ \psi(\omega+1)&=\frac{1}{\psi(\omega)}. \end{aligned}\]
On en déduit que \(\varphi\left(\frac{c+d\omega}{a+b\omega}\right)\) et \(\psi\left(\frac{c+d\omega}{a+b\omega}\right)\) s'expriment simplement en \(\varphi(\omega)\) et \(\psi(\omega)\), \(a\), \(b\), \(c\), \(d\) étant des nombres entiers quelconques assujettis à la seule condition
\[ad-bc=1.\]
Les relations auxquelles on parvient de la sorte ayant une grande importance, non seulement pour l'objet que nous avons présentement en vue, mais pour la théorie des fonctions elliptiques et ses applications à l'arithmétique, je vais les indiquer en me bornant, pour abréger, aux valeurs de \(\varphi\left(\frac{c+d\omega}{a+b\omega}\right)\). J'observe à cet effet que la congruence
\[ad-bc\equiv 1 \quad \ModB{\mon{2}}\]
est susceptible de six solutions distinctes renfermées dans ce Tableau:
\[\begin{array}{|l|c|c|c|c|} \multicolumn{1}{c}{} & \multicolumn{1}{c}{a} & \multicolumn{1}{c}{b} & \multicolumn{1}{c}{c} & \multicolumn{1}{c}{d} \\ \hline \text{I.} & 1 & 0 & 0 & 1 \\ \hline \text{II.} & 0 & 1 & 1 & 0 \\ \hline \text{III.} & 1 & 1 & 0 & 1 \\ \hline \text{IV.} & 1 & 1 & 1 & 0 \\ \hline \text{V.} & 1 & 0 & 1 & 1 \\ \hline \text{VI.} & 0 & 1 & 1 & 1 \\ \hline \end{array}\] \NFolio{HM58a}{9}et d'où résultent autant de formes différentes pour les expressions \(\frac{c+d\omega}{a+b\omega}\). Cela posé, nous aurons suivant chacun de ces six cas ces équations
\[\varphi\left(\frac{c+d\omega}{a+b\omega}\right)=\varphi(\omega)e^{\frac{i\pi}{8}[d(c+d)-1]}, \tag{I}\]
\[\varphi\left(\frac{c+d\omega}{a+b\omega}\right)=\psi(\omega)e^{\frac{i\pi}{8}[c(c-d)-1]}, \tag{II}\]
\[\varphi\left(\frac{c+d\omega}{a+b\omega}\right)=\frac{1}{\varphi(\omega)}e^{\frac{i\pi}{8}[d(d-c)-1]}, \tag{III}\]
\[\varphi\left(\frac{c+d\omega}{a+b\omega}\right)=\frac{1}{\psi(\omega)}e^{\frac{i\pi}{8}[c(c+d)-1]}, \tag{IV}\]
\[\varphi\left(\frac{c+d\omega}{a+b\omega}\right)=\frac{\varphi(\omega)}{\psi(\omega)}e^{\frac{i\pi}{8}cd}, \tag{V}\]
\[\varphi\left(\frac{c+d\omega}{a+b\omega}\right)=\frac{\psi(\omega)}{\varphi(\omega)}e^{-\frac{i\pi}{8}cd}. \tag{VI}\]

Nous rappellerons encore cette propriété fondamentale, qu'en désignant par \(n\) un nombre premier et posant
\[v=\varphi(n\omega), \quad u=\varphi(\omega),\]
\(v\) et \(u\) sont liés par une équation de degré \(n+1\), qui présente ainsi un type nouveau d'équations algébriques dont les racines se séparent analytiquement par l'introduction d'une nouvelle variable. En désignant, en effet, par \(\varepsilon\) un nombre qui soit \(1\) ou \(-1\), suivant que \(2\) est résidu ou non-résidu quadratique par rapport à \(n\), les \(n+1\) racines \(u\Sic{51}\) seront
\[\varepsilon\varphi(n\omega) \text{ et } \varphi\left(\frac{\omega+16m}{n}\right),\]
\(m\) étant un nombre entier pris suivant le module \(n\) \Fn{La détermination de \(\varepsilon\) a été donnée par M. Sohnke dans un excellent travail publié dans le Tome 16 du \emph{Journal de Crelle} sous le titre: \emph{Æquationes modulares pro transformatione functionum ellipticarum.}}. Mais, sans insister ici sur les autres propriétés remarquables des équations modulaires, je m'attacherai seulement au fait si important annoncé par Galois, et qui consiste en ce qu'elles sont susceptibles d'un \NFolio{HM58a}{10}abaissement au degré inférieur d'une unité dans les cas de
\[n=5, \quad n=7 \text{ et } n=11.\]
Bien que nous ne possédions que quelques fragments de ses travaux sur cette question, il n'est pas difficile, en suivant la voie qu'il a ouverte, de retrouver la démonstration de cette belle proposition; mais on n'arrive ainsi qu'à s'assurer de la possibilité de la réduction, et une lacune importante restait à remplir pour pousser la question jusqu'à son dernier terme \Fn{Postérieurement à mes premières recherches restées inédites, mais dont les résultats avaient été annoncés (\emph{Œuvres de Jacobi}, t. II, p. 249), un géomètre italien distingué, M. Betti, a publié un travail sur le même sujet dans les \emph{Annales de M. Tortolini.}}. Après des tentatives qui remontent à une époque déjà éloignée, j'ai trouvé que dans le cas de l'équation modulaire du sixième degré
\[u^{6}-v^{6}+5u^{2}v^{2}(u^{2}-v^{2})+4uv(1-u^{4}v^{4})=0,\]
on y parvenait aisément en considérant la fonction suivante:
\[\begin{aligned} \Phi(\omega)=\left[\varphi\Sic{52}(5\omega)+\varphi\left(\frac{\omega}{5}\right)\right]&\left[\varphi\left(\frac{\omega+16}{5}\right)-\varphi\left(\frac{\omega+4.16}{5}\right)\right] \\ \times&\left[\varphi\left(\frac{\omega+2.16}{5}\right)-\varphi\left(\frac{\omega+3.16}{5}\right)\right]. \end{aligned}\]
Effectivement, les quantités
\[\Phi(\omega), \quad \Phi(\omega+16), \quad \Phi(\omega+2.16), \quad \Phi(\omega+3.16), \quad \Phi(\omega+4.16)\]
sont les racines d'une équation du cinquième degré dont les coefficients contiennent rationnellement \(\varphi(\omega)\), savoir:
\[\Phi^{5}-2^{4}.5^{3}\Phi\varphi^{4}(\omega)\psi^{16}(\omega)-2^{6}\sqrt{5^{5}}\varphi^{3}(\omega)\psi^{16}(\omega)[1+\varphi^{8}(\omega)]=0.\]
Or on voit qu'on ramène cette équation à celle de M. Jerrard en faisant simplement
\[\Phi=\sqrt[4]{2^{4}5^{3}}\varphi(\omega)\psi^{4}(\omega)x,\]
car il vient par là
\[x^{5}-x-\frac{2}{\sqrt[4]{5^{5}}}\frac{1+\varphi^{8}(\omega)}{\varphi^{2}(\omega)\psi^{4}(\omega)}=0.\] \NFolio{HM58a}{11}Donc, il ne restera plus, pour arriver à l'expression des racines de l'équation
\[x^{5}-x-a=0\]
par la fonction \(\Phi(\omega)\), qu'à déterminer \(\omega\) ou plutôt \(\varphi(\omega)\) par la condition suivante:
\[\frac{2}{\sqrt[4]{5^{5}}}\frac{1+\varphi^{8}(\omega)}{\varphi^{2}(\omega)\psi^{4}(\omega)}=a.\]

Soit, pour simplifier,
\[A=\frac{\sqrt[4]{5^{5}}}{2}a,\]
et prenons pour inconnue \(\varphi^{4}(\omega)\) ou le module \(k\) lui-même de l'intégrale elliptique; on parviendra à une équation du quatrième degré
\[k^{4}+A^{2}k^{3}+2k^{2}-A^{2}k+1=0,\]
qui est susceptible d'une solution analytique sous le point de vue précisément où nous sommes placé en ce moment, car, en faisant
\[\frac{4}{A^{2}}=\sin\alpha,\]
on trouvera ces expressions des racines
\[k=\operatorname{tang}\frac{\alpha}{4}, \quad \operatorname{tang}\frac{\alpha+2\pi}{4}, \quad \operatorname{tang}\frac{\pi-\alpha}{4}, \quad \operatorname{tang}\frac{3\pi-\alpha}{4}.\]
Faisant choix de l'une d'elles pour module, afin d'en déduire la valeur correspondante de \(\omega\), on aura, pour les racines de l'équation de M. Jerrard, ces valeurs de \(x\)
\[\begin{gathered} \frac{1}{\sqrt[4]{2^{4}5^{3}}}\frac{\Phi(\omega)}{\varphi(\omega)\psi^{4}(\omega)}, \quad \frac{1}{\sqrt[4]{2^{4}5^{3}}}\frac{\Phi(\omega+16)}{\varphi(\omega)\psi^{4}(\omega)}, \quad \frac{1}{\sqrt[4]{2^{4}5^{3}}}\frac{\Phi(\omega+2.16)}{\varphi(\omega)\psi^{4}(\omega)}, \\ \frac{1}{\sqrt[4]{2^{4}5^{3}}}\frac{\Phi(\omega+3.16)}{\varphi(\omega)\psi^{4}(\omega)}, \quad \frac{1}{\sqrt[4]{2^{4}5^{3}}}\frac{\Phi(\omega+4.16)}{\varphi(\omega)\psi^{4}(\omega)}. \end{gathered}\]
C'est donc la résolution de l'équation, en tant que les racines se trouvent représentées séparément par des fonctions uniformes. Quant au calcul numérique, la convergence extraordinaire des séries qui figurent au numérateur et au dénominateur de \(\varphi(\omega)\) le rendra très court, même dans le cas où \(q\) sera imaginaire, car on \NFolio{HM58a}{12}sait que son module peut toujours être abaissé au-dessous de la limite \(e^{-\pi\sqrt{\frac{3}{4}}}=0,0658\). On peut aussi faire le développement suivant les puissances ascendantes de \(q\), ce qui donne, en posant pour simplifier \(q^{\frac{1}{5}}=\mathfrak{q}\),
\[\Phi(\omega)=\sqrt{2^{3}5}\sqrt[8]{\mathfrak{q}^{3}}(1+\mathfrak{q}-\mathfrak{q}^{2}+\mathfrak{q}^{3}-8\mathfrak{q}^{5}-9\mathfrak{q}^{6}+8\mathfrak{q}^{7}-9\mathfrak{q}^{8}+\ldots),\]
et l'on trouverait, pour le carré et le cube de \(\Phi(\omega)\),
\[\begin{aligned} \Phi^{2}(\omega)&=2^{3}5\sqrt[4]{\mathfrak{q}^{3}}(1+2\mathfrak{q}-\mathfrak{q}^{2}+3\mathfrak{q}^{4}-18\mathfrak{q}^{5}-33\mathfrak{q}^{6}+14\mathfrak{q}^{7}+\ldots), \\ \Phi^{3}(\omega)&=\sqrt{2^{9}5^{3}}\sqrt[8]{\mathfrak{q}^{9}}(1+3\mathfrak{q}-2\mathfrak{q}^{3}+6\mathfrak{q}^{4}-24\mathfrak{q}^{5}-79\mathfrak{q}^{6}+\ldots). \end{aligned}\]
La première des séries entre parenthèses manque des puissances de \(\mathfrak{q}\) dont l'exposant est \(\equiv 4, \mon{5}\), la deuxième et la troisième des puissances dont les exposants sont respectivement \(\equiv 3\) et \(\equiv 2, \mon{5}\). D'ailleurs le changement de \(\omega\) en \(\omega+16m\) reviendra à multiplier la quantité \(\mathfrak{q}\) par les diverses racines cinquièmes de l'unité.

J'observerai enfin que le système des cinq fonctions \(\Phi(\omega+16m)\) possède, par rapport aux substitutions \(\frac{c+d\omega}{a+b\omega}\) qui appartiennent à la première classe, des propriétés toutes semblables à celles de \(\varphi(\omega)\). Effectivement, en faisant, pour abréger,
\[\Phi(\omega+16m)=\Phi_m(\omega),\]
on trouvera, par exemple,
\[\begin{aligned} \Phi_m(\omega+2a)&=\Phi_{m+2a}(\omega)e^{-\frac{i\pi a}{4}}, \\ \Phi_m\left(\frac{\omega}{1+2a\omega}\right)&=\Phi_{4a^{3}+m+2am^{2}+3a^{2}m^{3}}(\omega); \end{aligned}\]
l'indice du troisième degré en \(m\) étant pris suivant le module 5.

Dans l'une des prochaines séances, j'aurai l'honneur de présenter à l'Académie les résultats analogues aux précédents et auxquels je suis parvenu, pour la réduction de l'équation modulaire du huitième degré au septième et de l'équation modulaire du douzième degré au onzième.

\selectlanguage{french}\frenchspacing\NoAutoSpacing
\UnitStart{6}{No. 6}{6. Lettre à Tannery (1900)}
\Source{\emph{\OE uvres}~II, pp.~13--21}
\PaperTitle{\NFolio{HM58a}{13}LETTRE DE CHARLES HERMITE A M. JULES TANNERY SUR LES FONCTIONS MODULAIRES \Fn{Nous reproduisons une Lettre d'Hermite à M. Jules Tannery, où se trouve la démonstration des formules seulement énoncées dans l'article qui précède sur l'équation du cinquième degré. Cette Lettre a déjà été publiée par MM. Tannery et Molk dans leur \emph{Traité sur la théorie des fonctions elliptiques}, en intercalant quelques explications complémentaires avec renvois à certaines parties du \emph{Traité}. Nous donnons ici le texte même de la Lettre d'Hermite que M. Tannery a bien voulu nous communiquer, en corrigeant seulement de légères inadvertances. E. P.}.}
\Right{« Saint-Jean-de-Luz, villa Bel-air, 24 septembre 1900.}
» Mon cher ami,

» Je viens dégager ma parole et m'acquitter bien tardivement, il me faut l'avouer, de ma promesse de vous démontrer les formules concernant les quantités \(\varphi\left(\frac{c+d\omega}{a+b\omega}\right)\) données dans mon ancien article \emph{Sur l'équation du cinquième degré.}

» Le bon air de la mer m'a aidé à surmonter la torpeur qui faisait obstacle à mon travail; j'en profite pour échapper aux remords de ma conscience, et, en pensant que vous avez sous les yeux cet article, j'aborde comme il suit la question.

» Mon point de départ se trouve dans les formules de la page 2 et de la page 3, qui donnent les expressions de \(\sqrt[4]{k}\) et de \(\sqrt[4]{k'}\) comme fonctions uniformes de \(q\), ou plutôt de \(\omega\), en posant \(\omega=\frac{iK'}{K}\), et, parmi ces formules d'une extrême importance dont la découverte est due à Jacobi, j'envisagerai pour mon objet la suivante, à savoir:
\[\sqrt[4]{k'}=\frac{1-2q+2q^{4}+\ldots}{1-2q^{2}+2q^{8}+\ldots}=\frac{\sum(-1)^{n}q^{n^{2}}}{\sum(-1)^{n}q^{2n^{2}}} \quad (n=0, \pm 1, \pm 2, \ldots).\]

\NFolio{HM58a}{14}» J'y introduirai tout d'abord la quantité \(\omega\), en me servant, au lieu des fonctions \(\Theta\), \(H\), \(\ldots\), de la série
\[\theta_{\mu,\nu}(x)=\sum(-1)^{n\nu}e^{i\pi\left[(2n+\mu)x+\frac{\omega}{4}(2n+\mu)^{2}\right]} \quad (n=0, \pm 1, \pm 2, \ldots)\]
[\emph{voir} mon article \emph{Sur quelques formules relatives à la transformation des fonctions elliptiques} (\emph{Journ. de Liouville}, 1858)], et j'écrirai
\[\sqrt[4]{k'}=\frac{\theta_{0,1}(0\,|\,\omega)}{\theta_{0,1}(0\,|\,2\omega)},\]
ou plus simplement
\[\sqrt[4]{k'}=\frac{\theta_{0,1}(\omega)}{\theta_{0,1}(2\omega)}.\]
J'ai posé, comme vous savez,
\[\sqrt[4]{k}=\varphi(\omega), \quad \sqrt[4]{k'}=\psi(\omega);\]
on aura donc
\[\psi\left(\frac{c+d\omega}{a+b\omega}\right)=\frac{\theta_{0,1}\left(\frac{c+d\omega}{a+b\omega}\right)}{\theta_{0,1}\left(2\frac{c+d\omega}{a+b\omega}\right)}.\]
Dans cette égalité, \(a\), \(b\), \(c\), \(d\) désignent des entiers assujettis à la condition \(ad-bc=1\); je ferai la supposition qu'ils appartiennent au premier cas (page 4), où \(b\) et \(c\) sont pairs, \(a\) et \(d\) impairs, et je ferai
\[b=2b', \quad 2c=c';\]
nous aurons ainsi
\[\psi\left(\frac{c+d\omega}{a+b\omega}\right)=\frac{\theta_{0,1}\left(\frac{c+d\omega}{a+b\omega}\right)}{\theta_{0,1}\left(\frac{c'+d.2\omega}{a+b'.2\omega}\right)},\]
et, comme nous conservons la condition \(ad-b'c'=1\), la question se trouve ramenée à celle qui concerne la transformation de la fonction \(\theta_{\mu,\nu}(x)\). Dans l'article cité tout à l'heure, j'ai obtenu les résultats suivants, dont je vais maintenant faire usage.

» Soit en général, pour des valeurs quelconques de \(a\), \(b\), \(c\), \(d\),
\[\begin{aligned} \mu_1&=a\mu+b\nu+ab, \\ \nu_1&=c\mu+d\nu+cd, \\ \delta&=e^{-\frac{i\pi}{4}(ac\mu^{2}+2bc\mu\nu+bd\nu^{2}+2abc\mu+2abd\nu+ab^{2}c)}; \end{aligned}\] \NFolio{HM58a}{15}puis, en supposant \(b\) positif,
\[\begin{aligned} S&=\sum e^{-\frac{i\pi a}{b}\left(\rho-\frac{1}{2}b\right)^{2}} \quad (\rho=0, 1, 2, \ldots, b-1), \\ T&=\frac{S\delta}{\sqrt{-ib(a+b\omega)}}, \end{aligned}\]
le signe de la racine carrée étant pris de manière que sa partie réelle soit positive. Nous aurons l'égalité
\[\theta_{\mu,\nu}[(a+b\omega)x,\omega]e^{i\pi b(a+b\omega)x^{2}}=T\theta_{\mu_1,\nu_1}\left(x,\frac{c+d\omega}{a+b\omega}\right),\]
et nous en concluons, pour \(x=0\),
\[\theta_{\mu,\nu}(\omega)=T\theta_{\mu_1,\nu_1}\left(\frac{c+d\omega}{a+b\omega}\right).\]

» La condition de \(b\) positif peut toujours s'obtenir en changeant, comme il est permis, le signe des quatre entiers \(a\), \(b\), \(c\), \(d\). Cela étant, la somme \(S\) s'exprime comme il suit, au moyen du symbole \(\left(\frac{a}{b}\right)\) de la théorie des résidus quadratiques.

» Supposons que \(b\) soit pair. Je ferai \(b=2^{k}b_1\), \(b_1\) étant impair, et l'on aura, suivant que l'exposant \(k\) est pair ou impair,
\[S=\sqrt{b}\left(\frac{-a}{b_1}\right)e^{\frac{i\pi}{8}[a^{2}+1+3(ab_1+1)^{2}+(b_1-1)^{2}]},\]
ou bien
\[S=\sqrt{b}\left(\frac{-a}{b_1}\right)e^{\frac{i\pi}{8}[3(ab_1+1)^{2}+(b_1-1)^{2}]}\Sic{53}.\]

» Je vais faire, en entrant dans tous les détails du calcul, l'application de ces formules aux quantités
\[\theta_{0,1}\left(\frac{c+d\omega}{a+b\omega}\right) \text{ et } \theta_{0,1}\left(\frac{c'+d.2\omega}{a+b'.2\omega}\right).\]
Je supposerai qu'on ait
\[a\equiv 1, \quad b\equiv 0, \quad c\equiv 0, \quad d\equiv 1 \quad \ModB{\mon{2}}.\]
Ce sera donc le premier des six cas qu'il faudra considérer; nous verrons bientôt que tous les autres s'en déduisent immédiatement.

» Soient d'abord \(\mu=0\), \(\nu=1\). Des deux nombres
\[\begin{aligned} \mu_1&=b+ab, \\ \nu_1&=d+cd, \end{aligned}\] \NFolio{HM58a}{16}le premier est pair, et même multiple de 4, le second est impair. Ayant donc en général
\[\theta_{2\mu,2\nu+1}(x,\omega)=(-1)^{\mu}\theta_{0,1}(x,\omega),\]
nous en concluons l'égalité
\[\theta_{0,1}(\omega)=T.\theta_{0,1}\left(\frac{c+d\omega}{a+b\omega}\right).\]

» J'ajoute qu'on peut mettre sous une forme plus simple la quantité
\[\delta=e^{-\frac{i\pi}{4}(bd+2abd+ab^{2}c)}\]
qui entre dans la valeur du facteur
\[T=\frac{S\delta}{\sqrt{-ib(a+b\omega)}}.\]
Des hypothèses faites sur les entiers \(a\), \(b\), \(c\), \(d\) résulte, en effet, la congruence
\[bd+2abd+ab^{2}c\equiv -bd \quad \ModB{\mon{8}},\]
ce qui permet d'écrire
\[\delta=e^{\frac{i\pi}{4}bd}.\]

» Si nous passons ensuite à la quantité \(\theta_{0,1}\left(\frac{c'+d.2\omega}{a+b'.2\omega}\right)\), où \(b'=\frac{b}{2}\) et \(c'=2c\) remplacent \(b\) et \(c\), \(a\) et \(d\) ne changeant pas, on a
\[\begin{aligned} \mu_1&=b'+ab', \\ \nu_1&=d+c'd; \end{aligned}\]
le premier de ces deux nombres est encore pair et le second impair, mais \(\mu_1\) n'est pas nécessairement divisible par 4, et, par conséquent, on a l'égalité
\[\theta_{0,1}(2\omega)=(-1)^{\frac{b'+ab'}{2}}T'.\theta_{0,1}\left(\frac{c'+d.2\omega}{a+b'.2\omega}\right),\]
où \(T'\) représente ce que devient, dans ce second cas, le facteur \(T\).

» Désignons aussi par \(\delta'\) et \(S'\) les nouvelles valeurs de \(\delta\) et de \(S\); on aura
\[T'=\frac{S'\delta'}{\sqrt{-ib'(a+b'.2\omega)}},\] \NFolio{HM58a}{17}c'est-à-dire
\[T'=\frac{S'\delta'}{\sqrt{-\frac{1}{2}ib(a+b\omega)}},\]
et nous en concluons
\[\frac{T'}{T}=\sqrt{2}\frac{S'\delta'}{S\delta}.\]

» Je m'arrêterai à cette formule, et je remarquerai en premier lieu que, en passant de \(S\) à \(S'\), le nombre \(b\) est remplacé par \(\frac{b}{2}\). Il en résulte que, ayant posé \(b=2^{k}b_1\), l'exposant \(k\) varie de l'une à l'autre d'une unité. Cela étant, la comparaison des valeurs de \(S\) et de \(S'\) nous donne l'égalité
\[S'=\frac{1}{\sqrt{2}}e^{\frac{i\pi}{8}(a^{2}-1)}S,\]
d'où résulte
\[\frac{T'}{T}=\frac{e^{\frac{i\pi}{8}(a^{2}-1)}\delta'}{\delta}.\]

» Ceci posé, écrivons le facteur \((-1)^{\frac{b'+ab'}{2}}\) sous la forme \(e^{\frac{i\pi}{4}(b+ab)}\), et employons l'expression de \(\delta'\), à savoir:
\[\delta'=e^{-\frac{i\pi}{4}(b'd+2ab'd+ab'^{2}c')}=e^{-\frac{i\pi}{8}(bd+2abd+ab^{2}c)};\]
on aura ainsi
\[(-1)^{\frac{b'+ab'}{2}}\frac{T'}{T}=e^{\frac{i\pi}{8}[a^{2}-1+2b(1+a)-3bd-2abd-ab^{2}c]}.\]

» Or, on vérifie facilement la congruence suivante:
\[2b(1+a)-3bd-2abd-ab^{2}c\equiv -ab \quad \ModB{\mon{16}}, \tag{A}\]
faisant, en effet, passer tous les termes dans un même membre et divisant par \(b\), qui est pair, elle peut s'écrire
\[2(1-ad)+3(a-d)-abc\equiv 0 \quad \ModB{\mon{8}},\]
puis, d'après la condition \(ad-bc=1\),
\[-2bc+3(a-d)-a(ad-1)\equiv 0 \quad \ModB{\mon{8}};\]
mais, \(b\) et \(c\) étant pairs et \(a\) impair, on a
\[2bc\equiv 0,\quad a^{2}\equiv 1 \quad \ModB{\mon{8}};\]
elle deviendra donc simplement
\[4(a-d)\equiv 0 \quad \ModB{\mon{8}},\] \NFolio{HM58a}{18}ce qui a lieu, en effet, \(a\) et \(d\) étant impairs. Nous avons, en conséquence,
\[(-1)^{\frac{b'+ab'}{2}}\frac{T'}{T}=e^{\frac{i\pi}{8}(a^{2}-ab-1)}.\]

» Nous obtenons ensuite, au moyen de l'expression qui a été notre point de départ,
\[\psi(\omega)=\frac{\theta_{0.1}(\omega)}{\theta_{0,1}(2\omega)},\]
la relation fondamentale
\[\EqKey{or-eq-477-I}\psi\left(\frac{c+d\omega}{a+b\omega}\right)=\psi(\omega)e^{\frac{i\pi}{8}(a^{2}-ab-1)}. \tag{I}\]

» On en tire les deux systèmes de formules concernant les fonctions \(\varphi(\omega)\) et \(\psi(\omega)\) pour tous les cas que présentent les entiers \(a\), \(b\), \(c\), \(d\), pris selon le module 2. Ces cas sont indiqués dans le Tableau suivant, que j'ai donné dans mon article \emph{Sur l'Équation du cinquième degré}:
\[\begin{array}{|l|c|c|c|c|} \hline  & a & b & c & d \\ \hline \text{I}\ldots & 1 & 0 & 0 & 1 \\ \hline \text{II}\ldots & 0 & 1 & 1 & 0 \\ \hline \text{III}\ldots & 1 & 1 & 0 & 1 \\ \hline \text{IV}\ldots & 1 & 1 & 1 & 0 \\ \hline \text{V}\ldots & 1 & 0 & 1 & 1 \\ \hline \text{VI}\ldots & 0 & 1 & 1 & 1 \\ \hline \end{array}\]

» En premier lieu, je change, dans l'équation \Go{or-eq-477-I}{(I)}, \(\omega\) en \(-\frac{1}{\omega}\) et \(a\), \(b\), \(c\), \(d\) en \(b\), \(-a\), \(d\), \(-c\); on trouve ainsi
\[\EqKey{or-eq-479-II}\psi\left(\frac{c+d\omega}{a+b\omega}\right)=\varphi(\omega)e^{\frac{i\pi}{8}(b^{2}+ab-1)}. \tag{II}\]

\NFolio{HM58a}{19}» Dans la même équation, je remplace ensuite \(\omega\) par \(\omega-1\), \(a\) et \(c\) par \(a+b\) et \(c+d\); il vient
\[\EqKey{or-eq-480-V}\psi\left(\frac{c+d\omega}{a+b\omega}\right)=\frac{1}{\psi(\omega)}e^{\frac{i\pi}{8}(a^{2}+ab-1)}. \tag{V}\]
Passant à l'équation \Go{or-eq-479-II}{(II)}, je change \(\omega\) en \(\omega+1\), \(a\) et \(c\) en \(a-b\) et \(c-d\), ce qui donne
\[\psi\left(\frac{c+d\omega}{a+b\omega}\right)=\frac{\varphi(\omega)}{\psi(\omega)}e^{\frac{i\pi}{8}ab}. \tag{IV}\]

» Je continue en remplaçant, dans \Go{or-eq-480-V}{(V)}, \(\omega\) par \(-\frac{1}{\omega}\) et \(a\), \(b\), \(c\), \(d\) par \(b\), \(-a\), \(d\), \(-c\), et j'obtiens
\[\psi\left(\frac{c+d\omega}{a+b\omega}\right)=\frac{1}{\varphi(\omega)}e^{\frac{i\pi}{8}(b^{2}-ab-1)}. \tag{VI}\]

» Pour avoir le système complet des formules cherchées, il ne me reste plus qu'à changer dans cette équation \(\omega\) en \(\omega-1\), \(a\) et \(c\) en \(a+b\) et \(c+d\); on a ainsi
\[\psi\left(\frac{c+d\omega}{a+b\omega}\right)=\frac{\psi(\omega)}{\varphi(\omega)}e^{-\frac{i\pi}{8}ab}, \tag{III}\]
en employant l'égalité
\[\varphi(\omega-1)=e^{-\frac{i\pi}{8}}\frac{\varphi(\omega)}{\psi(\omega)}.\]

» Voici maintenant les résultats réunis et mis en regard des six cas énumérés dans le Tableau précédent:
\[\psi\left(\frac{c+d\omega}{a+b\omega}\right)=\psi(\omega)e^{\frac{i\pi}{8}(a^{2}-ab-1)}, \tag*{I.}\]
\[\psi\left(\frac{c+d\omega}{a+b\omega}\right)=\varphi(\omega)e^{\frac{i\pi}{8}(b^{2}+ab-1)}, \tag*{II.}\]
\[\psi\left(\frac{c+d\omega}{a+b\omega}\right)=\frac{\psi(\omega)}{\varphi(\omega)}e^{-\frac{\pi}{8}ab}\Sic{54}, \tag*{III.}\]
\[\psi\left(\frac{c+d\omega}{a+b\omega}\right)=\frac{\varphi(\omega)}{\psi(\omega)}e^{\frac{i\pi}{8}ab}, \tag*{IV.}\]
\[\psi\left(\frac{c+d\omega}{a+b\omega}\right)=\frac{1}{\psi(\omega)}e^{\frac{i\pi}{8}(a^{2}+ab-1)}, \tag*{V.}\]
\[\psi\left(\frac{c+d\omega}{a+b\omega}\right)=\frac{1}{\varphi(\omega)}e^{\frac{i\pi}{8}(b^{2}-ab-1)}. \tag*{VI.}\]

\NFolio{HM58a}{20}» J'ai à y joindre enfin les formules qui concernent la fonction \(\varphi(\tau\Sic{55})\). Je remplacerai à cet effet \(a\), \(b\), \(c\), \(d\) par \(-c\), \(-d\), \(a\), \(b\); on change ainsi
\[\psi\left(\frac{c+d\omega}{a+b\omega}\right)\]
en
\[\varphi\left(\frac{c+d\omega}{a+b\omega}\right)\]
et aux divers cas
\[\text{(I)},\quad \text{(II)},\quad \text{(III)},\quad \text{(IV)},\quad \text{(V)},\quad \text{(VI)},\]
se substituent ceux-ci
\[\text{(II)},\quad \text{(I)},\quad \text{(VI)},\quad \text{(V)},\quad \text{(IV)},\quad \text{(III)}.\]

» Nous avons ainsi ce second système de relations
\[\varphi\left(\frac{c+d\omega}{a+b\omega}\right)=\varphi(\omega)e^{\frac{i\pi}{8}(d^{2}+cd-1)}, \tag*{I.}\]
\[\varphi\left(\frac{c+d\omega}{a+b\omega}\right)=\psi(\omega)e^{\frac{i\pi}{8}(c^{2}-cd-1)}, \tag*{II.}\]
\[\varphi\left(\frac{c+d\omega}{a+b\omega}\right)=\frac{1}{\varphi(\omega)}e^{\frac{i\pi}{8}(d^{2}-cd-1)}, \tag*{III.}\]
\[\varphi\left(\frac{c+d\omega}{a+b\omega}\right)=\frac{1}{\psi(\omega)}e^{\frac{i\pi}{8}(c^{2}+cd-1)}, \tag*{IV.}\]
\[\varphi\left(\frac{c+d\omega}{a+b\omega}\right)=\frac{\varphi(\omega)}{\psi(\omega)}e^{\frac{i\pi}{8}cd}, \tag*{V.}\]
\[\varphi\left(\frac{c+d\omega}{a+b\omega}\right)=\frac{\psi(\omega)}{\varphi(\omega)}e^{-\frac{i\pi}{8}cd}. \tag*{VI.}\]

» J'observe enfin que les deux séries de formules établies, dans le cas où \(b\) est positif, subsistent dans tous les cas, comme on le voit en changeant \(a\), \(b\), \(c\), \(d\) en \(-a\), \(-b\), \(-c\), \(-d\).

» Ce sont bien les résultats que j'ai indiqués et dont je me reproche d'avoir tant tardé à vous donner la démonstration que vous m'avez demandée\Fn{Les formules précédentes n'ont pas toutes la même forme que les formules de la Note sur l'équation du cinquième degré (p. 9 de ce volume), mais elles se ramènent à celles-ci si l'on tient compte des congruences auxquelles satisfont les entiers \(a\), \(b\), \(c\), \(d\). E. P.}. Mais cette démonstration, je dois le reconnaître, \emph{opere peracto}, ne me contente point: elle est longue, indirecte \NFolio{HM58a}{21}surtout; elle repose en entier sur le hasard d'une formule de Jacobi, oubliée et comme perdue parmi tant de découvertes dues à son génie. Je vous l'envoie, mon cher ami, \emph{valeat quantum}, en vous informant que je serai revenu dans quelques jours, et à votre disposition pour tout ce que vous aurez à me demander. Et nous causerons aussi d'autre chose que d'Analyse, nous argumenterons, nous nous disputerons. De ma proximité de l'Espagne je rapporte des cigarettes d'Espagnoles; si vous ne venez pas en fumer avec votre collaborateur d'aujourd'hui, votre professeur d'autrefois, c'est que vous avez le cœur d'un tigre.

» \emph{Totus tuus et toto corde.}

\Right{» \Name{Ch.} HERMITE. »}
\selectlanguage{french}\frenchspacing\NoAutoSpacing
\UnitStart{7}{No. 7}{7. Équation du quatrième degré (1858)}
\Source{\emph{C.~R.\ Acad.\ Sci.\ Paris} 46 (1858), p.~715; \emph{\OE uvres}~II, pp.~22--29}
\PaperTitle{\NFolio{HM58b}{22}SUR LA RÉSOLUTION DE L'ÉQUATION DU QUATRIÈME DEGRÉ.}
\Center{\emph{Comptes rendus de l'Académie des Sciences}, t. XLVI, 1858 (I), p. 715.}
La théorie des formes cubiques à trois indéterminées conduit à plusieurs équations remarquables du quatrième degré qui jouent en particulier un rôle important dans la détermination des points d'inflexion des courbes du troisième ordre. L'étude de ces équations m'ayant fait remarquer qu'elles offrent la plus étroite affinité avec celles qu'on rencontre dans la transformation du troisième ordre des fonctions elliptiques, il ne m'a pas paru inutile de m'arrêter à ce rapprochement qui peut-être conduira à comparer de même les équations du neuvième degré dont dépendent les coordonnées des points d'inflexion, avec celle qui se présente pour exprimer, par exemple, \(\operatorname{sin\,am}\frac{x}{3}\) par \(\operatorname{sin\,am}x\). Cette analogie, d'ailleurs, m'a ouvert la voie pour représenter par les transcendantes elliptiques les racines de l'équation générale du quatrième degré, ce qui était le résultat auquel je désirais principalement parvenir. Avant d'exposer cette recherche qui se lie naturellement à celles que j'ai eu l'honneur de communiquer à l'Académie sur l'équation du cinquième degré, je rappellerai l'origine et j'indiquerai les propriétés principales de ces équations spéciales du quatrième degré, auxquelles conduit la théorie des formes cubiques à trois indéterminées.

Soient, en employant les mêmes désignations que M. Cayley\Fn{Je renverrai, pour les expressions de \(HU\), \(PU\), etc., au beau travail du savant géomètre, publié dans les \emph{Transactions de la Société Royale}, sous le titre: \emph{Third memoir upon Quantics}, et je me bornerai à donner ici leurs formes canoniques qui sont: \[\begin{aligned} U&=x^{3}+y^{3}+z^{3}+6lxyz, \\ HU&=l^{2}(x^{3}+y^{3}+z^{3})-(1+2l^{3})xyz, \\ PU&=-l(x^{3}+y^{3}+z^{3})-(1-4l^{3})xyz, \\ QU&=(1-10l^{3})(x^{3}+y^{3}+z^{3})-6l^{2}(5+4l^{3})xyz, \\ S&=-4l+4l^{4}, \\ T&=1-20l^{3}-8l^{6}, \\ S_1&=1+8l^{3}. \end{aligned}\]}, \NFolio{HM58b}{23}\(U\) une forme cubique quelconque, \(HU\), \(PU\), \(QU\) le covariant et les deux formes adjointes du troisième degré par rapport aux indéterminées, \(S\) et \(T\) les deux invariants de M. Aronhold, et \(S_1\) une quantité définie par la condition
\[S^{3}+S_1^{3}=T^{2},\]
ces équations seront
\[\EqKey{or-eq-492-1}f(x)=x^{4}-6Sx^{2}-8Tx-3S^{2}=0, \tag{1}\]
\[\EqKey{or-eq-492-2}f_1(x)=x^{4}-6S_1x^{2}-8Tx-3S_1^{2}=0, \tag{2}\]
\[\EqKey{or-eq-492-3}F(x)=12Sx^{4}+8Tx^{3}-6S^{2}x^{2}-6STx-T^{2}-\frac{1}{4}S^{3}=0, \tag{3}\]
et voici leurs propriétés essentielles. Soient \(\delta\) une racine de la première et \(\Delta\) une racine de la troisième, les deux fonctions
\[\delta U+6HU,\quad 6\Delta PU+QU\]
seront décomposables en facteurs linéaires. Désignons encore par \(\delta_1\) une racine de l'équation \Go{or-eq-492-2}{(2)} qui a été déduite de l'équation \Go{or-eq-492-1}{(1)} en permutant \(S\) et \(S_1\), on aura
\[\delta_1=\frac{3}{d^{2}},\]
en nommant \(d\) le déterminant de la substitution propre à réduire \(U\) à la forme canonique
\[x^{3}+y^{3}+z^{3}+6lxyz.\]
Ces quantités \(\delta\), \(\delta_1\), \(\Delta\) auront d'ailleurs les relations suivantes:
\[\begin{gathered} \Delta=\frac{1}{4}\left(\delta+\frac{S}{\delta}\right),\quad \Delta=-\frac{1}{2}\frac{1}{S}\left(T+\frac{S_1^{2}}{\delta_1}\right), \\ \delta_1=\frac{24S_1^{2}}{f'(\delta)}\Sic{56},\quad \delta=\frac{24S^{2}}{f_1'(\delta)}\Sic{57}\Sic{58}. \end{gathered}\] \NFolio{HM58b}{24}Ceci posé, je comparerai d'abord à l'équation modulaire
\[v^{4}+2u^{3}v^{3}-2uv-u^{4}=0\]
les équations \Go{or-eq-492-1}{(1)} et \Go{or-eq-492-2}{(2)}. On sait qu'en faisant \(u=\varphi(\omega)\), on a, pour \(v\), les quatre valeurs
\[v=-\varphi(3\omega),\quad \varphi\left(\frac{\omega}{3}\right),\quad \varphi\left(\frac{\omega+16}{3}\right),\quad \varphi\left(\frac{\omega+2.16}{3}\right);\]
or, en posant
\[k^{2}=\frac{2\sqrt{S^{3}}}{T+\sqrt{S^{3}}}\]
et
\[K=\int_{0}^{1}\Sic{59}\frac{d\varphi}{\sqrt{1-k^{2}\sin^{2}\varphi}},\quad K'=\int_{0}^{1}\Sic{60}\frac{d\varphi}{\sqrt{1-k'^{2}\sin^{2}\varphi}},\quad \omega=\frac{iK'}{K},\]
on obtiendra, pour les quatre racines \(\delta\), les expressions suivantes:
\[\EqKey{or-eq-492-4}\left\{\begin{aligned} &\sqrt{S}\left[1-2\frac{\varphi(3\omega)}{\varphi^{3}(\omega)}\right],\quad \sqrt{S}\left[1+2\frac{\varphi\left(\frac{\omega+16}{3}\right)}{\varphi^{3}(\omega)}\right]. \\ &\sqrt{S}\left[1+2\frac{\varphi\left(\frac{\omega}{3}\right)}{\varphi^{3}(\omega)}\right],\quad \sqrt{S}\left[1+2\frac{\varphi\left(\frac{\omega+2.16}{3}\right)}{\varphi^{3}(\omega)}\right]. \end{aligned}\right. \tag{4}\]

Maintenant, si l'on change \(S\) en \(S_1\), afin d'arriver aux formules analogues pour les racines \(\delta_1\) de l'équation \Go{or-eq-492-2}{(2)}, on sera conduit au module
\[l^{2}=\frac{2\sqrt{S_1^{3}}}{T+\sqrt{S_1^{3}}};\]
or à la relation \(S^{3}+S_1^{3}=T^{2}\) correspondra, entre \(k\) et \(l\), celle-ci:
\[l=\frac{2\sqrt{k'}}{1+k'};\]
d'où résulte immédiatement cette conséquence que l'on passe de \(\delta\) à \(\delta_1\) en changeant simplement \(\omega\) en \(-\frac{1}{2\omega}\).

Mais il est une autre équation du quatrième degré que présente également la transformation du troisième ordre des fonctions elliptiques, et à laquelle se ramènent d'une manière plus immédiate encore les équations \Go{or-eq-492-1}{(1)} et \Go{or-eq-492-2}{(2)}. Je veux parler de la \NFolio{HM58b}{25}relation entre le multiplicateur \(M\) et le module \(k\), qui est, en faisant \(\frac{1}{M}=z\)\Fn{Jacobi a appelé le premier l'attention sur ces équations qui offrent un grand intérêt, en particulier pour cette théorie de la multiplication complexe, sur laquelle M. Kronecker a récemment communiqué à l'Académie de Berlin des résultats aussi beaux qu'importants. Mais, jusqu'ici, on ne connaissait que l'équation donnée par Jacobi, et qui se rapporte à la transformation du cinquième ordre. Celle que j'ai employée a été calculée par le P. Joubert qui, suivant l'exemple donné par M. Sohnke pour les équations modulaires, s'est occupé avec succès de leur formation, et les a obtenues pour le cinquième, le septième et le onzième ordre, sous les formes suivantes: \[(M-1)^{5}\left(M-\frac{1}{5}\right)+\frac{2^{8}}{5}k^{2}k'^{2}M^{5}=0,\] \[\begin{aligned} k'^{2}(M+1)^{7}\left(M-\frac{1}{7}\right)&+k^{2}(M-1)^{7}\left(M+\frac{1}{7}\right) \\ &+3.2^{8}k^{2}k'^{2}M^{6}+\frac{2^{11}}{7}k^{2}k'^{2}(k^{2}-k'^{2})M^{7}=0, \end{aligned}\] \[\begin{aligned} k'^{2}(M+1)^{11}\left(M-\frac{1}{11}\right)&+k^{2}(M-1)^{11}\left(M+\frac{1}{11}\right) \\ &+\frac{2^{12}}{11}k^{2}k'^{2}(k^{2}-k'^{2})(15-2^{17}\Sic{61}k^{2}k'^{2})M^{11} \\ &+3.2^{8}k^{2}k'^{2}(111+2^{9}k^{2}k'^{2})M^{10}+83.2^{11}.k^{2}k'^{2}(k^{2}-k'^{2})M^{9} \\ &+21.2^{9}k^{2}k'^{2}M^{8}+2^{12}k^{2}k'^{2}(k^{2}-k'^{2})M^{7}+33.2^{8}k^{2}k'^{2}M^{6}=0. \end{aligned}\] \NPar Un autre résultat très intéressant, obtenu aussi par le P. Joubert, consiste en ce que, si l'on nomme \(M\), \(M'\), \(M''\), etc. les racines de l'équation pour le cinquième ordre, la fonction suivante des racines analogue à celle qui m'a donné la résolution de l'équation de M. Jerrard, savoir: \[x=(M\Sic{62}-M')(M''-M''')(M^{\text{IV}}-M^{\text{V}}),\] satisfait à cette équation \[x(x^{2}+5^{2}.2^{8}k^{2}k'^{2})^{2}=5^{2}.2^{22}k^{4}k'^{4}(1-4k^{2}k'^{2})\sqrt{5}.\] \NPar [M. Hermite donne ici la substitution qui peut ramener l'équation à la forme de Jerrard; mais, comme elle n'est pas exacte, nous ne la reproduisons pas.] E. P.}:
\[z^{4}-6z^{2}-8(1-2k^{2})z-3=0.\]

En comparant cette équation avec l'équation \Go{or-eq-492-1}{(1)}, introduisant le module
\[k^{2}=\frac{T+\sqrt{S^{3}}}{2\sqrt{S^{3}}},\]
et faisant usage de l'expression de \(M\) donnée par Jacobi dans les \NFolio{HM58b}{26}\emph{Fundamenta}, on obtient, pour les quatre racines \(\delta\), les valeurs suivantes:
\[\EqKey{or-eq-495-5}\left\{\begin{aligned} &\sqrt{S}\frac{\sin^{2}\operatorname{am}\frac{4}{3}K}{\sin^{2}\operatorname{coam}\frac{4}{3}K},\quad \sqrt{S}\frac{\sin^{2}\operatorname{am}\frac{4}{3}(K+iK')}{\sin^{2}\operatorname{coam}\frac{4}{3}(K+iK')}, \\ &\sqrt{S}\frac{\sin^{2}\operatorname{am}\frac{4}{3}iK'}{\sin^{2}\operatorname{coam}\frac{4}{3}iK'},\quad \sqrt{S}\frac{\sin^{2}\operatorname{am}\frac{4}{3}(K-iK')}{\sin^{2}\operatorname{coam}\frac{4}{3}(K-iK')}. \end{aligned}\right. \tag{5}\]

A ces formules je joindrai celles qui représentent les racines \(\Delta\) de l'équation \Go{or-eq-492-3}{(3)}, et où les fonctions elliptiques ont encore le même module, savoir:
\[\left\{\begin{aligned} &\frac{1}{2}\sqrt{S}\frac{1+\cos^{2}\operatorname{am}\frac{4}{3}K}{\sin^{2}\operatorname{am}\frac{4}{3}K},\quad \frac{1}{2}\sqrt{S}\frac{1+\cos^{2}\operatorname{am}\frac{4}{3}(K+iK')}{\sin^{2}\operatorname{am}\frac{4}{3}(K+iK')}, \\ &\frac{1}{2}\sqrt{S}\frac{1+\cos^{2}\operatorname{am}\frac{4}{3}iK'}{\sin^{2}\operatorname{am}\frac{4}{3}iK'},\quad \frac{1}{2}\sqrt{S}\frac{1+\cos^{2}\operatorname{am}\frac{4}{3}(K-iK')}{\sin^{2}\operatorname{am}\frac{4}{3}(K-iK')}. \end{aligned}\right. \tag{6}\]

Voici donc, au point de vue où je me suis placé dans mes recherches sur l'équation du cinquième degré, la résolution de ces équations spéciales du quatrième degré qui s'offrent dans la théorie des formes cubiques à trois variables. Ces résultats, ainsi que je l'ai dit plus haut, ouvrent la voie pour traiter d'une manière analogue l'équation générale, et parvenir à exprimer séparément les racines par des fonctions bien déterminées. Mais, avant d'entrer dans cette recherche, qui exige des principes dont je parlerai dans un autre article, je ferai encore une remarque essentielle sur les formules précédentes. Elles dépendent du radical \(\sqrt{S}\), et il importe de bien saisir de quelle manière elles subsistent dans leur ensemble lorsque l'on change le signe de ce radical. Considérons en particulier les formules \Go{or-eq-495-5}{(5)}; on reconnaît d'abord qu'en mettant \(-\sqrt{S}\) au lieu de \(\sqrt{S}\), le module se change dans son complément. Or, on sait par la théorie de la transformation que le multiplicateur \(M\), lorsqu'on y remplace \(k\) par \(k'\), se change en \(-M\). Nos formules restent donc les mêmes, parce que les deux facteurs \NFolio{HM58b}{27}qui y entrent deviennent simultanément de signes opposés. Chacune des racines cependant ne reste pas la même lorsque l'on change ainsi le module dans son complément, ou \(\omega\) en \(-\frac{1}{\omega}\), et le Tableau suivant, montrant de quelle manière elles s'échangent alors les unes dans les autres, fera bien complètement saisir toutes les conséquences de l'ambiguïté inhérente au radical que nous avons employé:
\[\omega\left\{\begin{aligned} &\sqrt{S}\frac{\sin^{2}\operatorname{am}\frac{4}{3}K}{\sin^{2}\operatorname{coam}\frac{4}{3}K}, \\ &\sqrt{S}\frac{\sin^{2}\operatorname{am}\frac{4}{3}iK'}{\sin^{2}\operatorname{coam}\frac{4}{3}iK'}, \\ &\sqrt{S}\frac{\sin^{2}\operatorname{am}\frac{4}{3}(K+iK')}{\sin^{2}\operatorname{coam}\frac{4}{3}(K+iK')}, \\ &\sqrt{S}\frac{\sin^{2}\operatorname{am}\frac{4}{3}(K-iK')}{\sin^{2}\operatorname{coam}\frac{4}{3}(K-iK')}. \end{aligned}\right. \quad -\frac{1}{\omega}\left\{\begin{aligned} &\sqrt{S}\frac{\sin^{2}\operatorname{am}\frac{4}{3}iK'}{\sin^{2}\operatorname{coam}\frac{4}{3}iK'}, \\ &\sqrt{S}\frac{\sin^{2}\operatorname{am}\frac{4}{3}K}{\sin^{2}\operatorname{coam}\frac{4}{3}K}, \\ &\sqrt{S}\frac{\sin^{2}\operatorname{am}\frac{4}{3}(K-iK')}{\sin^{2}\operatorname{coam}\frac{4}{3}(K-iK')}, \\ &\sqrt{S}\frac{\sin^{2}\operatorname{am}\frac{4}{3}(K+iK')}{\sin^{2}\operatorname{coam}\frac{4}{3}(K+iK')}. \end{aligned}\right.\]

Les formules relatives aux racines \(\Delta\) donnent lieu à des résultats entièrement semblables, et, quant aux formules \Go{or-eq-492-4}{(4)}, je me bornerai à remarquer que, les deux modules
\[\frac{2\sqrt{S^{3}}}{T+\sqrt{S^{3}}}\text{ et }\frac{T+\sqrt{S^{3}}}{2\sqrt{S^{3}}}\]
étant réciproques, elles sont identiques au fond avec les formules \Go{or-eq-495-5}{(5)} et peuvent s'y ramener par la substitution de \(\frac{\omega}{1+\omega}\) à \(\omega\). Je ne m'arrêterai pas non plus aux relations qui existent entre les racines de chacune des équations
\[f(x)=0,\quad f_1(x)=0,\quad F(x)=0,\]
et auxquelles conduisent aisément les expressions que nous avons données. Seulement j'observerai que ces équations, comme celles de la théorie des fonctions elliptiques que j'ai employées, n'appartiennent pas au type d'irrationnalités le plus complexe de \NFolio{HM58b}{28}l'équation générale du quatrième degré. Effectivement, si l'on considère à leur égard l'équation en \(V\) de Galois, dont le degré distingue et caractérise d'une manière si précise ce qu'on peut appeler les \emph{divers ordres d'irrationnalités}, on la trouve seulement du douzième degré, tandis que dans le cas général elle est nécessairement du vingt-quatrième. Il existe donc pour ces équations des fonctions non symétriques, exprimables rationnellement par les coefficients, et le type de ces fonctions est donné très simplement par le produit des cinq\Sic{63} différences des racines. De là découlent, pour la théorie des fonctions elliptiques, d'importantes conséquences, se résumant dans ce fait: que \emph{le produit de deux fonctions \(\varphi(\omega)\) et \(\psi(\omega)\) est le cube d'une nouvelle fonction également bien déterminée.} Une formule depuis longtemps obtenue par Jacobi [\emph{Fundamenta}, § 36, équat. (4)] donnait déjà, il est vrai, la notion de cette nouvelle transcendante, mais sans conduire à aucune de ses propriétés, que je vais indiquer succinctement en terminant cette Note. Et d'abord je la définirai par l'équation
\[\chi(\omega)=\sqrt[6]{2}\sqrt[24]{q}(1-q)(1+q^{2})(1-q^{3})(1+q^{4})\ldots,\]
en faisant toujours \(q=e^{i\pi\omega}\), de sorte que, relativement à \(\omega\), on obtienne une expression entièrement déterminée. Cela posé, on aura ces relations qui se démontrent immédiatement, savoir:
\[\begin{gathered} \chi^{3}(\omega)=\varphi(\omega)\psi(\omega), \\ \chi(\omega+1)=e^{\frac{i\pi}{24}}\frac{\chi(\omega)}{\psi(\omega)},\quad \chi\left(-\frac{1}{\omega}\right)=\chi(\omega). \end{gathered}\]

Voici maintenant celles qui se rapportent aux substitutions de la forme \(\frac{c+d\omega}{a+b\omega}\), \(a\), \(b\), \(c\), \(d\) étant des nombres entiers assujettis à la condition \(ad-bc=1\), et qu'il importait surtout d'obtenir. Distinguant, ainsi que je l'ai déjà fait dans une circonstance toute semblable, ces substitutions en six classes [\emph{voir} ma Note sur l'équation du cinquième degré\Fn{Page 8 de ce Volume. E. P.}], et posant, pour abréger,
\[\rho=e^{\frac{2i\pi}{3}(ab+ac+bd-ab^{2}c)},\] \NFolio{HM58b}{29}on aura
\[\chi\left(\frac{c+d\omega}{a+b\omega}\right)=\rho\chi(\omega)\left(\frac{2}{ad}\right)e^{-\frac{3i\pi}{8}(ab-cd)}, \tag{I}\]
\[\chi\left(\frac{c+d\omega}{a+b\omega}\right)=\rho\chi(\omega)\left(\frac{2}{bc}\right)e^{\frac{3i\pi}{8}(ab-cd)}, \tag{II}\]
\[\chi\left(\frac{c+d\omega}{a+b\omega}\right)=-\rho\frac{\chi(\omega)}{\varphi(\omega)}\left(\frac{2}{d}\right)e^{-\frac{3i\pi}{8}(ab+cd)}, \tag{III}\]
\[\chi\left(\frac{c+d\omega}{a+b\omega}\right)=-\rho\frac{\chi(\omega)}{\psi(\omega)}\left(\frac{2}{c}\right)e^{\frac{3i\pi}{8}(ab+cd)}, \tag{IV}\]
\[\chi\left(\frac{c+d\omega}{a+b\omega}\right)=-\rho\frac{\chi(\omega)}{\psi(\omega)}\left(\frac{2}{a}\right)e^{\frac{3i\pi}{8}(ab+cd)}, \tag{V}\]
\[\chi\left(\frac{c+d\omega}{a+b\omega}\right)=-\rho\frac{\chi(\omega)}{\varphi(\omega)}\left(\frac{2}{b}\right)e^{-\frac{3i\pi}{8}(ab+cd)}. \tag{VI}\]

Les symboles \(\left(\frac{2}{a}\right)\), \(\left(\frac{2}{b}\right)\) indiquent, suivant l'usage, le caractère quadratique du dénominateur par rapport au nombre 2.

J'espère pouvoir présenter dans une autre occasion les conséquences de ces théorèmes pour l'Arithmétique.

\selectlanguage{french}\frenchspacing\NoAutoSpacing
\UnitStart{8}{No. 8}{8. Théorèmes d’Algèbre (1858)}
\Source{\emph{C.~R.\ Acad.\ Sci.\ Paris} 46 (1858), p.~961; \emph{\OE uvres}~II, pp.~30--37}
\PaperTitle{\NFolio{HM58b}{30}SUR QUELQUES THÉORÈMES D'ALGÈBRE ET LA RÉSOLUTION DE L'ÉQUATION DU QUATRIÈME DEGRÉ.}
\Center{\emph{Comptes rendus de l'Académie des Sciences}, t. XLVI, 1858 (I), p. 961.}
On sait que toute équation \(f(x)=0\) peut être transformée en une autre du même degré en \(y\) par la substitution \(y=\varphi(x)\), où \(\varphi x\) désigne une fonction rationnelle. Ce procédé de transformation, qui est si fréquemment employé en Algèbre, va nous servir pour ramener l'équation générale du quatrième degré aux équations particulières qui ont été considérées dans un précédent article, et dont j'ai exprimé les racines au moyen des fonctions elliptiques. Mais, en raison de son importance, et notamment de son application à la résolution de l'équation du cinquième degré, ce mode de transformation m'a paru demander une étude nouvelle, et je commencerai d'abord par en donner les résultats.

\emph{Soit}
\[f(x)=ax^{n}+bx^{n-1}+\ldots+gx^{2}+hx+k=0\]
\emph{l'équation proposée; l'expression la plus générale de \(\varphi x\) sera, comme on le sait, une fonction entière du degré \(n-1\), savoir:}
\[\varphi(x)=t+t_0x+t_1x^{2}+\ldots+t_{n-2}x^{n-1}.\]
Cela posé, en représentant la transformée en \(y\) par
\[y^{n}+p_1y^{n-1}+p_2y^{n-2}+\ldots+p_n=0,\]
l'un quelconque des coefficients, tel que \(p_i\), sera une fraction ayant pour dénominateur \(a^{(n-1)i}\), et pour numérateur une fonction entière, \NFolio{HM58b}{31}homogène, de degré \(i\) par rapport à \(t\), \(t_0\), \(t_1\), \(\ldots\), \(t_{n-2}\), et de degré \((n-1)i\) par rapport aux coefficients \(a\), \(b\), \(\ldots\), \(h\), \(k\). Ce degré si élevé rend en quelque sorte impraticable le calcul de l'équation en \(y\); aussi ce qui a été obtenu de plus important par la considération de cette transformée, en particulier le théorème de M. Jerrard sur l'équation du cinquième degré, ne semble établi qu'à titre de possibilité, en raison de l'excessive complication des opérations nécessaires pour parvenir à un résultat effectif. Mais on peut surmonter ces difficultés par la proposition suivante:

\emph{Soit}
\[\begin{aligned} t&=aT+bT_0+\ldots+gT_{n-3}+hT_{n-2}, \\ t_0&=aT_0+bT_1+\ldots+gT_{n-2}, \\ \hdotsfor{2}, \\ t_{n-3}&=aT_{n-3}+bT_{n-2}, \\ t_{n-2}&=aT_{n-2}. \end{aligned}\]

\emph{Cette substitution effectuée dans la fonction \(p_i\) la changera en une fonction \(P_i\) du même degré par rapport aux indéterminées nouvelles \(T\), \(T_0\), \(T_1\), \(\ldots\), \(T_{n-2}\), mais débarrassée de tout dénominateur, et du degré \(i\) seulement par rapport aux coefficients \(a\), \(b\), \(\ldots\), \(h\), \(k\). De plus, \(P_n\) sera divisible par \(a\), de sorte que \(\frac{1}{a}P_n\) ne sera que du degré \(n-1\) par rapport à ces coefficients.}

Cette proposition, très facile à établir, conduit à la véritable forme analytique qu'il est convenable de donner à la fonction \(\varphi(x)\), de sorte que désormais la formule de transformation sera ainsi représentée:
\[\begin{array}{r|r|r|l} y=\varphi(x)=aT+ax & T_0+ax^{2} & T_1+\ldots+ax^{n-1} & T_{n-2} \\ +b & +bx & +bx^{n-2} & \\ & +c & \vdots & \\ & & +h & \end{array}\]
et l'équation transformée par
\[y^{n}+P_1y^{n-1}+P_2y^{n-2}+\ldots+P_n=0,\]
tous les coefficients étant des fonctions entières de ceux de \(f(x)\).

Une autre conséquence résulte encore de l'introduction des variables \(T\), \(T_0\), \(T_1\), \(\ldots\), \(T_{n-2}\). On sait de combien de travaux a \NFolio{HM58b}{32}été l'objet la théorie des fonctions homogènes à deux indéterminées, et combien de notions analytiques importantes cette étude a données à l'Algèbre. Par exemple, ces fonctions désignées sous le nom d'\emph{invariants}, en raison même de la propriété qui leur sert de définition, de se reproduire dans toutes les transformées par des substitutions linéaires, donnent les éléments qui caractérisent les propriétés essentielles des racines des équations algébriques, celles qui subsistent dans ces diverses transformées\Fn{Par exemple, les conditions qui déterminent le nombre des racines réelles et imaginaires dans les équations à coefficients réels dépendent uniquement des invariants, sauf le cas du quatrième degré. J'ai donné ces conditions, indépendamment du théorème de M. Sturm, pour les équations du cinquième degré, dans un Mémoire sur la théorie des fonctions homogènes à deux indéterminées. (\emph{Cambridge and Dublin mathematical Journal}, année 1854.)}. D'autre part, la connaissance acquise de ces fonctions, et de celles qu'on nomme \emph{covariants}, permet, dans beaucoup de circonstances, d'obtenir sans efforts le résultat de longs calculs qui, sans leur emploi immédiat, n'eussent au fond servi qu'à les mettre en évidence, ou à faire ressortir dans une question spéciale l'une des propriétés dont on possède maintenant la signification la plus étendue. Mais tant de beaux résultats, dont la Science est surtout redevable aux travaux des savants géomètres anglais MM. Cayley et Sylvester, semblent ne pouvoir être utilisés lorsqu'on sort de la comparaison des équations par des substitutions linéaires de la forme
\[\EqKey{or-eq-508-1}x=\frac{\alpha X+\beta}{\gamma X+\delta},\text{ ou bien }X=\frac{\delta x-\beta}{\alpha-\gamma x}, \tag{1}\]
pour considérer, comme nous le faisons ici, les substitutions les plus générales. Effectivement, aucune combinaison rationnelle des coefficients \(p_1\), \(p_2\), \(\ldots\), \(p_n\) ne fait apparaître les covariants de l'équation proposée; mais, comme nous allons voir, il arrive que ces quantités se manifestent, au contraire, immédiatement par l'introduction des variables \(T\), \(T_0\), \(T_1\), \(\ldots\), \(T_{n-2}\). C'est ce qui résulte de la proposition suivante:

\emph{Soit}
\[F(X)=(\gamma X+\delta)^{n}f\left(\frac{\alpha X+\beta}{\gamma X+\delta}\right)=AX^{n}+BX^{n-1}+\ldots+HX+K=0\]
\emph{la transformée par la substitution} \Go{or-eq-508-1}{(1)} \emph{de l'équation proposée,} \NFolio{HM58b}{33}\emph{et représentons l'expression analogue à \(\varphi(x)\), mais relative à cette équation, par}
\[\begin{array}{r|r|r|l} \Phi(X)=A\mathfrak{T}+AX & \mathfrak{T}_0+AX^{2} & \mathfrak{T}_1+\ldots+AX^{n-1} & \mathfrak{T}_{n-2} \\ +B & +BX & +BX^{n-2} & \\ & +C & \vdots & \\ & & +H & \end{array}\]
\emph{on pourra immédiatement obtenir \(\Phi\), en faisant dans \(\varphi\), en premier lieu:}
\[\EqKey{or-eq-509-2}\left\{\begin{aligned} T_0&=(\alpha\delta-\beta\gamma)(\alpha+\beta\mathfrak{T})^{n-2}, \\ T_1&=(\alpha\delta-\beta\gamma)(\alpha+\beta\mathfrak{T})^{n-3}(\gamma+\delta\mathfrak{T}), \\ \hdotsfor{2} \\ T_i&=(\alpha\delta-\beta\gamma)(\alpha+\beta\mathfrak{T})^{n-2-i}(\gamma+\delta\mathfrak{T})^{i}, \\ \hdotsfor{2} \\ T_{n-2}&=(\alpha\delta-\beta\gamma)(\gamma+\delta\mathfrak{T})^{n-2}, \end{aligned}\right. \tag{2}\]
\emph{sous la condition qu'après les développements on remplace \(\mathfrak{T}^{i}\) par \(\mathfrak{T}_i\), de manière à parvenir à des expressions linéaires en \(\mathfrak{T}_0\), \(\mathfrak{T}_1\), \(\ldots\), \(\mathfrak{T}_{n-2}\); en second lieu, et pour ce qui concerne \(T\), la valeur à substituer se déduira de la relation}
\[\begin{aligned} &naT+(n-1)bT_0+(n-2)cT_1+\ldots+2gT_{n-3}+hT_{n-2} \\ &=nA\mathfrak{T}+(n-1)B\mathfrak{T}_0+(n-2)C\mathfrak{T}_1+\ldots+2G\mathfrak{T}_{n-3}+H\mathfrak{T}_{n-2}. \end{aligned}\]

On remarquera la liaison qu'établit cette proposition entre les deux groupes d'indéterminées \(T_0\), \(T_1\), \(\ldots\), \(T_{n-2}\), \(\mathfrak{T}_0\), \(\mathfrak{T}_1\), \(\ldots\), \(\mathfrak{T}_{n-2}\), et le rôle entièrement séparé de l'indéterminée \(T\). Ces relations \Go{or-eq-509-2}{(2)}, indépendantes des coefficients \(a\), \(b\), \(\ldots\), \(g\), \(h\), représentent précisément ce que M. Sylvester a nommé une substitution \emph{congrédiente} avec la substitution binaire
\[\EqKey{or-eq-510-3}\left\{\begin{aligned} x&=\alpha x'+\beta y', \\ y&=\gamma x'+\delta y', \end{aligned}\right. \tag{3}\]
et le sens qu'on doit attacher à cette expression se trouvera nettement fixé par cette proposition:

\emph{Désignons respectivement par \(S\) et \((S)\) les substitutions} \Go{or-eq-510-3}{(3)} \emph{et} \Go{or-eq-509-2}{(2)}; \emph{si l'on obtient \(S\) en composant deux substitutions analogues \(S'\), \(S''\), de sorte qu'on ait}
\[S=S'S'',\] \NFolio{HM58b}{34}\emph{la substitution \((S)\) sera de même composée de deux autres, et, si l'on représente par \((S')\) et \((S'')\) les substitutions déduites de \(S'\) et \(S''\), d'après la même loi que \((S)\) de \(S\), on aura la relation}
\[(S)=(S')(S'').\]

De là résulte que toute fonction des quantités \(P_1\), \(P_2\), \(\ldots\), \(P_n\), indépendante de \(T\), par exemple toutes les fonctions symétriques des différences des racines \(y\), seront, par rapport à \(T_0\), \(T_1\), \(\ldots\), \(T_{n-2}\), des covariants de la fonction homogène \(y^{n}f\left(\frac{x}{y}\right)\). Telles seront en particulier les quantités
\[(n-1)P_1^{2}-2nP_2,\quad (n-1)(n-2)P_1^{3}-3n(n-2)P_1P_2+3n^{2}P_3,\text{ etc.}\]
qui jouent le principal rôle dans les recherches que j'espère pouvoir bientôt communiquer à l'Académie sur la réduction de l'équation du cinquième degré à la forme obtenue par M. Jerrard. Mais, en ce moment, c'est aux équations du quatrième degré que je vais appliquer ces considérations, afin de les réduire à la forme
\[\EqKey{or-eq-512-4}x^{4}-6Sx^{2}-8Tx-3S^{2}=0, \tag{4}\]
et par là d'en conclure les expressions de leurs racines au moyen des fonctions elliptiques. Je me fonderai à cet effet sur cette remarque que, dans cette équation, comme celles de la théorie des fonctions elliptiques auxquelles elle a été comparée, savoir:
\[v^{4}+2u^{3}v^{3}-2uv-u^{4}=0\]
et
\[z^{4}-6z^{2}-8(1-2k^{2})z-3=0,\]
l'invariant quadratique est nul. Or toute équation du quatrième degré
\[Ax^{4}+4Bx^{3}+6Cx^{2}+4Dx+E=0,\]
où l'on suppose cette quantité
\[I=AE-4BD+3C^{2}=0,\]
devient, en y remplaçant \(x\) par \(\frac{x-B}{A}\),
\[x^{4}-6(B^{2}+A\Sic{64}C)x^{2}+4(A^{2}D-3ABC+2B^{3})x-3(B^{2}-AC)^{2}=0;\] \NFolio{HM58b}{35}ce qui est bien la forme de l'équation \Go{or-eq-512-4}{(4)}. Étant donc proposée l'équation générale
\[ax^{4}+4bx^{3}+6cx^{2}+4dx+e=0,\]
essayons de déterminer la substitution
\[\begin{array}{r|r|r|l} y=\varphi(x)=aT+ax & T_0+ax^{2} & T_1+ax^{3} & T_2, \\ +4b & +4bx & +4bx^{2} & \\ & +6c & +6cx & \\ & & +4d & \end{array}\]
de manière que, dans la transformée que nous écrirons ainsi
\[y^{4}+4P_1y^{3}+6P_2y^{2}+4P_3y+P_4=0,\]
l'invariant quadratique soit égal à zéro. On devra poser
\[P_4-4P_1P_3+3P_2^{2}=0,\]
relation du quatrième degré par rapport à \(T_0\), \(T_1\), \(T_2\); mais, ce qui justifie précisément le mode de réduction que nous avons en vue, c'est qu'elle se décompose en deux facteurs, de sorte qu'en posant
\[\begin{gathered} \mathfrak{f}=aT_0^{2}+4cT_1^{2}+eT_2^{2}+4dT_1T_2+2cT_0T_2+4bT_0T_1, \\ I=ae-4bd+3c^{2}, \\ J=ace+2bcd-ad^{2}-eb^{2}-c^{3}, \end{gathered}\]
on aura l'une ou l'autre de ces équations du second degré seulement
\[\begin{gathered} I\mathfrak{f}+\left(6J+\frac{2}{\sqrt{-3}}\sqrt{I^{3}-27J^{2}}\right)(T_0T_2-T_1^{2})=0, \\ I\mathfrak{f}+\left(6J-\frac{2}{\sqrt{-3}}\sqrt{I^{3}-27J^{2}}\right)(T_0T_2-T_1^{2})=0. \end{gathered}\]

On pourra donc, et d'une infinité de manières, en s'adjoignant de simples racines carrées, déterminer une substitution qui ramène toute équation de quatrième degré à l'équation \Go{or-eq-512-4}{(4)}, dont les racines ont été exprimées par les fonctions elliptiques. Et l'on remarquera que \(\mathfrak{f}\) est bien un covariant de la forme
\[f=ax^{4}+4bx^{3}y+6cx^{2}y^{2}+4dxy^{3}+ey^{4},\] \NFolio{HM58b}{36}car cette quantité peut s'obtenir en remplaçant, dans l'expression
\[\xi^{2}\frac{d^{2}f}{dx^{2}}+2\xi\eta\frac{d^{2}f}{dx\,dy}+\eta^{2}\frac{d^{2}f}{dy^{2}},\]
\(x^{2}\), \(xy\), \(y^{2}\) d'une part, \(\xi^{2}\), \(\xi\eta\), \(\eta^{2}\) de l'autre, respectivement par \(T_0\), \(T_1\), \(T_2\); d'ailleurs \(I\) et \(J\) sont les deux invariants et \(I^{3}-27J^{2}\) le discriminant.

Mais il est une autre équation que présente la théorie de la transformation du troisième ordre et à laquelle on pourrait, par une substitution de la forme \(y=\frac{\alpha x+\beta}{\gamma x+\delta}\), ramener également toute équation du quatrième degré. Soit, en général, pour un ordre quelconque \(n\),
\[U=\sqrt[4]{kk'},\quad V=\sqrt[4]{\lambda\lambda'};\]
en partant des expressions données dans les \emph{Fundamenta} pour \(\lambda\) et \(\lambda'\), et d'où l'on tire
\[V=U^{n}\frac{\sin\operatorname{coam}2\omega.\sin\operatorname{coam}4\omega,\ldots,\sin\operatorname{coam}(n-1)\omega}{\Delta\operatorname{am}2\omega.\Delta\operatorname{am}4\omega,\ldots,\Delta\operatorname{am}(n-1)\omega},\]
le P. Joubert a fait la remarque importante que les fonctions rationnelles symétriques des diverses valeurs de \(V\) qui correspondent à toutes les déterminations de \(\omega\), ne dépendent que du produit du module par son complément, de sorte qu'il existe entre \(V\) et \(U\) une équation de degré \(n+1\), analogue pour plusieurs propriétés essentielles\Fn{Ces propriétés seront l'objet d'un prochain article.} à l'équation modulaire entre \(v\) et \(u\). Par exemple, pour \(n=3\), \(n=5\), \(n=7\), le calcul effectué par le P. Joubert donne les relations
\[\begin{aligned} &V^{4}-4U^{3}V^{3}+2UV+U^{4}=0, \\ &V^{6}-16U^{5}V^{5}+15U^{2}V^{4}+15U^{4}V^{2}+4UV+U^{6}=0, \\ &V^{8}-64U^{7}V^{7}+7.48U^{6}V^{6}-7.96U^{5}V^{5}+7.94U^{4}V^{4} \\ &\quad -7.48U^{3}V^{3}+7.12U^{2}V^{2}-8UV+U^{8}=0. \end{aligned}\]
C'est la première qui pourrait servir à l'objet que nous indiquons; mais je me bornerai, en terminant cette Note, à montrer qu'elle donne un nouvel exemple de ce rapprochement que j'ai essayé de \NFolio{HM58b}{37}faire ressortir, entre la théorie de la transformation pour le troisième ordre et celle des formes cubiques à trois indéterminées. Effectivement, le paramètre \(l\) qui figure dans la transformée canonique
\[x^{3}+y^{3}+z^{3}+6lxyz\]
dépend des invariants \(S\) et \(T\), ou plutôt de \(S\) et \(S_1\) par l'équation
\[\frac{l^{4}-l}{8l^{3}+1}=\frac{1}{4}\frac{S}{S_1}.\]

Or il suffit, en introduisant une seule indéterminée, de poser \(l=\rho V\) pour la ramener à la relation entre \(V\) et \(U\). De là résulte qu'en prenant pour module
\[k^{2}=\frac{T+\sqrt{S^{3}}}{2\sqrt{S^{3}}},\]
et posant, pour abréger,
\[\varphi=\frac{4}{3}(mK+m'iK'),\]
on a ces expressions des trois quantités \(\delta\), \(\Delta\) et \(l\), savoir:
\[\delta=\sqrt{S}\frac{\sin^{2}\operatorname{am}\varphi}{\sin^{2}\operatorname{coam}\varphi},\quad \Delta=\frac{1}{2}\sqrt{S}\frac{1+\cos^{2}\operatorname{am}\varphi}{\sin^{2}\operatorname{am}\varphi},\quad l=-\frac{S}{S_1}\frac{\Delta\operatorname{am}\varphi}{\sin\operatorname{coam}\varphi}.\]
Dans ces formules \(m\) et \(m'\) peuvent être pris égaux à deux nombres entiers quelconques, pourvu qu'on ne les suppose pas en même temps nuls ou divisibles par 3.

\selectlanguage{french}\frenchspacing\NoAutoSpacing
\UnitStart{9}{No. 9}{9. Équations modulaires (1859)}
\Source{\emph{C.~R.\ Acad.\ Sci.\ Paris} 48 (1859), pp.~940, 1079, 1096, and 49 (1859), pp.~16, 110, 141; \emph{\OE uvres}~II, pp.~38--82}
\PaperTitle{\NFolio{HM58b}{38}SUR LA THÉORIE DES ÉQUATIONS MODULAIRES.}
\Center{\emph{C. R.}, t. XLVIII, 1859 (I), p. 940-1079-1096;}
\Center{t. XLIX, 1859 (II), p. 16-110-141.}
On connaît toute l'importance dans la théorie des équations algébriques de cette fonction des coefficients à laquelle a été donné le nom de \emph{discriminant}, et qui représente le produit symétrique des carrés des différences des racines. Aussi les géomètres ont-ils recherché, surtout dans ces derniers temps, les méthodes les plus propres à en abréger le calcul. Mais, dans les applications à une équation donnée, ces méthodes générales sont le plus souvent impraticables en raison des opérations laborieuses qu'elles exigent. C'est cette difficulté qui m'a longtemps arrêté pour former la réduite du onzième degré de l'équation modulaire du douzième, la fonction des racines que j'ai employée pour effectuer l'abaissement conduisant dans les trois cas du sixième, du huitième et du douzième degré à calculer le discriminant de ces équations. J'ai donc essayé d'étudier en général le discriminant des équations modulaires, en prenant pour point de départ les expressions des racines sous forme transcendante, dans l'espérance d'arriver à un calcul qui pût être effectué au moins dans le cas que j'avais en vue. J'y suis effectivement parvenu, et j'ai vu en même temps cette recherche conduire, par une voie aussi simple que naturelle, à d'importantes notions arithmétiques et à des propositions qu'on ne trouvera pas, j'espère, sans intérêt, sur les sommes de nombres de classes de formes quadratiques, dont les déterminants suivent une certaine loi. M. Kronecker a déjà donné dans les \emph{Comptes rendus de l'Académie de Berlin} (séance du \NFolio{HM58b}{39}29 octobre 1857) les énoncés de plusieurs beaux théorèmes de cette nature; ceux que je vais établir dans cette Note et qui, si je ne me trompe, tiennent à d'autres principes, contribueront, je pense, avec les propositions dues à cet illustre géomètre, à jeter un nouveau jour sur une des plus importantes théories de l'Arithmétique, en la rattachant par de nouveaux liens à l'Algèbre et à l'Analyse transcendante.

\Head{I.}
Soit \(n\) un nombre premier et \(\Theta(v,u)=0\) l'équation modulaire de degré \(n+1\); en faisant, pour abréger, \(\varepsilon=\left(\frac{2}{n}\right)\), on trouve très aisément que le produit des carrés des différences des racines \(v\), prises deux à deux, et que je désignerai par \(D\), a la forme suivante:
\[D=u^{n+1}(1-u^{8})^{n+\varepsilon}(a_0+a_1u^{8}+a_2u^{16}+\ldots+a_{\nu}u^{8\nu}),\]
le polynome \(a_0+a_1u^{8}+\ldots\) étant réciproque, c'est-à-dire que \(a_i=a_{\nu-i}\), et ne contenant ni le facteur \(u\), ni le facteur \(1-u^{8}\); quant au nombre \(\nu\), il a pour valeur
\[\nu=\frac{n^{2}-1}{4}-(n+\varepsilon).\]
Cela posé, je vais en premier lieu établir que \(D\) est un carré parfait. Je me fonderai pour cela sur la relation importante donnée par Jacobi, entre le multiplicateur \(M\), le module proposé et le module transformé, savoir:
\[M^{2}=\frac{1}{n}\cdot\frac{\lambda(1-\lambda^{2})}{k(1-k^{2})}\cdot\frac{dk}{d\lambda}.\]
En posant
\[\frac{d\Theta}{dv}=\theta(v,u),\quad \frac{d\Theta}{du}=\vartheta(v,u),\]
de sorte qu'on ait, en vertu de l'équation modulaire,
\[\frac{du}{dv}=-\frac{\theta(v,u)}{\vartheta(v,u)};\] \NFolio{HM58b}{40}cette relation, si l'on introduit \(u\) et \(v\) au lieu de \(\sqrt[4]{k}\) et \(\sqrt[4]{\lambda}\), deviendra
\[M^{2}=-\frac{1}{n}\frac{v(1-v^{8})\theta(v,u)}{u(1-u^{8})\vartheta(v,u)}.\]
D'ailleurs, les valeurs correspondantes de \(v\) et de \(M\) sont, comme on sait,
\[\begin{gathered} v=u^{n}[\sin\operatorname{coam}2\rho\sin\operatorname{coam}4\rho\ldots\sin\operatorname{coam}(n-1)\rho], \\ M=(-1)^{\frac{n-1}{2}}\left[\frac{\sin\operatorname{coam}2\rho\sin\operatorname{coam}4\rho\ldots\sin\operatorname{coam}(n-1)\rho}{\sin\operatorname{am}2\rho\sin\operatorname{am}4\rho\ldots\sin\operatorname{am}(n-1)\rho}\right]^{2}, \end{gathered}\]
de sorte qu'en faisant
\[\rho=\frac{K}{n},\quad \frac{iK'}{n},\quad \frac{K+iK'}{n},\quad \ldots,\quad \frac{(n-1)K+iK'}{n},\]
on obtiendra simultanément les \(n+1\) valeurs de \(M\) et les \(n+1\) racines \(v_0\), \(v_1\), \(\ldots\), \(v_n\) de l'équation modulaire. Or les équations entre \(M\) et \(k\) ont pour coefficients des fonctions entières de \(k\), celui de la plus haute puissance de \(M\) étant l'unité, et le dernier la constante numérique \(\frac{(-1)^{\frac{n-1}{2}}}{n}\), de manière que le multiplicateur ne peut jamais devenir nul ou infini pour une valeur finie de \(k\). Cette propriété importante, qui est due au P. Joubert, montre que les valeurs de \(v\) et \(u\), qui satisfont à l'équation modulaire et à sa dérivée \(\theta(v,u)=0\), annulent nécessairement aussi le dénominateur de \(M\) et, par suite, \(\vartheta(v,u)\), si l'on exclut les cas limites, \(u=0\), \(u^{8}=1\), auxquels correspondent, comme on sait, \(v=0\), \(v^{8}=1\), Cette restriction faite, on peut conclure que toutes les autres solutions simultanées des équations \(\Theta(v,u)=0\), \(\theta(v,u)=0\) sont doubles; elles annulent, en effet, la déterminante fonctionnelle
\[\frac{d\Theta}{dv}\cdot\frac{d\theta}{du}-\frac{d\Theta}{du}\cdot\frac{d\theta}{dv}=\theta\frac{d\theta}{du}-\vartheta\frac{d\theta}{dv},\]
car, à cause de l'équation \(\theta=0\), cette déterminante contient le facteur \(\vartheta(v,u)\). C'est dire que tous les facteurs du discriminant, autres que \(u\) et \(1-u^{8}\), y entrent au carré, d'où résulte que le polynome \(a_0+a_1u^{8}+\ldots\), qui ne contient pas ces facteurs et, par suite, le discriminant lui-même, est un carré parfait. A la vérité pourrait-on demander en toute rigueur de démontrer qu'il \NFolio{HM58b}{41}ne renferme pas de facteurs triples ou élevés à une puissance impaire. Mais ce point sera lui-même complètement établi plus tard, à l'aide d'une remarque que je dois encore placer ici. Multiplions membre à membre les \(n+1\) équations qu'on déduit de la relation
\[M^{2}=-\frac{1}{n}\frac{v(1-v^{8})\theta(v,u)}{u(1-u^{8})\vartheta(v,u)},\]
en y remplaçant successivement \(v\) par toutes les racines de l'équation modulaire. Comme le produit des valeurs de \(M\) est \(\pm\frac{1}{n}\), on trouvera, en employant, pour abréger, le signe de multiplication \(\Pi\),
\[\frac{1}{n^{2}}=\frac{1}{n^{n+1}}\frac{\Pi v(1-v^{8})}{u^{n+1}(1-u^{8})^{n+1}}\frac{\Pi\theta(v,u)}{\Pi\vartheta(v,u)}.\]

Mais on sait que
\[\Pi v=\varepsilon u^{n+1};\]
on en conclut\Fn{Il suffit pour cela de poser \(u=\varphi(\omega)\), puis de changer \(\omega\) en \(-\frac{1}{\omega}\), et d'élever les deux membres à la puissance huitième, les racines \(v_0\), \(v_1\), \(\ldots\) étant ainsi devenues: \(\sqrt[8]{1-v_0^{8}}\), \(\sqrt[8]{1-v_1^{8}}\), etc.} que
\[\Pi(1-v^{8})=(1-u^{8})^{n+1},\]
et il vient par conséquent
\[\Pi\vartheta(v,u)=\frac{\varepsilon}{n^{n-1}}\Pi\theta(v,u).\]
Or, au signe près, \(\Pi\theta(v,u)\) est le discriminant, et cette relation montre qu'on peut le considérer comme provenant de l'élimination de \(v\), entre les équations
\[\Theta(v,u)=0,\quad \vartheta(v,u)=0,\]
la seconde étant la dérivée \(\frac{d\Theta}{dv}\Sic{65}\). Cela posé, faisons le changement de \(v\) en \(u\), et de \(u\) en \(\varepsilon v\); d'après une propriété fondamentale des équations modulaires, \(\Theta\) ne changera pas, \(\frac{d\Theta}{dv}\Sic{66}=0\) deviendra par conséquent \(\frac{d\Theta}{dv}=0\), et le discriminant, lorsqu'on y aura mis \(\varepsilon v\) au lieu de \(u\), représentera le résultat de l'élimination de \(u\) entre les \NFolio{HM58b}{42}équations
\[\Theta=0,\quad \frac{d\Theta}{dv}=0.\]
Mais, \(D\) ne contenant que des puissances paires de \(u\), ce changement reviendra à écrire la lettre \(v\) au lieu de \(u\), d'où cette conséquence que l'ensemble des valeurs égales des racines \(v_0\), \(v_1\), \(\ldots\), \(v_n\), ne diffère pas de la série des valeurs de \(u\) qui font acquérir à l'équation modulaire ces valeurs égales.

\Head{\SecKey{9-i522}I.\Sic{67}}
Après avoir établi que le discriminant est un carré parfait, ce qui permet d'écrire désormais
\[D=u^{n+1}(1-u^{8})^{n+\varepsilon}\theta^{2}(u),\]
si l'on pose
\[\theta(u)=a_0+a_1u^{8}+\ldots+a_{\nu}u^{8\nu},\quad \nu=\frac{n^{2}-1}{8}-\frac{n+\varepsilon}{2},\]
nous introduirons la transcendante dont j'ai donné ailleurs\Fn{\emph{Comptes rendus}, 1858, p. 511.} la définition et les propriétés fondamentales, en faisant
\[u=\varphi(\omega),\]
et c'est ainsi que nous parviendrons à représenter explicitement toutes les racines du polynome \(\theta(u)\), en donnant pour chacune d'elles la valeur de \(\omega\). Le caractère principal de ces valeurs consiste en ce qu'elles sont l'une des racines toujours imaginaires, celle où le coefficient de \(i\)\Fn{Peut-être n'est-il pas inutile, pour éviter toute ambiguïté, de dire que la quantité \(i\) dont il est question est précisément celle qui figure dans l'expression analytique de \(\varphi(\omega)\) où elle a été introduite en posant \(q=e^{i\pi\omega}\).} est positif, d'équations du second degré à coefficients entiers, et que nous désignerons de cette manière:
\[\EqKey{or-eq-523-a}P\omega^{2}+2Q\omega+R=0. \tag{\(a\)}\]
Nous allons donner le moyen d'obtenir toutes ces équations en les \NFolio{HM58b}{43}déduisant de certaines classes de formes quadratiques de déterminant négatif, mais il est d'abord nécessaire, à l'égard de cette dépendance que nous établissons entre les équations et les classes, d'indiquer la proposition suivante:

A toutes les classes qui ont même déterminant ou seulement à certains ordres correspondront toujours, sauf deux exceptions dont il sera question plus bas, soit deux groupes, soit six groupes de huit équations, telles, que dans un même groupe toutes les équations se déduisent de l'une d'elles, en y remplaçant \(\omega\) par \(\omega+2m\), le nombre \(m\) étant pris suivant le module 8. De sorte que, si l'on veut avoir seulement les valeurs distinctes de \(\varphi^{8}(\omega)\), on ne conservera qu'une forme de chaque groupe, alors et sous cette condition correspondront à chaque classe deux ou six équations \Go{or-eq-523-a}{(\(a\))}.

Désignons dans le premier cas par
\[P\omega^{2}+2Q\omega+R=0\]
l'une des équations, l'autre s'en déduira en y remplaçant \(\omega\) par \(\frac{\omega}{1+\omega}\), et il en résultera deux valeurs \(\varphi(\omega)\) et \(\frac{1}{\varphi(\omega)}\) qui seront deux racines réciproques du polynome \(\theta(u)\).

Pour le second cas, on aura d'abord les deux équations dont nous venons de parler, et chacune d'elles en donnera en outre deux autres, en y remplaçant \(\omega\) par \(-\frac{1}{\omega}\) et \(\omega-1\). Autrement dit, les six équations résulteront de l'une quelconque d'entre elles en y faisant les substitutions
\[\omega,\quad \frac{\omega}{1+\omega},\quad -\frac{1}{\omega},\quad \frac{1}{1-\omega},\quad \omega-1,\quad 1-\frac{1}{\omega}.\]
A ces six valeurs de \(\omega\) répondent six groupes de huit racines du polynome \(\theta(u)\), qu'on obtiendra par les relations
\[u^{8}=\varphi^{8}(\omega),\quad \frac{1}{\varphi^{8}(\omega)},\quad 1-\varphi^{8}(\omega),\quad \frac{1}{1-\varphi^{8}(\omega)},\quad \frac{\varphi^{8}(\omega)}{\varphi^{8}(\omega)-1},\quad \frac{\varphi^{8}(\omega)-1}{\varphi^{8}(\omega)}.\]

Quant aux cas d'exception à ces règles, ils concernent les classes dérivées de ces deux formes \((1,0,1)\) et \((2,1,2)\). On rencontre les premières lorsque, le nombre premier \(n\) étant \(\equiv 1 \ModB{\mon{4}}\), on peut faire
\[n=a^{2}+4b^{2}.\] \NFolio{HM58b}{44}Selon qu'elles présentent les caractères propres aux formes qui fournissent deux ou six équations, on n'en doit prendre qu'une seule, savoir:
\[\omega^{2}-2\omega+2=0,\]
d'où
\[\omega=1+i,\quad \varphi^{8}(\omega)=-1;\]
ou bien les trois suivantes:
\[\begin{aligned} \omega^{2}+1&=0, \\ \omega^{2}-2\omega+2&=0, \\ 2\omega^{2}+2\omega+1&=0, \end{aligned}\]
d'où
\[\begin{aligned} &\omega=i, && \varphi^{8}(\omega)=\frac{1}{2}, \\ &\omega=1+i, && \varphi^{8}(\omega)=-1, \\ &\omega=\frac{-1}{1+i}, && \varphi^{8}(\omega)=2. \end{aligned}\]
Le premier cas a lieu lorsque \(b\) est impair ou impairement pair, et le second lorsque \(b\) est divisible par 4 dans l'équation
\[n=a^{2}+4b^{2}.\]
Les classes dérivées de \((2,1,2)\) s'offrent lorsque
\[n=a^{2}+3b^{2},\]
et toujours avec les caractères propres aux formes qui fournissent six équations. Mais on en doit prendre seulement deux, qui sont
\[\omega^{2}+\omega+1=0,\quad \omega^{2}-\omega+1=0,\]
et, quant aux valeurs de \(\varphi(\omega)\) qu'elles déterminent, elles dépendent de l'équation
\[\varphi^{16}(\omega)-\varphi^{8}(\omega)+1=0.\]
Ainsi le facteur \(u^{16}-u^{8}+1\) se présentera dans le polynome \(\theta(u)\) pour \(n=7\), 13, 19, etc.

Ces préliminaires établis, nous arrivons à la formation même des équations en \(\omega\). A cet effet, nous considérerons deux séries de déterminants, les uns donnés par l'expression
\[\Delta=(8\delta-3n)(n-2\delta),\]
les autres par celle-ci:
\[\Delta'=8\delta(n-8\delta),\] \NFolio{HM58b}{45}en attribuant à \(\delta\) toutes les valeurs en nombre évidemment fini qui les rendent positives, et nous aurons les propositions suivantes:
\[\text{Première série: }\Delta=(8\delta-3n)(n-2\delta).\]

Pour \(\Delta\equiv 1 \ModB{\mon{4}}\), toutes les classes de déterminants \(-\Delta\) peuvent être représentées par des formes \((P,Q,R)\), où \(Q\) est impair et \(R\) impairement pair. Ces formes fourniront deux équations, dont le type sera précisément
\[P\omega^{2}+2Q\omega+R=0.\]

Pour \(\Delta\equiv -1 \ModB{\mon{4}}\), les seules classes de l'ordre improprement primitif ou dérivées d'ordres improprement primitifs pourront être représentées de même; les autres seront exclues, et chacune des premières fournira deux ou six équations, suivant qu'on aura \(\Delta\equiv -1\) ou \(3 \ModB{\mon{8}}\).
\[\text{Deuxième série: }\Delta'=8\delta(n-8\delta).\]

Pour \(\delta\) impair, on exclut les classes où les trois coefficients sont divisibles par 2; toutes les autres fournissent chacune deux équations.

Si \(\delta\) est pair, on prend sans exception toutes les classes de déterminants \(-\Delta'\), et c'est alors seulement qu'on rencontre les groupes de classes auxquelles correspondent six équations. Le premier de ces groupes se présente lorsque \(\delta\equiv -2n \ModB{\mon{8}}\); il est composé de toutes les classes dont les coefficients sont divisibles par 4, et qui, ce facteur supprimé, constituent l'ordre improprement primitif, ainsi que les dérivés d'ordres improprement primitifs\Fn{Cette réunion d'ordres qui se présente dans les deux séries de déterminants pourrait être appelée simplement le \emph{groupe improprement primitif;} ce serait ainsi l'ensemble des classes \((A,B,C)\), où \(B\) est impair, \(A\) et \(C\) pairs, ces trois nombres pouvant avoir d'ailleurs un diviseur impair quelconque.}, de déterminant \(-\frac{\Delta'}{16}\). Le second est donné par les valeurs de \(\delta\) qui sont multiples de 8, et il est composé de toutes les classes dont les coefficients sont divisibles par 8. L'une quelconque de ces classes, auxquelles correspondent six équations, étant désignée par \((P,Q,R)\), conduit immédiatement à \NFolio{HM58b}{46}l'équation type
\[P\omega^{2}+2Q\omega+R=0;\]
mais pour les autres, auxquelles correspondent deux équations, et qu'on peut représenter ainsi:
\[\rho(A,B,C),\]
\(\rho\) étant 1, 2 ou 4, et \(A\), \(B\), \(C\) n'étant plus à la fois divisibles par 2, il sera toujours possible de déduire de \((A,B,C)\) une transformée \((P,Q,R)\) où \(P\) est impair, \(R\) pair, et l'équation en \(\omega\) sera encore
\[P\omega^{2}+2Q\omega+R=0.\]

Une observation essentielle doit être enfin jointe aux propriétés précédentes: c'est que, dans la série des équations dont nous devons donner la formation, jamais on n'obtiendra deux fois la même, si l'on a égard à ce qui a été précédemment dit relativement aux classes dérivées des formes \((1,0,1)\) et \((2,1,2)\). La considération des formes réduites permet de le démontrer très aisément, et il en résulte cette remarque qu'un nombre premier n'a qu'une seule représentation dans le groupe des formes de même déterminant où le coefficient moyen est nul.

\Head{III.}
Plusieurs des résultats précédemment établis s'étendent aux équations plus générales qui fournissent la relation entre les modules pour toutes les transformations des fonctions elliptiques. Ceux que je vais indiquer, en considérant pour l'ordre de la transformation un nombre \(n\) impair sans diviseur carré, montreront, je pense, l'intérêt qui m'a attaché à ces recherches, auxquelles j'espère donner par la suite de nouveaux développements. Dans ce cas, l'équation rationnelle entre \(v=\sqrt[4]{\lambda}\) et \(u=\sqrt[4]{k}\) est d'un degré égal à la somme des diviseurs de \(n\), et le premier point que j'ai dû établir consiste en ce que, si l'on pose \(u=\varphi(\omega)\), les racines seront représentées ainsi:
\[v=\left(\frac{2}{\delta}\right)\varphi\left(\frac{\delta\omega+16m}{\delta_1}\right),\] \NFolio{HM58b}{47}\(\delta\) et \(\delta_1\) étant deux diviseurs de \(n\), de sorte que \(n=\delta\delta_1\), \(m\) étant pris suivant le module \(\delta_1\) et \(\left(\frac{2}{\delta}\right)\) ayant la signification habituelle relative aux nombres composés.

Considérant ensuite le produit des carrés des différences des racines, j'ai trouvé qu'en le désignant toujours par \(D\), on avait
\[D=u^{N}(1-u^{8})^{N'}(a_0+a_1u^{8}+a_2u^{16}+\ldots+a_{\nu}u^{8\nu}),\]
où \(N\), \(N'\) et \(\nu\) sont des nombres entiers dont la détermination dépend des fonctions numériques suivantes, qui s'offrent pour la première fois en analyse.

Soient \(\delta\) et \(\delta'\) deux diviseurs de \(n\), tels que l'on ait
\[\delta\delta'<n,\]
la première de ces fonctions sera la somme de toutes les quantités \(\delta\delta'\), et je la désignerai ainsi:
\[\Delta_n=\Sigma\delta\delta'.\]
Le\Sic{68} seconde \(\Delta_n'\) sera définie comme la précédente, mais en employant seulement pour \(\delta\) et \(\delta'\) les diviseurs de \(n\) qui satisfont à la condition
\[\left(\frac{2}{\delta}\right)=\left(\frac{2}{n\delta'}\right)\FnM{or2}.\]\FnT{or2}{\(\delta\), \(\delta'\) ne peuvent\Sic{69} être pris égaux entre eux et égaux à l'unité.}
Cela étant, si \(\mathcal{N}\) et \(\mathcal{N}'\) représentent la somme et le nombre des diviseurs de \(n\), on aura
\[\begin{aligned} N&=n\mathcal{N}'-\mathcal{N}+2\Delta_n, \\ N'&=n\mathcal{N}'-\mathcal{N}+2\Delta_n', \\ 4\nu&=\mathcal{N}^{2}-\mathcal{N}-N-4N'. \end{aligned}\]

Ces quantités auxquelles conduit immédiatement le discriminant de l'équation modulaire montrent donc le premier emploi des fonctions \(\Delta_n\), \(\Delta_n'\), qui, si on les prend complètes, c'est-à-dire en introduisant dans les sommes tous les diviseurs de \(n\), seront de la nature des fonctions numériques qui ont été récemment l'objet de travaux importants de M. Liouville. Mais la limitation \(\delta\delta'<n\) \NFolio{HM58b}{48}leur imprime un caractère spécial qui rappelle dans la théorie des nombres la notion analytique de \emph{parties de fonctions}. Telle est encore cette expression de la somme des diviseurs de \(n\), moindres que \(\sqrt{n}\), dont M. Kronecker a montré le premier l'usage dans le beau travail que j'ai déjà cité. Et il semble jusqu'ici que ce soit dans l'évaluation des sommes de nombres de classes de formes quadratiques, dont les déterminants suivent certaines progressions du second ordre, que ces trois fonctions se trouvent appelées à jouer leur principal rôle; mais, à cet égard, j'aurai surtout pour but de faire ressortir, dans le cas où \(n\) est premier, la liaison qui existe entre le degré du discriminant et ces nombres de classes. Pour cela, il est nécessaire que je démontre, comme je l'ai déjà annoncé, que le discriminant ne contient pas de facteurs multiples autres que \(u\) et \(1-u^{8}\), dont le degré de multiplicité soit supérieur à deux.

\Head{IV.}
Les valeurs de \(\omega\) par lesquelles les racines du discriminant, en exceptant \(u=0\), \(u^{8}=1\), ont été exprimées sous la forme
\[u=\varphi(\omega),\]
présentent ce caractère que deux quantités \(\varphi(\omega)\), \(\varphi(\omega')\) sont essentiellement différentes du moment que \(\omega\) et \(\omega'\) ne dépendent pas de la même équation; et il en résulte, en premier lieu, que les valeurs communes que prennent respectivement deux racines de l'équation modulaire pour \(u=\varphi(\omega)\) et \(u=\varphi(\omega')\) ne pourront non plus jamais être égales. Ce point établi, j'observe ensuite que le déterminant \(Q^{2}-PR\) de l'équation
\[P\omega^{2}+2Q\omega+R=0\]
étant résidu quadratique de \(n\), la congruence
\[Px^{2}+2Qx+R\equiv 0 \quad \ModB{\mon{n}}\]
admet, si \(P\) n'est pas multiple du module, deux solutions réelles \NFolio{HM58b}{49}qu'il sera toujours possible de représenter par des nombres multiples de 16:
\[x\equiv\mu,\quad x\equiv\mu'.\]
Cela étant, les deux racines de l'équation modulaire, qui deviennent égales lorsqu'on fait \(u=\varphi(\omega)\), seront
\[\varphi\left(\frac{\omega-\mu}{n}\right)\text{ et }\varphi\left(\frac{\omega-\mu'}{n}\right).\]
Et dans le cas où l'on suppose \(P\equiv 0 \ModB{\mon{n}}\), la congruence n'admettant plus qu'une solution \(x\equiv\mu\), on aurait l'égalité
\[\varphi\left(\frac{\omega-\mu}{n}\right)=\left(\frac{2}{n}\right)\varphi(n\omega).\]
Mais on peut toujours faire en sorte d'exclure l'un des cas, de rester dans le premier, par exemple, en tirant l'équation en \(\omega\) d'une forme quadratique \((P,Q,R)\) où \(P\) ne soit pas divisible par \(n\). Cela posé, l'équation modulaire ne saurait présenter non plus, quand on y fait \(u=\varphi(\omega)\), une troisième racine \(\varphi\left(\frac{\omega-\mu''}{n}\right)\) égale aux précédentes; car \(\mu''\) devrait nécessairement vérifier, ainsi que \(\mu\) et \(\mu'\), la congruence \(Px^{2}+2Qx+R\equiv 0 \ModB{\mon{n}}\), ce qui est impossible lorsqu'on suppose le module un nombre premier. Or, ayant démontré que les racines du discriminant ne différaient pas de l'ensemble des valeurs égales des racines \(v_0\), \(v_1\), \(\ldots\), \(v_n\), de l'équation modulaire, nous concluons qu'il n'existe pas de facteurs triples dans le discriminant, précisément de ce que trois des quantités \(v_0\), \(v_1\), \(\ldots\), \(v_n\) ne peuvent jamais coïncider pour aucune valeur finie de \(\omega\). Ayant donc fait
\[D=u^{n+1}(1-u^{8})^{n+\varepsilon}\theta^{2}(u),\]
nous pouvons regarder comme inégales toutes les racines de l'équation \(\theta(u)=0\); et c'est la proposition que nous voulions établir afin d'arriver à celle-ci:

\emph{Pour tout nombre premier \(n\), la somme des nombres d'équations déduites des classes quadratiques de la première série de déterminants \(-\Delta\), et de la seconde série de déterminants \(-\Delta'\), est égale au degré du polynome \(\theta(u)\).}

\NFolio{HM58b}{50}Mais en considérant, pour plus de simplicité, les seules équations qui fournissent des valeurs distinctes de \(\varphi^{8}(\omega)\), nous pouvons remplacer cet énoncé par le suivant:

\emph{Soient \(\sigma_1\) et \(\sigma_2\) les nombres de classes de la première série auxquelles correspondent deux ou six équations, \(\sigma_1'\) et \(\sigma_2'\) les quantités analogues dans la seconde série, on aura en tenant compte des classes dérivées de \((1,0,1)\) et \((2,1,2)\) la relation}
\[2(\sigma_1+\sigma_1')+6(\sigma_2+\sigma_2')=\nu=\frac{n^{2}-1}{8}-\frac{n+\varepsilon}{2}.\]

Tel est donc le théorème, essentiellement limité jusqu'ici au cas où \(n\) est premier, que nous allons vérifier par un certain nombre d'exemples, en donnant pour chacun d'eux la série des équations en \(\omega\), ce qui va nous conduire en même temps à présenter des applications des diverses règles énoncées précédemment pour la formation de ces équations.

\Head{V.}
A cet effet, j'emploierai pour abréger la notation suivante: \((A,B,C)\) étant une forme quelconque, je poserai
\[\begin{gathered} (C,-B,A)=(A,B,C)_1, \\ (A,-A+B,A-2B+C)=(A,B,C)_2. \end{gathered}\]
Il deviendra possible ainsi de rattacher immédiatement les équations aux formes réduites, par lesquelles il convient d'autant mieux de représenter les classes, qu'on obtiendra de la sorte les coefficients les plus simples et les valeurs de \(\omega\) pour lesquelles les séries elliptiques présentent la plus grande convergence. Effectivement, si l'on se borne aux équations qui fournissent des valeurs distinctes de \(\varphi^{8}(\omega)\), ou même à la seule équation type (voyez \emph{Comptes rendus}, p. 946 et § \Go{or-9-i522}{II} du présent Mémoire), elle sera toujours l'une de celles-ci:
\[(A,B,C)=0,\quad (A,B,C)_1=0,\quad (A,B,C)_2=0,\] \NFolio{HM58b}{51}les indéterminées \(x\) et \(y\) étant remplacées par \(\omega\) et 1, et \((A,B,C)\) étant une forme réduite. Je conviendrai enfin de les désigner seulement par leurs premiers membres et de représenter respectivement par \(\Sigma\) et \(\Sigma'\), pour la première et la seconde série de déterminants, les sommes de nombres d'équations donnant des valeurs distinctes pour \(\varphi^{8}(\omega)\), de sorte que la relation que nous nous proposons de vérifier sera
\[\Sigma+\Sigma'=\nu=\frac{n^{2}-1}{8}-\frac{n+\varepsilon}{2}.\]

Cela posé, voici, en commençant par les cas les plus simples, les résultats que l'on obtient:

\Head{\(n=3\).}
Le nombre \(\nu\) se réduit à zéro, \(\theta(u)\) est une constante, et le discriminant de l'équation modulaire \(u^{4}-v^{4}+2uv(1-u^{2}v^{2})=0\), ainsi que le donne facilement le calcul direct, est
\[D=u^{4}(1-u^{8})^{2}.\]

\Head{\(n=5\), \(\nu=1\).}
La première série de déterminants fournit la seule valeur \(\Delta=1\), d'où la classe \((1,0,1)\), qui par exception donne au lieu de deux équations une seule, \((1,0,1)_2\). La seconde série de déterminants n'existe pas, et l'on obtient simplement
\[\theta(u)=1+u^{8},\quad D=u^{6}(1-u^{8})^{4}(1+u^{8})^{2}.\]

\Head{\(n=7\), \(\nu=2\).}
La première série existe seule et donne \(\Delta=3\), d'où les deux classes \((1,0,3)\), \((2,1,2)\). Mais on ne doit employer que la classe improprement primitive, qui, par exception encore, au lieu de six équations, n'en donne que deux, dont le type est \((2,1,2)\). La valeur \(D\) est
\[D=u^{8}(1-u^{8})^{8}(1-u^{8}+u^{16})^{2}.\]

\NFolio{HM58b}{52}\Head{\(n=11\), \(\nu=10\).}
La première série donne \(\Delta=7\), et la classe improprement primitive \((2,1,4)\), d'où l'équation type \((2,1,4)_1\). On a donc \(\Sigma=2\). Dans la deuxième série \(\Delta'=24\), et l'on obtient les quatre équations types:
\[(1,0,24),\quad (3,0,8),\quad (4,2,7)_1,\quad (5,1,5)_2,\]
de sorte que \(\Sigma'=8\), \(\Sigma+\Sigma'=10\).

On verra dans un prochain article comment on parvient ensuite à l'expression\Fn{Le calcul fait par M. Bourget nous a amenés à modifier quelques-uns des coefficients numériques donnés par Hermite. E. P.}:
\[\begin{aligned} D&=u^{12}(1-u^{8})^{10}(16-31u^{8}+16u^{16})^{2} \\ &\quad\times(1-301960u^{8}+3550492u^{16}-2178232u^{24}-1092026u^{32} \\ &\quad -2178232u^{40}+3550492u^{48}-301960u^{56}+u^{64})^{2}. \end{aligned}\]

Pour les valeurs plus grandes de \(n\), je résumerai les résultats dans le Tableau suivant:
\NFolio{HM58b}{53}\[\begin{array}{|c|c|c|c|} \hline n & \text{PREMIÈRE SÉRIE.} & \text{DEUXIÈME SÉRIE.} & \nu \\ \hline 13 & \Delta=3 & & 15 \\ & (2,1,2) & & \\ & \Delta=9 & \Delta'=40 & \\ & (1,0,9)_2(2,1,5)_1 & (1,0,40)(5,0,8)(4,2,11)_1 & \\ & (3,0,3)_2 & (7,3,7)_2 & \\ & \Sigma=7 & \Sigma'=8 & \\ \hline 17 & \Delta=13 & \Delta'=72 & 27 \\ & (1,0,13)_2(2,1,7)_1 & (1,0,72)(3,0,24)(8,0,9)_1(4,2,19)_1 & \\ & & (9,3,9)_2(8,4,11)_1 & \\ & \Delta=15 & \Delta'=16 & \\ & (2,1,8)_1(4,1,4)_2 & (1,0,16)(2,0,8)(4,2,5)_1 & \\ & & (4,0,4)_2 & \\ & \Sigma=8 & \Sigma'=19 & \\ \hline 19 & \Delta=15 & \Delta'=88 & 36 \\ & (2,1,8)_1(4,1,4)_2 & (1,0,88)(8,0,11)_1(4,2,23)_1(8,4,13)_1 & \\ & \Delta=21 & \Delta'=48 & \\ & (1,0,21)_2(3,0,7)_2 & (1,0,48)(2,0,24)(3,0,16)(4,0,12)\Sic{70} & \\ & (2,1,11)_2\Sic{71}(5,2,5)_2 & (6,0,8)(7,1,7)_2(4,2,13)_1(8,4,8) & \\ & \Sigma=12 & \Sigma'=24 & \\ \hline 23 & \Delta=19 & & 54 \\ & (2,1,10) & & \\ & \Delta=33 & \Delta'=112 & \\ & (1,0,33)_2(3,0,11)_2 & (1,0,112)(2,0,56)(4,0,28)_2(8,0,14)_1 & \\ & (2,1,17)_1(6,3,7)_1 & (7,0,16)(4,2,29)_1(11,3,11)_2(8,4,16) & \\ & \Delta=15 & \Delta'=120 & \\ & (2,1,8)_1(4,1,4)_2 & (1,0,120)(3,0,40)(5,0,24)(8,0,15)_1 & \\ & & (11,1,11)_2(4,2,31)\Sic{72}(8,4,17)_1(12,6,13)_1 & \\ & \Sigma=18 & \Sigma'=36 & \\ \hline 29 & \Delta=25 & \Delta\Sic{73}=120 & 91 \\ & (1,0,25)_2(2,1,3\Sic{74})_1 & (1,0,120)(3,0,40)(5,0,24)(8,0,15)_1 & \\ & (5,0,5)_2 & (11,1,11)_2(4,2,32\Sic{75})_1 & \\ & & (8,4,17)_1(12,6,13)_1 & \\ & \Delta=51 & \Delta\Sic{76}=208 & \\ & (2,1,26)(6,3,10) & (1,0,208)(2,0,104)(4,0,52)\Sic{77}(8,0,26)_1 & \\ & \Delta=45 & (13,0,16) & \\ & (1,0,45)_2(3,0,15)_2(5,0,9)_2 & (11,1,29\Sic{78})_2(11,-1,29\Sic{79})_2(7,3,31)_2 & \\ & (2,1,23)_1(7,2,7)_2(6,3,9)_1 & (7,-3,31)_2(4,2,53)_1(8,4,28)_1 & \\ & & (16,8,17)_1(14,4,16)(14,-4,16) & \\ & \Delta=7 & \Delta\Sic{80}=168 & \\ & (2,1,4)_1 & (1,0,168)(8,0,21)_1(3,0,56)(7,0,24) & \\ & & (13,1,13)_2(4,2,43)_1 & \\ & & (8,4,23)_1(12,6,17)_1 & \\ & \Sigma=31 & \Sigma'=60 & \\ \hline \end{array}\]

\NFolio{HM58b}{54}\Head{VI.}
Une conséquence importante des résultats précédemment exposés consiste en ce que toutes les valeurs de \(u^{8}=\varphi^{8}(\omega)\) qui font acquérir des racines doubles à l'équation modulaire, représentent également des modules de fonctions elliptiques pour lesquelles a lieu la multiplication complexe. Nous avons vu en effet que la quantité \(\omega\) dépendait de la relation
\[A\omega^{2}+2B\omega+C=0,\]
\((A,B,C)\) étant une forme quadratique de déterminant négatif, ce qui est précisément le caractère essentiel de ces modules. Je vais donc présenter à l'égard des équations algébriques qui servent à les déterminer les remarques auxquelles j'ai été naturellement amené par les recherches précédentes, et qui serviront de complément aux théorèmes fondamentaux déjà donnés sur ce sujet par M. Kronecker.

Voici d'abord un choix particulier dont je conviendrai pour les formes destinées à représenter les diverses classes quadratiques qui appartiennent au même déterminant. En désignant ces formes par \((A,B,C)\) et faisant \(\Delta=AC-B^{2}\), je supposerai, ce qui est toujours possible, que \(C\) soit pair et \(A\) impair, de sorte que dans le groupe proprement primitif\Fn{\emph{Comptes rendus}, p. 947 et § I du présent Mémoire.} on aura, suivant que
\[\begin{aligned} &\Delta\equiv 1 \ModB{\mon{4}}, && B\text{ et }\frac{1}{2}C\text{ impairs;} \\ &\Delta\equiv 2 \ModB{\mon{4}}, && B\text{ pair et }\frac{1}{2}C\text{ impair;} \\ &\Delta\equiv -1 \ModB{\mon{4}}, && B\text{ impair et }C\text{ multiple de }4. \end{aligned}\]

En second lieu, et pour ce qui concerne le groupe improprement primitif, il ne sera posé aucune condition lorsque \(\Delta\equiv 3 \ModB{\mon{8}}\); mais, dans le cas de \(\Delta\equiv -1 \ModB{\mon{8}}\), nous prendrons \(C\) impairement pair. Les formes ainsi choisies, et que nous garderons désormais pour représenter les classes, jouissent de cette propriété \NFolio{HM58b}{55}de conserver les mêmes caractères dans toutes leurs transformées par des substitutions au déterminant \emph{un}, \(x=\alpha X+\beta Y\), \(y=\gamma X+\delta Y\), où \(\beta\) est pair, \(\alpha\) et \(\delta\) impairs. Cela posé, si l'on détermine \(\omega\) en faisant
\[A\omega^{2}+2B\omega+C=0,\]
\((A,B,C)\) représentant successivement toutes les classes du groupe proprement primitif et de même déterminant \(-\Delta\), les diverses quantités \(x=\varphi^{8}(\omega)\) seront racines d'une équation qui sera réciproque, dont le degré sera double du nombre des classes et dont les coefficients seront entiers, en supposant celui de la puissance la plus élevée de \(x\) égal à l'unité.

En second lieu, et à l'égard du groupe improprement primitif, on obtiendra comme précédemment une équation réciproque dont le degré sera encore le double du nombre des classes, mais avec une puissance de 2 pour coefficient du premier terme lorsque \(\Delta\equiv -1 \ModB{\mon{8}}\). Enfin, si l'on suppose \(\Delta\equiv 3 \ModB{\mon{8}}\), le degré sera six fois le nombre des classes, et tous les coefficients entiers, celui du premier terme étant l'unité.

Voici maintenant la méthode par laquelle on peut obtenir ces équations dans tous les cas.

\Head{\SecKey{9-i564}VII.}
Convenons, pour mettre en évidence le déterminant des formes quadratiques dont elles dépendent principalement, de les désigner par
\[\begin{aligned} &F_1(x,\Delta)=0 && \text{ lorsque } && \Delta\equiv 1 \ModB{\mon{4}}, \\ &F_2(x,\Delta)=0 && \text{ lorsque } && \Delta\equiv 2 \ModB{\mon{4}}, \end{aligned}\]
le groupe proprement primitif existant seul pour ces deux déterminants. Dans les cas suivants, ce sont les équations qui répondent aux formes du groupe improprement primitif qu'il convient de considérer, et nous les désignerons par
\[\begin{aligned} &\mathcal{F}_1(x,\Delta)=0 && \text{ lorsque } && \Delta\equiv 3 \ModB{\mon{8}}, \\ &\mathcal{F}_2(x,\Delta)=0 && \text{ lorsque } && \Delta\equiv -1 \ModB{\mon{8}}. \end{aligned}\]
Cela posé, soit \(\Theta(v,u)=0\) l'équation modulaire pour la transformation \NFolio{HM58b}{56}qui se rapporte à un nombre impair \(n\) quelconque. En joignant à cette équation celles-ci:
\[u^{4}=\frac{v^{4}-1}{v^{4}+1},\quad u^{8}=x, \tag*{1°}\]
\[u^{4}=-\frac{v^{4}-1}{v^{4}+1},\quad u^{8}=x, \tag*{2°}\]
\[u^{8}=\frac{1}{1-v^{8}},\quad u^{8}=x, \tag*{3°}\]
\[u^{2}=\frac{1-v^{4}}{2iv^{2}},\quad u^{8}=1-x, \tag*{4°}\]
on en déduira quatre équations en \(x\), dont les premiers membres présenteront cette propriété remarquable d'être le produit de facteurs qui seront respectivement de la forme:
\[\left.\begin{array}{lr} \text{1°} & F_1(x,\Delta) \\ \text{2°} & F_2(x,\Delta) \\ \text{3°} & \mathcal{F}_1(x,\Delta) \\ \text{4°} & x\text{ et }\mathcal{F}_2(x,\Delta) \end{array}\right\}\Delta\text{ ayant les valeurs }\left\{\begin{array}{lll} 2n-1, & 2n-9, & 2n-25,\ldots, \\ 2n, & 2n-4, & 2n-16,\ldots, \\ 4n-1, & 4n-9, & 4n-25,\ldots, \\ 8n-1, & 8n-9, & 8n-25,\ldots. \end{array}\right.\]
Il en résulte que les polynomes \(F_1(x,\Delta)\), \(F_2(x,\Delta)\), \(\mathcal{F}_1(x,\Delta)\), \(\mathcal{F}_2(x,\Delta)\) s'obtiennent en déterminant le plus grand commun diviseur entre les premiers membres de deux des équations que nous venons de considérer, et répondant à deux valeurs de \(n\), qui seront successivement:
\[\frac{\Delta+\rho^{2}}{2},\quad \frac{\Delta+\rho'^{2}}{2},\quad \rho\text{ et }\rho'\text{ étant impairs;} \tag*{1°}\]
\[\frac{\Delta+\rho^{2}}{4}\Sic{81},\quad \frac{\Delta+\rho'^{2}}{4}\Sic{82},\quad \rho\text{ et }\rho'\text{ étant pairs;} \tag*{2°}\]
\[\frac{\Delta+\rho^{2}}{4},\quad \frac{\Delta+\rho'^{2}}{4},\quad \rho\text{ et }\rho'\text{ étant impairs;} \tag*{3°}\]
\[\frac{\Delta+\rho^{2}}{8},\quad \frac{\Delta+\rho'^{2}}{8},\quad \rho\text{ et }\rho'\text{ étant impairs.} \tag*{4°}\]

Voici ensuite comment, sans changer leur degré, on déduira des deux équations \(\mathcal{F}_1(x,\Delta)=0\), \(\mathcal{F}_2(x,\Delta)=0\), qui se rapportent au groupe improprement primitif, celles qui correspondent au groupe proprement primitif. Dans les deux cas on calculera d'abord la transformée de degré sous-double en \(z=\frac{1}{4}\left(x+2+\frac{1}{x}\right)\), puis on \NFolio{HM58b}{57}y remplacera \(z\) par \(\left(\frac{x+1}{x-1}\right)^{2}\), ce qui ramènera au degré primitif\Fn{Ce calcul présente, à l'égard de l'équation \(\mathcal{F}_2(x, \Delta)=0\), la circonstance remarquable que le coefficient de la puissance la plus élevée de \(x\), qui était une puissance de 2, devient dans l'équation transformée égal à l'unité.}. Enfin, pour passer des équations relatives au déterminant \(-\Delta\) à celles qui concernent le déterminant \(-4\Delta\), on fera dans l'équation qui appartient au groupe proprement primitif de formes de déterminant \(-\Delta\) la substitution
\[x=\frac{1}{2}+\frac{y+1}{4\sqrt{y}}.\]
Et, si l'on représente les classes de déterminant \(-4\Delta\), dont les trois termes ne sont pas pairs en même temps, par des formes \((A, B, C)\), où \(C\) soit pair, \(A\) impair, en posant
\[A\omega^{2}+2B\omega+C=0,\]
les quantités \(\varphi^{8}(\omega)\) seront précisément les racines de l'équation en \(y\). Elle est d'ailleurs évidemment d'un degré double de l'équation en \(x\), de même que le nombre des classes de déterminant \(-4\Delta\), dont il vient d'être question, est double du nombre des classes de déterminant \(-\Delta\). L'application plusieurs fois répétée de ce procédé suffirait à donner les équations qui se rapportent aux déterminants multiples d'une puissance de 4. Mais ici il convient de distinguer ceux qui sont le quadruple d'un nombre impair de ceux qui sont multiples de 8. C'est aux premiers que s'applique spécialement la méthode qui vient d'être indiquée; et dorénavant les équations qui leur correspondent seront désignées par \(F_3(x, \Delta)=0\). En représentant par \(F_1\Sic{83}(x, \Delta)=0\) celles qui concernent les déterminants multiples de 8, on a en effet cette proposition que le premier membre de l'équation en \(x\) qui résulte du système
\[\Theta(v, u)=0,\quad u^{2}=\frac{v^{2}-1}{v^{2}+1},\quad u^{8}=x,\]
analogue à ceux qui ont été considérés tout à l'heure, est le produit de facteurs de la forme \(F_4(x, \Delta)\), \(\Delta\) prenant la suite des valeurs \(4(n-1)\), \(4(n-9)\), \(4(n-25)\), etc. Je n'insiste pas en ce moment, sur les conséquences à déduire de là, non plus que sur \NFolio{HM58b}{58}beaucoup de questions importantes pour la théorie des formes quadratiques auxquelles conduisent les résultats précédents\Fn{En particulier pour les sommations analogues à celles qui ont été données pour la première fois par M. Kronecker.}, et je me bornerai à remarquer, que des propositions énoncées sur les réunions d'ordres nommées \emph{groupes proprement} et \emph{improprement primitifs}, on conclut immédiatement les suivantes:

\emph{Ayant représenté le système des classes de l'ordre proprement primitif pour un déterminant quelconque par des formes \((A, B, C)\), où \(C\) est pair, \(A\) impair, les quantités \(\varphi^{8}(\omega)\), en définissant \(\omega\) par les relations \(A\omega^{2}+2B\omega+C=0\), sont racines d'une équation réciproque à coefficients entiers dont le degré est précisément double du nombre des classes.}

\emph{Et de même, si l'on représente les classes de l'ordre improprement primitif de déterminant \(\Delta\equiv -1\ \ModB{\mon{8}}\) par des formes \((A, B, C)\), où \(C\) est impairement pair, on obtiendra une équation réciproque dont le degré sera encore double du nombre des classes.}

\emph{Mais pour l'ordre improprement primitif de déterminant \(\equiv 3\ \ModB{\mon{8}}\), le degré est six fois le nombre des classes.}

\emph{On peut enfin supposer égal à l'unité le coefficient du premier terme dans ces équations, sauf pour celles qui répondent à l'ordre improprement primitif, où il est une puissance de 2 lorsque \(\Delta\equiv -1\ \ModB{\mon{8}}\).}

\Head{\HeadMark{9-h571}{VIII}VIII.}
La principale propriété du polynome \(\mathcal{F}_1(x, \Delta)\) consiste en ce qu'il se décompose en facteurs du sixième degré de cette forme remarquable
\[(x^{2}-x+1)^{3}+\alpha(x^{2}-x)^{2},\]
de sorte que la substitution \(y=\frac{(x^{2}-x+1)^{3}}{(x^{2}-x)^{2}}\) ramène l'équation \(\mathcal{F}_1(x, \Delta)=0\) à un degré précisément égal au nombre des classes improprement primitives de déterminant \(-\Delta\). Cela résulte de ce qu'on peut réunir les racines en groupes, où elles sont représentées \NFolio{HM58b}{59}par l'expression \(\varphi^{8}\left(\frac{c+d\omega}{a+b\omega}\right)\), \(a\), \(b\), \(c\), \(d\) étant des nombres entiers quelconques, tels que \(ad-bc=1\). Or, en faisant \(\varphi^{8}(\omega)=\rho\), cette expression représente les six valeurs distinctes
\[\rho,\quad \frac{1}{\rho},\quad 1-\rho,\quad \frac{1}{1-\rho},\quad \frac{\rho}{\rho-1},\quad \frac{\rho-1}{\rho},\]
et telles seront les racines de l'équation
\[(x^{2}-x+1)^{3}+\alpha(x^{2}-x)^{2}=0,\]
car on vérifie immédiatement qu'elle reste la même quand on y remplace \(x\) par \(\frac{1}{x}\), \(1-x\), et dès lors par les substitutions composées de celles-là, savoir \(\frac{1}{1-x}\), \(\frac{x}{x-1}\), \(\frac{x-1}{x}\). D'ailleurs, \(\rho\) étant seul arbitraire, cette équation, qui contient une indéterminée \(\alpha\), aura bien la forme analytique la plus générale. Elle se présente au reste d'elle-même, en recherchant dans les cas les plus simples le polynome \(\mathcal{F}_1(x, \Delta)\). Partons, par exemple, des équations modulaires pour \(n=3\) et \(n=5\), auxquelles on doit joindre, d'après ce qui a été dit:
\[u^{8}=x=\frac{1}{1-v^{8}}.\]

Parmi les diverses formes dont elles sont susceptibles, je choisirai celles que Jacobi obtient en faisant \(q=1-2k^{2}\), \(l=1-2\lambda^{2}\), savoir:
\[\begin{gathered}(q-l)^{4}=64(1-q^{2})(1-l^{2})(3+ql), \\ (q-l)^{6}=256(1-q^{2})(1-l^{2})[16ql(9-ql)^{2}+9(45-ql)(q-l)^{2}].\end{gathered}\]
En effet, ces quantités s'obtiennent immédiatement en \(x\), et en substituant les valeurs
\[q=1-2x,\quad l=\frac{x+1}{x-1},\]
d'où
\[q-l=2\frac{x^{2}-x+1}{1-x},\]
la première équation donne
\[(x^{2}-x+1)[(x^{2}-x+1)^{3}+2^{7}(x^{2}-x)^{2}]=0,\]
et la seconde
\[[(x^{2}-x+1)^{3}+2^{7}(x^{2}-x)^{2}][(x^{2}-x+1)^{3}+2^{7}.3^{3}(x^{2}-x)^{2}]=0.\] \NFolio{HM58b}{60}Le facteur commun aux deux cas répond à \(\Delta=11\), et les autres aux déterminants \(-3\), \(+19\Sic{84}\). Pour \(\Delta=27\), on trouverait
\[(x^{2}-x+1)^{3}+2^{7}.5^{3}.3(x^{2}-x)^{2}=0.\]
En général, lorsque l'ordre improprement primitif de déterminant \(-\Delta\) sera formé de la seule classe \(\left(2, 1, \frac{\Delta+1}{2}\right)\), \(\alpha\) sera un nombre entier qu'on pourra calculer en exprimant que l'équation est vérifiée pour
\[x=\varphi^{8}(\omega),\]
ou d'après la condition
\[2\omega^{2}+2\omega+\frac{\Delta+1}{2}=0,\quad \omega=\frac{-1+i\sqrt{\Delta}}{2}.\]
Soit donc \(q=e^{i\pi\omega}\), on trouvera, en employant l'expression de Jacobi,
\[\sqrt[4]{kk'}=\sqrt{2}.\sqrt[8]{q}\,\frac{\Sigma(-1)^{i}q^{\lambda i^{2}+1}}{\Sigma q^{i^{2}}}\Sic{85},\]
cette valeur où n'entre que \(q^{2}\):
\[2^{8}\alpha=-\frac{1}{q^{2}}\frac{(1+2^{4}.3.5q^{2}+2^{4}.3^{3}.5.q^{4}+2^{6}.3.5.7.q^{6}+\ldots)^{3}}{(1-3q^{2}+5q^{6}-6q^{10}+\ldots)^{8}}\Sic{86},\]
et, par suite, en remarquant que \(q^{2}=-e^{-\pi\sqrt{\Delta}}\),
\[2^{8}.\alpha=e^{\pi\sqrt{\Delta}}-744+\frac{196\,880}{e^{\pi\sqrt{\Delta}}}\Sic{87}+\ldots.\]
Or, depuis \(\Delta=19\), les termes de la série, à partir du troisième, n'influent plus sur la partie entière, de sorte qu'on a exactement, en désignant par \(a\) le nombre entier immédiatement supérieur à \(e^{\pi\sqrt{\Delta}}\),
\[\alpha=\frac{a-744}{2^{8}}.\]
D'ailleurs ces termes négligés décroissent avec une grande rapidité lorsque \(\Delta\) augmente; il en résulte que la transcendante numérique \(e^{\pi\sqrt{\Delta}}\) approche alors extrêmement d'un nombre entier. Soit, par exemple, \(\Delta=43\), qui donne une seule classe improprement primitive, on trouve
\[e^{\pi\sqrt{43}}=884\,736\,743,999\,777\,5\ldots,\] \NFolio{HM58b}{61}et \(\alpha=2^{10}.3^{3}.5^{3}\). Les déterminants \(-67\) et \(-163\) sont dans le même cas, de sorte que, dans la quantité \(e^{\pi\sqrt{163}}\), la partie décimale commencerait par une suite de douze chiffres égaux à 9.

\Head{IX.}
L'étude des fonctions \(F_1(x, \Delta)\) et \(F_2(x, \Delta)\), qui se présentent avec les mêmes propriétés, conduit à des résultats analogues à ceux que nous venons d'indiquer relativement à \(\mathcal{F}_1(x, \Delta)\), tandis que \(\mathcal{F}_2(x, \Delta)\), qui correspond à l'ordre improprement primitif des classes de déterminant \(-\Delta\), dans le cas de \(\Delta\equiv -1\ \ModB{\mon{8}}\), semble devoir rester entièrement en dehors de cette analogie. Réservant pour un autre moment l'étude de cette fonction, je me bornerai maintenant aux résultats qui concernent les deux premières, et dont voici la principale propriété:

Si l'on excepte les cas de \(\Delta=1\), \(\Delta=2\), l'ensemble de leurs racines peut être décomposé en groupes, qui chacun en comprennent quatre que l'on peut représenter ainsi:
\[\rho,\quad \left(\frac{1-\sqrt{\rho}}{1+\sqrt{\rho}}\right)^{2},\quad \frac{1}{\rho},\quad \left(\frac{1+\sqrt{\rho}}{1-\sqrt{\rho}}\right)^{2}.\]
Il s'ensuit qu'elles sont décomposables en facteurs du quatrième degré de cette forme
\[(x+1)^{4}+\alpha x(x-1)^{2},\]
et qu'on peut ramener les deux équations
\[F_1(x, \Delta)=0,\quad F_2(x, \Delta)=0\]
à un degré quatre fois moindre, moitié par conséquent du nombre des classes de déterminant \(-\Delta\), par la substitution
\[y=\frac{(x+1)^{4}}{x(x-1)^{2}}.\]

Les considérations arithmétiques qui conduisent à ce résultat montrent en même temps que le nombre des classes de déterminant \(-\Delta\) est toujours pair lorsque \(\Delta\equiv 1\) ou \(\equiv 2\ \ModB{\mon{4}}\), sauf les \NFolio{HM58b}{62}exceptions ci-dessus mentionnées de \(\Delta=1\), \(\Delta=2\). S'il se réduit à deux, \(\alpha\) sera un nombre entier, qu'on pourra calculer comme il suit:
\[1^{\circ}\qquad \Delta\equiv 1\quad \ModB{\mon{4}}.\]

Les deux classes sont alors représentées par les formes réduites
\[(1, 0, \Delta),\quad \left(2, 1, \frac{\Delta+1}{2}\right),\]
et la première donne l'équation
\[(1, 0, \Delta)_2=0,\]
d'où
\[\omega=1+i\sqrt{\Delta}.\]

Il suffit donc d'exprimer que
\[(x+1)^{4}+\alpha x(x-1)^{2}=0\]
a lieu pour
\[x=\varphi^{8}(\omega),\]
ce qui donne, en faisant \(q=e^{i\pi\omega}\),
\[16\alpha=-\left(\frac{1}{q}+104+4\,372q+96\,256q^{2}+\ldots\right),\]
et par suite comme, d'après la valeur de \(\omega\), \(q=-e^{-\pi\sqrt{\Delta}}\),
\[16\alpha=e^{\pi\sqrt{\Delta}}-104+\frac{4\,372}{e^{\pi\sqrt{\Delta}}}-\frac{96\,256}{e^{2\pi\sqrt{\Delta}}}+\ldots.\]
Or depuis \(\Delta=9\), on peut se borner aux deux premiers termes de cette suite, et, si l'on désigne par \(a\) le nombre entier immédiatement supérieur à \(e^{\pi\sqrt{\Delta}}\), on aura exactement
\[\alpha=\frac{a-104}{16}.\]

Les déterminants, qui ne donnent ainsi que deux classes dans l'ordre primitif et auxquels on pourra appliquer cette formule, sont
\[-5,\quad -9,\quad -13,\quad -25,\quad -37,\quad \text{etc.}\]

Par la méthode algébrique indiquée dans un précédent article \NFolio{HM58b}{63}(voyez \emph{Comptes rendus}, t. XLVIII, p. 1097 et § \Go{or-9-i564}{VII} du présent Mémoire), on obtient les résultats suivants que l'emploi de la formule pourra servir à vérifier, savoir:
\[\begin{array}{lll}(x+1)^{4}+2^{6}x & (x-1)^{2}=0 & \Delta=5, \\ (x+1)^{4}+3.2^{8}x & (x-1)^{2}=0 & \Delta=9, \\ (x+1)^{4}+3^{4}.2^{6}x & (x-1)^{2}=0 & \Delta=13, \\ (x+1)^{4}+5.3^{4}.2^{7}\Sic{88}x & (x-1)^{2}=0 & \Delta=25.\end{array}\]
\[2^{\circ}\qquad \Delta\equiv 2\quad \ModB{\mon{4}}.\]

Les deux classes, qu'on suppose seules exister, sont représentées par les formes
\[(1, 0, \Delta),\quad \left(2, 0, \frac{1}{2}\Delta\right);\]
à la première correspond la valeur
\[\omega=i\sqrt{\Delta},\]
d'où
\[q=e^{-\sqrt{\Delta}}\Sic{89},\]
et, tout à fait comme précédemment, on est conduit à l'expression
\[16\alpha=-\left(e^{\pi\sqrt{\Delta}}+104+\frac{4\,372}{e^{\pi\sqrt{\Delta}}}+\frac{96\,256}{e^{2\pi\sqrt{\Delta}}}+\ldots\right).\]

En désignant encore par \(a\) le nombre entier immédiatement supérieur à \(e^{\pi\sqrt{\Delta}}\), on aura la formule
\[\alpha=-\frac{a+104}{16},\]
qui sera applicable à partir de \(\Delta=10\).

Les déterminants qui ne fournissent que deux classes dans l'ordre primitif seront
\[-6,\quad -10,\quad -18,\quad -22,\quad -58,\quad \text{etc.};\]
si on les joint aux précédents, ainsi qu'à ceux dont il a déjà été question à propos du polynome \(\mathcal{F}_1(x, \Delta)\), on aura autant de cas dans lesquels la quantité \(e^{\pi\sqrt{\Delta}}\) approche d'autant plus d'un nombre entier que \(\Delta\) sera plus grand; ainsi, par exemple, dans la quantité \(e^{\pi\sqrt{58}}\) la partie décimale commence par neuf chiffres égaux à 9.

\NFolio{HM58b}{64}Voici les équations auxquelles on parvient, comme on va le voir, par la méthode algébrique générale, savoir:
\[\begin{array}{lrl} & x^{2}-6x+1=0 & \Delta=2, \\ (x+1)^{4}-3^{2}.2^{4}.x & (x-1)^{2}=0 & \Delta=6, \\ (x+1)^{4}-5^{2}.2^{2}.x & (x-1)^{2}=0 & \Delta=10, \\ (x+1)^{4}-7^{2}.2^{4}\Sic{90}.x & (x-1)^{2}=0 & \Delta=18, \\ (x+1)^{4}-11^{2}.3^{4}.2^{4}x & (x-1)^{2}=0 & \Delta=22.\end{array}\]

On remarquera que le coefficient numérique \(-\alpha\) est toujours un carré divisible par \(\Delta\), sauf le cas du déterminant \(-18\), le seul qui, n'étant pas le double d'un nombre premier, ne renferme cependant que deux classes dans l'ordre primitif. Mais, lorsqu'on a \(\Delta\equiv 1\ \ModB{\mon{4}}\), c'est la quantité \(\alpha+16\) qui contient \(\Delta\) en facteur lorsqu'il est un nombre premier, et le quotient \(\frac{\alpha+16}{\Delta}\) se présente toujours comme égal à un carré. La même circonstance se remarque dans les équations
\[(x^{2}-x+1)^{3}+\alpha(x^{2}-x)^{2}=0;\]
à l'égard de la quantité \(4\alpha+27\)\Fn{L'identité \[4[(x^{2}-x+1)^{3}+\alpha(x^{2}-x)^{2}]=(2x^{3}-3x^{2}-3x+2)^{2}+(4\alpha+27)(x^{2}-x)^{2}\] en montre l'origine et donne en même temps une résolution facile des équations \(\mathcal{F}_1(x, \Delta)=0\), lorsqu'elles sont du \(6^{\text{e}}\) degré.}, qui est également le produit de \(\Delta\) par un carré, lorsque \(\Delta\) est un nombre premier.

\Head{X.}
Le calcul des polynomes \(F_1(x, \Delta)\) et \(F_2(x, \Delta)\) repose, comme il a été dit, sur la formation de l'équation qui résulte du système
\[\Theta(v, u)=0,\quad u^{4}=\frac{v^{4}-1}{v^{4}+1},\]
ou
\[\Theta(v, u)=0,\quad u^{4}=-\frac{v^{4}-1}{v^{4}+1},\] \NFolio{HM58b}{65}en faisant \(u^{8}=x\)\Fn{Le système \[\Theta(v, u)=0,\quad v=\frac{e^{\frac{i\pi}{8}}}{u}\Sic{91},\quad u^{8}=x\] donne aussi une équation en \(x\) dont le premier membre est le produit de facteurs qui sont tous de la forme \(F_1(x, \Delta)\) ou \(F_2(x, \Delta)\). Le premier cas a lieu lorsque le nombre \(n\), qui désigne l'ordre de la transformation à laquelle se rapporte l'équation modulaire, est \(\equiv 1\ \ModB{\mon{4}}\), et alors \[\Delta=n-\rho^{2},\] \(\rho\) étant impair. Si \(n\equiv -1\ \ModB{\mon{4}}\), ce sont les facteurs \(F_2(x, \Delta)\) qui se présentent, \(\Delta\) étant encore \(n-\rho^{2}\), mais \(\rho\) devant être supposé pair.}. Les quantités \(\Delta\), qui répondent dans les deux cas aux valeurs de \(n\) pour lesquelles on possède l'équation modulaire, sont indiquées dans ce Tableau:
\[\begin{array}{rrrrrrrr}n. & \multicolumn{3}{c}{\Delta=1\ \ModB{\mon{4}}.} & \multicolumn{4}{c}{\Delta=2\ \ModB{\mon{4}}.} \\ 3 & 5 & & & 2, & 6 & & \\ 5 & 1, & 9 & & 6, & 10 & & \\ 7 & 5, & 13 & & 10, & 14 & & \\ 11 & 13, & 21 & & 6, & 18, & 22 & \\ 13 & 1, & 17, & 25 & 10, & 22, & 26 & \\ 17 & 9, & 25, & 33 & 18, & 30, & 34 & \\ 19 & 13, & 27, & 39\Sic{92} & 2, & 22, & 34, & 38\end{array}\]

On y remarque que \(n=11\) conduit à trois déterminants \(\equiv 2\ \ModB{\mon{4}}\), auxquels correspondent seulement deux classes dans l'ordre primitif, le déterminant \(-18\) fournissant en outre une classe dérivée de \((1, 0, 2)\). Ce cas donnera donc les polynomes \(F_2(x, \Delta)\) pour les valeurs \(\Delta=2\), 6, 18, 22, et nous le choisirons comme exemple de la marche qu'on peut suivre dans ce genre de calcul.

J'observe à cet effet qu'en disposant dans un ordre convenable les termes de l'équation donnée par M. Sohnke, on peut l'écrire
\[\begin{aligned}&v^{12}-u^{12}+44u^{6}v^{6}(v^{4}-u^{4})+165u^{4}v^{4}(v^{4}-u^{4}) \\ &\quad +44u^{2}v^{2}(v^{4}-u^{4})+32v^{11}\Sic{93}v^{11}-22u^{3}v^{3}(v^{8}+u^{8})+88u^{9}v^{9} \\ &\quad +132u^{7}v^{7}-132u^{5}v^{5}-88u^{3}v^{3}+22uv(v^{8}+u^{8})-32uv=0,\end{aligned}\]
ou bien, en mettant en évidence le facteur \(v^{4}-u^{4}\),
\[\begin{aligned}&(v^{4}-u^{4})(v^{8}+u^{8}+44u^{6}v^{6}+166u^{4}v^{4}+44u^{2}v^{2}) \\ &\quad +32u^{11}v^{11}-22u^{3}v^{3}(v^{8}+u^{8})+88u^{9}v^{9}+132u^{7}v^{7} \\ &\qquad -132u^{5}v^{5}-88u^{3}v^{3}+22uv(v^{8}+u^{8})-32uv=0.\end{aligned}\]

\NFolio{HM58b}{66}Or en faisant \(uv=w\), la relation
\[u^{4}=-\frac{v^{4}-1}{v^{4}+1},\]
ou
\[u^{4}v^{4}+u^{4}+v^{4}-1=0,\]
donne
\[\begin{aligned}v^{4}+u^{4}&=1-w^{4}, \\ v^{8}-u^{8}\Sic{94}&=1-4w^{4}+w^{8}, \\ v^{4}-u^{4}&=\sqrt{1-6w^{4}+w^{8}};\end{aligned}\]
de sorte qu'on peut immédiatement déduire de l'équation modulaire une relation contenant seulement \(w\), savoir:
\[\begin{aligned}&\sqrt{1-6w^{4}+w^{8}}(w^{8}+44w^{6}+162w^{4}+44w^{2}+1) \\ &\quad +10w(w^{10}+11w^{8}+22w^{6}-22w^{4}-11w^{2}-1)=0.\end{aligned}\]
Or, en faisant disparaître le radical on parvient à une équation réciproque en \(w^{2}\), ce qui conduit à poser
\[w^{2}+\frac{1}{w^{2}}=z,\]
et l'on trouve ainsi
\[(z^{2}-8)(z^{2}+44z+160)^{2}-100(z-2)(z^{2}+12z+32)^{2}=0\]
ou
\[z(z+4)^{2}(z-20)(z^{2}+192)=0.\]

Maintenant nous observerons qu'en faisant \(u^{8}=x\), on a
\[w^{4}=\sqrt{x}\frac{1-\sqrt{x}}{1+\sqrt{x}}\quad \text{ et }\quad w^{4}+\frac{1}{w^{4}}-2=-\frac{(x+1)^{2}}{\sqrt{x}(x-1)}.\]

Ainsi l'expression \(\frac{(x+1)^{4}}{x(x-1)^{2}}\) dont il a été déjà parlé comme entrant essentiellement dans la composition des équations que nous voulons obtenir, se présente ici d'elle-même, et, puisque
\[w^{4}+\frac{1}{w^{4}}-2=z^{2}-4,\]
la quantité \(\alpha\) sera liée à \(z\) par cette relation très simple
\[\alpha=-(z^{2}-4)^{2}.\] \NFolio{HM58b}{67}Il en résulte que l'équation en \(x\) est le produit des facteurs suivants:
\[\begin{gathered}(x+1)^{4}-2^{4}x(x-1)^{2},\quad [(x+1)^{4}-3^{2}.2^{4}x(x-1)^{2}]^{2}, \\{} [(x+1)^{4}-7^{4}.2^{4}x(x-1)^{2}]^{2}\end{gathered}\]
et
\[(x+1)^{4}-11^{2}.3^{4}.2^{4}x(x-1)^{2},\]
le dernier, qui répond à la valeur la plus élevée de \(\Delta\), étant le seul qui n'entre pas au carré, car
\[(x+1)^{4}-2^{4}x(x-1)^{2}=(x^{2}-6x+1)^{2}.\]
Et, comme ils sont écrits en suivant l'ordre des valeurs croissantes de la quantité \(\alpha\), ils correspondent respectivement à \(\Delta=2\), 6, 18, 22, puisque, abstraction faite du signe, \(\alpha\) augmente avec \(\Delta\) d'après la relation
\[16\alpha=-(e^{\pi\sqrt{\Delta}}+104+\ldots).\]

\Head{XI.}
Le polynome \(\mathcal{F}_2(x, \Delta)\), dans le cas le plus simple où l'on a \(\Delta=7\), s'obtient immédiatement par les équations fondamentales
\[u^{2}\Sic{95}=\frac{1-v^{4}}{2iv^{2}},\quad u^{8}=1-x,\]
en supposant \(v=u\), et supprimant dans le résultat le facteur \(x\). On trouve ainsi l'équation
\[16x^{2}-31x+16=0.\]
Pour les valeurs suivantes de \(\Delta\), le calcul devient plus difficile, et c'est en recourant à des méthodes particulières que le P. Joubert, dans un travail important sur le discriminant des équations en
\[U=\sqrt[4]{kk'}\quad \text{ et }\quad V=\sqrt[4]{\lambda\lambda'},\]
a réussi à obtenir ces polynomes pour \(\Delta=15\), 23, 31. Je me bornerai à donner l'idée de ces procédés et des méthodes variées qu'on peut suivre dans ces recherches en considérant le cas de \(\Delta=15\).

\NFolio{HM58b}{68}Alors on a, dans l'ordre improprement primitif, deux formes conduisant aux équations types
\[(2, 1, 8)_1=0,\quad (4, 1, 4)_2=0;\]
et, si l'on fait pour un instant
\[(4, 1, 4)=0\quad \text{ ou }\quad 2\omega^{2}+\omega+2=0\quad \text{ et }\quad \xi=\varphi^{2}(\omega)\psi^{2}(\omega),\]
on trouvera très aisément l'équation en \(\xi\), en remarquant qu'on peut écrire
\[2\omega+1=-\frac{2}{\omega},\]
d'où
\[\psi(2\omega+1)=\psi\left(-\frac{2}{\omega}\right)=\varphi\left(\frac{2}{\omega}\Sic{96}\right),\]
et, par suite, en élevant à la puissance quatrième,
\[\frac{1+\psi^{4}(\omega)}{2\psi^{2}(\omega)}=\frac{2\varphi^{2}(\omega)}{1+\varphi^{4}(\omega)}.\]
Comme on a d'ailleurs
\[[\varphi^{4}(\omega)+\psi^{4}(\omega)]^{2}=1+2\xi^{2},\]
on trouvera
\[1+\xi^{2}+\sqrt{1+2\xi^{2}}=4\xi,\]
ce qui donne
\[(\xi-2)(\xi^{2}-6\xi+4)=0.\]

Le facteur du second degré convient seul, et l'on en tire l'équation en \(x\), en remarquant qu'on doit supposer
\[x=\varphi^{8}(\omega+1)=\frac{\varphi^{8}(\omega)}{\varphi^{8}(\omega)-1},\]
de sorte qu'on aura
\[\xi^{4}=-\frac{x}{(x-1)^{2}},\]
et, par suite,
\[2^{8}(x-1)^{4}+2^{4}.47x(x-1)^{2}+x^{2}=0.\]

Cette équation, conformément à ce qu'on a dit en général, a pour coefficient de \(x^{4}\) une puissance de 2, et la forme particulière sous laquelle elle se présente permettra d'en déduire très facilement la transformée, qui correspond à l'ordre proprement primitif \NFolio{HM58b}{69}\Fn{Voyez \emph{Comptes rendus}, t. XLVIII, p. 1098 et § \Go{or-9-i564}{VII} du présent Mémoire.}, savoir:
\[(x-1)^{4}+2^{8}.47x(x-1)^{2}+2^{16}x^{2}=0,\]
et de vérifier ainsi que dans cette transformée le coefficient de la puissance\Sic{97} de \(x\) redevient égal à l'unité.

\Head{XII.}
Nous possédons maintenant tous les éléments qui figurent dans le discriminant de l'équation modulaire du \(12^{\text{e}}\) degré, qui sont les facteurs relatifs à l'ordre improprement primitif de déterminant \(-7\), et à l'ordre primitif de déterminant \(-24\). Le premier, comme on vient de le trouver, est \(16x^{2}-31x+16\). Le second doit être tiré de l'équation
\[(x+1)^{4}-3^{2}.2^{4}x(x-1)^{2}=0,\]
qui correspond au déterminant \(-6\), en y remplaçant \(x\) par
\[\frac{1}{2}+\frac{x+1}{4\sqrt{x}},\]
et faisant disparaître \(\sqrt{x}\) par l'élévation au carré. On trouve ainsi l'expression
\[\begin{aligned}&x^{8}-301\,960x^{7}+3\,550\,492x^{6}-2\,178\,232x^{5}-1\,092\,026x^{4} \\ &\qquad -2\,178\,232x^{3}+3\,550\,492x^{2}-301\,960x+1=0;\end{aligned}\]
ce qui conduit au résultat déjà donné, et qu'il eût été bien difficile, comme on voit, de tirer algébriquement de l'équation modulaire. Il ne me reste plus, pour terminer cette partie de mes recherches, qu'à indiquer un moyen de le vérifier, ce qui sera l'objet d'un prochain article.

\Head{\SecKey{9-i601}\HeadMark{9-h601}{XIII}XIII.}
En désignant par \(D\) le produit des carrés des différences des racines de l'équation modulaire \(\Theta(v, u)=0\) de degré \(n+1\), lorsqu'on \NFolio{HM58b}{70}suppose \(n\) un nombre premier, faisons, pour un instant,
\[\mathcal{D}=\sqrt{(-1)^{\frac{n-1}{2}}\frac{D}{n^{n}}}.\]
Cette expression sera non seulement rationnelle et entière en \(u\), puisque \(D\) est un carré parfait, mais les coefficients des diverses puissances de \(u\) seront eux-mêmes des nombres entiers. Or, en remplaçant ces puissances par leurs expressions sous forme de séries infinies en fonction de \(q=e^{i\pi\omega}\), on parvient à un résultat dont la valeur, par rapport au module premier \(n\), s'obtient comme il suit.

Faisons
\[f(q)=\frac{(1+q^{2})(1+q^{4})(1+q^{6})\ldots}{(1-q)(1+q^{3})(1+q^{5})\ldots}\Sic{98}=1-q+2q^{2}-3q^{3}+4q^{4}-6q^{5}+\ldots\]
et, par conséquent,
\[u=\varphi(\omega)=\sqrt{2}\sqrt[8]{q}f(q),\]
on aura cette congruence
\[\mathcal{D}\equiv 2^{\frac{n^{2}-1}{4}}(\sqrt{2}\sqrt[8]{q})^{\frac{n+1}{2}}[f(q)+8qf'(q)]^{\frac{n-1}{2}}\left[f(q)-\left(\frac{2}{n}\right)q^{\frac{n^{2}-1}{8}}f(q^{n^{2}})\right]\mon{n},\]
dans laquelle le coefficient de la puissance la moins élevée de \(q\) a été conservé sans addition ni suppression de multiples de \(n\), ce qui permet de déterminer le facteur numérique qui doit être joint aux divers polynomes en \(u\), que maintenant nous connaissons dans les cas de \(n=3\), 5, 7, 11, afin d'obtenir précisément la valeur de \(\mathcal{D}\). Ce facteur, comme on voit, est toujours une puissance de 2; ainsi, dans le cas de \(n=11\), on aura
\[\mathcal{D}=2^{26}u^{6}(1-u^{8})^{5}(16-31u^{8}+16u^{16})(1-301\,960u^{8}+\ldots).\]
On pourrait aussi présenter le second membre de la congruence précédente sous cette autre forme
\[2^{\frac{n^{2}-1}{4}}\left(\frac{8}{i\pi}\frac{d\varphi}{d\omega}\right)^{\frac{n-1}{2}}\left[\varphi(\omega)-\left(\frac{2}{n}\right)\varphi(n^{2}\omega)\right];\]
mais c'est la première qu'il convient d'employer pour vérifier, \NFolio{HM58b}{71}comme nous l'avons annoncé, le discriminant de l'équation modulaire du douzième degré. Je remarque à cet effet que le polynome
\[1-301\,960u^{8}+3\,556\Sic{99}\,492u^{16}+\ldots\]
se réduit suivant le module 11 à cette expression simple
\[1+u^{8}-u^{24}-u^{32}-u^{40}+u^{56}+u^{64}\]
et qu'on trouvera par suite
\[\mathcal{D}\equiv u^{6}(1+3u^{8}-3u^{24}-3u^{32}+u^{40}+\ldots)\ \ModB{\mon{11}}.\]

Maintenant, si l'on met à la place des diverses puissances de \(u\) leurs développements en fonctions de \(q\), il viendra
\[\mathcal{D}\equiv (\sqrt{2}\sqrt[8]{q})^{6}(1-2q+4q^{2}+3q^{3}+4q^{4}+3\Sic{100}q^{5}+\ldots).\]
Or, c'est précisément le résultat auquel conduit la congruence, en faisant les développements indiqués, d'où résulte la vérification que nous désirions obtenir.

\Head{\SecKey{9-i605}XIV.}
C'est à ce point que je me suis arrêté jusqu'ici dans l'étude des équations modulaires, et il ne me reste plus, en considérant en particulier celles du sixième, du huitième et du douzième degré, qu'à donner la méthode que j'ai suivie pour en déduire des réduites d'un degré moindre d'une unité. Galois, ainsi que je l'ai déjà dit au commencement de ces recherches, a le premier découvert le fait si remarquable de cette réduction, au double point de vue de la théorie des fonctions elliptiques et de l'Algèbre, et voici, dans ses idées, le théorème qui sert de principe fondamental.

Remarquons préalablement que les racines de l'équation modulaire sont représentées par
\[v=u^{n}[\sin\operatorname{coam}2\rho\sin\operatorname{coam}4\rho\ldots\sin\operatorname{coam}(n-1)\rho],\]
en faisant
\[\rho=\frac{mK+m'iK'}{n},\] \NFolio{HM58b}{72}où \(m\) et \(m'\) sont deux nombres entiers qu'on peut multiplier par un même facteur sans changer la valeur de \(v\). Il en résulte que c'est uniquement le rapport \(\frac{m'}{m}\) qui définit chaque racine, et, comme les deux termes sont pris suivant le module \(n\), il reçoit d'une part la valeur \(\infty\) pour \(m\equiv 0\), et de l'autre la série des \(n\) nombres entiers 0, 1, 2, \(\ldots\), \(n-1\). On est donc conduit naturellement, pour représenter les racines de l'équation modulaire, à la notation \(v_k\), \(k\) désignant \(\frac{m'}{m}\) et devant représenter les \(n+1\) valeurs \(\infty\), 0, 1, 2, \(\ldots\), \(n-1\). Cela posé, voici la proposition de Galois:

\emph{Toute fonction rationnelle non symétrique des racines \(v_k\) qui ne change pas en remplaçant les divers indices \(k\) par \(\frac{ak+b}{ck+d}\), \(a\), \(b\), \(c\), \(d\) étant des nombres entiers pris suivant le module \(n\) et le déterminant \(ad-cb\) n'étant pas \(\equiv 0\)}\Fn{M. Serret a fait des substitutions de cette forme l'objet de ses recherches dans plusieurs articles publiés dans les \emph{Comptes rendus}, t. XLVIII, séances des 10, 17, et 24 janvier 1859.}, \emph{sera exprimable en fonction rationnelle de \(u\)}\Fn{Une démonstration de ce théorème important a été donnée par le P. Joubert dans un travail que j'ai déjà cité (\emph{Comptes rendus}, t. XLVI, p. 718).}.

J'ajouterai la remarque que ce théorème subsiste en particularisant la substitution \(\frac{ak+b}{ck+d}\), de manière que \(ad-bc\) soit résidu quadratique de \(n\), pourvu qu'on s'adjoigne le radical
\[\sqrt{(-1)^{\frac{n-1}{2}}n}.\]

Tel est, par exemple, le produit des différences des racines \(\Pi(v_k-v_{k'})\), qui change de signe ou se reproduit exactement, lorsqu'en remplaçant \(k\) par \(\frac{ak+b}{ck+d}\), \(ad-bc\) est non résidu ou résidu quadratique de \(n\), et qui s'exprime, comme on l'a vu au paragraphe \Go{or-9-i601}{XIII}, par une fonction rationnelle de \(u\) à coefficients entiers, mais affectée du facteur
\[\sqrt{(-1)^{\frac{n-1}{2}}n}.\]
En effet, nommant \(F\) et \(F'\) les deux valeurs que peut prendre une \NFolio{HM58b}{73}fonction rationnelle des racines invariable par les substitutions où \(ad-bc\) est résidu, les deux expressions \(F+F'\), \(\frac{F-F'}{\Pi(v_k-v_{k'})}\) resteront invariables pour la totalité des substitutions, et s'exprimeront rationnellement en \(u\), d'après la proposition de Galois; il en résulte que \(F\) et \(F'\) s'exprimeront elles-mêmes sous la forme annoncée.

Ce point essentiel établi, la question de l'abaissement des équations modulaires à un degré moindre d'une unité dépend d'une étude plus approfondie des substitutions \(\frac{ak+b}{ck+d}\), et dont quelques traces seulement subsistent dans ce qui nous a été conservé des travaux de Galois. C'est en suivant la voie qu'elles indiquent que M. Betti a retrouvé l'importante proposition relative aux équations du sixième, du huitième et du douzième degré, et l'extrait suivant d'une Lettre que m'a fait l'honneur de m'adresser ce savant géomètre montrera comment de cette manière se présentent les résultats auxquels de mon côté je parvenais par une méthode toute différente:

\Right{« Pise, 24 mars 1859.}
» Dans un Mémoire \emph{Sopra l'abassamento dell' equazioni modulari}, publié en 1853 dans les \emph{Annali di Tortolini}, j'ai fait l'étude des substitutions
\[\EqKey{or-eq-613-1}\frac{ak+b}{ck+d},\tag{1}\]
pour démontrer la possibilité de l'abaissement des équations modulaires, et j'ai obtenu les résultats que vous me communiquez dans votre Lettre.

» Voici pour le module premier \(n=4p+3\) les expressions que j'ai trouvées alors pour la décomposition en \(n\) groupes du groupe dont toutes les substitutions sont données par la forme \Go{or-eq-613-1}{(1)} où \(ad-bc\) est résidu de \(n\).

» Si \(g\) est une racine primitive de \(n\), jouissant de cette propriété que, \(g-1\) étant résidu de \(n\), les puissances impaires \(<n-2\) de \(g\) vérifient la congruence
\[[g^{2}x^{2}-g(g+1)x+1][g^{2}x^{2}-(g+1)x+1]\equiv 0\Mod{n}\] \NFolio{HM58b}{74}(ce qui n'arrive que pour \(n=7\), 11), on aura, si l'on fait
\[\theta(k)\equiv g^{2\delta}\frac{k-g^{2\alpha+1}}{k-g^{2\alpha}},\quad g^{2\delta+1}\frac{k-g^{2\alpha}}{k-g^{2\alpha+1}},\quad g^{2\delta}k,\quad \frac{g^{2\delta+1}}{k},\]
un groupe \([k, \theta(k)]\) de \(\frac{(n+1)(n-1)}{2}\) substitutions de la forme \Go{or-eq-613-1}{(1)} telles, qu'en faisant sur ce groupe les substitutions \((k, k+i)\) on obtient \(n\) groupes, dont l'ensemble est le groupe proposé.

» Or si \(n=7\) on a deux racines primitives \(g=3\), \(g=5\); \(5-1\) est résidu de 7 et les deux puissances impaires de 5 inférieures à 5, c'est-à-dire 5, \(5^{3}\) vérifient la congruence
\[(2x^{2}+2x\Sic{101}+1)(4x^{2}+x+1)\equiv 0\ \ModB{\mon{7}}.\]

» Donc, lorsque \(n=7\), on a deux systèmes de valeurs pour \(\theta(k)\), à savoir:
\[\theta(k)\equiv a\frac{k-3b}{k-b},\quad -a\frac{k-b}{k-3b},\quad ak,\quad \frac{-a}{k}\]
en prenant \(g=3\), et
\[\vartheta(k)\equiv a\frac{k+2b}{k+b},\quad -a\frac{k+b}{k+2b},\quad ak,\quad \frac{-a}{k},\]
en prenant \(g=5\), \(a\) et \(b\) désignant des résidus de 7.

» Si \(n=11\), on a quatre racines primitives: 2, 6, 7, 8; \(2-1\) est résidu de 11 et les puissances de 2, impaires et inférieures à 9, vérifient la congruence
\[(4x^{2}-6x+1)(4x^{2}-3x+1)\equiv 0\ \ModB{\mon{11}}.\]
De même, \(6-1\) est résidu de 11 et les puissances de 6 impaires et inférieures à 9 vérifient la congruence
\[(3x^{2}+2x+1)(3x^{2}+4x+1)\equiv 0\ \ModB{\mon{11}}.\]

» Or, si l'on prend \(g=2\), \(a\) et \(b\) résidus de 11, on aura
\[\theta(k)\equiv a\frac{k-2b}{k-b},\quad -a\frac{k-b}{k-2b},\quad ak,\quad \frac{-a}{k},\]
et, si l'on prend \(g=6\),
\[\vartheta(k)\equiv a\frac{k-6k}{k-b}\Sic{102},\quad -a\frac{k-b}{k-6b},\quad ak,\quad \frac{-a}{k}.\]

\NFolio{HM58b}{75}» Les racines primitives 7 et 8 ne jouissent pas de la propriété de rendre \(g-1\) résidu de 11, et la congruence lorsqu'on y fait \(g=7\), 8 n'est pas satisfaite par les puissances de 7 et 8 impaires et inférieures à 9.

» Les substitutions \(\theta(k)\), \(\vartheta(k)\) jouissent de la propriété d'être à lettres conjointes, c'est-à-dire qu'en divisant les lettres en systèmes de deux lettres chacune de la manière suivante:
\[v_0v_\infty,\quad v_{g^{2}}v_{g^{3}},\quad v_{g^{4}}v_{g^{5}},\quad \ldots,\quad v_{g^{2\alpha}}v_{g^{2\alpha+1}},\quad \ldots,\]
toute substitution \(\theta(k)\), \(\vartheta(k)\), ou échange entre elles les lettres d'un système, ou change un système dans un autre.

» Dans le cas de \(n=5\) j'avais obtenu des résultats semblables aux précédents et formé un groupe de douze permutations en considérant les trois substitutions
\[\theta(k)\equiv 4k,\quad \frac{1}{k},\quad 3\frac{k+1}{k-1},\]
et celles qu'on en déduit en les composant entre elles\(\ldots\). »

\Head{XV.}
C'est sous un point de vue bien différent que je vais maintenant traiter les mêmes questions. Ainsi, laissant de côté toute considération relative aux décompositions de groupes, je définis, \emph{a priori}, pour \(n=5\), 7, 11, les racines \(z\) des équations réduites du cinquième, du septième et du onzième degré, de cette manière, savoir:
\[\begin{aligned}n&=5,&\quad z_i&=(v_\infty-v_i)(v_{1+i}-v_{4+i})(v_{2+i}-v_{3+i}), \\ n&=7,&\quad z_i&=(v_\infty-v_i)(v_{1+i}-v_{5+i})(v_{2+i}-v_{3+i})(v_{4+i}-v_{6+i}), \\ n&=11,&\quad z_i&=(v_\infty-v_i)(v_{1+i}-v_{2+i})(v_{4+i}-v_{8+i})(v_{3+i}-v_{6+i}) \\ &&&\qquad (v_{9+i}-v_{7+i})(v_{5+i}-v_{10+i}),\end{aligned}\]
les indices \(i\) devant être pris respectivement suivant le module \(n\). De la sorte on obtient trois systèmes de \(n\) fonctions rationnelles des racines \(v\), et je vérifie que les quantités qu'ils comprennent ne font que s'échanger entre elles lorsqu'on fait respectivement ces \NFolio{HM58b}{76}substitutions
\[\begin{aligned}n&=5\quad \binom{v_k}{v_{4k}}, \\ n&=7\quad \binom{v_k}{v_{2k}}, \\ n&=11\quad \binom{v_k}{v_{4k}}.\end{aligned}\]
Il en résulte, par des compositions successives, que ces systèmes demeurent invariables pour les substitutions \(\binom{v_k}{v_{ak}}\), où \(a\) est un résidu quadratique quelconque de \(n\). Maintenant il est visible qu'ils ne changent pas non plus lorsqu'on fait la substitution \(\binom{v_k}{v_{k+1}}\); et si l'on vérifie encore qu'il en est de même à l'égard de celle-ci \(\binom{v_k}{v_{-\frac{1}{k}}}\), on arrivera à cette conclusion qu'ils demeurent invariables pour toutes les substitutions où l'on met, au lieu de \(k\), \(\frac{ak+b}{ck+d}\), \(ad-bc\) étant résidu de \(n\). En effet, cette expression, dans toute sa généralité, s'obtient en composant entre elles celles que nous venons de considérer. Le théorème du paragraphe \Go{or-9-i605}{XIV} suffit donc pour nous assurer que les équations réduites en \(z\) auront pour coefficients des fonctions rationnelles de \(u\), où ne figureront d'irrationnelles, suivant les cas, que les radicaux \(\sqrt{5}\), \(\sqrt{-7}\), \(\sqrt{-11}\).

Si l'on cherche maintenant les substitutions spéciales \(\binom{v_k}{v_{\theta(k)}}\) qui laisseront invariable une seule des racines considérée isolément, \(z_0\) par exemple, on trouvera aisément ces résultats, où \(a\) et \(b\) désignent des résidus quadratiques de \(n\), savoir:
\[\begin{array}{lllll}n=5 & \theta(k)\equiv ak, & \frac{-a}{k}, & a\frac{k+b}{k-b}, & -a\frac{k-b}{k+b}, \\[7pt] n=7 & \theta(k)\equiv ak, & \frac{-a}{k}, & a\frac{k+2b}{k+b}, & -a\frac{k+b}{k+2b}, \\[7pt] n=11 & \theta(k)\equiv ak, & \frac{-a}{k}, & a\frac{k-2b}{k-b}, & -a\frac{k-b}{k-2b}.\end{array}\]
Ce sont les expressions auxquelles M. Betti est arrivé par une autre voie, et qui forment en général \(\frac{n^{2}-1}{2}\) substitutions conjuguées, de sorte que toutes les quantités \(\frac{ak+b}{ck+d}\), où \(ad-bc\) est résidu quadratique \NFolio{HM58b}{77}de \(n\), peuvent être ainsi représentées:
\[\theta(k+i),\]
\(i\) étant un nombre entier pris suivant le module \(n\).

Enfin, si l'on désigne par \(z_{\varphi(i)}\) ce que devient \(z_i\) lorsqu'on effectue sur les racines \(v\) les substitutions que nous avons considérées, on trouvera, pour \(n=5\),
\[\varphi(i)\equiv ai+b\equiv (ai+b)^{3}+c,\]
pour \(n=7\),
\[\varphi(i)\equiv ai+b\equiv -(ai+b)^{5}-2(ai+b)^{2}+c,\]
pour \(n=11\),
\[\varphi(i)\equiv ai+b\equiv (ai+b)^{9}+3(ai+b)^{4}+c,\]
\(b\) et \(c\) étant des nombres entiers quelconques pris suivant le module \(n\), et \(a\) étant résidu quadratique, ce qui représente en général \(\frac{n(n^{2}-1)}{2}\) substitutions distinctes.

Les équations du septième et du onzième degré présentant cette propriété que les fonctions non symétriques de leurs racines invariables par les substitutions ainsi définies ont une valeur rationnelle, constituent un ordre spécial d'irrationalité qui les distingue nettement des équations les plus générales de ces degrés. Ce sont, suivant l'expression de M. Kronecker, des équations douées d'\emph{affections}, et qu'il sera sans doute possible de ramener analytiquement à celles dont la théorie des fonctions analytiques\Sic{103} a donné la première notion. Mais, laissant de côté les belles et difficiles questions auxquelles conduit ce sujet, et que M. Kronecker a le premier abordées, je me bornerai à faire voir que \(\left\{\begin{matrix}z_i \\ z_{\varphi i}\end{matrix}\right\}\) représente bien, en attribuant à la fonction \(\varphi i\) toutes les valeurs, un système de substitutions conjuguées. Posons en effet, pour un instant,
\[\chi(i)\equiv -i^{5}-2i^{2},\]
de sorte qu'on ait, pour \(n=7\),
\[\varphi(i)\equiv ai+b\equiv \chi(ai+b)+c;\] \NFolio{HM58b}{78}on vérifie sans peine que
\[\left.\begin{aligned}a\chi(i)&\equiv \chi(a^{2}i) \\ \chi[\chi(i)]&\equiv i \\ \chi[a\chi(i)+b]&\equiv 2ab^{4}\chi\left(i+\frac{2}{a^{2}b}\right)+\text{const.}\end{aligned}\right\}\mon{7},\]
\(a\) étant supposé résidu de 7. Et faisant de même, pour \(n=11\),
\[\chi(i)\equiv i^{9}+3i^{4},\]
on aura
\[\left.\begin{aligned}a\chi(i)&\equiv \chi(a^{4}i) \\ \chi[\chi(i)]&\equiv i \\ \chi[a\chi(i)+b]&\equiv 9ab^{8}\chi\left(i+\frac{2}{a^{4}b}\right)+\text{const.}\end{aligned}\right\}\mon{11},\]
\(a\) étant résidu de 11.

Ainsi les fonctions \(\chi(ai+b)\), comme les expressions plus simples \(ai+b\), se reproduisent par la composition. De là résulte, pour les nombres premiers \(n=7\), 11, l'existence de fonctions de \(n\) lettres ayant \(\frac{1.2.3\ldots n}{\frac{1}{2}n(n^{2}-1)}\), c'est-à-dire 30 et 60480 valeurs. Toutes deux ont été rencontrées par M. Kronecker, qui a le premier publié (\emph{Comptes rendus des séances de l'Académie de Berlin}, 22 avril 1858) le cas des fonctions de sept lettres, et fait à l'égard de la représentation analytique des substitutions ici employée\Fn{Les expressions dans le cas des substitutions de cinq lettres, savoir: \[z_i,\quad z_{ai+b},\quad z_{(ai+b)^{3}+c},\] ont été données avant moi par M. Betti dans le tome II des \emph{Annales de Tortolini}, p. 17. Pour le cas de sept lettres, voyez les \emph{Annali di Matematica}, année 1859, \(\text{n}^{\text{o}}\) \textbf{1}.} une observation pleine de justesse, montrant de quelle manière deux expressions algébriquement différentes peuvent cependant ne représenter que la même substitution, et par là réduisant à un seul et même type deux systèmes que j'avais d'abord considérés comme distincts. (\emph{Voyez} les \emph{Annali di Matematica}, année 1859, \(\text{n}^{\text{os}}\) \textbf{1} et \textbf{2} et \emph{C. R.}, t. XLVI, p. 879).

\NFolio{HM58b}{79}\Head{XVI.}
Le calcul des équations réduites en \(z\) pour les trois valeurs de \(n\) que nous avons à considérer repose sur deux remarques: que l'on peut y remplacer d'une part \(u\) par \(\varepsilon u\) et \(z\) par \(\varepsilon^{\frac{n(n+1)}{2}}z\), \(\varepsilon\) étant une racine huitième de l'unité; et de l'autre, \(u\) par \(\frac{1}{u}\) et \(z\) par
\[\frac{z}{u^{n+1}}(-1)^{\frac{n^{2}-1}{8}+\frac{n+1}{2}}.\]
La première, jointe à cette observation que le développement des racines en fonctions de \(q\) commence par
\[\left(\sqrt{2}\sqrt[8]{q^{\frac{1}{n}}}\right)^{\frac{n+1}{2}},\]
prouve que les coefficients sont des polynomes en \(u^{8}\) contenant en facteur une certaine puissance de \(u\); ainsi ces équations sont composées de termes de cette forme
\[z^{n-\nu}u^{\alpha_\nu}(a+bu^{8}+cu^{16}+\ldots+hu^{8\rho_\nu}),\]
et l'exposant \(\alpha_\nu\) se détermine en prenant la valeur positive de \(\nu\frac{n(n+1)}{2}\ \ModB{\mon{8}}\), qui est immédiatement supérieure à la quantité \(\nu\frac{n+1}{2n}\). La seconde remarque montre que les polynomes
\[a+bu^{8}+cu^{16}+\ldots\]
sont réciproques, mais à cet égard en distinguant des deux autres le cas de \(n=11\), à cause du facteur \((-1)^{\frac{n^{2}-1}{8}+\frac{n+1}{2}}\), alors égal à \(-1\). De là résulte en effet que les polynomes facteurs des puissances paires de \(z\) ont leurs coefficients équidistants des extrêmes égaux et de signes contraires, tandis que ceux qui affectent les puissances impaires ont, comme pour \(n=5\), 7, leurs coefficients égaux et de même signe. On en tire d'ailleurs, dans tous les cas, la valeur de \(\rho_\nu\) sous cette forme
\[\rho_\nu=\frac{(n+1)\nu-2\alpha_\nu}{8},\] \NFolio{HM58b}{80}et si l'on observe enfin, ce qui est très facile à établir, que la quantité \(1-u^{8}\) entre comme facteur dans le polynome
\[a+bu^{8}+cu^{16}+\ldots+hu^{8\rho_\nu}\]
avec un exposant\Fn{Cet exposant est impair lorsque \(n=11\) dans les coefficients des puissances paires de \(z\); mais, ce cas excepté, il est toujours pair.} dont la limite inférieure est
\[\frac{\nu}{2n}\left[n+\left(\frac{2}{n}\right)\right],\]
on aura réuni tout ce qui est nécessaire pour pouvoir écrire \emph{a priori} et sans calcul les équations réduites sous les formes suivantes, où \(D\) représente toujours le discriminant, savoir:

\(1^{\circ}\) \(n=5\).
\[z^{5}+z\alpha u^{4}(1-u^{8})^{2}-\sqrt{D}=0.\]

Le terme en \(z^{4}\) n'existe pas, parce qu'on obtient pour \(\rho_1\) une valeur négative; les termes en \(z^{3}\) et \(z^{2}\) disparaissent parce que les coefficients doivent respectivement contenir en facteur \(1-u^{8}\), \((1-u^{8})^{2}\), ce qui est en contradiction avec les valeurs \(\rho_2=0\), \(\rho_3=1\).

\(2^{\circ}\) \(n=7\).
\[z^{7}+z^{4}\alpha u^{4}(1-u^{8})^{2}+z^{2}\alpha'u^{4}(1-u^{8})^{4}+z\alpha''u^{8}(1-u^{8})^{4}-\sqrt{D}=0.\]

On a à remarquer cette circonstance importante que le coefficient \(\alpha'\) est nul, et qui tient à ce que dans le développement des racines suivant les puissances de \(\sqrt[7]{q}=\mathfrak{q}\), savoir:
\[z=4\sqrt{-7}\sqrt{\mathfrak{q}}\left(1+\frac{\sqrt{-7}-1}{2}\mathfrak{q}^{2}+\mathfrak{q}^{4}+\ldots\right),\]
la quantité entre parenthèses ne contient pas la première puissance de \(\mathfrak{q}\). De là sans doute résulte qu'on a ainsi le type analytique le plus simple des équations du septième degré résoluble par les fonctions elliptiques.

\(3^{\circ}\) \(n=11\).

En désignant comme précédemment par \(\alpha\), \(\beta\), \(\ldots\), des constantes \NFolio{HM58b}{81}numériques, on a cette équation
\[\begin{aligned}&z^{11}+z^{10}\alpha u^{2}(1-u^{8})+z^{9}\alpha'u^{4}(1-u^{8})^{2}+z^{8}\alpha''u^{6}(1-u^{8})^{3} \\ &\quad +z^{7}u^{8}(1-u^{8})^{2}(\beta+\beta'u^{8}+\beta u^{16})+z^{6}u^{10}(1-u^{8})^{3}(\gamma+\gamma'u^{8}+\gamma u^{16}) \\ &\quad +z^{5}u^{4}(1-u^{8})^{4}(\delta+\delta'u^{8}+\delta''u^{16}+\delta'u^{24}+\delta u^{32}) \\ &\quad +z^{4}u^{6}(1+u^{8}\Sic{104})^{5}(\varepsilon+\varepsilon'u^{8}+\varepsilon''u^{16}+\varepsilon''u^{24}+\varepsilon'u^{32}+\varepsilon u^{40}\Sic{105}) \\ &\quad +z^{3}u^{8}(1-u^{8})^{4}(\eta+\eta'u^{8}+\eta''u^{16}+\eta'''u^{24}+\eta''u^{32}+\eta'u^{40}+\eta u^{48}) \\ &\quad +z^{2}u^{10}(1-u^{8})^{5}(\zeta+\zeta'u^{8}+\zeta''u^{16}+\zeta'''u^{24}+\zeta''u^{32}+\zeta'u^{40}+\zeta u^{48}) \\ &\quad +zu^{4}\Sic{106}(1-u^{8})^{6}(\theta+\theta'u^{8}+\theta''u^{16}+\theta'''u^{24}+\theta''u^{32}+\theta'u^{40}+\theta u^{48}) \\ &\qquad -\sqrt{D}=0.\end{aligned}\]
Ces constantes pourront être déterminées en développant les coefficients suivant les puissances de \(q\), et substituant pour \(z\) le développement correspondant suivant la puissance de \(\sqrt[11]{q}\). Le calcul assez long auquel on est conduit n'est nullement impraticable; je n'ai pas cru cependant devoir m'y arrêter, car le principal intérêt qu'on peut attacher au résultat concerne surtout l'étude des équations du onzième degré résolubles par les fonctions elliptiques. J'indique encore une fois, en terminant ici mes recherches, ces belles questions qui offriront une des plus importantes applications de la théorie fondée par Abel et Jacobi. Mais c'est surtout l'œuvre propre de l'immortel auteur des \emph{Fundamenta} d'avoir reconnu ces rapports si remarquables des nouvelles transcendantes avec l'Algèbre et les propriétés des nombres. Entre tant de beaux résultats dus à son génie, et qui ont ouvert des voies fécondes à la Science de nos jours, je ne puis m'empêcher de rappeler dans les Notices des premiers volumes du \emph{Journal de Crelle} les énoncés relatifs aux propriétés des équations entre le multiplicateur \(M\) et le module \(k\). C'est là en effet que M. Kronecker a trouvé le principe de la méthode si remarquable pour la résolution de l'équation du cinquième degré qui m'a été communiquée dans une Lettre publiée au tome XLVI, page 1150, des \emph{Comptes rendus}, et l'on pourra voir dans un travail très important de M. Brioschi sur ce sujet\Fn{\emph{Sul metodo di Kronecker per la rizoluzione\Sic{107} delle equazioni di quinto grado}, dans les \emph{Actes de l'Institut Lombard}, vol. I.} comment cette méthode résulte des relations singulières qu'a données Jacobi entre les racines de ces équations dans le cas du sixième \NFolio{HM58b}{82}degré. Les travaux de ces deux savants géomètres ont ainsi ouvert une voie plus facile pour arriver à la résolution de l'équation générale du cinquième degré que celle que j'avais suivie en prenant pour point de départ la réduction de Jerrard à la forme
\[x^{5}-x-a=0,\]
et c'est en suivant cette nouvelle direction que j'espère plus tard pouvoir y revenir pour contribuer à en faire l'étude approfondie qu'elle demande.

\selectlanguage{french}\frenchspacing\NoAutoSpacing
\UnitStart{10}{No. 10}{10. Équation modulaire du huitième degré (1859)}
\Source{\emph{Ann.\ Mat.\ Pura Appl.} 2 (1859), p.~59; \emph{\OE uvres}~II, pp.~83--86}
\PaperTitle{\NFolio{HM58b}{83}SUR L'ABAISSEMENT DE L'ÉQUATION MODULAIRE DU HUITIÈME DEGRÉ.}
\Center{Extrait d'une Lettre adressée à M. Brioschi (\emph{Annali di Matematica pura ed applicata}, t. II, 1859, p. 59).}
« \(\ldots\). J'ai entrepris le calcul de la réduction de l'équation modulaire du huitième degré au septième, et voici le résultat définitif auquel je viens d'être amené. Soit fait, en introduisant la variable \(\omega\)\Fn{Voir \emph{C. R.}, t. XLVI, p. 510.}, \(u=\varphi(\omega)\), les huit racines seront
\[\varphi(7\omega)\quad \text{ et }\quad \varphi\left(\frac{\omega+16m}{7}\right),\]
le nombre entier \(m\) étant pris suivant le module 7. Or, en prenant, en premier lieu,
\[\begin{aligned}z&=\left[\varphi(7\omega)-\varphi\left(\frac{\omega}{7}\right)\right]\left[\varphi\left(\frac{\omega+16}{7}\right)-\varphi\left(\frac{\omega+16.3}{7}\right)\right] \\ &\quad \times\left[\varphi\left(\frac{\omega+16.2}{7}\right)-\varphi\left(\frac{\omega+16.6}{7}\right)\right]\left[\varphi\left(\frac{\omega+16.4}{7}\right)-\varphi\left(\frac{\omega+16.5}{7}\right)\right]\end{aligned}\]
et, en second lieu,
\[\begin{aligned}z'&=\left[\varphi(7\omega)-\varphi\left(\frac{\omega}{7}\right)\right]\left[\varphi\left(\frac{\omega+16}{7}\right)-\varphi\left(\frac{\omega+16.5}{7}\right)\right] \\ &\quad \times\left[\varphi\left(\frac{\omega+16.2}{7}\right)-\varphi\left(\frac{\omega+16.3}{7}\right)\right]\left[\varphi\left(\frac{\omega+16.4}{7}\right)-\varphi\left(\frac{\omega+16.6}{7}\right)\right],\end{aligned}\] \NFolio{HM58b}{84}je trouve que \(z\) dépend de cette équation du septième degré, savoir:
\[\begin{aligned}&z^{7}-4^{2}.7^{2}\sqrt{-7}\alpha kk'^{4}.z^{4}-4^{4}.7^{4}(\alpha-3)k^{2}k'^{8}z \\ &\qquad +4^{6}7^{3}\sqrt{-7}kk'^{8}(1-k^{2}+k^{4})=0,\end{aligned}\]
\(\alpha\) étant
\[\frac{1-\sqrt{-7}}{2}.\]
Et \(z'\) dépend de l'équation toute semblable que l'on en déduit en changeant le signe du radical \(\sqrt{-7}\). Le fait analytique essentiel dans cette question n'est pas tant, ce me semble, dans l'absence d'un certain nombre de termes de cette équation; ce qui me frappe le plus, c'est qu'il se présente deux types d'équations du septième degré résolubles par les fonctions elliptiques, et je vais essayer de vous faire voir jusqu'à quel point on doit les considérer comme distincts. Pour cela, je vais définir avec précision quelles sont les fonctions \emph{non symétriques} des racines \(z\) ou des racines \(z'\) qui s'expriment rationnellement par les coefficients, et vous reconnaîtrez que ces fonctions, analogues sans doute, ne contiennent pas les mêmes permutations des racines. A cet effet, et suivant l'usage, je représente par \(z_x\), l'indice \(x\) étant un nombre entier pris suivant le module 7, les diverses racines \(z\); pour abréger, je pose encore
\[\theta(x)\equiv 2x^{2}-x^{5}\ \ModB{\mon{7}}.\]

» Cela posé, les fonctions non symétriques des racines qui s'expriment rationnellement par les coefficients sont celles qui demeurent invariables par les substitutions
\[\EqKey{or-eq-639-A}Z_x,\quad Z_{ax+b},\quad Z_{a\theta(x+b)+c},\tag{A}\]
\(a\) étant un résidu quadratique de 7, \(b\) et \(c\) deux entiers quelconques. Les formules \Go{or-eq-639-A}{(A)} représentent ainsi
\[3.7+3.7^{2}=168\]
substitutions différentes, formant, suivant l'expression de M. Cauchy, un système de substitutions conjuguées. Or, en passant à l'expression en \(z'\), il faut remplacer la fonction \(\theta(x)\) par celle-ci
\[\theta'(x)\equiv -2x^{2}-x^{5}\ \ModB{\mon{7}},\] \NFolio{HM58b}{85}ce qui conduit à un système de 168 substitutions conjuguées, à savoir:
\[Z'_x,\quad Z'_{ax+b},\quad Z'_{a\theta'(x+b)+c},\tag{$A'$}\]
et il s'ensuit qu'il existe non seulement un type, comme l'avait dit M. Kronecker\Fn{\emph{Monatberichte\Sic{108} der Akademie zu Berlin}; April 1858. La fonction de M. Kronecker reste invariable par les substitutions du système (\(A^{i}\Sic{109}\)).}, mais deux types de fonctions de sept lettres possédant trente valeurs distinctes.

» Rien de plus facile d'ailleurs à démontrer que \Go{or-eq-639-A}{(A)} et (A') sont des systèmes de substitutions conjuguées; cela résulte des congruences suivantes, où \(a\) est toujours supposé résidu quadratique de 7, savoir:
\[\begin{aligned}\theta(ax)&\equiv a^{2}\theta(x),&\quad \theta[m+\theta(x)]&\equiv 2m^{4}\theta\left(\frac{2}{m}+x\right)+\text{const.}, \\ \theta'(ax)&\equiv a^{2}\theta'(x),&\quad \theta'[m+\theta'(x)]&\equiv 2m^{4}\theta'\left(\frac{2}{m}+x\right)+\text{const.}\end{aligned}\]

» Dans ces congruences, les fonctions \(\theta(x)\), \(\theta'(x)\) entrent, comme vous le voyez, absolument de la même manière. La théorie de l'équation modulaire du douzième degré conduit à des résultats analogues, que j'espère pouvoir vous communiquer dans une autre occasion.

» En m'occupant de cette recherche, j'ai dû encore employer cette expression analytique des substitutions qui m'a été fort utile, mais dont je ne sais si l'on pourra tirer parti en dehors de ces questions.

» Quoi qu'il en soit, voici quelques remarques à ce sujet. Dans le cas de cinq lettres, les 120 substitutions sont ainsi représentées,
\[Z_x,\quad Z_{ax+b},\quad Z_{(ax+b)^{3}+c},\]
la valeur \(a\equiv 0\) étant exceptée et les indices étant pris suivant le module 5.

» Pour sept lettres les 5040 substitutions seront, d'une manière analogue,
\[Z_x,\quad Z_{ax+b},\quad Z_{a\theta(x+b)+c},\] \NFolio{HM58b}{86}en attribuant à la fonction \(\theta\) ces diverses formes, savoir:
\[\begin{array}{ll}\theta(x)\equiv -x^{5}\pm 2x^{2}, & \\ \theta(x)\equiv 3x\pm x^{4}, & \\ \theta(x)\equiv x^{5}+ax^{3}+3a^{2}x & (a\text{ quelconque}), \\ \theta(x)\equiv x^{5}+ax^{3}\pm x^{2}+3a^{2}x & (a\text{ non résidu de }7).\end{array}\]

» Quant à ce qui se rapporte à un nombre premier de lettres, j'ai bien quelques types généraux de formules de substitutions, mais d'autres questions m'empêchent de suivre ces recherches\(\ldots\).

\Right{» Paris, 17 décembre 1858. »}
\selectlanguage{french}\frenchspacing\NoAutoSpacing
\UnitStart{11}{No. 11}{11. Développement en série (1864)}
\Source{\emph{C.~R.\ Acad.\ Sci.\ Paris} 58 (1864), pp.~93 and 266; \emph{\OE uvres}~II, pp.~293--308}
\PaperTitle{\NFolio{HM64}{293}SUR UN NOUVEAU DÉVELOPPEMENT EN SÉRIE DES FONCTIONS.}
\Center{\emph{Comptes rendus de l'Académie des Sciences}, t. LVIII, 1864 (I), p. 93 et 266.}
Les fonctions uniformes de plusieurs variables à périodes simultanées par lesquelles MM. Weierstrass et Riemann ont résolu le problème de l'inversion des intégrales de différentielles algébriques quelconques sont représentées, comme l'on sait, par le quotient de deux séries telles que
\[\sum e^{-\varphi(x+m, y+n, z+p, \ldots)},\]
où \(\varphi\) désigne une forme quadratique dont la partie réelle est définie et positive, le signe \(\sum\) s'étendant à toutes les valeurs des nombres entiers \(m\), \(n\), \(p\), \(\ldots\) de \(-\infty\) à \(+\infty\). L'élément fondamental de ces nouvelles transcendantes, ainsi donné par l'expression
\[e^{-\varphi(x, y, z, \ldots)},\]
se présente dans toutes leurs relations analytiques, et acquiert par là une importance dont il est impossible de n'être pas frappé. La théorie des fonctions elliptiques, déjà assez avancée pour donner l'idée de ce qu'on doit attendre de ces transcendantes à plusieurs variables, justifie particulièrement, à l'égard de l'expression \(e^{-x^{2}}\), ce caractère d'élément essentiel dans l'expression de leurs propriétés, et qu'on ne peut, en quelque sorte, perdre de vue dans les recherches auxquelles elles conduisent. C'est ce qui m'a amené à \NFolio{HM64}{294}cette remarque, que les exponentielles \(e^{-x^{2}}\) et \(e^{-\varphi(x, y, z, \ldots)}\) donnent naissance, comme le radical
\[(1-2\alpha x+\alpha^{2})^{-\frac{1}{2}},\]
et l'expression
\[\left[1-2\alpha(xy+\cos\theta\sqrt{1-x^{2}}\sqrt{1-y^{2}})+\alpha^{2}\right]^{-\frac{1}{2}},\]
qui joue le principal rôle dans plusieurs des plus importantes questions de la \emph{Mécanique céleste}, à un système de polynomes entiers, pouvant servir au développement des fonctions d'un nombre quelconque de variables. Mais, tandis que les fonctions de Legendre et de Laplace conduisent à des développements où les variables sont renfermées dans les limites \(-1\) et \(+1\), il sera nécessaire ici d'embrasser toute l'étendue des valeurs réelles de \(-\infty\) à \(+\infty\); on verra, du reste, entre les propriétés d'expressions d'origine si différente, l'analogie la plus complète. Je commencerai, afin de la mettre dans tout son jour, par le cas des fonctions d'une seule variable et des polynomes semblables à \(X_n\) qui se tirent de l'exponentielle \(e^{-x^{2}}\).

\Head{I.}
Désignons par \(e^{-x^{2}}U_n\) la dérivée d'ordre \(n\) de \(e^{-x^{2}}\), de sorte qu'on ait successivement
\[\begin{aligned}U_0&=1, \\ U_1&=-2x, \\ U_2&=4x^{2}-2, \\ U_3&=-8x^{3}+12x, \\ U_4&=16x^{4}-48x^{2}+12, \\ \hdotsfor{2},\end{aligned}\]
et, en général,
\[\begin{aligned}(-1)^{n}U_n&=(2x)^{n}-\frac{n(n-1)}{1}(2x)^{n-2}+\frac{n(n-1)(n-2)(n-3)}{1.2}(2x)^{n-4} \\ &\quad -\frac{n(n-1)(n-2)(n-3)(n-4)(n-5)}{1.2.3}(2x)^{n-6}+\ldots,\end{aligned}\] \NFolio{HM64}{295}ou, sous une autre forme,
\[\begin{aligned}\frac{(-1)^{\frac{1}{2}n}U_n}{n(n-1)\ldots\left(\frac{n}{2}+1\right)}&=1-nx^{2}+\frac{n(n-2)}{1.2.3.4}2^{2}x^{4}-\frac{n(n-2)(n-4)}{1.2.3.4.5.6}2^{3}x^{6} \\ &\quad +\frac{n(n-2)(n-4)(n-6)}{1.2.3.4.5.6.7.8}2^{4}x^{8}-\ldots,\end{aligned}\]
quand \(n\) est pair, et
\[\begin{aligned}\frac{(-1)^{\frac{n+1}{2}}U_n}{2n(n-1)\ldots\left(\frac{n+1}{2}\right)}&=x-\frac{n-1}{1.2.3}2x^{3}+\frac{(n-1)(n-3)}{1.2.3.4.5}2^{2}x^{5} \\ &\quad -\frac{(n-1)(n-3)(n-5)}{1.2.3.4.5.6.7}2^{3}x^{7}+\ldots,\end{aligned}\]
quand \(n\) est impair.

Cela posé, on démontrera aisément les propositions suivantes:

\textbf{1.} Trois polynomes consécutifs \(U_{n+1}\), \(U_n\), \(U_{n-1}\) sont liés par la relation
\[U_{n+1}+2xU_n+2nU_{n-1}=0\]
et, par suite, peuvent être considérés comme les réduites successives de la fraction continue
\[-\frac{1}{2x-\frac{2}{2x-\frac{4}{2x-\frac{6}{2x-\ddots}}}}\]
On a de plus
\[\frac{dU_n}{dx}=-2nU_{n-1},\]
et l'on en conclut l'équation du second ordre
\[\frac{d^{2}U_n}{dx^{2}}-2x\frac{dU_n}{dx}+2nU_n=0.\]

\textbf{2.} L'équation \(U_n=0\) a toutes ses racines réelles; ces racines sont en valeur absolue comprises entre les limites \(\frac{1}{\sqrt{n}}\) et \(\sqrt{\frac{n^{2}-n}{2}}\).

\NFolio{HM64}{296}\textbf{3.} L'intégrale \(\int_{-\infty}^{+\infty}e^{-x^{2}}U_ndx\) est nulle, quel que soit \(n\), sauf \(n=0\), et la suivante \(\int_{-\infty}^{+\infty}e^{-x^{2}}U_nU_{n'}dx\) est nulle quand \(n\) est différent de \(n'\). Pour \(n=n'\), on a
\[\int_{-\infty}^{+\infty}e^{-x^{2}}U_n^{2}dx=2.4.6\ldots 2n.\sqrt{\pi}.\]

\textbf{4.} Tout polynome entier \(F(x)\) du degré \(n\) peut être exprimé ainsi
\[F(x)=A_0U_0+A_1U_1+\ldots+A_nU_n,\]
les quantités \(A_0\), \(A_1\), \(\ldots\) étant des constantes. Il suffit, en effet, de remarquer qu'on a pour une puissance quelconque
\[\begin{aligned}(-2x)^{n}&=U_n+\frac{n(n-1)}{1}U_{n-2}+\frac{n(n-1)(n-2)(n-3)}{1.2}U_{n-4} \\ &\quad +\frac{n(n-1)(n-2)(n-3)(n-4)(n-5)}{1.2.3}U_{n-6}+\ldots,\end{aligned}\]
et en général il en est de même de toute fonction \(F(x)\) en prenant
\[A_n=\frac{1}{2.4.6\ldots 2n.\sqrt{\pi}}\int_{-\infty}^{+\infty}e^{-x^{2}}U_nF(x)dx.\]

Un des caractères de ces développements consistera en ce qu'ils gardent la même forme après la différentiation et l'intégration; on a en effet
\[\begin{aligned}F(x)&=\sum A_nU_n, \\ F'(x)&=-2\sum(n+1)A_{n+1}U_n, \\ \int F(x)dx&=-\frac{1}{2}\sum\frac{A_{n-1}}{n}U_n.\end{aligned}\]

\textbf{5.} En particulier, on obtiendra
\[\begin{aligned}\cos 2\omega x&=e^{-\omega^{2}}\left(U_0-\frac{\omega^{2}}{1.2}U_2+\frac{\omega^{4}}{1.2.3.4}U_4-\ldots\right), \\ \sin 2\omega x&=-e^{-\omega^{2}}\left(\frac{\omega}{1}U_1-\frac{\omega^{3}}{1.2.3}U_3+\frac{\omega^{5}}{1.2.3.4.5}U_5-\ldots\right).\end{aligned}\]

\NFolio{HM64}{297}Ces divers résultats se retrouveront d'ailleurs à l'égard des fonctions plus générales qu'on tirerait des dérivées successives de l'expression \(e^{-ax^{2}}\), que j'ai reconnu indispensable d'employer dans certaines circonstances. Sans m'y arrêter en ce moment, j'arrive aux polynomes analogues à \(U_n\), et qui renferment un nombre quelconque de variables\Fn{En posant \(x=2\cos\varphi\), les quantités \(V_n=2\cos n\varphi\), \(U_n=\frac{\sin\left(n+\frac{1}{2}\right)\varphi}{\sin\frac{1}{2}\varphi}\) seront aussi des polynomes du degré \(n\) en \(x\), tels que les intégrales \[\int_{-2}^{+2}V_nV_{n'}\frac{dx}{\sqrt{4-x^{2}}}\quad \text{ et }\quad \int_{-2}^{+2}U_nU_{n'}\sqrt{\frac{2-x}{2+x}}dx\] seront nulles ou égales à \(2\pi\) suivant que \(n\) est différent de \(n'\) ou lui est égal. Ces polynomes satisfont aux équations différentielles \[\begin{aligned}&(x^{2}-4)\frac{d^{2}V_n}{dx^{2}}+x\frac{dV_n}{dx}-n^{2}V_n=0, \\ &(x^{2}-4)\frac{d^{2}U_n}{dx^{2}}+2(x+1)\frac{dU_n}{dx}-n(n+1)U_n=0,\end{aligned}\] dont la première est donnée dans l'\emph{Algèbre supérieure} de M. Serret. On peut également les considérer comme les dénominateurs des réduites successives des fractions continues suivantes: \[\frac{2}{\sqrt{x^{2}-4}}=\frac{2}{x-\frac{2}{x-\frac{1}{x-\frac{1}{x-\ddots}}}}\] et \[\sqrt{\frac{x-2}{x+2}}=1-\frac{2}{x+1-\frac{1}{x-\frac{1}{x-\ddots}}}\] \NPar Je n'ai pas besoin enfin de rappeler les polynomes \(P_l^{(n)}\) de M. Lamé dont les propriétés ont été exposées avec tant de simplicité et d'élégance, par l'illustre géomètre, dans son Ouvrage sur les fonctions inverses des transcendantes et les surfaces isothermes.}.

\NFolio{HM64}{298}\Head{II.}
Soit \(\varphi(x,\penalty300  y,\penalty300  z,\penalty300  \ldots)\) une forme quadratique à \(\mu\) variables \(x\), \(y\), \(z\), \(\ldots\) et dont la partie réelle soit définie et positive: désignons par \(\psi(x,\penalty300  y,\penalty300  z,\penalty300  \ldots)\) le contrevariant quadratique ou forme adjointe de Gauss, et par \(\delta\) l'invariant. Nous considérerons deux systèmes de polynomes rationnels et entiers en \(x\), \(y\), \(z\) \(\ldots\) qui seront définis de la manière suivante.

Développons en premier lieu, suivant les puissances des accroissements \(h\), \(h_1\), \(h_2\), \(\ldots\), l'exponentielle
\[e^{-\varphi(x+h, y+h_1, z+h_2, \ldots)},\]
et en remplaçant, pour abréger, le produit \(1.2.3\ldots n\) par \((n)\), posons l'égalité
\[e^{-\varphi(x+h, y+h_1, z+h_2, \ldots)}=e^{-\varphi(x, y, z, \ldots)}\sum\frac{h^{n}h_1^{n'}h_2^{n''}\ldots}{(n)(n')(n'')\ldots}U_{n, n', n'', \ldots};\]
les quantités \(U_{n, n', n''', \ldots}\Sic{110}\) rationnelles et entières en \(x\), \(y\), \(z\), \(\ldots\) et d'un degré égal à \(n+n'+n''+\ldots\), formeront le premier système.

Le second s'en déduira par une substitution linéaire effectuée sur les accroissements \(h\), \(h_1\), \(h_2\), \(\ldots\); en introduisant le polynome \(\psi(k,\penalty300  k_1,\penalty300  k_2,\penalty300  \ldots)\), nous ferons
\[h=\frac{d\psi}{dk},\quad h_1=\frac{d\psi}{dk_1},\quad h_2=\frac{d\psi}{dk_2},\quad \ldots,\]
et ils seront définis par le développement suivant les puissances de \(k\), \(k_1\), \(k_2\), \(\ldots\) de l'expression
\[e^{-\varphi\left(x+\frac{d\psi}{dk}, y+\frac{d\psi}{dk_1}, z+\frac{d\psi}{dk_2}, \ldots\right)}.\]
Nous les désignerons par \(V_{n, n', n'', \ldots}\), en posant, comme tout à l'heure,
\[e^{-\varphi\left(x+\frac{d\psi}{dk}, y+\frac{d\psi}{dk_1}, z+\frac{d\psi}{dk_2}, \ldots\right)}=e^{-\varphi(x, y, z, \ldots)}\sum\frac{k^{n}k_1^{n'}k_2^{n''}\ldots}{(n)(n')(n'')\ldots}V_{n, n', n'', \ldots}.\]

Voici maintenant comment s'obtient leur propriété caractéristique. \NFolio{HM64}{299}Soit, pour un instant,
\[\begin{aligned}\Phi(x, y, z, \ldots)&=\varphi(x+h, y+h_1, z+h_2, \ldots) \\ &\quad +\varphi\left(x+\frac{d\psi}{dk}, y+\frac{d\psi}{dk_1}, z+\frac{d\psi}{dk_2}, \ldots\right)-\varphi(x, y, z, \ldots),\end{aligned}\]
on aura, d'après les équations mêmes de définition,
\[\begin{aligned}e^{-\Phi(x, y, z, \ldots)}&=e^{-\varphi(x, y, z, \ldots)}\sum\frac{h^{n}h_1^{n'}h_2^{n''}\ldots}{(n)(n')(n'')\ldots}U_{n, n', n'', \ldots} \\ &\quad \times\sum\frac{k^{n}k_1^{n'}k_2^{n''}\ldots}{(n)(n')(n'')\ldots}V_{n, n', n'', \ldots}.\end{aligned}\]

Multiplions par \(dxdydz\ldots\) les deux membres, et intégrons \(\mu\) fois entre les limites \(-\infty\) et \(+\infty\); l'expression
\[\int_{-\infty}^{+\infty}\int_{-\infty}^{+\infty}\ldots e^{-\Phi(x, y, z, \ldots)}dxdydz\ldots\]
nous conduira au résultat par une transformation bien simple.

Posons, en effet,
\[\begin{aligned}x&=\xi-h-\frac{d\psi}{dk}, \\ y&=\eta-h_1-\frac{d\psi}{dk_1}, \\ z&=\zeta-h_2-\frac{d\psi}{dk_2}, \\ \hdotsfor{2},\end{aligned}\]
les limites des variables \(\xi\), \(\eta\), \(\zeta\), \(\ldots\) seront toujours \(-\infty\) et \(+\infty\), et l'on vérifiera sans peine que
\[\Phi(x, y, z\Sic{111})=\varphi(\xi, \eta, \zeta, \ldots)-\left(\frac{d\varphi}{dh}\frac{d\psi}{dk}+\frac{d\varphi}{dh_1}\frac{d\psi}{dk_1}+\frac{d\varphi}{dh_2}\frac{d\psi}{dk_2}+\ldots\right).\]
L'intégrale cherchée est ainsi ramenée à celle-ci:
\[\int_{-\infty}^{+\infty}\int_{-\infty}^{+\infty}\ldots e^{-\varphi(\xi, \eta, \zeta, \ldots)}d\xi d\eta d\zeta\ldots=\sqrt{\frac{\pi^{\mu}}{\delta}}.\]
Mais de plus, et d'après la nature du polynome adjoint
\[\psi(k, k_1, k_2, \ldots),\]
on a l'identité
\[\frac{d\varphi}{dh}\frac{d\psi}{dk}+\frac{d\varphi}{dh_1}\frac{d\psi}{dk_1}+\frac{d\varphi}{dh_2}\frac{d\psi}{dk_2}+\ldots=4\delta(hk+h_1k_1+h_2k_2+\ldots),\] \NFolio{HM64}{300}de sorte que nous parvenons à la relation fondamentale
\[\begin{aligned}&\sqrt{\frac{\pi^{\mu}}{\delta}}e^{4\delta(hk+h_1k_1+h_2k_2+\ldots)}=\int_{-\infty}^{+\infty}\int_{-\infty}^{+\infty}\ldots dxdydz\ldots e^{-\varphi(x, y, z, \ldots)} \\ &\quad \times\sum\frac{h^{n}h_1^{n'}h_2^{n''}\ldots}{(n)(n')(n'')\ldots}U_{n, n', n'', \ldots}\times\sum\frac{k^{n}k_1^{n'}k_2^{n''}\ldots}{(n)(n')(n'')\ldots}V_{n, n', n'', \ldots}.\end{aligned}\]
Il en résulte immédiatement cette conséquence que l'intégrale
\[\int_{-\infty}^{+\infty}\int_{-\infty}^{+\infty}\ldots e^{-\varphi(x, y, z, \ldots)}U_{n, n', n'', \ldots}V_{m, m', m'', \ldots}dxdydz\ldots\]
s'évanouit, si aucune des différences \(n-m\), \(n'-m'\), \(n''-m''\), \(\ldots\) n'est nulle, tandis qu'en supposant \(n=m\), \(n'=m'\), \(n''=m''\), \(\ldots\), on a
\[\begin{aligned}&\int_{-\infty}^{+\infty}\int_{-\infty}^{+\infty}\ldots e^{-\varphi(x, y, z, \ldots)}U_{n, n', n'', \ldots}V_{n, n', n'', \ldots}dxdydz\ldots \\ &\quad =\sqrt{\frac{\pi^{\mu}}{\delta}}(n)(n')(n'')\ldots(4\delta)^{n+n'+n''+\ldots}.\end{aligned}\]
Cette proposition peut servir de base, comme on voit, à l'étude du développement d'une fonction \(F(x,\penalty300  y,\penalty300  z,\penalty300  \ldots)\) sous cette double forme
\[F(x, y, z, \ldots)=\sum A_{n, n', n'', \ldots}U_{n, n', n'', \ldots}=\sum B_{n, n', n'', \ldots}V_{n, n', n'', \ldots};\]
les coefficients étant ainsi déterminés:
\[\begin{aligned}A_{n, n', n'', \ldots}&=\frac{1}{(n)(n')(n'')\ldots}\Sic{112}\sqrt{\frac{\delta}{\pi^{\mu}}}\int_{-\infty}^{+\infty}\int_{-\infty}^{+\infty}\ldots e^{-\varphi(x, y, z, \ldots)} \\ &\quad \times V_{n, n', n'', \ldots}F(x, y, z, \ldots)dxdydz\ldots, \\ B_{n, n', n'', \ldots}&=\frac{1}{(n)(n')(n'')\ldots}\Sic{113}\sqrt{\frac{\delta}{\pi^{\mu}}}\int_{-\infty}^{+\infty}\int_{-\infty}^{+\infty}\ldots e^{-\varphi(x, y, z, \ldots)} \\ &\quad \times U_{n, n', n'', \ldots}F(x, y, z, \ldots)dxdydz\ldots.\end{aligned}\]
Mais la recherche des propriétés des polynomes \(U\) et \(V\) doit naturellement précéder cette question; dans une autre occasion, j'essayerai d'y revenir.

\NFolio{HM64}{301}\Head{III.}
Je vais donner quelques nouvelles remarques sur les polynomes tirés des exponentielles \(e^{-ax^{2}}\), \(e^{-\varphi(x, y, z, \ldots)}\) et qui peuvent être employés, comme je l'ai fait précédemment (\emph{Comptes rendus}, t. LVIII, séance du 11 janvier), au développement en série des fonctions d'une ou de plusieurs variables. J'indiquerai, en premier lieu, une modification légère à apporter à leur définition, et dont l'effet, comme on le reconnaîtra, est de simplifier leurs expressions algébriques. Ainsi les équations
\[e^{-\varphi(x+h, y+h_1, z+h_2, \ldots)}=e^{-\varphi(x, y, z, \ldots)}\sum\frac{h^{n}h_1^{n'}h_2^{n''}\ldots}{(n)(n')(n'')\ldots}U_{n, n', n'', \ldots}\]
et
\[e^{-\varphi\left(x+\frac{d\psi}{dk}, y+\frac{d\psi}{dk_1}, z+\frac{d\psi}{dk_2}, \ldots\right)}=e^{-\varphi(x, y, z, \ldots)}\sum\frac{k^{n}k_1^{n'}k_2^{n''}\ldots}{(n)(n')(n'')\ldots}V_{n, n', n'', \ldots},\]
que j'avais d'abord données, seront remplacées par celles-ci:
\[\begin{aligned}&e^{-\frac{1}{2}\varphi(x-h, y-h_1, z-h_2, \ldots)}=e^{-\frac{1}{2}\varphi(x, y, z, \ldots)}\sum\frac{h^{n}h_1^{n'}h_2^{n''}\ldots}{(n)(n')(n'')\ldots}U_{n, n', n'', \ldots}, \\ &\quad e^{-\frac{1}{2}\varphi\left(x-\frac{1}{2\delta}\frac{d\psi}{dk}, y-\frac{1}{2\delta}\frac{d\psi}{dk_1}, z-\frac{1}{2\delta}\frac{d\psi}{dk_2}, \ldots\right)} \\ &\qquad =e^{-\frac{1}{2}\varphi(x, y, z, \ldots)}\sum\frac{k^{n}k_1^{n'}k_2^{n''}\ldots}{(n)(n')(n'')\ldots}V_{n, n', n'', \ldots}.\end{aligned}\]

En particulier, pour le cas d'une seule variable, je poserai
\[e^{-\frac{a}{2}(x-h)^{2}}=e^{-\frac{x^{2}a}{2}}\left(U_0+\frac{h}{1}U_1+\frac{h^{2}}{1.2}U_2+\ldots\right),\]
et l'on aura de la sorte
\[\begin{aligned}U_n&=a^{n}x^{n}-\frac{n(n-1)}{2}a^{n-1}x^{n-2}+\frac{n(n-1)(n-2)(n-3)}{2.4}a^{n-2}x^{n-4} \\ &\quad -\frac{n(n-1)(n-2)(n-3)(n-4)(n-5)}{2.4.6}a^{n-3}x^{n-6}+\ldots,\end{aligned}\]
ce qui montre déjà la simplification dont je parle. Ordonnant par \NFolio{HM64}{302}rapport aux puissances ascendantes, on obtiendra pour \(n\) pair
\[\begin{aligned}&\frac{(-1)^{\frac{n}{2}}U_n}{1.3.5\ldots n-1.a^{\frac{n}{2}}} \\ &\quad =1-\frac{nax^{2}}{1.2}+\frac{n(n-2)a^{2}x^{4}}{1.2.3.4}-\frac{n(n-2)(n-4)a^{3}x^{6}}{1.2.3.4.5.6}+\ldots,\end{aligned}\]
et pour \(n\) impair
\[\begin{aligned}&\frac{(-1)^{\frac{n+1}{2}}U_n}{1.3.5\ldots n.a^{\frac{n+1}{2}}}\Sic{114} \\ &\quad =x-\frac{(n-1)ax^{3}}{1.2.3}+\frac{(n-1)(n-3)a^{2}x^{5}}{1.2.3.4.5}-\frac{(n-1)(n-3)(n-5)a^{3}x^{7}}{1.2.3.4.5.6.7}+\ldots.\end{aligned}\]

A ces formules j'ajouterai encore les relations
\[\begin{gathered}U_{n+1}-axU_n+anU_{n-1}=0, \\ \frac{d^{2}U_n}{dx^{2}}-ax\frac{dU_n}{dx}+anU_n=0, \\ \int_{-\infty}^{+\infty}e^{-\frac{ax^{2}}{2}}U_nU_{n'}dx=0\quad (n\neq n'), \\ \int_{-\infty}^{+\infty}e^{-\frac{ax^{2}}{2}}U_n^{2}dx=1.2.3\ldots n.a^{n}\sqrt{\frac{2\pi}{a}}.\end{gathered}\]

Maintenant j'arrive aux polynomes à plusieurs variables.

\Head{IV.}
Soit, en considérant pour plus de simplicité le cas de deux variables seulement,
\[\varphi(x, y)=ax^{2}+2bxy+cy^{2};\]
nos polynomes seront définis par l'équation
\[e^{-\frac{1}{2}\varphi(x-h, y-h_1)}=e^{-\frac{1}{2}\varphi(x, y)}\sum\frac{h^{m}h_1^{n}}{(m)(n)}U_{m, n}\]
ou bien
\[e^{h(ax+by)+h_1(bx+cy)}=e^{\frac{1}{2}\varphi(h, h_1)}\sum\frac{h^{m}h_1^{n}}{(m)(n)}U_{m, n}.\]

\NFolio{HM64}{303}On trouvera ainsi, en faisant, pour abréger,
\[ax+by=\xi,\quad bx+cy=\eta,\]
les valeurs
\[\begin{aligned} U_{0,0}&=1, & U_{3,0}&=\xi^{3}-3a\xi, \\ U_{1,0}&=\xi, & U_{2,1}&=\xi^{2}\eta-2b\xi-a\eta, \\ U_{0,1}&=\eta, & U_{1,2}&=\xi\eta^{2}-2b\eta-c\xi, \\ U_{2,0}&=\xi^{2}-a, & U_{0,3}&=\eta^{3}-3c\eta, \\ U_{1,1}&=\xi\eta-b, & U_{4,0}&=\xi^{4}-6a\xi^{2}+3a^{2}, \\ U_{0,2}&=\eta^{2}-c, & &\ldots \end{aligned}\]
Généralement, soit
\[F_{n}(x,a)=x^{n}-\frac{n(n-1)}{2}ax^{n-2}+\frac{n(n-1)(n-2)(n-3)}{2.4}a^{2}x^{n-4}-\ldots,\]
c'est-à-dire l'expression même de \(U_{n}\), quand on y aura mis \(\frac{x}{a}\) au lieu de \(x\); on aura
\[\begin{aligned} U_{m,n}={}&F_{m}(\xi,a)F_{n}(\eta,c)-mnbF_{m-1}(\xi,a)F_{n-1}(\eta,c) \\ &+\frac{mn(m-1)(n-1)}{1.2}b^{2}F_{m-2}(\xi,a)F_{n-2}(\eta,c) \\ &-\frac{mn(m-1)(n-1)(m-2)(n-2)}{1.2.3}b^{3}F_{m-3}(\xi,a)F_{n-3}(\eta,c) \\ &+\ldots \end{aligned}\]
A l'égard des polynomes \(V_{m,n}\), l'équation de définition donnera
\[e^{kx+k_{1}y}=e^{\frac{\psi(k,k_{1})}{2\delta}}\sum\frac{k^{m}k_{1}^{n}}{(m)(n)}V_{m,n},\]
d'où l'on voit que leur expression coïncidera avec la précédente en mettant \(x\) et \(y\) au lieu de \(\xi\) et \(\eta\), et en remplaçant \(a\), \(b\), \(c\) par les coefficients de la forme adjointe \(\frac{c}{\delta}\), \(\frac{-b}{\delta}\), \(\frac{a}{\delta}\) divisés par le déterminant \(\delta=ac-b^{2}\). Cela posé, on obtiendra aisément les relations
\[\begin{aligned} U_{m+1,n}-\xi U_{m,n}+amU_{m-1,n}+bnU_{m,n-1}&=0, \\ U_{m,n+1}-\eta U_{m,n}+bmU_{m-1,n}+cnU_{m,n-1}&=0, \end{aligned}\]
et celles-ci
\[\frac{dU_{m,n}}{d\xi}=mU_{m-1,n},\quad \frac{dU_{m,n}}{d\eta}=nU_{m,n-1},\] \NFolio{HM64}{304}d'où se tirent les deux équations linéaires du second ordre aux différences partielles
\[\begin{aligned} a\frac{d^{2}U_{m,n}}{d\xi^{2}}+b\frac{d^{2}U_{m,n}}{d\xi\,d\eta}-\xi\frac{dU_{m,n}}{d\xi}+mU_{m,n}&=0, \\ c\frac{d^{2}U_{m,n}}{d\eta^{2}}+b\frac{d^{2}U_{m,n}}{d\xi\,d\eta}-\eta\frac{dU_{m,n}}{d\eta}+nU_{m,n}&=0. \end{aligned}\]
Je joindrai aussi à la relation fondamentale
\[\int_{-\infty}^{+\infty}\int_{-\infty}^{+\infty}e^{-\frac{1}{2}\varphi(x,y)}U_{m,n}V_{p,q}dxdy=0,\]
les suivantes
\[\int_{-\infty}^{+\infty}e^{-\frac{1}{2}\varphi(x,y)}U_{m,n}V_{p,q}dx=0,\]
sous la condition \(m>p\), et
\[\int_{-\infty}^{+\infty}e^{-\frac{1}{2}\varphi(x,y)}U_{m,n}V_{p,q}dy=0,\]
en supposant \(n>q\). On en déduit aisément
\[\int_{-\infty}^{+\infty}e^{-\frac{1}{2}\varphi(x,y)}U_{m,n}\theta(x)dx=0,\quad \int_{-\infty}^{+\infty}e^{-\frac{1}{2}\varphi(x,y)}U_{m,n}\vartheta(y)dy=0,\]
\(\theta(x)\) et \(\vartheta(y)\) étant les polynomes entiers en \(x\) et \(y\) des degrés \(m-1\) et \(n-1\), à coefficients arbitraires. Voici la conséquence qu'on en déduit.

\Head{V.}
Je dis que l'équation \(U_{m,n}=0\), considérée par rapport à \(x\), admet au moins \(m\) racines réelles, quel que soit \(y\), et envisagée par rapport à \(y\), \(n\) racines réelles quel que soit \(x\). Employant en effet la belle méthode donnée par Legendre dans les \emph{Exercices de Calcul intégral} pour les fonctions \(X_{n}\), je supposerai \(i\) racines réelles,
\[x=x_{1}, x_{2}, \ldots, x_{i},\] \NFolio{HM64}{305}\(i\) étant moindre que \(m\); et en faisant pour un instant
\[\begin{aligned} f(x)&=(x-x_{1})(x-x_{2})\ldots(x-x_{i}), \\ U_{m,n}&=f(x)F(x), \end{aligned}\]
je prendrai \(\theta(x)=f(x)\), ce qui donne l'égalité
\[\int_{-\infty}^{+\infty}e^{-\frac{1}{2}\varphi(x,y)}f^{2}(x)F(x)dx=0.\]
On en conclut que le polynome \(F(x)\) change de signe au moins une fois entre \(-\infty\) et \(+\infty\), sans quoi l'intégrale ayant tous ses éléments positifs ne pourrait s'évanouir, de sorte qu'on peut ajouter une nouvelle racine réelle aux précédentes, et poursuivre ainsi jusqu'à ce qu'on soit amené à la limite du degré de \(\theta(x)\). Cela donne par conséquent \(m\) racines réelles pour \(x\), et en opérant sur \(y\) on trouverait de même le résultat annoncé. Mais on peut aller plus loin et établir que l'équation \(U_{m,n}=0\), considérée par rapport à \(x\) ou \(y\), a toujours toutes ses racines réelles.

Remontant à cet effet à la définition même de nos fonctions, savoir
\[e^{-\frac{1}{2}\varphi(x,y)}U_{m,n}=(-1)^{m+n}\frac{d^{m+n}e^{-\frac{1}{2}\varphi(x,y)}}{dx^{m}dy^{n}},\]
je remarque qu'on a pour \(m=0\)
\[e^{-\frac{1}{2}\varphi(x,y)}U_{0,n}=(-1)^{n}\frac{d^{n}e^{-\frac{1}{2}\varphi(x,y)}}{dy^{n}},\]
de sorte qu'on peut écrire
\[e^{-\frac{1}{2}\varphi(x,y)}U_{m,n}=(-1)^{m}\frac{d^{m}e^{-\frac{1}{2}\varphi(x,y)}U_{0,n}}{dx^{m}}.\]
Or on a, d'après l'expression générale précédemment donnée,
\[U_{0,n}=F_{n}(\eta,c),\]
et, en vertu de la liaison remarquée entre \(F_{n}\) et les fonctions \(U_{n}\) à une seule variable, nous sommes déjà assurés que l'équation \(U_{0,n}=0\) admet \(n\) racines réelles par rapport à \(\eta=bx+cy\), et par conséquent par rapport à \(x\) quel que soit \(y\). Le facteur exponentiel étant toujours positif, on en conclut que la dérivée \NFolio{HM64}{306}\(\frac{de^{-\frac{1}{2}\varphi(x,y)}U_{0,n}}{dx}\) a \(n-1\) racines dans l'intervalle des précédentes. Mais, en raison de ce même facteur exponentiel, l'expression \(e^{-\frac{1}{2}\varphi(x,y)}U_{0,n}\) s'annule pour \(x=-\infty\) et \(x=+\infty\), d'où résulte nécessairement, dans la dérivée, deux nouvelles racines, l'une entre \(-\infty\) et la plus petite racine de l'équation \(U_{0,n}=0\), l'autre entre la plus grande et \(+\infty\). Il est prouvé par là que la nouvelle équation \(U_{1,n}=0\) admet \(n+1\) racines; et, en continuant de proche en proche le même raisonnement, on établira l'existence de \(m+n\) racines réelles pour l'équation \(U_{m,n}=0\), dont le degré est \(m+n\) par rapport à \(x\). La même chose aura lieu évidemment à l'égard de \(y\), et notre proposition se trouve ainsi démontrée.

\Head{VI.}
Je terminerai par une remarque sur la valeur limite, lorsqu'on suppose \(n\) très grand, des termes du développement d'une fonction \(F(x)\) par la formule
\[F(x)=\sum A_{n}U_{n},\]
où le coefficient \(A_{n}\) est, comme on l'a dit précédemment, déterminé par la relation
\[A_{n}=\frac{1}{1.2\ldots n.a^{n}}\sqrt{\frac{a}{2\pi}}\int_{-\infty}^{+\infty}e^{-\frac{ax^{2}}{2}}U_{n}F(x)dx,\]
et qui pourra servir à la recherche des conditions de convergence de ce développement. Suivant à cet effet la méthode donnée par Laplace dans la \emph{Connaissance des Temps}, année 1827, et appliquée par ce grand géomètre aux fonctions \(X_{n}\) de Legendre, je représenterai l'intégrale de l'équation
\[\frac{d^{2}U_{n}}{dx^{2}}-ax\frac{dU_{n}}{dx}+anU_{n}=0\]
par
\[U_{n}=p\sin\left(x\sqrt{an}\right)+q\cos\left(x\sqrt{an}\right).\]
En substituant et égalant séparément à zéro les coefficients de \NFolio{HM64}{307}\(\sin\left(x\sqrt{an}\right)\) et \(\cos\left(x\sqrt{an}\right)\), on aura
\[\begin{aligned} axp-2\frac{dp}{dx}&=\frac{1}{\sqrt{an}}\left(\frac{d^{2}q}{dx^{2}}-ax\frac{dq}{dx}\right), \\ 2\frac{dq}{dx}-axq&=\frac{1}{\sqrt{an}}\left(\frac{d^{2}p}{dx^{2}}-ax\frac{dp}{dx}\right), \end{aligned}\]
et par suite, en négligeant les termes divisés par \(\sqrt{n}\),
\[axp-2\frac{dp}{dx}=0,\quad axq-2\frac{dq}{dx}=0,\]
d'où
\[p=\alpha e^{\frac{ax^{2}}{4}},\quad q=\beta e^{\frac{ax^{2}}{4}}.\]
Les constantes \(\alpha\) et \(\beta\) se déterminent d'après la condition que \(U_{n}\) soit une fonction paire ou impaire de \(x\), suivant que \(n\) est lui-même pair ou impair, et en comparant au premier terme des développements
\[\begin{aligned} (-1)^{\frac{n}{2}}U_{n}&=1.3.5\ldots n-1.a^{\frac{n}{2}}\left(1-\frac{nax^{2}}{2}+\ldots\right), \\ (-1)^{\frac{n+1}{2}}\Sic{115}U_{n}&=1.3.5\ldots n.a^{\frac{n+1}{2}}\left[x-\frac{(n-1)ax^{3}}{1.2.3}+\ldots\right]. \end{aligned}\]
On obtient ainsi pour \(n\) pair l'expression limite
\[A_{n}U_{n}=\sqrt{\frac{a}{n}}\cdot e^{\frac{ax^{2}}{4}}\cos\left(x\sqrt{an}\right)\times\frac{1}{\pi}\int_{-\infty}^{+\infty}e^{-\frac{ax^{2}}{4}}F(x)\cos\left(x\sqrt{an}\right)dx,\]
et pour \(n\) impair
\[A_{n}U_{n}=\sqrt{\frac{a}{n}}\cdot e^{\frac{ax^{2}}{4}}\sin\left(x\sqrt{an}\right)\times\frac{1}{\pi}\int_{-\infty}^{+\infty}e^{-\frac{ax^{2}}{4}}F(x)\sin\left(x\sqrt{an}\right)dx.\]

En mettant dans les intégrales \(\frac{x}{\sqrt{an}}\) au lieu de \(x\), on peut dire encore que les termes du développement \(\sum A_{n}U_{n}\) tendent de plus en plus à se confondre avec ceux de la série
\[e^{\frac{ax^{2}}{4}}\sum\frac{1}{n}\left[a_{n}\cos\left(x\sqrt{an}\right)+b_{n}\sin\left(x\sqrt{an}\right)\right],\] \NFolio{HM64}{308}où l'on suppose
\[\begin{aligned} a_{n}&=\frac{1}{\pi}\int_{-\infty}^{+\infty}e^{-\frac{x^{2}}{4n}}F\left(\frac{x}{\sqrt{an}}\right)\cos x\,dx, \\ b_{n}&=\frac{1}{\pi}\int_{-\infty}^{+\infty}e^{-\frac{x^{2}}{4n}}F\left(\frac{x}{\sqrt{an}}\right)\sin x\,dx. \end{aligned}\]
Ces expressions en série au moyen du polynome \(U_{n}\), d'après une observation importante faite par M. Bienaymé à l'occasion d'un Mémoire de M. Tchébichef [\emph{Sur les fractions continues} (\emph{Journal de M. Liouville}, année 1858)], appartiennent à cette catégorie très étendue de développements qui donnent des formules d'interpolation par la méthode des moindres carrés. Je remarquerai enfin que la quantité \(U_{n}\) s'offre dans la théorie de la chaleur et a été déjà considérée par M. Sturm dans son beau \emph{Mémoire sur une classe d'équations aux différences partielles} \Fn{Voir \emph{Journal de Liouville}, t. I, p. 373.}. Si l'on désigne par \(u\) la température d'une barre non homogène, de petite épaisseur, placée dans un milieu d'une température constante, on a, comme on sait, l'équation
\[g\frac{du}{dt}=\frac{d\left(k\frac{du}{dx}\right)}{dx}-lu.\]
Considérant le cas où, pour \(x=\xi\), \(t=\tau\), la fonction \(u\) s'annule avec ses \(n-1\Sic{116}\) premières dérivées par rapport à \(x\), M. Sturm donne l'expression suivante
\[u(\xi+x,\tau-t)=A\left(\frac{kt}{g}\right)^{n}(P+\varepsilon),\]
où le polynome \(P\), en faisant
\[x=z\sqrt{\frac{kt}{g}},\]
a pour valeur
\[P=\frac{z^{2n}}{(2n)}-\frac{z^{2n-2}}{(2n-2)}+\frac{z^{2n-4}}{1.2(2n-4)}-\frac{z^{2n-6}}{1.2.3(2n-6)}+\ldots.\]
Or, on a ainsi précisément la fonction \(\frac{1}{2^{2n}(2n)}\Sic{117}U_{2n}\), en supposant la constante \(a\) égale à \(\frac{1}{2}\).

\selectlanguage{french}\frenchspacing\NoAutoSpacing
\UnitStart{12}{No. 12}{12. Fonctions de plusieurs variables (1865)}
\Source{\emph{C.~R.\ Acad.\ Sci.\ Paris} 60 (1865), pp.~370, 432, 461 and 512; \emph{\OE uvres}~II, pp.~319--346}
\PaperTitle{\NFolio{HM65}{319}SUR QUELQUES DÉVELOPPEMENTS EN SÉRIE DE FONCTIONS DE PLUSIEURS VARIABLES.}
\Center{\emph{Comptes rendus de l'Académie des Sciences}, t. LX, 1865 (I), p. 370, 432, 461 et 512.}
Les recherches que j'ai eu l'honneur de communiquer à l'Académie sur les dérivées des divers ordres de l'expression
\[e^{-\varphi(x,y,z,\ldots)}\]
où \(\varphi(x,\penalty300 y,\penalty300 z,\penalty300 \ldots)\) représente une forme quadratique définie et positive, et dont se tire un mode de développement en série de fonctions de plusieurs variables \Fn{\emph{Comptes rendus de l'Académie des Sciences}, t. LVIII, séances du 11 janvier et du 8 février. \emph{Voir} aussi \Name{Hermite}, \emph{Œuvres}, t. II, p. 293.}, m'ont amené à faire une étude attentive des fonctions \(X_{n}\) de Legendre, comme offrant l'exemple le plus important et le type des propriétés que j'ai remarquées dans les polynomes \(U_{n,n',n'',\ldots}\) définis par l'équation
\[e^{-\varphi(x-h,y-h_{1},z-h_{2},\ldots)}=e^{-\varphi(x,y,z,\ldots)}\sum\frac{h^{n}h_{1}^{n'}h_{2}^{n''}\ldots}{(n)(n')(n'')}U_{n,n',n'',\ldots}.\]
J'ai été ainsi conduit à une généralisation sous un nouveau point de vue de ces fonctions \(X_{n}\), je veux dire à un système de polynomes d'un nombre quelconque de variables ayant une même origine que ceux de Legendre, ce qui n'avait pas lieu pour les quantités \(U_{n,n',n'',\ldots}\), et à l'égard desquels on retrouvera la plupart des \NFolio{HM65}{320}propositions de l'illustre géomètre, et même l'analogue du beau théorème de Jacobi, savoir:
\[X_{n}=\frac{1}{1.2\ldots n.2^{n}}\frac{d^{n}(x^{2}-1)^{n}}{dx^{n}}.\]

Ce système de polynomes, et un autre qui s'y joint immédiatement, conduisent à des développements de fonctions de plusieurs variables, \(x\), \(y\), \(z\), \(\ldots\), dans l'étendue limitée par la condition
\[x^{2}+y^{2}+z^{2}+\ldots\leqq 1,\]
ou plus généralement
\[\varphi(x,y,z,\ldots)\leqq 1,\]
le premier membre de l'inégalité étant une forme quadratique définie et positive. La méthode si féconde et si connue depuis Fourier, consistant à déterminer les coefficients par l'intégration après avoir multiplié la fonction par un facteur convenable, s'applique encore dans ces nouvelles circonstances, mais avec une modification qui semble caractéristique pour les fonctions de plusieurs variables. L'intérêt de ces nouveaux développements, d'ailleurs, consiste surtout en ce que les variables y sont traitées simultanément, de sorte qu'ils ne résultent pas, comme le plus souvent, de l'application répétée du même procédé sur chacune des quantités \(x\), \(y\), \(z\), \(\ldots\), successivement considérée comme variable unique. Enfin on peut présumer que ces polynomes donneront la solution de questions de minimum ou d'interpolation du genre de celles qu'a traitées M. Tchébichef, et cette étude a été amenée, je dois le dire, par diverses questions que m'a posées plusieurs fois sur ce sujet notre savant confrère.

\Head{I.}
L'expression
\[1-2ax+a^{2},\]
qui donne naissance aux fonctions de Legendre et aux formules trigonométriques pour la multiplication des arcs, d'après ces relations, \NFolio{HM65}{321}\[\begin{aligned} (1-2ax+a^{2})^{-\frac{1}{2}}&=\sum a^{n}X_{n}, \\ (1-2ax+a^{2})^{-1}&=\sum a^{n}\frac{\sin[(n+1)\operatorname{arc\,cos}x]}{\sqrt{1-x^{2}}} \end{aligned}\]
se prête au mode de généralisation découvert par Göpel et M. Rosenhain pour passer des séries elliptiques de Jacobi aux fonctions abéliennes d'un nombre quelconque de variables. En comparant en effet ces deux expressions
\[\begin{gathered} \sum e^{i\pi(2mx+m^{2}\omega)}, \\ \sum\sum e^{i\pi(2mx+2ny+gm^{2}+2hmn+g'n^{2})}, \end{gathered}\]
on est amené naturellement à l'étendre de cette manière
\[1-2ax-2by+ga^{2}+2hab+g'b^{2},\]
ou bien, avec \(n\) variables, \(x\), \(y\), \(z\), \(\ldots\), \(u\)
\[1-2ax-2by-\ldots-2ku+\varphi(a,b,c,\ldots,k),\]
\(\varphi(a,\penalty300 b,\penalty300 c,\penalty300 \ldots,\penalty300 k)\) étant un polynome homogène et du second degré en \(a\), \(b\), \(\ldots\), \(k\). Mettant, avec une indéterminée de plus, sous forme homogène,
\[l^{2}-2alx-2bly+\ldots\Sic{118}-2klu+\varphi(a,b,\ldots k),\]
nous considérerons également sa forme adjointe ou contrevariant quadratique qu'on obtient aisément comme il suit. Soient
\[\psi(a,b,\ldots,k)\]
la forme adjointe de \(\varphi\), \(\Delta\) son invariant, en faisant, pour abréger,
\[\chi(a,b,\ldots,k)=\frac{1}{2}\left(x\frac{d\psi}{da}+y\frac{d\psi}{db}+\ldots+\frac{d\psi}{dk}\Sic{119}\right),\]
on trouvera pour résultat
\[[l\Delta-\chi(a,b,\ldots,k)]^{2}-\psi(a,b,\ldots,k)[\psi(x,y,\ldots,u)-\Delta].\]
Tels sont les éléments algébriques qui serviront de point de départ à nos recherches; nous nous bornerons toutefois à deux variables \NFolio{HM65}{322}et au cas le plus simple où l'on suppose
\[\varphi(a,b)=a^{2}+b^{2},\]
ce qui conduit aux quantités
\[\begin{gathered} 1-2ax-2by+a^{2}+b^{2}, \\ \begin{aligned} &(1-ax-by)^{2}-(a^{2}+b^{2})(x^{2}+y^{2}-1) \\ &\quad=1-2ax-2by+a^{2}(1-y^{2})+2abxy+b^{2}(1-x^{2}). \end{aligned} \end{gathered}\]
Cela posé, les fonctions dont nous allons étudier les développements sont les suivantes que nous réunissons en deux groupes, savoir:
\[\begin{gathered} (1-2ax-2by+a^{2}+b^{2})^{-1}, \\{} [1-2ax-2by+a^{2}(1-y^{2})+2abxy+b^{2}(1-x^{2})]^{-\frac{1}{2}}, \end{gathered}\]
et en second lieu
\[\begin{gathered} (1-2ax-2by+a^{2}+b^{2})^{-\frac{3}{2}}, \\ (1-x^{2}-y^{2})^{\frac{1}{2}}[1-2ax-2by+a^{2}(1-y^{2})+2abxy+b^{2}(1-x^{2})]^{-1}. \end{gathered}\]
Leur analogie avec les fonctions d'une variable, qu'elles comprennent comme cas particulier en supposant \(b=0\) et \(y=0\), se rapporte donc à la fois aux polynomes de Legendre, et aux formules pour la multiplication des arcs dans la théorie des fonctions circulaires.

\Head{II.}
Soit en premier lieu
\[(1-2ax-2by+a^{2}+b^{2})^{-1}=\sum a^{m}b^{n}V_{m,n}.\]
On reconnaîtra immédiatement que \(V_{m,n}\) est un polynome entier en \(x\) et \(y\), du degré \(m+n\), mais ayant \(x^{m}y^{n}\) pour seul et unique terme de ce degré. On aura par exemple
\[\begin{aligned} V_{0,0}&=1, \\ V_{1,0}&=2x, \\ V_{0,1}&=2y, \\ V_{2,0}&=4x^{2}-1, \\ V_{1,1}&=8xy, \end{aligned}\] \NFolio{HM65}{323}et
\[\begin{aligned} V_{0,2}&=4y^{2}-1, \\ V_{3,0}&=8x^{3}-4x, \\ V_{2,1}&=24x^{2}y-4y, \\ V_{1,2}&=24xy^{2}-4x, \\ V_{0,3}&=8y^{3}-4y, \\ V_{4,0}&=16x^{4}-12x^{2}+1, \\ V_{3,1}&=64x^{3}y-24xy, \\ V_{2,2}&=96x^{2}y^{2}-12x^{2}-12y^{2}+2, \\ V_{1,3}&=64xy^{3}-24xy, \\ V_{0,4}&=16y^{4}-12y^{2}+1, \\ \hdotsfor{2} \end{aligned}\]
Réciproquement on pourra exprimer \(x^{m}y^{n}\) en fonction linéaire de \(V_{m,n}\) et des polynomes du degré moindre, de sorte que la formule
\[\sum A_{m,n}V_{m,n}\]
représentera, en déterminant convenablement les constantes, tout polynome entier en \(x\) et \(y\). Voici maintenant leur propriété fondamentale.

Considérons l'intégrale double
\[A=\int\int dxdy(1-2ax-2by+a^{2}+b^{2})^{-1}(1-2a'x-2b'y+a'^{2}+b'\Sic{120})^{-1},\]
les variables étant limitées par la condition
\[x^{2}+y^{2}\leqq 1.\]
Un calcul, pour lequel je renvoie aux \emph{Annales de l'École Normale supérieure} (année 1865) \Fn{\emph{Voir} aussi \Name{Hermite}, \emph{Œuvres}, t. II, p. 313.}, conduit à la valeur
\[A=\frac{\pi}{ab'-ba'}\operatorname{arc\,tang}\frac{ab'-ba'}{1-aa'-bb'}.\]
On voit que cette expression ne change pas en y remplaçant \(a\) et \(b\) par \(at\) et \(bt\), \(a'\) et \(b'\) par \(\frac{a'}{t}\), \(\frac{b'}{t}\), de sorte que \(t\) doit disparaître dans l'intégrale
\[\int\int dxdy\sum a^{m}b^{n}t^{m+n}V_{m,n}\sum a'^{\mu}b'^{\nu}t^{-\mu-\nu}V_{\mu,\nu}.\] \NFolio{HM65}{324}Cela exige que l'on ait
\[\int\int dxdyV_{m,n}V_{\mu,\nu}=0,\]
entre les limites
\[x^{2}+y^{2}\leqq 1,\]
lorsque les degrés \(m+n\) et \(\mu+\nu\) sont différents. Cette proposition met sur la voie d'un développement tel que \(\sum A_{m,n}V_{m,n}\) pour toute fonction \(F(x,y)\), les variables étant assujetties à la condition \(x^{2}+y^{2}\leqq 1\). Elle ne suffit pas toutefois pour la détermination des coefficients, et c'est en ce moment qu'il est nécessaire de considérer la seconde fonction dont nous avons parlé, à savoir
\[[1-2ax-2by+a^{2}(1-y^{2})+2bxy\Sic{121}+b^{2}(1-x^{2})]^{-\frac{1}{2}}.\]

\Head{III.}
Désignons par \(U_{m,n}\) les polynomes entiers en \(x\) et \(y\), du degré \(m+n\), ayant pour origine le développement
\[[1-2ax-2by+a^{2}(1-y^{2})+2abxy+b^{2}(1-x^{2})]^{-\frac{1}{2}}=\sum a^{m}b^{n}U_{m,n},\]
et dont voici les premiers
\[\begin{aligned} U_{0,0}&=1, & U_{3,0}&=\frac{1}{2}(5x^{3}+3xy^{2}-3x), \\ U_{1,0}&=x, & U_{2,1}&=\frac{3}{2}(3x^{2}y+y^{3}-y), \\ U_{0,1}&=y, & U_{1,2}&=\frac{3}{2}(3xy^{2}+x^{3}-x), \\ U_{2,0}&=\frac{1}{2}(3x^{2}+y^{2}-1), & U_{0,3}&=\frac{1}{2}(5y^{3}+3x^{2}y-3y), \\ U_{1,1}&=2xy, & &\ldots \\ U_{0,2}&=\frac{1}{2}(3y^{2}+x^{2}-1), \end{aligned}\]
L'intégrale double, prise comme précédemment entre les limites \NFolio{HM65}{325}\(x^{2}+y^{2}\leqq 1\), savoir
\[\begin{aligned} B={}&\int\int dxdy(1-2a'x-2b'y+a'^{2}+b'^{2})^{-1} \\ &\times[1-2ax-2by+a^{2}(1-y^{2})+2abxy+b^{2}(1-x^{2})]^{-\frac{1}{2}}, \end{aligned}\]
va nous donner leur propriété fondamentale. On trouve en effet
\[B=\frac{\pi}{aa'+bb'}\log\frac{1}{1-aa'-bb'},\]
valeur qui ne change pas en y remplaçant \(a\), \(b\), \(a'\), \(b'\), par \(at\), \(bu\), \(\frac{a'}{t}\), \(\frac{b'}{u}\). Il en résulte qu'on a généralement
\[\int\int dxdyV_{m,n}U_{\mu,\nu}=0,\]
si les indices \(m\) et \(\mu\), \(n\) et \(\nu\) ne sont pas égaux en même temps; et, dans l'hypothèse contraire, on obtient
\[\int\int dxdyV_{m,n}U_{m,n}=\frac{\pi}{m+n+1}\frac{n+1.n+2\ldots n+m}{1.2\ldots m}.\]

Nous pouvons donc déterminer maintenant par la méthode ordinaire les coefficients du développement considéré plus haut, savoir
\[F(x,y)=\sum A_{m,n}V_{m,n};\]
on trouve ainsi
\[\int\int dxdyF(x,y)U_{m,n}=\frac{\pi}{m+n+1}\frac{n+1.n+2\ldots n+m}{1.2\ldots m}A_{m,n},\]
l'intégrale étant prise entre les limites \(x^{2}+y^{2}\leqq 1\); et c'est dans l'obligation d'introduire le facteur \(U_{m,n}\) différent de \(V_{m,n}\), que consiste d'une manière générale, nous pensons, à l'égard des fonctions de plusieurs variables, la modification caractéristique dont nous avons parlé en commençant. On pourrait également poser
\[F(x,y)=\sum B_{m,n}U_{m,n},\]
mais c'est au premier développement que nous nous attachons de préférence, la nature du polynome \(U_{m,n}\) permettant de reconnaître immédiatement que la valeur de \(A_{m,n}\) tend vers zéro quand \(m\) et \(n\) \NFolio{HM65}{326}augmentent. Cela résulte effectivement, comme nous le verrons, de l'expression suivante
\[U_{m,n}=\frac{1}{1.2\ldots m.1.2\ldots n.2^{m+n}}\frac{d^{m+n}(x^{2}+y^{2}-1)^{m+n}}{dx^{m}dy^{n}},\]
que nous allons établir.

\Head{IV.}
La série donnée par Lagrange pour la résolution de l'équation
\[z=x+af(z),\]
c'est-à-dire
\[\begin{aligned} \varphi(z)={}&\varphi(x)+\frac{a}{1}f(x)\varphi'(x) \\ &+\frac{a^{2}}{1.2}\frac{df^{2}(x)\varphi'(x)}{dx}+\frac{a^{3}}{1.2.3}\frac{d^{2}f^{3}(x)\varphi'(x)}{dx^{2}}+\ldots, \end{aligned}\]
peut être présentée sous une autre forme qu'il est nécessaire d'établir pour l'objet que nous avons en vue. Supposons d'abord \(x=0\), \(a=1\), je l'écrirai de cette manière
\[\varphi(z)=\varphi(0)+[f(z)\varphi'(z)]_{z=0}+\frac{1}{1.2}\left[\frac{df^{2}(z)\varphi'(z)}{dz}\right]_{z=0}+\ldots,\]
ou encore
\[\int_{0}^{z}\varphi(z)dz=[f(z)\varphi(z)]_{z=0}+\frac{1}{1.2}\left[\frac{df^{2}(z)\varphi(z)}{dz}\right]_{z=0}+\ldots,\]
en remplaçant \(\varphi'(z)\) par \(\varphi(z)\). Maintenant faisons
\[\begin{aligned} f(z)&=F(x+az), \\ \varphi(z)&=\Phi(x+az), \end{aligned}\]
ce qui donnera évidemment
\[\begin{aligned} &\int_{0}^{z}\Phi(x+az)dz \\ &\quad=F(x)\Phi(x)+\frac{a}{1.2}\frac{dF^{2}(x)\Phi(x)}{dx}+\frac{a^{2}}{1.2.3}\frac{d^{2}F^{3}(x)\Phi(x)}{dx^{2}}+\ldots. \end{aligned}\] \NFolio{HM65}{327}En différentiant par rapport à \(x\), on en conclura
\[\begin{aligned} &\frac{\Phi(x+az)-\Phi(x)}{a}+\frac{dz}{dx}\Phi(x+az) \\ &\quad=\frac{dF(x)\Phi(x)}{dx}+\frac{a}{1.2}\frac{d^{2}F^{2}(x)\Phi(x)}{dx^{2}}+\ldots, \end{aligned}\]
et en simplifiant
\[\begin{aligned} &\left(1+a\frac{dz}{dx}\right)\Phi(x+az) \\ &\quad=\Phi(x)+\frac{a}{1}\frac{dF(x)\Phi(x)}{dx}+\frac{a^{2}}{1.2}\frac{d^{2}F^{2}(x)\Phi(x)}{dx^{2}}+\ldots. \end{aligned}\]
Mais, l'équation en \(z\) étant maintenant
\[z-F(x+az)=0,\]
on en tire
\[1+a\frac{dz}{dx}=\frac{1}{1-aF'(x+az)},\]
de sorte qu'en posant
\[\mathcal{F}(z)=z-F(x+az),\]
il viendra en dernier lieu
\[\frac{\Phi(x+az)}{\mathcal{F}'(z)}=\Phi(x)+\frac{a}{1}\frac{dF(x)\Phi(x)}{dx}+\frac{a^{2}}{1.2}\frac{d^{2}F^{2}(x)\Phi(x)}{dx^{2}}+\ldots.\]

Sous cette forme nouvelle, on peut appliquer à la série de Lagrange le procédé qu'on emploie dans les éléments pour étendre aux fonctions de plusieurs variables la série de Taylor
\[F(x+h)=F(x)+\frac{h}{1}F'(x)+\frac{h^{2}}{1.2}F''(x)+\ldots.\]

Ainsi on fera d'abord \(x=0\), \(a=1\), se servant de ce cas particulier pour y introduire, au lieu de \(F(z)\) et \(\Phi(z)\), les fonctions
\[F(x+az,y+bz),\quad \Phi(x+az,y+bz),\]
et l'on parviendra à ce développement où l'on a mis, pour abréger, \(F\) et \(\Phi\) dans le second membre au lieu de \(F(x,y)\), \(\Phi(x,y)\), \NFolio{HM65}{328}savoir:
\[\begin{array}{rlll} \frac{\Phi(x+az,y+bz)}{\mathcal{F}'(z)}=\Phi & +a\frac{dF\Phi}{dx} & +\frac{a^{2}}{1.2}\frac{d^{2}F^{2}\Phi}{dx^{2}} & +\ldots \\[7pt] & +b\frac{dF\Phi}{dy} & +ab\frac{d^{2}F^{2}\Phi}{dxdy} & +\ldots \\[7pt] & & +\frac{b^{2}}{1.2}\frac{d^{2}F^{2}\Phi}{dy^{2}} & +\ldots \\[7pt] & & & +\ldots, \end{array}\]
ou bien
\[\frac{\Phi(x+az,y+bz)}{\mathcal{F}'(z)}=\sum\frac{a^{m}b^{n}}{1.2\ldots m.1.2\ldots n}\frac{d^{m+n}F^{m+n}\Phi}{dx^{m}dy^{n}},\]
l'équation en \(z\) étant
\[\mathcal{F}(z)=z-F(x+az,y+bz)=0.\]

Cette conséquence de la formule de Lagrange donne le théorème que nous avions en vue d'établir; supposant en effet
\[F(x,y)=x^{2}+y^{2}-1,\quad \Phi(x,y)=1,\]
et remplaçant \(a\) et \(b\) par \(\frac{a}{2}\), \(\frac{b}{2}\), l'équation devient
\[\mathcal{F}(z)=z-\left(x+\frac{az}{2}\right)^{2}-\left(y+\frac{bz}{2}\right)^{2}+1=0.\]
On en tire
\[\mathcal{F}'(z)=[1-2ax-2by+a^{2}(1-y^{2})+2abxy+b^{2}(1-x^{2})]^{\frac{1}{2}},\]
et, par suite,
\[\begin{aligned} &[1-2ax-2by+a^{2}(1-y^{2})+2abxy+b^{2}(1-x^{2})]^{-\frac{1}{2}} \\ &\quad=\sum\frac{a^{m}b^{n}}{1.2\ldots m.1.2\ldots n.2^{m+n}}\frac{d^{m+n}(x^{2}+y^{2}-1)^{m+n}}{dx^{m}dy^{n}}. \end{aligned}\]

Voici ce qui résulte de cette expression pour les polynomes \(U_{m,n}\).

\Head{V.}
En premier lieu, on a comme pour \(V_{m,n}\) la relation
\[\int\int dxdyU_{m,n}U_{\mu,\nu}=0,\] \NFolio{HM65}{329}avec la condition
\[x^{2}+y^{2}\leqq 1,\]
quand \(m+n\) n'est pas égal à \(\mu+\nu\). Nous le déduirons de la formule suivante
\[\begin{aligned} \int F(x)\frac{d^{n}\Phi(x)}{dx^{n}}dx={}&F\frac{d^{n-1}\Phi}{dx^{n-1}}-\frac{dF}{dx}\frac{d^{n-2}\Phi}{dx^{n-2}}+\frac{d^{2}F}{dx^{2}}\frac{d^{n-3}\Phi}{dx^{n-3}}-\ldots \\ &+(-1)^{n-1}\frac{d^{n-1}F}{dx^{n-1}}\Phi+(-1)^{n}\int\Phi(x)\frac{d^{n}F(x)}{dx^{n}}dx, \end{aligned}\]
qui donne
\[\int_{a}^{b}F(x)\frac{d^{n}\Phi(x)}{dx^{n}}dx=(-1)^{n}\int_{a}^{b}\Phi(x)\frac{d^{n}F(x)}{dx^{n}}dx,\]
en supposant que \(a\) et \(b\) annulent \(\Phi(x)\) et ses \(n-1\) premières dérivées. Considérons, en effet, l'intégrale double
\[\int\int dxdyF(x,y)\frac{d^{m+n}(x^{2}+y^{2}-1)^{m+n}}{dx^{m}dy^{n}},\]
avec la condition
\[x^{2}+y^{2}\leqq 1,\]
et commençons par rapport à la variable \(y\) l'intégration qui devra être faite entre les limites \(-\sqrt{1-x^{2}}\), \(+\sqrt{1-x^{2}}\). On aura
\[\begin{aligned} &\int_{-\sqrt{1-x^{2}}}^{+\sqrt{1-x^{2}}}dyF(x,y)\frac{d^{m+n}(x^{2}+y^{2}-1)^{m+n}}{dx^{m}dy^{n}} \\ &\quad=(-1)^{n}\int_{-\sqrt{1-x^{2}}}^{+\sqrt{1-x^{2}}}dy\frac{d^{n}F(x,y)}{dy^{n}}\frac{d^{m}(x^{2}+y^{2}-1)^{m+n}}{dx^{m}}, \end{aligned}\]
de sorte qu'on peut écrire
\[\begin{aligned} &\int\int dxdyF(x,y)\frac{d^{m+n}(x^{2}+y^{2}-1)^{m+n}}{dx^{m}dy^{n}} \\ &\quad=(-1)^{n}\int\int dxdy\frac{d^{n}F}{dxdy}\Sic{122}\frac{d^{m}(x^{2}+y^{2}-1)^{m+n}}{dx^{m}}. \end{aligned}\]

Opérant en second lieu sur la variable \(x\), comme on l'a fait sur \(y\), on aura
\[\begin{aligned} &\int\int dxdyF(x,y)\frac{d^{m+n}(x^{2}+y^{2}-1)^{m+n}}{dx^{m}dy^{n}} \\ &\quad=(-1)^{m+n}\int\int dxdy\frac{d^{m+n}F(x,y)}{dx^{m}dy^{n}}(x^{2}+y^{2}-1)^{m+n}, \end{aligned}\] \NFolio{HM65}{330}et la proposition annoncée s'ensuit en prenant
\[F(x,y)=U_{\mu,\nu},\]
et supposant \(\mu+\nu<m+n\), ce qui annule évidemment le second membre. Il en résulte, comme on le montre aisément, que le polynome \(U_{m,n}\) est une fonction linéaire des divers polynomes \(V_{m+n,0}\), \(V_{m+n-1,1}\), \(\ldots\), \(V_{0,m+n}\), de degré \(m+n\).

Considérons en second lieu le terme général du développement de la fonction quelconque \(F(x,y)\) sous la forme
\[F(x,y)=\sum A_{m,n}V_{m,n},\]
savoir:
\[\frac{\pi}{m+n+1}\frac{m+1.m+2\ldots m+n}{1.2\ldots n}A_{m,n}=\int\int dxdyF(x,y)U_{m,n}.\]

En appliquant la même formule au second membre, on en déduira
\[\begin{aligned} &\frac{\pi}{m+n+1}1.2\ldots m+n.2^{m+n}A_{m,n} \\ &\quad=(-1)^{m+n}\int\int dxdy\frac{d^{m+n}F(x,y)}{dx^{m}dy^{n}}(x^{2}+y^{2}-1)^{m+n} \\ &\quad=\int\int dxdy\frac{d^{m+n}F(x,y)}{dx^{m}dy^{n}}(1-x^{2}-y^{2})^{m+n}, \end{aligned}\]
ce qui introduit sous les signes d'intégration les puissances d'un facteur moindre que l'unité, et qui sont d'autant plus petites que les indices \(m\) et \(n\) sont plus grands. Comme on trouve aisément d'ailleurs
\[\int\int dxdy(1-x^{2}-y^{2})^{m+n}=\frac{\pi}{m+n+1},\]
on aura, si l'on appelle \(\rho_{m,n}\) le maximum de l'expression \(\frac{d^{m+n}F(x,y)}{dx^{m}dy^{n}}\) sous la condition \(x^{2}+y^{2}\leqq 1\), cette limite supérieure fort simple de \(A_{m,n}\), savoir
\[A_{m,n}<\frac{\rho_{m,n}}{1.2\ldots m+n.2^{m+n}}.\]

En supposant donc que \(\frac{\rho_{m,n}}{1.2\ldots m+n}\) ne dépasse jamais une \NFolio{HM65}{331}certaine constante \(k\), les termes du développement considéré \(\sum A_{m,n}V_{m,n}\) ne dépasseront pas non plus ceux de la série suivante
\[k\sum\frac{1}{2^{m+n}}V_{m,n},\]
représentant la fonction
\[k(1-2ax-by\Sic{123}+a^{2}+b^{2})^{-1},\]
dans l'hypothèse
\[a=\frac{1}{2}\quad\text{ et }\quad b=\frac{1}{2}.\]
Mais d'autres propriétés du polynome \(U_{m,n}\) vont encore nous montrer, et indépendamment de la transformation précédente, que la valeur de \(A_{m,n}\) diminue quand les indices augmentent.

\Head{VI.}
On sait que la fonction \(X_{n}\) de Legendre reste, quel que soit \(n\), numériquement moindre que l'unité lorsqu'on fait varier \(x\) de \(-1\) à \(+1\), et que l'équation \(X_{n}=0\) admet entre ces mêmes limites \(n\) racines réelles et inégales. Par conséquent, dans l'intégrale
\[\int_{-1}^{+1}F(x)X_{n}dx,\]
\(F(x)\) se trouve multiplié par un facteur qui change \(n+1\Sic{124}\) fois de signe entre les limites et sans dépasser l'unité. Or, aux infiniment petits près du second ordre, une fonction prend des valeurs égales et de signes contraires avant et après son passage par zéro, la fonction \(F(x)\) variant alors infiniment peu, on voit que le facteur \(X_{n}\) a pour effet d'amener dans le voisinage de ses racines des éléments de l'intégrale infiniment peu différents et de signes contraires, d'où résulte que l'intégrale diminue de valeur quand le nombre de ces racines augmente. Des considérations semblables s'appliquent à l'intégrale double
\[\int\int dxdyF(x,y)U_{m,n},\] \NFolio{HM65}{332}dont les limites sont déterminées par la condition
\[x^{2}+y^{2}\leqq 1,\]
et reposent sur les propriétés suivantes du polynome \(U_{m,n}\).

Supposons que les variables \(x\) et \(y\) représentent des coordonnées rectangulaires, la courbe donnée par l'équation \(U_{m,n}=0\), abstraction faite du facteur \(x\) ou \(y\), suivant les cas, sera toute comprise dans l'intérieur du cercle \(x^{2}+y^{2}=1\); de plus, elle sera rencontrée en \(m\) points par une parallèle à l'axe des abscisses, et en \(n\) points par une parallèle à l'axe des ordonnées. Ce sont les changements de signe du facteur \(U_{m,n}\), résultant de ces intersections, qui amèneront dans les intégrations relatives à \(x\) ou à \(y\) les mêmes conséquences et la même conclusion que précédemment \Fn{Je dois faire remarquer toutefois une différence en ce qui concerne le maximum de \(U_{m,n}\) égal à l'unité lorsque l'un des indices est supposé nul, et dont l'expression générale est \[\frac{1.2\ldots m+n}{1.2\ldots m.1.2\ldots n}\left(\frac{m}{m+n}\right)^{\frac{1}{2}m}\left(\frac{n}{m+n}\right)^{\frac{1}{2}n}.\]}.

Le premier point résulte d'une forme de développement de l'expression
\[[1-2ax-2by+a^{2}(1-y^{2})+2abxy+b^{2}(1-x^{2})]^{-\frac{1}{2}},\]
qui s'obtient de la manière suivante. Soit pour un instant
\[u=\frac{1}{1-ax-by};\]
elle pourra s'écrire ainsi
\[u[1-(a^{2}+b^{2})(x^{2}+y^{2}-1)u^{2}]^{-\frac{1}{2}},\]
ce qui donnera la série
\[\begin{aligned} &u+\frac{1}{2}(a^{2}+b^{2})(x^{2}+y^{2}-1)u^{3}+\frac{1.3}{2.4}(a^{2}+b^{2})^{2}(x^{2}+y^{2}-1)^{2}u^{5}+\ldots \\ &\quad+\frac{1.3.5\ldots 2n-1}{2.4.6\ldots 2n}(a^{2}+b^{2})^{n}(x^{2}+y^{2}-1)^{n}u^{2n+1}+\ldots. \end{aligned}\]
Faisant encore
\[ax+by=z,\] \NFolio{HM65}{333}de manière à avoir
\[u=\frac{1}{1-z},\]
et, par suite,
\[\frac{du}{dz}=\frac{1}{(1-z)^{2}},\quad \frac{d^{2}u}{dz^{2}}=\frac{1.2}{(1-z)^{3}},\quad \ldots,\quad \frac{d^{n}u}{dz^{n}}=\frac{1.2\ldots n}{(1-z)^{n+1}},\]
ou bien
\[\frac{du}{dz}=u^{2},\quad \frac{d^{2}u}{dz^{2}}=1.2u^{3},\quad \ldots,\quad \frac{d^{n}u}{dz^{n}}=1.2\ldots n.u^{n+1};\]
en remplaçant les puissances de \(u\) par les dérivées, cette série deviendra
\[\begin{aligned} &u+\frac{1}{1.2}\frac{d^{2}u}{dz^{2}}\frac{1}{2}(a^{2}+b^{2})(x^{2}+y^{2}-1) \\ &\quad+\frac{1}{1.2.3.4}\frac{d^{4}u}{dz^{4}}\frac{1.3}{2.4}(a^{2}+b^{2})^{2}(x^{2}+y^{2}-1)^{2}+\ldots. \end{aligned}\]

Cela posé, nous en déduirons l'ensemble homogène des termes de degré \(k\) en \(a\) et \(b\), en développant, suivant les puissances de \(z\), la quantité
\[u=\frac{1}{1-z}=\sum z^{n},\]
ainsi que ses dérivées
\[\frac{du}{dz}=\sum nz^{n-1},\quad \frac{d^{2}u}{dz^{2}}=\sum n(n-1)z^{n-2},\quad \ldots.\]
Par là on obtiendra cette expression dont la loi est manifeste:
\[\begin{aligned} &z^{k}+\frac{k(k-1)}{1.2}\frac{1}{2}(a^{2}+b^{2})(x^{2}+y^{2}-1)z^{k-2} \\ &\quad+\frac{k(k-1)(k-2)(k-3)}{1.2.3.4}\frac{1.3}{2.4}(a^{2}+b^{2})^{2}(x^{2}+y^{2}-1)^{2}z^{k-4}+\ldots. \end{aligned}\]
De sorte qu'en mettant au lieu de \(z\) sa valeur \(ax+by\), on sera conduit à la relation suivante
\[\begin{aligned} &a^{k}U_{k,0}+a^{k-1}bU_{k-1,1}+\ldots+ab^{k-1}U_{1,k-1}+b^{k}U_{0,k} \\ &\quad=(ax+by)^{k}+\frac{k(k-1)}{1.2}\frac{1}{2}(a^{2}+b^{2})(x^{2}+y^{2}-1)(ax+by)^{k-2} \\ &\qquad+\frac{k(k-1)(k-2)(k-3)}{1.2.3.4}\frac{1.3}{2.4}(a^{2}+b^{2})^{2}(x^{2}+y^{2}-1)^{2}(ax+by)^{k-4}+\ldots. \end{aligned}\]

\NFolio{HM65}{334}Elle met immédiatement ce fait en évidence, que pour des valeurs positives des coordonnées, rendant positive la fonction \(x^{2}+y^{2}-1\), toutes les quantités \(U_{k,0}\), \(U_{k-1,1}\), \(\ldots\), \(U_{1,k-1}\), \(U_{0,k}\) seront également positives. Or \(U_{m,n}\), suivant ces quatre cas, savoir:
\[\left.\begin{array}{cccc} m\equiv 0 & m\equiv 1 & m\equiv 0 & m\equiv 1 \\ n\equiv 0 & n\equiv 0 & n\equiv 1 & n\equiv 1 \end{array}\right\}\Mod{2},\]
ayant pour expression
\[F(x^{2},y^{2}),\quad xF(x^{2},y^{2}),\quad yF(x^{2},y^{2}),\quad xyF(x^{2},y^{2}),\]
ne pourra par conséquent jamais s'annuler, quel que soit le signe des coordonnées, abstraction faite du facteur \(x\) ou \(y\), qu'en supposant \(x^{2}+y^{2}-1<0\), ce qui démontre notre proposition.

Pour en donner un exemple, considérons la courbe \(U_{m,0}=0\); on vérifiera aisément qu'elle est composée, suivant que \(m\) est pair ou impair, de \(\frac{m}{2}\) ou \(\frac{m-1}{2}\) ellipses ayant pour équations \(\frac{x^{2}}{\rho^{2}}+y^{2}=1\), où \(\rho\) est une des racines du polynome \(X_{m}\) de Legendre. Ces racines étant moindres que l'unité, les diverses ellipses sont bien effectivement comprises dans le cercle
\[x^{2}+y^{2}=1.\]

Démontrons en dernier lieu qu'une parallèle à l'axe des \(y\), par exemple, rencontre en \(n\) points la courbe \(U_{m,n}=0\), et remarquons à cet effet qu'on peut poser
\[\frac{d^{m}(x^{2}+y^{2}-1)^{m+n}}{dx^{m}}=(x^{2}+y^{2}-1)^{n}Z,\]
en désignant par \(Z\) une fonction entière en \(x\) et \(y\). Il en résultera
\[U_{m,n}=\frac{1}{1.2\ldots m.1.2\ldots n.2^{m+n}}\frac{d^{n}(x^{2}+y^{2}-1)^{n}Z}{dy^{n}},\]
et sous cette forme le théorème de Rolle suffit pour montrer que, par rapport à \(y\), l'équation \(U_{m,n}=0\) admet \(n\) racines réelles comprises entre les limites \(-\sqrt{1-x^{2}}\), \(+\sqrt{1-x^{2}}\). Notre courbe est donc effectivement rencontrée en \(n\) points par l'une quelconque des ordonnées du cercle \(x^{2}+y^{2}=1\).

La même démonstration s'appliquera d'ailleurs à une parallèle à l'axe des \(x\).

\NFolio{HM65}{335}\Head{VII.}
Nous avons cherché à montrer, dans ce qui précède, l'analogie des polynomes à deux variables \(U_{m,n}\) avec les fonctions de Legendre, et sous ce point de vue le fait le plus caractéristique s'est trouvé dans la relation
\[U_{m,n}=\frac{1}{1.2\ldots m.1.2\ldots n.2^{m+n}}\frac{d^{m+n}(x^{2}+y^{2}-1)^{m+n}}{dx^{m}dy^{n}},\]
si semblable à l'expression donnée par Jacobi,
\[X_{n}=\frac{1}{1.2\ldots n.2^{n}}\frac{d^{n}(x^{2}-1)^{n}}{dx^{n}}.\]

Maintenant nous devons considérer les fonctions ayant pour origine le développement des quantités
\[\begin{gathered} (1-2ax-2by+a^{2}+b^{2})^{-\frac{3}{2}}, \\ (1-x^{2}-y^{2})^{\frac{1}{2}}[1-2ax-2by+a^{2}(1-y^{2})+2abxy+b^{2}(1-x^{2})]^{-1}, \end{gathered}\]
et que nous définirons ainsi
\[\begin{gathered} (1-2ax-2by+a^{2}+b^{2})^{-\frac{3}{2}}=\sum a^{m}b^{n}\mathcal{V}_{m,n}, \\ \begin{aligned} &(1-x^{2}-y^{2})^{\frac{1}{2}}[1-2ax-2by+a^{2}(1-y^{2}) \\ &\qquad+2abxy+b^{2}(1-x^{2})]^{-1}=\sum a^{m}b^{n}\mathcal{U}_{m,n}. \end{aligned} \end{gathered}\]

L'équation suivante, que nous établirons bientôt,
\[\mathcal{U}_{m,n}=\frac{1.2\ldots m+n}{1.2\ldots m.1.2\ldots n}\frac{(-1)^{m+n}(m+n+1)}{1.3.5\ldots 2(m+n)+1}\frac{d^{m+n}(1-x^{2}-y^{2})^{m+n+\frac{1}{2}}}{dx^{m}dy^{n}},\]
rapproche par la similitude de forme analytique ces fonctions de deux variables des expressions qui donnent le sinus du multiple d'un arc au moyen du cosinus de cet arc. C'est ce que rend manifeste ce beau résultat dû encore à Jacobi, savoir:
\[\sin[(n+1)\operatorname{arc\,cos}x]=\frac{(-1)^{n}(n+1)}{1.3.5\ldots 2n+1}\frac{d^{n}(1-x^{2})^{n+\frac{1}{2}}}{dx^{n}}.\]

\NFolio{HM65}{336}Nous aurons d'ailleurs pour \(\mathcal{V}_{m,n}\) et \(\mathcal{U}_{m,n}\) des propriétés entièrement semblables aux précédentes, et, comme elles s'établissent de la même manière, il suffira d'indiquer rapidement les plus importantes.

Voici en premier lieu leurs valeurs dans les cas les plus simples
\[\begin{aligned} \mathcal{V}_{0,0}&=1, & \mathcal{V}_{1,2}&=\frac{15}{2}(7xy^{2}-x), \\ \mathcal{V}_{1,0}&=3x, & \mathcal{V}_{0,3}&=\frac{3}{2}\Sic{125}(7y^{3}-3y), \\ \mathcal{V}_{0,1}&=3y, & \mathcal{V}_{4,0}&=\frac{15}{8}(21x^{4}-14x^{2}+1), \\ \mathcal{V}_{2,0}&=\frac{3}{2}(5x^{2}-1), & \mathcal{V}_{3,1}&=\frac{105}{2}(3x^{3}y-xy), \\ \mathcal{V}_{1,1}&=15xy, & \mathcal{V}_{2,2}&=\frac{15}{4}(63x^{2}y^{2}-7x^{2}-7y^{2}+1), \\ \mathcal{V}_{0,2}&=\frac{3}{2}(5y^{2}-1), & \mathcal{V}_{1,3}&=\frac{105}{2}(3xy^{3}-xy), \\ \mathcal{V}_{3,0}&=\frac{5}{2}(7x^{3}-3x), & \mathcal{V}_{0,4}&=\frac{15}{8}(21y^{4}-14y^{2}+1), \\ \mathcal{V}_{2,1}&=\frac{15}{2}(7x^{2}y-y), & &\ldots, \end{aligned}\]
et en posant, pour abréger,
\[\rho=\sqrt{1-x^{2}-y^{2}},\]
\[\begin{aligned} \mathcal{U}_{0,0}&=\rho, & \mathcal{U}_{1,2}&=4\rho(4xy^{2}+x^{3}-x), \\ \mathcal{U}_{1,0}&=2\rho x, & \mathcal{U}_{0,3}&=4\rho(2y^{3}+x^{2}y-y), \\ \mathcal{U}_{0,1}&=2\rho y, & \mathcal{U}_{4,0}&=\rho(16x^{4}+12x^{2}y^{2}+y^{4}-12x^{2}-2y^{2}+1), \\ \mathcal{U}_{2,0}&=\rho(4x^{2}+y^{2}-1), & \mathcal{U}_{3,1}&=20\rho(2x^{3}y+xy^{3}-xy), \\ \mathcal{U}_{1,1}&=6\rho xy, & \mathcal{U}_{2,2}&=2\rho(6x^{4}+27x^{2}y^{2}+6y^{4}-7x^{2}-7y^{2}+1), \\ \mathcal{U}_{0,2}&=\rho(4y^{2}+x^{2}-1), & \mathcal{U}_{1,3}&=20\rho(2xy^{3}+x^{3}y-xy), \\ \mathcal{U}_{3,0}&=4\rho(2x^{3}+xy^{2}-x), & \mathcal{U}_{0,4}&=\rho(16y^{4}+12x^{2}y^{2}+x^{4}-12y^{2}-2x^{2}+1), \\ \mathcal{U}_{2,1}&=4\rho(4x^{2}y+y^{3}-y), & &\ldots \end{aligned}\]

Cela posé, les intégrations étant toujours entre les limites déterminées par la condition
\[x^{2}+y^{2}\leqq 1,\]
on aura
\[\int\int dxdy\mathcal{V}_{m,n}\mathcal{V}_{\mu,\nu}=0,\quad \int\int dxdy\mathcal{U}_{m,n}\mathcal{U}_{\mu,\nu}=0;\] \NFolio{HM65}{337}si les degrés \(m+n\) et \(\mu+\nu\) sont différents, et en outre,
\[\int\int dxdy\mathcal{V}_{m,n}\mathcal{U}_{\mu,\nu}=0,\]
lorsque les indices \(m\) et \(\mu\), \(n\) et \(\nu\) ne sont pas égaux à la fois. Dans le cas contraire, on obtient
\[\int\int dxdy\mathcal{V}_{m,n}\mathcal{U}_{m,n}=\pi\left(1-\frac{1}{2m+2n+3}\right)\frac{n+1.n+2\ldots n+m}{1.2\ldots m}.\]
Ce dernier point résulte de la considération d'une intégrale double analogue à celles qui ont été précédemment désignées par \(A\) et \(B\), savoir:
\[\begin{aligned} C={}&\int\int dxdy(1-2a'x-2b'y+a'^{2}+b'^{2})^{-\frac{3}{2}}(1-x^{2}-y^{2})^{\frac{1}{2}} \\ &\times[1-2ax-2by+a^{2}(1-y^{2})+2abxy+b^{2}(1-x^{2})]^{-1}. \end{aligned}\]
Nous allons en donner la détermination.

\Head{\HeadMark{12-h719}{VIII}VIII.}
Soit, pour abréger,
\[\begin{aligned} r^{2}&=a^{2}+b^{2}, \\ r'^{2}&=a'^{2}+b'^{2}. \end{aligned}\]
En posant
\[x=\frac{a'\xi+b'\eta}{r'},\quad y=\frac{b'\xi-a'\eta}{r'},\]
et introduisant les quantités suivantes
\[\frac{aa'+bb'}{rr'}=\cos\theta,\quad \frac{ab'-ba'}{rr'}=\sin\theta,\]
nous obtiendrons une transformée en \(\xi\) et \(\eta\), que nous écrirons ainsi
\[\begin{aligned} C={}&\int\int d\xi d\eta(1-2r'\xi+r'^{2})^{-\frac{3}{2}}(1-\xi^{2}-\eta^{2})^{\frac{1}{2}} \\ &\times[(1-r\cos\theta\xi-r\sin\theta\eta)^{2}-r^{2}(\xi^{2}+\eta^{2}-1)]^{-1}. \end{aligned}\]

Ce résultat conduit à intégrer en premier lieu par rapport à \(\eta\), \NFolio{HM65}{338}c'est-à-dire à l'expression
\[\int d\eta(1-\xi^{2}-\eta^{2})^{\frac{1}{2}}[(1-r\cos\theta\xi-r\sin\theta\eta)^{2}-r^{2}(\xi^{2}+\eta^{2}-1)]^{-1},\]
qu'on peut décomposer de cette manière
\[\begin{aligned} &-\frac{1}{2ir}\int d\eta\left(1-r\cos\theta\xi-r\sin\theta\eta-r\sqrt{\xi^{2}+\eta^{2}-1}\right)^{-1} \\ &+\frac{1}{2ir}\int d\eta\left(1-r\cos\theta\xi-r\sin\theta\eta+r\sqrt{\xi^{2}+\eta^{2}-1}\right)^{-1}. \end{aligned}\]
En faisant
\[\eta=\sqrt{1-\xi^{2}}\cos\varphi,\]
on devra, d'après les limites de \(\eta\), faire croître l'angle \(\varphi\) de zéro à \(\pi\), et, si l'on pose
\[\begin{aligned} L&=1-r\cos\theta\xi, \\ M&=r\sin\theta\sqrt{1-\xi^{2}}, \\ N&=r\sqrt{1-\xi^{2}}, \end{aligned}\]
ces intégrales deviendront
\[-\frac{\sqrt{1-\xi^{2}}}{2ir}\int_{0}^{\pi}\frac{\sin\varphi d\varphi}{L-M\cos\varphi-iN\sin\varphi}+\frac{\sqrt{1-\xi^{2}}}{2ir}\int_{0}^{\pi}\frac{\sin\varphi d\varphi}{L-M\cos\varphi+iN\sin\varphi},\]
ce qui peut être évidemment réduit à l'intégrale unique
\[-\frac{\sqrt{1-\xi^{2}}}{2ir}\int_{-\pi}^{+\pi}\frac{\sin\varphi d\varphi}{L-M\cos\varphi-iN\sin\varphi}.\]
Introduisant en dernier lieu la variable \(e^{i\varphi}=z\), nous serons conduit à intégrer, le long d'un cercle ayant son centre à l'origine et son rayon égal à l'unité, la fraction rationnelle
\[\frac{1-z^{2}}{z[2Lz-M(z^{2}+1)-N(z^{2}-1)]},\]
dont il n'y a plus dès lors qu'à déterminer les résidus.

A cet effet, nous supposerons \(r\) et \(r'\) moindres que l'unité, restriction permise, puisque l'intégrale doit être développée suivant les puissances ascendantes des quantités \(a\), \(b\), \(a'\), \(b'\). Sous cette condition, l'équation
\[2Lz-M(z^{2}+1)-N(z^{2}-1)=0\] \NFolio{HM65}{339}admet une racine inférieure à l'unité, car le premier membre prend pour \(z=1\) la valeur positive
\[2L-2M=2\left(1-r\cos\theta\xi-r\sin\theta\sqrt{1-\xi^{2}}\right),\]
et pour \(z=-1\) la valeur négative
\[-2L-2M=-2\left(1-r\cos\theta\xi+r\sin\theta\sqrt{1-\xi^{2}}\right).\]
Or, le résidu de la fraction proposée, relatif à cette racine, a pour expression
\[-\frac{1}{r\cos^{2}\theta\sqrt{1-\xi^{2}}}\left(\sin\theta+\frac{1-r\cos\theta\xi}{\sqrt{1-2r\cos\theta\xi+r^{2}\cos^{2}\theta}}\right);\]
en l'ajoutant au résidu relatif à la racine \(z=0\), savoir:
\[\frac{1}{r(1-\sin\theta)\sqrt{1-\xi^{2}}},\]
on trouve l'intégrale de la fraction rationnelle
\[\begin{aligned} &\int\frac{(1-z^{2})dz}{z[2Lz-M(z^{2}+1)-N(z^{2}-1)]} \\ &\quad=\frac{2i\pi}{r\cos^{2}\theta\sqrt{1-\xi^{2}}}\left(1-\frac{1-r\cos\theta\xi}{\sqrt{1-2r\cos\theta\xi+r^{2}\cos^{2}\theta}}\right), \end{aligned}\]
et par conséquent
\[\begin{aligned} &\frac{\sqrt{1-\xi^{2}}}{2ir}\int_{-\pi}^{+\pi}\frac{\sin\varphi d\varphi}{L-M\cos\varphi-iN\sin\varphi} \\ &\quad=\frac{\pi}{r^{2}\cos^{2}\theta}\left(1-\frac{1-r\cos\theta\xi}{\sqrt{1-2r\cos\theta\xi+r^{2}\cos^{2}\theta}}\right), \end{aligned}\]
ce qui réduit l'intégrale double proposée à
\[C=\frac{-\pi}{r^{2}\cos^{2}\theta}\int_{-1}^{+1}\frac{d\xi}{(1-2r'\xi+r'^{2})^{\frac{3}{2}}}\left(1-\frac{1-r\cos\theta\xi}{\sqrt{1-2r\cos\theta\xi+r^{2}\cos^{2}\theta}}\right).\]
Maintenant le calcul s'achève par les procédés élémentaires, et l'on obtient
\[C=\frac{-\pi}{rr'\cos\theta}\left(\frac{1}{1-rr'\cos\theta}-\frac{1}{2\sqrt{rr'\cos\theta}}\log\frac{1+\sqrt{rr'\cos\theta}}{1-\sqrt{rr'\cos\theta}}\right),\] \NFolio{HM65}{340}de sorte qu'il vient en définitive, en remplaçant \(rr'\cos\theta\) par sa valeur,
\[C=\frac{-\pi}{aa'+bb'}\left(\frac{1}{1-aa'-bb'}-\frac{1}{2\sqrt{aa'+bb'}}\log\frac{1+\sqrt{aa'+bb'}}{1-\sqrt{aa'+bb'}}\right),\]
et l'on en conclut immédiatement la proposition énoncée sur l'intégrale
\[\int\int dxdy\mathcal{V}_{m,n}\mathcal{U}_{\mu,\nu},\]
prise entre les limites déterminées par la condition \(x^{2}+y^{2}\leqq 1\).

\Head{IX.}
Nous allons considérer maintenant le développement suivant les puissances ascendantes de \(a\) et \(b\) de la fonction
\[\begin{aligned} &(1-x^{2}-y^{2})^{\frac{1}{2}}[1-2ax-2by+a^{2}(1-y^{2}) \\ &\qquad+2abxy+b^{2}(1-x^{2})]^{-1}=\sum a^{m}b^{n}\mathcal{U}_{m,n}, \end{aligned}\]
afin d'établir l'expression déjà donnée du polynome \(\mathcal{U}_{m,n}\).

Soit à cet effet
\[\begin{aligned} P&=ax+by+(a^{2}+b^{2})^{\frac{1}{2}}(x^{2}+y^{2}-1)^{\frac{1}{2}}, \\ Q&=ax+by-(a^{2}+b^{2})^{\frac{1}{2}}(x^{2}+y^{2}-1)^{\frac{1}{2}}; \end{aligned}\]
on voit aisément que l'on pourra écrire
\[\begin{aligned} &(1-x^{2}-y^{2})^{\frac{1}{2}}[1-2ax-2by+a^{2}(1-y^{2})+2abxy+b^{2}(1-x^{2})]^{-1} \\ &\quad=\frac{1}{2i\sqrt{a^{2}+b^{2}}}[(1-P)^{-1}-(1-Q)^{-1}], \end{aligned}\]
de sorte que l'ensemble homogène des termes de degré \(k\) dans ce développement sera
\[\frac{P^{k+1}-Q^{k+1}}{2i\sqrt{a^{2}+b^{2}}},\]
et voici comment on parvient à leur expression.

\NFolio{HM65}{341}Revenons à la formule
\[\frac{\Phi(x+az,y+bz)}{\mathcal{F}'(z)}=\sum\frac{a^{m}b^{n}}{1.2\ldots m.1.2\ldots n}\frac{d^{m+n}F^{m+n}\Phi}{dx^{m}dy^{n}},\]
où \(z\) est une racine de l'équation
\[\mathcal{F}(z)=z-F(x+az,y+bz)=0,\]
en y changeant, comme plus haut, \(a\) et \(b\) en \(\frac{a}{2}\), \(\frac{b}{2}\). Si l'on prend
\[\begin{aligned} F(x,y)&=x^{2}+y^{2}-1, \\ \Phi(x,y)&=(x^{2}+y^{2}-1)^{\frac{1}{2}}, \end{aligned}\]
on retrouvera d'abord la même équation en \(z\), savoir:
\[\frac{1}{4}Gz^{2}-Hz+K=0,\]
en faisant, pour abréger,
\[\begin{aligned} G&=a^{2}+b^{2}, \\ H&=1-ax-by, \\ K&=x^{2}+y^{2}-1. \end{aligned}\]
Nous en tirerons
\[z=2\frac{H-\sqrt{H^{2}-GK}}{G},\]
de sorte qu'ayant évidemment
\[\Phi\left(x+\frac{az}{2},y+\frac{bz}{2}\right)=\sqrt{z},\]
on en conclura par un calcul facile
\[\begin{aligned} &\frac{\Phi\left(x+\frac{az}{2},y+\frac{bz}{2}\right)}{\mathcal{F}'(z)} \\ &\quad=\frac{\sqrt{z}}{\sqrt{H^{2}-GK}}=\frac{1}{\sqrt{G}}\left[\left(H-\sqrt{GK}\right)^{-\frac{1}{2}}-\left(H+\sqrt{GK}\right)^{-\frac{1}{2}}\right]. \end{aligned}\]
Mais, d'après les valeurs de \(G\), \(H\), \(K\), cette expression est précisément \NFolio{HM65}{342}\[\frac{(1-P)^{-\frac{1}{2}}-(1-Q)^{-\frac{1}{2}}}{\sqrt{a^{2}+b^{2}}},\]
et l'ensemble homogène des termes de degré \(k\) en \(a\) et \(b\) sera donné par le développement des puissances fractionnaires sous cette forme
\[\frac{1.3.5\ldots 2k+1}{2.4.6\ldots 2k+2}\frac{P^{k+1}-Q^{k+1}}{\sqrt{a^{2}+b^{2}}},\]
de sorte qu'en posant \(k=m+n\), on a
\[\begin{aligned} &\frac{1.3.5\ldots 2k+1}{2.4.6\ldots 2k+2}\frac{P^{k+1}-Q^{k+1}}{\sqrt{a^{2}+b^{2}}} \\ &\quad=\sum\frac{a^{m}b^{n}}{1.2\ldots m.1.2\ldots n.2^{m+n}}\frac{d^{m+n}(x^{2}+y^{2}-1)^{m+n+\frac{1}{2}}}{dx^{m}dy^{n}}, \end{aligned}\]
et, par conséquent, ce résultat auquel nous voulions parvenir,
\[\begin{aligned} \frac{P^{k+1}-Q^{k+1}}{2i\sqrt{a^{2}+b^{2}}}={}&\sum\frac{n+1.n+2\ldots n+m}{1.2\ldots n}\Sic{126} \\ &\times\frac{(m+n+1)(-1)^{m+n}a^{m}b^{n}}{1.3.5\ldots 2(m+n)+1}\frac{d^{m+n}(1-x^{2}-y^{2})^{m+n+\frac{1}{2}}}{dx^{m}dy^{n}}. \end{aligned}\]
On en tire, pour le coefficient de \(a^{m}b^{n}\) dans le développement de la fonction proposée, l'expression du polynome \(\mathcal{U}_{m,n}\) qu'il s'agissait de démontrer, savoir:
\[\begin{aligned} \mathcal{U}_{m,n}={}&\frac{n+1.n+2\ldots n+m}{1.2\ldots n}\Sic{127} \\ &\times\frac{(m+n+1)(-1)^{m+n}}{1.3.5\ldots 2(m+n)+1}\frac{d^{m+n}(1-x^{2}-y^{2})^{m+n+\frac{1}{2}}}{dx^{m}dy^{n}}. \end{aligned}\]
En partant maintenant de cette expression et considérant le développement d'une fonction quelconque sous la forme
\[F(x,y)=\sum A_{m,n}\mathcal{V}_{m,n},\]
on obtiendra évidemment à l'égard de l'intégrale
\[\int\int dxdyF(x,y)\mathcal{U}_{m,n},\] \NFolio{HM65}{343}prise entre les limites
\[x^{2}+y^{2}\leqq 1,\]
ainsi que sur les propriétés de la courbe \(\mathcal{U}_{m,n}=0\), les mêmes conséquences que précédemment; je ne m'y arrêterai pas, pour abréger, et je terminerai par une dernière remarque sur les polynomes \(U_{m,n}\) et \(V_{m,n}\).

\Head{X.}
Les dérivées des divers ordres de l'exponentielle \(e^{-\varphi(x,y,z,\ldots)}\), dans laquelle \(\varphi(x,\penalty300 y,\penalty300 z,\penalty300 \ldots)\) désigne une forme quadratique, conduisent, comme on l'a vu, à un mode de développement d'une fonction quelconque, où les variables peuvent recevoir toutes les valeurs de \(-\infty\) à \(+\infty\). Or, un pareil mode de développement peut être obtenu comme conséquence de ces formules
\[F(x,y)=\sum A_{m,n}V_{m,n}=\sum B_{m,n}U_{m,n},\]
et de celles où l'on emploie \(\mathcal{V}_{m,n}\) et \(\mathcal{U}_{m,n}\), et en supposant \(x\) et \(y\) limités par la condition
\[x^{2}+y^{2}\leqq 1.\]

Considérons en effet la substitution
\[x=\frac{\xi}{\sqrt{1+\xi^{2}+\eta^{2}}},\quad y=\frac{\eta}{\sqrt{1+\xi^{2}+\eta^{2}}};\]
on en déduit
\[1-x^{2}-y^{2}=\frac{1}{1+\xi^{2}+\eta^{2}},\]
d'où résulte que les nouvelles variables pourront s'étendre de \(-\infty\) à \(+\infty\), et l'on est amené par là à rechercher ce que deviennent en fonction de \(\xi\) et \(\eta\) les polynomes \(U_{m,n}\) et \(V_{m,n}\). Si l'on fait
\[\begin{aligned} U_{m,n}&=R_{m,n}(1+\xi^{2}+\eta^{2})^{-\frac{m+n}{2}}, \\ V_{m,n}&=S_{m,n}(1+\xi^{2}+\eta^{2})^{-\frac{m+n}{2}}, \end{aligned}\]
on voit tout d'abord que les quantités \(R_{m,n}\), \(S_{m,n}\) sont rationnelles, \NFolio{HM65}{344}entières et du degré \(m+n\) en \(\xi\) et \(\eta\); ainsi on aura
\[\begin{aligned} R_{0,0}&=1, & R_{3,0}&=\frac{1}{2}(2\xi^{3}-3\xi), \\ R_{1,0}&=\xi, & R_{2,1}&=\frac{3}{2}(2\xi^{2}\eta-\eta), \\ R_{0,1}&=\eta, & R_{1,2}&=\frac{3}{2}(2\eta^{2}\xi-\xi), \\ R_{2,0}&=\frac{1}{2}(2\xi^{2}-1), & R_{0,3}&=\frac{1}{2}(2\eta^{3}-3\eta), \\ R_{1,1}&=2\xi\eta, & R_{4,0}&=\frac{1}{8}(8\xi^{4}-24\xi^{2}+3), \\ R_{0,2}&=\frac{1}{2}(2\eta^{2}-1), & &\ldots, \\ S_{0,0}&=1, & S_{3,0}&=4(\xi^{3}-\eta^{2}\xi-\xi), \\ S_{1,0}&=2\xi, & S_{2,1}&=4(5\xi^{2}\eta-\eta^{3}-\eta), \\ S_{0,1}&=2\eta, & S_{1,2}&=4(5\eta^{2}\xi-\xi^{3}-\xi), \\ S_{2,0}&=3\xi^{2}-\eta^{2}-1, & S_{0,3}&=4(\eta^{3}-\xi\eta^{2}\Sic{128}-\eta), \\ S_{1,1}&=8\xi\eta, & S_{4,0}&=5\xi^{4}-10\xi^{2}\eta^{2}+\eta^{4}-10\xi^{2}+2\eta^{2}+1, \\ S_{0,2}&=3\eta^{2}-\xi^{2}-1, & &\ldots \end{aligned}\]

Mais, pour en reconnaître la nature, revenons aux équations de définition
\[\begin{gathered}{} [1-2ax-2by+a^{2}(1-y^{2})+2abxy+b^{2}(1-x^{2})]^{-\frac{1}{2}}=\sum a^{m}b^{n}U_{m,n}, \\ (1-2ax-2by+a^{2}+b^{2})^{-1}=\sum a^{m}b^{n}V_{m,n}. \end{gathered}\]

En posant dans la première
\[\begin{aligned} x&=\frac{\xi}{\sqrt{1+\xi^{2}+\eta^{2}}}, & y&=\frac{\eta}{\sqrt{1+\xi^{2}+\eta^{2}}}, \\ a&=\alpha\sqrt{1+\xi^{2}+\eta^{2}}, & b&=\beta\sqrt{1+\xi^{2}+\eta^{2}}, \end{aligned}\]
elle prendra cette forme
\[[1-2\alpha\xi-2\beta\eta+\alpha^{2}(\xi^{2}+1)+2\alpha\beta\xi\eta+\beta^{2}(\eta^{2}+1)]^{-\frac{1}{2}}=\sum\alpha^{m}\beta^{n}R_{m,n};\]
par conséquent, \(R_{m,n}\), comme on le reconnaît aisément, ne contient que le seul terme \(\xi^{m}\eta^{n}\) du degré \(m+n\); c'est la propriété caractéristique de \(V_{m,n}\) qui a été transportée ainsi par le changement de variables au polynome \(U_{m,n}\).

\NFolio{HM65}{345}Faisons dans la seconde équation
\[\begin{aligned} x&=\frac{\xi}{\sqrt{1+\xi^{2}+\eta^{2}}}, & y&=\frac{\eta}{\sqrt{1+\xi^{2}+\eta^{2}}}, \\ a&=\frac{\alpha}{\sqrt{1+\xi^{2}+\eta^{2}}}, & b&=\frac{\beta}{\sqrt{1+\xi^{2}+\eta^{2}}}; \end{aligned}\]
elle deviendra
\[(1+\xi^{2}+\eta^{2})[1+(\xi-\alpha)^{2}+(\eta-\beta)^{2}]^{-1}=\sum\alpha^{m}\beta^{n}S_{m,n}(1+\xi^{2}+\eta^{2})^{-(m+n)},\]
et l'on en conclut cette expression qui nous rapproche de la forme analytique de \(U_{m,n}\), savoir:
\[S_{m,n}=(-1)^{m+n}\frac{(1+\zeta^{2}+\eta^{2})^{m+n+1}}{1.2\ldots m.1.2\ldots n}\Sic{129}\frac{d^{m+n}(1+\xi^{2}+\eta^{2})^{-1}}{d\xi^{m}d\eta^{n}}.\]

En posant
\[\mathcal{V}_{m,n}=\mathcal{S}_{m,n}(1+\xi^{2}+\eta^{2})^{-\frac{m+n}{2}},\]
on obtiendra semblablement
\[\mathcal{S}_{m,n}=(-1)^{m+n}\frac{(1+\xi^{2}+\eta^{2})^{m+n+\frac{3}{2}}}{1.2\ldots m.1.2\ldots n}\frac{d^{m+n}(1+\xi^{2}+\eta^{2})^{-\frac{3}{2}}}{d\xi^{m}d\eta^{n}}.\]

A l'aide de cette forme, en raisonnant comme je l'ai fait précédemment, on établit que les équations
\[S_{m,n}=0,\quad \mathcal{S}_{m,n}=0\]
admettent toujours \(m\) racines réelles considérées par rapport à \(\xi\) et \(n\) racines réelles par rapport à \(\eta\). Sous la condition \(\xi>\cot\frac{\pi}{n+1}\Sic{130}\), l'équation \(S_{m,n}=0\) a même toutes ses racines réelles par rapport à \(\eta\) \Fn{Cette affirmation ne paraît pas exacte, comme le montre le cas particulier de \(m=2\), \(n=1\). E. P.}. Mais je ne m'arrêterai pas à l'étude des polynomes \(R_{m,n}\), \(S_{m,n}\), ayant voulu seulement indiquer encore un exemple du genre d'expression donné par Jacobi aux fonctions de Legendre. C'est en 1826, dans le second volume du \emph{Journal de Crelle}, que ce grand géomètre a établi la relation
\[X_{n}=\frac{1}{1.2\ldots n.2^{n}}\frac{d^{n}(x^{2}-1)^{n}}{dx^{n}}.\] \NFolio{HM65}{346}Mais bien avant, et dès 1815, un homme du mérite le plus distingué et dont la mémoire est restée chère à ses nombreux amis, M. Olinde Rodrigues, y était parvenu dans une thèse, \emph{Sur l'attraction des sphéroïdes}, présentée à la Faculté des Sciences de Paris. Cette thèse contient encore la relation remarquable
\[\frac{1}{1.2\ldots m-p}\frac{d^{m-p}(x^{2}-1)^{m}}{dx^{m-p}}=\frac{(x^{2}-1)^{p}}{1.2\ldots m+p}\frac{d^{m+p}(x^{2}-1)^{m}}{dx^{m+p}},\]
donnée également par Jacobi dans le même Mémoire, et qui joue un rôle important dans la théorie des fonctions \(Y_{n}\). A l'égard des polynomes \(U_{m,n}\) la propriété analogue n'a pas une forme aussi simple. On l'obtiendrait en partant de l'équation suivante, facile à démontrer,
\[\begin{aligned} &\frac{1}{1.2\ldots n-p.1.2\ldots m-q}\frac{d^{m+n-p-q}(xy-1)^{m+n}}{dx^{n-p}dy^{m-q}} \\ &\quad=\frac{(xy-1)^{p+q}}{1.2\ldots m+p.1.2\ldots n+q}\frac{d^{m+n+p+q}(xy-1)^{m+n}}{dx^{m+q}dy^{n+q}}\Sic{131}, \end{aligned}\]
et remplaçant les quantités \(x\) et \(y\) par \(x+y\sqrt{-1}\), \(x-y\sqrt{-1}\); mais ce changement de variables donnerait un résultat un peu compliqué, et je ne m'y arrêterai pas.

\selectlanguage{french}\frenchspacing\NoAutoSpacing
\UnitStart{13}{No. 13}{13. Irrationalité de e (1873)}
\Source{\emph{Report of the British Association} 43 (1873), pp.~22--23; \emph{\OE uvres}~III, pp.~127--130}
\PaperTitle{\NFolio{HM73a}{127}SUR L'IRRATIONALITÉ DE LA BASE DES LOGARITHMES HYPERBOLIQUES.}
\Center{\emph{Report of the British Association for Advancement of Science} (\(43^{\text{th}}\Sic{132}\) meeting, p. 22-23, 1873).}
On reconnaîtra volontiers que, dans le domaine mathématique, la possession d'une vérité importante ne devient complète et définitive qu'autant qu'on a réussi à l'établir par plus d'une méthode.

A cet égard la théorie des fonctions elliptiques offre un exemple célèbre, présent à tous les esprits, mais qui est loin d'être unique dans l'Analyse.

Je citerai encore le théorème de Sturm, resté comme enveloppé d'une sorte de mystère jusqu'à la mémorable découverte de M. Sylvester, qui a ouvert, pour pénétrer au cœur de la question, une voie plus facile et plus féconde que celle du premier inventeur. Telles sont encore, dans l'Arithmétique supérieure, les lois de réciprocité entre deux nombres premiers, auxquelles est attaché le nom à jamais illustre d'Eisenstein. Mais dans cette même science et pour des questions du plus haut intérêt, comme la détermination du nombre des classes de formes quadratiques de même invariant, on a été moins heureux, et jusqu'ici le mérite de la première découverte est resté sans partage à Dirichlet. Enfin, et pour en venir à l'objet de cette Note, je citerai encore dans le champ de l'Arithmétique, la proposition de Lambert sur l'irrationalité du rapport de la circonférence au diamètre, et des puissances de la base des logarithmes hyperboliques. Ayant été récemment conduit à m'occuper de ce dernier nombre, j'ai l'honneur de soumettre à la réunion \NFolio{HM73a}{128}de l'Association Britannique une démonstration nouvelle du théorème de Lambert, où n'intervient plus le Calcul intégral, et qui, je l'espère, paraîtra entièrement élémentaire. Je pars simplement de la série
\[e^{x}=1+\frac{x}{1}+\frac{x^{2}}{1.2}+\ldots+\frac{x^{n}}{1.2\ldots n}+\ldots,\]
et posant pour un instant
\[F(x)=1+\frac{x}{1}+\frac{x^{2}}{1.2}+\ldots+\frac{x^{n}}{1.2\ldots n},\]
ce qui permet d'écrire
\[\frac{e^{x}-F(x)}{x^{n+1}}=\frac{1}{1.2\ldots n+1}+\frac{x}{1.2\ldots n+2}+\ldots=\sum\frac{x^{k}}{1.2\ldots n+k+1},\]
il suffira, comme on va voir, de prendre les dérivées d'ordre \(n\) des deux membres de cette relation. Effectivement, on obtient d'abord
\[D_{x}^{n}\frac{e^{x}}{x^{n+1}}=\frac{e^{x}\Phi(x)}{x^{2n+1}},\]
où \(\Phi(x)\) est un polynome à coefficients entiers du degré \(n\), dont il n'est aucunement nécessaire d'avoir l'expression qu'il serait d'ailleurs aisé de former. Nous remarquerons ensuite, à l'égard du terme \(\frac{F(x)}{x^{n+1}}\), que la différentiation, effectuée \(n\) fois de suite, fait disparaître les dénominateurs des coefficients, de sorte qu'il vient
\[D_{x}^{n}\frac{F(x)}{x^{n+1}}=\frac{\Phi_{1}(x)}{x^{2n+1}},\]
\(\Phi_{1}(x)\) étant un polynome dont tous les coefficients sont des nombres entiers. De la relation proposée, nous tirons donc la suivante:
\[\frac{e^{x}\Phi(x)-\Phi_{1}(x)}{x^{2n+1}}=\sum_{0}^{\infty}{}_{k}\frac{(k+1)(k+2)\ldots(k+n)x^{k}}{1.2\ldots k+2n+1},\]
ou bien sous une autre forme
\[\begin{aligned} e^{x}\Phi(x)-\Phi_{1}(x)&=x^{2n+1}\sum\frac{(k+1)(k+2)\ldots(k+n)x^{k}}{1.2\ldots k+2n+1} \\ &=\frac{x^{2n+1}}{1.2\ldots n}\sum\frac{(k+1)(k+2)\ldots(k+n)x^{k}}{n+1.n+2\ldots k+2n+1}. \end{aligned}\]

\NFolio{HM73a}{129}Or je dis qu'en faisant croître \(n\), le second membre qui jamais ne peut s'évanouir deviendra plus petit que toute grandeur donnée. Il en est effectivement ainsi du facteur \(\frac{x^{2n+1}}{1.2\ldots n}\), et d'autre part, la série infinie \(\sum\frac{(k+1)(k+2)\ldots(k+n)x^{k}}{n+1.n+2\ldots k+2n+1}\) étant mise sous la forme \(\sum\frac{1.2\ldots k+n}{n+1.n+2\ldots k+2n+1}\frac{x^{k}}{1.2\ldots k}\), on reconnaît qu'elle a pour limite supérieure \(e^{x}=\sum\frac{x^{k}}{1.2\ldots k}\), car le facteur
\[\frac{1.2\ldots k+n}{n+1.n+2\ldots k+2n+1}\]
est inférieur à l'unité.

De là résulte qu'en supposant \(x\) un nombre entier, \(e^{x}\) ne peut être une quantité commensurable \(\frac{b}{a}\); car on aurait
\[e^{x}\Phi(x)-\Phi_{1}(x)=\frac{b\Phi(x)-a\Phi_{1}(x)}{a},\]
et cette fraction dont le numérateur est essentiellement entier, d'après ce qui a été établi à l'égard des polynomes \(\Phi(x)\) et \(\Phi_{1}(x)\), ne peut, sans être nulle, descendre au-dessous de \(\frac{1}{a}\).

L'expression découverte par Lambert
\[\frac{e^{x}-e^{-x}}{e^{x}+e^{-x}}=\frac{x}{1+\frac{x^{2}}{3+\ddots,}}\]
que j'évite ainsi d'employer, n'en reste pas moins un résultat du plus grand prix et qui ouvre la voie à des recherches curieuses et intéressantes. En supposant par exemple \(x=2\), on peut présumer qu'il restera quelque chose, de la série si simple des fractions intégrantes ayant pour numérateurs le nombre constant 4, dans la fraction continue ordinaire équivalente, dont les numérateurs seraient l'unité.

En effet, il paraît que, de distance en distance, viennent alors s'offrir des quotients incomplets continuellement croissants. C'est du moins ce qu'indique le résultat suivant, dû à M. G. Forestier, ingénieur des Ponts et Chaussées, à Rochefort.

\NFolio{HM73a}{130}Prenant l'expression que nous avons en vue, à partir du terme où les fractions intégrantes sont inférieures à \(\frac{1}{2}\), c'est-à-dire la quantité
\[\frac{4}{9+\frac{4}{11+\frac{4}{13+\ddots.}}}\]

M. Forestier a trouvé pour la fraction continue ordinaire équivalente
\[\frac{1}{q+\frac{1}{q'+\frac{1}{q''+\ddots,}}}\]
la série suivante, des quotients incomplets, \(q\), \(q'\), \(q''\), \(\ldots\), à savoir: 2, 2, 1, 20, 1, 10, 19, 1, 2, 11, 7, 1, 3, 1, 5, 1, 1, 1, 20, 3, 1, 3, 67, 2, 2, 3, 1, 5, 1, 3, 3, 147, \(\ldots\).

Or, on y voit figurer les termes 19, 20, 67, 147, qui semblent justifier cette prévision \Fn{Les nombres indiqués ne sont pas exacts. M. Bourget, ayant exécuté deux fois les calculs, a trouvé la suite 2, 2, 1, 20, 1, 10, 19, 1, 3, 1, 2, 2, 2, 70, 18, 1, 1, 1, 2, 1, 2, 1, 1, 3, 2, 5, 1, 2, 35, 1, 14, 4, \(\ldots\). E. P.}.

\selectlanguage{french}\frenchspacing\NoAutoSpacing
\UnitStart{14}{No. 14}{14. Lettre à Gordan (1873)}
\Source{\emph{J.~reine angew.\ Math.} 76 (1873), pp.~303--311; \emph{\OE uvres}~III, pp.~135--145}
\PaperTitle{\NFolio{HM73a}{135}EXTRAIT D'UNE LETTRE DE M. Ch. HERMITE A M. Paul GORDAN, SUR L'EXPRESSION \(U\sin x+V\cos x+W\).}
\Center{\emph{Journal de Crelle}, t. 76, p. 303-312.}
\(\ldots\) En attendant, c'est des fractions continues algébriques que je prends la liberté de vous entretenir, ou plutôt d'une extension de cette théorie, ayant cherché le système des polynomes entiers en \(x\), \(U\), \(V\), \(W\), tels que le développement de l'expression à trois termes
\[U\sin x+V\cos x+W\]
commence par la plus haute puissance possible de la variable. Ces polynomes forment une série doublement infinie, ainsi que pouvait le faire présumer l'analogie avec la théorie arithmétique des minima successifs de la quantité
\[x+ay+bz,\]
où \(a\) et \(b\) sont des constantes numériques, \(x\), \(y\), \(z\) des nombres entiers. Ces minima s'obtiennent, en effet, par la réduction continuelle de la forme quadratique ternaire:
\[(x+ay+bz)^{2}+\frac{y^{2}}{\alpha}+\frac{z^{2}}{\beta},\]
où entrent deux indéterminées \(\alpha\) et \(\beta\) auxquelles doivent être attribuées toutes les valeurs de zéro à l'infini. La première série \NFolio{HM73a}{136}conduira à la fraction continue de Lambert:
\[\operatorname{tang}x=\frac{x}{1-\frac{x^{2}}{3-\frac{x^{2}}{5-\ddots}}}\]
et s'obtient ainsi.

Soit
\[A=\sin x,\]
puis successivement
\[\begin{aligned} A_{1}&=\int_{0}^{x}Axdx=\sin x-x\cos x, \\ A_{2}&=\int_{0}^{x}A_{1}xdx=(3-x^{2})\sin x-3x\cos x, \\ A_{3}&=\int_{0}^{x}A_{2}xdx=(15-6x^{2})\sin x-(15x-x^{3})\cos x, \\ &\ldots, \end{aligned}\]
et, en général,
\[A_{n+1}=\int_{0}^{x}A_{n}xdx.\]

Les formules élémentaires
\[\begin{aligned} \int\cos xF(x)dx&=\sin x\mathfrak{f}(x)+\cos x\mathfrak{f}'(x), \\ \int\sin xF(x)dx&=\sin x\mathfrak{f}'(x)-\cos x\mathfrak{f}(x), \end{aligned}\]
où l'on suppose \(F(x)\) un polynome entier et
\[\mathfrak{f}(x)=F(x)-F''(x)+F^{IV}(x)-\ldots,\]
montrent que \(A_{n}\) est de la forme \(U\sin x+V\cos x\), \(U\) et \(V\) étant des polynomes entiers dont l'un est du degré \(n\) et l'autre du degré \(n-1\). En second lieu, si l'on part du développement en série:
\[A=\sin x=x-\frac{x^{3}}{2.3}+\frac{x^{5}}{2.3.4.5}-\ldots,\]
on en conclura aisément
\[A_{n}=\frac{x^{2n+1}}{1.3.5\ldots 2n+1}-\frac{x^{2n+3}}{1.2.3.5\ldots 2n+3}+\ldots\] \NFolio{HM73a}{137}ou encore
\[A_{n}=x^{2n+1}\sum_{0}{}_{k}\frac{1}{(2k+1)(2k+3)\ldots(2k+2n+1)}\frac{(-1)^{k}x^{2k}}{1.2.3\ldots 2k}.\]
Le premier terme de cette série étant en \(x^{2n+1}\), vous voyez que \(U\) et \(V\) sont bien les polynomes qui résultent de la théorie des fractions continues. Mais on peut y parvenir par une autre voie.

Soit
\[\mathfrak{U}=\frac{\sin x}{x},\]
puis successivement
\[\begin{aligned} \mathfrak{U}_{1}&=-\frac{1}{x}\frac{d\mathfrak{U}}{dx}=\frac{\sin x-x\cos x}{x^{3}}, \\ \mathfrak{U}_{2}&=-\frac{1}{x}\frac{d\mathfrak{U}_{1}}{dx}=\frac{(3-x^{2})\sin x-3x\cos x}{x^{5}}, \\ \mathfrak{U}_{3}&=-\frac{1}{x}\frac{d\mathfrak{U}_{2}}{dx}=\frac{(15-6x^{2})\sin x-(15x-x^{3})\cos x}{x^{7}}, \end{aligned}\]
et, en général,
\[\mathfrak{U}_{n+1}=-\frac{1}{x}\frac{d\mathfrak{U}_{n}}{dx}.\]

On reconnaît immédiatement qu'on aura
\[\mathfrak{U}_{n}=\frac{U\sin x+V\cos x}{x^{2n+1}},\]
\(U\) et \(V\) étant encore des polynomes dont l'un est de degré \(n\) et l'autre de degré \(n-1\); on obtient aussi facilement la série
\[\mathfrak{U}_{n}=\frac{1}{1.3.5\ldots 2n+1}-\frac{x^{2}}{2.3.5\ldots 2n+3}+\ldots.\]
Il s'ensuit que
\[\mathfrak{U}_{n}=\frac{A_{n}}{x^{2n+1}};\]
et, par conséquent,
\[\frac{A_{n+1}}{x^{2n+3}}=-\frac{1}{x}\frac{d}{dx}\left(\frac{A_{n}}{x^{2n+1}}\right),\]
c'est-à-dire
\[A_{n+1}=(2n+1)A_{n}-\frac{dA_{n}}{dx}x;\] \NFolio{HM73a}{138}mais
\[\frac{dA_{n}}{dx}=A_{n-1}x,\]
et nous parvenons entre trois termes consécutifs à la relation
\[A_{n+1}=(2n+1)A_{n}-A_{n-1}x^{2}.\]
De là se tire la fraction continue de Lambert, et l'équation différentielle des transcendantes de Bessel. Il suffit, en effet, d'observer que
\[A_{n-1}=\frac{1}{x}\frac{dA_{n}}{dx},\quad A_{n-2}=\frac{1}{x^{2}}\left(\frac{d^{2}A_{n}}{dx^{2}}-\frac{1}{x}\frac{dA_{n}}{dx}\right)\]
pour passer de l'égalité
\[A_{n}=(2n-1)A_{n-1}-A_{n-2}x^{2}\]
à cette équation si connue
\[\frac{d^{2}A_{n}}{dx^{2}}-\frac{2n}{x}\frac{dA_{n}}{dx}+A_{n}=0,\]
dont une seconde solution est donnée comme il est aisé de le voir par la formule
\[A_{n}=U\cos x-V\sin x.\]

Je vais maintenant sortir du domaine des fractions continues, et définir une seconde série de polynomes \(U\), \(V\), \(W\), en posant
\[B_{n}=\int_{0}^{x}A_{n}dx,\]
puis successivement une troisième, une quatrième, etc., par les relations semblables
\[C_{n}=\int_{0}^{x}B_{n}dx,\quad D_{n}=\int_{0}^{x}C_{n}dx,\quad \ldots.\]
Les formules déjà employées
\[\begin{aligned} \int\cos xF(x)dx&=\sin x\mathfrak{f}(x)+\cos x\mathfrak{f}'(x), \\ \int\sin xF(x)dx&=\sin x\mathfrak{f}'(x)-\cos x\mathfrak{f}(x) \end{aligned}\] \NFolio{HM73a}{139}donnent la composition de ces quantités, et montrent qu'en désignant par \(P_{n}\) le terme général de la série de rang \(p\), on aura
\[P_{n}=U\sin x+V\cos x+W,\]
\(U\) et \(V\) étant des polynomes entiers, l'un du degré \(n\), l'autre du degré \(n-1\), et \(W\) de degré \(p-1\Sic{133}\). Or le développement
\[P_{n}=x^{2n+p}\sum_{0}{}_{k}\frac{(2k+2)(2k+4)\ldots(2k+2n)(-1)^{k}x^{2k}}{1.2.3\ldots 2k+2n+p},\]
dont le premier terme est de degré \(2n+p\), a bien la forme voulue. Ces mêmes quantités peuvent s'obtenir d'une autre manière comme il suit. Posons, suivant que \(p\) est pair ou impair,
\[\mathfrak{P}=\frac{(-1)^{\frac{1}{2}p}}{x^{p}}\left[\cos x-1+\frac{x^{2}}{1.2}-\frac{x^{4}}{1.2.3.4}+\ldots+(-1)^{\frac{1}{2}p}\frac{x^{p-2}}{1.2\ldots p-2}\right]\]
ou bien
\[\mathfrak{P}=\frac{(-1)^{\frac{p-1}{2}}}{x^{p}}\left[\sin x-x+\frac{x^{3}}{1.2.3}-\ldots+(-1)^{\frac{p-1}{2}}\frac{x^{p-2}}{1.2\ldots p-2}\right]\]
et faisons successivement
\[\mathfrak{P}_{1}=-\frac{1}{x}\frac{d\mathfrak{P}}{dx},\quad \mathfrak{P}_{2}=-\frac{1}{x}\frac{d\mathfrak{P}_{1}}{dx},\quad \ldots,\quad \mathfrak{P}_{n+1}=-\frac{1}{x}\frac{d\mathfrak{P}_{n}}{dx}.\]

Cette loi de formation donne très facilement le développement en série de \(\mathfrak{P}_{n}\), en partant du développement de \(\mathfrak{P}\), à savoir
\[\mathfrak{P}=\frac{1}{1.2\ldots p}-\frac{x^{2}}{1.2\ldots p+2}+\frac{x^{4}}{1.2\ldots p+4}\Sic{134}\ldots.\]
On retrouve ainsi
\[\mathfrak{P}_{n}=\sum_{0}{}_{k}\frac{(2k+2)(2k+4)\ldots(2k+2n)(-1)^{k}x^{2k}}{1.2.3\ldots 2k+2n+p},\]
ce qui conduit à la relation
\[\mathfrak{P}_{n}=\frac{P_{n}}{x^{2n+p}},\]
d'où l'on tire, comme pour les quantités \(A_{n}\), celle-ci:
\[P_{n+1}=(2n+p)P_{n}-\frac{dP_{n}}{dx}x.\] \NFolio{HM73a}{140}Mais la dérivée \(\frac{dP_{n}}{dx}\) est le \(n^{\text{ième}}\) terme de la \((p-1)^{\text{ième}}\) série; faisant donc
\[p=2, 3, 4, \ldots,\]
nous aurons successivement
\[\begin{aligned} B_{n+1}&=(2n+2)B_{n}-A_{n}x, \\ C_{n+1}&=(2n+3)C_{n}-B_{n}x, \\ D_{n+1}&=(2n+4)D_{n}-C_{n}x, \\ \hdotsfor{2} \end{aligned}\]
J'ai calculé par ces formules et celles qui concernent \(A_{n}\) les valeurs suivantes:
\[\begin{aligned} A_{1}&=\sin x-x\cos x, \\ A_{2}&=(3-x^{2})\sin x-3x\cos x, \\ A_{3}&=(15-6x^{2})\sin x-(15x-x^{3})\cos x, \\ A_{4}&=(105-45x^{2}+x^{4})\sin x-(105x-10x^{3})\cos x, \\ A_{5}&=(945-420x^{2}+15x^{4})\sin x-(945x-105x^{3}+x^{5})\cos x, \\ &\ldots, \\ B_{0}&=-\cos x+1, \\ B_{1}&=-x\sin x-2\cos x+2, \\ B_{2}&=-5x\sin x-(8-x^{2})\cos x+8, \\ B_{3}&=-(33x-x^{3})\sin x-(48-9x^{2})\cos x+48, \\ B_{4}&=-(279x-14x^{3})\sin x-(384-87x^{2}+x^{4})\cos x+384, \\ B_{5}&=-(2895x-185x^{3}+x^{5})\sin x-(3840-975x^{2}+20x^{4})\cos x+3840, \\ &\ldots, \\ C_{0}&=-\sin x+x, \\ C_{1}&=-3\sin x+x\cos x+2x, \\ C_{2}&=-(15-x^{2})\sin x+7x\cos x+8x, \\ C_{3}&=-(105-12x^{2})\sin x+(57x-x^{3})\cos x+48x, \\ C_{4}&=-(945-141x^{2}+x^{4})\sin x+(561x-18x^{3})\cos x+384x, \\ &\ldots, \\ D_{0}&=\cos x-1+\frac{x^{2}}{2}, \\ D_{1}&=x\sin x+4\cos x+x^{2}-4, \\ D_{2}&=9x\sin x+(24-x^{2})\cos x+4x^{2}-24, \\ D_{3}&=(87x-x^{3})\sin x+(192-15x^{2})\cos x+24x^{2}-192, \\ &\ldots \end{aligned}\]

\NFolio{HM73a}{141}C'est maintenant, Monsieur, que se présente une question arithmétique d'un grand intérêt. Supposons \(x=i\), en faisant pour abréger
\[h=\frac{\sin i}{i}=\frac{e-e^{-1}}{2},\quad h'=\cos i=\frac{e+e^{-1}}{2};\]
la quantité
\[P_n=U\sin x+V\cos x+W\]
prendra la forme suivante,
\[i^{2n+p}(uh+vh'+w),\]
où \(u\) et \(v\) sont toujours des nombres entiers, \(w\) pouvant être fractionnaire, mais devenant également entier quand \(n\) croît au delà d'une certaine limite. On a, en effet,
\[W=-(-1)^{\frac{1}{2}p}\sum\frac{(p-k)(p-k+2)\ldots(p-k+2n-2)(-1)^{\frac{1}{2}k}x^k}{1.2.3\ldots k},\]
en supposant \(k=0,\penalty300  2,\penalty300  4,\penalty300  \ldots,\penalty300  p-2\), si \(p\) est pair, et
\[W=(-1\Sic{135})^{\frac{p-1}{2}}\sum\frac{(p-k)(p-k+2)\ldots(p-k+2n-2)(-1)^{\frac{k-1}{2}}x^k}{1.2.3\ldots k},\]
en faisant \(k=1,\penalty300  3,\penalty300  5,\penalty300  \ldots,\penalty300  p-2\), si \(p\) est impair; or, dans les deux cas, il est visible que le coefficient
\[\frac{(p-k)(p-k+2)\ldots(p-k+2n-2)}{1.2.3\ldots k}\]
finit par devenir entier. Cela posé, les divers systèmes des nombres
\[x=u,\quad y=v,\quad z=w\]
donneront-ils des minima de la fonction linéaire \(xh+yh'+z\)?

Vous connaissez la découverte mémorable de Dirichlet sur les minima des fonctions linéaires, à un nombre quelconque d'indéterminées; en arithmétique elle me semble, si je puis dire, aussi importante que la théorie des fonctions elliptiques pour l'Analyse. Mais, tandis que les fractions continues sont d'un emploi usuel, les applications numériques des théorèmes de Dirichlet restent comme impossibles, et à cet égard je reconnais n'avoir encore guère avancé la question, en déduisant ces théorèmes de la considération des \NFolio{HM73a}{142}formes quadratiques. Me plaçant toutefois en ce moment à mon point de vue, j'envisage les minima de la forme
\[f=(xh+yh'+z)^2+\frac{x^2}{\alpha}+\frac{y^2}{\beta},\]
où \(\alpha\) et \(\beta\) sont positifs et dont l'invariant est \(D=\frac{1}{\alpha\beta}\). Ces minima satisfont à la condition \(f\leqq\sqrt{2D}\Sic{136}\); or le produit \((hx+h'y+z)^2\frac{x^2}{\alpha}\frac{y^2}{\beta}\) a pour maximum \(\left(\frac{f}{3}\right)^3\), d'où cette relation indépendante de \(\alpha\) et \(\beta\), savoir:
\[(hx+h'y+z)xy<\sqrt{\frac{2}{27}}.\]

En appliquant ce critérium aux nombres donnés par les quantités \(B_n\), on reconnaît immédiatement qu'ils ne peuvent convenir; mais dans les séries suivantes je trouve:
\[\begin{aligned} iC_2&=16h-7h'-8=\frac{1}{3.5.6.7}+\ldots, \\ D_2&=-9h+25h'-28=\frac{1}{3.5.6.7.8}+\ldots, \\ D_3&=-88h+207h'-216=-\frac{1}{3.5.7.8.9.10}-\ldots, \\ iE_3&=-333h+124h'-200\Sic{137}=\frac{1}{3.5.7.8.9.10.11}+\ldots, \\ F_3&=166h-501h'-578\Sic{138}=\frac{1}{3.5.7.8.9.10.11.12}+\ldots, \\ F_4&=2327h-6136h'-6736\Sic{139}=-\frac{1}{3.5.7.9.10.11.12.13.14}-\ldots, \\ \hdotsfor{2}, \end{aligned}\]
et vous voyez que la condition requise est complètement remplie, le calcul par logarithmes donnant dans le dernier cas
\[\frac{2327.6136}{3.5.7.9.10.11.12.13.14}=0,06006.\]

Mais je reviens à l'Algèbre, pour considérer les expressions rationnelles approchées de \(\sin x\) et \(\cos x\) données par deux équations telles que
\[A_n=0,\quad B_n=0\] \NFolio{HM73a}{143}ou bien
\[B_n=0,\quad C_n=0;\quad C_n=0,\quad D_n=0,\quad \ldots.\]
Dans le premier cas, par exemple, on trouve pour \(n=1, 2, 3\) ces valeurs:
\[\begin{aligned} \sin x&=\frac{2x}{2+x^2}=\frac{24x}{24+4x^2+x^4}=\frac{720x-48x^3}{720+72x^2+6x^4+x^6}, \\ \cos x&=\frac{2}{2+x^2}=\frac{24-8x^2}{24+4x^2+x^4}=\frac{720-288x^2}{720+72x^2+6x^4+x^6}, \end{aligned}\]
et, en général, il est aisé de voir qu'elles seront de la forme
\[\cos x=\frac{S}{R},\quad \sin x=\frac{T}{R},\]
\(R\), \(S\) et \(T\) étant des polynomes entiers dont les premiers renferment seulement des puissances paires et le troisième des puissances impaires de la variable. En déduisant d'abord des relations proposées
\[\cos x+i\sin x=\frac{S+iT}{R},\]
j'observe que, si l'on change \(x\) en \(-ix\), on se trouve amené à une expression entièrement réelle de l'exponentielle \(e^x\), par une fraction dont le dénominateur ne contient que des puissances paires. Sous ce point de vue plus simple, je remarque qu'en posant
\[\Phi(x)=a_0+a_1x^2+a_2x^4+\ldots+a_nx^{2n}\]
on peut, en général, disposer des coefficients \(a_0\), \(a_1\), \(\ldots\) de manière que le produit \(e^x\Phi(x)\) ordonné suivant les puissances croissantes de \(x\) manque des \(n\) termes en \(x^{n+p+1}\), \(x^{n+p+2}\), \(\ldots\), \(x^{2n+p}\), et soit de la forme
\[e^x\Phi(x)=\Pi(x)+\varepsilon x^{2n+p+1}+\varepsilon'x^{2n+p+2}+\ldots.\]
Il résulte qu'en faisant
\[\Pi_1(x)=\Pi(-x)\]
nous aurons, aux termes près de l'ordre \(2n+p+1\),
\[e^x=\frac{\Pi(x)}{\Phi(x)},\quad e^{-x}=\frac{\Pi_1(x)}{\Phi(x)},\] \NFolio{HM73a}{144}et il suffira de changer \(x\) en \(ix\) pour retrouver sous forme réelle les expressions que j'ai eues d'abord en vue
\[\cos x=\frac{S}{R},\quad \sin x=\frac{T}{R}.\]

Or, ces polynomes \(\Phi(x)\) et \(\Pi(x)\), dont la considération me semble indispensable pour approfondir la question arithmétique difficile que j'ai seulement touchée, s'obtiennent comme il suit.

J'applique la formule
\[\int F(t)e^{-tx}dt=-e^{-tx}\mathfrak{F}(t),\]
où \(F(t)\) est une fonction entière et \(\mathfrak{F}\) la quantité
\[\mathfrak{F}(t)=\frac{F(t)}{x}+\frac{F'(t)}{x^2}+\frac{F''(t)}{x^3}+\ldots,\]
à la détermination de l'intégrale définie \(\int_0^1 t^n(1-t^2)^p e^{-tx}dt\). Pour cela je remarque que la relation
\[\int_0^1 F(t)e^{-tx}dt=\mathfrak{F}(0)-e^{-x}\mathfrak{F}(1)\]
met en évidence deux termes, dont le premier se calcule au moyen du développement
\[F(t)=t^n(1-t^2)^p=t^n-\frac{p}{1}t^{n+2}+\frac{p(p-1)}{1.2}t^{n+4}-\ldots+(-1)^p t^{n+2p}\]
qui donne les valeurs des dérivées de \(F(t)\) pour \(t=0\); on a donc immédiatement
\[\begin{aligned} \mathfrak{F}(0)=&\frac{1.2.3\ldots n}{x^{n+1}}-\frac{p}{1}\frac{1.2.3\ldots n+2}{x^{n+3}}+\ldots \\ &+(-1)^p\frac{1.2.3\ldots n+2p}{x^{n+2p+1}}=\frac{1.2.3\ldots n}{x^{n+2p+1}}\Phi(x), \end{aligned}\]
en posant
\[\begin{aligned} \Phi(x)=&x^{2p}-\frac{p}{1}(n+1)(n+2)x^{2p-2} \\ &+\frac{p(p-1)}{1.2}(n+1)(n+2)(n+3)(n+4)x^{2p-4}-\ldots. \end{aligned}\]

\NFolio{HM73a}{145}Soit en second lieu \(t=1+h\); les dérivées de \(F(t)\) pour \(t=1\) s'obtiendront en développant suivant les puissances de \(h\) la quantité
\[F(1+h)=(-1)^p h^p(1+h)^n(2+h)^p.\]
Faisons
\[(1+h)^n(2+h)^p=A+Bh+Ch^2+\ldots+h^{n+p},\]
et l'on en conclura semblablement
\[\mathfrak{F}(1)=\frac{(-1)^p.1.2.3\ldots p}{x^{n+2p+1}}\Pi(x),\]
en écrivant pour abréger
\[\Pi(x)=Ax^{n+p}+pBx^{n+p-1}+p(p+1)Cx^{n+p-2}+\ldots.\]

Ceci posé, et, en observant que l'intégrale \(\int_0^1 t^n(1-t^2)^p e^{-tx}dt\) peut être évidemment développée sous la forme \(\varepsilon+\varepsilon_1x+\varepsilon_2x^2+\ldots\), la relation à laquelle nous sommes amenés, à savoir
\[\frac{1.2.3\ldots n}{x^{n+2p+1}}\Phi(x)-e^{-x}\frac{(-1)^p.1.2.3\ldots p}{x^{n+2p+1}}\Pi(x)=\varepsilon+\varepsilon_1x+\varepsilon_2x^2+\ldots,\]
donne facilement
\[e^x\Phi(x)-(-1)^p\frac{1.2.3\ldots p}{1.2.3\ldots n}\Pi(x)=\varepsilon'x^{n+2p+1}+\varepsilon''x^{n+2p+2}+\ldots.\]

Les polynomes cherchés sont donc ainsi obtenus d'une manière générale, mais je n'en ai pas jusqu'ici fait l'étude approfondie. J'ai seulement remarqué que l'intégrale définie \(\int_0^1 t^n(1-t^2)^p e^{-tx}dt\), et ces deux autres
\[\int_0^{-1}t^n(1-t^2)^p e^{-tx}dt,\quad \int_0^{\infty}t^n(1-t^2)^p e^{-tx}dt,\]
satisfont à l'équation linéaire du troisième ordre
\[x\frac{d^3y}{dx^3}+(n+2p+3)\frac{d^2y}{dx^2}-x\frac{dy}{dx}-(n+1)y=0.\]

\selectlanguage{french}\frenchspacing\NoAutoSpacing
\UnitStart{15}{No. 15}{15. Lettre à Borchardt (1873)}
\Source{\emph{J.~reine angew.\ Math.} 76 (1873), pp.~342--344; \emph{\OE uvres}~III, pp.~146--149}
\PaperTitle{\NFolio{HM73a}{146}EXTRAIT D'UNE LETTRE DE M. Ch. HERMITE A M. BORCHARDT, SUR QUELQUES APPROXIMATIONS ALGÉBRIQUES.}
\Center{\emph{Journal de Crelle}, t. 76, p. 342--344, 1873.}
\(\ldots\) Je ne me hasarderai point à la recherche d'une démonstration de la transcendance du nombre \(\pi\). Que d'autres tentent l'entreprise, nul ne sera plus heureux que moi de leur succès, mais croyez-m'en, mon cher ami, il ne laissera pas que de leur en coûter quelques efforts. Tout ce que je puis, c'est de refaire ce qu'a déjà fait Lambert, seulement d'une autre manière, au moyen de cette égalité
\[A_n=U\sin x+V\cos x=\frac{x^{2n+1}}{2.4\ldots 2n}\int_0^1(1-z^2)^n\cos xz\,dz,\]
où \(A_n\), \(U\) et \(V\) désignent les mêmes quantités que dans ma lettre à M. Gordan. Vous savez que \(U\) est un polynome entier et à coefficients entiers en \(x^2\) du degré \(\frac{n}{2}\) ou \(\frac{n-1}{2}\) selon que \(n\) est pair ou impair; il en résulte dans le premier cas, par exemple, que pour \(x=\frac{\pi}{2}\), en supposant que \(\frac{\pi^2}{4}\) soit une fraction \(\frac{b}{a}\), on aura
\[U=\frac{N}{a^{\frac{1}{2}n}},\] \NFolio{HM73a}{147}où \(N\) est entier, et la relation proposée donne
\[\frac{N}{a^{\frac{1}{2}n}}=\frac{\left(\frac{b}{a}\right)^{\frac{1}{2}}\left(\frac{b}{a}\right)^n}{2.4\ldots 2n}\int_0^1(1-z^2)^n\cos\frac{\pi z}{2}dz\]
ou bien
\[N=\frac{\left(\frac{b}{a}\right)^{\frac{1}{2}}\left(\frac{b}{\sqrt{a}}\right)^n}{2.4\ldots 2n}\int_0^1(1-z^2)^n\cos\frac{\pi z}{2}dz.\]
Or, on met immédiatement une impossibilité en évidence, puisque le second membre devient, sans pouvoir jamais s'annuler, plus petit que toute quantité donnée quand \(n\) augmente, le premier étant un nombre entier.

Voici une autre conséquence de l'expression de \(A_n\) par une intégrale définie; on en tire aisément, sous forme d'intégrales doubles, les quantités
\[B_n=\int_0^x A_n dx,\quad C_n=\int_0^x B_n dx,\quad \ldots,\]
en employant les formules élémentaires
\[\begin{aligned} \int_0^x dx\int_0^x f(x)dx&=\int_0^x(x-z)f(z)dz=x^2\int_0^1(1-\lambda)f(\lambda x)d\lambda, \\ \int_0^x dx\int_0^x dx\int_0^x f(x)dx&=\int_0^x\frac{(x-z)^2}{1.2}f(z)dz \\ &=\frac{x^3}{1.2}\int_0^1(1-\lambda)^2f(\lambda x)d\lambda, \\ \hdotsfor{2}, \end{aligned}\]
et il vient ainsi
\[P_n=\frac{x^{2n+p+1}}{1.2\ldots p-1.2.4\ldots 2n}\int_0^1\int_0^1(1-\lambda^2)^n(1-\lambda_1)^{p-1}\lambda_1^{2n+1}\cos\lambda\lambda_1x\,d\lambda\,d\lambda_1.\]

Mais, sous un point de vue plus général, supposons les \(i\) polynomes: \(\Phi_m(x)\), \(\Phi_n(x)\), \(\ldots\), \(\Phi_r(x)\) des degrés \(m\), \(n\), \(\ldots\), \(r\) déterminés de manière que le développement suivant les puissances croissantes de la variable de la fonction
\[f(x)=e^{\alpha x}\Phi_m(x)+e^{\beta x}\Phi_n(x)+\ldots+\Phi_r(x)\] \NFolio{HM73a}{148}commence au terme du degré le plus élevé possible en \(x^{m+n+\ldots+r+i-1}\). En multipliant par une nouvelle exponentielle, \(e^{\omega x}\), et formant la suite des quantités
\[\begin{gathered} f_1(x)=\int_0^x e^{\omega x}f(x)dx,\quad f_2(x)=\int_0^x f_1(x)dx,\quad \ldots, \\ f_{s+1}(x)=\int_0^x f_s(x)dx, \end{gathered}\]
il est clair que la dernière sera de la forme suivante,
\[f_{s+1}(x)=e^{(\alpha+\omega)x}\Psi_m(x)+e^{(\beta+\omega)x}\Psi_n(x)+\ldots+e^{\omega x}\Psi_r(x)+\Psi_s(x),\]
où \(\Psi_m(x)\), \(\Psi_n(x)\), \(\ldots\), \(\Psi_s(x)\) seront des polynomes entiers des degrés \(m\), \(n\), \(\ldots\), \(s\), et que son développement commencera par un terme de degré \(m+n+\ldots+s+i\). On en conclut aisément que si l'on pose
\[\begin{aligned} \Theta(\lambda_1,\lambda_2,\ldots,\lambda_i)&=(1-\lambda_1)^n(1-\lambda_2)^p\ldots(1-\lambda_i)^s\lambda_1^m\lambda_2^{m+n+1}\ldots\lambda_i^{m+n+\ldots+r+i-}\Sic{140} \\ \Lambda&=(\alpha-\beta)\lambda_1\lambda_2\ldots\lambda_i+(\beta-\gamma)\lambda_2\lambda_3\ldots\lambda_i+(\gamma-\delta)\lambda_3\lambda_4\ldots\lambda_i+\ldots+\omega\lambda_i \end{aligned}\]
on aura la relation
\[\begin{aligned} &\int_0^1\int_0^1\cdots\int_0^1\Theta(\lambda_1,\lambda_2,\ldots,\lambda_i)e^{\Lambda x}d\lambda_1d\lambda_2\ldots d\lambda_i \\ &\quad=\frac{e^{\alpha x}\Theta_m(x)+e^{\beta x}\Theta_n(x)+\ldots+e^{\omega x}\Theta_r(x)+\Theta_s(x)}{x^{m+n+\ldots+s+i}}, \end{aligned}\]
où \(\Theta_m(x)\), \(\Theta_n(x)\), \(\ldots\), \(\Theta_s(x)\) sont des polynomes entiers des degrés \(m\), \(n\), \(\ldots\), \(s\); c'est donc au moyen d'une intégrale multiple la définition du système des polynomes entiers de degrés donnés, qui donnent la plus grande approximation de la fonction linéaire composée avec les exponentielles \(e^{\alpha x}\), \(e^{\beta x}\), \(\ldots\), \(e^{\omega x}\).

Dans le courant de ces recherches, voici une question arithmétique qui m'a beaucoup préoccupé. En considérant pour une valeur entière de \(x\) la fraction continue
\[\frac{e^x-1}{e^x+1}=\frac{x}{2+\frac{x^2}{6+\ddots}}\]
ne doit-il pas exister quelque caractère spécial, à l'égard de la \NFolio{HM73a}{149}fraction continue ordinaire équivalente dans laquelle les numérateurs des fractions intégrantes sont l'unité? J'avais présumé qu'au moins de distance en distance, les quotients incomplets iraient en grandissant, et c'est ce qui se trouve jusqu'à un certain point confirmé, par le résultat suivant que je dois à l'obligeance de M. Forestier. Soit \(x=3\), et faisons
\[\frac{e^3-1}{e^3+1}=\frac{1}{q+\frac{1}{q'+\frac{1}{q''+\ddots}}};\]
la suite des nombres entiers \(q\), \(q'\), \(q''\), \(\ldots\) est
\[1, 8, 1, 16, 2, 1, 1, 2, 4, 1, 2, 11, 2, 1, 2, 36, 1, 8, 4, 17, 9, 1, 1, 1, 1, 1, 2, 3, 90, \ldots.\]

Malheureusement les calculs sont si longs et si pénibles qu'on ne peut espérer trouver quelque loi par la voie de l'induction \Fn{Le calcul, après deux vérifications, a donné à M. Bourget la suite différente de celle du texte 1, 9, 1, 1, 5, 2, 1, 8, 1, 1, 12, 2, 1, 7, 1, 3, 8, 4, 6, 1, 1, 6, 1, 1, 1, 1, 1, 2, 1, 2, 1, 1, \(\ldots\). E. P.}.

\selectlanguage{french}\frenchspacing\NoAutoSpacing
\UnitStart{16}{No. 16}{16. Fonction exponentielle (1873)}
\Source{\emph{C.~R.\ Acad.\ Sci.\ Paris} 77 (1873), pp.~18--24, 74--79, 226--233 and 285--293; \emph{\OE uvres}~III, pp.~150--181}
\PaperTitle{\NFolio{HM73b}{150}SUR LA FONCTION EXPONENTIELLE.}
\Center{\emph{Comptes rendus de l'Académie des Sciences}, t. LXXVII, 1873, p. 18--24, 74--79, 226--233, 285--293.}
I. Étant donné un nombre quelconque de quantités numériques \(\alpha_1\), \(\alpha_2\), \(\ldots\), \(\alpha_n\), on sait qu'on peut en approcher simultanément par des fractions de même dénominateur, de telle sorte qu'on ait
\[\begin{aligned} \alpha_1&=\frac{A_1}{A}+\frac{\delta_1}{A\sqrt{A}}\Sic{141}, \\ \alpha_2&=\frac{A_2}{A}+\frac{\delta_2}{A\sqrt[n]{A}}, \\ \hdotsfor{2}, \\ \alpha_n&=\frac{A_n}{A}+\frac{\delta_n}{A\sqrt[n]{A}}, \end{aligned}\]
\(\delta_1\), \(\delta_2\), \(\ldots\), \(\delta_n\) ne pouvant dépasser une limite qui dépend seulement de \(n\). C'est, comme on voit, une extension du mode d'approximation résultant de la théorie des fractions continues, qui correspondrait au cas le plus simple de \(n=1\). Or, on peut se proposer une généralisation semblable de la théorie des fractions continues algébriques, en cherchant les expressions approchées de \(n\) fonctions \(\varphi_1(x)\), \(\varphi_2(x)\), \(\ldots\), \(\varphi_n(x)\) par des fractions rationnelles \(\frac{\Phi_1(x)}{\Phi(x)}\), \(\frac{\Phi_2(x)}{\Phi(x)}\), \(\ldots\), \(\frac{\Phi_n(x)}{\Phi(x)}\), de manière que les développements en série suivant les puissances croissantes de la variable coïncident jusqu'à une puissance déterminée \(x^M\). Voici d'abord, à cet égard, un premier résultat qui s'offre immédiatement. Supposons que les \NFolio{HM73b}{151}fonctions \(\varphi_1(x)\), \(\varphi_2(x)\), \(\ldots\), \(\varphi_n(x)\) soient toutes développables en séries de la forme \(\alpha+\beta x+\gamma x^2+\ldots\) et faisons
\[\Phi(x)=Ax^m+Bx^{m-1}+\ldots+Kx+L.\]
On pourra, en général, disposer des coefficients \(A\), \(B\), \(\ldots\), \(L\) de manière à annuler dans les \(n\) produits \(\varphi_i(x)\Phi(x)\) les termes en
\[x^M,\quad x^{M-1},\quad \ldots,\quad x^{M-\mu_i+1},\]
\(\mu_i\) étant un nombre entier arbitraire. Nous poserons ainsi un nombre d'équations homogènes de premier degré égal précisément à \(\mu_i\), et l'on aura
\[\varphi_i(x)\Phi(x)=\Phi_i(x)+\varepsilon_1x^{M+1}+\varepsilon_2x^{M+2}+\ldots,\]
\(\varepsilon_1\), \(\varepsilon_2\), \(\ldots\) étant des constantes, \(\Phi_i(x)\) un polynome entier de degré \(M-\mu_i\). Or, cette relation donnant
\[\varphi_i(x)=\frac{\Phi_i(x)}{\Phi(x)}+\frac{\varepsilon_1x^{M+1}+\varepsilon_2x^{M+2}+\ldots}{\Phi(x)},\]
on voit que les développements en série de la fraction rationnelle et de la fonction seront, en effet, les mêmes jusqu'aux termes en \(x^M\), et, comme le nombre total des équations posées est \(\mu_1+\mu_2+\ldots+\mu_n\), il suffit d'assujettir à la seule condition
\[\mu_1+\mu_2+\ldots+\mu_n=m\]
les entiers \(\mu_i\) restés jusqu'ici absolument arbitraires. C'est cette considération si simple qui a servi de point de départ à l'étude de la fonction exponentielle que je vais exposer, me proposant d'en faire l'application aux quantités
\[\varphi_1(x)=e^{ax},\quad \varphi_2(x)=e^{bx},\quad \ldots,\quad \varphi_n(x)=e^{hx}.\]

II. Soit, pour abréger, \(M-m=\mu\); je compose avec les constantes \(a\), \(b\), \(\ldots\), \(h\) le polynome
\[F(z)=z^{\mu}(z-a)^{\mu_1}(z-b)^{\mu_2}\ldots(z-h)^{\mu_n},\]
de degré \(\mu+\mu_1+\ldots+\mu_n=M\), et j'envisage les \(n\) intégrales définies
\[\int_0^a e^{-zx}F(z)dz,\quad \int_0^b e^{-zx}F(z)dz,\quad \ldots,\quad \int_0^h e^{-zx}F(z)dz,\] \NFolio{HM73b}{152}qu'il est facile d'obtenir sous forme explicite. Faisant, en effet,
\[\mathcal{F}(z)=\frac{F(z)}{x}+\frac{F'(z)}{x^2}+\ldots+\frac{F^{(M)}(z)}{x^{M+1}},\]
nous aurons
\[\int e^{-zx}F(z)dz=-e^{-zx}\mathcal{F}(z),\]
et, par conséquent,
\[\begin{aligned} &\int_0^a e^{-zx}F(z)dz=\mathcal{F}(0)-e^{-ax}\mathcal{F}(a), \\ &\int_0^b e^{-zx}F(z)dz=\mathcal{F}(0)-e^{-bx}\mathcal{F}(b), \\ &\hdotsfor{1} \end{aligned}\]
Or l'expression de \(\mathcal{F}(z)\) donne immédiatement, sous forme de polynomes ordonnés suivant les puissances croissantes de \(\frac{1}{x}\), les diverses quantités \(\mathcal{F}(0)\), \(\mathcal{F}(a)\), \(\mathcal{F}(b)\), \(\ldots\), et si l'on observe qu'on a
\[F(0)=0,\quad F'(0)=0,\quad \ldots,\quad F^{(\mu-1)}(0)=0,\]
puis successivement,
\[\begin{array}{llll} F(a)=0, & F'(a)=0, & \ldots, & F^{(\mu_1-1)}(a)=0, \\ F(b)=0, & F'(b)=0, & \ldots, & F^{(\mu_2-1)}(b)=0, \\ \hdotsfor{4}, \end{array}\]
nous en conclurons les résultats suivants
\[\mathcal{F}(0)=\frac{\Phi(x)}{x^{M+1}},\quad \mathcal{F}(a)=\frac{\Phi_1(x)}{x^{M+1}},\quad \ldots,\quad \mathcal{F}(h)=\frac{\Phi_n(x)}{x^{M+1}},\]
où le polynome entier \(\Phi(x)\) est du degré \(M-\mu=m\), et les autres \(\Phi_1(x)\), \(\Phi_2(x)\), \(\ldots\), \(\Phi_n(x)\), des degrés \(M-\mu_1\), \(M-\mu_2\), \(\ldots\), \(M-\mu_n\). Cela posé, nous écrirons
\[\begin{aligned} e^{ax}\Phi(x)-\Phi_1(x)&=x^{M+1}e^{ax}\int_0^a e^{-zx}F(z)dz, \\ e^{bx}\Phi(x)-\Phi_2(x)&=x^{M+1}e^{bx}\int_0^b e^{-zx}F(z)dz, \\ \hdotsfor{2}, \\ e^{hx}\Phi(x)-\Phi_n(x)&=x^{M+1}e^{hx}\int_0^h e^{-zx}F(z)dz; \end{aligned}\] \NFolio{HM73b}{153}or, les intégrales définies se développant en séries de la forme \(\alpha+\beta x+\gamma x^2+\ldots\), on voit que les conditions précédemment posées comme définitions du nouveau mode d'approximation des fonctions se trouvent entièrement remplies. Nous avons ainsi obtenu, dans toute sa généralité, le système des fractions rationnelles \(\frac{\Phi_1(x)}{\Phi(x)}\), \(\frac{\Phi_2(x)}{\Phi(x)}\), \(\ldots\), \(\frac{\Phi_n(x)}{\Phi(x)}\), de même dénominateur, représentant les fonctions \(e^{ax}\), \(e^{bx}\), \(\ldots\), \(e^{hx}\), aux termes près de l'ordre \(x^{M+1}\).

III. Soit, comme application, \(n=1\), et supposons de plus \(\mu=\mu_1=m\), ce qui donnera
\[M=2m,\quad F(z)=z^m(z-1)^m;\]
les dérivées de \(F(z)\) pour \(z=0\) se tirent sur-le-champ du développement par la formule du binome
\[F(z)=z^{2m}-\frac{m}{1}z^{2m-1}+\frac{m(m-1)}{1.2}z^{2m-2}-\ldots+(-1)^m z^m,\]
et l'on obtient
\[\frac{F^{(2m-k)}(0)}{1.2.3\ldots 2m-k}=\frac{m(m-1)\ldots(m-k+1)}{1.2.3\ldots k}(-1)^k,\]
d'où, par suite,
\[\begin{aligned} \frac{\Phi(x)}{1.2.3\ldots m}=&2m(2m-1)\ldots(m+1)-(2m-1)(2m-2)\ldots(m+1)\frac{m}{1}x \\ &+(2m-2)(2m-3)\ldots(m+1)\frac{m(m-1)}{1.2}x^2-\ldots+(-1)^m x^m. \end{aligned}\]

Pour avoir, en second lieu, les valeurs des dérivées quand on suppose \(z=1\), nous poserons \(z=1+h\), afin de développer suivant les puissances de \(h\) le polynome \(F(1+h)=h^m(h+1)^m\). Or les coefficients précédemment obtenus se reproduisant, sauf le signe, on voit qu'on aura
\[\Phi_1(x)=\Phi(-x).\]

Ces résultats conduisent à introduire, au lieu de \(\Phi(x)\) et \(\Phi_1(x)\), les polynomes
\[\Pi(x)=\frac{\Phi(x)}{1.2.3\ldots m},\quad \Pi_1(x)=\frac{\Phi_1(x)}{1.2.3\ldots m},\] \NFolio{HM73b}{154}dont les coefficients sont des nombres entiers; on aura ainsi
\[\begin{aligned} e^x\Pi(x)-\Pi_1(x)&=\frac{x^{2m+1}}{1.2.3\ldots m}e^x\int_0^1 e^{-zx}z^m(z-1)^m dz \\ &=(-1)^m\frac{x^{2m+1}}{1.2.3\ldots m}\int_0^1 e^{x(1-z)}z^m(1-z)^m dz, \end{aligned}\]
et l'on met en évidence que le premier membre peut devenir, pour une valeur suffisamment grande de \(m\), plus petit que toute quantité donnée. Nous savons effectivement que le facteur \(\frac{x^{2m+1}}{1.2.3\ldots m}\) a zéro pour limite, et il en est de même de l'intégrale, la quantité \(z^m(1-z)^m\) étant toujours inférieure à son maximum \(\left(\frac{1}{2}\right)^m\) qui décroît indéfiniment quand \(m\) augmente. Il résulte de là qu'en supposant \(x\) un nombre entier, l'exponentielle \(e^x\) ne peut avoir une valeur commensurable; car si l'on fait \(e^x=\frac{b}{a}\), on parvient, après avoir chassé le dénominateur, à l'égalité
\[b\Pi(x)-a\Pi_1(x)=(-1)^m\frac{ax^{2m+1}}{1.2.3\ldots m}\int^1\Sic{142} e^{x(1-x)}\Sic{143}z^m(1-z)^m dz,\]
dont le second membre peut devenir moindre que toute grandeur donnée, et sans jamais s'évanouir, tandis que le premier est un nombre entier. Lambert, à qui l'on doit cette proposition, ainsi que la seule démonstration, jusqu'à ce jour obtenue, de l'irrationnalité du rapport de la circonférence au diamètre et de son carré, a tiré ces importants résultats de la fraction continue
\[\frac{e^x-e^{-x}}{e^x+e^{-x}}=\frac{x}{1+\frac{x^2}{3+\frac{x^2}{5+\ldots}}}\]
à laquelle nous parviendrons plus tard. Laissant entièrement de côté le rapport de la circonférence au diamètre, je vais maintenant tenter d'aller plus loin à l'égard du nombre \(e\), en établissant l'impossibilité d'une relation de la forme
\[N+e^aN_1+e^bN_2+\ldots+e^hN_n=0,\] \NFolio{HM73b}{155}\(a\), \(b\), \(\ldots\), \(h\) étant des nombres entiers, ainsi que les coefficients \(N\), \(N_1\), \(\ldots\), \(N_n\).

IV. Je considère, à cet effet, parmi les divers systèmes de fractions rationnelles \(\frac{\Phi_1(x)}{\Phi(x)}\), \(\frac{\Phi_2(x)}{\Phi(x)}\), \(\ldots\), \(\frac{\Phi_n(x)}{\Phi(x)}\), celui qu'on obtient lorsqu'on suppose \(\mu=\mu_1=\ldots=\mu_n\), ce qui donne
\[m=n\mu,\quad M=(n+1)\mu\quad \text{ et }\quad F(z)=f^{\mu}(z),\]
en faisant
\[f(z)=z(z-a)(z-b)\ldots(z-h).\]
Soit alors, comme tout à l'heure,
\[\begin{gathered} \Pi(x)=\frac{\Phi(x)}{1.2.3\ldots\mu},\quad \Pi_1(x)=\frac{\Phi_1(x)}{1.2.3\ldots\mu},\quad \ldots, \\ \Pi_n(x)=\frac{\Phi_n(x)}{1.2.3\ldots\mu}; \end{gathered}\]
ces nouveaux polynomes auront encore, pour leurs coefficients, des nombres entiers, et conduiront aux relations suivantes:
\[\EqKey{or-eq-775-A}\left\{\begin{aligned} e^{ax}\Pi(x)-\Pi_1(x)&=\varepsilon_1, \\ e^{bx}\Pi(x)-\Pi_2(x)&=\varepsilon_2, \\ \hdotsfor{2}, \\ e^{hx}\Pi(x)-\Pi_n(x)&=\varepsilon_n, \end{aligned}\right. \tag{A}\]
en écrivant, pour abréger,
\[\begin{aligned} \varepsilon_1&=\frac{x^{M+1}e^{ax}}{1.2.3\ldots\mu}\int_0^a e^{-zx}F(z)dz=\int_0^a e^{x(a-z)}\frac{f^{\mu}(z)x^{(n+1)\mu+1}}{1.2.3\ldots\mu}dz, \\ \varepsilon_2&=\frac{x^{M+1}e^{bx}}{1.2.3\ldots\mu}\int_0^b e^{-zx}F(z)dz=\int^b\Sic{144} e^{x(b-z)}\frac{f^{\mu}(z)x^{(n+1)\mu+1}}{1.2.3\ldots\mu}dz, \\ \hdotsfor{2} \end{aligned}\]

Cela posé, j'observe en premier lieu que \(\varepsilon_1\), \(\varepsilon_2\), \(\ldots\) deviennent, pour une valeur suffisamment grande de \(\mu\), plus petits que toute quantité donnée; car, le polynome \(f(z)\) ne dépassant jamais une certaine limite \(\lambda\) dans l'intervalle parcouru par la variable, le facteur \(\frac{f^{\mu}(z)x^{(n+1)\mu+1}}{1.2.3\ldots\mu}\), qui multiplie l'exponentielle sous le signe d'intégration, est constamment inférieur à la quantité \(\frac{(\lambda x^{n+1})^{\mu}x}{1.2.3\ldots\mu}\), qui a zéro pour limite.

\NFolio{HM73b}{156}Je suppose maintenant \(x=1\) dans les équations \Go{or-eq-775-A}{(A)}, et, désignant alors par \(P_i\) la valeur correspondante de \(\Pi_i(x)\) qui sera un nombre entier dans l'hypothèse admise à l'égard de \(a\), \(b\), \(\ldots\), \(h\), elles deviendront
\[\begin{aligned} e^aP-P_1&=\varepsilon_1, \\ e^bP-P_2&=\varepsilon_2, \\ \hdotsfor{2}, \\ e^hP-P_n&=\varepsilon_n, \end{aligned}\]
et la relation supposée
\[N+e^aN_1+e^bN_2+\ldots+e^hN_n=0\]
donnera facilement celle-ci,
\[NP+N_1P_1+\ldots+N_nP_n=-(N_1\varepsilon_1+N_2\varepsilon_2+\ldots+N_n\varepsilon_n),\]
dont le premier membre est essentiellement entier, le second, d'après ce qui a été établi relativement à \(\varepsilon_1\), \(\varepsilon_2\), \(\ldots\) pouvant, lorsque \(\mu\) augmente, devenir plus petit que toute grandeur donnée. On aura donc nécessairement, à partir d'une certaine valeur de \(\mu\) et pour toutes les valeurs plus grandes,
\[NP+N_1P_1+\ldots+N_nP_n=0.\]

Supposons, en conséquence, que, \(\mu\) devenant successivement \(\mu+1\), \(\mu+2\), \(\ldots\), \(\mu+n\), \(P_i\) se change en \(P_i'\), \(P_i''\), \(\ldots\), \(P_i^{(n)}\); on aura de même
\[\begin{array}{llll} NP' & +N_1P_n'\Sic{145} & +\ldots+N_nP_n' & =0, \\ NP'' & +N_1P_1'' & +\ldots+N_nP_n'' & =0, \\ \hdotsfor{4}, \\ NP^{(n)} & +N_1P_1^{(n)} & +\ldots+N_nP_n^{(n)} & =0. \end{array}\]
Ces relations entraînent la condition suivante:
\[\begin{vmatrix} P & P_1 & \ldots & P_n \\ P' & P_1' & \ldots & P_n' \\ P'' & P_1'' & \ldots & P_n'' \\ \vdots & \vdots & \vdots & \vdots \\ P^{(n)} & P_1^{(n)} & \ldots & P_n^{(n)} \end{vmatrix}=0.\]
En prouvant donc que ce déterminant est différent de zéro, on \NFolio{HM73b}{157}démontrera l'impossibilité de la relation admise
\[N+e^aN_1+e^bN_2+\ldots+e^b\Sic{146}N_n=0.\]

J'observerai dans ce but qu'on peut substituer aux termes d'une même ligne horizontale des combinaisons linéaires semblables pour toutes ces lignes, et que j'indiquerai en considérant, par exemple, la première. Elle consiste à remplacer respectivement \(P\), \(P_1\), \(P_2\), \(\ldots\), \(P_{n-1}\), \(P_n\) par \(P-e^{-a}P_1\), \(e^{-a}P_1-e^{-b}P_2\), \(\ldots\), \(e^{-g}P_{n-1}-e^{-h}P_n\), \(e^{-h}P_n\); il est alors aisé de voir que, si l'on multiplie toutes ces quantités par \(1.2.3\ldots\mu\), elles deviennent précisément les intégrales
\[\begin{gathered} \int_0^a e^{-z}f^{\mu}(z)dz,\quad \int_a^b e^{-z}f^{\mu}(z)dz,\quad \ldots, \\ \int_g^h e^{-z}f^{\mu}(z)dz,\quad \int_h^{\infty}e^{-z}f^{\mu}(z)dz. \end{gathered}\]

Maintenant les autres lignes se déduisent de celle-là par le changement de \(\mu\) en \(\mu+1\), \(\mu+2\), \(\ldots\), \(\mu+n\), et le déterminant transformé sur lequel nous allons raisonner est le suivant:
\[\Delta=\begin{vmatrix} \int_0^a e^{-z}f^{\mu}(z)dz, & \int_a^b e^{-z}f^{\mu}(z)dz, & \ldots, & \int_h^{\infty}e^{-z}f^{\mu}(z)dz \\[9pt] \int_0^a e^{-z}f^{\mu+1}(z)dz, & \int_a^b e^{-z}f^{\mu+1}(z)dz, & \ldots, & \int_h^{\infty}e^{-z}f^{\mu+1}(z)dz \\[9pt] \hdotsfor{4} \\ \int_0^a e^{-z}f^{\mu+n}(z)dz, & \int_a^b e^{-z}f^{\mu+n}(z)dz, & \ldots, & \int_h^{\infty}e^{-z}f^{\mu+n}(z)dz \end{vmatrix}.\]

V. Nous devons supposer, comme on l'a vu précédemment, que \(\mu\) est un grand nombre; c'est ce qui conduit à déterminer, au moyen de la belle méthode donnée par Laplace (\emph{De l'intégration par approximation des différentielles qui renferment des facteurs élevés à de grandes puissances} dans la \emph{Théorie analytique des Probabilités}, p. 88), l'expression asymptotique des intégrales
\[\int_0^a e^{-z}f^{\mu}(z)dz,\quad \int_a^b e^{-z}f^{\mu}(z)dz,\quad \ldots,\quad \int_h^{\infty}e^{-z}f^{\mu}(z)dz,\] \NFolio{HM73b}{158}afin d'en conclure pour \(\Delta\) une valeur approchée, dont le rapport à la valeur exacte soit l'unité pour \(\mu\) infini. Admettant, à cet effet, que les nombres entiers \(a\), \(b\), \(\ldots\), \(h\) soient tous positifs et rangés par ordre croissant de grandeur, de sorte que, dans chaque intégrale, la fonction \(e^{-z}f^{\mu}(z)\), qui s'annule aux limites, ne présente, dans l'intervalle, qu'un seul maximum, je considérerai en premier lieu l'équation
\[\frac{f'(z)}{f(z)}=\frac{1}{\mu},\]
dont dépendent tous ces maxima. Or on sait que ses racines sont réelles et comprises, la première \(z_1\) entre zéro et \(a\), la seconde \(z_2\) entre \(a\) et \(b\), et ainsi de suite, la plus grande \(z_{n+1}\) étant supérieure à \(h\). Envisagées comme fonctions de \(\mu\), il est aisé de voir qu'elles croissent lorsque \(\mu\) augmente, et qu'en désignant par \(p\), \(q\), \(\ldots\), \(s\) les racines de l'équation dérivée \(f'(z)=0\), rangées par ordre croissant de grandeur, on aura, si l'on néglige \(\frac{1}{\mu^2}\),
\[z_1=p+\frac{1}{\mu}\frac{f(p)}{f''(p)},\quad z_2=q+\frac{1}{\mu}\frac{f(q)}{f''(q)},\quad \ldots,\quad z_n=s+\frac{1}{\mu}\frac{f(s)}{f''(s)},\]
et, en dernier lieu,
\[z_{n+1}=(n+1)\mu+\frac{a+b+\ldots+h}{n+1},\]
une approximation plus grande n'étant pas alors nécessaire. Cela posé, si l'on écrit pour un instant
\[\varphi(z)=\frac{f(z)}{\sqrt{f'^2(z)-f(z)f''(z)}},\]
les valeurs cherchées seront
\[\begin{gathered} \sqrt{\frac{2\pi}{\mu}}e^{-z_1}f^{\mu}(z_1)\varphi(z_1),\quad \sqrt{\frac{2\pi}{\mu}}e^{-z_2}f^{\mu}(z_2)\varphi(z_2),\quad \ldots, \\ \sqrt{\frac{2\pi}{\mu}}e^{-z_{n+1}}f^{\mu}(z_{n+1})\varphi(z_{n+1}); \end{gathered}\]
mais ces quantités se simplifient, comme on va le voir.

Considérant la première pour fixer les idées, j'observe que nous avons
\[z_1=p+\frac{1}{\mu}\frac{f(p)}{f''(p)},\] \NFolio{HM73b}{159}où \(p\) satisfait à la condition \(f'(p)=0\); on en conclut \(f(x_1\Sic{147})=f(p)\), en négligeant seulement \(\frac{1}{\mu^2}\). Par conséquent, si l'on pose
\[f(z_1)=f(p)\left(1+\frac{\alpha}{\mu^2}+\frac{\alpha'}{\mu^3}+\ldots\right),\]
puis d'une manière analogue
\[\varphi(z_1)=\varphi(p)\left(1+\frac{\beta}{\mu}+\frac{\beta'}{\mu^2}+\ldots\right),\]
on aura d'abord
\[f^{\mu}(z_1)=f^{\mu}(p)\left(1+\frac{\alpha}{\mu}+\ldots\right),\]
et l'on en tire aisément
\[f^{\mu}(z_1)\varphi(z_1)=f^{\mu}(p)\varphi(p)\left(1+\frac{\gamma}{\mu}+\frac{\gamma'}{\mu^2}+\ldots\right).\]

Ainsi, en négligeant seulement des quantités infiniment petites par rapport au terme conservé, nous pouvons écrire
\[\int_0^a e^{-z}f^{\mu}(z)dz=\sqrt{\frac{2\pi}{\mu}}e^{-p}f^{\mu}(p)\varphi(p),\]
et l'on aura de même
\[\begin{aligned} &\int_a^b e^{-z}f^{\mu}(z)dz=\sqrt{\frac{2\pi}{\mu}}e^{-q}f^{\mu}(q)\varphi(q), \\ &\hdotsfor{1}, \\ &\int_g^h e^{-z}f^{\mu}(z)dz=\sqrt{\frac{2\pi}{\mu}}e^{-s}f^{\mu}(s)\varphi(s). \end{aligned}\]

Mais la dernière intégrale \(\int_h^{\infty}e^{-z}f^{\mu}(z)dz\) est d'une forme analytique différente, en raison de la valeur \(z_{n+1}=(n+1)\mu\) qui devient infinie avec \(\mu\). Pour y parvenir, je développerai, suivant les puissances descendantes de la variable, l'expression
\[\log[e^{-z}f^{\mu}(z)\varphi(z)],\]
en négligeant les termes en \(\frac{1}{z}\), \(\frac{1}{z^2}\), \(\ldots\), ce qui permet d'écrire
\[\log f(z)=(n+1)\log z,\quad \log\varphi z=\log\frac{z^{n+1}}{\sqrt{(n+1)z^{2n}+\ldots}}=\log\frac{z}{\sqrt{n+1}},\] \NFolio{HM73b}{160}et, par suite,
\[\log[e^{-z}f^{\mu}(z)\varphi(z)]=(n\mu+\mu+1)\log z-z-\frac{1}{2}\log(n+1).\]

Après avoir substitué la valeur de \(z_{n+1}\), une réduction facile nous donnera, en faisant, pour abréger,
\[\theta(\mu)=(n\mu+\mu+1)\log(n+1)\mu-(n+1)\mu-\frac{1}{2}\log(n+1),\]
cette expression semblable à celle des intégrales eulériennes de première espèce
\[\int_h^{\infty}e^{-z}f^{\mu}(z)dz=\sqrt{\frac{2\pi}{\mu}}e^{\theta(\mu)}.\]
Maintenant on va voir comment les résultats ainsi obtenus conduisent aisément à la valeur du déterminant \(\Delta\).

VI. J'effectuerai d'abord une première simplification en supprimant, dans les termes de la ligne horizontale de rang \(i\), le facteur \(\sqrt{\frac{2\pi}{\mu+i}}\), puis une seconde, en divisant tous les termes d'une même colonne verticale par le premier d'entre eux. Le nouveau déterminant ainsi obtenu, si l'on fait, pour abréger,
\[P=f(p),\quad Q=f(q),\quad \ldots,\quad S=f(s),\]
sera évidemment
\[\begin{vmatrix} 1 & 1 & 1 & 1 \\ P & Q & S & e^{\theta(\mu+1)-\theta(\mu)} \\ P^2 & Q^2 & S^2 & e^{\theta(\mu+2)-\theta(\mu)} \\ \vdots & \vdots & \vdots & \vdots \\ P^n & Q^n & S^n & e^{\theta(\mu+n)-\theta(\mu)} \end{vmatrix}.\]

Or, on voit que \(\mu\) ne figure plus que dans une colonne, dont les termes croissent d'une telle manière que le dernier \(e^{\theta(\mu+n)-\theta(\mu)}\) est infiniment plus grand que tous les autres. Nous avons, en effet,
\[\begin{aligned} \theta(\mu+i)&=\theta(\mu)+i\theta'(\mu)+\frac{i^2}{2}\theta''(\mu)+\ldots \\ &=\theta(\mu)+i\left[\frac{1}{\mu}+(n+1)\log(n+1)\mu\right] \\ &\quad+\frac{i^2}{2}\left(-\frac{1}{\mu^2}+\frac{n+1}{\mu}\right)+\ldots, \end{aligned}\] \NFolio{HM73b}{161}et, par conséquent, si l'on néglige \(\frac{1}{\mu}\), \(\frac{1}{\mu^2}\), \(\ldots\),
\[\theta(\mu+i)-\theta(\mu)=i(n+1)\log(n+1)\mu,\]
d'où
\[e^{\theta(\mu+i)-\theta(\mu)}=[(n+1)\mu]^{i(n+1)}.\]
En ne conservant donc dans le déterminant que le terme en \(\mu\) de l'ordre le plus élevé, il se réduit simplement à cette expression
\[[(n+1)\mu]^{n(n+1)}\begin{vmatrix} 1 & 1 & 1 \\ P & Q & S \\ P^2 & Q^2 & S^2 \\ \vdots & \vdots & \vdots \\ P^{n-1} & Q^{n-1} & S^{n-1} \end{vmatrix}.\]

Il en résulte qu'on ne peut, en général, admettre que le déterminant proposé \(\Delta\) s'annule, car les quantités \(P=f(p)\), \(Q=f(q)\), \(\ldots\), fonctions entières semblables des racines \(p\), \(q\), \(\ldots\) de l'équation dérivée \(f'(x)=0\), seront, comme ces racines, différentes entre elles. C'est ce qu'il fallait établir pour démontrer l'impossibilité de toute relation de la forme
\[N+e^aN_1+e^bN_2+\ldots+e^hN_n=0,\]
et arriver ainsi à prouver que \emph{le nombre \(e\) ne peut être racine d'une équation algébrique de degré quelconque à coefficients entiers.}

Mais une autre voie conduira à une seconde démonstration plus rigoureuse; on peut, en effet, comme on va le voir, étendre aux fractions rationnelles
\[\frac{\Phi_1(x)}{\Phi(x)},\quad \frac{\Phi_2(x)}{\Phi(x)},\quad \ldots,\quad \frac{\Phi_n(x)}{\Phi(x)}\]
le mode de formation des réduites donné par la théorie des fractions continues, et par là mettre plus complètement en évidence le caractère arithmétique d'une irrationnelle non algébrique. Dans cet ordre d'idées, M. Liouville a déjà obtenu un théorème remarquable qui est l'objet de son travail intitulé: \emph{Sur des classes très étendues de quantités dont la valeur n'est ni algébrique, ni} \NFolio{HM73b}{162}\emph{même réductible à des irrationnelles algébriques} \Fn{\emph{Comptes rendus}, t. XVIII, p. 883 et 910.}, et je rappellerai aussi que l'illustre géomètre a démontré le premier la proposition qui est le sujet de ces recherches pour les cas de l'équation du second degré et de l'équation bicarrée [\emph{Note sur l'irrationnalité du nombre \(e\)} (\emph{Journal de Mathématiques}, t. V, p. 192)]. Sous le point de vue auquel je me suis placé, voici la première proposition à établir:

VII. \emph{Soient \(F(z)\), \(F_1(z)\), \(\ldots\), \(F_{n+1}(z)\) les polynomes déduits de l'expression}
\[z^{\mu}(z-a)^{\mu_1}(z-b)^{\mu_2}\ldots(z-h)^{\mu_n},\]
\emph{lorsqu'on attribue aux exposants \(\mu\), \(\mu_1\), \(\ldots\), \(\mu_n\), \(n+2\) systèmes différents de valeurs entières et positives. En représentant, en général, par \(\frac{\Phi_i^k(x)}{\Phi^k(x)}\) les fractions convergentes vers les exponentielles, qui correspondent à l'un quelconque d'entre eux \(F_k(z)\), on pourra toujours déterminer les quantités \(A\), \(B\), \(C\), \(\ldots\), \(L\) par les équations suivantes:}
\[\begin{gathered} A\Phi(x)+B\Phi^1(x)+C\Phi^2(x)+\ldots+L\Phi^{n+1}(x)=0, \\ A\Phi_1(x)+B\Phi_1^1(x)+C\Phi_1^2(x)+\ldots+L\Phi_1^{n+1}(x)=0, \\ \hdotsfor{1}, \\ A\Phi_n(x)+B\Phi_n^1(x)+C\Phi_n^2(x)+\ldots+L\Phi_n^{n+1}(x)=0. \end{gathered}\]

Mais, au lieu de conclure de telles relations des polynomes \(\Phi_i^k(x)\) supposés connus, notre objet est de les obtenir directement et \emph{a priori;} je vais établir pour cela qu'il existe, entre les intégrales indéfinies
\[\int e^{-zx}F(z)dz,\quad \int e^{-zx}F_1(z)dz,\quad \ldots,\quad \int e^{-zx}F_{n+1}(z)dz,\]
une équation de la forme
\[\begin{aligned} \mathcal{A}\int e^{-zx}F(z)dz&+\mathcal{B}\int e^{-zx}F_1(z)dz+\ldots \\ &+\mathcal{L}\int e^{-zx}F_{n+1}(z)dz=e^{-zx}\Theta(z), \end{aligned}\] \NFolio{HM73b}{163}les coefficients \(\mathcal{A}\), \(\mathcal{B}\), \(\ldots\), \(\mathcal{L}\) étant indépendants de \(z\), et \(\Theta(z)\) un polynome entier divisible par \(f(z)\). Si l'on fait, en effet,
\[\mathcal{F}_k(z)=\frac{F_k(z)}{x}+\frac{F_k'(z)}{x^2}+\frac{F_k''(z)}{x^3}+\ldots,\]
on aura
\[\begin{aligned} &\mathcal{A}\int e^{-zx}F(z)dz+\mathcal{B}\int e^{-zx}F_1(z)dz+\ldots+\mathcal{L}\int e^{-zx}F_{n+1}(z)dz \\ &\quad=-e^{-zx}[\mathcal{A}\mathcal{F}(z)+\mathcal{B}\mathcal{F}_1(z)+\ldots+\mathcal{L}\mathcal{F}_{n+1}(z)], \end{aligned}\]
et il est clair que les rapports \(\frac{\mathcal{B}}{\mathcal{A}}\), \(\frac{\mathcal{C}}{\mathcal{A}}\), \(\ldots\), \(\frac{\mathcal{L}}{\mathcal{A}}\) pourront être déterminés, et d'une seule manière, par la condition supposée que le polynome
\[\Theta(z)=-[\mathcal{A}\mathcal{F}(z)+\mathcal{B}\mathcal{F}_1(z)+\ldots+\mathcal{L}\mathcal{F}_{n+1}(z)]\]
contienne comme facteur
\[f(z)=z(z-a)(z-b)\ldots(z-h).\]
Nous conclurons de là en prenant les intégrales entre les limite\Sic{148} \(z=0\) et \(z=a\), par exemple,
\[\begin{aligned} \mathcal{A}\int_0^a e^{-zx}F(z)dz&+\mathcal{B}\int_0^a e^{-zx}F_1(z)dz+\ldots \\ &+\mathcal{L}\int_0^a e^{-zx}F_{n+1}(z)dz=0. \end{aligned}\]

Maintenant, les relations
\[\begin{aligned} &\int_0^a e^{-zx}F(z)dz=\frac{e^{ax}\Phi(x)-\Phi_1(x)}{e^{ax}x^{M+1}}, \\ &\int_0^a e^{-zx}F_1(z)dz=\frac{e^{ax}\Phi_1(x)-\Phi_1'(x)}{e^{ax}x^{M_1+1}}\Sic{149}, \\ &\hdotsfor{1} \end{aligned}\]
donneront, en égalant séparément à zéro le terme algébrique et le coefficient de l'exponentielle \(e^{ax}\), si l'on fait, pour abréger,
\[A=\frac{\mathcal{A}}{x^{M+1}},\quad B=\frac{\mathcal{B}}{x^{M_1+1}},\quad \ldots,\quad L=\frac{\mathcal{L}}{x^{M_{n+1}+1}},\] \NFolio{HM73b}{164}les égalités suivantes:
\[\begin{gathered} A\Phi(x)+B\Phi^1(x)+\ldots+L\Phi^{n+1}(x)=0, \\ A\Phi_1(x)+B\Phi_1^1(x)+\ldots+L\Phi_1^{n+1}(x)=0. \end{gathered}\]

Or, on aura de même, en prenant pour limites supérieures des intégrales \(z=b,\penalty300  c,\penalty300  \ldots,\penalty300  h\),
\[\begin{gathered} A\Phi_2(x)+B\Phi_2^1(x)+\ldots+L\Phi_2^{n+1}(x)=0, \\ \hdotsfor{1}, \\ A\Phi_n(x)+B\Phi_n^1(x)+\ldots+L\Phi_n^{n+1}(x)=0, \end{gathered}\]
et il est aisé de voir que les coefficients \(A\), \(B\), \(\ldots\), \(L\) pourront être supposés des polynomes entiers en \(x\). L'intégrale
\[\int_0^1 e^{-zx}z^m(z-1)^m dz,\]
qui figure dans la relation précédemment considérée (p. 154),
\[e^x\Pi(x)-\Pi_1(x)=\frac{x^{2m+1}e^x}{1.2.3\ldots m}\int_0^1 e^{-zx}z^m(z-1)^m dz,\]
nous servira d'abord d'exemple.

VIII. Dans ce cas facile, où l'on a simplement
\[f(z)=z(z-1),\]
je partirai, en supposant
\[\Theta(z)=xf^{m+1}(z)+(m+1)f^m(z)f'(z),\]
de l'identité suivante:
\[\begin{aligned} \frac{d[e^{-zx}\Theta(z)]}{dz}&=e^{-zx}[\Theta'(z)-x\Theta(z)] \\ &=e^{-zx}[-x^2f^{m+1}(z)+(m+1)f^m(z)f''(z) \\ &\quad+m(m+1)f^{m-1}\Sic{150}f'^2(z)], \end{aligned}\]
et j'observerai que
\[f'^2(z)=4z^2-4z+1=4f(z)+1,\quad f''(z)=2,\]
ce qui permet de l'écrire ainsi:
\[\begin{aligned} \frac{d[e^{-zx}\Theta(z)]}{dx}\Sic{151}&=e^{-zx}[-x^2f^{m+1}(z) \\ &\quad+(2m+1)(2m+2)f^m(z)+m(m+1)f^{m-1}(z)]. \end{aligned}\]

\NFolio{HM73b}{165}Nous aurons donc, en intégrant,
\[\begin{aligned} e^{-zx}\Theta(z)=&-x^2\int e^{-zx}f^{m+1}(z)dz+(2m+1)(2m+2)\int e^{-zx}f^m(z)dz \\ &+m(m+1)\int e^{-zx}f^{m-1}(z)dz, \end{aligned}\]
et ensuite, si nous prenons pour limites \(z=0\) et \(z=1\),
\[\begin{aligned} x^2\int_0^1 e^{-zx}f^{m+1}(z)dz=&(2m+1)(2m+2)\int_0^1 e^{-zx}f^m(z)dz \\ &+m(m+1)\int_0^1 e^{-zx}f^{m-1}(z)dz. \end{aligned}\]

Soit maintenant
\[\varepsilon_m=\frac{x^{2m+1}e^x}{1.2\ldots m}\int_0^1 e^{-zx}z^m(z-1)^m dz,\]
et cette relation deviendra
\[\varepsilon_{m+1}=(4m+2)\varepsilon_m+x^2\varepsilon_{m-1}.\]
C'est le résultat auquel nous voulions parvenir; en y supposant successivement \(m=1,\penalty300  2,\penalty300  3,\penalty300  \ldots\), les équations qu'on en tire
\[\begin{aligned} \varepsilon_2&=6\varepsilon_1+x^2\varepsilon_0, \\ \varepsilon_3&=10\varepsilon_2+x^2\varepsilon_1, \\ \varepsilon_4&=14\varepsilon_3+x^2\varepsilon_2, \\ \hdotsfor{2} \end{aligned}\]
donnent aisément la fraction continue
\[\frac{\varepsilon_1}{\varepsilon_0}=-\frac{x^2}{6+\frac{x^2}{10+\frac{x^2}{14+\ddots}}},\]
et il suffit d'employer les valeurs
\[\begin{aligned} \varepsilon_0&=xe^x\int_0^1 e^{-zx}dz=e^x-1, \\ \varepsilon_1&=x^3e^x\int_0^1 e^{-zx}z(z-1)dz=e^x(2-x)-2-x, \end{aligned}\] \NFolio{HM73b}{166}d'où l'on conclut
\[\frac{\varepsilon_1}{\varepsilon_0}=2-\frac{e^x+1}{e^x-1}x,\]
pour retrouver, sauf le changement de \(x\) en \(\frac{x}{2}\), le résultat de Lambert \Fn{Mémoire sur quelques propriétés remarquables des quantités transcendantes circulaires et logarithmiques (\emph{Mémoires de l'Académie des Sciences de Berlin}, année 1761, p. 265). \emph{Voir} aussi la Note IV des \emph{Éléments de Géométrie}, de Legendre, p. 288.}
\[\frac{e^x-1}{e^x+1}=\frac{x}{2+\frac{x^2}{6+\frac{x^2}{10+\frac{x^2}{14+\ddots}}}}.\]

En abordant maintenant le cas général et me proposant d'obtenir, à l'égard des intégrales définies
\[\int_0^a e^{-z}f^m(z)dz,\quad \int_0^b e^{-z}f^m(z)dz,\quad \ldots,\quad \int_0^h e^{-z}f^m(z)dz,\]
un algorithme qui permette de les calculer de proche en proche, pour toutes les valeurs du nombre entier \(m\), j'introduirai, afin de rendre les calculs plus symétriques, les modifications suivantes dans les notations précédemment admises. Je ferai
\[f(z)=(z-z_0)(z-z_1)\ldots(z-z_n),\]
au lieu de
\[f(z)=z(z-a)(z-b)\ldots(z-h),\]
de manière à considérer le polynome le plus général de degré \(n+1\); désignant ensuite par \(Z\) l'une quelconque des quantités \(z_1\), \(z_2\), \(\ldots\), \(z_n\), je raisonnerai sur l'intégrale
\[\int_{z_0}^Z e^{-z}f^m(z)dz,\]
qui donnera évidemment toutes celles que nous avons en vue, en faisant \(z_0=0\). Cela étant, voici la remarque qui m'a ouvert la voie et conduit à la méthode que je vais exposer.

\NFolio{HM73b}{167}IX. En intégrant les deux membres de la relation identique
\[\frac{d[e^{-z}f^m(z)]}{dz}=e^{-z}[mf^{m-1}(z)f'(z)-f^m(z)],\]
on obtient
\[e^{-z}f^m(z)=m\int e^{-z}f^{m-1}(z)f'(z)dz-\int e^{-z}f^m(z)dz,\]
et, par conséquent,
\[\int_{z_0}^Z e^{-z}f^m(z)dz=m\int_{z_0}^Z e^{-z}f^{m-1}(z)f'(z)dz,\]
ou encore
\[\begin{aligned} \int_{z_0}^Z e^{-z}f^m(z)dz=&m\int_{z_0}^Z\frac{e^{-z}f^m(z)}{z-z_0}dz \\ &+m\int_{z_0}^Z\frac{e^{-z}f^m(z)}{z-z_1}dz+\ldots+m\int_{z_0}^Z\frac{e^{-z}f^m(z)}{z-z_n}dz, \end{aligned}\]
d'après la formule
\[\frac{f'(z)}{f(z)}=\frac{1}{z-z_0}+\frac{1}{z-z_1}+\ldots+\frac{1}{z-z_n}.\]

Or ce sont ces nouvelles intégrales
\[\int_{z_0}^Z\frac{e^{-z}f^m(z)}{z-z_0}dz,\quad \int_{z_0}^Z\frac{e^{-z}f^m(z)}{z-z_1}dz,\quad \ldots,\quad \int_{z_0}^Z\frac{e^{-z}f^m(z)}{z-z_n}dz\]
qui donnent lieu à un système de relations récurrentes de la forme
\[\begin{aligned} \int_{z_0}^Z\frac{e^{-z}f^{m+1}(z)}{z-z_0}dz=&(00)\int_{z_0}^Z\frac{e^{-z}f^m(z)}{z-z_0}dz \\ &+(01)\int_{z_0}^Z\frac{e^{-z}f^m(z)}{z-z_1}dz+\ldots+(0n)\int_{z_0}^Z\frac{e^{-z}f^m(z)}{z-z_n}dz, \\ \int_{z_0}^Z\frac{e^{-z}f^{m+1}(z)}{z-z_1}dz=&(10)\int_{z_0}^Z\frac{e^{-z}f^m(z)}{z-z_0}dz \\ &+(11)\int_{z_0}^Z\frac{e^{-z}f^m(z)}{z-z_1}dz+\ldots+(1n)\int_{z_0}^Z\frac{e^{-z}f^m(z)}{z-z_n}dz, \\ \hdotsfor{2}, \\ \int_{z_0}^Z\frac{e^{-z}f^{m+1}(z)}{z-z_n}dz=&(n0)\int_{z_0}^Z\frac{e^{-z}f^m(z)}{z-z_0}dz \\ &+(n1)\int_{z_0}^Z\frac{e^{-z}f^m(z)}{z-z_1}dz+\ldots+(nn)\int_{z_0}^Z\frac{e^{-z}f^m(z)}{z-z_n}dz, \end{aligned}\] \NFolio{HM73b}{168}où les coefficients \((ik)\), ainsi que leur déterminant, s'obtiennent d'une manière facile, comme nous verrons.

C'est donc en opérant sur les éléments au nombre de \(n+1\), dans lesquels a été décomposée l'intégrale \(\int_{z_0}^Z e^{-z}f^m(z)dz\), que nous parvenons à sa détermination, au lieu de chercher, comme une analogie naturelle aurait paru l'indiquer, une expression linéaire de \(\int_{z_0}^Z e^{-z}f^{m+n+1}(z)dz\), au moyen de
\[\int_{z_0}^Z e^{-z}f^m(z)dz,\quad \int_{z_0}^Z e^{-z}f^{m+1}(z)dz,\quad \ldots,\quad \int_{z_0}^Z e^{-z}f^{m+n}(z)dz.\]

Mais soit, d'une manière plus générale, pour des valeurs entières quelconques des exposants,
\[F(z)=(z-z_0)^{\mu_0}(z-z_1)^{\mu_1}\ldots(z-z_n)^{\mu_n};\]
en intégrant les deux membres de l'identité
\[\frac{d[e^{-z}F(z)]}{dz}=e^{-z}[F'(z)-F(z)],\]
on aura
\[e^{-z}F(z)=\int e^{-z}F'(z)dz-\int e^{-z}F(z)dz,\]
d'où
\[\int_{z_0}^Z e^{-z}F(z)dz=\int_{z_0}^Z e^{-z}F'(z)dz.\]

Maintenant la formule
\[\frac{F'(z)}{F(z)}=\frac{\mu_0}{z-z_0}+\frac{\mu_1}{z-z_1}+\ldots+\frac{\mu_n}{z-z_n}\]
donne la décomposition suivante,
\[\begin{aligned} \int_{z_0}^Z e^{-z}F(z)dz=&\mu_0\int_{z_0}^Z\frac{e^{-z}F(z)dz}{z-z_0} \\ &+\mu_1\int_{z_0}^Z\frac{e^{-z}F(z)dz}{z-z_1}+\ldots+\mu_n\int_{z_0}^Z\frac{e^{-z}F(z)dz}{z-z_0}\Sic{152}, \end{aligned}\] \NFolio{HM73b}{169}qui conduira pareillement au calcul des divers termes de la suite
\[\int_{z_0}^Z e^{-z}F(z)dz,\quad \int_{z_0}^Z e^{-z}F(z)f(z)dz,\quad \ldots,\quad \int_{z_0}^Z e^{-z}F(z)f^k(z)dz;\]
effectivement, les éléments de décomposition de l'un quelconque d'entre eux s'expriment en fonction linéaire des quantités semblables qui se rapportent au terme précédent, ainsi qu'on va le montrer.

X. J'établirai pour cela qu'on peut toujours déterminer deux polynomes entiers de degré \(n\), \(\Theta(z)\) et \(\Theta_1(z)\), tels qu'on ait, en désignant par \(\zeta\) l'une des racines \(z_0\), \(z_1\), \(\ldots\), \(z_n\), la relation suivante:
\[\int\frac{e^{-z}F(z)f(z)}{z-\zeta}dz=\int\frac{e^{-z}F(z)\Theta_1(z)}{f(z)}dz-e^{-z}F(z)\Theta(z).\]

En effet, si, après avoir différentié les deux membres, nous multiplions par le facteur \(\frac{f(z)}{F(z)}\), il vient
\[\frac{f(z)}{z-\zeta}f(z)=\Theta_1(z)+\left[1-\frac{F'(z)}{F(z)}\right]f(z)\Theta(z)-f(z)\Theta'(z).\]

Or, \(f(z)\) étant divisible par \(z-\zeta\), le premier membre de cette égalité est un polynome entier de degré \(2n+1\); le second est du même degré, d'après la supposition admise à l'égard de \(\Theta(z)\) et \(\Theta_1(z)\), et, puisque chacun de ces polynomes renferme ainsi \(n+1\) coefficients indéterminés, on a bien le nombre nécessaire égal à \(2n+2\) de constantes arbitraires pour effectuer l'identification. Ce point établi, j'observe qu'en supposant \(z=z_i\) la fraction rationnelle \(\frac{F'(z)f(z)}{F(z)}\) a pour valeur \(\mu_i f'(z_i)\); on a, par conséquent, ces conditions
\[\begin{aligned} \Theta_1(z_0)&=\mu_0f'(z_0)\Theta(z_0), \\ \Theta_1(z_1)&=\mu_1f'(z_1)\Theta(z_1), \\ \hdotsfor{2}, \\ \Theta_1(z_n)&=\mu_nf'(z_n)\Theta(z_n), \end{aligned}\]
qui permettent, par la formule d'interpolation, de calculer immédiatement \(\Theta_1(z)\), lorsque \(\Theta(z)\) sera connu. Nous avons de cette \NFolio{HM73b}{170}manière, en effet, l'expression suivante,
\[\frac{\Theta_1(z)}{f(z)}=\frac{\mu_0\Theta(z_0)}{z-z_0}+\frac{\mu_1\Theta(z_1)}{z-z_1}+\ldots+\frac{\mu_n\Theta(z_n)}{z-z_n},\]
dont nous ferons bientôt usage. Pour obtenir maintenant \(\Theta(z)\), je reprends la relation proposée, en divisant les deux membres par \(f(z)\), ce qui donne
\[\frac{f(z)}{z-\zeta}=\frac{\Theta_1(z)}{f(z)}+\left[1-\frac{F'(z)}{F(z)}\right]\Theta(z)-\Theta'(z),\]
et je remarque que, la fraction \(\frac{\Theta_1(z)}{f(z)}\) n'ayant pas de partie entière, on est amené à cette conséquence, que le polynome cherché doit être tel que la partie entière de l'expression
\[\left[1-\frac{F'(z)}{F(z)}\right]\Theta(z)-\Theta'(z)\]
soit égale au quotient \(\frac{f(z)}{z-\zeta}\). C'est ce qui conduit aisément à la détermination de \(\Theta(z)\). Soit d'abord, à cet effet,
\[f(z)=z^{n+1}+p_1z^n+p_2z^{n-1}+\ldots+p_{n+1},\]
ce qui donnera
\[\begin{array}{r|r|r} \frac{f(z)}{z-\zeta}=z^n+\zeta & z^{n-1}+\zeta^2 & z^{n-2}+\ldots+\zeta^n \\[7pt] +p_1 & +p_1\zeta & +p_1\zeta^{n-1} \\ & +p_2 & +p_2\zeta^{n-2} \\ & & \ldots \\ & & +p_n, \end{array}\]
ou plutôt
\[\frac{f(z)}{z-\zeta}=z^n+\zeta_1z^{n-1}+\zeta_2z^{n-2}+\ldots+\zeta_n,\]
en écrivant, pour abréger,
\[\zeta_i=\zeta^i+p_1\zeta^{i-1}+p_2\zeta^{i-2}+\ldots+p_i.\]

Soit encore
\[\Theta(z)=\alpha_0z^n+\alpha_1z^{n-1}+\alpha_2z^{n-2}+\ldots+\alpha_n,\]
et développons la fonction \(\frac{F'(z)}{F(z)}\) suivant les puissances descendantes \NFolio{HM73b}{171}de la variable, afin d'obtenir la partie entière du produit \(\frac{F'(z)}{F(z)}\Theta(z)\). Il viendra ainsi, en posant \(s_i=\mu_0z_0^i+\mu_1z_1^i+\mu_2z_2^i+\ldots+\mu_nz_n^i\),
\[\frac{F'(z)}{F(z)}=\frac{s_0}{z}+\frac{s_1}{z^2}+\frac{s_2}{z^3}+\ldots,\]
et, par conséquent,
\[\begin{array}{r|r|l} \frac{F'(z)}{F(z)}\Theta(z)=\alpha_0s_0z^{n-1}+\alpha_1s_0 & z^{n-2}+\alpha_2s_0 & z^{n-3}+\ldots. \\[7pt] +\alpha_0s_1 & +\alpha_1s_1 & \\ & +\alpha_0s_2 & \end{array}\]

Les équations en \(\alpha_0\), \(\alpha_1\), \(\alpha_2\), \(\ldots\), auxquelles nous sommes amené par l'identification, sont donc
\[\begin{aligned} 1&=\alpha_0, \\ \zeta_1&=\alpha_1-\alpha_0(s_0+n), \\ \zeta_2&=\alpha_2-\alpha_1(s_0+n-1)-\alpha_0s_1, \\ \zeta_3&=\alpha_3-\alpha_2(s_0+n-2)-\alpha_1s_1-\alpha_0s_2, \\ \hdotsfor{2} \end{aligned}\]

Elles donnent
\[\begin{aligned} \alpha_0&=1, \\ \alpha_1&=\zeta_1+s_0+n, \\ \alpha_2&=\zeta_2+(s_0+n-1)\zeta_1+(s_0+n)(s_0+n-1)+s_1, \\ \hdotsfor{2}, \end{aligned}\]
et montrent que \(\alpha_0\), \(\alpha_1\), \(\alpha_2\), \(\ldots\) sont des polynomes en \(\zeta\) ayant pour coefficients des fonctions entières et à coefficients entiers de \(s_0\), \(s_1\), \(s_2\), \(\ldots\) et par suite des racines \(z_0\), \(z_1\), \(\ldots\), \(z_n\). On voit de plus que \(\alpha_i\) est un polynome de degré \(i\) dans lequel le coefficient de \(\zeta^i\) est égal à l'unité; ainsi, en posant pour plus de clarté
\[\alpha_i=\theta_i(\zeta),\]
et écrivant désormais \(\Theta(z,\zeta)\) au lieu de \(\Theta(z)\), afin de mettre \(\zeta\) en évidence, nous aurons
\[\Theta(z,\zeta)=z^n+\theta_1(\zeta)z^{n-2}+\theta_2(\zeta)z^{n-3}\Sic{153}+\ldots+\theta_n(\zeta).\]

De là résulte, pour le polynome \(\Theta_1(z)\), la formule
\[\frac{\Theta_1(z)}{f(z)}=\frac{\mu_0\Theta(z_0,\zeta)}{z-z_0}+\frac{\mu_1\Theta(z_1,\zeta)}{z-z_1}+\ldots+\frac{\mu_n\Theta(z_n,\zeta)}{z-z_n},\] \NFolio{HM73b}{172}et l'on en tire immédiatement le résultat que nous nous sommes proposé d'obtenir. Il suffit, en effet, de prendre les intégrales entre les limites \(z_0\) et \(Z\) dans la relation
\[\int\frac{e^{-z}F(z)f(z)}{z-\zeta}dz=\int\frac{e^{-z}F(z)\Theta_1(z)}{f(z)}dz-e^{-z}F(z)\Theta(z),\]
ce qui donne
\[\begin{aligned} \int_{z_0}^Z\frac{e^{-z}F(z)f(z)}{z-\zeta}dz=&\int_{z_0}^Z\frac{e^{-z}F(z)\Theta_1(z)}{f(z)}dz \\ =&\mu_0\Theta(z_0,\zeta)\int_{z_0}^Z\frac{e^{-z}F(z)}{z-z_0}dz, \\ &+\mu_1\Theta(z_1,\zeta)\int_{z_0}^Z\frac{e^{-z}F(z)}{z-z_1}dz, \\ &\hdotsfor{1}, \\ &+\mu_n\Theta(z_n,\zeta)\int_{z_0}^Z\frac{e^{-z}F(z)}{z-z_n}dz. \end{aligned}\]

C'est surtout dans le cas où l'on suppose
\[\mu_0=\mu_1=\ldots=\mu_n=m,\]
que nous ferons usage de cette équation; si l'on fait alors
\[m\Theta(z_i,z_k\Sic{154})=(ik),\]
et qu'on prenne \(\zeta\) successivement égal à \(z_0\), \(z_1\), \(\ldots\), \(z_n\), on en conclut, comme on voit, les relations précédemment énoncées, qui résultent de celle-ci,
\[\begin{aligned} \int_{z_0}^Z\frac{e^{-z}f^{m+1}(z)}{z-z_i}dz=&(i0)\int_{z_0}^Z\frac{e^{-z}f^m(z)}{z-z_0}dz \\ &+(i1)\int_{z_0}^Z\frac{e^{-z}f^m(z)}{z-z_1}dz+\ldots+(in)\int_{z_0}^Z\frac{e^{-z}f^m(z)}{z-z_n}dz, \end{aligned}\]
pour \(i=0,\penalty300  1,\penalty300  2,\penalty300  \ldots,\penalty300  n\). Je resterai encore cependant dans le cas général pour établir la proposition suivante:

X\Sic{155}. \emph{Soient \(\Delta\) et \(\delta\) les déterminants}
\[\begin{vmatrix} \Theta(z_0,z_0) & \Theta(z_1,z_0) & \ldots & \Theta(z_n,z_0) \\ \Theta(z_0,z_1) & \Theta(z_1,z_1) & \ldots & \Theta(z_n,z_1) \\ \hdotsfor{4} \\ \Theta(z_0,z_n) & \Theta(z_1,z_n) & \ldots & \Theta(z_n,z_n) \end{vmatrix}\] \NFolio{HM73b}{173}\emph{et}
\[\begin{vmatrix} 1 & 1 & \ldots & 1 \\ z_0 & z_1 & \ldots & z_n \\ z_0^2 & z_1^2 & \ldots & z_n^2 \\ \hdotsfor{4} \\ z_0^n & z_1^n & \ldots & z_n^n \end{vmatrix};\]
\emph{je dis qu'on a}
\[\Delta=\delta^2.\]

Effectivement, l'expression de \(\Theta(z,\zeta)\) sous la forme
\[\Theta(z,\zeta)=z^n+\theta_1(\zeta)z^{n-1}+\theta_2(\zeta)z^{n-2}+\ldots+\theta_n(\zeta)\]
montre que \(\Delta\) est le produit des deux déterminants
\[\begin{vmatrix} 1 & 1 & \ldots & 1 \\ z_0 & z_1 & \ldots & z_n \\ z_0^2 & z_1^2 & \ldots & z_n^2 \\ \hdotsfor{4} \\ z_0^n & z_1^n & \ldots & z_n^n \end{vmatrix}\]
et
\[\begin{vmatrix} 1 & 1 & \ldots & 1 \\ \theta_1(z_0) & \theta_1(z_1) & \ldots & \theta_1(z_n) \\ \theta_2(z_0) & \theta_2(z_1) & \ldots & \theta_2(z_n) \\ \hdotsfor{4} \\ \theta_n(z_0) & \theta_n(z_1) & \ldots & \theta_n(z_n) \end{vmatrix}.\]

Mais \(\theta_i(\zeta)\) étant un polynome en \(\zeta\) du degré \(i\) seulement, de sorte qu'on peut faire
\[\theta_i(\zeta)=\zeta^i+r\zeta^{i-1}+s\zeta^{i-2}+\ldots,\]
cette seconde quantité, d'après les théorèmes connus, se réduit simplement à la première, et l'on a bien, comme nous voulions l'établir,
\[\Delta=\delta^2.\]

Cela posé, soient
\[\begin{aligned} \varepsilon_m&=\frac{1}{1.2\ldots m}\int_{z_0}^Z e^{-z}f^m(z)dz, \\ \varepsilon_m^i&=\frac{1}{1.2\ldots m-1}\int_{z_0}^Z\frac{e^{-z}f^m(z)}{z-z_i}dz; \end{aligned}\] \NFolio{HM73b}{174}la relation établie page 167
\[\begin{aligned} \int_{z_0}^Z e^{-z}f^m(z)dz=&m\int_{z_0}^Z\frac{e^{-z}f^m(z)}{z-z_0}dz \\ &+m\int_{z_0}^Z\frac{e^{-z}f^m(z)}{z-z_1}dz+\ldots+m\int_{z_0}^Z\frac{e^{-z}f^m(z)}{z-z_n}dz \end{aligned}\]
deviendra plus simplement
\[\varepsilon_m=\varepsilon_m^0+\varepsilon_m^1+\ldots+\varepsilon_m^n;\]
et celle-ci,
\[\begin{aligned} \int_{z_0}^Z\frac{e^{-z}f^{m+1}(z)}{z-\zeta}dz=&m\Theta(z_0,\zeta)\int_{z_0}^Z\frac{e^{-z}f^m(z)}{z-z_0}dz \\ &+m\Theta(z_1,\zeta)\int_{z_0}^Z\frac{e^{-z}f^m(z)}{z-z_1}dz+\ldots \\ &+m\Theta(z_n,\zeta)\int_{z_0}^Z\frac{e^{-z}f^m(z)}{z-z_n}dz, \end{aligned}\]
en supposant successivement \(\zeta=z_0,\penalty300  z_1,\penalty300  \ldots,\penalty300  z_n\), nous donnera la substitution suivante, que je désignerai par \(S_m\), à savoir
\[\begin{aligned} \varepsilon_{m+1}^0&=\Theta(z_0,z_0)\varepsilon_m^0+\Theta(z_1,z_0)\varepsilon_m^1+\ldots+\Theta(z_n,z_0)\varepsilon_m^n, \\ \varepsilon_{m+1}^1&=\Theta(z_0,z_1)\varepsilon_m^0+\Theta(z_1,z_1)\varepsilon_m^1+\ldots+\Theta(z_n,z_1)\varepsilon_m^n, \\ \hdotsfor{2}, \\ \varepsilon_{m+1}^n&=\Theta(z_0,z_n)\varepsilon_m^0+\Theta(z_1,z_n)\varepsilon_m^1+\ldots+\Theta(z_n,z_n)\varepsilon_m^n. \end{aligned}\]

Si l'on compose maintenant de proche\Sic{156} \(S_1\), \(S_2\), \(\ldots\), \(S_{m-1}\), on en déduira les expressions de \(\varepsilon_m^0\), \(\varepsilon_m^1\), \(\ldots\), \(\varepsilon_m^n\) en \(\varepsilon_1^0\), \(\varepsilon_1^1\), \(\ldots\), \(\varepsilon_1^n\), que je représenterai ainsi:
\[\begin{aligned} \varepsilon_m^0&=A_0\varepsilon_1^0+A_1\varepsilon_1^1+\ldots+A_n\varepsilon_1^n, \\ \varepsilon_m^1&=B_0\varepsilon_1^0+B_1\varepsilon_1^1+\ldots+B_n\varepsilon_1^n, \\ \hdotsfor{2}, \\ \varepsilon_m^n&=L_0\varepsilon_1^0+L_1\varepsilon_1^1+\ldots+L_n\varepsilon_1^n, \end{aligned}\]
et le déterminant de cette nouvelle substitution, étant égal au produit des déterminants des substitutions composantes, sera \(\delta^{2(m-1)}\). Il nous reste encore à remplacer \(\varepsilon_1^0\), \(\varepsilon_1^1\), \(\ldots\), \(\varepsilon_1^n\) par leurs valeurs pour avoir les expressions des quantités \(\varepsilon_m^i\) sous la forme appropriée à notre objet. Ces valeurs s'obtiennent facilement, comme on va voir.

\NFolio{HM73b}{175}XII. J'applique à cet effet la formule générale
\[\int e^{-z}F(z)dz=-e^{-z}\mathcal{F}(z),\]
en supposant
\[F(z)=\frac{f(z)}{z-\zeta},\]
c'est-à-dire
\[\begin{array}{r|r|l} F(z)=z^n+\zeta & z^{n-1}+\zeta^2 & z^{n-2}+\ldots. \\ +p_1 & +p_1\zeta & \\ & +p_2 & \end{array}\]

Il est aisé de voir alors que \(\mathcal{F}(z)\) devient une expression entière en \(z\) et \(\zeta\), entièrement semblable à \(\Theta(z,\zeta)\), de sorte que, si on la désigne par \(\Phi(z,\zeta)\), on a
\[\Phi(z,\zeta)=z^n+\varphi_1(\zeta)z^{n-1}+\varphi_2(\zeta)z^{n-2}+\ldots+\varphi_n(\zeta),\]
\(\varphi_i(\zeta)\) étant un polynome en \(\zeta\) de degré \(i\), dans lequel le coefficient de \(\zeta^i\) est l'unité. Ainsi l'on obtient, en particulier,
\[\begin{aligned} \varphi_1(\zeta)&=\zeta+p_1+n, \\ \varphi_2(\zeta)&=\zeta^2+(p_1+n-1)\zeta+p_2+(n-1)p_1+n(n-1), \\ \hdotsfor{2}, \end{aligned}\]
et l'analogie de forme avec \(\Theta(z,\zeta)\) montre que le déterminant
\[\begin{vmatrix} \Phi(z_0,z_0) & \Phi(z_1,z_0) & \ldots & \Phi(z_n,z_0) \\ \Phi(z_0,z_1) & \Phi(z_1,z_1) & \ldots & \Phi(z_n,z_1) \\ \hdotsfor{4} \\ \Phi(z_0,z_n) & \Phi(z_1,z_n) & \ldots & \Phi(z_n,z_n) \end{vmatrix}\]
est encore égal à \(\delta^2\). Cela posé, nous tirons de la relation
\[\int_{z_0}^Z\frac{e^{-z}f(z)}{z-\zeta}dz=e^{-z_0}\Phi(z_0,\zeta)-e^{-Z}\Phi(Z,\zeta),\]
en supposant \(\zeta=z_i\), la valeur cherchée
\[\varepsilon_1^i=e^{-z_0}\Phi(z_0,z_i)-e^{-Z}\Phi(Z,z_i).\]

Or, voici les expressions des quantités \(\varepsilon_m^i\) qui en résultent.

Soient
\[\begin{aligned} \mathcal{A}&=A_0\Phi(Z,z_0)+A_1\Phi(Z,z_1)+\ldots+A_n\Phi(Z,z_n), \\ \mathcal{B}&=B_0\Phi(Z,z_0)+B_1\Phi(Z,z_1)+\ldots+B_n\Phi(Z,z_n), \\ \hdotsfor{2}, \\ \mathcal{L}&=L_0\Phi(Z,z_0)+L_1\Phi(Z,z_1)+\ldots+L_n\Phi(Z,z_n), \end{aligned}\] \NFolio{HM73b}{176}et convenons de représenter par \(\mathcal{A}_0\), \(\mathcal{B}_0\), \(\ldots\), \(\mathcal{L}_0\) les valeurs obtenues pour \(Z=z_0\); on aura
\[\begin{aligned} \varepsilon_m^0&=e^{-z_0}\mathcal{A}_0-e^{-Z}\mathcal{A}, \\ \varepsilon_m^1&=e^{-z_0}\mathcal{B}_0-e^{-Z}\mathcal{B}, \\ \hdotsfor{2}, \\ \varepsilon_m^n&=e^{-z_0}\mathcal{L}_0-e^{-Z}\mathcal{L}. \end{aligned}\]

Dans ces formules, \(Z\) désigne l'une quelconque des quantités \(z_1\), \(z_2\), \(\ldots\), \(z_n\); maintenant, si nous voulons mettre en évidence le résultat correspondant à \(Z=z_k\), nous conviendrons, en outre, de représenter, d'une part, par \(\mathcal{A}_k\), \(\mathcal{B}_k\), \(\ldots\), \(\mathcal{L}_k\), et de l'autre par \(\eta_k^0\), \(\eta_k^1\), \(\ldots\), \(\eta_k^n\) les valeurs que prennent, dans ce cas, les coefficients \(\mathcal{A}\), \(\mathcal{B}\), \(\ldots\), \(\mathcal{L}\) et les quantités \(\varepsilon_m^0\), \(\varepsilon_m^1\), \(\ldots\), \(\varepsilon_m^n\). On obtient ainsi les équations
\[\begin{aligned} \eta_k^0&=e^{-z_0}\mathcal{A}_0-e^{-z_k}\mathcal{A}_k, \\ \eta_k^1&=e^{-z_0}\mathcal{B}_0-e^{-z_k}\mathcal{B}_k, \\ \hdotsfor{2}, \\ \eta_k^n&=e^{-z_0}\mathcal{L}_0-e^{-z_k}\mathcal{L}_k, \end{aligned}\]
qui vont nous conduire à la seconde démonstration que j'ai annoncée de l'impossibilité d'une relation de la forme
\[e^{z_0}N_0+e^{z_0}\Sic{157}N_1+\ldots+e^{z_n}N_n=0,\]
les exposants \(z_0\), \(z_1\), \(\ldots\), \(z_n\) étant supposés entiers, ainsi que les coefficients \(N_0\), \(N_1\), \(\ldots\), \(N_n\).

XIII. Je dis en premier lieu que \(\varepsilon_m^i\) peut devenir plus petit que toute quantité donnée, pour une valeur suffisamment grande de \(m\). Effectivement, l'exponentielle \(e^{-z}\) étant toujours positive, on a, comme on sait,
\[\int_{z_0}^Z e^{-z}F(z)dz=F(\xi)\int_{z_0}^Z e^{-z}dz=F(\xi)(e^{-z_0}-e^{-Z}),\]
\(F(z)\) étant une fonction quelconque et \(\xi\) une quantité comprise entre les limites \(z_0\) et \(Z\) de l'intégrale. Or, en supposant
\[F(z)=\frac{f^m(z)}{z-z_1}\Sic{158},\] \NFolio{HM73b}{177}on aura cette expression
\[\varepsilon_m^i=\frac{f^{m-1}(\xi)}{1.2\ldots m-1}\frac{f(\xi)}{\xi-z_i}(e^{-z_0}-e^{-Z}),\]
qui met en évidence la propriété énoncée. Cela posé, je tire des équations
\[\begin{aligned} \eta_1^0&=e^{-z_0}\mathcal{A}_0-e^{-z_1}\mathcal{A}_1, \\ \eta_2^0&=e^{-z_0}\mathcal{A}_0-e^{-z_2}\mathcal{A}_2, \\ \hdotsfor{2}, \\ \eta_n^0&=e^{-z_0}\mathcal{A}_0-e^{-z_n}\mathcal{A}_n, \end{aligned}\]
la relation suivante,
\[\begin{aligned} &e^{z_1}\eta_1^0N_1+e^{z_2}\eta_2^0N_2+\ldots+e^{z_n}\eta_n^0N_n \\ &\quad=e^{-z_0}(e^{z_1}N_1+e^{z_2}N_2+\ldots+e^{z_n}N_n)\mathcal{A}_0 \\ &\quad-(\mathcal{A}_1N_1+\mathcal{A}_2N_2+\ldots+\mathcal{A}_nN_n). \end{aligned}\]

Si l'on introduit la condition
\[e^{z_0}N_0+e^{z_1}N_1+\ldots+e^{z_n}N_n=0,\]
elle devient
\[\begin{aligned} &e^{z_1}\eta_1^0N_1+e^{z_2}\eta_2^0N_2+\ldots+e^{z_n}\eta_n^0N_n \\ &\quad=-(\mathcal{A}_0N_0+\mathcal{A}_1N_1+\ldots+\mathcal{A}_nN_n). \end{aligned}\]

Or, en supposant que \(z_0\), \(z_1\), \(\ldots\), \(z_n\) soient entiers, il en est de même des quantités \(\Theta(z_i,z_k)\), \(\Phi(z_i,z_k)\), et, par conséquent, de \(\mathcal{A}_0\), \(\mathcal{A}_1\), \(\ldots\), \(\mathcal{A}_n\). Nous avons donc un nombre entier
\[\mathcal{A}_0N_0+\mathcal{A}_1N_1+\ldots+\mathcal{A}_nN_n,\]
qui décroît indéfiniment avec \(\eta_1^0\), \(\eta_1^1\), \(\ldots\), \(\eta_1^n\)\Sic{159}, lorsque \(m\) augmente; il en résulte que, à partir d'une certaine valeur de \(m\), et pour toutes les valeurs plus grandes, on aura
\[\mathcal{A}_0N_0+\mathcal{A}_1N_1+\ldots+\mathcal{A}_nN_n=0,\]
et, comme on obtient pareillement les conditions
\[\begin{gathered} \mathcal{B}_0N_0+\mathcal{B}_1N_1+\ldots+\mathcal{B}_nN_n=0, \\ \hdotsfor{1}, \\ \mathcal{L}_0N_0+\mathcal{L}_1N_1+\ldots+\mathcal{L}_nN_n=0, \end{gathered}\]
la relation
\[e^{z_0}N_0+e^{z_1}N_1+\ldots+e^{z_n}N_n=0\] \NFolio{HM73b}{178}a pour conséquence que le déterminant
\[\Delta=\begin{vmatrix} \mathcal{A}_0 & \mathcal{A}_1 & \ldots & \mathcal{A}_n \\ \mathcal{B}_0 & \mathcal{B}_1 & \ldots & \mathcal{B}_n \\ \hdotsfor{4} \\ \mathcal{L}_0 & \mathcal{L}_1 & \ldots & \mathcal{L}_n \end{vmatrix}\]
doit nécessairement être nul. Mais, d'après les expressions des quantités \(\mathcal{A}_k\), \(\mathcal{B}_k\), \(\ldots\), \(\mathcal{L}_k\), \(\Delta\) est le produit de ces deux autres déterminants
\[\begin{vmatrix} A_0 & A_1 & \ldots & A_n \\ B_0 & B_1 & \ldots & B_n \\ \hdotsfor{4} \\ L_0 & L_1 & \ldots & L_n \end{vmatrix}\]
et
\[\begin{vmatrix} \Phi(z_0,z_0) & \Phi(z_1,z_0) & \ldots & \Phi(z_n,z_0) \\ \Phi(z_0,z_1) & \Phi(z_1,z_1) & \ldots & \Phi(z_n,z_1) \\ \hdotsfor{4} \\ \Phi(z_0,z_n) & \Phi(z_1,z_n) & \ldots & \Phi(z_n,z_n) \end{vmatrix},\]
dont le premier a pour valeur \(\delta^{2(m-1)}\), et le second \(\delta^2\). On a donc \(\Delta=\delta^{2m}\), et il est ainsi démontré, d'une manière entièrement rigoureuse, que la relation supposée est impossible, et que, par suite, le nombre \(e\) n'est point compris dans les irrationnelles algébriques.

XIV. Il ne sera pas inutile de donner quelques exemples du mode d'approximation des quantités auquel nous avons été conduits, et je considérerai d'abord le cas le plus simple, où l'on ne considère que la seule exponentielle \(e^x\). En faisant alors \(f(z)=z(z-x)\), nous aurons
\[\varepsilon_m=\frac{1}{1.2\ldots m}\int_0^x e^{-z}z^m(z-x)^m dz\]
et
\[\begin{aligned} \varepsilon_m^0&=\frac{1}{1.2\ldots m-1}\int_0^x e^{-z}z^{m-1}(z-x)^m dz, \\ \varepsilon_m^1&=\frac{1}{1.2\ldots m-1}\int^x\Sic{160} e^{-z}z^m(z-x)^{m-1}dz. \end{aligned}\] \NFolio{HM73b}{179}Or on obtient immédiatement
\[\Theta(z,\zeta)=z+\zeta+2m+1-x,\]
d'où
\[\begin{array}{ll} \Theta(0,0)=2m+1-x, & \Theta(x,0)=2m+1, \\ \Theta(0,x)=2m+1, & \Theta(x,x)=2m+1+x, \end{array}\]
et, par conséquent, ces relations
\[\begin{aligned} \varepsilon_{m+1}^0&=(2m+1-x)\varepsilon_m^0+(2m+1)\varepsilon_m^1, \\ \varepsilon_{m+1}^1&=(2m+1)\varepsilon_m^0+(2m+1+x)\varepsilon_m^1. \end{aligned}\]

J'observerai maintenant qu'il vient, en retranchant membre à membre,
\[\varepsilon_{m+1}^1-\varepsilon_{m+1}^0=x(\varepsilon_m^0+\varepsilon_m^1),\]
de sorte que, ayant
\[\varepsilon_m=\varepsilon_m^0+\varepsilon_m^1,\]
on en conclut
\[\varepsilon_{m+1}^1-\varepsilon_{m+1}^0=x\varepsilon_m.\]

Joignons à cette équation la suivante:
\[\varepsilon_{m+1}^1+\varepsilon_{m+1}^0=\varepsilon_{m+1};\]
nous en déduirons les valeurs
\[\varepsilon_{m+1}^1=\frac{\varepsilon_{m+1}+x\varepsilon_m}{2},\quad \varepsilon_{m+1}^0=\frac{\varepsilon_{m+1}-x\varepsilon_m}{2},\]
et, si l'on y change \(m\) en \(m-1\), une simple substitution, par exemple, dans la relation
\[\varepsilon_{m+1}^0=(2m+1-x)\varepsilon_m^0+(2m+1)\varepsilon_m^1,\]
donnera le résultat précédemment obtenu (p. 165),
\[\varepsilon_{m+1}=(4m+2)\varepsilon_m+x^2\varepsilon_{m-1}.\]

Soient, en second lieu,
\[n=2,\quad z_0=0,\quad z_1=1,\quad z_2=2,\]
d'où
\[f(z)=z(z-1)(z-2)=z^3-3z^2+2z;\]
on trouvera
\[\Theta(z,\zeta)=z^2+(\zeta-1)z+(\zeta-1)^2+3m(z+\zeta+1)+9m^2,\] \NFolio{HM73b}{180}et, par conséquent,
\[\begin{array}{lll} \Theta(0,0)=9m^2+3m+1, & \Theta(0,1)=9m^2+6m, & \Theta(0,2)=9m^2+9m+1, \\ \Theta(1,0)=9m^2+6m+1, & \Theta(1,1)=9m^2+9m+1, & \Theta(1,2)=9m^2+12m+3, \\ \Theta(2,0)=9m^2+9m+3, & \Theta(2,1)=9m^2+12m+4, & \Theta(2,2)=9m^2+15m+7. \end{array}\]

En particulier, pour \(m=1\), nous aurons
\[\begin{aligned} \varepsilon_2^0&=13\varepsilon_1^0+16\varepsilon_1^1+21\varepsilon_1^2, \\ \varepsilon_2^1&=15\varepsilon_1^0+19\varepsilon_1^1+25\varepsilon_1^2, \\ \varepsilon_2^2&=19\varepsilon_1^0+24\varepsilon_1^1+31\varepsilon_1^2; \end{aligned}\]
d'ailleurs il vient facilement
\[\Phi(z,\zeta)=z^2+(\zeta-1)z+(\zeta-1)^2,\]
ce qui donne
\[\begin{aligned} \varepsilon_1^0&=1-e^{-Z}(Z^2-Z+1), \\ \varepsilon_1^1&=-e^{-Z}Z^2, \\ \varepsilon_1^2&=1-e^{-Z}(Z^2+Z+1); \end{aligned}\]
on en conclut
\[\begin{aligned} \varepsilon_2^0&=34-e^{-Z}(50Z^2+8Z+34), \\ \varepsilon_2^1&=40-e^{-Z}(59Z^2+10Z+40), \\ \varepsilon_2^2&=50-e^{-Z}(74Z^2+12Z+50). \end{aligned}\]

De là résulte que
\[\begin{gathered} \varepsilon_1=\varepsilon_1^0+\varepsilon_1^1+\varepsilon_1^2=2-e^{-Z}(3Z^2+2), \\ \varepsilon_2=\varepsilon_2^0+\varepsilon_2^1+\varepsilon_2^2=124-e^{-Z}(183Z^2+30Z+124); \end{gathered}\]
et, si l'on fait successivement \(Z=1\), \(Z=2\), l'expression de \(\varepsilon_1\) fournit les valeurs approchées
\[e=\frac{5}{2},\quad e^2=\frac{14}{2}=7,\]
et l'expression de \(\varepsilon_2\) les suivantes:
\[e=\frac{337}{124},\quad e^2=\frac{916}{124},\]
où l'erreur ne porte que sur les dix-millièmes. En supposant ensuite \NFolio{HM73b}{181}\(m=2\), ce qui donnera \Fn{Dans le texte d'Hermite, on trouve au dernier terme du second membre de la troisième ligne le coefficient 75. M. Bourget, en refaisant les calculs, a trouvé le coefficient 73; cette rectification a amené des modifications assez importantes dans les valeurs de \(e\) et de \(e^2\), dont l'approximation monte, de ce fait, aux dix-millionièmes. E. P.}
\[\begin{aligned} \varepsilon_3^0&=43\varepsilon_2^0+49\varepsilon_2^1+57\varepsilon_2^2, \\ \varepsilon_3^1&=48\varepsilon_2^0+55\varepsilon_2^1+64\varepsilon_2^2, \\ \varepsilon_3^2&=55\varepsilon_2^0+63\varepsilon_2^1+73\varepsilon_2^2, \end{aligned}\]
nous obtiendrons
\[\begin{aligned} \varepsilon_3^0&=6272-e^{-Z}(9259Z^2+1518Z+6272), \\ \varepsilon_3^1&=7032-e^{-Z}(10381Z^2+1702Z+7032), \\ \varepsilon_3^2&=8040-e^{-Z}(11869Z^2+1946Z+8040), \end{aligned}\]
d'où
\[\varepsilon_3=21344-e^{-Z}(31509Z^2+5166Z+21344),\]
et, par suite,
\[e=\frac{58019}{21344},\quad e^2=\frac{157712}{21344},\]
l'erreur portant sur les dix-millionièmes.

\clearpage\endgroup
\begingroup\EnterLanguage{en}{or}{English}{Original}\EnModtrue
\bookmark[dest=Hermite-en-1,level=0]{English AI translation}
\selectlanguage{english}\frenchspacing
\clearpage\AtKey{\Here-1}
\UnitStart{1}{No. 1}{1. Two letters to Jacobi (1843)}
\Source{\emph{J.~reine angew.\ Math.} 32 (1846), pp.~277--299; \emph{\OE uvres}~I, pp.~10--37}
\PaperTitle{\NFolio{HM43}{10}Extracts from Two Letters from Mr. Charles Hermite to Mr. Jacobi.}
\Center{Volume I of Jacobi's \emph{Opuscula mathematica}, 1846, and \emph{Journal de Crelle}, Volume 32.}
\Head{I.}
\Right{Paris, January 1843.}
In studying your memoir published in the \emph{Journal de Mr. Crelle} under the title \emph{De functionibus quadrupliciter periodicis quibus theoria transcendentium Abelianarum innititur}\Qm{1}\Qt{1}{``On quadruply periodic functions on which the theory of Abelian transcendental functions rests''}, I was led to a theorem on the division of the arguments of these functions, analogous to the one you gave in the third volume of the same journal for finding the simplest expression for the roots of the equations treated by Abel. Mr. Liouville has urged me to write and submit this work to you. May I venture to hope, sir, that you will be so good as to receive it with all the indulgence it needs?

Let
\[\begin{gathered} \Delta(x)=\sqrt{[x(1-x)(1-\varkappa^{2}x)(1-\lambda^{2}x)(1-\mu^{2}x)]}; \\ u=\int_{0}^{x}\frac{(\alpha+\beta x)\partial x}{\Delta(x)}+\int_{0}^{y}\frac{(\alpha+\beta y)\partial y}{\Delta(y)}, \\ u'=\int_{0}^{x}\frac{(\alpha'+\beta' x)\partial x}{\Delta(x)}+\int_{0}^{y}\frac{(\alpha'+\beta' y)\partial y}{\Delta(y)}, \\ x=\lambda_{0}(u, u'), \quad y=\lambda_{1}(u, u'). \end{gathered}\]
\NFolio{HM43}{11}For brevity, put
\[x_{n}=\lambda_{0}(nu, nu'), \quad y_{n}=\lambda_{1}(nu, nu')\]
these two quantities will be determined simultaneously by the two roots of a quadratic equation
\[Ux_{n}^{2}+U'x_{n}+U''=0\]
whose coefficients will be rational functions of \(x\), \(y\), \(\Delta(x)\), \(\Delta(y)\). I have found them to be of the form \(P+Q\Delta(x)\Delta(y)\), where \(P\) and \(Q\) are rational functions of \(x\) and \(y\), but this observation is immaterial to what follows.

I will start from the fact that the simultaneous roots of the two equations
\[\EqKey{en-eq-5-A}Ux_{n}^{2}+U'x_{n}+U''=0, \quad Uy_{n}^{2}+U'y_{n}+U''=0 \tag{A}\]
are given by the formulas
\[\begin{aligned} x=\lambda_{0}\Bigg(&u+\frac{mi_{1}\sqrt{-1}+m'i_{2}+m''i_{3}\sqrt{-1}+m'''i_{4}}{n}, \\ &u'+\frac{mi_{1}'\sqrt{-1}+m'i_{2}'+m''i_{3}'\sqrt{-1}+m'''i_{4}'}{n}\Bigg), \\ y=\lambda_{1}\Bigg(&u+\frac{mi_{1}\sqrt{-1}+m'i_{2}+m''i_{3}\sqrt{-1}+m'''i_{4}}{n}, \\ &u'+\frac{mi_{1}'\sqrt{-1}+m'i_{2}'+m''i_{3}'\sqrt{-1}+m'''i_{4}'}{n}\Bigg), \end{aligned}\]
when we give the integers \(m\), \(m'\), \(m''\), \(m'''\) the values 0, 1, 2, \(\ldots\), \(n-1\).

With this understood, let us write for brevity
\[\begin{aligned} I&=mi_{1}\sqrt{-1}+m'i_{2}+m''i_{3}\sqrt{-1}+m'''i_{4}, \\ I'&=mi_{1}'\sqrt{-1}+m'i_{2}'+m''i_{3}'\sqrt{-1}+m'''i_{4}', \end{aligned}\]
and let \(f(x, y)\) denote a symmetric rational function of \(x\) and \(y\), and \(p\), \(q\), \(r\), \(s\) four roots of the binomial equation \(x^{n}=1\). I say that we will have
\[\EqKey{en-eq-6-B}\begin{aligned} &\sum_{0}^{n-1}{}_{m'''}\sum_{0}^{n-1}{}_{m''}\sum_{0}^{n-1}{}_{m'}\sum_{0}^{n-1}{}_{m}\left\{f\left[\lambda_{0}\left(u+\frac{I}{n}, u'+\frac{I'}{n}\right),\right.\right. \\ &\qquad\left.\left.\lambda_{1}\left(u+\frac{I}{n}, u'+\frac{I'}{n}\right)\right]\right\}p^{m}q^{m'}r^{m''}s^{m'''} \\ &=\sqrt[n]{\{A+B\Delta[\lambda_{0}(nu, nu')]+C\Delta[\lambda_{1}(nu, nu')]+D\Delta[\lambda_{0}(nu, nu')]\Delta[\lambda_{1}(nu, nu')]\}}, \end{aligned} \tag{B}\]
\NFolio{HM43}{12}where \(A\), \(B\), \(C\), \(D\) denote rational functions of \(\lambda_{0}(nu, nu')\), \(\lambda_{1}(nu, nu')\).

To begin with, we can reduce the left-hand side to a rational function of \(\lambda_{0}(u, u')\), \(\lambda_{1}(u, u')\). Indeed, by the fundamental property of the functions \(\lambda_{0}\), \(\lambda_{1}\), we can express any term, such as \(f\left[\lambda_{0}\left(u+\frac{I}{n}, u'+\frac{I'}{n}\right), \lambda_{1}\left(u+\frac{I}{n}, u'+\frac{I'}{n}\right)\right]\), rationally in terms of \(\lambda_{0}(u, u')\), \(\lambda_{1}(u, u')\), \(\Delta[\lambda_{0}(u, u')]\), \(\Delta[\lambda_{1}(u, u')]\) and the analogous quantities relating to the division of the indices. Now it is easy to find the formulas
\[\begin{aligned} \Delta(x)&=(\alpha+\beta x)\frac{dx}{du}+(\alpha'+\beta' x)\frac{dx}{du'}, \\ \Delta(y)&=(\alpha+\beta y)\frac{dy}{du}+(\alpha'+\beta' y)\frac{dy}{du'}, \end{aligned}\]
which show that we can express the square roots \(\Delta[\lambda_{0}(u, u')]\), \(\Delta[\lambda_{1}(u, u')]\) rationally in terms of \(\lambda_{0}(u, u')\), \(\lambda_{1}(u, u')\). For if we eliminate the irrational quantities from equations \Go{en-eq-5-A}{(A)} and then differentiate them first with respect to \(u\) and then with respect to \(u'\), we will have expressions for the partial derivatives as rational functions of \(\lambda_{0}(u, u')\) and \(\lambda_{1}(u, u')\).

Let \(\varphi(u, u')\) stand for the left-hand side of equation \Go{en-eq-6-B}{(B)}. It is very easy to prove that
\[\begin{aligned} &\varphi\left(u+\frac{ki_{1}\sqrt{-1}+k'i_{2}+k''i_{3}\sqrt{-1}+k'''i_{4}}{n}, u'+\frac{ki_{1}'\sqrt{-1}+k'i_{2}'+k''i_{3}'\sqrt{-1}+k'''i_{4}'}{n}\right) \\ &\quad =p^{-k}q^{-k'}r^{-k''}s^{-k'''}\varphi(u, u'), \end{aligned}\]
whatever the integers \(k\), \(k'\), \(k''\), \(k'''\) may be.

Raising it to the \(n\)th power thus gives a rational function of \(\lambda_{0}(u, u')\), \(\lambda_{1}(u, u')\) which is unchanged when we substitute for these quantities any other pair of simultaneous roots of the proposed equations. From this and the theory of symmetric functions of the roots of a system of equations in several unknowns it follows that we can determine this function rationally from the coefficients of equations \Go{en-eq-5-A}{(A)}.

I now observe that we have introduced the quantities \(\frac{d\lambda_{0}(nu, nu')}{du}\), \(\frac{d\lambda_{0}(nu, nu')}{du'}\), \(\frac{d\lambda_{1}(nu, nu')}{du}\), \(\frac{d\lambda_{1}(nu, nu')}{du'}\), which we \NFolio{HM43}{13}can eliminate by the following formulas
\[\begin{aligned} (\alpha\beta'-\beta\alpha')\frac{dx}{du}&=\frac{\Delta(x)}{y-x}(\alpha'+\beta' y), & (\alpha'\beta-\beta'\alpha)\frac{dx}{du'}&=\frac{\Delta(x)}{y-x}(\alpha+\beta y), \\ (\alpha\beta'-\beta\alpha')\frac{dy}{du}&=\frac{\Delta(y)}{x-y}(\alpha'+\beta' x), & (\alpha'\beta-\beta'\alpha)\frac{dy}{du'}&=\frac{\Delta(y)}{x-y}(\alpha+\beta x). \end{aligned}\]

Now we can always put any rational function of the two radicals \(\Delta[\lambda_{0}(u, u')]\), \(\Delta[\lambda_{1}(u, u')]\) in the form
\[a+b\Delta[\lambda_{0}(u, u')]+c\Delta[\lambda_{1}(u, u')]+d\Delta[\lambda_{0}(u, u')]\Delta[\lambda_{1}(u, u')]\]
which completes the proof of the theorem stated above.

Taking \(f(x, y)=x+y\) and \(f(x, y)=xy\) in turn, we can find the coefficients of a quadratic equation separately, each as a sum of \(n^{4}-1\) roots of order \(n\), and the roots of this equation will finally determine those of the proposed equations. One could also show that it is enough to know one of these coefficients, since the other can be determined rationally from it.

To divide the indices, let
\[\begin{aligned} u&=\frac{ki_{1}\sqrt{-1}+k'i_{2}+k''i_{3}\sqrt{-1}+k'''i_{4}}{n}=\frac{I}{n}, \\ u'&=\frac{ki_{1}'\sqrt{-1}+k'i_{2}'+k''i_{3}'\sqrt{-1}+k'''i_{4}'}{n}=\frac{I'}{n}; \end{aligned}\]
we will have \(x_{n}=0\), \(y_{n}=0\), and the equations to be solved will be
\[\EqKey{en-eq-13-C}U'=0, \quad U''=0 \tag{C}\]
their roots will all be given by the formulas
\[\begin{aligned} x&=\lambda_{0}\left(\frac{mi_{1}\sqrt{-1}+m'i_{2}+m''i_{3}\sqrt{-1}+m'''i_{4}}{n}, \frac{mi_{1}'\sqrt{-1}+m'i_{2}'+m''i_{3}'\sqrt{-1}+m'''i_{4}'}{n}\right), \\ y&=\lambda_{1}\left(\frac{mi_{1}\sqrt{-1}+m'i_{2}+m''i_{3}\sqrt{-1}+m'''i_{4}}{n}, \frac{mi_{1}'\sqrt{-1}+m'i_{2}'+m''i_{3}'\sqrt{-1}+m'''i_{4}'}{n}\right), \end{aligned}\]
when we give the integers \(m\), \(m'\), \(m''\), \(m'''\) the values 0, 1, 2, \(\ldots\), \(n-1\). But if we suppose \(n\) an odd prime, it is easy to see that by taking in turn
\[\EqKey{en-eq-13-D}\left\{\begin{aligned} &I_{1}=i_{1}\sqrt{-1}, \quad I_{1}'=i_{1}'\sqrt{-1}; \quad I_{2}=\mu i_{1}\sqrt{-1}+i_{2}, \quad I_{2}'=\mu i_{1}'\sqrt{-1}+i_{2}'; \\ &I_{3}=\mu i_{1}\sqrt{-1}+\mu' i_{2}+i_{3}\sqrt{-1}, \quad I_{3}'=\mu i_{1}'\sqrt{-1}+\mu' i_{2}'+i_{3}'\sqrt{-1}; \\ &I_{4}=\mu i_{1}\sqrt{-1}+\mu' i_{2}+\mu'' i_{3}\sqrt{-1}+i_{4}, \quad I_{4}'=\mu i_{1}'\sqrt{-1}+\mu' i_{2}'+\mu'' i_{3}'\sqrt{-1}+i_{4}'; \end{aligned}\right. \tag{D}\]
\NFolio{HM43}{14}we can replace them by the following formulas
\[\begin{aligned} x&=\lambda_{0}\left(m\frac{I_{1}}{n}, m\frac{I_{1}'}{n}\right), & y&=\lambda_{1}\left(m\frac{I_{1}}{n}, m\frac{I_{1}'}{n}\right), \\ x&=\lambda_{0}\left(m\frac{I_{2}}{n}, m\frac{I_{2}'}{n}\right), & y&=\lambda_{1}\left(m\frac{I_{2}}{n}, m\frac{I_{2}'}{n}\right), \\ x&=\lambda_{0}\left(m\frac{I_{3}}{n}, m\frac{I_{3}'}{n}\right), & y&=\lambda_{1}\left(m\frac{I_{3}}{n}, m\frac{I_{3}'}{n}\right), \\ x&=\lambda_{0}\left(m\frac{I_{4}}{n}, m\frac{I_{4}'}{n}\right), & y&=\lambda_{1}\left(m\frac{I_{4}}{n}, m\frac{I_{4}'}{n}\right), \end{aligned}\]
excluding the zero solution and giving \(m\) the values 1, 2, \(\ldots\), \(n-1\) and \(\mu\), \(\mu'\), \(\mu''\) the values 0, 1, 2, \(\ldots\), \(n-1\).

But since the integrals in the expressions for \(u\) and \(u'\) were taken from the lower limit zero, we have \(\lambda_{0}(-u, -u')=\lambda_{0}(u, u')\), \(\lambda_{1}(-u, -u')=\lambda_{1}(u, u')\), so that the \(n^{4}-1\) solutions of equations \Go{en-eq-13-C}{(C)} are equal in pairs. It will therefore suffice to take \(m=1\), 2, \(\ldots\), \(\frac{1}{2}(n-1)\) in the preceding formulas.

Let \(f(x, y)\) still be a symmetric rational function of \(x\) and \(y\). We will first prove that if \(I\) denotes any one of the quantities \(I_{1}\), \(I_{2}\), \(I_{3}\), \(I_{4}\) and \(I'\) the corresponding quantity for the second argument, we can reduce the expression
\[f\left[\lambda_{0}\left(k\frac{I}{n}, k\frac{I'}{n}\right), \lambda_{1}\left(k\frac{I}{n}, k\frac{I'}{n}\right)\right]\]
for any integer \(k\) to a rational function of \(\lambda_{0}\left(\frac{I}{n}, \frac{I'}{n}\right)\), \(\lambda_{1}\left(\frac{I}{n}, \frac{I'}{n}\right)\). This follows from the fact that the radicals \(\Delta\left[\lambda_{0}\left(\frac{I}{n}, \frac{I'}{n}\right)\right]\), \(\Delta\left[\lambda_{1}\left(\frac{I}{n}, \frac{I'}{n}\right)\right]\) can themselves be expressed rationally in terms of \(\lambda_{0}\left(\frac{I}{n}, \frac{I'}{n}\right)\), \(\lambda_{1}\left(\frac{I}{n}, \frac{I'}{n}\right)\), as is easy to see from what was said above.

With this understood, we can reduce the expression
\[\sum_{0}^{\frac{1}{2}(n-1)}{}_{k}\left\{f\left[\lambda_{0}\left(k\frac{I}{n}, k\frac{I'}{n}\right), \lambda_{1}\left(k\frac{I}{n}, k\frac{I'}{n}\right)\right]\right\}^{l}\]
where \(l\) is any integer, to a symmetric rational function of \(\lambda_{0}\left(\frac{I}{n}, \frac{I'}{n}\right)\), \(\lambda_{1}\left(\frac{I}{n}, \frac{I'}{n}\right)\), which I will denote \NFolio{HM43}{15}for brevity by \(\varphi\left(\frac{I}{n}, \frac{I'}{n}\right)\). It is easy to prove that this function has the property that
\[\varphi\left(\nu\frac{I}{n}, \nu\frac{I'}{n}\right)=\varphi\left(\frac{I}{n}, \frac{I'}{n}\right)\]
whatever the integer \(\nu\) may be.

Thus by giving \(I\) and \(I'\) in turn all the corresponding values covered by formulas \Go{en-eq-13-D}{(D)}, we can construct an entirely rational equation whose roots will be the resulting values of the function \(\varphi\left(\frac{I}{n}, \frac{I'}{n}\right)\).

It is very easy to see that its degree will be the number
\[1+n+n^{2}+n^{3}=\frac{n^{4}-1}{n-1}\]
thus the equation of degree \(\frac{1}{2}(n^{4}-1)\) that determines a symmetric rational function of \(\lambda_{0}\left(\frac{I}{n}, \frac{I'}{n}\right)\), \(\lambda_{1}\left(\frac{I}{n}, \frac{I'}{n}\right)\) can be split into \(\frac{n^{4}-1}{n-1}\) factors of degree \(\frac{1}{2}(n-1)\) by means of the roots of a rational equation of degree \(\frac{n^{4}-1}{n-1}\).

The equations of degree \(\frac{1}{2}(n-1)\) are solvable by radicals. To show this in a few words, let \(\rho\) be a primitive root modulo the prime \(n\). We will first establish that their roots can be represented by the formula
\[f\left[\lambda_{0}\left(\rho^{k}\frac{I}{n}, \rho^{k}\frac{I'}{n}\right), \lambda_{1}\left(\rho^{k}\frac{I}{n}, \rho^{k}\frac{I'}{n}\right)\right]\]
on taking \(k=0\), 1, 2, \(\ldots\), \(\frac{1}{2}(n-3)\). And if we raise to the power \(\frac{1}{2}(n-1)\) the expression
\[\sum_{0}^{\frac{1}{2}(n-3)}{}_{k}f\left[\lambda_{0}\left(\rho^{k}\frac{I}{n}, \rho^{k}\frac{I'}{n}\right), \lambda_{1}\left(\rho^{k}\frac{I}{n}, \rho^{k}\frac{I'}{n}\right)\right]\theta^{k}\]
where \(\theta\) is a root of \(\theta^{\frac{1}{2}(n-1)}-1=0\), we will see that we can reduce this power to a symmetric rational function of \(\lambda_{0}\left(\frac{I}{n}, \frac{I'}{n}\right)\), \(\lambda_{1}\left(\frac{I}{n}, \frac{I'}{n}\right)\) which I will denote for brevity by \(\psi\left(\frac{I}{n}, \frac{I'}{n}\right)\) and which, \NFolio{HM43}{16}like the function \(\varphi\), will have the property that
\[\psi\left(\frac{\nu I}{n}, \frac{\nu I'}{n}\right)=\psi\left(\frac{I}{n}, \frac{I'}{n}\right).\]
It is then easy to prove that we can find a rational function \(F(x)\) such that for all the values of \(I\) and \(I'\) covered by formulas \Go{en-eq-13-D}{(D)} we have
\[\psi\left(\frac{I}{n}, \frac{I'}{n}\right)=F\left[\varphi\left(\frac{I}{n}, \frac{I'}{n}\right)\right].\]
Now once we know the function \(\psi\), we know how to deduce from it all the roots of the proposed equation.

The preceding considerations seem equally applicable to the other classes of transcendental functions to which Legendre gives the general name of \emph{ultra-elliptic functions}. Indeed, the following formulas are easy to find. Let
\[\begin{aligned} \Delta(x)&=\sqrt{[x(1-x)(1-\lambda_{1}^{2}x)\ldots(1-\lambda_{2n+1}^{2}x)]}, \\ \theta_{k}(x)&=\alpha_{k}+\beta_{k}x+\gamma_{k}x^{2}+\ldots+\eta_{k}x^{n}, \\ \Phi_{k}(x)&=\int_{0}^{x}\frac{\theta_{k}(x)dx}{\Delta(x)}; \end{aligned}\]
put
\[\begin{array}{l} u_{0}=\Phi_{0}(x_{0})+\Phi_{0}(x_{1})+\ldots+\Phi_{0}(x_{n}), \\ u_{1}=\Phi_{1}(x_{0})+\Phi_{1}(x_{1})+\ldots+\Phi_{1}(x_{n}), \\ \hdotsfor{1}, \\ u_{n}=\Phi_{n}(x_{0})+\Phi_{n}(x_{1})+\ldots+\Phi_{n}(x_{n}), \end{array}\]
and on taking
\[\begin{array}{l} x_{0}=\lambda_{0}(u_{0}, u_{1}, \ldots, u_{n}), \\ x_{1}=\lambda_{1}(u_{0}, u_{1}, \ldots, u_{n}), \\ \hdotsfor{1}, \\ x_{n}=\lambda_{n}(u_{0}, u_{1}, \ldots, u_{n}), \end{array}\]
we will have
\[\begin{array}{l} \Delta(x_{0})=\theta_{0}(x_{0})\frac{dx_{0}}{du_{0}}+\theta_{1}(x_{0})\frac{dx_{0}}{du_{1}}+\theta_{2}(x_{0})\frac{dx_{0}}{du_{2}}+\ldots+\theta_{n}(x_{0})\frac{dx_{0}}{du_{n}}, \\[7pt] \Delta(x_{1})=\theta_{0}(x_{1})\frac{dx_{1}}{du_{0}}+\theta_{1}(x_{1})\frac{dx_{1}}{du_{1}}+\theta_{2}(x_{1})\frac{dx_{1}}{du_{2}}+\ldots+\theta_{n}(x_{1})\frac{dx_{1}}{du_{n}}, \\[7pt] \hdotsfor{1}, \\ \Delta(x_{n})=\theta_{0}(x_{n})\frac{dx_{n}}{du_{0}}+\theta_{1}(x_{n})\frac{dx_{n}}{du_{1}}+\theta_{2}(x_{n})\frac{dx_{n}}{du_{2}}+\ldots+\theta_{n}(x_{n})\frac{dx_{n}}{du_{n}}. \end{array}\]
\NFolio{HM43}{17}Since the functions \(\theta\) are of degree \(n\), we also find that the roots of the \(n\)th-degree equation
\[0=\theta_{0}(x)\frac{dx_{k}}{du_{0}}+\theta_{1}(x)\frac{dx_{k}}{du_{1}}+\theta_{2}(x)\frac{dx_{k}}{du_{2}}+\ldots+\theta_{n}(x)\frac{dx_{k}}{du_{n}}\]
are the \(n\) functions \(x_{0}\), \(x_{1}\), \(x_{2}\), \(\ldots\), \(x_{k-1}\), \(x_{k+1}\) \(\ldots\), \(x_{n}\).

In trying to determine directly the degree of the equations for the division of the arguments of the functions \(\lambda\), I was led to observe that the coefficients of the algebraic equation corresponding to the transcendental equation
\[\Phi(\alpha_{0})+\Phi(\alpha_{1})+\Phi(\alpha_{2})+\ldots+\Phi(\alpha_{n})=\mu\Phi(x)\]
are rational in \(x\), whatever the integer \(\mu\) may be. But here is something more general.

Consider the transcendental function \(\int_{0}^{x}\frac{\theta(x)\partial x}{\sqrt[n]{[F(x)^{k}]}}\), where \(F(x)\) is a polynomial of degree \(m\) and \(\theta(x)\) another polynomial of degree \(<m\frac{k}{n}-1\). If we suppose \(n\) and \(m\) relatively prime and put \(\nu=\frac{1}{2}(m-1)(n-1)\), we know that the sum of any number of such integrals in the variables \(x\), \(y\), \(z\), \(\ldots\) reduces to a sum of only \(\nu\) terms, whose arguments \(\alpha_{0}\), \(\alpha_{1}\), \(\ldots\), \(\alpha_{\nu-1}\) are determined by the roots of an equation of degree \(\nu\) with coefficients rational in \(x\), \(y\), \(z\), \(\ldots\), \(\sqrt[n]{[F(x)]}\), \(\sqrt[n]{[F(y)]}\), \(\sqrt[n]{[F(z)]}\), \(\ldots\).

Now if we put \(x=y=z=\ldots\), the coefficients of the equation corresponding to the transcendental equation
\[\begin{aligned} &\int_{0}^{\alpha_{0}}\frac{\theta(x)dx}{\sqrt[n]{[F(x)^{k}]}}+\int_{0}^{\alpha_{1}}\frac{\theta(x)dx}{\sqrt[n]{[F(x)^{k}]}}+\ldots \\ &\qquad +\int_{0}^{\alpha_{\nu-1}}\frac{\theta(x)dx}{\sqrt[n]{[F(x)^{k}]}}=\mu\int_{0}^{x}\frac{\theta(x)dx}{\sqrt[n]{[F(x)^{k}]}} \end{aligned}\]
will all be rational in \(x\).

\ShortRule
\NFolio{HM43}{18}\Head{II.}
\Right{Paris, August 1844.}
The kindness with which you received my first investigations of Abelian functions encourages me to write to you a second time and submit a few new results. I was led to them by the study of your works as I tried to extend the main theories of elliptic functions to more general transcendental functions. My work naturally led me to look for proofs of some of the theorems you stated in the \emph{Journal de Mr. Crelle}, and I will ask your leave, sir, to speak of these first. I will deal chiefly with the expression of \(\operatorname{sin\,am}(u, \varkappa)\) in terms of \(\operatorname{sin\,am}\left(\frac{u}{M}, \lambda\right)\), so important in the theory of elliptic functions, but I do not know whether I have really hit upon the principles that led you to this beautiful theorem.

Following your notation, I will call \(H(x)\), \(\Theta(x)\) the two functions that give
\[\operatorname{sin\,am}(x)=\frac{1}{\sqrt{\varkappa}}\frac{H(x)}{\Theta(x)}\]
and satisfy the conditions
\[\EqKey{en-eq-28-1}\left\{\begin{aligned} \Theta(x+2iK')&=-e^{-\frac{i\pi}{K}(x+iK')}\Theta(x), \\ \Theta(x+2K)&=\Theta(x), \\ H(x+2iK')&=-e^{-\frac{i\pi}{K}(x+iK')}H(x), \\ H(x+2K)&=-H(x); \end{aligned}\right. \tag{1}\]
and here, to begin with, is an observation on which I will chiefly rely. Let \(\Phi(x)\) be a function defined by the equation
\[\EqKey{en-eq-28-2}\Phi(x+2iK')=-e^{-\frac{i\pi}{K}(x+iK')}\Phi(x) \tag{2}\]
and the periodicity condition
\[\EqKey{en-eq-28-3}\Phi(x+4K)=\Phi(x) \tag{3}\]
\NFolio{HM43}{19}we will find that if we put
\[\Phi(x)=\sum_{-\infty}^{+\infty}{}_{m}a_{m}e^{m\frac{i\pi x}{2K}}\]
we can determine the coefficients as follows
\[a_{2\mu}=(-1)^{\mu}a_{0}q^{\mu^{2}}, \quad a_{2\mu+1}=(-1)^{\mu}a_{1}q^{\mu(\mu+1)}\]
so that in terms of the functions \(H\) and \(\Theta\) we have
\[\Phi(x)=AH(x)+B\Theta(x).\]

Now let \(n\) be a prime number and \(p\) an integer from 0 to \(n-1\). Put \(\alpha=e^{-p\frac{8i\pi}{n}}\) and consider the sum
\[\begin{aligned} &\frac{H(x)}{\Theta(x)}+\alpha\frac{H\left(x+\frac{4K}{n}\right)}{\Theta\left(x+\frac{4K}{n}\right)}+\alpha^{2}\frac{H\left(x+\frac{8K}{n}\right)}{\Theta\left(x+\frac{8K}{n}\right)}+\ldots \\ &\qquad +\alpha^{n-1}\frac{H\left[x+\frac{4(n-1)K}{n}\right]}{\Theta\left[x+\frac{4(n-1)K}{n}\right]}; \end{aligned}\]
call the numerator \(\Phi(x)\) and the denominator \(\Phi_{0}(x)\), namely
\[\Phi_{0}(x)=\Theta(x)\Theta\left(x+\frac{4K}{n}\right)\Theta\left(x+\frac{8K}{n}\right)\ldots\Theta\left(x+\frac{4(n-1)K}{n}\right)\]
from the fundamental property of the functions \(\Theta\) expressed by equation \Go{en-eq-28-1}{(1)}, we readily deduce the condition
\[\Phi_{0}(x+2iK')=-e^{-n\frac{i\pi}{K}(x+iK')}\Phi_{0}(x)\]
and clearly we have
\[\Phi_{0}\left(x+\frac{4K}{n}\right)=\Phi_{0}(x).\]
Now we can reduce these two equations to equations \Go{en-eq-28-2}{(2)} and \Go{en-eq-28-3}{(3)} as follows. Let \(\varphi(x)\) be a function defined by the two conditions
\[\varphi(x+2iK_{1}')=-e^{-\frac{i\pi}{K_{1}}(x+iK_{1}')}\varphi(x) \text{ and } \varphi(x+4K_{1})=\varphi(x)\]
\NFolio{HM43}{20}from what we have just said, we will have
\[\varphi(x)=AH_{1}(x)+B\Theta_{1}(x)\]
where \(H_{1}\) and \(\Theta_{1}\) denote the functions \(H\) and \(\Theta\) in which \(K\) and \(K'\) have become \(K_{1}\) and \(K_{1}'\). Next put \(n\frac{K_{1}}{K}=\frac{K_{1}'}{K'}\) and take \(x=\frac{nK_{1}}{K}z\). As is easy to see, this gives
\[\varphi\left[\frac{nK_{1}}{K}(z+2iK')\right]=-e^{-n\frac{i\pi}{K}(z+iK')}\varphi\left(\frac{nK_{1}}{K}z\right)\]
and
\[\varphi\left[\frac{nK_{1}}{K}\left(z+\frac{4K}{n}\right)\right]=\varphi\left(\frac{nK_{1}}{K}z\right).\]

Now these equations show that we will have
\[\Phi_{0}(x)=\varphi\left(\frac{nK_{1}}{K}x\right)=AH_{1}\left(\frac{nK_{1}}{K}x\right)+B\Theta_{1}\left(\frac{nK_{1}}{K}x\right)\]
and since \(\Phi_{0}\) is an even function, we must put \(A=0\), which gives
\[\Phi_{0}(x)=\text{const.}\Theta_{1}\left(\frac{nK_{1}}{K}x\right).\]

I turn now to the numerator, denoted by \(\Phi(x)\). We see at once that it too satisfies the equation
\[\EqKey{en-eq-31-4}\Phi(x+2iK')=-e^{-n\frac{i\pi}{K}(x+iK')}\Phi(x) \tag{4}\]
and we may even observe that each of the \(n\) products of which it is the sum satisfies it separately. Next, writing \(j\) for an integer, we find
\[\Phi\left(x+\frac{4jK}{n}\right)=\alpha^{-j}\Phi(x).\]
If then I put
\[\Psi(x)=e^{-2p\frac{i\pi x}{K}}\Phi(x)\]
I will have
\[\Psi\left(x+\frac{4jK}{n}\right)=\Psi(x).\]
Moreover, the fundamental equation \Go{en-eq-31-4}{(4)} gives
\[\Psi(x+2iK')=-e^{-n\frac{i\pi}{K}(x+iK')+4p\frac{\pi K'}{K}}\Psi(x)\]
\NFolio{HM43}{21}and on substituting \(x-4p\frac{iK'}{n}\) for \(x\) and writing, for greater clarity,
\[\Psi_{1}(x)=\Psi\left(x-\frac{4piK'}{n}\right)\]
we deduce
\[\Psi_{1}(x+2iK')=-e^{-n\frac{i\pi}{K}(x+iK')}\Psi_{1}(x).\]
Thus this transformation brings us right back to equation \Go{en-eq-31-4}{(4)}. But we have the periodicity condition
\[\Psi_{1}\left(x+\frac{4K}{n}\right)=\Psi_{1}(x)\]
so that, reasoning as above, we get
\[\Psi_{1}(x)=AH_{1}\left(\frac{nK_{1}}{K}x\right)+B\Theta_{1}\left(\frac{nK_{1}}{K}x\right).\]

For what follows put \(\frac{nK_{1}}{K}=\frac{1}{M}\). We will have the theorem expressed by the equality
\[\begin{aligned} &\operatorname{sin\,am}(x)+\alpha\operatorname{sin\,am}\left(x+\frac{4K}{n}\right)+\alpha^{2}\operatorname{sin\,am}\left(x+\frac{8K}{n}\right)+\ldots \\ &\quad +\alpha^{n-1}\operatorname{sin\,am}\left[x+\frac{4(n-1)K}{n}\right] \\ &\quad =e^{2p\frac{i\pi x}{K}}\frac{AH_{1}\left(\frac{x}{M}+4p\frac{iK_{1}'}{n}\right)+B\Theta_{1}\left(\frac{x}{M}+4p\frac{iK_{1}'}{n}\right)}{\Theta_{1}\left(\frac{x}{M}\right)}. \end{aligned}\]

I observe that the left-hand side changes sign when we increase \(x\) by \(2K\). Since \(n\) is odd, the same is true of the function \(H_{1}\left(\frac{x}{M}\right)\), while \(\Theta_{1}\left(\frac{x}{M}\right)\) is unchanged. Thus we must put \(B=0\), and we get
\[\begin{aligned} &\operatorname{sin\,am}(x)+\alpha\operatorname{sin\,am}\left(x+\frac{4K}{n}\right)+\ldots+\alpha^{n-1}\operatorname{sin\,am}\left[x+\frac{4(n-1)K}{n}\right] \\ &\quad =\text{const.}e^{2p\frac{i\pi x}{K}}\frac{H_{1}\left(\frac{x}{M}+4p\frac{iK_{1}'}{n}\right)}{\Theta_{1}\left(\frac{x}{M}\right)} \\ &\quad =\text{const.}\operatorname{sin\,am}\left(\frac{x}{M}+4p\frac{iK_{1}'}{n}\right)\frac{e^{2p\frac{i\pi x}{K}}\Theta_{1}\left(\frac{x}{M}+4p\frac{iK_{1}'}{n}\right)}{\Theta_{1}\left(\frac{x}{M}\right)}. \end{aligned}\]

\NFolio{HM43}{22}I now replace the functions \(\Theta\), which have a real period, by the analogous functions \(\vartheta(x)=e^{\frac{\pi x^{2}}{4KK'}}\Theta(x)\) with imaginary period \(4iK'\). We find
\[\vartheta_{1}\left(\frac{x}{M}\right)=e^{n\frac{\pi x^{2}}{4KK'}}\Theta_{1}\left(\frac{x}{M}\right)\]
so that, apart from a constant factor, the expression
\[\frac{e^{2p\frac{i\pi x}{K}}\Theta_{1}\left(\frac{x}{M}+4p\frac{iK_{1}'}{n}\right)}{\Theta_{1}\left(\frac{x}{M}\right)}\]
becomes
\[\frac{\vartheta_{1}\left(\frac{x}{M}+4p\frac{iK_{1}'}{n}\right)}{\vartheta_{1}\left(\frac{x}{M}\right)}\]
from which the exponential \(e^{2p\frac{i\pi x}{K}}\) has disappeared. Thus we get
\[\begin{aligned} &\operatorname{sin\,am}(x)+\alpha\operatorname{sin\,am}\left(x+\frac{4K}{n}\right)+\ldots+\alpha^{n-1}\operatorname{sin\,am}\left[x+\frac{4(n-1)K}{n}\right] \\ &\quad =\text{const.}\operatorname{sin\,am}\left(\frac{x}{M}+4p\frac{iK_{1}'}{n}\right)\frac{\vartheta_{1}\left(\frac{x}{M}+4p\frac{iK_{1}'}{n}\right)}{\vartheta_{1}\left(\frac{x}{M}\right)}. \end{aligned}\]

To determine the constant, I multiply both sides by \(x-iK'\) and then put \(x=iK'\). Let \(\varkappa\), \(\varkappa_{1}\) denote the moduli of the functions \(K\), \(K_{1}\). The term \(\operatorname{sin\,am}(x)\), the only one we need consider on the left-hand side, gives \(\frac{1}{\varkappa}\). On the right we need only the value of the derivative of \(\vartheta_{1}\left(\frac{x}{M}\right)\) for \(x=iK'\). Now we readily find this to be \(\frac{i\sqrt{\varkappa_{1}}\vartheta_{1}(0)}{M}\). Thus we have the equality
\[\frac{1}{\varkappa}=\text{const.}\operatorname{sin\,am}\left(\frac{iK'}{M}+4p\frac{iK_{1}'}{n}\right)\frac{\vartheta_{1}\left(\frac{iK'}{M}+4p\frac{iK_{1}'}{n}\right)}{\frac{1}{M}i\sqrt{\varkappa_{1}}\vartheta_{1}(0)}\]
and after a few easy transformations we deduce from it
\[\text{const.}=\frac{\varkappa_{1}}{M\varkappa}\frac{\vartheta_{1}(0)}{\vartheta_{1}\left(\frac{4piK_{1}'}{n}\right)}.\]

\NFolio{HM43}{23}And so we have come to the theorem expressed by the equality
\[\begin{aligned} &\frac{M\varkappa}{\varkappa_{1}}\left\{\operatorname{sin\,am}(x)+\alpha\operatorname{sin\,am}\left(x+\frac{4K}{n}\right)+\ldots+\alpha^{n-1}\operatorname{sin\,am}\left[x+\frac{4(n-1)K}{n}\right]\right\} \\ &\quad =\operatorname{sin\,am}\left(\frac{x}{M}+4p\frac{iK_{1}'}{n}\right)\frac{\vartheta_{1}(0)\vartheta_{1}\left(\frac{x}{M}+4p\frac{iK_{1}'}{n}\right)}{\vartheta_{1}\left(\frac{x}{M}\right)\vartheta_{1}\left(4p\frac{iK_{1}'}{n}\right)}. \end{aligned}\]

All I need do now, sir, is borrow from you the method by which you establish the very remarkable properties of the function
\[\chi(u)=e^{ru^{2}}\Omega(u).\]
Forming the product
\[\psi(x)=\frac{\vartheta_{1}\left(\frac{x}{M}\right)\vartheta_{1}\left(\frac{x}{M}+\frac{4iK_{1}'}{n}\right)\vartheta_{1}\left(\frac{x}{M}+\frac{8iK_{1}'}{n}\right)\ldots\vartheta_{1}\left[\frac{x}{M}+\frac{4(n-1)iK_{1}'}{n}\right]}{\vartheta_{1}(0)\vartheta_{1}^{2}\left(\frac{4iK_{1}'}{n}\right)\vartheta_{1}^{2}\left(\frac{8iK_{1}'}{n}\right)\ldots\vartheta_{1}^{2}\left[\frac{2(n-1)iK_{1}'}{n}\right]}\]
we will have \(\psi\left(x+4p\frac{iK'}{n}\right)=\psi(x)\), and from this we deduce the following formula
\Wide{\small}{3pt}{\[\begin{gathered} \frac{\vartheta_{1}(0)\vartheta_{1}\left(\frac{x}{M}+4p\frac{iK_{1}'}{n}\right)}{\vartheta_{1}\left(\frac{x}{M}\right)\vartheta_{1}\left(4p\frac{iK_{1}'}{n}\right)} \\ =\left\{\frac{\prod\limits_{1}^{\frac{1}{2}(n-1)}{}_{m}\left[1-\varkappa_{1}^{2}\operatorname{sin^{2}am}\left(\frac{x}{M}\right)\operatorname{sin^{2}am}\left(\frac{4miK_{1}'}{n}\right)\right]\prod\limits_{1}^{\frac{1}{2}(n-1)}{}_{m}\left[1-\varkappa_{1}^{2}\operatorname{sin^{2}am}\left(4p\frac{iK_{1}'}{n}\right)\operatorname{sin^{2}am}\left(\frac{4miK_{1}'}{n}\right)\right]}{\prod\limits_{1}^{\frac{1}{2}(n-1)}{}_{m}\left[1-\varkappa_{1}^{2}\operatorname{sin^{2}am}\left(\frac{x}{M}+4p\frac{iK_{1}'}{n}\right)\operatorname{sin^{2}am}\left(\frac{4miK_{1}'}{n}\right)\right]}\right\}^{\frac{1}{n}}, \end{gathered}\]}
which thus gives us the proof of your theorem on the algebraic expression of \(\operatorname{sin\,am}(x)\) in terms of \(\operatorname{sin\,am}\left(\frac{x}{M}\right)\).

The preceding method rests chiefly on a property of the function \(\operatorname{sin\,am}(x)\) that deserves our closest attention. We can express it as the quotient of two functions, both of which we can expand in series that converge everywhere. When we increase the argument \NFolio{HM43}{24}by certain constants, these functions remain unchanged or merely acquire a common factor. Such is the very simple link between the elementary notions of analysis and the whole body of characteristic properties of the new transcendental function, all of which spring from the principle of the double period. But first it is important to observe, in any rational function of \(\operatorname{sin\,am}(x)\), the analogy between the functions that play the parts of numerator and denominator and the functions \(H\) and \(\Theta\). To this end I consider the homogeneous function of any degree \(n\)
\[\Phi(x)=AH^{n}(x)+BH^{n-1}(x)\Theta(x)+\ldots+LH(x)\Theta^{n-1}(x)+I\Theta^{n}(x).\]

Taking the terms one by one, we find very easily that
\[\Phi(x+2iK')=(-1)^{n}e^{-\frac{ni\pi}{K}(x+iK')}\Phi(x)\]
we also have
\[\Phi(x+4K)=\Phi(x)\]
thus in this general case the analytic expression of double periodicity takes the same form as for the function \(\operatorname{sin\,am}(x)\). Let us also introduce the function
\[H'(x)\Theta(x)-H(x)\Theta'(x)\]
which represents the numerator of the derivative of \(\frac{H(x)}{\Theta(x)}\). If we denote it for a moment by \(\chi(x)\), we readily find
\[\chi(x+2K)=-\chi(x), \quad \chi(x+2iK')=e^{-2\frac{i\pi}{K}(x+iK')}\chi(x).\]
It follows that the function
\[\EqKey{en-eq-39-alpha}\begin{aligned} \Pi(x)=&AH^{n}(x)+BH^{n-1}(x)\Theta(x)+\ldots+LH(x)\Theta^{n-1}(x)+I\Theta^{n}(x) \\ &+[H'(x)\Theta(x)-H(x)\Theta'(x)] \\ &\times[A'H^{n-2}(x)+B'H^{n-3}(x)\Theta(x)+\ldots+I'\Theta^{n-2}(x)] \end{aligned} \tag{\(\alpha\)}\]
will again give
\[\Pi(x+4K)=\Pi(x), \quad \Pi(x+2iK')=(-1)^{n}e^{-n\frac{i\pi}{K}(x+iK')}\Pi(x).\]
But these two equations admit no more general solution than the function defined by equation \Go{en-eq-39-alpha}{(\(\alpha\))}, which contains \(2n\) arbitrary constants.

\NFolio{HM43}{25}Indeed, suppose
\[\Pi(x)=\sum_{-\infty}^{+\infty}{}_{m}a_{m}e^{m\frac{i\pi x}{2K}}\]
the second equation readily gives
\[a_{m+2n}=(-1)^{n}a_{m}q^{m+n}\]
whence
\[a_{m+2kn}=(-1)^{kn}a_{m}q^{km+k^{2}n}\]
where \(k\) is a positive or negative integer. This shows that we can find all the coefficients from the quantities \(a_{0}\), \(a_{1}\), \(\ldots\), \(a_{2n-1}\), which remain arbitrary. If we replace the condition
\[\Pi(x+4K)=\Pi(x)\]
by the more special condition
\[\Pi(x+2K)=-\Pi(x)\]
all the coefficients with even indices must vanish, which will halve the number of arbitrary constants.

Thus I consider the expression
\[\operatorname{sin\,am}(x)F[\operatorname{sin^{2}am}(x)]-\frac{d\operatorname{sin\,am}(x)}{dx}f[\operatorname{sin^{2}am}(x)]\]
where \(F(x)\) and \(f(x)\) denote two polynomials, one of degree \(m\) and the other of degree \(m-1\). I replace \(\operatorname{sin\,am}(x)\) by \(\frac{1}{\sqrt{\varkappa}}\frac{H(x)}{\Theta(x)}\). The numerator
\[\begin{aligned} \Pi(x)=&\Theta(x)^{2m+1}\left\{\frac{1}{\sqrt{\varkappa}}\frac{H(x)}{\Theta(x)}F\left[\frac{1}{\varkappa}\frac{H^{2}(x)}{\Theta^{2}(x)}\right]\right. \\ &\left.-\frac{1}{\sqrt{\varkappa}}\frac{H'(x)\Theta(x)-H(x)\Theta'(x)}{\Theta^{2}(x)}f\left[\frac{1}{\varkappa}\frac{H^{2}(x)}{\Theta^{2}(x)}\right]\right\} \end{aligned}\]
will satisfy the two equations
\[\Pi(x+2K)=-\Pi(x), \quad \Pi(x+2iK')=-e^{-(2m+1)\frac{i\pi}{K}(x+iK')}\Pi(x)\]
whatever the values of the \(2m+1\) coefficients it contains. It will therefore represent their most general solution. Now on the other hand I consider the product of the \NFolio{HM43}{26}\(2m+1\) factors
\[H(x+a_{1})H(x+a_{2})\ldots H(x+a_{2m})H(x+a_{2m+1})\]
it obviously satisfies the first of the preceding equations, and we readily see that it will satisfy the second if we impose on the constants \(a_{1}\), \(a_{2}\), \(\ldots\), \(a_{2m}\), \(a_{2m+1}\) the single condition
\[a_{1}+a_{2}+\ldots+a_{2m}+a_{2m+1}=2jK\]
where \(j\) is any integer. By introducing a constant factor we will have a new expression for the general solution, and a comparison with the first gives the theorem expressed by the equality
\[\begin{aligned} &\operatorname{sin\,am}(x)F[\operatorname{sin^{2}am}(x)]-\frac{d\operatorname{sin\,am}(x)}{dx}f[\operatorname{sin^{2}am}(x)] \\ &\quad =\text{const.}\frac{H(x+a_{1})H(x+a_{2})\ldots H(x+a_{2m+1})}{\Theta^{2m+1}(x)}. \end{aligned}\]
\emph{Thus we obtain, in the form Abel found, the fundamental properties of elliptic functions relating to the addition of the arguments.}

In the simplest case, that of \(m=1\), we will have
\[\begin{aligned} &\operatorname{sin\,am}x[\operatorname{sin^{2}am}(x)+A]-B\frac{d\operatorname{sin\,am}(x)}{dx} \\ &\quad =\text{const.}\frac{H(x+a_{1})H(x+a_{2})H(x-a_{1}-a_{2})}{\Theta^{3}(x)}. \end{aligned}\]
The coefficients \(A\), \(B\) depend on the quantities \(a_{1}\) and \(a_{2}\) through the two equations which express the fact that the left-hand side vanishes for \(x=-a_{1}\), \(x=-a_{2}\).

If we suppose \(a_{1}=-a_{2}\), we will find
\[B=0, \quad A=-\operatorname{sin^{2}am}(a_{1})\]
which will give
\[\operatorname{sin\,am}(x)[\operatorname{sin^{2}am}(x)-\operatorname{sin^{2}am}(a_{1})]=\text{const.}\frac{H(x)H(x+a_{1})H(x-a_{1})}{\Theta^{3}(x)}\]
and consequently
\[\begin{aligned} &\operatorname{sin^{2}am}(x)-\operatorname{sin^{2}am}(a_{1})=\text{const.}\frac{H(x+a_{1})H(x-a_{1})}{\Theta^{2}(x)}, \\ &\log[\operatorname{sin^{2}am}(x)-\operatorname{sin^{2}am}(a_{1})] \\ &\quad =\text{const.}+\log H(x+a_{1})+\log H(x-a_{1})-2\log\Theta(x). \end{aligned}\]
\NFolio{HM43}{27}Differentiating this last equation with respect to \(a_{1}\) and integrating with respect to \(x\) leads to the theory of functions of the third kind.

But I return to the two equations
\[\Pi(x+4K)=\Pi(x), \quad \Pi(x+2iK')=(-1)^{n}e^{-n\frac{i\pi}{K}(x+iK')}\Pi(x)\]
whose general solution is given by the expression
\[\begin{aligned} \Pi(x)=&AH^{n}(x)+BH^{n-1}(x)\Theta(x)+\ldots+I\Theta^{n}(x) \\ &+[H'(x)\Theta(x)-H(x)\Theta'(x)] \\ &\times[A'H^{n-2}(x)+B'H^{n-3}(x)\Theta(x)+\ldots+I'\Theta^{n-2}(x)]. \end{aligned}\]
Putting \(\alpha=e^{-p\frac{2i\pi}{n}}\) and
\[\begin{aligned} \Phi(x)=&\Pi(x)+\alpha\Pi\left(x+\frac{4K}{n}\right)+\alpha^{2}\Pi\left(x+\frac{8K}{n}\right)+\ldots \\ &+\alpha^{n-1}\Pi\left[x+\frac{4(n-1)K}{n}\right], \end{aligned}\]
we will still have the second equation
\[\Phi(x+2iK')=(-1)^{n}e^{-n\frac{i\pi}{K}(x+iK')}\Phi(x)\]
but in addition
\[\Phi\left(x+\frac{4jK}{n}\right)=\alpha^{-j}\Phi(x).\]
Thus, putting
\[\Psi(x)=e^{-p\frac{i\pi x}{2K}}\Phi(x)\]
we get
\[\Psi\left(x+\frac{4K}{n}\right)=\Psi(x), \quad \Psi(x+2iK')=(-1)^{n}e^{-n\frac{i\pi}{K}(x+iK')+p\frac{\pi K'}{K}}\Psi(x).\]
I replace the factor \((-1)^{n}\) by \(e^{ni\pi}\) and put
\[\Psi_{1}(x)=\Psi\left[x+\frac{(n-1)K}{n}-\frac{p}{n}iK'\right]\]
in this way I will get the two equations
\[\Psi_{1}\left(x+\frac{4K}{n}\right)=\Psi_{1}(x), \quad \Psi_{1}(x+2iK')=-e^{-n\frac{i\pi}{K}(x+iK')}\Psi_{1}(x).\]
More generally we could have put
\[\Psi_{1}(x)=\Psi\left[x+\frac{(n-\nu)K}{n}-p\frac{iK'}{n}\right]\]
\NFolio{HM43}{28}where \(\nu\) denotes any odd number, and we would have arrived at the same conditions. Putting
\[\frac{1}{M}=\frac{nK_{1}}{K}\]
we will find, as I have already shown, that for \(n\) odd or even we have
\[\Psi_{1}(x)=aH_{1}\left(\frac{x}{M}\right)+b\Theta_{1}\left(\frac{x}{M}\right).\]
So we have come to the theorem expressed by the following equality
\[\begin{aligned} &\Pi(x)+\alpha\Pi\left(x+\frac{4K}{n}\right)+\alpha^{2}\Pi\left(x+\frac{8K}{n}\right)+\ldots+\alpha^{n-1}\Pi\left[x+\frac{4(n-1)K}{n}\right] \\ &\quad =e^{p\frac{i\pi x}{2K}}\left\{aH_{1}\left[\frac{x}{M}+\frac{piK'-(n-\nu)K}{nM}\right]+b\Theta_{1}\left[\frac{x}{M}+\frac{piK'-(n-\nu)K}{nM}\right]\right\}. \end{aligned}\]

I need not pause to determine the constants \(a\), \(b\). It is clear that if we replace \(\alpha\) in turn by all the roots of the binomial equation \(x^{n}=1\), or put \(p=0\), 1, 2, \(\ldots\), \(n-1\), we will have a system of \(n\) linear equations which will give
\[\begin{aligned} \Pi(x)=\sum_{0}^{n-1}{}_{p}e^{p\frac{i\pi x}{2K}}&\left\{a_{p}H_{1}\left[\frac{x}{M}+\frac{piK'-(n-\nu)K}{nM}\right]\right. \\ &\left.+b_{p}\Theta_{1}\left[\frac{x}{M}+\frac{piK'-(n-\nu)K}{nM}\right]\right\}. \end{aligned}\]
This new expression for the function \(\Pi(x)\) leads to the expansion in series of any rational function of \(\operatorname{sin\,am}(x)\) and its derivative. (I noticed in this connection that in seeking the expansion of the function
\[\vartheta(x)=e^{\frac{\pi x^{2}}{4KK'}}\Theta(x)\]
from that of
\[\begin{aligned} \Theta(x)&=1-2q\cos\frac{\pi x}{K}+2q^{4}\cos 2\frac{\pi x}{K}-\ldots \\ &=1+\sum_{1}^{\infty}{}_{n}(-1)^{n}\left[e^{\frac{n\pi}{K}(ix-nK')}+e^{-\frac{n\pi}{K}(ix+nK')}\right], \end{aligned}\]
I came to the following result
\[\vartheta(x)=e^{\frac{\pi}{4KK'}x^{2}}+\sum_{1}^{\infty}{}_{n}(-1)^{n}\left[e^{\frac{\pi}{4KK'}(x+2niK')^{2}}+e^{\frac{\pi}{4KK'}(x-2niK')^{2}}\right].\]
\NFolio{HM43}{29}The function \(e^{\frac{\pi x^{2}}{4KK'}}H(x)\) similarly gives
\[\frac{1}{i}\sum_{0}^{\infty}{}_{n}(-1)^{n}\left\{e^{\frac{\pi}{4KK'}[x+(2n+1)iK']^{2}}-e^{\frac{\pi}{4KK'}[x-(2n+1)iK']^{2}}\right\}.)\]

The theory of transformation follows quite simply from the same principles. Indeed, consider the sum, or the sum of the products taken two at a time, three at a time, etc., or the product of the \(n\) functions (\(n\) being odd)
\[\frac{H(x)}{\Theta(x)}\frac{H\left(x+\frac{4K}{n}\right)}{\Theta\left(x+\frac{4K}{n}\right)}\frac{H\left(x+\frac{8K}{n}\right)}{\Theta\left(x+\frac{8K}{n}\right)}\ldots\frac{H\left[x+\frac{4(n-1)K}{n}\right]}{\Theta\left[x+\frac{4(n-1)K}{n}\right]}.\]

Let \(\Phi_{1}(x)\) be the numerator and \(\Phi_{0}(x)\) the denominator. For each of these two functions we find the conditions
\[\Phi(x+2iK')=-e^{-n\frac{i\pi}{K}(x+iK')}\Phi(x), \quad \Phi\left(x+\frac{4K}{n}\right)=\Phi(x)\]
from which it follows that
\[\begin{aligned} \Phi_{1}(x)&=A_{1}H_{1}\left(\frac{nK_{1}}{K}x\right)+B_{1}\Theta_{1}\left(\frac{nK_{1}}{K}x\right), \\ \Phi_{0}(x)&=A_{0}H_{1}\left(\frac{nK_{1}}{K}x\right)+B_{0}\Theta_{1}\left(\frac{nK_{1}}{K}x\right). \end{aligned}\]
Now the function \(\Phi_{1}(x)\) will be even or odd according as each product in the sum in question contains an even or an odd number of functions. In the first case we must put \(A_{1}=0\) and in the second \(B_{1}=0\). For \(\Phi_{0}(x)\), moreover, we always have \(A_{0}=0\). It follows that the sum of the products taken two by two, four by four, \(\ldots\), \(n-1\) by \(n-1\), of the quantities
\[\frac{H(x)}{\Theta(x)}, \quad \frac{H\left(x+\frac{4K}{n}\right)}{\Theta\left(x+\frac{4K}{n}\right)}, \quad \ldots, \quad \frac{H\left[x+\frac{4(n-1)K}{n}\right]}{\Theta\left[x+\frac{4(n-1)K}{n}\right]}\]
is constant, and that we may take these quantities as the roots of an equation of degree \(n\) whose coefficients are functions of the first degree in \(\frac{H_{1}\left(\frac{nK_{1}}{K}x\right)}{\Theta_{1}\left(\frac{nK_{1}}{K}x\right)}\). From this we deduce \NFolio{HM43}{30}the familiar expression for this last function as a rational function of any one of the preceding quantities, etc. All these properties, peculiar to the doubly periodic function \(\frac{H(x)}{\Theta(x)}\), follow at once, as we see, from the defining equation of the singly periodic functions \(H\) and \(\Theta\). We may even see how greatly the expansion of \(\operatorname{sin\,am}(x)\) in an infinite product, first found as a consequence of the transformation formulas, is extended by the equality obtained above, namely
\[\begin{aligned} &\operatorname{sin\,am}(x)F[\operatorname{sin^{2}am}(x)]-\frac{d\operatorname{sin\,am}(x)}{dx}f[\operatorname{sin^{2}am}(x)] \\ &\quad =\text{const.}\frac{H(x+a_{1})H(x+a_{2})\ldots H(x+a_{2m+1})}{\Theta^{2m+1}(x)}. \end{aligned}\]

I do not yet dare to hope, sir, that I can apply the preceding method with success to the study of functions of two variables with four simultaneous periods. I will therefore try, from another point of view, to connect the theories of Abelian and elliptic functions at a few points by means of analogous results. Thus I will take the functions of the third kind, in the following form
\[\int\left[\left(\frac{\Delta a}{x-a}+\frac{\Delta b}{x-b}\right)\frac{dx}{\Delta x}+\left(\frac{\Delta a}{y-a}+\frac{\Delta b}{y-b}\right)\frac{dy}{\Delta y}\right]\]
the integral being required to vanish when we put \(x=0\), \(y=0\) simultaneously, and \(\Delta x\) denoting the square root of the polynomial \(p_{1}x^{1}+p_{2}x^{2}+p_{3}x^{3}+p_{4}x^{4}+p_{5}x^{5}\). I will denote the integral by \(\Pi(u,\penalty300  v,\penalty300  \alpha,\penalty300  \beta)\) once we have made the substitutions \(x=\lambda_{0}(u, v)\), \(y=\lambda_{1}(u, v)\), the new variables \(u\) and \(v\) being, as usual,
\[u=\int_{0}^{x}\frac{dx}{\Delta x}+\int_{0}^{y}\frac{dy}{\Delta y}, \quad v=\int_{0}^{x}\frac{xdx}{\Delta x}+\int_{0}^{y}\frac{ydy}{\Delta y}\]
and similarly \(a=\lambda_{0}(\alpha, \beta)\), \(b=\lambda_{1}(\alpha, \beta)\). We will then have the following expressions for the derivatives
\[\begin{aligned} \frac{d\Pi}{du}&=\Delta a\frac{x+y-a}{(a-x)(a-y)}+\Delta b\frac{x+y-b}{(b-x)(b-y)}, \\ \frac{d\Pi}{dv}&=-\frac{\Delta a}{(a-x)(a-y)}-\frac{\Delta b}{(b-x)(b-y)}. \end{aligned}\]
\NFolio{HM43}{31}I will likewise introduce the variables \(u\) and \(v\) into the functions of the second kind, namely
\[\int\left(\frac{x^{2}dx}{\Delta x}+\frac{y^{2}dy}{\Delta y}\right) \text{ and } \int\left(\frac{x^{3}dx}{\Delta x}+\frac{y^{3}dy}{\Delta y}\right)\]
these will become, in the same order,
\[\begin{gathered} \int[(\lambda_{0}+\lambda_{1})dv-\lambda_{0}\lambda_{1}du], \\ \int[(\lambda_{0}^{2}+\lambda_{0}\lambda_{1}+\lambda_{1}^{2})dv-\lambda_{0}\lambda_{1}(\lambda_{0}+\lambda_{1})du]. \end{gathered}\]
With this understood, denoting the first for a moment by \((u, v)_{1}\) and the second by \((u, v)_{2}\), I will put
\[E_{1}(u, v)=2p_{4}(u, v)_{1}+3p_{5}(u, v)_{2} \text{ and } E_{2}(u, v)=p_{5}(u, v)_{1}\]
we will then have the theorem expressed by the following equality
\[\EqKey{en-eq-48-1}\begin{aligned} &2\Pi(u, v, \alpha, \beta)-2\Pi(\alpha, \beta, u, v) \\ &\quad =p_{3}(\alpha v-\beta u)+\alpha E_{1}(u, v)+\beta E_{2}(u, v)-uE_{1}(\alpha, \beta)-vE_{2}(\alpha, \beta), \end{aligned} \tag{1}\]
from which we can deduce the values of the complete functions. Indeed, take for \(u\) and \(v\) two simultaneous half-periods \(i\), \(j\). The corresponding values of \(x\) and \(y\) will give \(\Delta(x)=0\), \(\Delta(y)=0\), so that we will have
\[2\Pi(i, j, \alpha, \beta)=p_{3}(\alpha j-\beta i)+\alpha E_{1}(i, j)+\beta E_{2}(i, j)-iE_{1}(\alpha, \beta)-jE_{2}(\alpha, \beta).\]
We see in this expression a curious kind of discontinuity of the function \(\Pi\). In fact, for arbitrary arguments \(u\), \(v\), there is no doubt that we may add the simultaneous periods to the arguments \(\alpha\), \(\beta\) without altering the value of the function. But if we put \(u=i\), \(v=j\), the function will be periodic for these indices alone, as we can easily verify from the preceding expression for its value.

We can transform equality \Go{en-eq-48-1}{(1)} into a simpler one. Put
\[Z_{1}(u, v)=E_{1}(u, v)-Au-Bv, \quad Z_{2}(u, v)=E_{2}(u, v)-A'u-B'v\]
and determine \(A\), \(B\), \(A'\), \(B'\) by the conditions
\[\begin{aligned} Ai+Bj&=E_{1}(i, j), & Ai'+Bj'&=E_{1}(i', j'), \\ A'i+B'j&=E_{2}(i, j), & A'i'+B'j'&=E_{2}(i', j'), \end{aligned}\]
\NFolio{HM43}{32}where \(i'\), \(j'\) denote two other simultaneous half-periods. Put also
\[\Phi(u, v, \alpha, \beta)=2\Pi(u, v, \alpha, \beta)+uZ_{1}(\alpha, \beta)+vZ_{2}(\alpha, \beta)-c(\alpha v-\beta u)\]
where \(c\) is a constant whose value is \(c=p_{3}+B-A'\). This gives
\[\EqKey{en-eq-49-2}\Phi(u, v, \alpha, \beta)-\Phi(\alpha, \beta, u, v)=-c(\alpha v-\beta u). \tag{2}\]
In the theorem expressed by this equality the function \(\Phi\) will, as is easy to see, have the property that
\[\begin{aligned} \Phi(u+2i, v+2j, \alpha, \beta)&=\Phi(u, v, \alpha, \beta), \\ \Phi(u+2i', v+2j', \alpha, \beta)&=\Phi(u, v, \alpha, \beta); \end{aligned}\]
thus we should get a function periodic in \(u\) and \(v\) separately by taking
\[\Psi(u, v, \alpha, \beta)=\Phi\left(\frac{iu+i'v}{\pi}, \frac{ju+j'v}{\pi}, \alpha, \beta\right).\]
Perhaps this will lead to an expansion of the function \(\Psi\) of the form \(\Sigma a_{m,n}e^{\sqrt{-1}(mu+nv)}\). I noticed in this connection that, since Abel's theorem enables us to express
\[\lambda_{0}\left(\frac{iu+i'v}{\pi}, \frac{ju+j'v}{\pi}\right), \quad \lambda_{1}\left(\frac{iu+i'v}{\pi}, \frac{ju+j'v}{\pi}\right)\]
algebraically in terms of
\[\lambda_{0}\left(\frac{iu}{\pi}, \frac{ju}{\pi}\right), \quad \lambda_{1}\left(\frac{iu}{\pi}, \frac{ju}{\pi}\right), \text{ and } \lambda_{0}\left(\frac{i'v}{\pi}, \frac{j'v}{\pi}\right), \quad \lambda_{1}\left(\frac{i'v}{\pi}, \frac{j'v}{\pi}\right)\]
this gave us a new way of reducing functions of two variables to algebraic functions of functions of one variable, exactly analogous to the one you did me the honor of describing in your letter, sir. But this particular case, to which I was thus led, seemed to me no less difficult to treat than the general case.

Be that as it may, for the addition of the arguments in the function \(\Pi\), Abel's theorem will give the equality
\[\begin{aligned} &\Pi(u+u', v+v', \alpha, \beta) \\ &\quad =\Pi(u, v, \alpha, \beta)+\Pi(u', v', \alpha, \beta)+\log f(u, v, u', v', \alpha, \beta), \end{aligned}\]
\NFolio{HM43}{33}and similarly we will have \Fn{The function denoted here by \(f\) is the square of the preceding one. E. P.}
\[\EqKey{en-eq-50-3}\begin{aligned} &\Phi(u+u', v+v', \alpha, \beta) \\ &\quad =\Phi(u, v, \alpha, \beta)+\Phi(u', v', \alpha, \beta)+\log f(u, v, u', v', \alpha, \beta). \end{aligned} \tag{3}\]
Equality \Go{en-eq-49-2}{(2)}, which allows us to interchange the arguments \(u\), \(v\) and \(\alpha\), \(\beta\) simultaneously, will give us the corresponding theorem
\[\begin{aligned} &\Phi(\alpha, \beta, u+u', v+v') \\ &\quad =\Phi(\alpha, \beta, u, v)+\Phi(\alpha, \beta, u', v')+\log f(u, v, u', v', \alpha, \beta), \end{aligned}\]
which we could also reach directly. With this understood, in equation \Go{en-eq-50-3}{(3)} I replace \(u\), \(u'\), \(v\), \(v'\) in order by \(i+u\), \(i+u'\), \(j+v\), \(j+v'\). This gives
\[\begin{aligned} &\Phi(u+u'+2i, v+v'+2j, \alpha, \beta) \\ &\quad =\Phi(u+i, v+j, \alpha, \beta)+\Phi(u'+i, v'+j, \alpha, \beta) \\ &\qquad +\log f(u+i, v+j, u'+i, v'+j, \alpha, \beta), \end{aligned}\]
or again
\[\begin{aligned} &\Phi(u+u', v+v', \alpha, \beta) \\ &\quad =\Phi(u+i, v+j, \alpha, \beta)+\Phi(u'+i, v'+j, \alpha, \beta) \\ &\qquad +\log f(u+i, v+j, u'+i, v'+j, \alpha, \beta). \end{aligned}\]

I now put \(\alpha=u-u'\), \(\beta=v-v'\), which gives
\[\begin{aligned} &\Phi(u+u', v+v', u-u', v-v') \\ &\quad =\Phi(u+i, v+j, u-u', v-v')+\Phi(u'+i, v'+j, u-u', v-v') \\ &\qquad +\log f(u+i, v+j, u'+i, v'+j, u-u', v-v'). \end{aligned}\]

Next I change \(u'\), \(v'\) to \(-u'\), \(-v'\). Since the function \(\Phi\) changes sign when the two arguments \(u\), \(v\) change sign together, we can write the term \(\Phi(-u'+i, -v'+j, \ldots)\) as \(-\Phi(u'-i, v'-j, \ldots)\) and then, on adding the periods \(2i\), \(2j\) to the first two arguments, as \(-\Phi(u'+i, v'+j, \ldots)\), so that we get
\[\begin{aligned} &\Phi(u-u', v-v', u+u', v+v') \\ &\quad =\Phi(u+i, v+j, u+u', v+v')-\Phi(u'+i, v'+j, u+u', v+v') \\ &\qquad +\log f(u+i, v+j, i-u', j-v', u+u', v+v'). \end{aligned}\]
Adding the last two equalities term by term and \NFolio{HM43}{34}expanding the right-hand side by the theorem on the addition of the last two arguments, we get
\[\begin{aligned} &\Phi(u+u', v+v', u-u', v-v')+\Phi(u-u', v-v', u+u', v+v') \\ &\quad =2\Phi(u+i, v+j, u, v)-2\Phi(u'+i, v'+j, u', v')+\text{logarithmic function}. \end{aligned}\]
Finally, if we apply to the left-hand side the theorem
\[\Phi(u, v, \alpha, \beta)-\Phi(\alpha, \beta, u, v)=-c(\alpha v-\beta u)\]
we will have the equality
\[\begin{aligned} &\Phi(u+u', v+v', u-u', v-v') \\ &\quad =\Phi(u+i, v+j, u, v)-\Phi(u'+i, v'+j, u', v') \\ &\qquad -c(uv'-u'v)+\text{a logarithmic function}, \end{aligned}\]
which extends the reduction of elliptic functions of the third kind to Abelian functions.

But I have caught a glimpse of another kind of proof, based on quite different considerations, and I will try to give you an idea of it by applying it to elliptic functions.

As usual, let
\[\Delta(x)=\sqrt{[(1-x^{2})(1-\varkappa^{2}x^{2})]}\]
putting
\[z=\int_{0}^{x}\frac{\Delta(a)dx}{(x-a)\Delta(x)}\]
we will easily find
\[\Delta(a)\frac{dz}{da}=\varkappa^{2}\int_{0}^{x}\frac{x^{2}-a^{2}}{\Delta(x)}dx-\frac{\Delta(x)}{x-a}-\frac{1}{a}\]
and, differentiating once more with respect to \(a\),
\[\frac{d\left(\Delta(a)\frac{dz}{da}\right)}{da}=-2a\varkappa^{2}\int_{0}^{x}\frac{dx}{\Delta x}-\frac{\Delta(x)}{(x-a)^{2}}+\frac{1}{a^{2}}.\]
Moreover we have at once
\[\Delta(x)\frac{dz}{dx}=\frac{\Delta(a)}{x-a}, \quad \frac{d\left[\Delta(x)\frac{dz}{dx}\right]}{dx}=-\frac{\Delta(a)}{(x-a)^{2}}\]
from which we deduce the equation
\[\frac{d\left[\Delta(a)\frac{dz}{da}\right]}{da}\Delta(a)=\frac{d\left[\Delta(x)\frac{dz}{dx}\right]}{dx}\Delta(x)-2a\varkappa^{2}\Delta(a)\int_{0}^{x}\frac{dx}{\Delta(x)}+\frac{\Delta(a)}{a^{2}}.\]

\NFolio{HM43}{35}Taking as independent variables the arguments \(\xi\) and \(\alpha\) of the functions
\[x=\operatorname{sin\,am}(\xi), \quad a=\operatorname{sin\,am}(\alpha)\]
and writing \(\Delta[\operatorname{am}(\alpha)]\) in place of \(\Delta[\operatorname{sin\,am}(\alpha)]\), we get
\[\frac{d^{2}z}{d\alpha^{2}}=\frac{d^{2}z}{d\xi^{2}}-2\varkappa^{2}\xi\operatorname{sin\,am}(\alpha)\Delta[\operatorname{am}(\alpha)]+\frac{\Delta[\operatorname{am}(\alpha)]}{\operatorname{sin^{2}am}(\alpha)}.\]

Let
\[E(\alpha)=\int_{0}^{\alpha}\operatorname{sin^{2}am}(\alpha)d\alpha \text{ and } z=-\varkappa^{2}\xi E(\alpha)-\int\frac{d\alpha}{\operatorname{sin\,am}(\alpha)}+u\]
we will have
\[\frac{d^{2}u}{d\alpha^{2}}=\frac{d^{2}u}{d\xi^{2}}, \text{ hence } u=F(\alpha+\xi)+f(\alpha-\xi).\]
Let us then consider the equality
\[\begin{aligned} u=&\int_{0}^{\xi}\frac{\Delta[\operatorname{am}(\alpha)]d\xi}{\operatorname{sin\,am}(\xi)-\operatorname{sin\,am}(\alpha)}+\varkappa^{2}\xi E(\alpha) \\ &+\int\frac{d\alpha}{\operatorname{sin\,am}(\alpha)}=F(\alpha+\xi)+f(\alpha-\xi). \end{aligned}\]

Putting \(\xi=0\), we have
\[F(\alpha)+f(\alpha)=\int\frac{d\alpha}{\operatorname{sin\,am}(\alpha)}\]
likewise, for \(\alpha=0\) we would find
\[F(\xi)+f(-\xi)=\int\frac{d\xi}{\operatorname{sin\,am}(\xi)}\]
hence
\[F(\alpha)+f(\alpha)=F(\alpha)+f(-\alpha) \text{ or } f(\alpha)=f(-\alpha).\]

I pause a moment over this observation, for without going any further we can deduce from it the fundamental theorems of elliptic functions. Indeed, differentiating with respect to \(\xi\) gives
\[\frac{\Delta[\operatorname{am}(\alpha)]}{\operatorname{sin\,am}(\xi)-\operatorname{sin\,am}(\alpha)}+\varkappa^{2}E(\alpha)=F'(\alpha+\xi)-f'(\alpha-\xi).\]
Putting \(\xi=x+a\), \(\xi=x-a\) in turn and subtracting, we get the equality
\[\begin{aligned} &\frac{\Delta[\operatorname{am}(\alpha)]}{\operatorname{sin\,am}(x+a)-\operatorname{sin\,am}(\alpha)}-\frac{\Delta[\operatorname{am}(\alpha)]}{\operatorname{sin\,am}(x-a)-\operatorname{sin\,am}(\alpha)} \\ &\quad =F'(\alpha+x+a)-F'(\alpha+x-a)-f'(\alpha-x-a)+f'(\alpha-x+a). \end{aligned}\]
\NFolio{HM43}{36}Now since \(f'(x)\) is an odd function, we see at once that the right-hand side is symmetric in \(x\) and \(\alpha\). We will therefore have
\[\begin{aligned} &\frac{\Delta[\operatorname{am}(\alpha)]}{\operatorname{sin\,am}(x+a)-\operatorname{sin\,am}(\alpha)}-\frac{\Delta[\operatorname{am}(\alpha)]}{\operatorname{sin\,am}(x-a)-\operatorname{sin\,am}(\alpha)} \\ &=\frac{\Delta[\operatorname{am}(x)]}{\operatorname{sin\,am}(\alpha+a)-\operatorname{sin\,am}(x)}-\frac{\Delta[\operatorname{am}(x)]}{\operatorname{sin\,am}(\alpha-a)-\operatorname{sin\,am}(x)}. \end{aligned}\]
From this we deduce Euler's theorem on the addition of elliptic functions. Indeed, let \(\alpha=0\). We will have
\[\begin{aligned} &\frac{1}{\operatorname{sin\,am}(x+a)}-\frac{1}{\operatorname{sin\,am}(x-a)} \\ &\quad =\frac{\Delta[\operatorname{am}(x)]}{\operatorname{sin\,am}(a)-\operatorname{sin\,am}(x)}+\frac{\Delta[\operatorname{am}(x)]}{\operatorname{sin\,am}(a)+\operatorname{sin\,am}(x)} \\ &\quad =\frac{2\operatorname{sin\,am}(a)\Delta[\operatorname{am}(x)]}{\operatorname{sin^{2}am}(a)-\operatorname{sin^{2}am}(x)}, \end{aligned}\]
and on interchanging \(x\) and \(a\)
\[\frac{1}{\operatorname{sin\,am}(x+a)}+\frac{1}{\operatorname{sin\,am}(x-a)}=\frac{2\operatorname{sin\,am}(x)\Delta[\operatorname{am}(a)]}{\operatorname{sin^{2}am}(x)-\operatorname{sin^{2}am}(a)}\]
thus, adding the two equations term by term,
\[\frac{1}{\operatorname{sin\,am}(x+a)}=\frac{\operatorname{sin\,am}(x)\Delta[\operatorname{am}(a)]-\operatorname{sin\,am}(a)\Delta[\operatorname{am}(x)]}{\operatorname{sin^{2}am}(x)-\operatorname{sin^{2}am}(a)}\]
an expression that reduces without difficulty to the familiar formula. From the same source we can also deduce the theorem on the addition of the arguments in the function of the third kind, proceeding as I did in a letter to Mr. Liouville, already printed in the \emph{Comptes rendus} and to appear again in the next issue of the \emph{Journal de Mathématiques}. It would not be difficult, sir, to arrive at the form you usually use for functions of the third kind. It would be enough to start from the following formula, which could be proved as before, \(i\) being any one of the quantities for which \(\operatorname{sin\,am}(u+i)=\operatorname{sin\,am}(u-i)\),
\[\begin{aligned} &\frac{\Delta[\operatorname{am}(\alpha+i)]}{\operatorname{sin\,am}(x+a)-\operatorname{sin\,am}(\alpha+i)}-\frac{\Delta[\operatorname{am}(\alpha+i)]}{\operatorname{sin\,am}(x-a)-\operatorname{sin\,am}(\alpha+i)} \\ &=\frac{\Delta[\operatorname{am}(x+i)]}{\operatorname{sin\,am}(\alpha+a)-\operatorname{sin\,am}(x+i)}-\frac{\Delta[\operatorname{am}(x+i)]}{\operatorname{sin\,am}(\alpha-a)-\operatorname{sin\,am}(x+i)}, \end{aligned}\]
and to take \(i\) such that \(\frac{1}{\operatorname{sin\,am}(i)}=0\).

\NFolio{HM43}{37}But I return to the equality
\[\int_{0}^{\xi}\frac{\Delta[\operatorname{am}(\alpha)]d\xi}{\operatorname{sin\,am}(\xi)-\operatorname{sin\,am}(\alpha)}+\varkappa^{2}\xi E(\alpha)+\int\frac{d\alpha}{\operatorname{sin\,am}(\alpha)}=F(\alpha+\xi)+f(\alpha-\xi).\]
Let us change \(\alpha\) to \(-\alpha\) and then subtract the two equalities term by term. We get
\[\begin{aligned} &\int_{0}^{\xi}\frac{2\operatorname{sin\,am}(\alpha)\Delta[\operatorname{am}(\alpha)]d\xi}{\operatorname{sin^{2}am}(\xi)-\operatorname{sin^{2}am}(\alpha)}+2\varkappa^{2}\xi E(\alpha) \\ &\quad =F(\alpha+\xi)+f(\alpha-\xi)-F(\xi-\alpha)-f(-\xi-\alpha). \end{aligned}\]
Clearly we can still represent the right-hand side by \(F(\alpha+\xi)+f(\alpha-\xi)\), and since the left-hand side vanishes for \(\xi=0\) and for \(\alpha=0\), we can also represent it by \(F(\xi+\alpha)-F(\xi-\alpha)\), where \(F\) is an even function. To determine it, let us differentiate with respect to \(\xi\) and then put \(\xi=0\). This gives
\[2F'(\alpha)=-\frac{2\operatorname{sin\,am}(\alpha)\Delta[\operatorname{am}(\alpha)]}{\operatorname{sin^{2}am}(\alpha)}+2\varkappa^{2}E(\alpha)\]
whence, putting \(Z(\alpha)=\int E(\alpha)d\alpha\),
\[F(\alpha)=-\frac{1}{2}\log\operatorname{sin^{2}am}(\alpha)+\varkappa^{2}Z(\alpha)\]
we thus have the equality
\[\begin{aligned} &\int_{0}^{\xi}\frac{2\operatorname{sin\,am}(\alpha)\Delta[\operatorname{am}(\alpha)]d\xi}{\operatorname{sin^{2}am}(\xi)-\operatorname{sin^{2}am}(\alpha)} \\ &\quad =-2\varkappa^{2}\xi E(\alpha)+\frac{1}{2}\log\frac{\operatorname{sin^{2}am}(\xi-\alpha)}{\operatorname{sin^{2}am}(\xi+\alpha)}-\varkappa^{2}[Z(\xi-\alpha)-Z(\xi+\alpha)], \end{aligned}\]
from which all the rest of this investigation follows readily.

\selectlanguage{english}\frenchspacing
\UnitStart{2}{No. 2}{2. Letters to Jacobi, theory of numbers (1850)}
\Source{\emph{J.~reine angew.\ Math.} 40 (1850), pp.~261--315; \emph{\OE uvres}~I, pp.~100--163}
\PaperTitle{\NFolio{HM50}{100}Letters from Mr. Hermite to Mr. Jacobi on Various Topics in the Theory of Numbers.}
\Center{\emph{Opuscula mathematica de Jacobi}, volume II, and \emph{Journal de Crelle}, volume 40.}
\Head{\HeadMark{2-h61}{First Letter}First Letter.}
Nearly two years have gone by and I have yet to answer the very kind letter you did me the honor of writing me \Fn{This letter, printed in the \emph{Journal de Liouville}, Vol. XI, p. 97, and in the first volume of the \emph{Opuscula mathematica}, p. 357, is dated August 6, 1845. \Name{Jacobi}.}. Today I come to beg you to forgive my long neglect and to tell you how very happy I was to find that I had a place in your collected works. I had long been away from my work, and such a token of your kindness touched me deeply. Allow me to believe, sir, that it will not desert me. In a way it is more precious to me still as I feel myself drawn back to study after so long an interval, following some of the paths your thoughts have taken.

I thought I saw the beginnings of some beautiful and important questions of analysis in that part of your memoir \emph{De functionibus quadrupliciter periodicis}\Qm{2}\Qt{2}{``On quadruply periodic functions''}, etc., in which you prove the impossibility of a function with three imaginary periods. Isn't the very remarkable algorithm \NFolio{HM50}{101}by which you make the two expressions
\[ma+m'a'+m''a'', \quad mb+m'b'+m''b''\]
as small as you please the first example of a new mode of approximation in which the main questions of the theory of continued fractions reappear in a wider setting?

For instance, given two irrationals \(A\), \(B\), we will be able to find any linear relation that may exist of the form
\[Aa+Bb+c=0\]
where \(a\), \(b\), \(c\) are integers. Indeed, if we take
\[mA-m'=\alpha, \quad mB-m''=\beta\]
we can make \(\alpha\) and \(\beta\) as small as we please. Moreover, we deduce
\[a\alpha+b\beta=m(Aa+Bb)-am'-bm''=-(am'+bm''+cm).\]
The right-hand side of this equality is an integer, so \(a\alpha+b\beta\) cannot fall below unity without vanishing. Thus once we have carried the calculation of the numbers \(m\), \(m'\), \(m''\) this far, we have only to convert \(\frac{\beta}{\alpha}\) into a continued fraction to get the required relation.

In trying to apply the new algorithm to the irrationals defined by equations of the third degree with integral coefficients, I came upon a few very far-reaching questions to which I have devoted most of my attention and which led me to view the method of approximation I had meant to study from a standpoint far removed from its origin. It was in a few very elementary properties of quadratic forms in any number of variables that I found the principles of analysis about which I ask your leave to speak to you.

From these principles I have drawn a proof of your beautiful theorem on the decomposition of prime numbers of the form \(5m+1\) into four complex factors formed from the fifth roots of unity. I do not know, sir, whether I will be fortunate enough to follow you into the new regions of transcendental arithmetic to which \NFolio{HM50}{102}you have thus opened the way. So far in this investigation I have had chiefly in mind the natural application to the theory of the division of the Abelian functions that depend on the integral \(\int\frac{dx}{\sqrt{1-x^{5}}}\). Perhaps, too, we will find here some new material for that very difficult question of the laws of reciprocity for fifth-power residues to which you were the first to call the attention of geometers.

Every homogeneous polynomial of the second degree in \(n+1\) variables,
\[f(x_{0}, x_{1}, \ldots, x_{n})\]
can be put in the form
\[f=\frac{1}{2}\frac{df}{dx_{0}}x_{0}+\frac{1}{2}\frac{df}{dx_{1}}x_{1}+\ldots+\frac{1}{2}\frac{df}{dx_{n}}x_{n}.\]

If we put
\[\frac{1}{2}\frac{df}{dx_{0}}=X_{0}, \quad \frac{1}{2}\frac{df}{dx_{1}}=X_{1}, \quad \ldots, \quad \frac{1}{2}\frac{df}{dx_{n}}=X_{n}\]
and call \(D\) the determinant of this system of linear equations, the substitution of the variables \(X_{0}\), \(X_{1}\), \(\ldots\), \(X_{n}\) will lead to a new polynomial which I will write as follows
\[\frac{F(X_{0}, X_{1}, \ldots, X_{n})}{D}.\]

With this understood, I will call \(D\) the determinant of \(f\), and \(F\) the form adjoint to \(f\). We then find without difficulty \emph{that the form adjoint to \(F\) will be \(D^{n-1}f\).}

The notion of adjoint forms gives the following theorem.

\emph{If the form \(f\) in \(n+1\) variables \(x_{0}\), \(x_{1}\), \(\ldots\), \(x_{n}\) is changed by the substitution}
\[\begin{array}{l} \alpha y_{0}+\alpha'y_{1}+\alpha''y_{2}+\ldots+\alpha^{(n-1)}y_{n-1}-x_{0}=0, \\ \beta y_{0}+\beta'y_{1}+\beta''y_{2}+\ldots+\beta^{(n-1)}y_{n-1}-x_{1}=0, \\ \hdotsfor{1}, \\ \lambda y_{0}+\lambda'y_{1}+\lambda''y_{2}+\ldots+\lambda^{(n-1)}y_{n-1}-x_{n}=0, \end{array}\]
\emph{into the form \(g\) in only \(n\) variables, we will get the determinant of \(g\) from the adjoint form \(F\) by giving the variables \(X_{0}\), \(X_{1}\), \(\ldots\), \(X_{n}\), in order, the values} \NFolio{HM50}{103}\emph{represented by the coefficients of the terms \(x_{0}\), \(x_{1}\), \(\ldots\), \(x_{n}\) in the determinant of the substitution, these last terms being treated as the \((n+1)\)st column of coefficients.}

Another theorem essential to my analysis rests on the following proposition, which is easy to prove. Given a binary form \((a, b, a')\) of negative determinant \(-D\), whose coefficients are no longer restricted to integers but may be arbitrary quantities, we can always find two relatively prime integers \(\alpha\), \(\beta\) such that
\[a\alpha^{2}+2b\alpha\beta+a'\beta^{2}<\sqrt{\frac{4}{3}D}.\]

For forms of positive determinant \(D\) we get in every case the smaller bound
\[a\alpha^{2}+2b\alpha\beta+a'\beta^{2}<\sqrt{D}.\]

Now let \(f(x_{0},\penalty300  x_{1},\penalty300  \ldots,\penalty300  x_{n})\) be any form in \(n+1\) variables, with integral or irrational coefficients and determinant \(D\) in absolute value. \emph{I say that we can always find \(n+1\) integers \(\alpha\), \(\beta\), \(\gamma\), \(\ldots\), \(\lambda\) such that}
\[f(\alpha, \beta, \gamma, \ldots, \lambda)<\left(\frac{4}{3}\right)^{\frac{1}{2}n}\sqrt[n+1]{D}.\]

Suppose that this theorem holds for forms in \(n\) variables. We will be able to prove that it holds also for forms in \(n+1\) variables. It will therefore be true in general, since it holds for binary forms. The proof rests on the following lemma.

\emph{We can always find \(n\) columns of \(n+1\) integers such that if we add an \((n+1)\)st column and form the determinant, the coefficients that multiply the different entries of the \((n+1)\)st column in this determinant are prescribed integers.}

Indeed, given any \(n+1\) integers
\[\alpha, \quad \beta, \quad \gamma, \quad \ldots, \quad \varkappa, \quad \lambda\]
let us determine \(a\), \(b\), \(c\), \(\ldots\), \(k\) on the one hand and \(c'\), \(d'\), \(\ldots\), \(k'\) on the other \NFolio{HM50}{104}by the equations
\[a\beta-b\alpha=\pi_{1}, \quad c'\gamma-c\pi_{1}=\pi_{2}, \quad \ldots, \quad k'\varkappa-k\pi_{n-2}=\pi_{n-1}\]
where \(\pi_{1}\) denotes the greatest common divisor of \(\alpha\) and \(\beta\), \(\pi_{2}\) the greatest common divisor of \(\gamma\) and \(\pi_{1}\), \(\ldots\), \(\pi_{n-1}\) the greatest common divisor of \(\pi_{n-2}\) and \(\varkappa\). We will be able to prove \emph{that the determinant of the system}
\[\begin{array}{ccccccc} (0) & \frac{\beta}{\pi_{1}} & \frac{b\gamma}{\pi_{2}} & \frac{bc\delta}{\pi_{3}} & \frac{bcd\varepsilon}{\pi_{4}} & \ldots & bcd\ldots k\cdot \lambda, \\[7pt] (1) & -\frac{\alpha}{\pi_{1}} & -\frac{a\gamma}{\pi_{2}} & -\frac{ac\delta}{\pi_{3}} & -\frac{acd\varepsilon}{\pi_{4}} & \ldots & -acd\ldots k\cdot \lambda, \\[7pt] (2) & 0 & \frac{\pi_{1}}{\pi_{2}} & \frac{c'\delta}{\pi_{3}} & \frac{c'd\varepsilon}{\pi_{4}} & \ldots & c'd\ldots k\cdot \lambda, \\[7pt] (3) & 0 & 0 & -\frac{\pi_{2}}{\pi_{3}} & -\frac{d'\varepsilon}{\pi_{4}} & \ldots & -d'\ldots k\cdot \lambda, \\[7pt] \ldots & . & . & \ldots & \ldots & \ldots & \ldots, \\ (n) & 0 & 0 & 0 & 0 & \ldots & (-1)^{n}\pi_{n-1}, \end{array}\]
\emph{is} \Fn{The sum above should be preceded by \((-1)^{\frac{n(n+1)}{2}}\), but this factor is of no importance for what follows. E. P.}
\[\alpha(0)+\beta(1)+\gamma(2)+\ldots+\lambda(n).\]

This lemma and the theorem above show that \emph{if from a form \(f\) in \(n+1\) variables we derive another form \(f_{0}\) in \(n\) variables by substituting for the \(n+1\) variables linear functions of \(n\) variables with integral coefficients, we can choose the functions to be substituted so that the determinant of \(f_{0}\) becomes}
\[F(\alpha, \beta, \ldots, \lambda)\]
\emph{where \(F\) is the form adjoint to \(f\) and \(\alpha\), \(\beta\), \(\ldots\), \(\lambda\) are any prescribed integers.}

Since the adjoint of \(F\) is \(D^{n-1}f\), we can likewise derive from \(F\) a form in \(n\) variables, say \(F_{0}\), whose determinant will be
\[D^{n-1}f(\alpha, \beta, \ldots, \lambda)\]
where \(\alpha\), \(\beta\), \(\ldots\), \(\lambda\) are any prescribed integers. Thus, on the hypothesis we have made for forms in \(n\) variables, the form \(F_{0}\) and \NFolio{HM50}{105}consequently the form \(F\) itself can take a value less than
\[\left(\frac{4}{3}\right)^{\frac{1}{2}(n-1)}\sqrt[n]{D^{n-1}f(\alpha, \beta, \ldots, \lambda)}\]
and I will denote this value by \(F(\alpha_{0},\penalty300  \beta_{0},\penalty300  \ldots,\penalty300  \lambda_{0})\). We prove in the same way that \(f\) can take a value less than
\[\left(\frac{4}{3}\right)^{\frac{1}{2}(n-1)}\sqrt[n]{F(\alpha_{0}, \beta_{0}, \ldots, \lambda_{0})}\]
and I will denote this value by \(f(\alpha',\penalty300  \beta',\penalty300  \ldots,\penalty300  \lambda')\). We will therefore have
\[\begin{aligned} f(\alpha', \beta', \ldots, \lambda')&<\left(\frac{4}{3}\right)^{\frac{1}{2}(n-1)}\sqrt[n]{F(\alpha_{0}, \beta_{0}, \ldots, \lambda_{0})}, \\ F(\alpha_{0}, \beta_{0}, \ldots, \lambda_{0})&<\left(\frac{4}{3}\right)^{\frac{1}{2}(n-1)}\sqrt[n]{D^{n-1}f(\alpha, \beta, \ldots, \lambda)}, \end{aligned}\]
and consequently
\[f(\alpha', \beta', \ldots, \lambda')<\left(\frac{4}{3}\right)^{\frac{n^{2}-1}{2n}}\sqrt[n^{2}]{D^{n-1}f(\alpha, \beta, \ldots, \lambda)}.\]

Continuing in the same way and putting
\[\begin{gathered} f(\alpha^{(i)}, \beta^{(i)}, \ldots, \lambda^{(i)})=f^{(i)}, \quad f(\alpha, \beta, \ldots, \lambda)=f^{(0)}, \\ \left(\frac{4}{3}\right)^{\frac{n^{2}-1}{2n}}\sqrt[n^{2}]{D^{n-1}}=l, \end{gathered}\]
we will find in turn
\[f'<l\sqrt[n^{2}]{f^{(0)}}, \quad f''<l\sqrt[n^{2}]{f'}, \quad \ldots, \quad f^{(m)}<l\sqrt[n^{2}]{f^{(m-1)}}\]
from which it follows that
\[f^{(m)}<l^{1+\frac{1}{n^{2}}+\frac{1}{n^{4}}+\ldots+\frac{1}{n^{2(m-1)}}}\sqrt[n^{2m}]{f^{(0)}}.\]

Thus by taking \(m\) large enough we can find a value of \(f\) such that
\[f^{(m)}<l^{\frac{n^{2}}{n^{2}-1}} \text{ or } f^{(m)}<\left(\frac{4}{3}\right)^{\frac{1}{2}n}\sqrt[n+1]{D}\]
which is what we had to prove \Fn{Mr. Hermite makes a few further observations on this proof in the postscript. Notice that for an indefinite form whose coefficients are not integers, the proof leaves open the possibility that the form may approach the stated bound indefinitely while remaining above it. But we can be sure that the minimum of the form is as close to \(\left(\frac{4}{3}\right)^{\frac{n}{2}}\sqrt[n+1]{D}\) as we please. E. P.}.

\NFolio{HM50}{106}Many questions seem to me to depend on the preceding results. Here first is how I have tried to reduce your new mode of approximation to them.

Given the quantities \(A\) and \(B\), I consider the ternary form
\[f=(x'-Ax)^{2}+(x''-Bx)^{2}+\frac{x^{2}}{\Delta}\]
whose determinant is an arbitrary positive quantity \(\frac{1}{\Delta}\). For every value of \(\Delta\) we can find three integers \(m\), \(m'\), \(m''\) such that
\[(m'-Am)^{2}+(m''-Bm)^{2}+\frac{m^{2}}{\Delta}<\frac{4}{3}\frac{1}{\sqrt[3]{\Delta}}\]
and consequently
\[m'-Am<\frac{2}{\sqrt{3}}\frac{1}{\sqrt[6]{\Delta}}, \quad m''-Bm<\frac{2}{\sqrt{3}}\frac{1}{\sqrt[6]{\Delta}}, \quad m<\frac{2}{\sqrt{3}}\sqrt[3]{\Delta}.\]

The first two relations show that we can make \(m'-Am\), \(m''-Bm\) simultaneously as small as we please. The third gives a precise measure of the order of approximation of the fractions \(\frac{m'}{m}\), \(\frac{m''}{m}\) by showing that the error is proportional to \(\frac{1}{m\sqrt{m}}\). Finally, since the adjoint form of \(f\) is
\[(x+Ax'+Bx'')^{2}+\frac{x'^{2}+x''^{2}}{\Delta}\]
the calculation also leads to a sequence of integers, such as \(\alpha\), \(\beta\), \(\gamma\), for which the linear function \(A\alpha+B\beta+\gamma\) is of the order of \(\frac{1}{\alpha^{2}}\) or \(\frac{1}{\beta^{2}}\), and we can prove that if there is a relation such as \(Aa+Bb+c=0\), where \(a\), \(b\), \(c\) are integers, the function \(Aa+Bb+c\) must appear at some value of \(\Delta\) and then recur indefinitely for all greater values.

\NFolio{HM50}{107}Here are some other consequences.

Let
\[F(x)=x^{n}+Ax^{n-1}+\ldots+Kx+L=0\]
be any irreducible equation with integral coefficients and roots \(\alpha\), \(\beta\), \(\ldots\), \(\lambda\). If the congruence \(F(x)\equiv 0\) has a solution \(x\equiv a\) for some modulus \(N\), put
\[\varphi(\alpha)=Nx_{0}+(\alpha-a)x_{1}+(\alpha^{2}-a^{2})x_{2}+\ldots+(\alpha^{n-1}-a^{n-1})x_{n-1}\]
where \(x_{0}\), \(x_{1}\), \(\ldots\) denote integers. The form
\[\mathfrak{f}=\varphi(\alpha)\varphi(\beta)\ldots\varphi(\lambda)\]
will always represent integral multiples of \(N\). Now I say that we can find infinitely many sets of values of \(x_{0}\), \(x_{1}\), \(\ldots\), \(x_{n-1}\) for which we have
\[\mathfrak{f}=MN\]
the integer \(M\) being below the bound
\[\left(\frac{4}{3}\right)^{\frac{1}{4}n(n-1)}\left(\frac{\Delta}{n^{n}}\right)^{\frac{1}{2}}\]
in which \(\Delta\) stands for the product of the \(n(n-1)\) differences of the roots \(\alpha\), \(\beta\), \(\ldots\), \(\lambda\) taken two at a time.

Suppose first that the roots \(\alpha\), \(\beta\), \(\ldots\), \(\lambda\) are real. I consider the quadratic form in \(n\) variables
\[f=D_{0}\varphi^{2}(\alpha)+D_{1}\varphi^{2}(\beta)+\ldots+D_{n-1}\varphi^{2}(\lambda)\]
where \(D_{0}\), \(D_{1}\), \(\ldots\), \(D_{n-1}\) must be positive. Let \(D\) be the determinant of \(f\). We can find a set of integral values of \(x_{0}\), \(x_{1}\), \(\ldots\), \(x_{n-1}\) such that
\[f=\omega\left(\frac{4}{3}\right)^{\frac{1}{2}(n-1)}\sqrt[n]{D}\]
where \(\omega\) is less than unity. Now the product of the positive quantities \(D_{0}\varphi^{2}\alpha\), \(D_{1}\varphi^{2}\beta\), \(\ldots\) can never exceed its maximum \(\left(\frac{f}{n}\right)^{n}\), which corresponds to the case where they are all equal. We will \NFolio{HM50}{108}therefore have
\[D_{0}D_{1}\ldots D_{n-1}\mathfrak{f}^{2}<\left(\frac{4}{3}\right)^{\frac{1}{2}n(n-1)}\frac{D}{n^{n}}.\]
Here we need to find \(D\), the determinant of the system of linear equations whose left-hand sides would be
\[\frac{1}{2}\frac{df}{dx_{0}}, \quad \frac{1}{2}\frac{df}{dx_{1}}, \quad \ldots, \quad \frac{1}{2}\frac{df}{dx_{n-1}}.\]
Now we find without difficulty
\[D=\Delta D_{0}D_{1}\ldots D_{n-1}N^{2}\]
which leads to the bound announced above.

Since no trace of the quantities \(D_{0}\), \(D_{1}\), \(\ldots\), \(D_{n-1}\) remains in the result, it follows that if we let them take all possible values, \emph{the same multiples of \(N\) must recur infinitely often, for infinitely many distinct sets of values of \(x_{0}\), \(x_{1}\), \(\ldots\), \(x_{n-1}\).}

If the roots of the proposed equation \(F(x)=0\) are no longer all real, we will use in the form \(f\), for each pair of conjugate roots \(\alpha\), \(\beta\), the product \(D_{0}\varphi(\alpha)\varphi(\beta)\) in place of \(D_{0}\varphi^{2}(\alpha)+D_{1}\varphi^{2}(\beta)\). If all the roots are imaginary, which requires the degree to be an even number \(n=2\mu\), we are thus led to the form
\[f=D_{0}\varphi(\alpha)\varphi(\beta)+D_{1}\varphi(\gamma)\varphi(\delta)+\ldots+D_{\mu-1}\varphi(\varkappa)\varphi(\lambda).\]

The determinant is easy to find in this case too, and we get
\[D=(D_{0}D_{1}\ldots D_{\mu-1})^{2}\frac{\Delta}{2^{n}}N^{2}.\]
Since we also have
\[D_{0}D_{1}\ldots D_{\mu-1}\mathfrak{f}<\left(\frac{f}{\mu}\right)^{\mu}\]
and
\[f=\omega\left(\frac{4}{3}\right)^{\frac{1}{2}(n-1)}\sqrt[n]{D}\]
we deduce the bound
\[M<\left(\frac{4}{3}\right)^{\frac{1}{4}n(n-1)}\left(\frac{\Delta}{n^{n}}\right)^{\frac{1}{2}}\]
\NFolio{HM50}{109}which is the same as the one we have just found for real roots.

Suppose the proposed equation is
\[\frac{x^{p}-1}{x-1}=0\]
which gives rise to a congruence solvable for every prime modulus \(N=kp+1\). Then \(\Delta\) will be \(p^{p-2}\). Thus for \(p=5\) we will have the bound
\[\left(\frac{4}{3}\right)^{3}\left(\frac{5^{3}}{4^{4}}\right)^{\frac{1}{2}}\]
which is \(>1\) but \(<2\), so we will have precisely
\[\mathfrak{f}=N.\]
This, as you see, sir, is the proof of your theorem.

But there is more. Taking \(p=7\), we find the expression
\[\left(\frac{4}{3}\right)^{\frac{15}{2}}\left(\frac{7^{5}}{6^{6}}\right)^{\frac{1}{2}}\]
which is less than 6. Now since the form \(\mathfrak{f}\) is always \(\equiv 0\) or 1 modulo 7, in this case too the only possibility is \(\mathfrak{f}=N\).

Consider next the equation \(F(z)=0\) whose roots are the \(\frac{1}{2}(p-1)\) periods formed from pairs of roots of \(\frac{x^{p}-1}{x-1}=0\). We will find that the congruence \(F(z)\equiv 0\) is solvable for every prime modulus \(N=kp-1\). We will then find
\[\Delta=p^{\frac{1}{2}(p-3)}\]
from which we deduce the bound for \(M\) as above. For \(p=7\), \(n=3\) we get
\[M<\left(\frac{4}{3}\right)^{\frac{3}{2}}\left(\frac{7^{2}}{3^{3}}\right)^{\frac{1}{2}}\]
and consequently \(M<3\). Now it is easy to see that modulo 7 the form \(\mathfrak{f}\) is always \(\equiv 0\), 1, or \(-1\). The only value we can therefore admit is \(M=1\).

\NFolio{HM50}{110}This gives the following theorem.

\emph{Every prime number of the form \(7m-1\) can be decomposed into three complex factors formed from the roots of the equation}
\[z^{3}+z^{2}-2z-1=0.\]

As I reflected on the preceding questions, I was led to take up the theory of the \emph{reduction} of quadratic forms in any number of variables, which I felt ought to be introduced into the study of expressions such as \(\mathfrak{f}\). As with binary forms, we find that for any given determinant we can always divide them into a finite number of classes. The method of reduction will again have to rest on the use of linear substitutions with integral coefficients and determinant \(\pm 1\), which change a given form into another entirely equivalent to it and with the same determinant. Here are a few thoughts on the subject.

To begin with, let
\[\begin{array}{l} x_{0}=\alpha X_{0}+\alpha'X_{1}+\alpha''X_{2}+\ldots+\alpha^{(n)}X_{n}, \\ x_{1}=\beta X_{0}+\beta'X_{1}+\beta''X_{2}+\ldots+\beta^{(n)}X_{n}, \\ \hdotsfor{1}, \\ x_{n}=\lambda X_{0}+\lambda'X_{1}+\lambda''X_{2}+\ldots+\lambda^{(n)}X_{n} \end{array}\]
be the substitutions that change \(f(x_{0},\penalty300  x_{1},\penalty300  \ldots,\penalty300  x_{n})\) into the equivalent form \(F(X_{0},\penalty300  X_{1},\penalty300  \ldots,\penalty300  X_{n})\) with the same determinant. Let us call
\[g(y_{0}, y_{1}, \ldots, y_{n}), \quad G(Y_{0}, Y_{1}, \ldots, Y_{n})\]
the forms adjoint to \(f\) and \(F\), in that order. From the very definition of adjoint forms given above it is easy to prove that we will have
\[g(y_{0}, y_{1}, \ldots, y_{n})=G(Y_{0}, Y_{1}, \ldots, Y_{n})\]
on putting
\[\begin{array}{l} Y_{0}=\alpha y_{0}+\beta y_{1}+\ldots+\lambda y_{n}, \\ Y_{1}=\alpha'y_{0}+\beta'y_{1}+\ldots+\lambda'y_{n}, \\ \hdotsfor{1}, \\ Y_{n}=\alpha^{(n)}y_{0}+\beta^{(n)}y_{1}+\ldots+\lambda^{(n)}y_{n}. \end{array}\]

It follows from this proposition that if in the form \(f\) we change only the \(n\) variables \(x_{1}\), \(x_{2}\), \(\ldots\), \(x_{n}\) to the new variables \(X_{1}\), \(X_{2}\), \(\ldots\), \(X_{n}\), \NFolio{HM50}{111}then to make the corresponding transformation of the adjoint form we will have to change only the \(n\) variables \(y_{1}\), \(y_{2}\), \(\ldots\), \(y_{n}\) to the new variables \(Y_{1}\), \(Y_{2}\), \(\ldots\), \(Y_{n}\), and conversely. This shows \emph{that if in the adjoint form we change the \(n\) variables \(y_{1}\), \(y_{2}\), \(\ldots\), \(y_{n}\) to the new variables \(Y_{1}\), \(Y_{2}\), \(\ldots\), \(Y_{n}\), the corresponding transformation of the proposed form will leave the coefficient of \(x_{0}^{2}\) unchanged.}

If, on the contrary, in the proposed form we change the single variable \(x_{0}\) to \(X\) by the substitution
\[x_{0}=X+\alpha'x_{1}+\alpha''x_{2}+\ldots+\alpha^{(n)}x_{n}\]
the corresponding substitutions to be made in the adjoint form will be
\[y_{1}=Y_{1}-\alpha'y_{0}, \quad y_{2}=Y_{2}-\alpha''y_{0}, \quad \ldots, \quad y_{n}=Y_{n}-\alpha^{(n)}y_{0}.\]
This shows \emph{that when we change the single variable \(x_{0}\) in the proposed form, the corresponding transformation of the adjoint form will alter only the terms multiplied by \(y_{0}\)} and \(y_{0}^{2}\).

Here is the result I have reached by means of these lemmas.

\emph{Let us use the term} reduced \emph{for a form}
\[F(X_{0}, X_{1}, \ldots, X_{n})\]
\emph{of determinant \(D\) if, first, on putting}
\[\frac{1}{2}\frac{dF}{dX_{0}}=AX_{0}+BX_{1}+CX_{2}+\ldots+LX_{n}\]
\emph{we have} \Fn{These inequalities, and in general those we will meet in questions of reduction, refer to absolute values, and \(D\) represents the absolute value of the discriminant of the form. E. P.}
\[A<\left(\frac{4}{3}\right)^{\frac{1}{2}n}\sqrt[n+1]{D}, \quad B<\frac{1}{2}A, \quad C<\frac{1}{2}A, \quad \ldots, \quad L<\frac{1}{2}A\]
\emph{and if, further, the form adjoint to \(F\), namely \(G(Y_{0},\penalty300  Y_{1},\penalty300  \ldots,\penalty300  Y_{n})\), is itself a reduced form for \(Y_{0}=0\). If we know how to reduce forms of order \(n\) to equivalent} \NFolio{HM50}{112}\emph{reduced forms, we will also know how to reduce forms of order \(n+1\) to equivalent reduced forms.}

Indeed, when we wish to change the given form \(f\) into an equivalent form \(f_1(x_0',\penalty300  x_1',\penalty300  \ldots,\penalty300  x_n')\) by the substitution
\[\begin{array}{l} x_0=\alpha x_0'+\alpha' x_1'+\ldots+\alpha^{(n)}x_n', \\ x_1=\beta x_0'+\beta' x_1'+\ldots+\beta^{(n)}x_n', \\ \hdotsfor{1}, \\ x_n=\lambda x_0'+\lambda' x_1'+\ldots+\lambda^{(n)}x_n', \end{array}\]
we may take for \(\alpha\), \(\beta\), \(\ldots\), \(\lambda\) any integers that are relatively prime as a set, since we can always choose the other numbers \(\alpha'\), \(\beta'\), \(\ldots\), \(\lambda'\), \(\alpha''\), \(\beta''\), \(\ldots\) so that the determinant of the \((n+1)^2\) coefficients is equal to \(\pm 1\)\Fn{Mr. Hermite had appended to his letter the most general solution of this problem, since published in the \emph{Journal de Liouville}, vol. XIV, p. 21.}. Let us then take for \(\alpha\), \(\beta\), \(\ldots\), \(\lambda\) integers that are relatively prime as a set and satisfy the inequality
\[f(\alpha, \beta, \ldots, \lambda)<\left(\frac{4}{3}\right)^{\frac{1}{2}n}\sqrt[n+1]{D}\]
so that, calling \(A\) the coefficient of \(x_0'^2\) in the transformed form \(f_1\), we will have
\[A=f(\alpha, \beta, \ldots, \lambda)\]
and consequently
\[A<\left(\frac{4}{3}\right)^{\frac{1}{2}n}\sqrt[n+1]{D}.\]

When we transform the form \(f(x_0,\penalty300  x_1,\penalty300  \ldots,\penalty300  x_n)\) into the equivalent form \(f_1(x_0',\penalty300  x_1',\penalty300  \ldots,\penalty300  x_n')\), suppose that at the same time we transform the form adjoint to \(f\),
\[g(y_0, y_1, \ldots, y_n)\]
into the adjoint of \(f_1\),
\[g_1(Y_0, y_1', y_2', \ldots, y_n').\]
Next put \(Y_0=0\) in this last form and reduce the form of order \(n\)
\[g_1(0, y_1', y_2', \ldots, y_n')\]
\NFolio{HM50}{113}to an equivalent reduced form in the variables \(y_1''\), \(y_2''\), \(\ldots\), \(y_n''\). Suppose the same substitution changes the form \(g_1(Y_0,\penalty300  y_1',\penalty300  y_2',\penalty300  \ldots,\penalty300  y_n')\) into \(g_2(Y_0,\penalty300  y_1'',\penalty300  y_2'',\penalty300  \ldots,\penalty300  y_n'')\). For \(Y_0=0\) this form will represent the reduced form of order \(n\). At the same time let us transform the form \(f_1(x_0',\penalty300  x_1',\penalty300  \ldots,\penalty300  x_n')\), whose adjoint is \(g_1\), into the form \(f_2(x_0',\penalty300  X_1,\penalty300  X_2,\penalty300  \ldots,\penalty300  X_n)\), whose adjoint is \(g_2\). It follows from what we observed above that this last transformation will leave the coefficient of \(x_0'^2\), namely \(A\), unchanged. Finally, put
\[\begin{aligned} &x_0'=X_0+m_1X_1+m_2X_2+\ldots+m_nX_n, \\ &y_1''=Y_1-m_1Y_0,\quad y_2''=Y_2-m_2Y_0,\quad \ldots,\quad y_n''=Y_n-m_nY_0, \end{aligned}\]
and suppose that these substitutions change \(f_2\) and \(g_2\) respectively into
\[F(X_0, X_1, X_2, \ldots, X_n)\text{ and }G(Y_0, Y_1, Y_2, \ldots, Y_n)\]
the coefficient of \(X_0^2\) in \(F\) will still be \(A\) and the form \(G\) will still represent for \(Y_0=0\) the reduced form of order \(n\). Now if we put
\[\begin{aligned} \frac{1}{2}\frac{\partial f_2}{\partial x_0'}&=Ax_0'+bX_1+cX_2+\ldots+lX_n, \\ \frac{1}{2}\frac{\partial F}{\partial X_0}&=AX_0+BX_1+CX_2+\ldots+LX_n, \end{aligned}\]
we will have
\[\frac{\partial f_2}{\partial x_0'}=\frac{\partial F}{\partial X_0}\]
and consequently
\[B=b+m_1A,\quad C=c+m_2A,\quad \ldots,\quad L=l+m_nA.\]
Thus, since \(m_1\), \(m_2\), \(\ldots\), \(m_n\) may be any integers, we can choose them so that
\[B<\frac{1}{2}A,\quad C<\frac{1}{2}A,\quad \ldots,\quad L<\frac{1}{2}A\]
and we will have satisfied all the conditions.

I now point out \emph{that given}
\[\frac{\partial F}{\partial X_0}\text{ and }G(0, Y_1, Y_2, \ldots, Y_n)\]
\emph{together with the determinant \(D\) of \(F\), we will know the form \(G(Y_0,\penalty300  Y_1,\penalty300  \ldots,\penalty300  Y_n)\) and consequently \(F(X_0,\penalty300  X_1,\penalty300  \ldots,\penalty300  X_n)\).}

\NFolio{HM50}{114}Indeed, let
\[\begin{array}{rl} F=&X_0(AX_0+BX_1+CX_2+\ldots+LX_n) \\ &+X_1(BX_0+B'X_1+C'X_2+\ldots+L'X_n) \\ &+X_2(CX_0+C'X_1+C''X_2+\ldots+L''X_n) \\ &\hdotsfor{1}, \\ &+X_n(LX_0+L'X_1+L''X_2+\ldots+L^{(n)}X_n), \\ G=&Y_0[(A)Y_0+(B)Y_1+\ldots+(L)Y_n] \\ &+Y_1[(B)Y_0+(B')Y_1+\ldots+(L')Y_n] \\ &\hdotsfor{1}, \\ &+Y_n[(L)Y_0+(L')Y_1+\ldots+(L^{(n)})Y_n]; \end{array}\]
we will have
\[\begin{array}{l} A(A)+B(B)+C(C)+\ldots+L(L)=D, \\ A(B)+B(B')+C(C')+\ldots+L(L')=0, \\ A(C)+B(C')+C(C'')+\ldots+L(L'')=0, \\ \hdotsfor{1}, \\ A(L)+B(L')+C(L'')+\ldots+L(L^{(n)})=0. \end{array}\]
Now given \(\frac{\partial F}{\partial X_0}\) and \(G(0,\penalty300  Y_1,\penalty300  \ldots,\penalty300  Y_n)\), we will know
\[A,\quad B,\quad C,\quad \ldots,\quad L\]
and all the \(n^2\) coefficients \((B')\), \((C')\), \(\ldots\). From these, by the last \(n\) equations, we will deduce the values of the coefficients
\[(B),\quad (C),\quad \ldots,\quad (L)\]
and by the first, since \(D\) too is given, that of the coefficient \((A)\). Thus we will know all the coefficients of \(G(Y_0,\penalty300  Y_1,\penalty300  \ldots,\penalty300  Y_n)\) and consequently those of \(F(X_0,\penalty300  X_1,\penalty300  \ldots,\penalty300  X_n)\).

From what we have just seen it is easy to prove that \emph{among all forms of a given order with the same determinant, a finite number can be found to which all the others can be reduced}\Fn{Mr. Hermite here tacitly assumes that the forms have integral coefficients. E. P.}. First, it follows from the conditions above that the coefficients \(A\), \(B\), \(\ldots\), \(L\) can take only finitely many values. Next, since the determinant of the form \(G(0,\penalty300  Y_1,\penalty300  Y_2,\penalty300  \ldots,\penalty300  Y_n)\) is \(D^{n-1}A\), if we have proved that forms of order \(n\) with the same determinant can all be reduced to finitely many of them, we will have for each value of \(A\) only a limited number of forms \(G(0,\penalty300  Y_1,\penalty300  Y_2,\penalty300  \ldots,\penalty300  Y_n)\). \NFolio{HM50}{115}Now since the numbers \(A\), \(B\), \(\ldots\), \(L\) and the form \(G(0,\penalty300  Y_1,\penalty300  Y_2,\penalty300  \ldots,\penalty300  Y_n)\) determine the form of order \(n+1\), namely \(F(X_0,\penalty300  X_1,\penalty300  \ldots,\penalty300  X_n)\), there will be only finitely many of these forms too. Thus if we admit the proposition for forms of order \(n\), we will have proved it for forms of order \(n+1\). It is therefore true in general, since it holds for binary forms.

You see, sir, that I leave out altogether the important case where \(A=0\). But we need not consider this circumstance when our only aim is to pursue the connections I have tried to establish between definite quadratic forms and the expressions denoted above by \(\mathfrak{f}\). The preceding results then seem to me to open up a vast field of research, in which so far, however, I have scarcely done more than catch a glimpse of a long series of questions and problems that are hard to solve.

Let us first agree on the following notation
\[\mathfrak{f}=f(\omega_0)f(\omega_1)\ldots f(\omega_n)\]
taking
\[f(\omega)=x_0\varphi_0(\omega)+x_1\varphi_1(\omega)+\ldots+x_n\varphi_n(\omega)\]
where \(\varphi_i(\omega)\) denotes the function with integral coefficients
\[a_i+b_i\omega+c_i\omega^2+\ldots+l_i\omega^n\]
and the quantities \(\omega_0\), \(\omega_1\), \(\ldots\), \(\omega_n\) are always the roots of one and the same irreducible equation with integral coefficients, the coefficient of the highest power being unity. I next consider (when all the roots are real) the definite quadratic form of order \(n+1\)
\[\mathrm{f}=D_0f^2(\omega_0)+D_1f^2(\omega_1)+\ldots+D_nf^2(\omega_n)\]
where \(D_0\), \(D_1\), \(\ldots\), \(D_n\) are assumed to be strictly positive. Calling \(\Omega\) the product of the \(n(n+1)\) differences of the roots \(\omega\) taken two at a time, and \(\Delta\) the determinant of the system
\[\begin{array}{llll} a_0,&a_1,&\ldots,&a_n, \\ b_0,&b_1,&\ldots,&b_n, \\ \ldots&\ldots&\ldots&\ldots, \\ l_0,&l_1,&\ldots,&l_n, \end{array}\]
we will find for the determinant of \(\mathrm{f}\) the expression
\[D=D_0D_1\ldots D_n\Delta^2\Omega.\]

\NFolio{HM50}{116}With this understood, let us make the substitution
\[\begin{array}{l} x_0=\alpha X_0+\alpha' X_1+\ldots+\alpha^{(n)}X_n, \\ x_1=\beta X_0+\beta' X_1+\ldots+\beta^{(n)}X_n, \\ \hdotsfor{1}, \\ x_n=\lambda X_0+\lambda' X_1+\ldots+\lambda^{(n)}X_n, \end{array}\]
choosing the coefficients by the method just given so as to reduce the form adjoint to \(\mathrm{f}\). If for brevity we put
\[\begin{aligned} \Phi_i(\omega)&=\alpha^{(i)}\varphi_0(\omega)+\beta^{(i)}\varphi_1(\omega)+\ldots+\lambda^{(i)}\varphi_n(\omega), \\ \mathcal{F}(\omega)&=X_0\Phi_0(\omega)+X_1\Phi_1(\omega)+\ldots+X_n\Phi_n(\omega), \end{aligned}\]
the quadratic form \(\mathrm{f}\) on the one hand will become
\[F=D_0\mathcal{F}^2(\omega_0)+D_1\mathcal{F}^2(\omega_1)+\ldots+D_n\mathcal{F}^2(\omega_n)\]
and the form \(\mathfrak{f}\) on the other will become
\[\mathfrak{F}=\mathcal{F}(\omega_0)\mathcal{F}(\omega_1)\ldots\mathcal{F}(\omega_n).\]

Now here is the last result I have reached, and it seems to me to call for a good deal of further research.

\emph{The infinitely many substitutions corresponding to all possible sets of values of the quantities \(D_0\), \(D_1\), \(\ldots\), \(D_n\) will never lead to more than a fixed finite number of forms \(\mathfrak{F}\).}

From this we can also draw the whole theory of the reduction of the forms \(\mathfrak{f}\).

I have relied chiefly on the following proposition.

\emph{Given a quadratic form \(f\) of order \(n+1\) and determinant \(D\), reduced by the method above, let}
\[(a),\quad (a'),\quad (a''),\quad \ldots,\quad (a^{(n)})\]
\emph{be the coefficients of the squares in the adjoint form \(g\). We will have first}
\[(a^{(n)})<\left(\frac{4}{3}\right)^{\frac{1}{2}n}\sqrt[n+1]{D^n}\]
\NFolio{HM50}{117}\emph{and then, for all the values \(i=1,\penalty300  2,\penalty300  \ldots,\penalty300  n\),}
\[(a^{(n)})^i(a^{(n-i)})<\mu\sqrt[n+1]{D^{n(i+1)}}\]
\emph{where \(\mu\) is a numerical factor depending only on \(n\) and \(i\).}

I will take \emph{ternary} forms as an example of the method that gives this result.

Let
\[ax_0^2+2bx_0x_1+2cx_0x_2+\ldots\]
be the given reduced form and
\[(a)y_0^2+(a')y_1^2+(a'')y_2^2+2(b)y_0y_1+2(c)y_0y_2+2(c')y_1y_2\]
its adjoint \(g\). The general theory gives first the relations
\[a<\frac{4}{3}\sqrt[3]{D},\quad b<\frac{1}{2}a,\quad c<\frac{1}{2}a\]
next, for \(y_0=0\), \(g\) must become a reduced binary form. Writing this last form as
\[(a')y_1^2+2(c')y_1y_2+(a'')y_2^2\]
we know that its determinant is \(aD\). We therefore also have
\[(a'')<\sqrt{\frac{4}{3}aD},\quad (a')(a'')<\frac{4}{3}aD,\quad (c')<\frac{1}{2}(a'').\]
Now from the relations
\[\begin{array}{l} a(a)+b(b)+c(c)=D, \\ a(b)+b(a')+c(c')=0, \\ a(c)+b(c')+c(a'')=0, \end{array}\]
we deduce without difficulty
\[(c)<\frac{3}{4}(a''),\quad (b)(a'')<aD,\quad (c)(a'')<aD.\]
Thus, multiplying both sides of the first equation by \((a'')^2\) and dividing by \(a\), we get
\[(a)(a'')^2<\frac{4}{3}D^2+aD\sqrt{\frac{4}{3}aD}\]
and finally, replacing \(a\) by its upper bound,
\[(a)(a'')^2<\frac{28}{9}D^2.\]

\NFolio{HM50}{118}This property of reduced forms, which eluded me for a long time, has many other consequences that I am obliged to omit. I will only add that if we had taken \(g\) instead of \(f\) as our starting point and called the coefficients of the squares in the latter form \(a^{(i)}\), we would have arrived at the following relations for ternary forms
\[a''<\frac{4}{3}\sqrt[3]{D},\quad a'a''<\left(\frac{4}{3}\right)^2\sqrt[3]{D}^2,\quad aa''^2<\frac{28}{9}D\]
and in the general case we would find
\[a^{(n)}<\left(\frac{4}{3}\right)^{\frac{1}{2}n}\sqrt[n+1]{D},\quad a^{(n)^{i}}a^{(n-i)}<\mu\sqrt[n+1]{D^{i+1}}\]
from which we further deduce
\[a^{(n)^{n}}a^{(n-i)}<\nu D.\]

Let us now apply these results to the quadratic form
\[F=D_0\mathcal{F}^2(\omega_0)+D_1\mathcal{F}^2(\omega_1)+\ldots+D_n\mathcal{F}^2(\omega_n)\]
whose determinant is
\[D=D_0D_1\ldots D_n\Delta^2\Omega.\]
It is easy to see that we will have
\[a^{(i)}=D_0\Phi_i^2(\omega_0)+D_1\Phi_i^2(\omega_1)+\ldots+D_n\Phi_i^2(\omega_n)\]
so that first
\[D_0D_1\ldots D_n\Phi_n^2(\omega_0)\Phi_n^2(\omega_1)\ldots\Phi_n^2(\omega_n)<a^{(n)^{n+1}}\]
whence
\[\Phi_n(\omega_0)\Phi_n(\omega_1)\ldots\Phi_n(\omega_n)<\mu\Delta\Omega^{\frac{1}{2}}\]
which gives us once again a consequence found earlier. Secondly, let us leave out of \(a^{(n)}\) the term \(D_k\Phi_n^2(\omega_k)\). Clearly we will have
\[\begin{gathered} D_0D_1\ldots D_{k-1}D_{k+1}\ldots D_n \\ \Phi_n^2(\omega_0)\Phi_n^2(\omega_1)\ldots\Phi_n^2(\omega_{k-1})\Phi_n^2(\omega_{k+1})\ldots\Phi_n^2(\omega_n)<(a^{(n)})^n; \end{gathered}\]
thus combining this inequality with the following one
\[D_k\Phi_i^2(\omega_k)<a^{(i)}\]
\NFolio{HM50}{119}and putting for brevity
\[\Psi_i(\omega_k)=\Phi_i(\omega_k)\Phi_n(\omega_0)\Phi_n(\omega_1)\ldots\Phi_n(\omega_{k-1})\Phi_n(\omega_{k+1})\ldots\Phi_n(\omega_n)\]
we get
\[D_0D_1\ldots D_n\Psi_i^2(\omega_k)<(a^{(n)})^n(a^{(i)})<\nu D\]
whence
\[\Psi_i(\omega_k)<\nu\Delta\Omega^{\frac{1}{2}}.\]

Now, as is easy to see, \(\Psi_i(\omega)\) is a polynomial in \(\omega\). Since the values of this polynomial at the various roots \(\omega_0\), \(\omega_1\), \(\ldots\), \(\omega_n\) are all finite and even proportional to \(\Delta\Omega^{\frac{1}{2}}\), the same will be true of all its coefficients, which are integers. The result I wished to reach follows at once.

Indeed we can write \(\mathcal{F}(\omega_k)\) in the form
\[\mathcal{F}(\omega_k)=\Phi_n(\omega_k)\left[X_n+X_{n-1}\frac{\Phi_{n-1}(\omega_k)}{\Phi_n(\omega_k)}+\ldots+X_i\frac{\Phi_i(\omega_k)}{\Phi_n(\omega_k)}+\ldots\right]\]
or again
\[\mathcal{F}(\omega_k)=\Phi_n(\omega_k)\left[X_n+X_{n-1}\frac{\Psi_{n-1}(\omega_k)}{\Psi_n(\omega_k)}+\ldots+X_i\frac{\Psi_i(\omega_k)}{\Psi_n(\omega_k)}+\ldots\right].\]
Thus by the preceding substitutions we can reduce the infinitely many forms \(\mathfrak{f}\) that correspond to the same value of the determinant \(\Delta\) to a fixed finite number of these forms, for there are only finitely many combinations of all the possible integral values of the coefficients of the polynomials \(\Psi_i(\omega)\). Finally, these forms, which we can call \emph{reduced}, will themselves recur infinitely often if we use in turn the various substitutions corresponding to all imaginable sets of values of the positive quantities \(D_0\), \(D_1\), \(\ldots\), \(D_n\).

In the special case of the forms \(\mathfrak{f}\) which I first considered in order to prove your theorem on prime numbers of the form \(5m+1\), we can easily prove that the polynomials \(\Psi_i(\omega)\) all contain the number \(N\) as a factor. Thus the bounds for the coefficients of the reduced forms will depend on \(\Omega\) alone. Here we catch a glimpse of a way of finding, for example, all that concerns the representation of prime numbers of the form \(11m+1\) \NFolio{HM50}{120}by complex factors formed from the eleventh roots of unity, by working no longer on each given number but on the roots of the equation \(x^{11}=1\) in general.

But I must hurry, sir, to finish this long letter, in which there is no more room for the theory of elliptic functions. So far I have been unable to investigate all the transformations of the function \(\Theta\) to my satisfaction, or to recover that very remarkable result on the reduction of the modulus \(q\) to the bound \(e^{-\pi\sqrt{\frac{3}{4}}}\) of which you spoke in your letter. May I venture to ask you for a little more light on this point? Mr. Borchardt has been kind enough to give me a start toward deducing the properties of the functions \(\Theta\) from the multiplication of the four series \(\Sigma e^{-(ax+ib)^2}\), but I do not know whether I will be able to go very far. Allow me, sir, to ask you to remember me to him. I have heard Mr. Sturm speak in the highest terms of his memoir published by Mr. Liouville.

If you see fit, be so kind as to publish a few of the preceding results in the \emph{Journal de Mr. Crelle}. I will then try to develop them more fully.

\emph{P.S.} I have just noticed that the algorithm I gave for finding the integers \(\alpha\), \(\beta\), \(\ldots\), \(\lambda\) such that
\[f(\alpha, \beta, \ldots, \lambda)<\left(\frac{4}{3}\right)^{\frac{1}{2}n}\sqrt[n+1]{D}\]
can be stated much more precisely.

First, for \emph{binary} forms of determinant \(-D\), ``one cannot object that the operations might go on forever, for there would then appear infinitely many quantities \(a\), \(a'\), \(a''\), \(\ldots\) connected by the relations \(a>a'>a'', \ldots\) and therefore distinct. But each of them corresponds to two integers \(\alpha^{(m)}\), \(\beta^{(m)}\) which give, for instance,
\[a^{(m)}=a\alpha^{(m)^{2}}+2b\alpha^{(m)}\beta^{(m)}+a'\beta^{(m)^{2}}.\]
These numbers are necessarily bounded. Thus the same combination \(\alpha\), \(\beta\) would have to occur infinitely often in the course of the calculation, which would mean that infinitely many terms of the sequence \(a\), \(a'\), \(a''\), \(\ldots\) were equal, contrary to hypothesis.''

For \emph{ternary} forms, ``if for brevity we denote
\[f[\alpha^{(m)}, \beta^{(m)}, \gamma^{(m)}]\text{ by }f^{(m)}\]
\NFolio{HM50}{121}we see that if we go on with the calculation proposed above, we get a sequence of quantities \(f\), \(f'\), \(f''\), \(\ldots\) connected by the relations
\[f'<\sqrt[4]{\left(\frac{4}{3}\right)^3Df},\quad f''<\sqrt[4]{\left(\frac{4}{3}\right)^3Df'},\quad \ldots.\]
Now we will reach the stated bound as soon as a value \(f^{(m+1)}\) occurs equal to or greater than the preceding value \(f^{(m)}\). Indeed, from
\[f^{(m+1)}\geqq f^{(m)}\text{ and }f^{(m+1)}<\sqrt[4]{\left(\frac{4}{3}\right)^3Df^{(m)}}\]
we readily deduce
\[f^{(m)}<\frac{4}{3}\sqrt[3]{D}.\]
Besides, for a definite form we cannot admit that the operations might go on indefinitely, for since the numbers \(\alpha^{(m)}\), \(\beta^{(m)}\), \(\gamma^{(m)}\) are necessarily bounded, we would see the same combination of these integers recur infinitely often, bringing back the same terms in the sequence \(f\), \(f'\), \(f''\), contrary to hypothesis. If the form \(f\) is indefinite but has integral coefficients (the only case I will need later), the same conclusion holds, since a decreasing sequence of integers cannot go on forever.''

For \emph{quaternary} forms, ``Here again the same considerations arise as for ternary forms. As soon as the calculation leads to a term \(f^{(m+1)}\) equal to or greater than the preceding one, we will reach the stated bound, for from
\[f^{(m+1)}\geqq f^{(m)}\text{ and }f^{(m+1)}<\sqrt[9]{\left(\frac{4}{3}\right)^{12}D^2f^{(m)}}\]
we deduce
\[f^{(m)}<\left(\frac{4}{3}\right)^{\frac{3}{2}}\sqrt[4]{D}.\]
Besides, the operations will always come to an end, whatever the coefficients may be, if we work with a definite form, and the same will hold for a form even if indefinite, provided its coefficients are integers.''

\NFolio{HM50}{122}\Head{\HeadMark{2-h128}{Second Letter}Second Letter.}
Allow me to come to you once more with what I have happened upon in the theory of quadratic forms since I had the honor of writing to you. In my letter I gave you a very hasty sketch of the proof of a general property of forms with the same determinant, namely that they fall into a finite number of classes. I have since been led to a simpler method of reduction, and above all one more closely akin to Lagrange's algorithm for binary forms. Be so good, Sir, as to forgive me if I sometimes write to you in this way about things before I have thought them through as fully as I ought. Faced with a theory of such immense scope, I yield to the pleasure of sharing with you a few results that lie on the threshold of difficult questions, perhaps beyond my powers. And so, by way of applying my new method of reduction, I have confined myself to calculating the reduced definite forms of determinant 1 in 3, 4, 5, 6 and 7 variables, and I have found, as in the case of binary forms, a single class, represented by a sum of 3, 4, 5, 6 and 7 squares. The main idea of this method is to introduce certain forms closely connected, as I have come to see, with Mr. Gauss's adjoint forms, but which it seems to me indispensable to consider explicitly. Writing
\[f(x_0, x_1, x_2, \ldots, x_n)=\sum_{0}^{n}{}_{j}\sum_{0}^{n}{}_{i}a_{i,j}x_ix_j\]
subject to the condition
\[a_{i,j}=a_{j,i}\]
for any form of order \(n+1\) (that is, in \(n+1\) indeterminates), I define them as follows:
\[g(y_1, y_2, y_3, \ldots, y_n)=\sum_{1}^{n}{}_{j}\sum_{1}^{n}{}_{i}b_{i,j}y_iy_j\]
where I take
\[b_{i,j}=a_{0,0}a_{i,j}-a_{0,i}a_{0,j}\]
\NFolio{HM50}{123}and here is the theorem to which they give rise:

\emph{If the substitution}
\[\EqKey{en-eq-130-1}\left\{\begin{array}{rl} x_0=&X_0+M_1X_1+M_2X_2+\ldots+M_nX_n, \\ x_1=&\phantom{X_0+{}}m_1X_1+m_2X_2+\ldots+m_nX_n, \\ x_2=&\phantom{X_0+{}}n_1X_1+n_2X_2+\ldots+n_nX_n, \\ \hdotsfor{2}, \\ x_n=&\phantom{X_0+{}}t_1X_1+t_2X_2+\ldots+t_nX_n \end{array}\right. \tag{1}\]
\emph{changes \(f(x_0,\penalty300  x_1,\penalty300  \ldots,\penalty300  x_n)\) into \(F(X_0,\penalty300  X_1,\penalty300  \ldots,\penalty300  X_n)\), and we call \(G(Y_1,\penalty300  Y_2,\penalty300  \ldots,\penalty300  Y_n)\) the form of order \(n\) deduced from \(F\) as \(g\) is from \(f\), we will have}
\[g(y_1, y_2, \ldots, y_n)=G(Y_1, Y_2, \ldots, Y_n)\]
\emph{on putting}
\[\EqKey{en-eq-130-2}\left\{\begin{array}{rl} y_1=&m_1Y_1+m_2Y_2+\ldots+m_nY_n, \\ y_2=&n_1Y_1+n_2Y_2+\ldots+n_nY_n, \\ \hdotsfor{2}, \\ y_n=&t_1Y_1+t_2Y_2+\ldots+t_nY_n. \end{array}\right. \tag{2}\]

For brevity I will call \(g\) the \emph{derived form} of \(f\), and \Go{en-eq-130-2}{(2)} the derived substitution corresponding to \Go{en-eq-130-1}{(1)}. We readily find that \(g\) is positive definite if \(f\) itself is positive definite, that the determinant of \(g\) is
\[D_0=a_{0,0}^{n-1}D\]
where \(D\) is the determinant of \(f\), and finally that the equivalence of \(f\) and \(F\) implies that of \(g\) and \(G\), the only condition for this being that the determinant of the system of equations \Go{en-eq-130-2}{(2)} have absolute value one.

An important consequence follows. Suppose we choose the derived substitution so that \(G\) becomes a reduced form of its order. The coefficients \(M_1\), \(M_2\), \(\ldots\), \(M_n\) will still be arbitrary. Now I say that if we put
\[F(X_0, X_1, X_2, \ldots, X_n)=\sum_{0}^{n}{}_{i}\sum_{0}^{n}{}_{j}A_{i,j}X_iX_j\]
we can choose them so as to satisfy the condition
\[A_{0,i}<\frac{1}{2}A_{0,0}\]
for \(i=1,\penalty300  2,\penalty300  \ldots,\penalty300  n\). Indeed, this follows from the value
\[A_{0,i}=M_ia_{0,0}+m_ia_{0,1}+n_ia_{0,2}+\ldots+t_ia_{0,n}\]
\NFolio{HM50}{124}which we can easily find, and besides we have \(a_{0,0}=A_{0,0}\). It is essential to observe that in all this we could just as well have used, in place of \(a_{0,0}\), which is preserved in passing from \(f\) to \(F\), any one of the coefficients \(a_{\mu,\mu}\) of the squares of the variables. To be clear, then, let \(g_\mu\) be the derived form constructed with this coefficient. We can state the following proposition:

\emph{Every form}
\[f=\Sigma\Sigma a_{i,j}x_ix_j\]
\emph{can be transformed into an equivalent form}
\[f'=\Sigma\Sigma a_{i,j}'x_ix_j\]
\emph{such that, supposing for example that}
\[a_{\mu,\mu}'=a_{\mu,\mu}\]
\emph{the derived form \(g_\mu'\) is a reduced form of its order, and the condition}
\[a_{\mu,i}'<\frac{1}{2}a_{\mu,\mu}'\]
\emph{holds for all values of \(i\) other than \(i=\mu\).}

This is the basis of the algorithm for reducing definite forms, whatever the nature of their coefficients, integral or irrational. But first let me say what we aim to do. Suppose that above we chose for \(a_{\mu,\mu}\) the smallest of the coefficients \(a_{i,i}\). Two cases may arise. Either \(a_{\mu,\mu}'=a_{\mu,\mu}\) will still be the smallest of the quantities \(a_{i,i}'\) in the transformed form \(f'\), or some other coefficient \(a_{\mu',\mu'}'<a_{\mu,\mu}'\) will present itself. Now in the first case, since all the other conditions are met, \(f'\) will be what I call \emph{a reduced form}. But if the second case arises, we will continue the operations starting from \(f'\) just as we did a moment ago starting from \(f\), and in general we will have a sequence of transformed forms derived successively one from another
\[f,\quad f',\quad f'',\quad \ldots,\quad f^{(k)}\]
all equivalent and such that, if
\[a_{\mu,\mu},\quad a_{\mu',\mu'}',\quad a_{\mu'',\mu''}'',\quad \ldots,\quad a_{\mu^{(k)},\mu^{(k)}}^{(k)}\]
denote the smallest of the coefficients
\[a_{i,i},\quad a_{i,i}',\quad a_{i,i}'',\quad \ldots,\quad a_{i,i}^{(k)}\]
in each case, \NFolio{HM50}{125}we have
\[\begin{gathered} a_{\mu,\mu}>a_{\mu',\mu'}'>a_{\mu'',\mu''}''\ldots>a_{\mu^{(k)},\mu^{(k)}}^{(k)}, \\ a_{\mu,i}'<\frac{1}{2}a_{\mu,\mu}',\quad a_{\mu',i}''<\frac{1}{2}a_{\mu',\mu'}'',\quad \ldots,\quad a_{\mu^{(k-1)},i}^{(k)}<\frac{1}{2}a_{\mu^{(k-1)},\mu^{(k-1)}}^{(k)}, \end{gathered}\]
and, further, the various derived forms
\[g_\mu,\quad g_{\mu'}',\quad g_{\mu''}'',\quad \ldots,\quad g_{\mu^{(k)}}^{(k)}\]
are reduced forms of their respective orders.

Now I say that such a series of operations cannot go on forever and that we must arrive at a transformed form
\[\mathfrak{F}=\Sigma\Sigma\mathfrak{A}_{i,j}x_ix_j\]
which we must count as a reduced form. Indeed, if we start with a \emph{definite} form \(f\), the quantities \(a_{\mu,\mu}\), \(a_{\mu',\mu'}'\) will be values of \(f\) for integral values of the indeterminates, and we can form only a limited number of such values that stay below a certain maximum. We cannot admit, then, that there are infinitely many quantities of this kind, continually decreasing and consequently unequal.

I will now show that none of the coefficients \(\mathfrak{A}_{i,j}\) of a reduced definite form \(\mathfrak{F}\) can exceed certain bounds that depend on the determinant and the number of indeterminates. For this we must first establish the following condition:
\[\mathfrak{A}_{0,0}\mathfrak{A}_{1,1}\mathfrak{A}_{2,2}\ldots\mathfrak{A}_{n,n}<\left(\frac{4}{3}\right)^{\frac{1}{2}n(n+1)}D\]
which extends a relation found in the theory of binary forms.

Suppose we grant it for reduced forms of order \(n\), and let \(\mathfrak{A}_{0,0}\), for example, denote the smallest of the coefficients \(\mathfrak{A}_{i,i}\). Since the derived form
\[\mathfrak{G}=\sum_{1}^{n}{}_{j}\sum_{1}^{n}{}_{i}\mathfrak{B}_{i,j}x_ix_j\]
is a reduced form of that order and its determinant has the value
\[D_0=\mathfrak{A}_{0,0}^{n-1}D\]
\NFolio{HM50}{126}we must have
\[\EqKey{en-eq-137-3}\mathfrak{B}_{1,1}\mathfrak{B}_{2,2}\mathfrak{B}_{3,3}\ldots\mathfrak{B}_{n,n}<\left(\frac{4}{3}\right)^{\frac{1}{2}n(n-1)}\mathfrak{A}_{0,0}^{n-1}D. \tag{3}\]
Now the general expression
\[\EqKey{en-eq-137-4}\mathfrak{B}_{i,j}=\mathfrak{A}_{0,0}\mathfrak{A}_{i,j}-\mathfrak{A}_{0,i}\mathfrak{A}_{0,j} \tag{4}\]
gives, when the two indices are equal,
\[\mathfrak{B}_{i,i}=\mathfrak{A}_{0,0}\mathfrak{A}_{i,i}-\mathfrak{A}_{0,i}^2\]
so that we may look upon the positive quantities \(\mathfrak{B}_{i,i}\) as the determinants, with their signs reversed, of as many binary forms \((\mathfrak{A}_{0,0},\penalty300  \mathfrak{A}_{0,i},\penalty300  \mathfrak{A}_{i,i})\), all reduced, since we have simultaneously
\[\mathfrak{A}_{0,0}<\mathfrak{A}_{i,i}\text{ and }\mathfrak{A}_{0,i}<\frac{1}{2}\mathfrak{A}_{0,0}\]
so we can write
\[\mathfrak{A}_{0,0}\mathfrak{A}_{i,i}<\frac{4}{3}\mathfrak{B}_{i,i}\]
and since the inequality holds for all values of \(i\), we conclude that
\[\mathfrak{A}_{0,0}^n\mathfrak{A}_{1,1}\mathfrak{A}_{2,2}\ldots\mathfrak{A}_{n,n}<\left(\frac{4}{3}\right)^n\mathfrak{B}_{1,1}\mathfrak{B}_{2,2}\ldots\mathfrak{B}_{n,n}\]
and finally, by relation \Go{en-eq-137-3}{(3)},
\[\mathfrak{A}_{0,0}\mathfrak{A}_{1,1}\mathfrak{A}_{2,2}\ldots\mathfrak{A}_{n,n}<\left(\frac{4}{3}\right)^{\frac{1}{2}n(n+1)}D.\]
This proves the condition in full generality, since it holds for binary forms.

We see at once that the quantities \(\mathfrak{A}_{i,i}\), \(\mathfrak{A}_{0,i}\) are necessarily bounded, and so too is the determinant \(D_0\) of the derived form, whose value is \(\mathfrak{A}_{0,0}^{n-1}D\). Now suppose that reduced forms of order \(n\) have all their coefficients bounded. I say that the same will hold for forms of order \(n+1\). Indeed, all the quantities \(\mathfrak{B}_{i,j}\) must be finite. Hence by relation \Go{en-eq-137-4}{(4)}, which gives
\[\mathfrak{A}_{i,j}=\frac{\mathfrak{B}_{i,j}+\mathfrak{A}_{0,i}\mathfrak{A}_{0,j}}{\mathfrak{A}_{0,0}}\]
the same will hold in general for \(\mathfrak{A}_{i,j}\). The proposition I wished to reach now follows at once, since it \NFolio{HM50}{127}holds for binary forms, and in the case of \emph{integral} coefficients it gives this theorem\Fn{The proof essentially assumes that \(\mathfrak{A}_{0,0}\) cannot vanish, that is, that the form cannot represent zero. Mr. Hermite had in fact pointed out this exceptional case in connection with a similar method of reduction in the preceding letter. E. P.}:

\emph{There are only finitely many reduced forms, definite or indefinite, of a given determinant.}

Now for an observation essential to applying the preceding principles to the calculation of these forms.

As before, let \(D\) be the given determinant, and
\[\mathcal{F}=\Sigma\Sigma\mathfrak{A}_{i,j}x_ix_j\]
any reduced definite form of that determinant. The relation
\[\mathfrak{A}_{0,0}\mathfrak{A}_{1,1}\mathfrak{A}_{2,2}\ldots\mathfrak{A}_{n,n}<\left(\frac{4}{3}\right)^{\frac{1}{2}n(n+1)}D\]
gives us first the bound
\[\mathfrak{A}_{0,0}<\left(\frac{4}{3}\right)^{\frac{1}{2}n}\sqrt[n+1]{D}\]
for the smallest of the coefficients \(\mathfrak{A}_{i,i}\).

Again, let
\[\mathfrak{G}=\Sigma\Sigma\mathfrak{B}_{i,j}x_ix_j\]
be the reduced derived form constructed from \(\mathfrak{A}_{0,0}\), its determinant being
\[D_0=\mathfrak{A}_{0,0}^{n-1}D.\]
If we denote the smallest of the coefficients \(\mathfrak{B}_{i,i}\) by \(\mathfrak{B}_{\mu,\mu}\), we will likewise have
\[\mathfrak{B}_{\mu,\mu}<\left(\frac{4}{3}\right)^{\frac{1}{2}(n-1)}\sqrt[n]{D_0}.\]
But as I observed above, we may look upon \(\mathfrak{B}_{\mu,\mu}\) as the determinant, with its sign reversed, of the reduced binary form \((\mathfrak{A}_{0,0},\penalty300  \mathfrak{A}_{0,\mu},\penalty300  \mathfrak{A}_{\mu,\mu})\). Thus we will have:

\NFolio{HM50}{128}1° If \(\mathfrak{A}_{0,0}\) is even,
\[\mathfrak{B}_{\mu,\mu}\geqq\mathfrak{A}_{0,0}^2-\left(\frac{1}{2}\mathfrak{A}_{0,0}\right)^2\text{ or }\geqq\frac{3}{4}\mathfrak{A}_{0,0}^2\]

2° If \(\mathfrak{A}_{0,0}\) is odd,
\[\mathfrak{B}_{\mu,\mu}\geqq\mathfrak{A}_{0,0}^2-\left[\frac{1}{2}(\mathfrak{A}_{0,0}-1)\right]^2.\]
Now in general let \(\mathfrak{F}\), \(\mathfrak{G}\), \(\mathfrak{N}\), \(\mathfrak{R}\), \(\ldots\) be the sequence of forms of orders \(n+1\), \(n\), \(n-1\), \(n-2\), \(\ldots\), found by taking for \(\mathfrak{G}\) the reduced derived form of \(\mathfrak{F}\), for \(\mathfrak{N}\) the reduced derived form of \(\mathfrak{G}\), for \(\mathfrak{R}\) the reduced derived form of \(\mathfrak{N}\), \(\ldots\). Let us denote the smallest coefficients of the squares of the variables in these forms by \(\mathfrak{A}\), \(\mathfrak{B}\), \(\mathfrak{C}\), \(\mathfrak{D}\), \(\ldots\) in turn, and their various determinants by \(D\), \(D_0\), \(D_{01}\), \(D_{02}\), \(\ldots\). First we will have
\[D_0=\mathfrak{A}^{n-1}D,\quad D_{01}=\mathfrak{B}^{n-2}D_0,\quad D_{02}=\mathfrak{C}^{n-3}D_{01},\quad \ldots\]
then we will find the series of upper bounds
\[\mathfrak{A}<\left(\frac{4}{3}\right)^{\frac{1}{2}n}\sqrt[n+1]{D},\quad \mathfrak{B}<\left(\frac{4}{3}\right)^{\frac{1}{2}(n-1)}\sqrt[n]{D_0},\quad \mathfrak{C}<\left(\frac{4}{3}\right)^{\frac{1}{2}(n-2)}\sqrt[n-1]{D_{01}},\quad \ldots\]
and, according to which of the two cases arises, one or the other of the following lower bounds:
\[\mathfrak{B}\geqq\frac{3}{4}\mathfrak{A}^2,\quad \mathfrak{C}\geqq\frac{3}{4}\mathfrak{B}^2,\quad \mathfrak{D}\geqq\frac{3}{4}\mathfrak{C}^2,\quad \ldots\]
or
\[\mathfrak{B}\geqq\mathfrak{A}^2-\left[\frac{1}{2}(\mathfrak{A}-1)\right]^2,\quad \mathfrak{C}\geqq\mathfrak{B}^2-\left[\frac{1}{2}(\mathfrak{B}-1)\right]^2,\quad \mathfrak{D}\geqq\mathfrak{C}^2-\left[\frac{1}{2}(\mathfrak{C}-1)\right]^2,\quad \ldots.\]

The example of forms of determinant 1, which I will now take up, will show the use of these formulas. In this case we have in general
\[\mathfrak{A}<\left(\frac{4}{3}\right)^{\frac{1}{2}n}\]
so from binary forms up to and including quinary forms we have \(\mathfrak{A}<2\), hence \(\mathfrak{A}=1\), and for forms in six to eight indeterminates inclusive, \(\mathfrak{A}<3\), hence \(\mathfrak{A}=1\) or \(\mathfrak{A}=2\). Now we will see that we must reject this second value up to and including \(n=7\).

Let us consider first the forms in \emph{six} indeterminates. We find:

1° For \(\mathfrak{A}\), the upper bound
\[\left(\frac{4}{3}\right)^{\frac{5}{2}}=2,05\ldots,\quad\text{ hence }\mathfrak{A}=2\]

\NFolio{HM50}{129}2° For \(\mathfrak{B}\), the upper bound
\[\left(\frac{4}{3}\right)^2\sqrt[5]{2^4}=3,09\ldots,\quad\text{ hence }\mathfrak{B}=3\]

3° For \(\mathfrak{C}\), the upper bound
\[\left(\frac{4}{3}\right)^{\frac{3}{2}}\sqrt[4]{2^43^3}=7,01\ldots,\quad\text{ hence }\mathfrak{C}=7.\]

We need go no further, since the value of \(\mathfrak{C}\) contradicts the bound
\[\mathfrak{C}\geqq\mathfrak{B}^2-\left[\frac{1}{2}(\mathfrak{B}-1)\right]^2\]
so in this case already we must exclude the value \(\mathfrak{A}=2\).

Let us pass to forms in \emph{seven} indeterminates. We will have:

1° For \(\mathfrak{A}\), the upper bound
\[\left(\frac{4}{3}\right)^3=2,37\ldots,\quad\text{ hence }\mathfrak{A}=2\]

2° For \(\mathfrak{B}\), the upper bound
\[\left(\frac{4}{3}\right)^{\frac{5}{2}}\sqrt[6]{2^5}=3,65\ldots,\quad\text{ hence }\mathfrak{B}=3\]

3° For \(\mathfrak{C}\), the upper bound
\[\left(\frac{4}{3}\right)^2\sqrt[5]{2^53^4}=7,50\ldots,\quad\text{ hence }\mathfrak{C}=7\FnM{en3}\]\FnT{en3}{On repeating the calculation indicated, Mr. Stouff finds 8.56 in place of 7.50 and hence \(\mathfrak{C}=8\), which does not contradict the lower bound, which is also equal to 8. The theorem stated by Mr. Hermite would thus remain in doubt for forms in \emph{seven} indeterminates. It is correct, however, as Mr. Stouff verified by using a result of Messrs. Korkin and Zolotarev. E. P.}for the same reason as before, we must again reject \(\mathfrak{A}=2\).

Thus, as in the preceding cases, there is only the one value \(\mathfrak{A}=1\)\Fn{Mr. Hermite reached the same result again for forms in \emph{eight} indeterminates, but there was a gap in his argument, and the result is incorrect. We have therefore omitted this part of the text and, in the lines that follow, replaced 8 by 7. E. P.}, and here now are the consequences:

First, for all definite forms of determinant \NFolio{HM50}{130}1 in at most 7 indeterminates, the reduced derived form again has determinant one. Let
\[\mathfrak{F}=\Sigma\Sigma\mathfrak{A}_{i,j}x_ix_j\text{ and }\mathfrak{G}=\Sigma\Sigma\mathfrak{B}_{i,j}x_ix_j\]
be a form and its derived form, both reduced and both of determinant one. Suppose that for the forms \(\mathfrak{G}\), whose order is one less, we have
\[\mathfrak{B}_{i,i}=1\text{ and }\mathfrak{B}_{i,j}=0\]
when \(i\) differs from \(j\). The two conditions
\[\mathfrak{A}_{0,0}=1,\quad \mathfrak{A}_{0,i}<\frac{1}{2}\mathfrak{A}_{0,0}\]
will first give
\[\mathfrak{A}_{0,i}=0\]
and equation
\[\mathfrak{B}_{i,j}=\mathfrak{A}_{0,0}\mathfrak{A}_{i,j}-\mathfrak{A}_{0,i}\mathfrak{A}_{0,j}\]
will lead in turn, for \(i=j\) and for \(i\) different from \(j\), to the two values
\[\mathfrak{A}_{i,i}=1,\quad \mathfrak{A}_{i,j}=0.\]

Now since the reduced definite binary forms of determinant 1 give only the one class \(x^2+y^2\), we conclude that for ternary forms, quaternary forms, and so on up to forms in seven indeterminates, there will likewise be only one class in each case, represented in turn by a sum of 3, 4, \(\ldots\), 7 squares.

I will make no attempt, Sir, to go into any more particular applications of my method of reduction with you. For a given determinant, incidentally, the reduced forms we reach in this way no longer have this distinctive property of binary forms, that they can be equivalent only when they are identical apart from the signs of certain coefficients. We can prove, however, that the bound on the number of equivalent reduced forms depends only on the number of indeterminates and in no way on the particular value of the determinant. But allow me, Sir, to return for a moment to the remarkable circumstances \NFolio{HM50}{131}that arise in reducing forms whose coefficients depend on roots of algebraic equations with integral coefficients. Perhaps we will succeed in drawing from them a complete system of distinguishing marks for each species of quantity of this kind, like those, for example, that the theory of continued fractions gives us for the roots of equations of the second degree. At any rate, we can hardly draw on too many sources if we are to throw some light on this infinite variety of algebraic irrationals, of which our signs for extracting roots can represent only the very smallest part. Here, as in the theory of transcendental functions, it has been easy to find, for a long succession of ever more complex notions of analysis, a common origin, a single complete definition that calls for only the first elements of calculation. But what an immense task for the theory of numbers and the integral calculus to penetrate the nature of such a multitude of entities of reason, to sort them into groups irreducible to one another, to give every one of them an existence of its own by definitions at once characteristic and elementary!

The simplest example to which my method of reduction applies is that of the cube roots of integers. If, then, we denote the real value of \(\sqrt[3]{A}\) by \(\alpha\) and its two imaginary values by \(\beta\) and \(\gamma\), the point of view I have taken will lead us to reduce, for all values of the quantity \(\Delta\) as it increases from zero to infinity, the ternary form
\[f=(x+\alpha y+\alpha^2z)^2+\Delta(x+\beta y+\beta^2z)(x+\gamma y+\gamma^2z)\]
whose determinant is \(D=\frac{27}{4}\Delta^2A^2\). For any given value of \(\Delta\), which I will denote by \(\Delta_0\), take the corresponding substitution
\[\begin{aligned} x&=mX+nY+pZ, \\ y&=m'X+n'Y+p'Z, \\ z&=m''X+n''Y+p''Z, \end{aligned}\]
and if we put for short
\[\begin{array}{lll} M(\alpha)=m+\alpha m'+\alpha^2m'',&N(\alpha)=n+\alpha n'+\alpha^2n'',&P(\alpha)=p+\alpha p'+\alpha^2p'', \\ M(\beta)=m+\beta m'+\beta^2m'',&N(\beta)=n+\beta n'+\beta^2n'',&P(\beta)=p+\beta p'+\beta^2p'', \\ M(\gamma)=m+\gamma m'+\gamma^2m'',&N(\gamma)=n+\gamma n'+\gamma^2n''&P(\gamma)=p+\gamma p'+\gamma^2p'', \end{array}\]
\NFolio{HM50}{132}\(f\) will become
\[\begin{aligned} F&=[XM(\alpha)+YN(\alpha)+ZP(\alpha)]^2 \\ &\quad+\Delta[XM(\beta)+YN(\beta)+ZP(\beta)][XM(\gamma)+YN(\gamma)+ZP(\gamma)]. \end{aligned}\]
If we put further
\[\EqKey{en-eq-159-1}\left\{\begin{aligned} \mathfrak{M}&=M^2(\alpha)+\Delta M(\beta)M(\gamma), \\ \mathfrak{N}&=N^2(\alpha)+\Delta N(\beta)N(\gamma), \\ \mathfrak{P}&=P^2(\alpha)+\Delta P(\beta)P(\gamma); \end{aligned}\right. \tag{1}\]
we will have, by the principal property of reduced definite forms,
\[\mathfrak{M}\mathfrak{N}\mathfrak{P}<\left(\frac{4}{3}\right)^3D\text{ or }<(4A\Delta)^2\]
from which, on the assumption that \(\mathfrak{M}<\mathfrak{N}<\mathfrak{P}\),
\[\EqKey{en-eq-159-2}\mathfrak{M}<(4A\Delta)^{\frac{2}{3}},\quad \mathfrak{M}^2\mathfrak{N}<(4A\Delta)^2,\quad \mathfrak{M}^2\mathfrak{P}<(4A\Delta)^2. \tag{2}\]
Now several essential properties follow from this, and I will begin by establishing them.

First, the integer
\[\Omega=M(\alpha)M(\beta)M(\gamma)\]
satisfies the condition
\[\Omega<\left(\frac{4}{3}\right)^{\frac{3}{2}}A\]
for by the first of equations \Go{en-eq-159-1}{(1)} the product of the two factors \(M(\alpha)\) and \(\Delta M(\beta)M(\gamma)\) cannot exceed its maximum
\[\frac{2}{3}\mathfrak{M}\sqrt{\left(\frac{1}{3}\mathfrak{M}\right)}\]
which gives the bound I stated.

Secondly, the two polynomials with integral coefficients
\[\Phi(\alpha)=N(\alpha)M(\beta)M(\gamma),\quad \Psi(\alpha)=P(\alpha)M(\beta)M(\gamma)\]
which are of the respective forms
\[\Phi(\alpha)=\varphi+\alpha\varphi'+\alpha^2\varphi'',\quad \Psi(\alpha)=\psi+\alpha\psi'+\alpha^2\psi''\]
likewise have bounded coefficients. Indeed, by relations \Go{en-eq-159-1}{(1)} we have
\[N(\alpha)<\sqrt{\mathfrak{N}},\quad \Delta M(\beta)M(\gamma)<\mathfrak{M}\]
\NFolio{HM50}{133}hence
\[\Delta\Phi(\alpha)<\mathfrak{M}\sqrt{\mathfrak{N}}\]
and by the second of equations \Go{en-eq-159-2}{(2)},
\[\Phi(\alpha)<4A\]
and likewise
\[\Psi(\alpha)<4A.\]
Next, since \(\beta\) and \(\gamma\) are conjugate imaginaries, put
\[\Phi(\beta)=\rho e^{\theta\sqrt{-1}},\quad \Phi(\gamma)=\rho e^{-\theta\sqrt{-1}}\]
which gives
\[\rho^2=\Phi(\beta)\Phi(\gamma)=N(\beta)N(\gamma)M^2(\alpha)M(\beta)M(\gamma).\]
The second of equations \Go{en-eq-159-1}{(1)} gives us first
\[\Delta N(\beta)N(\gamma)<\mathfrak{N}\]
from the first we then draw
\[M^2(\alpha)\Delta M(\beta)M(\gamma)<\frac{1}{4}\mathfrak{M}^2\]
and so arrive at the bound
\[\rho<2A.\]
Thus, if we denote by \(\varepsilon\) and \(\eta\) two quantities between \(+1\) and \(-1\), we can write
\[\begin{aligned} \Phi(\alpha)&=\varphi+\alpha\varphi'+\alpha^2\varphi''=4A\varepsilon, \\ \Phi(\beta)&=\varphi+\beta\varphi'+\beta^2\varphi''=2A\eta e^{\theta\sqrt{-1}}, \\ \Phi(\gamma)&=\varphi+\gamma\varphi'+\gamma^2\varphi''=2A\eta e^{-\theta\sqrt{-1}}, \end{aligned}\]
from which
\[\begin{aligned} 3\varphi&=4A(\varepsilon+\eta\cos\theta), \\ 3\varphi'&=4\sqrt[3]{A^2}\left[\varepsilon+\eta\cos\left(\theta+\frac{2}{3}\pi\right)\right], \\ 3\varphi''&=4\sqrt[3]{A}\left[\varepsilon+\eta\cos\left(\theta-\frac{2}{3}\pi\right)\right]; \end{aligned}\]
hence
\[\varphi<\frac{8}{3}A,\quad \varphi'<\frac{8}{3}\sqrt[3]{A^2},\quad \varphi''<\frac{8}{3}\sqrt[3]{A}\]
and we should find similar bounds for the coefficients of the polynomial \(\Psi\). These coefficients also give rise to the remarkable condition
\[\varphi'\psi''-\varphi''\psi'=\pm\Omega.\]

In view of all we have just established, let us now denote the transformed form we get by making the substitution in \(f\) \NFolio{HM50}{134}no longer by \(F\) but by \(\frac{F}{M^2(\alpha)}=\mathfrak{F}\). This form is clearly reduced whenever \(F\) is, and I will write it as follows:
\[\begin{aligned} \mathfrak{F}&=\left[X+\frac{N(\alpha)}{M(\alpha)}Y+\frac{P(\alpha)}{M(\alpha)}Z\right]^2 \\ &\quad+\Delta\frac{M(\beta)M(\gamma)}{M^2(\alpha)}\left[X+\frac{N(\beta)}{M(\beta)}Y+\frac{P(\beta)}{M(\beta)}Z\right]\left[X+\frac{N(\gamma)}{M(\gamma)}Y+\frac{P(\gamma)}{M(\gamma)}Z\right], \end{aligned}\]
or again
\[\begin{aligned} \mathfrak{F}&=\left[X+\frac{\Phi(\alpha)}{\Omega}Y+\frac{\Psi(\alpha)}{\Omega}Z\right]^2 \\ &\quad+\frac{\Delta\Omega}{M^3(\alpha)}\left[X+\frac{\Phi(\beta)}{\Omega}Y+\frac{\Psi(\beta)}{\Omega}Z\right]\left[X+\frac{\Phi(\gamma)}{\Omega}Y+\frac{\Psi(\gamma)}{\Omega}Z\right]. \end{aligned}\]
Now as \(\Delta\) increases continuously from \(\Delta_0\), let \(\Delta_1\), \(\Delta_2\), \(\Delta_3\), \(\ldots\) be the series of values to which distinct reduced forms \(\mathfrak{F}\), \(\mathfrak{F}_1\), \(\mathfrak{F}_2\), \(\mathfrak{F}_3\), \(\ldots\) correspond in succession. All these forms will be of the same type as \(\mathfrak{F}\), but we may imagine finding any one of them from the preceding one by putting into the latter the value of \(\Delta\) at which it ceases to be a reduced form, and then applying the general method of reduction to it. In this way we reduce the calculation for the whole series of values of \(\Delta\) to a finite number of operations. Indeed, since the integer denoted in general by \(\Omega\) and the integral coefficients of the polynomials \(\Phi\) and \(\Psi\) have finite bounds, we must come to two values of \(\Delta\), \(\Delta_i\) and \(\Delta_{i'}\), to which there correspond two forms \(\mathfrak{F}_i\), \(\mathfrak{F}_{i'}\) representing precisely the same combination of these quantities. If, then, we let \(\Delta\) increase in \(\mathfrak{F}_{i'}\) from the bound \(\Delta_{i'}\) onward, we will see the successive terms \(\mathfrak{F}_{i+1}\), \(\mathfrak{F}_{i+2}\), \(\ldots\) of the sequence we found for the first interval from \(\Delta_i\) to \(\Delta_{i'}\) reappear in the same order, and all the way to the extreme limit of the values of \(\Delta\) the whole succession of reduced forms will be this series of a finite number of forms repeated infinitely often.

Taken in reverse order, moreover, the series would give the result of a set of operations in which we had let the quantity \(\Delta\) decrease continuously from \(\Delta_{i'}\) to \(\Delta_i\). Thus the forms corresponding to indefinitely decreasing values of \(\Delta\) will again make up the same sequence, continued to infinity in the opposite direction.

\NFolio{HM50}{135}If I am not presuming too much on your kindness, and if I have succeeded in interesting you a little in these investigations, I should be very happy indeed to send you whatever else I may happen upon along the same path. Having proved that the preceding properties characterize the roots of all equations of the third degree with integral coefficients, I have turned for a while to some investigations of the equation \(M(\alpha)M(\beta)M(\gamma)=1\), of which I think I will find the complete solution. But above all I should like to lay before you a paper on modular equations in which I have proved a proposition stated in the \emph{Œuvres posthumes de Galois}, printed in the \emph{Journal de Mathématiques}, namely that the modular equations of degrees six, eight and twelve can be lowered to degrees five, seven and eleven respectively. At the same time I set out to rediscover those very curious relations you were the first to find between the roots \(M\), \(M'\), \(M''\), \(\ldots\) of the equation \(F(k, M)=0\), but for all my efforts I could not do it. These first properties of algebraic irrationals that cannot be expressed by radicals seem to me of the greatest interest. Like the properties of the roots of the equations for dividing the circle, they will serve as a starting point for going deeper into the general theory of equations. Will you not one day publish, Sir, those deeply hidden principles that led you to these beautiful theorems? It seems to me you would thus open yet another new path to geometers in their investigations of one of the widest and most difficult of all theories.

\NFolio{HM50}{136}\Head{\HeadMark{2-h165}{Third Letter}Third Letter.}
It was through the kindness of Mr. Borchardt that I received your last letter, which I valued very highly for bringing Mr. Gauss's paper on ternary quadratic forms to my attention. Allow me to thank you too for all the other references you were so good as to give me, though unfortunately my ignorance of German keeps me from making as much use of them as I should like. Mr. Borchardt himself was kind enough to translate Mr. Gauss's article for me, but so far I have found no one to continue doing me the same service, and to my great regret I am still wholly unacquainted with Mr. Kummer's work on complex numbers, which would interest me very much.

As you know, Sir, the aim of my first investigations was to examine the new mode of approximation you gave in establishing the impossibility of a function with three imaginary periods. Only much later did I see how this question, and infinitely many others of the same kind, depended on the reduction of quadratic forms. But once I had come to this point of view, the problems I thought I had set myself, vast as they seemed, looked like very little beside the great questions of the theory of forms taken in all its generality. In this immense field of investigation that Mr. Gauss has opened to us, algebra and the theory of numbers seem to me destined to merge in a single body of notions of analysis, of which our present knowledge does not yet allow us to form a just idea. Yet perhaps we can already glimpse how it will fall to this part of science, thus set on its true foundations, to give us a picture of all the elements, finite or unlimited in number, on which the roots of algebraic equations depend, separated into irreducible types and classified according to their natural relations.

I do not know whether I have succeeded in taking a first step toward so distant a goal by giving a method of reducing binary forms \NFolio{HM50}{137}of any degree\Fn{\emph{Journal de Crelle}, vol. 36, p. 357, and p. 84 of this volume.}. I will try later to follow out from this point of view the consequences of the results I have found, but so far I have been rather more intent on finding the principles for reducing the most general forms made up of any number of variables, a question of the first importance and one that may well be far beyond my powers. Still, here is a first theorem on the subject, meant to present Mr. Gauss's notion of adjoint forms in its widest sense.

\emph{Let}
\[\EqKey{en-eq-169-1}X=f(x_1, x_2, \ldots, x_n) \tag{1}\]
\emph{be the general expression for a homogeneous function of degree \(m\) in \(n\) variables. Put}
\[\EqKey{en-eq-169-2}\frac{dX}{dx_1}=y_1,\quad \frac{dX}{dx_2}=y_2,\quad \ldots,\quad \frac{dX}{dx_n}=y_n \tag{2}\]
\emph{Eliminating \(x_1\), \(x_2\), \(\ldots\), \(x_n\), we will arrive at an equation}
\[\pi(X, y_1, y_2, \ldots, y_n)=0. \tag{3}\]

The coefficients of the various powers of \(X\) will then be what I will call the \emph{forms of various degrees adjoint to \(f(x_1,\penalty300  x_2,\penalty300  \ldots,\penalty300  x_n)\)}, and supposing the coefficient of the highest power of \(X\) to be one, I will denote them in general by
\[g(y_1, y_2, \ldots, y_n).\]
Now as an immediate consequence of the definition just proposed we will have the following theorem:

\emph{Suppose the homogeneous function}
\[f(x_1, x_2, \ldots, x_n)\]
\emph{becomes}
\[F(X_1, X_2, \ldots, X_n)\]
\emph{under the substitution}
\[\begin{array}{l} x_1=a_1X_1+a_2X_2+\ldots+a_nX_n, \\ x_2=b_1X_1+b_2X_2+\ldots+b_nX_n, \\ \hdotsfor{1}, \\ x_n=l_1X_1+l_2X_2+\ldots+l_nX_n, \end{array}\]
\NFolio{HM50}{138}\emph{If we denote by \(G\) the adjoint form constructed with the coefficients of \(F\) as \(g\) is with the coefficients of \(f\), we will have}
\[g(y_1, y_2, \ldots, y_n)=G(Y_1, Y_2, \ldots, Y_n)\]
\emph{on taking}
\[\begin{array}{l} Y_1=a_1y_1+b_1y_2+\ldots+l_1y_n, \\ Y_2=a_2y_1+b_2y_2+\ldots+l_2y_n, \\ \hdotsfor{1}, \\ Y_n=a_ny_1+b_ny_2+\ldots+l_ny_n. \end{array}\]

But what mattered above all was to find the general result of eliminating the variables \(x_1\), \(x_2\), \(\ldots\), \(x_n\) between equations \Go{en-eq-169-1}{(1)} and \Go{en-eq-169-2}{(2)}. Here is how we can do it:

Let
\[\varphi=X^{m-1}f(x_1, x_2, \ldots, x_n)-\frac{(x_1y_1+x_2y_2+\ldots+x_ny_n)^m}{m^m}\]
be a new homogeneous function of degree \(m\) in \(x_1\), \(x_2\), \(\ldots\), \(x_n\). I observe that the given equations imply the following:
\[\varphi=0\]
and
\[\frac{d\varphi}{dx_1}=0,\quad \frac{d\varphi}{dx_2}=0,\quad \ldots,\quad \frac{d\varphi}{dx_n}=0.\]
Indeed, they reduce to identities when we replace \(X\) on the one hand and \(y_1\), \(y_2\), \(\ldots\), \(y_n\) on the other by their values in terms of \(x_1\), \(x_2\), \(\ldots\), \(x_n\) as given by equations \Go{en-eq-169-1}{(1)} and \Go{en-eq-169-2}{(2)}. Thus the question comes down to eliminating \(x_1\), \(x_2\), \(\ldots\), \(x_n\) between the homogeneous equations
\[\frac{d\varphi}{dx_1}=0,\quad \frac{d\varphi}{dx_2}=0,\quad \ldots,\quad \frac{d\varphi}{dx_n}=0\]
for the equation \(\varphi=0\) is included in these and we can omit it.

Thus if we write the form \(f\) as the sum of the values of the product
\[x_1^{i_1}x_2^{i_2}\ldots x_n^{i_n}A_{i_1,i_2,\ldots,i_n}\]
as we give the quantities \(i\) all sets of positive integral values satisfying the condition
\[i_1+i_2+\ldots+i_n=m\]
\NFolio{HM50}{139}and denote by
\[\mathfrak{F}=0\]
the relation between the coefficients \(A\) that results from eliminating \(x_1\), \(x_2\), \(\ldots\), \(x_n\) between the equations
\[\frac{df}{dx_1}=0,\quad \frac{df}{dx_2}=0,\quad \ldots,\quad \frac{df}{dx_n}=0\]
we will have the following theorem:

\emph{We will find the equation}
\[\Pi(X, y_1, y_2, \ldots, y_n)=0\]
\emph{by replacing \(A_{i_1,i_2,\ldots,i_n}\) in}
\[\mathfrak{F}=0\]
\emph{by}
\[X^{m-1}A_{i_1,i_2,\ldots,i_n}-(i_1, i_2, \ldots, i_n)\frac{y_1^{i_1}y_2^{i_2}\ldots y_n^{i_n}}{m^m}\]
\emph{where \((i_1,\penalty300  i_2,\penalty300  \ldots,\penalty300  i_n)\) is the numerical coefficient of \(y_1^{i_1}y_2^{i_2}\ldots y_n^{i_n}\) in the expansion of the power of the polynomial}
\[(y_1+y_2+\ldots+y_n)^m.\]

We need only observe that we will have to discard a certain power of \(X\) as an extraneous factor, which in no way alters the analytical form of the result I have just found.

The application to quadratic forms is quite simple. If the given form is
\[f=\sum_{1}^{n}{}_{i}\sum_{1}^{n}{}_{j}a_{i,j}x_ix_j\]
with the usual condition
\[a_{i,j}=a_{j,i}\]
the adjoint form \(g\) will be
\[g=\sum_{1}^{n}{}_{i}\sum_{1}^{n}{}_{j}\frac{dD}{da_{i,j}}y_iy_j\]
where \(D\) is the determinant of the form \(f\).

I will take as a further example the binary cubic forms
\[f=ax^3+3bx^2y+3cxy^2+ey^3.\]
\NFolio{HM50}{140}In this case the expression denoted by \(\mathfrak{F}\) coincides with the sole determinant of the form as I found it in the theory of reduction, and the coefficient of the second term of the equation in \(X\) gives the adjoint form
\[\begin{aligned} &\frac{1}{\mathfrak{F}}\left(\frac{d\mathfrak{F}}{da}x^3+\frac{d\mathfrak{F}}{db}x^2y+\frac{d\mathfrak{F}}{dc}xy^2+\frac{d\mathfrak{F}}{de}y^3\right) \\ &\quad=\frac{2}{\mathfrak{F}}[(ae^2-3bce+2c^3)x^3-3(ace-2b^2e+bc^2)x^2y \\ &\quad\quad+3(2ac^2-abe-b^2c)xy^2-(3abc-a^2e-2b^3)y^3]. \end{aligned}\]

In studying this form, which I find in one of Mr. Eisenstein's memoirs, I saw that one could derive it from \(f\) by replacing the variables in it by the two linear expressions
\[\frac{d\Phi}{dx},\quad \frac{d\Phi}{dy}\]
where \(\Phi\) is the quadratic expression
\[(ac-b^2)y^2-(ae-bc)xy+(be-c^2)x^2\]
which Mr. Eisenstein also considered and which I myself considered in my note in the \emph{Journal de Crelle} in the form
\[(\alpha-\beta)^2(y-\gamma x)^2+(\beta-\gamma)^2(y-\alpha x)^2+(\gamma-\alpha)^2(y-\beta x)^2\]
where \(\alpha\), \(\beta\), \(\gamma\) are the roots of the equation
\[ax^3+3bx^2+3cx+e=0.\]

Now, Sir, I return to the theory of quadratic forms to try to fill out for you a few points of the last letter I had the honor of writing to you. First, I have had to recognize that our foremost aim in the theory of reduction should be to find the integral values of the indeterminates for which a given definite form is \emph{as small as possible}. For we could then draw the following conclusions:

1° If we sought the succession of \emph{minima} of the binary form
\[(y-ax)^2+\frac{x^2}{\Delta}\]
\NFolio{HM50}{141}for all positive values of the quantity \(\Delta\) as it increases continuously from zero to infinity, \emph{the various fractions \(\frac{y}{x}\) would give the whole set of convergents of the continued fraction equivalent to \(a\).}

2° If in the same way we sought the succession of \emph{minima} of the ternary form
\[A(z-ax)^2+B(y-bx)^2+\frac{x^2}{\Delta}\]
where \(A\) and \(B\) are any two positive quantities and \(a\) and \(b\) two real quantities, \emph{all the fractions \(\frac{z}{x}\), \(\frac{y}{x}\) would have this essential property, that if we chose a denominator \(x_0\) less than \(x\), any two other fractions \(\frac{z_0}{x_0}\), \(\frac{y_0}{x_0}\) would necessarily give}
\[A(z_0-ax_0)^2+B(y_0-bx_0)^2>A(z-ax)^2+B(y-bx)^2.\]
For if this inequality did not hold, the expression
\[A(z_0-ax_0)^2+B(y_0-bx_0)^2+\frac{x_0^2}{\Delta}\]
would be less than
\[A(z-ax)^2+B(y-bx)^2+\frac{x^2}{\Delta}\]
so that the latter would not, as we supposed, be a \emph{minimum.}

Now if we observe that we can always make
\[A(z-ax)^2+B(y-bx)^2+\frac{x^2}{\Delta}<\sqrt[3]{\frac{2AB}{\Delta}}\]
and \emph{a fortiori}
\[A(z-ax)^2+B(y-bx)^2<\sqrt[3]{\frac{2AB}{\Delta}}\]
we see that as we let \(\Delta\) increase continually, the sequence of fractions \(\frac{z}{x}\), \(\frac{y}{x}\) converges indefinitely to the limits \(a\) and \(b\), and that at each approximation the sum of the squares of the errors \(z-ax\), \(y-bx\), multiplied respectively by the constants \(A\) and \(B\), is a \emph{minimum}, that is, this sum increases if the common denominator \(x\) decreases.

\NFolio{HM50}{142}What precedes points clearly enough to infinitely many other consequences of the same kind, all of which come to depend on the difficult search for a precise bound on the \emph{minimum} of any definite form. Here I can only make a conjecture. For a form in \(n\) variables of determinant \(D\), my first investigations had given me the bound
\[\left(\frac{4}{3}\right)^{\frac{1}{2}(n-1)}\sqrt[n]{D}\]
I am inclined to think, though I cannot prove it, that the numerical coefficient \(\left(\frac{4}{3}\right)^{\frac{1}{2}(n-1)}\) should be replaced by \(\frac{2}{\sqrt[n]{(n+1)}}\).

As a further application of the same principles I will consider the following question:

\emph{Given an imaginary expression \(a+b\sqrt{-1}\), find the complex integers}
\[x+y\sqrt{-1},\quad t+u\sqrt{-1}\]
\emph{for which the norm of}
\[(x+y\sqrt{-1})(a+b\sqrt{-1})-(t+u\sqrt{-1})\]
\emph{is as small as possible, subject to the condition that \(x^2+y^2\) be below a certain bound.}

We will seek the successive minima of the form in \emph{four} variables
\[f=(ax-by-t)^2+(ay+bx-u)^2+\frac{x^2+y^2}{\Delta}\]
for all values of \(\Delta\). The various complex fractions
\[\frac{t+u\sqrt{-1}}{x+y\sqrt{-1}}\]
we arrive at in this way will have this characteristic property, \emph{that the absolute value of the difference}
\[a+b\sqrt{-1}-\frac{t+u\sqrt{-1}}{x+y\sqrt{-1}}\]
\NFolio{HM50}{143}\emph{must increase if we take any other fraction whose denominator has a smaller absolute value.}

But another property of these fractions will bring them closer still to the convergents of the theory of continued fractions.

Let
\[\frac{t+u\sqrt{-1}}{x+y\sqrt{-1}},\quad \frac{t_0+u_0\sqrt{-1}}{x_0+y_0\sqrt{-1}}\]
be two distinct fractions corresponding to two consecutive \emph{minima} of the form \(f\), so that the two values of \(\Delta\) that gave rise to these two fractions differ \emph{infinitely little} from one another. Then, observing that the determinant of \(f\) is in general \(\frac{1}{\Delta^2}\), we will have from the first minimum, if we grant the conjecture above,
\[(ax-by-t)^2+(ay+bx-u)^2+\frac{x^2+y^2}{\Delta}<\frac{2}{\sqrt[4]{5}}\frac{1}{\sqrt{\Delta}}\]
and from the second
\[(ax_0-by_0-t_0)^2+(ay_0+bx_0-u_0)^2+\frac{x_0^2+y_0^2}{\Delta+\omega}<\frac{2}{\sqrt[4]{5}}\frac{1}{\sqrt{\Delta+\omega}}\]
where \(\omega\) denotes a quantity as small as we please. Now let us multiply the corresponding sides of these two inequalities. Using a well-known formula\Fn{Euler's formula, which gives the product of two sums of four squares as a sum of four squares, follows at once from the fact that the product of the two determinants \((ad-bc)\), \((a'd'-b'c')\) is the determinant of the system
\[\begin{bmatrix} aa'+bc',&ab'+bd' \\ ca'+dc',&cb'+dd' \end{bmatrix}.\]
Indeed, we need only put
\[\begin{array}{llll} a=p+q\sqrt{-1},&b=r+s\sqrt{-1},&c=-r+s\sqrt{-1},&d=p-q\sqrt{-1}, \\ a'=p'+q'\sqrt{-1},&b'=r'+s'\sqrt{-1},&c'=-r'+s'\sqrt{-1},&d'=p'-q'\sqrt{-1} \end{array}\]
to get
\[\begin{aligned} &(p^2+q^2+r^2+s^2)(p'^2+q'^2+r'^2+s'^2) \\ &\quad=(pp'-qq'-rr'-ss')^2+(pq'+qp'+rs'-sr')^2 \\ &\quad\quad+(pr'-qs'+rp'+sq')^2+(ps'+qr'+p's-q'r)^2. \end{aligned}\]
Lagrange's formula follows on putting \(q\sqrt{A}\), \(r\sqrt{B}\), \(s\sqrt{AB}\), \(\ldots\) in place of \(q\), \(r\), \(s\), \(\ldots\).}, we will find
\[\begin{aligned} &\left\{(ax-by-t)(ax_0-by_0-t_0)+(ay+bx-u)(ay_0+bx_0-u_0)+\frac{xx_0+yy_0}{\sqrt{\Delta(\Delta+\omega)}}\right\}^2 \\ +&\left\{-(ax-by-t)(ay_0+bx_0-u_0)+(ax_0-by_0-t_0)(ay+bx-u)+\frac{yx_0-y_0x}{\sqrt{\Delta(\Delta+\omega)}}\right\}^2 \\ +&\left\{\frac{(\sqrt{\Delta+\omega}-\sqrt{\Delta})[a(yy_0-xx_0)+b(x_0y+xy_0)+t_0x-u_0y]+\sqrt{\Delta}(uy_0-u_0y+t_0x-x_0t)}{\sqrt{\Delta(\Delta+\omega)}}\right\}^2 \\ +&\left\{\frac{(\sqrt{\Delta+\omega}-\sqrt{\Delta})[a(yx_0+xy_0)+b(xx_0-yy_0)-t_0y-u_0x]+\sqrt{\Delta}(ty_0-t_0y+ux_0-u_0x)}{\sqrt{\Delta(\Delta+\omega)}}\right\}^2 \\ &\quad<\frac{4}{\sqrt{5}}\frac{1}{\sqrt{\Delta(\Delta+\omega)}}; \end{aligned}\]
from which, on dropping the first two squares and introducing the \NFolio{HM50}{144}condition that \(\omega\) is infinitely small,
\[(uy_0-u_0y+t_0x-x_0t)^2+(ty_0-t_0y+ux_0-u_0x)^2<\frac{4}{\sqrt{5}}\]
and consequently
\[(uy_0-u_0y+t_0x-x_0t)^2+(ty_0-t_0y+ux_0-u_0x)^2=1.\]
Thus the norm of the numerator of the difference of two consecutive complex fractions is \emph{one.} We should have found \emph{one} or the number \emph{two} if in the expression for the minimum of \(f\) we had used the factor \(\left(\frac{4}{3}\right)^{\frac{3}{2}}\) in place of the conjectural coefficient \(\frac{2}{\sqrt[4]{5}}\)\Fn{Mr. Hermite returned to this question in a later memoir, using binary quadratic forms in conjugate indeterminates, and proved rigorously that the norm is indeed \emph{one}. \NPar We must point out that the conjectural bound \(\frac{2}{\sqrt[n]{n+1}}\sqrt[n]{D}\) that Mr. Hermite assumes is too low. Already for \(n=4\) it fails to give an upper bound for the minimum. Indeed, according to Messrs. Korkin and Zolotarev, the bound in this case is \(\sqrt{2}\sqrt[4]{D}\), and this is a precise bound that cannot be lowered. Since \(\sqrt{2}\) exceeds \(\frac{2}{\sqrt[4]{5}}\), the conjectural bound is too low. If we repeat the calculation above, replacing \(\frac{2}{\sqrt[4]{5}}\) by \(\sqrt{2}\), we do in fact recover Mr. Hermite's result, which is then fully established by this route as well. E. P.}.

The preceding method applies also to the complex numbers \(x+y\sqrt{-n}\). Their theory is more difficult, and \NFolio{HM50}{145}I propose to return to it. But only by reducing forms of higher degrees shall we be able to solve questions like the last in which the \emph{real} complex numbers \(x+y\sqrt{n}\) would enter, or those that depend on numerical irrationals more complicated than square roots.

Here now is another series of important questions whose solution again depends on finding the minimum of a quadratic form and which we can include in this general statement:

\emph{Find, in integers, the minimum of the product of a certain number of homogeneous linear functions with real or imaginary coefficients.}

Let us call the linear functions with real coefficients
\[f_1,\quad f_2,\quad \ldots,\quad f_n\]
and the functions with imaginary coefficients
\[g_1,\quad g_2,\quad \ldots,\quad g_{n'};\quad h_1,\quad h_2,\quad \ldots,\quad h_{n'}\]
where \(g_i\) and \(h_i\) are conjugate functions. If we suppose their product takes its smallest possible value when we give the indeterminates the integral values \(x=x_0\), \(y=y_0\), \(\ldots\), and if we then denote by
\[f_1^0,\quad f_2^0,\quad \ldots,\quad f_n^0\]
the values the real linear factors take, and likewise by
\[g_1^0,\quad h_1^0;\quad g_2^0,\quad h_2^0;\quad \ldots,\quad g_{n'}^0,\quad h_{n'}^0\]
those of the various pairs of conjugate factors, \emph{I say that the quadratic form}
\[\left(\frac{f_1}{f_1^0}\right)^2+\left(\frac{f_2}{f_2^0}\right)^2+\ldots+\left(\frac{f_n}{f_n^0}\right)^2+2\frac{g_1h_1}{g_1^0h_1^0}+2\frac{g_2h_2}{g_2^0h_2^0}+\ldots+2\frac{g_{n'}h_{n'}}{g_{n'}^0h_{n'}^0}\]
\emph{will itself be as small as possible for \(x=x_0\), \(y=y_0\), \(\ldots\).}

Suppose indeed that we could have
\[\left(\frac{f_1}{f_1^0}\right)^2+\left(\frac{f_2}{f_2^0}\right)^2+\ldots+\left(\frac{f_n}{f_n^0}\right)^2+2\frac{g_1h_1}{g_1^0h_1^0}+2\frac{g_2h_2}{g_2^0h_2^0}+\ldots+2\frac{g_{n'}h_{n'}}{g_{n'}^0h_{n'}^0}=M\]
\NFolio{HM50}{146}with \(M\) less than \(n+2n'\). Since the product of the factors
\[\EqKey{en-eq-194-a}\left(\frac{f_1}{f_1^0}\right)^2\left(\frac{f_2}{f_2^0}\right)^2\ldots\left(\frac{f_n}{f_n^0}\right)^2\left(\frac{g_1h_1}{g_1^0h_1^0}\right)^2\left(\frac{g_2h_2}{g_2^0h_2^0}\right)^2\ldots\left(\frac{g_{n'}h_{n'}}{g_{n'}^0h_{n'}^0}\right)^2 \tag{a}\]
will always be less than its \emph{maximum}
\[\left(\frac{M}{n+2n'}\right)^{n+2n'}\]
the supposition that \(M<n+2n'\) would lead to
\[f_1f_2\ldots f_n\cdot g_1h_1\cdot g_2h_2\ldots g_{n'}h_{n'}<f_1^0f_2^0\ldots f_n^0\cdot g_1^0h_1^0\cdot g_2^0h_2^0\ldots g_{n'}^0h_{n'}^0\]
and consequently the product of the linear factors would not, contrary to our hypothesis, be as small as possible for \(x=x_0\), \(y=y_0\), \(\ldots\). I add that if we put \(M=n+2n'\), the product \Go{en-eq-194-a}{(\(a\))} can reach its maximum, that is, unity, only when we have
\[\begin{array}{llll} \left(\frac{f_1}{f_1^0}\right)^2=1,&\left(\frac{f_2}{f_2^0}\right)^2=1,&\ldots,&\left(\frac{f_n}{f_n^0}\right)^2=1, \\[7pt] \frac{g_1h_1}{g_1^0h_1^0}=1,&\frac{g_2h_2}{g_2^0h_2^0}=1,&\ldots,&\frac{g_{n'}h_{n'}}{g_{n'}^0h_{n'}^0}=1. \end{array}\]

So here we are again, as you see, Sir, led to this curious search \emph{for all the minima of a quadratic form corresponding to the various sets of values of several parameters which we must suppose to run through all possible magnitudes.} Such at least is the path the preceding analysis opens to us for solving a great many questions, from which I will choose this one:

\emph{Let \(\varphi(\alpha)\) denote a complex integer formed with a root \(\alpha\) of the equation \(F(x)=0\) with integral coefficients, the coefficient of the first term being one. Find all the solutions of the equation}
\[\text{Norm }\varphi(\alpha)=1.\]

Let \(M\) be a \emph{minimum} of any one of the definite forms
\[\begin{aligned} \Phi&=\left[\frac{\varphi(\alpha_1)}{A_1}\right]^2+\left[\frac{\varphi(\alpha_2)}{A_2}\right]^2+\ldots+\left[\frac{\varphi(\alpha_n)}{A_n}\right]^2 \\ &\quad+2\frac{\varphi(\beta_1)\varphi(\gamma_1)}{K_1^2}+2\frac{\varphi(\beta_2)\varphi(\gamma_2)}{K_2^2}+\ldots+2\frac{\varphi(\beta_{n'})\varphi(\gamma_{n'})}{K_{n'}^2}, \end{aligned}\]
\NFolio{HM50}{147}in which \(\alpha_1\), \(\alpha_2\), \(\ldots\), \(\alpha_n\) denote the real roots and \(\beta_1\), \(\gamma_1\), then \(\beta_2\), \(\gamma_2\), \(\ldots\), and \(\beta_{n'}\), \(\gamma_{n'}\) the pairs of imaginary roots of the equation \(F(x)=0\). Putting \(n+2n'=m\) for short, we will deduce from the bound
\[M<\left(\frac{4}{3}\right)^{\frac{1}{2}(m-1)}\sqrt[m]{D}\]
where \(D\) is the determinant of \(\Phi\), the following relation:
\[\text{Norm }\varphi^2(\alpha)<\left(\frac{4}{3}\right)^{\frac{1}{2}m(m-1)}\frac{\Delta}{m^m}\]
in which \(\Delta\) stands for the absolute value of the expression
\[F'(\alpha_1)F'(\alpha_2)\ldots F'(\beta_{n'})F'(\gamma_{n'})\]
and the values of \(A_1\), \(A_2\), \(\ldots\), \(K_1\), \(K_2\), \(\ldots\) no longer enter.

Thus, whatever the quantities \(A_1\), \(A_2\), \(\ldots\), \(K_{n'}\) may be, the minimum of \(\Phi\) leads to a value for the norm of \(\varphi(\alpha)\) that is always bounded. But what we established above shows further that on letting \(A_1\), \(A_2\), \(\ldots\), \(K_1\), \(K_2\), \(\ldots\) run through all possible magnitudes, we must find all the \emph{complex units}, all the solutions of the equation
\[\text{Norm }\varphi(\alpha)=1.\]

Consider a particular solution such as \(N\varphi_0(\alpha)=1\). The minimum of \(\Phi\) will give us this solution if we suppose the following:
\[\begin{aligned} \Phi&=\left[\frac{\varphi(\alpha_1)}{\varphi_0(\alpha_1)}\right]^2+\left[\frac{\varphi(\alpha_2)}{\varphi_0(\alpha_2)}\right]^2+\ldots+\left[\frac{\varphi(\alpha_n)}{\varphi_0(\alpha_n)}\right]^2 \\ &\quad+2\frac{\varphi(\beta_1)\varphi(\gamma_1)}{\varphi_0(\beta_1)\varphi_0(\gamma_1)}+\ldots+2\frac{\varphi(\beta_{n'})\varphi(\gamma_{n'})}{\varphi_0(\beta_{n'})\varphi_0(\gamma_{n'})}. \end{aligned}\]
But might there not be two or more other distinct representations of the same \emph{minimum}, leading in turn to new solutions?

To see this, observe that we have the conditions
\[\begin{gathered} \left[\frac{\varphi(\alpha_1)}{\varphi_0(\alpha_1)}\right]^2=1,\quad \left[\frac{\varphi(\alpha_2)}{\varphi_0(\alpha_2)}\right]^2=1,\quad \ldots,\quad \left[\frac{\varphi(\alpha_n)}{\varphi_0(\alpha_n)}\right]^2=1, \\ \frac{\varphi(\beta_1)\varphi(\gamma_1)}{\varphi_0(\beta_1)\varphi_0(\gamma_1)}=1,\quad \ldots,\quad \frac{\varphi(\beta_{n'})\varphi(\gamma_{n'})}{\varphi_0(\beta_{n'})\varphi_0(\gamma_{n'})}=1, \end{gathered}\]
already established above. Thus, supposing the equation \NFolio{HM50}{148}\(F(x)=0\) irreducible, if we take \(\varphi(\alpha_1)=\varphi_0(\alpha_1)\), the same equation will hold for every other root, real or imaginary, and the same would be true if we started from the condition \(\varphi(\alpha_1)=-\varphi_0(\alpha_1)\). Now the first case leads necessarily to \(x=x_0\), \(y=y_0\), \(\ldots\), and the second to \(x=-x_0\), \(y=-y_0\), \(\ldots\).

But if all the roots were imaginary, the proof would fail. In this case we are led to single out from the whole body of solutions a certain number that have the curious property of giving rise \emph{to complex integers whose analytic modulus is one.} Thus from the minimum of the form
\[\Phi=\frac{\varphi(\beta_1)\varphi(\gamma_1)}{\varphi_0(\beta_1)\varphi_0(\gamma_1)}+\frac{\varphi(\beta_2)\varphi(\gamma_2)}{\varphi_0(\beta_2)\varphi_0(\gamma_2)}+\ldots+\frac{\varphi(\beta_{n'})\varphi(\gamma_{n'})}{\varphi_0(\beta_{n'})\varphi_0(\gamma_{n'})}\]
we will deduce not only
\[\varphi(\beta_1)=\varphi_0(\beta_1),\quad \varphi(\gamma_1)=\varphi_0(\gamma_1),\quad \ldots,\quad \varphi(\beta_{n'})=\varphi_0(\beta_{n'}),\quad \varphi(\gamma_{n'})=\varphi_0(\gamma_{n'})\]
but also
\[\begin{gathered} \varphi(\beta_1)=\varphi_0(\beta_1)\psi(\beta_1),\quad \varphi(\gamma_1)=\varphi_0(\gamma_1)\psi(\gamma_1),\quad \ldots, \\ \varphi(\beta_{n'})=\varphi_0(\beta_{n'})\psi(\beta_{n'}),\quad \varphi(\gamma_{n'})=\varphi_0(\gamma_{n'})\psi(\gamma_{n'}), \end{gathered}\]
where the complex integers \(\psi\) satisfy the following conditions:
\[\psi(\beta_1)\psi(\gamma_1)=1,\quad \psi(\beta_2)\psi(\gamma_2)=1,\quad \ldots,\quad \psi(\beta_{n'})\psi(\gamma_{n'})=1\]
and we can leave them out of account since we can find them in advance. At least I have found \emph{that they could only be of this form:}
\[\psi=e^{\frac{2k\pi}{l}\sqrt{-1}}\]
\emph{where \(k\) and \(l\) are integers.} The denominator \(l\) is probably equal to the number \(2n'+1\), but I have not yet been able to go deeply enough into all these circumstances, which seem to me very curious indeed.

Be that as it may, the preceding considerations establish that we will never have to seek more than a single representation in integers of each of the distinct minima giving rise to a complex unit that the form \(\Phi\) will yield when the quantities
\[A_1,\quad A_2,\quad \ldots,\quad A_n,\quad K_1,\quad K_2,\quad \ldots,\quad K_{n'}\]
\NFolio{HM50}{149}run through all possible magnitudes. But once led to this new inquiry we must turn to the theory of the \emph{reduction} of quadratic forms in general. First of all I will define \emph{what I mean by reducing a given form}\Fn{It is clear from the operations indicated that only definite forms are in question here. E. P.}.

Let \(f\) be this form, and \(f'\), \(f''\), \(\ldots\) the whole series of forms equivalent to it. I will represent them in general by
\[f=\sum_{1}^{n}{}_{j}\sum_{1}^{n}{}_{i}a_{j,i}x_ix_j\]
supposing the coefficients of the squares, in increasing order of magnitude, to be
\[a_{1,1},\quad a_{2,2},\quad \ldots,\quad a_{n,n}.\]

We will now subdivide the whole set of equivalent forms step by step, bringing together in a single group:

1° All the forms in which \(a_{1,1}\) has the smallest possible value,

2° Of these, all those in which \(a_{2,2}\) is likewise a minimum,

3° Of the preceding forms, those in which \(a_{3,3}\) in turn is a minimum, and so on, so that by the time we have run through the series \(a_{1,1}\), \(a_{2,2}\), \(\ldots\), \(a_{n,n}\) we come to \emph{one} or \emph{more} forms in which the coefficients of the squares are necessarily the same.

These forms have the essential property that all the quadratic expressions
\[(a_{i,i}, a_{i,j}, a_{j,j})\]
are reduced. We can establish the bound
\[a_{1,1}a_{2,2}\ldots a_{n,n}<\mu D\]
where \(\mu\) is a numerical coefficient depending only on the number \(n\) of variables, but I will not stop to give the proof.

Let us return to the last group of equivalent forms we have just reached. We can subdivide it again according to the \NFolio{HM50}{150}magnitude of the determinants
\[A_{i,j}=a_{i,i}a_{j,j}-a_{i,j}^2\]
by grouping together:

1° All the forms in which \(A_{1,2}\) will be as small as possible,

2° Of these, all those in which \(A_{1,3}\) is likewise a minimum,

3° Of the preceding forms, those in which \(A_{1,4}\) in turn is a minimum, and so on, so that when we have run through the series
\[A_{1,2},\quad A_{1,3},\quad \ldots,\quad A_{1,n}\]
we pass to the next
\[A_{2,3},\quad A_{2,4},\quad \ldots,\quad A_{2,n}\]
then to this one
\[A_{3,4},\quad A_{3,5},\quad \ldots,\quad A_{3,n}\]
and we will continue until in the end we come to one or more forms in which all the quantities \(A_{i,j}\) agree in numerical value from form to form.

But clearly the \emph{absolute} values of the coefficients \(a_{i,j}\) are then likewise the same. Now to find the one form we must finally choose for the reduction, we will consider the ternary determinants
\[A_{i,j,k}=a_{i,i}a_{j,j}a_{k,k}+2a_{i,j}a_{i,k}a_{j,k}-a_{i,i}a_{j,k}^2-a_{j,j}a_{i,k}^2-a_{k,k}a_{i,j}^2\]
and proceed as we did before with the functions \(A_{i,j}\). The forms in the very last group, having the same values for the various expressions \(A_{i,j,k}\), will become \emph{identical}\Fn{If some of the coefficients \(a_{1i}\) (\(i=2,\penalty300  3,\penalty300  \ldots,\penalty300  n\)) vanished, we should not necessarily arrive in this way at the identity of the two forms, but it is easy to fill the gap so that we will always have a unique reduced form. E. P.} if, for example, we make all the coefficients \(a_{1,i}\) positive, as we can always do.

To \emph{reduce} a given form \(f\) will thus mean to find the transformation that takes this form into the equivalent reduced form as we have just defined it. This reduced form, as you see, Sir, is not the one we reach by the method I had the honor of laying before you in my last letter. So we may hope for \NFolio{HM50}{151}a new substitution, but so far the only way I have seen to proceed is the one the preceding analysis suggests, namely to form the entire series of forms with the smallest coefficients of the squares. It is easy, however, to prove \emph{that there is a bound on their number independent of the determinant and depending only on the number of indeterminates.}

In the case of ternary forms the reduced forms have a property that perhaps deserves notice, \emph{for it does not seem to me to extend to forms containing a greater number of variables.} It is this, that \emph{every reduced ternary form \(\varphi(x, y, z)\) takes a smaller value when we decrease the variable of greatest absolute value.}

Let
\[\varphi=ax^2+a'y^2+a''z^2+2byz+2b'xz+2b''xy.\]
Since we allow any signs for the coefficients \(b\), \(b'\), \(b''\), we may suppose that the indeterminates are positive. Now on supposing \(x\geqq y\), \(x>z\) we can easily prove the proposition just stated\Fn{There may be one exceptional case, to which in fact Mr. Hermite's proof does not apply. It is the one in which the absolute values of all three variables are one. E. P.} in each of the four cases that the signs of \(b'\) and \(b''\) present, by means of the identities
\[\begin{aligned} &\varphi(x-1, y, z)-\varphi(x, y, z) \\ &\quad=-2(x-1)(a+b''+b')+2b''(x-y-1)+2b'(x-z-1)-a \\ &\quad=-2(x-1)(a+b')-2b''y+2b'(x-z-1)-a \\ &\quad=-2(x-1)(a+b'')+2b''(x-y-1)-2b'z-a \\ &\quad=-2(x-1)a-2b''y-2b'z-a, \end{aligned}\]
the four expressions above corresponding to the four cases
\[\begin{array}{l} b':{-}{-}{+}{+}, \\ b'':{-}{+}{-}{+}. \end{array}\]

I return now to the search for all distinct representations of the various \emph{minima} of the quadratic form
\[\begin{aligned} \Phi&=\left[\frac{\varphi(\alpha_1)}{A_1}\right]^2+\left[\frac{\varphi(\alpha_2)}{A_2}\right]^2+\ldots+\left[\frac{\varphi(\alpha_n)}{A_n}\right]^2 \\ &\quad+2\frac{\varphi(\beta_1)\varphi(\gamma_1)}{K_1^2}+2\frac{\varphi(\beta_2)\varphi(\gamma_2)}{K_2^2}+\ldots+2\frac{\varphi(\beta_{n'})\varphi(\gamma_{n'})}{K_{n'}^2}, \end{aligned}\]
\NFolio{HM50}{152}corresponding to all possible sets of values of \(A_1\), \(A_2\), \(\ldots\), \(K_1\), \(K_2\), \(\ldots\).

In this form the quantities \(\varphi(\alpha)\) are the values of an expression such as
\[x_0+\alpha x_1+\alpha^2x_2+\ldots+\alpha^{m-1}x_{m-1}\]
where \(\alpha\) is any one of the roots of the equation
\[F(x)=0\]
whose degree \(n+2n'\) we still denote by \(m\). Now for a particular set of values of the quantities \(A\) and \(K\) let
\[\begin{array}{rl} x_0=&a_0y_0+a_1y_1+\ldots+a_{m-1}y_{m-1}, \\ x_1=&b_0y_0+b_1y_1+\ldots+b_{m-1}y_{m-1}, \\ \hdotsfor{2}, \\ x_{m-1}=&l_0y_0+l_1y_1+\ldots+l_{m-1}y_{m-1}, \end{array}\]
be the substitution that reduces \(\Phi\). If for short we put
\[\begin{aligned} (\alpha)_i&=a_i+\alpha b_i+\alpha^2c_i+\ldots+\alpha^{m-1}l_i, \\ \psi(\alpha)&=y_0(\alpha)_0+y_1(\alpha)_1+\ldots+y_{m-1}(\alpha)_{m-1}, \end{aligned}\]
the reduced transformed form will be
\[\begin{aligned} \Psi&=\left[\frac{\psi(\alpha_1)}{A_1}\right]^2+\left[\frac{\psi(\alpha_2)}{A_2}\right]^2+\ldots+\left[\frac{\psi(\alpha_n)}{A_n}\right]^2 \\ &\quad+2\frac{\psi(\beta_1)\psi(\gamma_1)}{K_1^2}+2\frac{\psi(\beta_2)\psi(\gamma_2)}{K_2^2}+\ldots+2\frac{\psi(\beta_{n'})\psi(\gamma_{n'})}{K_{n'}^2}. \end{aligned}\]
But we can write it in another way.

If \(y_0\) is the indeterminate whose square has the smallest coefficient and we put
\[N=(\alpha_1)_0(\alpha_2)_0\ldots(\alpha_n)_0(\beta_1)_0(\gamma_1)_0\ldots(\beta_{n'})_0(\gamma_{n'})_0\]
it is clear that if \(\alpha\) denotes any one of the roots, \(\frac{N}{(\alpha)_0}\) will be a polynomial in \(\alpha\) with integral coefficients, and the same will be true of
\[\frac{N}{(\alpha)_0}(\alpha)_i\]
which I will denote by \(\psi_i(\alpha)\). Now from the bound given above for the product of the coefficients of the squares of the indeterminates in any reduced form we easily deduce \emph{that} \NFolio{HM50}{153}\emph{the coefficients of all these polynomials \(\psi_i(\alpha)\) are integers which also have finite bounds.} The same is true of \(N\), as we have already seen for it in particular. Thus, if we transform the functions \(\psi(\alpha)\) as follows:
\[\psi(\alpha)=\frac{(\alpha)_0}{N}[y_0N+y_1\psi_1(\alpha)+y_2\psi_2(\alpha)+\ldots+y_{m-1}\psi_{m-1}(\alpha)]\]
and put
\[\begin{gathered} \chi(\alpha)=y_0N+y_1\psi_1(\alpha)+y_2\psi_2(\alpha)+\ldots+y_{m-1}\psi_{m-1}(\alpha), \\ \frac{(\alpha_i)_0}{NA_i}=\frac{1}{A_i'},\quad \frac{(\beta_i)_0(\gamma_i)_0}{N^2K_i^2}=\frac{1}{K_i'^2}, \end{gathered}\]
the expression for \(\Psi\) becomes
\[\Psi=\left[\frac{\chi(\alpha_1)}{A_1'}\right]^2+\left[\frac{\chi(\alpha_2)}{A_2'}\right]^2+\ldots+\left[\frac{\chi(\alpha_n)}{A_n'}\right]^2+2\frac{\chi(\beta_1)\chi(\gamma_1)}{K_1'^2}+\ldots\]
and this is \emph{the analytical type}\Fn{According to Mr. Hermite two such types are the same when they differ only in the quantities \(A'\) and \(K'\). \Name{Jacobi}.} I had been seeking, the one to which I wished to refer every reduced form. The number of these types, as we see from the nature of the functions \(\chi(\alpha)\), is essentially \emph{finite}, and this result opens the way to a new order of investigations destined, unless I am strangely mistaken, to throw a flood of light on the nature of algebraic irrationals, of which we still know so little.

And first of all, \emph{we deduce at once a direct proof of the possibility of the equation I set myself to solve, namely}
\[\text{Norm }\varphi(\alpha)=1.\]

Indeed, for this we have the following theorem: \emph{When a substitution}
\[\begin{array}{rl} x_0=&p_0y_0+p_1y_1+\ldots+p_{m-1}y_{m-1}, \\ x_1=&q_0y_0+q_1y_1+\ldots+q_{m-1}y_{m-1}, \\ \hdotsfor{2}, \\ x_{m-1}=&s_0y_0+s_1y_1+\ldots+s_{m-1}y_{m-1}, \end{array}\]
\emph{corresponding to a different set of values of \(A_1\), \(A_2\), \(\ldots\), \(K_1\), \(K_2\), \(\ldots\) leads to the same reduced type \(\Psi\), the complex} \NFolio{HM50}{154}\emph{integer represented by the determinant of the quantities}
\[\begin{array}{llll} (\alpha)_0&(\alpha)_1&\ldots&(\alpha)_{m-1}, \\ q_0&q_1&\ldots&q_{m-1}, \\ r_0&r_1&\ldots&r_{m-1}, \\ \hdotsfor{4}, \\ s_0&s_1&\ldots&s_{m-1}, \end{array}\]
\emph{will have norm one.}

I have also found \emph{that it is enough to find the system of substitutions that reduce the form \(\Phi\) over a finite range of the quantities \(A\) and \(K\), since the substitutions corresponding to all other values of these same quantities can be deduced from those.}

We deduce from this that we can find all the solutions of the equation
\[\text{Norm }\varphi(\alpha)=1\]
from a \emph{limited} number of them suitably chosen, but other considerations lead to the same consequence. I will indicate them, keeping to the particular case that first brought them to my notice.

Let \(\alpha\) denote the real root and \(\beta\) and \(\gamma\) the two imaginary roots of the equation of the third degree with integral coefficients
\[x^3+Ax^2+Bx+C=0.\]
Let \(\varphi\) and \(\psi\) also be two complex units of the form
\[x+\alpha y+\alpha^2z\]
and I say \emph{that these two units give rise to a third of which they are both integral powers.}

Indeed, put
\[\Phi=\varphi^m\psi^n,\quad \Psi=\varphi^{m_0}\psi^{n_0}\]
where \(m\), \(n\), \(m_0\), \(n_0\) are four integers such that
\[mn_0-nm_0=1\]
and conversely we will have
\[\varphi=\Phi^{n_0}\Psi^{-n},\quad \psi=\Psi^m\Phi^{-m_0}.\]
One of two things must happen. Either we will be able to make, for example, \(\Phi=1\), and the theorem is proved, or at least we will have \(\Phi=\psi^{\frac{\varepsilon}{n}}\), with \(\varepsilon\) \NFolio{HM50}{155}less than one and \(n\) able to take infinitely many different values. Now since we always have norm \(\Phi=1\), we should conclude that there are infinitely many solutions of this equation in which the value of the real complex unit and the analytic modulus of the two conjugate imaginary units would be as close to the number 1 as we please, which is absurd.

A method very like this has led me to prove that in the case of \emph{three real roots} all the units are products of powers of \emph{two} of them which cannot both be reduced to integral powers of a third, and it does not seem to me difficult to extend the same considerations to the most general case.

\ShortRule
\Head{\HeadMark{2-h228}{Fourth Letter}Fourth Letter.}
The last letter I had the honor of writing to you had scarcely gone off when Mr. Liouville showed me a note from the \emph{Comptes rendus} of your Academy in which you treat the reduction of quadratic forms with integral coefficients from a point of view that would never have occurred to me and that interested me very much. The very graceful result you reach by so simple a method led me to ask whether for this new type of reduced form it was still possible to find \emph{bounds for the coefficients depending only on the determinant.}

In particular I have considered the definite ternary forms
\[f=ax^2+a'y^2+a''z^2+2byz+2b'xz+2b''xy\]
in which, following the principle of your method, we must put, for example,
\[x=\frac{b}{\omega}\xi+\beta\eta,\quad y=-\frac{b'}{\omega}\xi+\beta'\eta\]
where \(\omega\) denotes the greatest common divisor of \(b\) and \(b'\), determined by the equation
\[\omega=b\beta'+b'\beta.\]
\NFolio{HM50}{156}In this way we get the transformed form
\[\mathfrak{A}\xi^2+\mathfrak{A}'\eta^2+a''z^2+2\mathfrak{B}\xi\eta+2\omega\eta z\]
in which one of the products of two different indeterminates has disappeared.

Now \emph{if we can bound the coefficients of the given form by means of the determinant} \(D\), \emph{we can do the same for the coefficients of the transformed form.} In particular we can write \(\mathfrak{A}\) as
\[\mathfrak{A}=\frac{1}{\omega^2}(ab^2+a'b'^2-2bb'b'')=\frac{1}{\omega^2}(aa'a''-a''b''^2-D)\]
hence
\[\mathfrak{A}<\frac{aa'a''}{\omega^2}.\]
Now we may next suppose
\[2\mathfrak{B}<\mathfrak{A}\]
by choosing \(\beta\) and \(\beta'\) suitably in the equation
\[\omega=b\beta'+\beta b'\]
or, what comes to much the same thing, by changing \(\xi\) into \(\xi+m\eta\) in the transformed form. As for the bound on the last coefficient \(\mathfrak{A}'\), we can draw it from the equation
\[\mathfrak{A}\mathfrak{A}'-\mathfrak{B}^2=aa'-b''^2.\]

On returning to the first considerations that long ago gave me a glimpse of the importance of finding the minimum of forms in any number of variables, I was led to present in the following way the ideas you were the first to put forward on the impossibility of certain periodic functions.

For functions of a single variable let
\[a+b\sqrt{-1},\quad a'+b'\sqrt{-1},\quad a''+b''\sqrt{-1}\]
be any three indices of periodicity. I consider the definite ternary form
\[f=(ax+a'y+a''z)^2+(bx+b'y+b''z)^2+\frac{z^2}{\Delta^2}\]
whose determinant is
\[D=\left(\frac{ab'-ba'}{\Delta}\right)^2.\]
\NFolio{HM50}{157}If \(ab'-ba'\) does not vanish and the two equations
\[ax+a'y+a''z=0,\quad bx+b'y+b''z=0\]
cannot be satisfied by integral values of \(x\), \(y\) and \(z\), the function will be impossible. For since we can always arrange, for any value of \(\Delta\), that
\[f<\sqrt[3]{2D}\]
and \emph{a fortiori}
\[(ax+a'y+a''z)^2+(bx+b'y+b''z)^2<\sqrt[3]{2D}\]
we should deduce from the given indices a period whose absolute value would be infinitely small. But this conclusion no longer holds if \(ab'-ba'=0\). I then consider the binary form
\[f=(ax+a'y)^2+(bx+b'y)^2+\frac{y^2}{\Delta^2}\]
whose determinant, on the assumption we have made, turns out to be
\[D=\frac{a^2+b^2}{\Delta^2}.\]
Now it is easy to prove \emph{that when \(ab'-ba'=0\)} we cannot admit even the two periods
\[a+b\sqrt{-1}\quad\text{ and }\quad a'+b'\sqrt{-1}\]
if we suppose them irreducible, that is, if the equations
\[ax+a'y=0,\quad bx+b'y=0\]
cannot hold in integers. Indeed, for every value of \(\Delta\) we can arrange that
\[f<\sqrt{\frac{4}{3}D}\]
and \emph{a fortiori}
\[(ax+a'y)^2+(bx+b'y)^2<\sqrt{\frac{4}{3}D}\]
which leads once again to an infinitely small period.

The functions of several variables with coexisting periods that you were the first to introduce into analysis can be treated by the same principles.

\NFolio{HM50}{158}Let
\[a_i+b_i\sqrt{-1},\quad c_i+d_i\sqrt{-1},\quad \ldots,\quad k_i+l_i\sqrt{-1}\]
be \(n\) simultaneous indices of periodicity corresponding in turn to the variables
\[x,\quad y,\quad \ldots,\quad u\]
in a function such as \(\mathfrak{F}(x,\penalty300 y,\penalty300 \ldots,\penalty300 u)\). I say \emph{that if the number of these groups of indices, supposed irreducible, exceeds \(2n\), the proposed function will be impossible in the sense that we will be forced to admit a group of infinitely small simultaneous indices.}

If for short we put
\[\begin{aligned}\mathfrak{A}&=a_1x_1+a_2x_2+\ldots+a_{2n+1}x_{2n+1},\\ \mathfrak{B}&=b_1x_1+b_2x_2+\ldots+b_{2n+1}x_{2n+1},\\ \hdotsfor{2},\\ \mathfrak{K}&=k_1x_1+k_2x_2+\ldots+k_{2n+1}x_{2n+1},\\ \mathfrak{L}&=l_1x_1+l_2x_2+\ldots+l_{2n+1}x_{2n+1},\end{aligned}\]
the determinant \(D\) of the form
\[f=\mathfrak{A}^2+\mathfrak{B}^2+\ldots+\mathfrak{K}^2+\mathfrak{L}^2+\frac{x_{2n+1}^2}{\Delta^2}\]
will be, as we easily find,
\[D=\frac{1}{\Delta^2}\text{ det. }\left\{\begin{matrix}a_1&b_1&\ldots&k_1&l_1\\ a_2&b_2&\ldots&k_2&l_2\\ \ldots&\ldots&\ldots&\ldots&\ldots\\ a_{2n}&b_{2n}&\ldots&k_{2n}&l_{2n}\end{matrix}\right\}^2\]
and the conclusion I wished to reach follows, as before, from the relation
\[f<\left(\frac{4}{3}\right)^n\sqrt[2n+1]{D}\]
which we can always satisfy however large \(\Delta\) may be.

If we suppose the determinant that enters into the expression for \(D\) to vanish, the proof no longer applies, but the proposition holds just the same, and we thus get the first term of a series of new cases of impossibility. Here are the analytical conditions for them.

\NFolio{HM50}{159}For brevity put
\[\begin{aligned}\mathfrak{A}_i&=a_1x_1+a_2x_2+\ldots+a_{2n+1-i}x_{2n+1-i},\\ \mathfrak{B}_i&=b_1x_1+b_2x_2+\ldots+b_{2n+1-i}x_{2n+1-i},\\ \hdotsfor{2},\\ \mathfrak{K}_i&=k_1x_1+k_2x_2+\ldots+k_{2n+1-i}x_{2n+1-i},\\ \mathfrak{L}_i&=l_1x_1+l_2x_2+\ldots+l_{2n+1-i}x_{2n+1-i},\end{aligned}\]
and let \(D_i\) be the determinant of the form
\[f_i=\mathfrak{A}_i^2+\mathfrak{B}_i^2+\ldots+\mathfrak{K}_i^2+\mathfrak{L}_i^2+\frac{x_{2n+1-i}^2}{\Delta^2}.\]
If we suppose \(D_{i-1}\) to vanish, we find that \(\Delta^2D_i\) is the sum of the squares of all the determinants we can form from the array
\[\begin{matrix}a_1,&b_1,&\ldots,&k_1,&l_1,\\ a_2,&b_2,&\ldots,&k_2,&l_2,\\ \ldots,&\ldots,&\ldots,&\ldots,&\ldots,\\ a_{2n-i},&b_{2n-i},&\ldots,&k_{2n-i},&l_{2n-i},\end{matrix}\]
by taking any \(2n-i\) columns. Now any periodic function of \(n\) variables will be impossible if, given \(2n-i\) groups of irreducible simultaneous periods, namely
\[\left\{a_\mu+b_\mu\sqrt{-1},\ c_\mu+d_\mu\sqrt{-1},\ \ldots,\ k_\mu+l_\mu\sqrt{-1}\right\}_{\mu=1}^{\mu=2n-i}\]
the determinant \(D_i\) of the form \(f_i\) constructed with these indices vanishes. Indeed, we will arrive at a system of infinitely small simultaneous periods by taking in the series of forms
\[f_{i+1},\quad f_{i+2},\quad \ldots,\quad f_{2n-1}\]
the first whose determinant does not vanish. The last, in any event, has a nonvanishing determinant, for we easily find
\[D_{2n-1}=\frac{1}{\Delta^2}(a_1^2+b_1^2+\ldots+k_1^2+l_1^2).\]

The analysis I have just used applies to a very different question, \emph{to the theory of the most general complex units}, and gives the following theorem:

\emph{Let \(m'\) be the number of real roots and of} pairs \emph{of imaginary roots of an irreducible equation with} \NFolio{HM50}{160}\emph{integral coefficients, the first coefficient being one. If we take any \(m'\) complex units formed with the roots of this equation, we can always express them as products of integral powers, positive or negative, of \(m'-1\) others suitably chosen}\Fn{The complete theorem, namely \emph{that in every case there actually are \(m'-1\) independent complex units and we can represent all the others by products of their powers}, is one of the most important but also one of the thorniest in the science of numbers. Mr. Lejeune-Dirichlet gave a rigorous proof of this theorem in the \emph{Comptes rendus mensuels de l'Académie de Berlin} of March 30, 1846. \emph{See} also those of October 1841 and April 1842, and a letter from the same author to Mr. Liouville. (\emph{Journal de Mathématiques}, vol. V, 1840.) \Name{Jacobi.}}.

Let us denote the real roots of the given equation by
\[\alpha_1,\quad \alpha_2,\quad \ldots,\quad \alpha_n\]
and the various pairs of its imaginary roots by
\[\beta_1,\gamma_1;\quad \beta_2,\gamma_2;\quad \ldots;\quad \beta_{n'},\gamma_{n'}.\]
If again
\[\varphi_i(\alpha)=a_i+\alpha b_i+\alpha^2c_i+\ldots+\alpha^{m-1}l_i\]
is any complex unit and we put
\[\begin{gathered}\log\varphi_i^2(\alpha)=(\alpha)_i,\\ \log\varphi_i(\beta)\varphi_i(\gamma)=(\beta,\gamma)_i,\\ \begin{aligned}F(\alpha)&=x_1(\alpha)_1+x_2(\alpha)_2+\ldots+x_{m'}(\alpha)_{m'},\\ F(\beta,\gamma)&=x_1(\beta,\gamma)_1+x_2(\beta,\gamma)_2+\ldots+x_{m'}(\beta,\gamma)_{m'};\end{aligned}\end{gathered}\]
I say that we can always find for \(x_1\), \(x_2\), \(\ldots\), \(x_{m'}\) a set of integral values, positive or negative, such that we have
\[\EqKey{en-eq-241-1}F(\alpha)=0\quad\text{ or }\quad\varphi_1^{2x_1}(\alpha)\varphi_2^{2x_2}(\alpha)\ldots\varphi_{m'}^{2x_{m'}}(\alpha)=1.\tag{1}\]
This condition, moreover, will necessarily hold at once for all the roots, real or imaginary, since by hypothesis they belong to an irreducible equation.

Suppose indeed that equation \Go{en-eq-241-1}{(1)} is impossible, and let us see what consequences will follow.

\NFolio{HM50}{161}First of all, two distinct sets of integral values of the indeterminates \(x_1\), \(x_2\), \(\ldots\), \(x_{m'}\) will never give the same value of \(F(\alpha)\). For if, for example, we had
\[x_1(\alpha)_1+x_2(\alpha)_2+\ldots+x_{m'}(\alpha)_{m'}=y_1(\alpha)_1+y_2(\alpha)_2+\ldots+y_{m'}(\alpha)_{m'}\]
we should deduce
\[(x_1-y_1)(\alpha)_1+(x_2-y_2)(\alpha)_2+\ldots+(x_{m'}-y_{m'})(\alpha)_{m'}=0\]
that is, a solution of equation \Go{en-eq-241-1}{(1)}, contrary to our hypothesis.

I now consider the quadratic form
\[\begin{aligned}\mathbf{F}=F^2(\beta_1,\gamma_1)&+F^2(\beta_2,\gamma_2)+\ldots+F^2(\beta_{n'},\ \gamma_{n'})\\ &+F^2(\alpha_1)+F^2(\alpha_2)+\ldots+F^2(\alpha_{n-1})+\frac{x_{m'}^2}{\Delta^2},\end{aligned}\]
whose determinant is
\[D=\frac{1}{\Delta^2}\text{ det. }\left\{\begin{matrix}(\alpha_1)_1&(\alpha_1)_2&\ldots&(\alpha_1)_{m'-1}\\ (\alpha_2)_1&(\alpha_2)_2&\ldots&(\alpha_2)_{m'-1}\\ \ldots&\ldots&\ldots&\ldots\\ (\alpha_{n-1})_1&(\alpha_{n-1})_2&\ldots&(\alpha_{n-1})_{m'-1}\\ (\beta_1,\gamma_1)_1&(\beta_1,\gamma_1)_2&\ldots&(\beta_1,\gamma_1)_{m'-1}\\ (\beta_2,\gamma_2)_1&(\beta_2,\gamma_2)_2&\ldots&(\beta_2,\gamma_2)_{m'-1}\\ \ldots&\ldots&\ldots&\ldots\\ (\beta_{n'},\gamma_{n'})_1&(\beta_{n'},\gamma_{n'})_2&\ldots&(\beta_{n'},\gamma_{n'})_{m'-1}\end{matrix}\right\}^2\]
and I will suppose at first that it differs from zero.

In this case, if I seek the minima of the form \(\mathbf{F}\) for values of \(\Delta\) increasing indefinitely, it is clear that if I put
\[F(\alpha)=\log\Phi^2(\alpha)\]
and consequently
\[F(\beta,\gamma)=\log\Phi(\beta)\Phi(\gamma)\]
I will find infinitely many complex units \(\Phi(\alpha)\), all distinct by the observation made above. Both their real and their imaginary values will be as near one in absolute value as we please. Now in this way we should have \(m'\) homogeneous linear functions in \(m'\) integral indeterminates capable of taking infinitely many unequal \NFolio{HM50}{162}numerical values lying in a bounded interval, which is absurd.

Thus when the determinant \(D\) differs from zero we can find an integral solution of the equation
\[x_1(\alpha)_1+x_2(\alpha)_2+\ldots+x_{m'}(\alpha)_{m'}=0.\]
I now put
\[\begin{aligned}y_1(\alpha)_1+y_2(\alpha)_2+\ldots+y_{m'}(\alpha)_{m'}&=\log Y^2(\alpha),\\ z_1(\alpha)_1+z_2(\alpha)_2+\ldots+z_{m'}(\alpha)_{m'}&=\log Z(\alpha),\\ \hdotsfor{2},\\ v_1(\alpha)_1+v_2(\alpha)_2+\ldots+v_{m'}(\alpha)_{m'}&=\log V(\alpha),\end{aligned}\]
choosing the integers \(y\), \(z\), \(\ldots\), \(v\) so that the determinant of these linear equations together with the preceding one is unity. Clearly we will be able to deduce expressions for the \(m'\) units \(\varphi_i(\alpha)\) as products of integral powers of \(Y(\alpha)\), \(Z(\alpha)\), \(\ldots\), \(V(\alpha)\), which represent other complex units, only \(m'-1\) in number.

It remains for me to examine the case in which we suppose the determinant of the form \(\mathbf{F}\) to vanish. Then let
\[\begin{aligned}F_i(\alpha)&=x_1(\alpha)_1+x_2(\alpha)_2+\ldots+x_{m'-i}(\alpha)_{m'-i},\\ F_i(\beta,\gamma)&=x_1(\beta,\gamma)_1+x_2(\beta,\gamma)_2+\ldots+x_{m'-i}(\beta,\gamma)_{m'-i},\end{aligned}\]
and let \(D_i\) be the determinant of the form
\[\begin{aligned}\mathbf{F}_i=F_i^2(\beta_1,\gamma_1)&+F_i^2(\beta_2,\gamma_2)+\ldots+F_i^2(\beta_{n'},\gamma_{n'})\\ &+F_i^2(\alpha_1)+F_i^2(\alpha_2)+\ldots+F_i^2(\alpha_{n-1})+\frac{x_{m'-i}^2}{\Delta^2}.\end{aligned}\]
If we suppose \(D_{i-1}\) to vanish we find, just as before, that \(\Delta^2D_i\) is the sum of the squares of the various determinants we can form from the array
\[\begin{matrix}(\alpha_1)_1&(\alpha_2)_1&\ldots&(\alpha_{n-1})_1&(\beta_1,\gamma_1)_1&(\beta_2,\gamma_2)_1&\ldots&(\beta_{n'},\gamma_{n'})_1\\ (\alpha_1)_2&(\alpha_2)_2&\ldots&(\alpha_{n-1})_2&(\beta_1,\gamma_1)_2&(\beta_2,\gamma_2)_2&\ldots&(\beta_{n'},\gamma_{n'})_2\\ \ldots&\ldots&\ldots&\ldots&\ldots&\ldots&\ldots&\ldots\\ (\alpha_1)_{m'-1-i}&(\alpha_2)_{m'-1-i}&\ldots&(\alpha_{n-1})_{m'-1-i}&(\beta_1,\gamma_1)_{m'-1-i}&(\beta_2,\gamma_2)_{m'-1-i}&\ldots&(\beta_{n'},\gamma_{n'})_{m'-1-i},\end{matrix}\]
by taking \(m'-1-i\) columns. If, then, in the series of forms
\[\mathbf{F}_1,\quad \mathbf{F}_2,\quad \ldots,\quad \mathbf{F}_{m'-2}\]
\NFolio{HM50}{163}we take the first whose determinant does not vanish [and the last is always such a form\Fn{We should have to except the case in which the complex units in question had their analytic moduli equal to one. E. P.}], we will reach precisely the same results as we did just now, since the determinant \(D_i\) becomes as small as we please for sufficiently large values of \(\Delta\).

I do not know, Sir, whether these results and the method I have used are known, and in particular whether they are to be found already in the work of Mr. Kummer, to which you were kind enough to direct me. Mr. Liouville would no doubt publish it at once in his Journal if we could find a translator, and judging by what you have written me about these investigations, I for one would take great pleasure in reading them. Above all, the introduction of the complex number to which Mr. Kummer gives the name of \emph{ideal} would interest me in the very highest degree.

\emph{P. S.} When the roots from which the complex units are formed are all imaginary, expressing these units by means of a definite number of them gives rise to an essential observation, which I omitted. The analysis I used then leads us once more to single out that one of these units whose analytic modulus is \emph{one}, if indeed there are any. This, incidentally, is the very result I reached by quite a different route in my last letter.

\selectlanguage{english}\frenchspacing
\UnitStart{3}{No. 3}{3. Quadratic forms, I (1854)}
\Source{\emph{J.~reine angew.\ Math.} 47 (1854), pp.~313--342; \emph{\OE uvres}~I, pp.~200--233}
\PaperTitle{\NFolio{HM54}{200}On the Theory of Quadratic Forms.}
\Center{\emph{Journal de Crelle}, vol. 47.}
\Head{\HeadMark{3-h251}{First Memoir}First Memoir.}
The method I set out in an earlier article for finding all the transformations of an indefinite ternary form into itself requires, as an essential element of the analysis, that we know the systems of integers that make the adjoint form positive. The very nature of such a condition makes it quite clear that the expressions for the \emph{similar} transformations of an indefinite form must involve an \emph{infinite} number of arbitrary integers. The considerations we will develop here will even show that it is possible to write the transformation formulas in such a way that an infinite number of indeterminate integers appear explicitly. We stress this point because it seems to us characteristic of the theory of quadratic forms. Other forms, indeed, will likewise give rise to infinitely many similar substitutions, but all these substitutions can be expressed in terms of an essentially bounded number of arbitrary integers. Such are the forms of degree \(n\) decomposable into \(n\) linear factors, for which we have the following proposition:

\emph{Let \(a\) be the number of real linear factors, \(b\) the number of pairs of conjugate imaginary factors and \(\omega+1\) the sum of these numbers. All the similar substitutions will be given symbolically by the formula}
\[S_1^{m_1}S_2^{m_2}S_3^{m_3}\ldots S_\omega^{m_\omega}\]
\NFolio{HM54}{201}\emph{where \(m_1\), \(m_2\), \(\ldots\) are arbitrary integers and \(S_1\), \(S_2\), \(\ldots\) are \(\omega\) substitutions, none of which can be expressed as a product of powers of the others.}

We can also prove that for these forms, if \(S\) and \(T\) denote any two similar substitutions, we always have
\[ST=TS.\]

In the theory of indefinite ternary forms, on the contrary, such a relation holds only when \(S\) and \(T\) are powers of the same substitution, in which case the relation holds automatically. We recall too that knowing one similar transformation of a ternary quadratic form does not completely determine the form, so that a given substitution transforms infinitely many distinct ternary forms into themselves. The following theorem will show, in contrast, how a form decomposable into linear factors is determined up to a constant factor when we are given one of its transformations into itself.

Denote this substitution by \(\Sigma\), and imagine forming \(\Sigma^2\), \(\Sigma^3\), \(\ldots\), \(\Sigma^i\), using this notation for the same substitution taken \(2\), \(3\), \(\ldots\), \(i\) times in succession. To fix our ideas, suppose that the substitution \(\Sigma\) is given by the formulas
\[\begin{aligned}x&=aX+a'Y+\ldots+a^{(n-1)}U,\\ y&=bX+b'Y+\ldots+b^{(n-1)}U,\\ \hdotsfor{2},\\ u&=kX+k'Y+\ldots+k^{(n-1)}U,\end{aligned}\]
and the substitution \(\Sigma^i\) by the following formulas
\[\begin{aligned}x_i&=a_iX+a_i'Y+\ldots+a_i^{(n-1)}U,\\ y_i&=b_iX+b_i'Y+\ldots+b_i^{(n-1)}U,\\ \hdotsfor{2},\\ u_i&=k_iX+k_i'Y+\ldots+k_i^{(n-1)}U.\end{aligned}\]
If we form the determinant of the system
\[\begin{vmatrix}X&Y&\ldots&U\\ x&y&\ldots&u\\ x_2&y_2&\ldots&u_2\\ \ldots&\ldots&\ldots&\ldots\\ x_{n-1}&y_{n-1}&\ldots&u_{n-1}\end{vmatrix}\]
\NFolio{HM54}{202}we will have, up to a numerical factor, the form in \(X\), \(Y\), \(\ldots\), \(U\) that is decomposable into linear factors and that the substitution \(\Sigma\) transforms into itself. I leave the proof of these theorems on the form decomposable into factors for another occasion in the near future. The last requires that no power of the substitution \(\Sigma\) give the identity substitution
\[x=X,\quad y=Y,\quad \ldots,\quad u=U.\]

These examples of the sharp distinction we must draw between the theory of quadratic forms and that of forms decomposable into factors, when it comes to finding similar substitutions, add still further, it seems to me, to the interest of the difficult question we have taken up in the case of ternary forms. By confining ourselves at first, so to speak, to the algebraic point of view, we are led to several theorems which have seemed to us of interest and which we will set out in detail. We will then develop further the arithmetic considerations we have already presented in our first article.

\ShortRule
\Head{\HeadMark{3-h259}{Part One. I}Part One.\NL I.}
The analysis I gave earlier in the \emph{Journal de Crelle} expresses all the substitutions that transform a ternary quadratic form into itself in the following way, by means of three indeterminates \(\lambda\), \(\mu\), \(\nu\). Keeping the same notation, put
\[\begin{aligned}f&=ax^2+a'y^2+a''z^2+2byz+2b'xz+2b''xy=\begin{pmatrix}a,&a',&a''\\ b,&b',&b''\end{pmatrix},\\ \Delta&=ab^2+a'b'^2+a''b''^2-2bb'b''-aa'a'',\end{aligned}\]
and denote the adjoint form by
\[g=\begin{pmatrix}b^2-a'a'',&b'^2-aa'',&b''^2-aa'\\ ab-b'b'',&a'b'-bb'',&a''b''-bb'\end{pmatrix}.\]
We will often need the value of \(g\) when we \NFolio{HM54}{203}put \(\lambda\), \(\mu\), \(\nu\) for the first, second and third indeterminates. We will denote it by \(\gamma\), so that
\[\gamma=g(\lambda,\mu,\nu)\]
and finally we put
\[\Pi=\lambda X+\mu Y+\nu Z.\]

We will then have identically
\[f(x,y,z)=f(X,Y,Z)\]
if we take
\[\EqKey{en-eq-261-1}\left\{\begin{aligned}(1-\gamma)x&=(1+\gamma)X+\mu\frac{df}{dZ}-\nu\frac{df}{dY}-\frac{d\gamma}{d\lambda}\Pi,\\ (1-\gamma)y&=(1+\gamma)Y+\nu\frac{df}{dX}-\lambda\frac{df}{dZ}-\frac{d\gamma}{d\mu}\Pi,\\ (1-\gamma)z&=(1+\gamma)Z+\lambda\frac{df}{dY}-\mu\frac{df}{dX}-\frac{d\gamma}{d\nu}\Pi.\end{aligned}\right.\tag{1}\]
We can prove this directly as follows:

Let us first deduce from formulas \Go{en-eq-261-1}{(1)} the values of the three linear functions \(\frac{df}{dx}\), \(\frac{df}{dy}\), \(\frac{df}{dz}\). We will readily find
\[\EqKey{en-eq-262-2}\left\{\begin{aligned}(1-\gamma)\frac{df}{dx}&=(1+\gamma)\frac{df}{dX}+2\left(Y\frac{d\gamma}{d\nu}-Z\frac{d\gamma}{d\mu}\right)-4\lambda\Delta\Pi,\\ (1-\gamma)\frac{df}{dy}&=(1+\gamma)\frac{df}{dY}+2\left(Z\frac{d\gamma}{d\lambda}-X\frac{d\gamma}{d\nu}\right)-4\mu\Delta\Pi,\\ (1-\gamma)\frac{df}{dz}&=(1+\gamma)\frac{df}{dZ}+2\left(X\frac{d\gamma}{d\mu}-Y\frac{d\gamma}{d\lambda}\right)-4\nu\Delta\Pi,\end{aligned}\right.\tag{2}\]
and from this we will deduce the identity
\[(1-\gamma)^2\left(x\frac{df}{dx}+y\frac{df}{dy}+z\frac{df}{dz}\right)=(1-\gamma)^2\left(X\frac{df}{dX}+Y\frac{df}{dY}+Z\frac{df}{dZ}\right).\]
To this end we multiply the corresponding sides of the first equations of \Go{en-eq-261-1}{(1)} and \Go{en-eq-262-2}{(2)} and arrange the various terms of the product as follows
\[\begin{aligned}(1-\gamma)^2x\frac{df}{dx}=2(1+\gamma)X&\left(Y\frac{d\gamma}{d\nu}-Z\frac{d\gamma}{d\mu}\right)+(1+\gamma)\frac{df}{dX}\left(\mu\frac{df}{dZ}-\nu\frac{df}{dY}\right)\\ &-4\lambda\Pi\Delta\left(\mu\frac{df}{dZ}-\nu\frac{df}{dY}\right)-2\frac{d\gamma}{d\lambda}\Pi\left(Y\frac{d\gamma}{d\nu}-Z\frac{d\gamma}{d\mu}\right)\\ &+(1+\gamma)^2X\frac{df}{dX}+2\left(\mu\frac{df}{dZ}-\nu\frac{df}{dY}\right)\left(Y\frac{d\gamma}{d\nu}-Z\frac{d\gamma}{d\mu}\right)\\ &+4\lambda\frac{d\gamma}{d\lambda}\Delta\Pi^2-4(1+\gamma)\Delta\lambda X\Pi-(1+\gamma)\frac{d\gamma}{d\lambda}\frac{df}{dX}\Pi,\end{aligned}\]
\NFolio{HM54}{204}and we suppose the same done for the products
\[(1-\gamma)^2y\frac{df}{dy},\quad (1-\gamma)^2z\frac{df}{dz}.\]

Now when we add the corresponding sides of the equations so formed, we will see several partial sums of terms appear, all very easy to evaluate. Let us begin with the first term displayed in \((1-\gamma)^2x\frac{df}{dx}\), namely
\[2(1+\gamma)X\left(Y\frac{d\gamma}{d\nu}-Z\frac{d\gamma}{d\mu}\right)\]
its counterparts in the values of
\[(1-\gamma)^2y\frac{df}{dy}\quad\text{ and }\quad(1-\gamma)^2z\frac{df}{dz}\]
will be
\[2(1+\gamma)Y\left(Z\frac{d\gamma}{d\lambda}-X\frac{d\gamma}{d\nu}\right)\quad\text{ and }\quad 2(1+\gamma)Z\left(X\frac{d\gamma}{d\mu}-Y\frac{d\gamma}{d\lambda}\right)\]
and the sum of the three, which we will denote by putting the sign \(\Sigma\) before the first term, can obviously be expressed as a determinant of three columns, so that we have
\[\Sigma2(1+\gamma)X\left(Y\frac{d\gamma}{d\nu}-Z\frac{d\gamma}{d\mu}\right)=2(1+\gamma)\begin{vmatrix}X,&X,&\frac{d\gamma}{d\lambda}\\[7pt] Y,&Y,&\frac{d\gamma}{d\mu}\\[7pt] Z,&Z,&\frac{d\gamma}{d\nu}\end{vmatrix}=0\]
since two columns of the determinant are identical. Now in the same way we will find
\[\Sigma(1+\gamma)\frac{df}{dX}\left(\mu\frac{df}{dZ}-\nu\frac{df}{dY}\right)=(1+\gamma)\begin{vmatrix}\frac{df}{dX},&\frac{df}{dX},&\lambda\\[7pt] \frac{df}{dY},&\frac{df}{dY},&\mu\\[7pt] \frac{df}{dZ},&\frac{df}{dZ},&\nu\end{vmatrix}=0\]
\[\Sigma4\lambda\Pi\Delta\left(\mu\frac{df}{dZ}-\nu\frac{df}{dY}\right)=4\Pi\Delta\begin{vmatrix}\lambda,&\lambda,&\frac{df}{dX}\\[7pt] \mu,&\mu,&\frac{df}{dY}\\[7pt] \nu,&\nu,&\frac{df}{dZ}\end{vmatrix}=0\]
\NFolio{HM54}{205}and
\[\Sigma\Pi\frac{d\gamma}{d\lambda}\left(Y\frac{d\gamma}{d\nu}-Z\frac{d\gamma}{d\mu}\right)=\Pi\begin{vmatrix}\frac{d\gamma}{d\lambda},&\frac{d\gamma}{d\lambda},&X\\[7pt] \frac{d\gamma}{d\mu},&\frac{d\gamma}{d\mu},&Y\\[7pt] \frac{d\gamma}{d\nu},&\frac{d\gamma}{d\nu},&Z\end{vmatrix}=0.\]
We now have five other partial sums to evaluate, none of which vanishes. First we have
\[\Sigma(1+\gamma)^2X\frac{df}{dX}=(1+\gamma)^2\left(X\frac{df}{dX}+Y\frac{df}{dY}+Z\frac{df}{dZ}\right).\]
Next, to calculate
\[\Sigma2\left(\mu\frac{df}{dZ}-\nu\frac{df}{dY}\right)\left(Y\frac{d\gamma}{d\nu}-Z\frac{d\gamma}{d\mu}\right)\]
we will use an elementary formula in the theory of determinants which expresses a sum of products of determinants of two columns as a determinant which itself has two columns. Taking account also of the following relation, which is easy to prove,
\[\frac{d\gamma}{d\lambda}\frac{df}{dX}+\frac{d\gamma}{d\mu}\frac{df}{dY}+\frac{d\gamma}{d\nu}\frac{df}{dZ}=4\Delta(\lambda X+\mu Y+\nu Z)\]
we will find
\[\Sigma2\left(\mu\frac{df}{dZ}-\nu\frac{df}{dY}\right)\left(Y\frac{d\gamma}{d\nu}-Z\frac{d\gamma}{d\mu}\right)=8\Delta\Pi^2-4\gamma\left(X\frac{df}{dX}+Y\frac{df}{dY}+Z\frac{df}{dZ}\right)\]
lastly, we have at once
\[\begin{aligned}\Sigma4\lambda\frac{d\gamma}{d\lambda}\Delta\Pi^2&=8\gamma\Delta\Pi^2,\\ \Sigma4(1+\gamma)\Delta\lambda X\Pi&=4(1+\gamma)\Delta\Pi^2,\\ \Sigma(1+\gamma)\frac{d\gamma}{d\lambda}\frac{df}{dX}\Pi&=4(1+\gamma)\Delta\Pi^2,\end{aligned}\]
and on adding and simplifying we will finally get, as we announced,
\[(1-\gamma)^2\left(X\frac{df}{dX}+Y\frac{df}{dY}+Z\frac{df}{dZ}\right)\]
so that we have identically
\[f(x,y,z)=f(X,Y,Z).\]

\NFolio{HM54}{206}We will now give some consequences of the formulas we have just proved for the transformation of a ternary form into itself.

\Head{II.}
The first of these consequences is the theorem expressed by the equality
\[\lambda x+\mu y+\nu z=\lambda X+\mu Y+\nu Z\]
which we gave earlier. We will add the following observation:

If the substitution that transforms \(f\) into itself has determinant \(+1\) or \(-1\), there is a linear function which the same substitution reproduces unchanged or with its sign reversed, respectively.

\Head{III.}
If we collect the terms in the indeterminates \(X\), \(Y\), \(Z\) in formulas \Go{en-eq-261-1}{(1)}, so that they become
\[\begin{aligned}x&=aX+a'Y+a''Z,\\ y&=bX+b'Y+b''Z,\\ z&=cX+c'Y+c''Z,\end{aligned}\]
the roots of the cubic equation we form by equating to zero the determinant of the system
\[\begin{vmatrix}a-t&a'&a''\\ b&b'-t&b''\\ c&c'&c''-t\end{vmatrix}\]
will be
\[t=1,\quad t=\frac{1-\sqrt{\gamma}}{1+\sqrt{\gamma}},\quad t=\frac{1+\sqrt{\gamma}}{1-\sqrt{\gamma}}.\]
Thus we see that this equation is \emph{reciprocal}, as we have already said.

\NFolio{HM54}{207}\Head{\SecKey{3-i270}IV.}
On forming the expression
\[x+\frac{1}{2}\left(\nu\frac{df}{dy}-\mu\frac{df}{dz}\right)\]
we will find that it reproduces an expression of the same kind in \(X\), \(Y\), \(Z\), but with the signs of \(\mu\) and \(\nu\) changed, so that we get
\[x+\frac{1}{2}\left(\nu\frac{df}{dy}-\mu\frac{df}{dz}\right)=X-\frac{1}{2}\left(\nu\frac{df}{dY}-\mu\frac{df}{dZ}\right)\]
and similarly we will find
\[\begin{aligned}y+\frac{1}{2}\left(\lambda\frac{df}{dz}-\nu\frac{df}{dx}\right)&=Y-\frac{1}{2}\left(\lambda\frac{df}{dZ}-\nu\frac{df}{dX}\right),\\ z+\frac{1}{2}\left(\mu\frac{df}{dx}-\lambda\frac{df}{dy}\right)&=Z-\frac{1}{2}\left(\mu\frac{df}{dX}-\lambda\frac{df}{dY}\right).\end{aligned}\]

These formulas show that if we denote the substitution \Go{en-eq-261-1}{(1)} by \(S\), we can deduce \(S^{-1}\) at once from \(S\) by changing the signs of \(\lambda\), \(\mu\), \(\nu\).

\Head{\SecKey{3-i273}V.}
Let us follow \(S\) by a new substitution \(S'\) in which we put \(\lambda'\), \(\mu'\), \(\nu'\) in place of \(\lambda\), \(\mu\), \(\nu\). Since the composite substitution \(SS'\) transforms \(f\) into itself, it must have the same analytical form as \(S\) and \(S'\), and must be derivable from formulas \Go{en-eq-261-1}{(1)} on replacing \(\lambda\), \(\mu\), \(\nu\) by quantities \(\mathfrak{L}\), \(\mathfrak{M}\), \(\mathfrak{N}\) which are functions of \(\lambda\), \(\mu\), \(\nu\) and of \(\lambda'\), \(\mu'\), \(\nu'\). Now here are the expressions for these quantities:

Put
\[\begin{gathered}l=\mu\nu'-\nu\mu',\quad m=\nu\lambda'-\lambda\nu',\quad n=\lambda\mu'-\mu\lambda',\\ \begin{aligned}L&=al+b''m+b'n=\frac{1}{2}\frac{df}{dl},\\ M&=b''l+a'm+bn=\frac{1}{2}\frac{df}{dm},\\ N&=b'l+bm+a''n=\frac{1}{2}\frac{df}{dn},\end{aligned}\end{gathered}\]
and
\[\Gamma=\frac{1}{2}\left(\lambda'\frac{d\gamma}{d\lambda}+\mu'\frac{d\gamma}{d\mu}+\nu'\frac{d\gamma}{d\nu}\right)\]
\NFolio{HM54}{208}we will have
\[\begin{aligned}\mathfrak{L}&=\frac{\lambda+\lambda'+L}{1+\Gamma},\\ \mathfrak{M}&=\frac{\mu+\mu'+M}{1+\Gamma},\\ \mathfrak{N}&=\frac{\nu+\nu'+N}{1+\Gamma}.\end{aligned}\]
Thus, since the linear functions that the substitutions \(S\) and \(S'\) transform into themselves are
\[\lambda x+\mu y+\nu z\quad\text{ and }\quad\lambda'x+\mu'y+\nu'z\]
the linear function that the composite substitution \(SS'\) reproduces will be
\[\mathfrak{L}x+\mathfrak{M}y+\mathfrak{N}z\]
or, omitting the numerical factor \(\frac{1}{1+\Gamma}\),
\[(\lambda x+\mu y+\nu z)+(\lambda'x+\mu'y+\nu'z)+(Lx+My+Nz).\]
This, as we will see, can be proved directly.

In accordance with theorem \Go{en-3-i270}{(IV)}, let us define the substitution \(S\) by the equations
\[\EqKey{en-eq-276-3}\left\{\begin{aligned}x+\frac{1}{2}\left(\nu\frac{df}{dy}-\mu\frac{df}{dz}\right)&=X-\frac{1}{2}\left(\nu\frac{df}{dY}-\mu\frac{df}{dZ}\right),\\ y+\frac{1}{2}\left(\lambda\frac{df}{dz}-\nu\frac{df}{dx}\right)&=Y-\frac{1}{2}\left(\lambda\frac{df}{dZ}-\nu\frac{df}{dX}\right),\\ z+\frac{1}{2}\left(\mu\frac{df}{dx}-\lambda\frac{df}{dy}\right)&=Z-\frac{1}{2}\left(\mu\frac{df}{dX}-\lambda\frac{df}{dY}\right),\end{aligned}\right.\tag{3}\]
and the substitution \(S'\) by the analogous relations
\[\EqKey{en-eq-276-4}\left\{\begin{aligned}X+\frac{1}{2}\left(\nu'\frac{df}{dY}-\mu'\frac{df}{dZ}\right)&=U-\frac{1}{2}\left(\nu'\frac{df}{dV}-\mu'\frac{df}{dW}\right),\\ Y+\frac{1}{2}\left(\lambda'\frac{df}{dZ}-\nu'\frac{df}{dX}\right)&=V-\frac{1}{2}\left(\lambda'\frac{df}{dW}-\nu'\frac{df}{dU}\right),\\ Z+\frac{1}{2}\left(\mu'\frac{df}{dX}-\lambda'\frac{df}{dY}\right)&=W-\frac{1}{2}\left(\mu'\frac{df}{dU}-\lambda'\frac{df}{dV}\right),\end{aligned}\right.\tag{4}\]
so that we get \(SS'\) by eliminating \(X\), \(Y\), \(Z\) and expressing \(x\), \(y\), \(z\) in terms of \(U\), \(V\), \(W\).

\NFolio{HM54}{209}Next, for brevity, put
\[\begin{aligned}\pi&=\lambda x+\mu y+\nu z,&\varpi&=\lambda X+\mu Y+\nu Z,&\Pi&=\lambda U+\mu V+\nu W,\\ \pi'&=\lambda'x+\mu'y+\nu'z,&\varpi'&=\lambda'X+\mu'Y+\nu'Z,&\Pi'&=\lambda'U+\mu'V+\nu'W,\\ \varphi&=Lx+My+Nz,&\psi&=LX+MY+NZ,&\Phi&=LU+MV+NW;\end{aligned}\]
we get the relation
\[\pi'+\varphi=\varpi'-\psi\]
at once by adding equations \Go{en-eq-276-3}{(3)} after multiplying the first by \(\lambda'\), the second by \(\mu'\) and the third by \(\nu'\). If we do the same with equations \Go{en-eq-276-4}{(4)}, using \(\lambda\), \(\mu\), \(\nu\), we get
\[\varpi-\psi=\Pi+\Phi.\]
Now we have at the same time
\[\begin{aligned}\pi&=\varpi,\\ \varpi'&=\Pi';\end{aligned}\]
hence the proposed relation, namely
\[\pi+\pi'+\varphi=\Pi+\Pi'+\Phi.\]

\Head{VI.}
We can define the composite substitution \(SS'\) by three linear relations connecting \(\pi\), \(\pi'\), \(\varphi\) and \(\Pi\), \(\Pi'\), \(\Phi\). To this end put
\[\gamma'=g(\lambda',\mu',\nu')\]
and
\[\begin{aligned}(1-\gamma')\pi&=p,&(1-\gamma)\Pi'&=-P,\\ (1-\gamma)\pi'+2(1+\Gamma)\pi&=q,&(1-\gamma')\Pi+2(1+\Gamma)\Pi'&=-Q,\\ 2(\pi+\pi'+\varphi)&=r,&2(\Pi+\Pi'+\Phi)&=-R;\end{aligned}\]
we will have the following equations:
\[\begin{aligned}p&=Q-R,\\ q&=P-R,\\ r&=-R.\end{aligned}\]

Let us also note what happens when we substitute the \NFolio{HM54}{210}variables \(\pi\), \(\pi'\), \(\varphi\) for the variables \(x\), \(y\), \(z\) in the proposed ternary form. Putting first
\[\begin{aligned}\lambda x+\mu y+\nu z&=\pi,\\ \lambda'x+\mu'y+\nu'z&=\pi',\\ Lx+My+Nz&=\varphi,\end{aligned}\]
we have identically
\[f(x,y,z)f(l,m,n)=\varphi^2-\gamma'\pi^2+2\Gamma\pi\pi'-\gamma\pi'^2.\]
We will also find
\[g(x,y,z)=\Delta f(l,m,n)\zeta^2+\gamma\xi^2+2\Gamma\xi\eta+\gamma'\eta^2\]
by using the transposed substitution
\[\begin{aligned}x&=\lambda\xi+\lambda'\eta+L\zeta,\\ y&=\mu\xi+\mu'\eta+M\zeta,\\ z&=\nu\xi+\nu'\eta+N\zeta.\end{aligned}\]
Moreover, the form
\[\begin{vmatrix}\gamma,&\gamma',&\Delta f(l,m,n)\\ 0,&0,&\Gamma\end{vmatrix}\]
is the adjoint of
\[\begin{vmatrix}-\gamma',&-\gamma,&1\\ 0,&0,&\Gamma\end{vmatrix}.\]

\Head{\SecKey{3-i281}VII.}
We can present the preceding propositions from another point of view, in connection with the theory of the composition of forms. Indeed, they seem to us to offer the first examples of how to extend the theory Mr. Gauss gave for binary forms to quadratic forms in a greater number of indeterminates. Suppose that in place of formulas \Go{en-eq-261-1}{(1)} we take the following, in which we have suppressed the denominator and introduced a new indeterminate \(\rho\), so as to make them homogeneous in \(\lambda\), \(\mu\), \(\nu\), \(\rho\), namely
\[\begin{aligned}x&=(\rho^2+\gamma)X+\rho\left(\mu\frac{df}{dZ}-\nu\frac{df}{dY}\right)-\frac{d\gamma}{d\lambda}\Pi,\\ y&=(\rho^2+\gamma)Y+\rho\left(\nu\frac{df}{dX}-\lambda\frac{df}{dZ}\right)-\frac{d\gamma}{d\mu}\Pi,\\ z&=(\rho^2+\gamma)Z+\rho\left(\lambda\frac{df}{dY}-\mu\frac{df}{dX}\right)-\frac{d\gamma}{d\nu}\Pi;\end{aligned}\]
\NFolio{HM54}{211}we will have
\[f(x,y,z)=f(X,Y,Z)[\rho^2-g(\lambda,\mu,\nu)]^2.\]
Thus every ternary form is composed of itself and the square of the quaternary form \(\rho^2-g(\lambda,\mu,\nu)\). To this theorem we will add the following results, which depend on the same principles. For brevity put
\[\begin{aligned}\xi&=\mu Z-\nu Y,\\ \eta&=\nu X-\lambda Z,\\ \zeta&=\lambda Y-\mu X,\\ \mathfrak{G}&=\lambda\frac{dg}{dX}+\mu\frac{dg}{dY}+\nu\frac{dg}{dZ};\end{aligned}\]
the substitution
\[\begin{aligned}x&=(\rho^2+\gamma)X+\rho\frac{df}{d\xi}-\lambda\mathfrak{G},\\ y&=(\rho^2+\gamma)Y+\rho\frac{df}{d\eta}-\mu\mathfrak{G},\\ z&=(\rho^2+\gamma)Z+\rho\frac{df}{d\zeta}-\nu\mathfrak{G}\end{aligned}\]
will give identically
\[g(x,y,z)=g(X,Y,Z)[\rho^2-g(\lambda,\mu,\nu)]^2.\]
Let us further put
\[\begin{gathered}\mathfrak{F}=\lambda\frac{df}{dX}+\mu\frac{df}{dY}+\nu\frac{df}{dZ},\\ \varphi=f(\lambda,\mu,\nu).\end{gathered}\]
On setting
\[\begin{aligned}x&=(\varphi+\Delta\rho^2)X+\rho\frac{dg}{d\xi}-\lambda\mathfrak{F},\\ y&=(\varphi+\Delta\rho^2)Y+\rho\frac{dg}{d\eta}-\mu\mathfrak{F},\\ z&=(\varphi+\Delta\rho^2)Z+\rho\frac{dg}{d\zeta}-\nu\mathfrak{F},\end{aligned}\]
we will have
\[f(x,y,z)=f(X,Y,Z)[\Delta\rho^2-f(\lambda,\mu,\nu)]^2.\]

This last result, an immediate consequence of the preceding one, gives the general expressions for the similar substitutions of ternary forms in a new analytical guise. We can, for that matter, deduce them without difficulty from formulas \Go{en-eq-261-1}{(1)}. Finally, we will find
\[g(x,y,z)=g(X,Y,Z)[\Delta\rho^2-f(\lambda,\mu,\nu)]^2\]
\NFolio{HM54}{212}by using the substitution
\[\begin{aligned}x&=(\varphi+\Delta\rho^2)X+\rho\left(\mu\frac{dg}{dZ}-\nu\frac{dg}{dY}\right)-\frac{d\varphi}{d\lambda}\Pi,\\ y&=(\varphi+\Delta\rho^2)Y+\rho\left(\nu\frac{dg}{dX}-\lambda\frac{dg}{dZ}\right)-\frac{d\varphi}{d\mu}\Pi,\\ z&=(\varphi+\Delta\rho^2)Z+\rho\left(\lambda\frac{dg}{dY}-\mu\frac{dg}{dX}\right)-\frac{d\varphi}{d\nu}\Pi.\end{aligned}\]

\Head{\SecKey{3-i284}\HeadMark{3-h284}{VIII}VIII.}
The study of the quaternary forms whose determinant is a square that occur in the preceding theorems, namely
\[\rho^2-g(\lambda,\mu,\nu)\quad\text{ and }\quad\Delta\rho^2-f(\lambda,\mu,\nu)\]
will lead to important arithmetic ideas. In another paper we will try to go more deeply into the nature of these forms, which seem to us likely to offer a new application of Mr. Kummer's ingenious idea of \emph{ideal numbers}. They do indeed give rise to the theorems of composition we are about to state, and we can easily deduce the proof from what precedes. Put
\[\begin{aligned}\mathfrak{L}&=\lambda\rho'+\lambda'\rho+L,\\ \mathfrak{M}&=\mu\rho'+\mu'\rho+M,\\ \mathfrak{N}&=\nu\rho'+\nu'\rho+N,\\ \mathfrak{R}&=\rho\rho'+\Gamma,\end{aligned}\]
where \(L\), \(M\), \(N\), \(\Gamma\) have the meanings given in § \Go{en-3-i273}{V}. We will have identically
\[\mathfrak{R}^2-g(\mathfrak{L},\mathfrak{M},\mathfrak{N})=[\rho^2-g(\lambda,\mu,\nu)][\rho'^2-g(\lambda',\mu',\nu')].\]

In the second place, put
\[\begin{aligned}\mathfrak{L}&=\lambda\rho'+\frac{1}{2}\left(\mu'\frac{df}{d\nu}-\nu'\frac{df}{d\mu}\right)+\frac{1}{2}\frac{dg}{d\lambda'}\rho,\\ \mathfrak{M}&=\mu\rho'+\frac{1}{2}\left(\nu'\frac{df}{d\lambda}-\lambda'\frac{df}{d\nu}\right)+\frac{1}{2}\frac{dg}{d\mu'}\rho,\\ \mathfrak{N}&=\nu\rho'+\frac{1}{2}\left(\lambda'\frac{df}{d\mu}-\mu'\frac{df}{d\lambda}\right)+\frac{1}{2}\frac{dg}{d\nu'}\rho,\\ \mathfrak{R}&=\rho\rho'+\lambda\lambda'+\mu\mu'+\nu\nu';\end{aligned}\]
\NFolio{HM54}{213}we will have
\[\Delta\mathfrak{R}^2-f(\mathfrak{L},\mathfrak{M},\mathfrak{N})=[\Delta\rho^2-f(\lambda,\mu,\nu)][\rho'^2-g(\lambda',\mu',\nu')].\]

These two theorems include as special cases those of Euler and Lagrange on the product of two sums of four squares or of two functions of the form
\[x^2+ay^2+bz^2+abu^2.\]

\Head{\SecKey{3-i288}IX.}
We have already said that if \(S\) and \(S'\) denote any two similar substitutions, we can have the relation
\[SS'=S'S\]
only on the supposition that \(S\) and \(S'\) can be expressed as powers of the same substitution. We can prove this as follows:

By the theorem of § V, if we denote by \(\lambda\), \(\mu\), \(\nu\) and \(\lambda'\), \(\mu'\), \(\nu'\) the quantities that determine the substitutions \(S\) and \(S'\), respectively, and by \(\mathfrak{L}\), \(\mathfrak{M}\), \(\mathfrak{N}\) those that determine the composition of the substitutions \(S\) and \(S'\), we will have
\[\begin{aligned}\mathfrak{L}&=\frac{\lambda+\lambda'+L}{1+\Gamma},\\ \mathfrak{M}&=\frac{\mu+\mu'+M}{1+\Gamma},\\ \mathfrak{N}&=\frac{\nu+\nu'+N}{1+\Gamma}.\end{aligned}\]
Now if we simultaneously interchange \(\lambda\) and \(\lambda'\), \(\mu\) and \(\mu'\), \(\nu\) and \(\nu'\), so as to get the quantities corresponding to \(\mathfrak{L}\), \(\mathfrak{M}\), \(\mathfrak{N}\) for the substitution \(S'S\), we will find at once that these quantities differ from the preceding ones only in the signs of \(L\), \(M\), \(N\). The condition \(SS'=S'S\) therefore entails the relations
\[L=0,\quad M=0,\quad N=0\]
and consequently these
\[l=0,\quad m=0,\quad n=0\]
since the determinant of the three linear functions \(L\), \(M\), \(N\) \NFolio{HM54}{214}is necessarily different from zero. Now the values of \(l\), \(m\), \(n\) show that \(\lambda\), \(\mu\), \(\nu\) are themselves proportional to \(\lambda'\), \(\mu'\), \(\nu'\), respectively. The proposition we announced thus comes down to this:

\emph{All the similar substitutions in which \(\lambda\), \(\mu\), \(\nu\) are proportional to three constant numbers reduce to powers of a single substitution.}

To see this, observe first that the quantities \(\lambda\), \(\mu\), \(\nu\) must have \emph{rational} values if the substitution has integral coefficients. We may therefore suppose in general
\[\lambda=k\alpha,\quad \mu=k\beta,\quad \nu=k\gamma\]
where \(\alpha\), \(\beta\), \(\gamma\) are three fixed integers with no common divisor and \(k\) is an arbitrary rational factor. Now take six other numbers \(\alpha'\), \(\beta'\), \(\gamma'\) and \(\alpha''\), \(\beta''\), \(\gamma''\) such that the determinant of the system
\[\begin{vmatrix}\alpha&\beta&\gamma\\ \alpha'&\beta'&\gamma'\\ \alpha''&\beta''&\gamma''\end{vmatrix}\]
is unity. On putting
\[\begin{aligned}\alpha x+\beta y+\gamma z&=u,\\ \alpha'x+\beta'y+\gamma'z&=v,\\ \alpha''x+\beta''y+\gamma''z&=w,\end{aligned}\]
the proposed ternary form \(f(x,y,z)\) will become an equivalent form, which we will denote by \(F(u,v,w)\) and whose similar substitutions we can deduce at once from those of the given form. Indeed, let \(S\) denote, in particular, the similar transformations of \(f\) in which we suppose \(\alpha\), \(\beta\), \(\gamma\) constant. With \(k\) alone varying, the corresponding similar transformations of \(F\) will be given by the symbolic formula
\[\Sigma S\Sigma^{-1}\]
where \(\Sigma\) is the substitution used above between the variables \(x\), \(y\), \(z\) and \(u\), \(v\), \(w\). Now it will be enough to prove that \(\Sigma S\Sigma^{-1}\) is of the form \(T^n\), for from the equation
\[\Sigma S\Sigma^{-1}=T^n\]
we can, as we see, easily deduce
\[S=\Sigma^{-1}T^n\Sigma=(\Sigma^{-1}T\Sigma)^n.\]

\NFolio{HM54}{215}Now, as we remarked in our first article, the similar transformations of \(F(u,v,w)\) given by the formula \(\Sigma S\Sigma^{-1}\) have this characteristic, that the linear function they reproduce is simply the variable \(u\). Thus, in applying the general formulas \Go{en-eq-261-1}{(1)} to this form \(F\), we will have to set \(\mu\) and \(\nu\) equal to zero to deduce the particular expression for the transformations \(\Sigma S\Sigma^{-1}\). We will thus find, on taking \(F(u,\penalty300 v,\penalty300 w)=\begin{pmatrix}A,\penalty300 &A',\penalty300 &A''\\ B,\penalty300 &B',\penalty300 &B''\end{pmatrix}\) and its adjoint \(=\begin{pmatrix}\mathfrak{A},\penalty300 &\mathfrak{A}',\penalty300 &\mathfrak{A}''\\ \mathfrak{B},\penalty300 &\mathfrak{B}',\penalty300 &\mathfrak{B}''\end{pmatrix}\),
\[\begin{aligned}u&=U,\\ v&=\frac{(1-2B\lambda+\mathfrak{A}\lambda^2)V-2A''\lambda W-2(B'\lambda+\mathfrak{B}''\lambda^2)U}{1-\mathfrak{A}\lambda^2},\\ w&=\frac{2A'\lambda V+(1+2B\lambda+\mathfrak{A}\lambda^2)W+2(B''\lambda-\mathfrak{B}'\lambda^2)U}{1-\mathfrak{A}\lambda^2};\end{aligned}\]
and this is the type of substitution we must bring to the form \(T^n\). To this end observe that if we set the variables \(u\) and \(U\) equal to zero in these substitutions, they must give the similar substitutions of the binary form
\[A'v^2+2Bvw+A''w^2.\]
This leads us to put
\[\frac{1+\mathfrak{A}\lambda^2}{1-\mathfrak{A}\lambda^2}=p,\quad\frac{2\lambda}{1-\mathfrak{A}\lambda^2}=q\]
where \(p\) and \(q\) satisfy the equation
\[p^2-\mathfrak{A}q^2=1.\]
Now this gives
\[\begin{aligned}u&=U,\\ v&=(p-Bq)V-A''qW-\left(B'q+\frac{(p-1)\mathfrak{B}''}{\mathfrak{A}}\right)U,\\ w&=A'qV+(p+Bq)W+\left(B''q-\frac{(p-1)\mathfrak{B}'}{\mathfrak{A}}\right)U;\end{aligned}\]
from which we deduce
\[\begin{aligned}&\mathfrak{A}w-\mathfrak{B}'u+(B''u+A'v+Bw)\sqrt{\mathfrak{A}}\\ &\quad=(p+q\sqrt{\mathfrak{A}})[\mathfrak{A}W-\mathfrak{B}'U+(B''U+A'V+BW)\sqrt{\mathfrak{A}}]\end{aligned}\]
and
\[\begin{aligned}&\mathfrak{A}w-\mathfrak{B}'u-(B''u+A'v+Bw)\sqrt{\mathfrak{A}}\\ &\quad=(p-q\sqrt{\mathfrak{A}})[\mathfrak{A}W-\mathfrak{B}'U-(B''U+A'V+BW)\sqrt{\mathfrak{A}}].\end{aligned}\]
\NFolio{HM54}{216}But we know that we can put
\[p+q\sqrt{\mathfrak{A}}=(P+Q\sqrt{\mathfrak{A}})^n\]
where the integers \(P\) and \(Q\) are the least numbers that satisfy the condition
\[P^2-\mathfrak{A}Q^2=1.\]
Since the substitution in question is thus defined by the equations
\[u=U\]
\[\begin{aligned}&\mathfrak{A}w-\mathfrak{B}'u+(B''u+A'v+Bw)\sqrt{\mathfrak{A}}\\ &\quad=(P+Q\sqrt{\mathfrak{A}})^n[\mathfrak{A}W-\mathfrak{B}'U+(B''U+A'V+BW)\sqrt{\mathfrak{A}}],\\ &\mathfrak{A}w-\mathfrak{B}'u-(B''u+A'v+Bw)\sqrt{\mathfrak{A}}\\ &\quad=(P-Q\sqrt{\mathfrak{A}})^n[\mathfrak{A}W-\mathfrak{B}'U-(B''U+A'V+BW)\sqrt{\mathfrak{A}}],\end{aligned}\]
it evidently results from taking the particular substitution for which \(n=1\) and applying it \(n\) times in succession.

\Head{X.}
We can put the general expression for similar transformations in § I into a very different analytical form if we seek to bring out the functions that reproduce themselves up to a constant factor, as we have just been led to do. We can easily do this as follows:

Let \(\lambda'\), \(\mu'\), \(\nu'\) denote three entirely arbitrary quantities, and let us use the same notation as in § V for analytical expressions of the same form, namely
\[\begin{aligned}\pi&=\lambda x+\mu y+\nu z,&\Pi&=\lambda X+\mu Y+\nu Z,\\ \pi'&=\lambda'x+\mu'y+\nu'z,&\Pi'&=\lambda'X+\mu'Y+\nu'Z,\\ \varphi&=Lx+My+Nz,&\Phi&=LX+MY+NZ;\end{aligned}\]
we will find first, on adding equations \Go{en-eq-261-1}{(1)} after multiplying them by \(\lambda'\), \(\mu'\), \(\nu'\), respectively,
\[(1-\gamma)\pi'=(1+\gamma)\Pi'-2\Phi-2\Gamma\Pi.\]

\NFolio{HM54}{217}In the second place, we will deduce the following equations from \Go{en-eq-262-2}{(2)}
\[\begin{aligned}(1-\gamma)\left(\mu\frac{df}{dz}-\nu\frac{df}{dy}\right)&=(1+\gamma)\left(\mu\frac{df}{dZ}-\nu\frac{df}{dY}\right)+4\gamma X-2\frac{d\gamma}{d\lambda}\Pi,\\ (1-\gamma)\left(\nu\frac{df}{dx}-\lambda\frac{df}{dz}\right)&=(1+\gamma)\left(\nu\frac{df}{dX}-\lambda\frac{df}{dZ}\right)+4\gamma Y-2\frac{d\gamma}{d\mu}\Pi,\\ (1-\gamma)\left(\lambda\frac{df}{dy}-\mu\frac{df}{dx}\right)&=(1+\gamma)\left(\lambda\frac{df}{dY}-\mu\frac{df}{dX}\right)+4\gamma Z-2\frac{d\gamma}{d\nu}\Pi.\end{aligned}\]
Then, on adding them after multiplying the first by \(\lambda'\), the second by \(\mu'\) and the third by \(\nu'\), we get
\[(1-\gamma)\varphi=(1+\gamma)\Phi-2\gamma\Pi'+2\Gamma\Pi.\]
Thus the introduction of the arbitrary quantities \(\lambda'\), \(\mu'\), \(\nu'\) leads us to this remarkable transformation of equations \Go{en-eq-261-1}{(1)}, namely
\[\begin{aligned}\pi&=\Pi,\\ (1-\gamma)\pi'&=-2\Gamma\Pi+(1+\gamma)\Pi'-2\Phi,\\ (1-\gamma)\varphi&=2\Gamma\Pi-2\gamma\Pi'+(1+\gamma)\Phi;\end{aligned}\]
and from it we will finally deduce the following relations, which we set out to find and which are easy to verify:
\[\begin{aligned}\pi&=\Pi,\\ \gamma\pi'-\Gamma\pi+\varphi\sqrt{\gamma}&=\frac{1-\sqrt{\gamma}}{1+\sqrt{\gamma}}(\gamma\Pi'-\Gamma\Pi+\Phi\sqrt{\gamma}),\\ \gamma\pi'-\Gamma\pi-\varphi\sqrt{\gamma}&=\frac{1+\sqrt{\gamma}}{1-\sqrt{\gamma}}(\gamma\Pi'-\Gamma\Pi-\Phi\sqrt{\gamma}).\end{aligned}\]

It is remarkable that the coefficients of the ternary form, the quantities \(\lambda\), \(\mu\), \(\nu\) which define the substitution that transforms this form into itself, and finally the entirely arbitrary quantities \(\lambda'\), \(\mu'\), \(\nu'\) now enter the coefficients of these new relations only through the two constants \(\gamma\) and \(\Gamma\).

\Head{XI.}
We deduced the theorems of composition of § \Go{en-3-i284}{VIII} for the quaternary forms
\[\rho^2-g(\lambda,\mu,\nu)\quad\text{ and }\quad\Delta\rho^2-f(\lambda,\mu,\nu)\]
from the general expressions for \NFolio{HM54}{218}the similar transformations of ternary forms. Conversely, we can derive these general expressions from the theorems of § \Go{en-3-i284}{VIII} by the following method:

Consider the product of the three factors
\[[\rho^2-g(\lambda,\mu,\nu)][\rho'^2-g(\lambda',\mu',\nu')][\rho''^2-g(\lambda'',\mu'',\nu'')]\]
written in the form
\[\mathfrak{R}^2-g(\mathfrak{L},\mathfrak{M},\mathfrak{N}).\]
To find the values of \(\mathfrak{L}\), \(\mathfrak{M}\), \(\mathfrak{N}\), \(\mathfrak{R}\) we will put
\[\delta=\begin{vmatrix}\lambda&\lambda'&\lambda''\\ \mu&\mu'&\mu''\\ \nu&\nu'&\nu''\end{vmatrix},\quad\begin{aligned}l&=\mu'\nu''-\nu'\mu'',&l'&=\mu''\nu-\nu''\mu,&l''&=\mu\nu'-\nu\mu',\\ m&=\nu'\lambda''-\lambda'\nu'',&m'&=\nu''\lambda-\lambda''\nu,&m''&=\nu\lambda'-\lambda\nu',\\ n&=\lambda'\mu''-\mu'\lambda'',&n'&=\lambda''\mu-\mu''\lambda,&n''&=\lambda\mu'-\mu\lambda';\end{aligned}\]
\[\begin{aligned}L&=\frac{1}{2}\frac{df}{dl},&L'&=\frac{1}{2}\frac{df'}{dl'},&L''&=\frac{1}{2}\frac{df''}{dl''},\\ M&=\frac{1}{2}\frac{df}{dm},&M'&=\frac{1}{2}\frac{df'}{dm'},&M''&=\frac{1}{2}\frac{df''}{dm''},\\ N&=\frac{1}{2}\frac{df}{dn},&N'&=\frac{1}{2}\frac{df'}{dn'},&N''&=\frac{1}{2}\frac{df''}{dn''};\end{aligned}\]
\[\begin{aligned}\Gamma&=\frac{1}{2}\left(\lambda''\frac{d\gamma'}{d\lambda'}+\mu''\frac{d\gamma'}{d\mu'}+\nu''\frac{d\gamma'}{d\nu'}\right),\\ \Gamma'&=\frac{1}{2}\left(\lambda\frac{d\gamma''}{d\lambda''}+\mu\frac{d\gamma''}{d\mu''}+\nu\frac{d\gamma''}{d\nu''}\right),\\ \Gamma''&=\frac{1}{2}\left(\lambda'\frac{d\gamma}{d\lambda}+\mu'\frac{d\gamma}{d\mu}+\nu'\frac{d\gamma}{d\nu}\right),\end{aligned}\]
where, for brevity, we have written
\[f,\ f',\ f'';\quad\gamma,\ \gamma',\ \gamma''\]
for
\[f(l,m,n),\ f(l',m',n'),\ f(l'',m'',n'');\quad g(\lambda,\mu,\nu),\ g(\lambda',\mu',\nu'),\ g(\lambda'',\mu'',\nu'').\]
We will then have the following expressions:
\[\begin{aligned}\mathfrak{L}&=(\rho\rho'\lambda''+\rho'\rho''\lambda+\rho''\rho\lambda')+(\rho L-\rho'L'+\rho''L'')+(\lambda\Gamma-\lambda'\Gamma'+\lambda''\Gamma''),\\ \mathfrak{M}&=(\rho\rho'\mu''+\rho'\rho''\mu+\rho''\rho\mu')+(\rho M-\rho'M'+\rho''M'')+(\mu\Gamma-\mu'\Gamma'+\mu''\Gamma''),\\ \mathfrak{N}&=(\rho\rho'\nu''+\rho'\rho''\nu+\rho''\rho\nu')+(\rho N-\rho'N'+\rho''N'')+(\nu\Gamma-\nu'\Gamma'+\nu''\Gamma''),\\ \mathfrak{R}&=(\rho\rho'\rho''+\rho\Gamma+\rho'\Gamma'+\rho''\Gamma''+\Delta\delta).\end{aligned}\]
Now put
\[\lambda''=-\lambda,\quad\mu''=-\mu,\quad\nu''=-\nu,\quad\rho''=\rho\]
\NFolio{HM54}{219}we will have
\[\begin{aligned}L&=L'',&L'&=0,\\ \Gamma&=-\Gamma'',&\Gamma'&=-g(\lambda,\mu,\nu);\end{aligned}\]
and since the determinant \(\delta\) vanishes, the value of \(\mathfrak{R}\) will become
\[\mathfrak{R}=\rho'[\rho^2-g(\lambda,\mu,\nu)].\]
The equation
\[\mathfrak{R}^2-g(\mathfrak{L},\mathfrak{M},\mathfrak{N})=[\rho^2-g(\lambda,\mu,\nu)][\rho'^2-g(\lambda',\mu',\nu')][\rho''^2-g(\lambda'',\mu'',\nu'')]\]
thus reduces to the following
\[\rho'^2[\rho^2-g(\lambda,\mu,\nu)]^2-g(\mathfrak{L},\mathfrak{M},\mathfrak{N})=[\rho^2-g(\lambda,\mu,\nu)]^2[\rho'^2-g(\lambda',\mu',\nu')]\]
and will give
\[g(\mathfrak{L},\mathfrak{M},\mathfrak{N})=g(\lambda',\mu',\nu')[\rho^2-g(\lambda,\mu,\nu)]^2\]
from which we will conclude
\[g\left(\frac{\mathfrak{L}}{\mathfrak{R}},\frac{\mathfrak{M}}{\mathfrak{R}},\frac{\mathfrak{N}}{\mathfrak{R}}\right)=g\left(\frac{\lambda'}{\rho'},\frac{\mu'}{\rho'},\frac{\nu'}{\rho'}\right).\]
Moreover, for \(\mathfrak{L}\), \(\mathfrak{M}\), \(\mathfrak{N}\) we get the following expressions
\[\begin{aligned}\mathfrak{L}&=(\rho^2+\gamma)\lambda'+2\rho L-2\lambda\Gamma'',\\ \mathfrak{M}&=(\rho^2+\gamma)\mu'+2\rho M-2\mu\Gamma'',\\ \mathfrak{N}&=(\rho^2+\gamma)\nu'+2\rho N-2\nu\Gamma'';\end{aligned}\]
so that we recover one of the theorems given in § \Go{en-3-i281}{VII}. But there is another consequence to be drawn from the preceding considerations.

Denote by \(S\), \(S'\), \(S''\) the similar transformations of the ternary form \(f\) defined by the quantities \(\frac{\lambda}{\rho}\), \(\frac{\mu}{\rho}\), \(\frac{\nu}{\rho}\), by \(\frac{\lambda'}{\rho'}\), \(\frac{\mu'}{\rho'}\), \(\frac{\nu'}{\rho'}\) and by \(\frac{\lambda''}{\rho''}\), \(\frac{\mu''}{\rho''}\), \(\frac{\nu''}{\rho''}\), respectively. The analogous quantities that will determine the composite substitution \(SS'S''\) will obviously be \(\frac{\mathfrak{L}}{\mathfrak{R}}\), \(\frac{\mathfrak{M}}{\mathfrak{R}}\), \(\frac{\mathfrak{N}}{\mathfrak{R}}\). Now the assumption made above, namely
\[\frac{\lambda''}{\rho''}=-\frac{\lambda}{\rho},\quad\frac{\mu''}{\rho''}=-\frac{\mu}{\rho},\quad\frac{\nu''}{\rho''}=-\frac{\nu}{\rho}\]
amounts to supposing the substitution \(S''\) to be the inverse of the substitution \(S\) (\emph{see} § \Go{en-3-i270}{IV}). Thus every substitution such as
\[SS'S^{-1}\]
\NFolio{HM54}{220}can be deduced from \(S'\) by replacing \(\frac{\lambda'}{\rho'}\), \(\frac{\mu'}{\rho'}\), \(\frac{\nu'}{\rho'}\) by three linear functions of these quantities which give precisely a transformation of the adjoint form into itself.

\ShortRule
\Head{\HeadMark{3-h304}{Part Two}Part Two.}
We have just summed up all that we have so far been able to draw from the algebraic study of the general formulas for the substitutions that transform any ternary form into itself. If we have dwelt at some length on these considerations, it is in the hope that further research will one day enable us to connect them with the arithmetic study of similar substitutions, which we undertook from such a different point of view when we made it depend on the continual reduction of a definite ternary form with variable parameters. To make it easier to grasp what is general in this point of view, we will bring together here the two questions of the equivalence of forms decomposable into linear factors and the equivalence of indefinite quadratic forms, treating both by the same arithmetic principle. In other memoirs we will give the proofs of the theorems we are about to state. Our chief wish at the moment is to draw the reader's attention to the fact that we apply precisely the same method to kinds of forms so different in nature.

\Head{I.}
Two forms are said to be \emph{equivalent} when we can get one of them by making a homogeneous linear substitution in the other, with integral coefficients and determinant \emph{one}. This, at least, is what we mean by \emph{arithmetic equivalence}. If we admit arbitrary quantities as coefficients of the substitution, we have the notion of what we may call \emph{algebraic equivalence}. For quadratic forms in any number \(n\) of indeterminates, and for forms of degree \(n\) decomposable into \NFolio{HM54}{221}\(n\) linear factors, this notion has one and the same very simple analytical consequence. Indeed, the forms of each kind are always algebraically equivalent, since we can reduce the former to a sum of \(n\) squares \(x_0^2+x_1^2+\ldots+x_{n-1}^2\) and the latter to a product of \(n\) variables \(x_0\), \(x_1\), \(x_2\), \(\ldots\), \(x_{n-1}\). Hence for each of these two kinds of forms there is a single \emph{invariant}, that is, a single function of the coefficients whose value for a form transformed by an algebraic substitution is its original value multiplied by a given power of the determinant of that substitution. For a quadratic form in \(n\) indeterminates \(f(x_0,\penalty300 x_1,\penalty300 \ldots,\penalty300 x_{n-1})\), we will define this invariant as the determinant of the linear system
\[\frac{1}{2}\frac{df}{dx_0},\quad\frac{1}{2}\frac{df}{dx_1},\quad\frac{1}{2}\frac{df}{dx_2},\quad\ldots,\quad\frac{1}{2}\frac{df}{dx_{n-1}}.\]

For a form decomposable into linear factors
\[F=u_0u_1u_2\ldots u_{n-1}\]
where we suppose
\[u_i=a_ix_0+b_ix_1+c_ix_2+\ldots+k_ix_{n-1}\]
we will define it as the square of the determinant of the functions
\[u_0,\quad u_1,\quad u_2,\quad\ldots,\quad u_{n-1}.\]

In both cases the invariant, which we will denote by \(\Delta\), will reappear in every transformed form multiplied by the square of the determinant of the substitution.

\Head{II.}
We can make the algebraic equivalence of two forms more specific by requiring the coefficients of the substitution to be real quantities. From this point of view there is now more than one species of each kind of form we are considering, and if we suppose their coefficients real, we have the following propositions:

1° Forms of degree \(n\) decomposable into \(n\) linear factors can be reduced by real algebraic substitutions \NFolio{HM54}{222}to \(\frac{1}{2}(n+1)\) or \(\frac{1}{2}(n+2)\) distinct types according as \(n\) is \emph{odd} or \emph{even}. One of these types is again the product \(x_0x_1\ldots x_{n-1}\) of the variables. To get the others we group the indeterminates in pairs and replace the product of the indeterminates in each pair in turn by the sum of their squares. We will call them all \emph{factorial types}, and the number of factors of a type that are sums of two squares will be the \emph{index} of that type.

2° Quadratic forms in \(n\) indeterminates can be reduced by real substitutions to \(n+1\) distinct types, one of which is the sum \(x_0^2+x_1^2+\ldots+x_{n-1}^2\) of the squares of the indeterminates. We deduce the others from it by putting the \emph{minus} sign before the square of one, two, etc., or all of the indeterminates. We will call the number of squares thus preceded by the \emph{minus} sign the \emph{index} of a quadratic type.

The proposition on the real equivalence of forms decomposable into factors comes down to the elementary notion of the real or imaginary roots of algebraic equations, and the one on quadratic forms, in the cases of three or four indeterminates, to the geometrical distinction between the various curves or surfaces of the second degree.

\Head{III.}
The preceding considerations imply this theorem, \emph{that no real substitution can make two different types identical}. They also lead us to seek the conditions a form must satisfy to be reducible to a given type. For quadratic forms Mr. Cauchy has expressed these conditions as follows. Let \(f(x_0,\penalty300 x_1,\penalty300 \ldots,\penalty300 x_{n-1})\) be the proposed form and \(\Delta_i\) the invariant of the form in \(i\) indeterminates that we get by putting
\[x_i=0,\quad x_{i+1}=0,\quad x_{i+2}=0,\quad\ldots,\quad x_{n-1}=0\]
the number of negative terms in the sequence
\[\Delta_1,\quad\frac{\Delta_2}{\Delta_1},\quad\frac{\Delta_3}{\Delta_2},\quad\ldots,\quad\frac{\Delta_n}{\Delta_{n-1}}\]
\NFolio{HM54}{223}will give at once the index of the type to which the proposed form belongs. The first term \(\Delta_1\) is the coefficient of \(x_0^2\), and we must observe that if one of the quantities \(\Delta\), say \(\Delta_i\), happens to vanish, we must count the two terms \(\frac{\Delta_i}{\Delta_{i-1}}\) and \(\frac{\Delta_{i+1}}{\Delta_i}\) as giving a \emph{plus} sign for one and a \emph{minus} sign for the other. Observe that when we apply the same rule to a transformed form of \(f\), the quantities \(\Delta_1\), \(\Delta_2\), \(\ldots\) generally all change, but in such a way that the numbers of positive and of negative terms in the new sequence are exactly the same as in the old.

\Head{IV.}
A first point of contact between the theory of forms decomposable into factors and the theory of quadratic forms is this. The characteristics of the various quadratic types, which Mr. Cauchy's method gives us so simply, suffice to distinguish the factorial types. Indeed, let
\[F=u_0u_1\ldots u_{n-1}\]
be the proposed form, \(u_i\) having the same meaning as in § I. It is easy to see that we can express the coefficients of the quadratic form
\[\varphi=\left(\frac{u_0}{a_0}\right)^2+\left(\frac{u_1}{a_1}\right)^2+\left(\frac{u_2}{a_2}\right)^2+\ldots+\left(\frac{u_{n-1}}{a_{n-1}}\right)^2\]
rationally in terms of those of \(F\). \emph{Now the factorial type of} \(F\) \emph{and the quadratic type of \(\varphi\) have precisely the same index.} Thus one determines the other. I will add the following observation:

Let \(\omega\) be any rational function of the quantities
\[\frac{b}{a},\quad\frac{c}{a},\quad\ldots,\quad\frac{k}{a}\]
and put
\[\omega_i=\theta\left(\frac{b_i}{a_i},\frac{c_i}{a_i},\ldots,\frac{k_i}{a_i}\right)\]
whatever the indeterminate \(z\) may be, we can again express the coefficients of the form
\[f=\frac{1}{z-\omega_0}\left(\frac{u_0}{a_0}\right)^2+\frac{1}{z-\omega_1}\left(\frac{u_1}{a_1}\right)^2+\frac{1}{z-\omega_2}\left(\frac{u_2}{a_2}\right)^2+\ldots+\frac{1}{z-\omega_{n-1}}\left(\frac{u_{n-1}}{a_{n-1}}\right)^2\]
\NFolio{HM54}{224}rationally in terms of those of \(F\), and the index of the quadratic type to which this new form belongs will be the index of the factorial type of \(F\) increased by the number of quantities \(\omega\) greater than \(z\). Thus the number of quantities \(\omega\) lying between two limits \(z_0\) and \(z_1\) will be determined by the difference between the index of the quadratic type \(f\) for \(z=z_0\) and the index of the quadratic type of the same form for \(z=z_1\).

\Head{\SecKey{3-i320}V.}
Let us come now to the question of the arithmetic equivalence of two forms decomposable into factors and of the similar transformations of these forms. This inquiry, which we will compare with the one concerning indefinite quadratic forms, rests on the following principles:

Denote by \(\operatorname{mod}^2u\) the square of the absolute value of any linear factor of \(F\), that is, the square of the factor itself if it is \emph{real}, or the product of the factor and its conjugate if it is \emph{imaginary}. Along with \(F\) we consider the definite quadratic form
\[\varphi=\lambda_0^2\operatorname{mod}^2u_0+\lambda_1^2\operatorname{mod}^2u_1+\lambda_2^2\operatorname{mod}^2u_2+\ldots+\lambda_{n-1}^2\operatorname{mod}^2u_{n-1}\]
where the quantities \(\lambda\) are arbitrary real indeterminates to which we will give the name of \emph{arguments}, and we will have the following propositions:

1° Suppose we calculate all the substitutions that reduce \(\varphi\) for all values of the arguments and make each of these substitutions in \(F\). We will thus get infinitely many transformed forms, and we will denote their totality by the symbol \((F)\). Now if we do the same with another form \(F'\), and if \(F\) and \(F'\) are arithmetically equivalent, \((F)\) and \((F')\) will be \emph{identical}. Here we carry out the reduction in the sense I gave it in the third of my Letters to Mr. Jacobi on the theory of numbers.

2° If we suppose the coefficients of \(F\) integral, those of the forms contained in \((F)\) will likewise be integral and will have bounds \NFolio{HM54}{225}determined by a single function of the coefficients of \(F\), namely the invariant \(\Delta\).

3° If we denote by \(\mathfrak{F}\) one of the forms of \((F)\), every similar transformation of \(\mathfrak{F}\) will be given by the arithmetic calculation of \((F)\) as we have defined it.

4° All the forms \(F\) with integral coefficients and the same invariant \(\Delta\) can be reduced to a finite number of distinct classes. An application of this last consequence, which we will indicate in a few words, leads to an important idea concerning the roots of equations with integral coefficients.

Let
\[\alpha x^n+\beta x^{n-1}+\ldots+\delta x+\varepsilon=\alpha(x-a_0)(x-a_1)\ldots(x-a_{n-1})=0\]
be an equation of degree \(n\) with integral coefficients. Denote by \(\Delta\) the polynomial in the coefficients \(\alpha\), \(\beta\), \(\ldots\) to which the English geometers have given the name of \emph{discriminant} and which we can define by the formula
\[\Delta=\alpha^{2(n-1)}(a_0-a_1)^2(a_1-a_2)^2\ldots(a_{n-2}-a_{n-1})^2\]
where the right-hand side contains the product of the squares of the differences of the roots taken two at a time. If we put
\[u_i=x_0+a_ix_1+a_i^2x_2+\ldots+a_i^{n-1}x_{n-1}\]
and consider the form
\[F=\alpha^{n-1}u_0u_1u_2\ldots u_{n-1}\]
the coefficients of this form will all be integral, and by the definition we have given, its invariant will reproduce precisely the discriminant \(\Delta\). Observing, then, that two different equations which give rise to arithmetically equivalent forms \(F\) can be reduced to one another by a rational substitution, we will arrive at this theorem:

\emph{The infinitely many numerical equations for which the discriminant has one and the same value contain only an essentially limited number of distinct irrationalities.}

\NFolio{HM54}{226}\Head{\SecKey{3-i329}VI.}
Consider now any \emph{indefinite} quadratic form in \(n\) indeterminates. This form will belong to a type of index \(i\) different from zero, so that in infinitely many ways we can find \(n\) real linear functions \(u_0\), \(u_1\), \(\ldots\), \(u_{n-1}\) such that
\[F=-u_0^2-u_1^2-\ldots-u_{i-1}^2+u_i^2+u_{i+1}^2+\ldots+u_{n-1}^2.\]

Suppose first that we know just one system of such functions. We will get all the others by putting
\[\begin{aligned}&-u_0^2-u_1^2-\ldots-u_{i-1}^2+u_i^2+u_{i+1}^2+\ldots+u_{n-1}^2\\ =&-U_0^2-U_1^2-\ldots-U_{i-1}^2+U_i^2+U_{i+1}^2+\ldots+U_{n-1}^2\end{aligned}\]
and finding the most general expression for the quantities \(U\) in terms of the quantities \(u\). This amounts to the algebraic problem of finding the similar substitutions of the quadratic type of index \(i\). Now the method I gave in my first article on ternary forms applies to forms in any number of indeterminates and will lead us to express this substitution rationally in terms of \(\frac{1}{2}n(n-1)\) arbitrary quantities\Fn{Without using my theory one could deduce these expressions from those Mr. Cayley gave for the type of index zero. See the fine memoir on skew determinants by the learned English geometer in the \emph{Journal de Crelle}.}. We will give them the name of \emph{arguments}, for we will see that they play the same part as the quantities \(\lambda\) of § \Go{en-3-i320}{V}.

Indeed, along with the given indefinite form \(F\) we consider the definite form
\[\varphi=U_0^2+U_1^2+U_2^2+\ldots+U_{n-1}^2\]
and we will have the following propositions:

1° Suppose we calculate all the substitutions that reduce \(\varphi\) for all values of the arguments and make each of these substitutions in \(F\). We will thus get infinitely many \NFolio{HM54}{227}transformed forms, and we will denote their totality by the symbol \((F)\). This done, if two forms \(F\) and \(F'\) are arithmetically equivalent, \((F)\) and \((F')\) will be identical.

2° If we suppose the coefficients of \(F\) integral, those of the forms contained in \((F)\) will likewise be integral and will have bounds determined by a single function of the coefficients of \(F\), the invariant \(\Delta\). I gave an example of such bounds for the coefficients in my first article, in the case of ternary forms.

3° If we denote by \(\mathfrak{F}\) one of the forms of \((F)\), every transformation of \(\mathfrak{F}\) into itself will be given by the arithmetic calculation of \((F)\), as we have defined it.

4° All quadratic forms with integral coefficients which belong to the same type and have the same invariant \(\Delta\) can be reduced to a finite number of distinct classes.

Since the year 1847, when I came upon the principles of the reduction of definite forms, I have tried on several occasions to find a rigorous proof of this last theorem, and it was only after much effort that I arrived at the theory we have just seen. It remains for me to show how, for binary forms of positive determinant, which are at once indefinite quadratic forms and forms decomposable into linear factors, we are led to the same result by applying the principles that relate to these two cases.

Having put
\[F=Ax^2+2Bxy+Cy^2=(ax+by)(a'x+b'y)=uu'\]
we will first have the following expression in terms of the binary quadratic type of index \emph{one}, namely
\[F=\nu^2-\nu'^2\]
on setting
\[u+u'=2\nu,\quad u-u'=2\nu'.\]
Next let
\[U=\alpha\nu+\alpha'\nu',\quad U'=\beta\nu+\beta'\nu'\]
and let us determine the constants \(\alpha\), \(\alpha'\), \(\beta\), \(\beta'\) so as to have identically
\[U^2-U'^2=\nu^2-\nu'^2.\]
\NFolio{HM54}{228}To this end we put
\[\alpha^2-\beta^2=1,\quad\alpha\alpha'-\beta\beta'=0,\quad\alpha'^2-\beta'^2=-1\]
from which we can easily deduce
\[\beta^2=\alpha'^2,\quad\beta'^2=\alpha^2.\]
Now since the definite form \(\varphi\) is
\[\varphi=U^2+U'^2=(\alpha\nu+\alpha'\nu')^2+(\beta\nu+\beta'\nu')^2\]
these relations will bring it to
\[\begin{aligned}\varphi&=(\alpha^2+\beta^2)\nu^2+2(\alpha\alpha'+\beta\beta')\nu\nu'+(\alpha'^2+\beta'^2)\nu'^2\\ &=(\alpha^2+\alpha'^2)(\nu^2+\nu'^2)+4\alpha\alpha'\nu\nu'.\end{aligned}\]
Now replacing \(\nu\) and \(\nu'\) by their values in terms of \(u\) and \(u'\), we get
\[\varphi=\frac{1}{2}(\alpha^2+\alpha'^2)(u^2+u'^2)+\alpha\alpha'(u^2-u'^2)=\frac{1}{2}(\alpha+\alpha')^2u^2+\frac{1}{2}(\alpha-\alpha')^2u'^2\]
which is precisely the definite quadratic form we should be led to, by § V, on considering \(F\) as one of the forms decomposable into linear factors. (In a separate memoir I will take up again the distribution into periods of forms of positive determinant, to complete and bring to a close on certain points what I have already said on the subject in a memoir on the introduction of continuous variables into the theory of numbers.)

\Head{VII.}
To finish our account of the principles common to these two great arithmetic theories, that of quadratic forms in any number of indeterminates and that of forms decomposable into linear factors, we will explain how to picture the continual reduction of either of the forms we denoted above by \(\varphi\). Let \(\mathfrak{F}\), \(\mathfrak{F}'\), \(\mathfrak{F}''\), \(\ldots\) be the series of forms contained in \((F)\), where \(F\) denotes either a quadratic form or a form with linear factors, and let \(S\), \(S'\), \(S''\), \(\ldots\) be the substitutions by which we derived them in turn from \(F\). \NFolio{HM54}{229}By making each of these substitutions in \(\varphi\) we will have the corresponding transformed forms \(\Phi\), \(\Phi'\), \(\Phi''\), \(\ldots\), which will be reduced for certain values of their arguments. Now for either form \(\varphi\) it is very easy to see that we can get any transformed form such as \(\Phi\) directly from \(\mathfrak{F}\), by the very rule for forming \(\varphi\) from \(F\). Now to grasp how these arithmetic operations of continual reduction follow one upon another as the arguments take on all possible values, observe that instead of always working on this same form \(\varphi\) to deduce \(\Phi\), \(\Phi'\), \(\Phi''\), \(\ldots\) in succession, we may imagine getting any one of these forms from another already reduced, by introducing into the latter the values of the arguments for which it has ceased to be reduced, and then applying to it the general method of reduction.

Now here is the origin of an important idea, which we will present first in the special case of two variable arguments. Imagine these two arguments to be the coordinates of a point in a plane referred to two fixed axes, so that to every point of the plane there corresponds a completely determined form \(\varphi\). Even without knowing anything of the analytical nature of the conditions the coefficients of a reduced form must satisfy, we can conceive of a curve separating the points of the plane for which a form \(\Phi\) is still reduced from those for which it has ceased to be so. Now, at points infinitely close to this curve, let \(\Sigma'\), \(\Sigma''\), \(\Sigma'''\), \(\ldots\) be the various substitutions we will have to use in succession to reduce \(\Phi\) anew. By the \emph{reduced forms adjacent} to \(\Phi\) we will mean the transformed forms \(\Phi'\), \(\Phi''\), \(\Phi'''\), \(\ldots\) that we get by making these substitutions in \(\Phi\). And if we call \(\mathfrak{F}\) the form of \((F)\) to which \(\Phi\) corresponds, by the \emph{forms contiguous} to \(\mathfrak{F}\) we will mean the transformed forms \(\mathfrak{F}'\), \(\mathfrak{F}''\), \(\mathfrak{F}'''\), \(\ldots\) that follow from it by the substitutions \(\Sigma'\), \(\Sigma''\), \(\Sigma'''\), \(\ldots\). In the general case consider the set of values of the arguments for which a form \(\Phi\) is reduced, but ceases to be so when they undergo an infinitely small variation. Again let \(\Sigma'\), \(\Sigma''\), \(\ldots\) denote the \emph{totality} of the substitutions that will reduce \(\Phi\) anew on this supposition of an infinitely small change in the arguments. The adjacent reduced forms \NFolio{HM54}{230}will be the transformed forms \(\Phi'\), \(\Phi''\), \(\ldots\) that follow from \(\Phi\) by the substitutions \(\Sigma'\), \(\Sigma''\), \(\ldots\), and if we call \(\mathfrak{F}\) the form corresponding to \(\Phi\) in \((F)\), the forms contiguous to it will be the transformed forms \(\mathfrak{F}'\), \(\mathfrak{F}''\), \(\ldots\) that we deduce from it by the same substitutions.

This notion of adjacent reduced forms suggests the following graphic arrangement of the arithmetic calculation for the continual reduction of \(\varphi\):

Let us use the abbreviations \(\Phi\), \(\Phi'\), \(\Phi''\), \(\ldots\) for the endless series of reduced quadratic forms, each corresponding to a form of \((F)\), and imagine making a chart of all these forms in which each is immediately surrounded by all those adjacent to it, and joined to them by as many lines. In this way any form \(\Phi\) will be joined to another \(\Phi'\) by two lines, for if \(\Phi\) has \(\Phi'\) for an adjacent form, conversely \(\Phi'\) will have \(\Phi\) for an adjacent form. Now, if on each double line we put an abbreviated indication of the substitution by which we get one of the two forms from its neighbor, we will have before us all the elements of the arithmetic calculation of which we have tried to give a clear and vivid picture.

In the chart so obtained we can also replace each reduced quadratic form by the form \(\mathfrak{F}\) corresponding to it in \((F)\), keeping all the indications of the substitutions. We will thus have an arrangement by groups of contiguous forms, whose use we will see in the proof of the following theorem.

\Head{\HeadMark{3-h345}{VIII}VIII.}
\emph{When the coefficients of the form} \(F\) \emph{are integral, whether the form is quadratic or decomposable into linear factors, there are a finite number of similar substitutions such that we can express all the transformations of this form into itself as products of powers of these substitutions.}

I say first that it is enough to prove this theorem for a particular form \(\mathfrak{F}\) of the set \((F)\). Indeed, suppose that \(F\) \NFolio{HM54}{231}is transformed into \(\mathfrak{F}\) by the substitution \(\Sigma\), and let \(S\) denote any of the similar substitutions of \(\mathfrak{F}\). As we know, all the substitutions of the same kind for \(F\) will be given by the formula \(\Sigma S\Sigma^{-1}\). Suppose now that \(S\) can be expressed as a product of various substitutions \(S'\), \(S''\), \(S'''\), \(\ldots\), so that, for example,
\[S=S'S''S'''.\]
On putting
\[T=\Sigma S\Sigma^{-1},\quad T'=\Sigma S'\Sigma^{-1},\quad T''=\Sigma S''\Sigma^{-1},\quad T'''=\Sigma S'''\Sigma^{-1}\]
we verify at once the relation
\[T=T'T''T'''.\]
We see from this how every expression for the substitution \(S\) as a product of other substitutions gives rise to a precisely similar expression for the substitution \(T\).

Now let \(\Phi\) be the quadratic form corresponding to \(\mathfrak{F}\). This form will be reduced for certain values of its arguments. But if we let them vary again and consider all the substitutions that present themselves in succession for reducing it, we find, as we observed (§§ \Go{en-3-i320}{V} and \Go{en-3-i329}{VI}, 3°), that these substitutions include every transformation of \(\mathfrak{F}\) into itself. Taking this proposition as our starting point, for it is fundamental to what we are about to say, we reason as follows.

Suppose we have made the complete chart of the forms of \((F)\), arranged by groups of contiguous forms as explained above. By the second theorem of each of §§ \Go{en-3-i320}{V} and \Go{en-3-i329}{VI}, this chart will contain only a bounded number of different forms, each of them repeated infinitely often. Thus the question is to see, in general, by what chain of substitutions we can always connect two identical transformed forms occupying two different places in the chart.

To do this, imagine grouping the forms in the chart as follows:

Starting with \(\mathfrak{F}\), we will join it to all the forms contiguous to it to make a \emph{first} group \((A)\). Next we will consider all the forms contiguous to \((A)\) as making up, on the one hand, \NFolio{HM54}{232}(A) itself and, on the other, a \emph{second} group (B). We will go on in the same way, considering the forms contiguous to (A) and (B) as making up, on the one hand, (A) and (B) and, on the other, a \emph{third} group (C). Finally, when in general we have found the groups (A), (B), (C), \(\ldots\), (K), we will define the next group (L) as comprising the forms which, without belonging to the preceding groups, are contiguous to them.

Now I observe that if two forms equal to \(\mathfrak{F}\) occur in two different places in the general chart, and we take each in turn as the starting point for an arrangement by groups, we will arrive at precisely the same results. Indeed, we recall that every quadratic form \(\Phi\) follows directly from its counterpart \(\mathfrak{F}\) in the set (F), so that two equal transformed forms in (F) bring us back to quadratic forms giving the same functions of the arguments and consequently the same succession of operations of reduction.

With this understood, consider the successive groups in which we again meet the form \(\mathfrak{F}\) that we took as our starting point. We will have as many transformations of this form into itself as there are occurrences of it in a group. Call these substitutions \(S\), \(S'\), \(S''\), \(\ldots\). From what we said earlier it follows that we will always have to use one of these substitutions to pass from \(\mathfrak{F}\), wherever it may be in the chart, to the same form in the nearest group. Thus we see, step by step, that the substitution we must make to pass in general from \(\mathfrak{F}\) to the same form at any other point will necessarily result from combining in succession the \emph{fundamental} substitutions \(S\), \(S'\), \(S''\), \(\ldots\).

\Head{IX.}
We can reduce the number of these fundamental substitutions \emph{by half}, for it follows at once from the very way we found them that we have among them both \(S\) and \(S^{-1}\), both \(S'\) and \(S'^{-1}\), \(\ldots\). But it is only for forms decomposable into linear factors that I have been able to find an expression for the number of entirely independent fundamental substitutions. It is then the same as the number of \NFolio{HM54}{233}essentially distinct arguments in the quadratic form \(\varphi\), that is, as we announced at the beginning of this memoir, the number of \emph{real} linear factors plus the number of pairs of conjugate \emph{imaginary} factors, less one. The proof of this theorem \Fn{Mr. Hermite seems never to have returned to this theorem, which bears a great resemblance to Dirichlet's theorem on the number of fundamental complex units in an algebraic number field. E. P.} will be the subject of a separate memoir, in which we will show how our principles apply to the study of algebraic equations whose coefficients are integers. We will close by observing that the presence of an unlimited number of arbitrary integers in the similar transformations of ternary forms follows from the preceding considerations. For if, to fix our ideas, we suppose there are two fundamental substitutions \(S\) and \(S'\), the general expression for the similar transformations would be of the form
\[S^{m} S'^{n} S^{p} S'^{q}\ldots\]
where \(m\), \(n\), \(p\), \(q\) are positive or negative integers. Now no reduction among the numbers \(m\), \(n\), \(\ldots\) is possible, since two distinct substitutions cannot be interchanged, as we proved (§ \Go{en-3-i288}{IX}, \(1\)st part).

\Right{Paris, June 1853.}
\selectlanguage{english}\frenchspacing
\UnitStart{4}{No. 4}{4. Quadratic forms, II (1854)}
\Source{\emph{J.~reine angew.\ Math.} 47 (1854), pp.~343--368; \emph{\OE uvres}~I, pp.~234--263}
\PaperTitle{\NFolio{HM54}{234}On the Theory of Quadratic Forms.}
\Center{\emph{Journal de Crelle}, vol. 47.}
\Head{\HeadMark{4-h358}{Second Memoir}Second Memoir.}
We know how easily we have been able to extend to \emph{complex numbers} of the form \(a+b\sqrt{-1}\) most of the fundamental notions of arithmetic that relate to real \emph{integers}. Thus from the elementary propositions on divisibility we soon reached those deeper and more hidden properties that rest on the study of quadratic forms, without changing anything essential in the principles of the methods peculiar to real numbers. There are, however, circumstances in which this extension seems to call for new principles, and in which we are led to pursue in several different directions the analogy between the two kinds of arithmetic considerations. We propose to offer an example here, one to which we were led in studying the representation of a number by a \emph{sum of four squares}. Here first is the new method we used to answer this question.

\Head{I.}
Let \(A\) denote an \emph{odd} or \emph{oddly even} integer. We will begin by proving that the following congruence has a solution
\[x^{2}+y^{2}+1\equiv 0 \quad \ModB{\mon{A}}.\]

To this end suppose first that
\[A\equiv\varepsilon \quad \ModB{\mon{4}}\]
\NFolio{HM54}{235}where \(\varepsilon\) stands for \(+1\) or \(-1\). The arithmetic progression with general term
\[4Az+2\varepsilon A-1\]
will contain only numbers \(\equiv 1 \ModB{\mon{4}}\), since
\[2\varepsilon A-1\equiv 2\varepsilon^{2}-1\equiv 1 \quad \ModB{\mon{4}}.\]
I observe next that the first term \(2\varepsilon A-1\) and the common difference \(4A\) are relatively prime, for we have identically
\[4AA-(2\varepsilon A-1)(2\varepsilon A+1)=1.\]
Hence, by the theorem proved by Mr. Dirichlet, this progression will contain infinitely many prime numbers which will be \(\equiv 1 \ModB{\mon{4}}\) and consequently expressible as a sum of \emph{two squares}. Thus for infinitely many values of \(z\) we can put
\[4Az+2\varepsilon A-1=x^{2}+y^{2}\]
from which we conclude
\[x^{2}+y^{2}+1\equiv 0 \quad \ModB{\mon{A}}.\]

Suppose in the second place that
\[A\equiv 2 \quad \ModB{\mon{4}}.\]
All that precedes will still hold for the new progression with general term
\[2Az+A-1.\]
Thus we have shown that the congruence
\[x^{2}+y^{2}+1\equiv 0 \quad \ModB{\mon{A}}\]
has a solution whenever the modulus is \emph{odd} or twice an \emph{odd} number.

\Head{II.}
Consider now the definite quadratic form in four indeterminates
\[f=(Ax+\alpha z+\beta u)^{2}+(Ay+\alpha u-\beta z)^{2}+z^{2}+u^{2}\]
where the integers \(\alpha\) and \(\beta\) satisfy the condition
\[\alpha^{2}+\beta^{2}+1\equiv 0 \quad \Mod{A}.\]
\NFolio{HM54}{236}The invariant \(\Delta\) of this form will be \(A^{4}\) in absolute value, for we get it by multiplying the invariant of
\[X^{2}+Y^{2}+Z^{2}+U^{2}\]
which is \emph{unity}, by the square of the determinant of the linear substitution
\[\begin{aligned} Ax+\alpha z+\beta u&=X, \\ Ay+\alpha u-\beta z&=Y, \\ z&=Z, \\ u&=U; \end{aligned}\]
and we can very easily see that this determinant is \(A^{2}\). Now let us seek the \emph{minimum} of this form for integral values of the indeterminates. By a theorem I gave in all its generality (\emph{see} my Letters to Mr. Jacobi), it will fall below the bound \(\left(\frac{4}{3}\right)^{\frac{3}{2}}\sqrt[4]{\Delta}\) and consequently, in view of the value of \(\Delta\), will be less than \(2A\). But it is easy to see that the numbers representable by \(f\) are necessarily \(\equiv 0 \ModB{\mon{A}}\). Thus this minimum can only be \(A\) itself, which we will in this way have decomposed into a sum of four squares.

\Head{III.}
We can bring the preceding proof closer to the methods for representing numbers by binary quadratic forms if we look at it as follows. The form
\[\frac{1}{A}f=A(x^{2}+y^{2})+2\alpha(zx+yu)+2\beta(xu-zy)+\frac{\alpha^{2}+\beta^{2}+1}{A}(z^{2}+u^{2})\]
has integral coefficients and its invariant is \emph{unity}. It is therefore equivalent to
\[X^{2}+Y^{2}+Z^{2}+U^{2}\]
the one reduced form we get for definite quaternary forms whose invariant is \emph{one}. Let then
\[\begin{aligned} X&=mx+m'y+m''z+m'''u, \\ Y&=nx+n'y+n''z+n'''u, \\ Z&=px+p'y+p''z+p'''u, \\ U&=qx+q'y+q''z+q'''u \end{aligned}\]
\NFolio{HM54}{237}be a transformation of one of these forms into the other. On comparing the coefficients of \(x^{2}\) and \(y^{2}\) we will find the following representations of the number \(A\) as a sum of four squares:
\[\begin{aligned} A&=m^{2}+n^{2}+p^{2}+q^{2}, \\ A&=m'^{2}+n'^{2}+p'^{2}+q'^{2}. \end{aligned}\]
To express a number \(A\) as a sum of two squares when \(-1\) is a quadratic residue modulo that number, we should likewise have to consider the form
\[Ax^{2}+2\alpha xy+\frac{\alpha^{2}+1}{A}y^{2}\]
where we suppose
\[\alpha^{2}+1\equiv 0 \quad \ModB{\mon{A}}\]
and the substitution that connects it with its reduced form \(X^{2}+Y^{2}\). But what follows will bring the analogy we have pointed out between these two questions into a more general order of ideas.

\Head{IV.}
Denote by \(v\) and \(w\) the \emph{imaginary} variables
\[x+y\sqrt{-1}, \quad z+u\sqrt{-1}\]
and by \(v_0\) and \(w_0\) their \emph{conjugates}
\[x-y\sqrt{-1}, \quad z-u\sqrt{-1}.\]
If we likewise put
\[\begin{aligned} V&=X+Y\sqrt{-1}, & W&=Z+U\sqrt{-1}, \\ V_0&=X-Y\sqrt{-1}, & W_0&=Z-U\sqrt{-1}, \end{aligned}\]
we can single out, among all the real substitutions between the two groups of variables \(x\), \(y\), \(z\), \(u\) on the one hand and \(X\), \(Y\), \(Z\), \(U\) on the other, those we can express as follows
\[\begin{aligned} v&=aV+bW, & w&=cV+dW, \\ v_0&=a_0V_0+b_0W_0, & w_0&=c_0V_0+d_0W_0, \end{aligned}\]
where again \(a\), \(b\), \(c\), \(d\) are arbitrary imaginary quantities and \(a_0\), \(b_0\), \(c_0\), \(d_0\) their respective conjugates. We thus \NFolio{HM54}{238}get a perfectly definite class of real substitutions for which we may ask the fundamental questions that arise in comparing quaternary forms, namely the two problems of algebraic equivalence, of arithmetic equivalence and of the representation of numbers by these forms. For our present purpose we will confine ourselves to the following quadratic forms
\[f=Avv_0+Bvw_0+B_0wv_0+Cww_0\]
in which we suppose the two outside coefficients \(A\) and \(C\) real, while the middle coefficients \(B\), \(B_0\) are conjugate imaginary quantities. Considered in terms of the original variables \(x\), \(y\), \(z\), \(u\), these forms are entirely real, but to study them from the point of view of the substitutions we have just defined, the use of complex numbers is essential. We are then led to attribute to them a mode of existence singularly like that of binary quadratic forms, although they essentially involve four indeterminates.

The considerations that follow, which we offer as a first sketch of a vast and fruitful theory to which we will return in the future, will give several examples of this close analogy with binary forms. But at the same time we will see in them the germ of entirely new arithmetic ideas, which may perhaps deserve a moment's attention from geometers.

\Head{V.}
The algebraic fact on which the whole theory of the forms
\[f=Avv_0+Bvu_0+B_0uv_0+Cuu_0\]
rests is that the substitution
\[\EqKey{en-eq-372-1}\left\{\begin{aligned} v&=aV+bU, & v_0&=a_0V_0+b_0U_0, \\ u&=cV+dU, & u_0&=c_0V_0+d_0U_0 \end{aligned}\right. \tag{1}\]
leads to a transformed form of the same kind
\[F=\mathfrak{A}VV_0+\mathfrak{B}VU_0+\mathfrak{B}_0UV_0+\mathfrak{C}UU_0\]
\NFolio{HM54}{239}in which the outside coefficients \(\mathfrak{A}\) and \(\mathfrak{C}\) are \emph{real} like \(A\) and \(C\), the middle coefficients \(\mathfrak{B}\) and \(\mathfrak{B}_0\) being conjugate \emph{imaginary} quantities like \(B\) and \(B_0\). Indeed, we have
\[\begin{aligned} \mathfrak{A}&=Aaa_0+Bac_0+B_0a_0c+Ccc_0=f(a,c;a_0,c_0), \\ \mathfrak{B}&=Aab_0+Bad_0+B_0cb_0+Ccd_0=a\frac{\partial f}{\partial b}+c\frac{\partial f}{\partial d}, \\ \mathfrak{B}_0&=Aa_0b+B_0a_0d+Bc_0b+Cc_0d=a_0\frac{\partial f}{\partial b_0}+c_0\frac{\partial f}{\partial d_0}, \\ \mathfrak{C}&=Abb_0+Bbd_0+B_0b_0d+Cdd_0=f(b,d;b_0,d_0), \end{aligned}\]
and what we say follows at once from these formulas. From them we draw in turn the following consequences:

1° We have the theorem
\[\mathfrak{B}\mathfrak{B}_0-\mathfrak{A}\mathfrak{C}=(ad-bc)(a_0d_0-b_0c_0)(BB_0-AC).\]
Thus the expression \(BB_0-AC\) will play the part of an \emph{invariant} in our theory. We will denote it by \(\Delta\).

2° Let \(m\) and \(n\) be any two imaginary constants, \(m_0\) and \(n_0\) their conjugates, and put
\[\begin{aligned} m\frac{df}{dv}+n\frac{df}{du}&=V_0, & m_0\frac{df}{dv_0}+n_0\frac{df}{du_0}&=V, \\ nv-mu&=U, & n_0v_0-m_0u_0&=U_0, \end{aligned}\]
which gives a substitution of the general analytical form of the substitutions \Go{en-eq-372-1}{(1)}. I say that we will have
\[f(v,u;v_0,u_0)f(m,n;m_0,n_0)=VV_0-\Delta UU_0.\]

Indeed, this relation is simply that of the preceding theorem, with \(v\) and \(u\) put in place of \(a\) and \(c\), and \(m\) and \(n\) in place of \(b\) and \(d\). We will see that it gives us all that concerns the algebraic equivalence of the forms \(f\).

Suppose first that \(\Delta\) is \emph{positive} and put \(V\sqrt{\Delta}\) in place of \(V\). We must replace \(V_0\) by \(V_0\sqrt{\Delta}\), and the form \(f\) will then become
\[\frac{\Delta(VV_0-UU_0)}{f(m,n;m_0,n_0)}.\]
But if \(\Delta\) is \emph{negative}, on replacing \(V\) by \(V\sqrt{\Delta}\) we must \NFolio{HM54}{240}take \(-V_0\sqrt{\Delta}\) for the conjugate quantity, and \(f\) will then become
\[\frac{-\Delta(VV_0+UU_0)}{f(m,n;m_0,n_0)}.\]
Finally, by a further substitution in which we multiply \(V\) and \(U\) by a factor and \(V_0\) and \(U_0\) by its conjugate, we will get the following two forms in place of the preceding ones
\[\pm(VV_0-UU_0), \quad \pm(VV_0+UU_0).\]
We will deduce the following theorem:

\emph{The forms \(f\) can always be reduced by the substitutions} \Go{en-eq-372-1}{(1)} \emph{to one of the three quaternary quadratic types, of index} zero, \emph{of index} two \emph{or of index} four.

\Head{\SecKey{4-i378}VI.}
What precedes shows that the forms \(f\) are \emph{definite} or \emph{indefinite} according as \(\Delta\) is \emph{negative} or \emph{positive}. We could also conclude that for the substitutions \Go{en-eq-372-1}{(1)} they can have no other invariant than the function \(\Delta\) or its powers. But to be brief, we come at once to the principles that bear on the representation of numbers.

Let us recall first that if \(m\) and \(n\) are two complex integers with no common divisors, we can always find two other complex numbers \(\mu\) and \(\nu\) such that
\[m\nu-n\mu=1.\]
For if we seek the greatest common divisor of \(m\) and \(n\) by Mr. Dirichlet's method, it is easy to see that at any stage in this operation we can always express the remainder as a sum of complex multiples of the numbers \(m\) and \(n\). The last of these remainders, since in the present case its norm is \emph{unity}, can therefore be expressed in the same way, and it follows at once that the proposed relation is possible. We will now have the following theorems:

1° \emph{If a number \(M\) can be represented by the form \(f\) in such a way that the complex values of the indeterminates \(v\) and \(u\),} \NFolio{HM54}{241}\emph{\(v_0\) and \(u_0\) are relatively prime, the invariant \(\Delta\) will be congruent modulo \(M\) to the sum of two squares.}

Indeed, if we suppose
\[M=f(m,n;m_0,n_0)\]
and determine \(\mu\) and \(\nu\) by the relation
\[m\nu-n\mu=1\]
the equation we have already considered
\[\begin{aligned} &f(m,n;m_0,n_0)f(\mu,\nu;\mu_0,\nu_0) \\ &\quad=\left(m\frac{df}{d\mu}+n\frac{df}{d\nu}\right)\left(m_0\frac{df}{d\mu_0}+n_0\frac{df}{d\nu_0}\right)-\Delta(m\nu-n\mu)(m_0\nu_0-n_0\mu_0) \end{aligned}\]
will give
\[\Delta\equiv\left(m\frac{df}{d\mu}+n\frac{df}{d\nu}\right)\left(m_0\frac{df}{d\mu_0}+n_0\frac{df}{d\nu_0}\right) \quad \ModB{\mon{M}}.\]
Now the right-hand side, being the norm of the expression \(m\frac{df}{d\mu}+n\frac{df}{d\nu}\), is a sum of two squares.

We see from this that to every proper representation of \(M\) by the form \(f\) there corresponds a solution of the congruence
\[x^{2}+y^{2}\equiv\Delta \quad \ModB{\mon{M}}\]
on taking
\[x+y\sqrt{-1}=m\frac{df}{d\mu}+n\frac{df}{d\nu}.\]
Moreover, however we choose \(\mu\) and \(\nu\) in the relation \(m\nu-n\mu=1\), the various values we get for \(x\) and \(y\) will be congruent modulo \(M\).

2° \emph{If the number \(M\) can be represented by \(f\) when we give the indeterminates \(v\) and \(u\) the relatively prime values \(m\) and \(n\) and their conjugates the values \(m_0\), \(n_0\), and if the complex number}
\[x+y\sqrt{-1}\]
\emph{is the value of the expression}
\[m\frac{df}{d\mu}+n\frac{df}{d\nu}\]
\emph{the two forms}
\[f \text{ and } F=MVV_0+(x+y\sqrt{-1})VU_0+(x-y\sqrt{-1})UV_0+\frac{x^{2}+y^{2}-\Delta}{M}UU_0\]
\NFolio{HM54}{242}\emph{will be arithmetically equivalent by the substitution}
\[\begin{aligned} v&=mV+\mu U, & v_0&=m_0V_0+\mu_0U_0, \\ u&=nV+\nu U, & u_0&=n_0V_0+\nu_0U_0, \end{aligned}\]
\emph{where the complex integers \(m\), \(n\), \(\mu\), \(\nu\) satisfy the relation}
\[m\nu-n\mu=1.\]

3° Observe that the preceding theorems are identical in every respect with those of sections \textbf{154}, \textbf{155} and \textbf{168} of Mr. Gauss's work. It follows that we can find every proper representation of \(M\) by the form \(f\) by calculating all the expressions
\[F=MVV_0+(x+y\sqrt{-1})VU_0+(x-y\sqrt{-1})V_0U+\frac{x^{2}+y^{2}-\Delta}{M}UU_0\]
formed with the number \(M\) and the complex integers \(x+y\sqrt{-1}\) that solve the congruence
\[x^{2}+y^{2}\equiv\Delta \quad \ModB{\mon{M}}\]
and then seeking the transformations of \(f\) into each of these forms. And all these representations will be distinct if, as above, the transformation formulas are
\[\begin{aligned} v&=mV+\mu U, & v_0&=m_0V_0+\mu_0U_0, \\ u&=nV+\nu U, & u_0&=n_0V_0+\nu_0U_0, \end{aligned}\]
the integers \(m\), \(n\), \(\mu\), \(\nu\) always satisfying the condition
\[m\nu-n\mu=+1.\]

\Head{VII.}
We have built up the elements of our theory on the very principles Mr. Gauss used for binary forms. Yet we can already see two new arithmetical ideas emerging, both belonging entirely to our theory. The first lies in the various orders of equivalence to which the substitutions
\[\begin{aligned} v&=mV+\mu U, & v_0&=m_0V_0+\mu_0U_0, \\ u&=nV+\nu U, & u_0&=n_0V_0+\nu_0U_0, \end{aligned}\]
\NFolio{HM54}{243}lead, according to which of the following conditions holds:
\[\begin{aligned} m\nu-n\mu&=+1, \\ m\nu-n\mu&=-1, \\ m\nu-n\mu&=+\sqrt{-1}, \\ m\nu-n\mu&=-\sqrt{-1}. \end{aligned}\]

We leave to another memoir the thorough study of the three orders of \emph{improper} equivalence. The second, which we wish to study at once, is the new form assumed here by the quadratic characteristic of one number with respect to another. For in place of the congruence
\[x^{2}\equiv\Delta \quad \ModB{\mon{M}}\]
of the theory of binary forms, we have the following one:
\[x^{2}+y^{2}\equiv\Delta \quad \ModB{\mon{M}}.\]
For greater generality we will consider the equation
\[x^{2}+Ay^{2}\equiv\Delta \quad \ModB{\mon{M}}\]
which would arise in the theory of forms analogous to \(f\), but in which we should introduce the complex numbers \(x+y\sqrt{-A}\) in place of the numbers \(x+y\sqrt{-1}\). To decide whether a solution is possible and, what is more difficult, to find the total number of solutions, we rely on the following lemmas:

1° \emph{Whatever the number of unknowns, a congruence with a composite modulus can always be reduced to the case where the modulus is a prime or a power of a prime.}

To fix our ideas, let \(\varphi(x,y)\) be a polynomial with integral coefficients in two unknowns \(x\) and \(y\), and let us consider the congruence
\[\varphi(x,y)\equiv 0 \quad \ModB{\mon{M}}.\]
If we denote its various solutions by
\[\begin{aligned} x&=x_1, & y&=y_1, \\ x&=x_2, & y&=y_2, \\ &\ldots, & &\ldots, \\ x&=x_{\mu}, & y&=y_{\mu}, \end{aligned}\]
\NFolio{HM54}{244}all the pairs of integers that make the function \(\varphi\) divisible by \(M\) will be included in the formulas
\[\EqKey{en-eq-390-A}\left\{\begin{aligned} x&=x_1+MX, & y&=y_1+MY, \\ x&=x_2+MX, & y&=y_2+MY, \\ &\ldots, & &\ldots, \\ x&=x_{\mu}+MX, & y&=y_{\mu}+MY. \end{aligned}\right. \tag{A}\]
Similarly, we will find all the pairs that make the function \(\varphi\) divisible by another integer \(M'\) from the solutions of the congruence
\[\varphi(x,y)\equiv 0 \quad \ModB{\mon{M'}}\]
which we will denote by
\[\left\{\begin{aligned} x&=x_1', & y&=y_1', \\ x&=x_2', & y&=y_2', \\ &\ldots, & &\ldots, \\ x&=x_{\mu'}', & y&=y_{\mu'}'. \end{aligned}\right. \tag{$A'$}\]

This being so, if it is possible to make the function \(\varphi\) divisible by both \(M\) and \(M'\), one of the systems \Go{en-eq-390-A}{(A)}, for instance
\[x=x_k+MX, \quad y=y_k+MY\]
must coincide with one of the similar systems deduced from the formulas (A'), for instance
\[x=x_{k'}'+M'X', \quad y=y_{k'}'+M'Y'.\]
Conversely, if we can satisfy the two equalities
\[x_k+MX=x_{k'}'+M'X', \quad y_k+MY=y_{k'}'+M'Y'\]
simultaneously with integral values of \(X\), \(X'\), \(Y\), \(Y'\), we will make the function \(\varphi\) divisible by both \(M\) and \(M'\), and consequently, if they are relatively prime, by their product. Now in this case we can find two integers \(M_0\), \(M_0'\) such that
\[MM_0-M'M_0'=1\]
and if we put
\[\begin{aligned} X&=(x_{k'}'-x_k)M_0+\xi M', & Y&=(y_{k'}'-y_k)M_0+\eta M', \\ X'&=(x_{k'}'-x_k)M_0'+\xi M, & Y'&=(y_{k'}'-y_k)M_0'+\eta M. \end{aligned}\]
\NFolio{HM54}{245}we will find, whatever integers we choose for \(\xi\) and \(\eta\),
\[x_k+MX=x_{k'}'+M'X' \text{ and } y_k+MY=y_{k'}'+M'Y'.\]
This evidently holds however many unknowns the congruence contains and shows, as we said it would, that it is enough to know how to solve it when the modulus is a prime or a power of a prime.

2° \emph{If \(\mu\) and \(\mu'\) denote the numbers of solutions of the congruence}
\[\varphi(x,y)\equiv 0\]
\emph{for the moduli \(M\) and \(M'\), which we expressly assume to be relatively prime, \(\mu\mu'\) will be the number of solutions of the congruence}
\[\varphi(x,y)\equiv 0 \quad \ModB{\mon{MM'}}.\]

Indeed, the values we have just found for \(X\), \(X'\), \(Y\), \(Y'\) give the relations
\[\left.\begin{aligned} x_k+MX=x_{k'}'+M'X'&\equiv x_{k'}'MM_0-x_kM'M_0' \\ y_k+MY=y_{k'}'+M'Y'&\equiv y_{k'}'MM_0-y_kM'M_0' \end{aligned}\right\} \quad \ModB{\mon{MM'}}\]
so that by combining the \(\mu\) formulas \Go{en-eq-390-A}{(A)} with the \(\mu'\) formulas (A') we will have the \(\mu\mu'\) pairs of numbers
\[x=x_{k'}'MM_0-x_kM'M_0', \quad y=y_{k'}'MM_0-y_kM'M_0'\]
which will give solutions of the proposed congruence modulo \(MM'\). Now I say we will never have \emph{both}
\[\left.\begin{aligned} x_{k'}'MM_0-x_kM'M_0'&\equiv x_{i'}'MM_0-x_iM'M_0' \\ y_{k'}'MM_0-y_kM'M_0'&\equiv y_{i'}'MM_0-y_iM'M_0' \end{aligned}\right\} \quad \ModB{\mon{MM'}}\]
for, taking first the modulus \(M\) and observing that \(M'M_0'\equiv -1\), we should infer
\[\begin{aligned} x_k&\equiv x_i, \\ y_k&\equiv y_i, \end{aligned}\]
and then, modulo \(M'\), the same relations would give
\[\begin{aligned} x_{k'}'&\equiv x_{i'}', \\ y_{k'}'&\equiv y_{i'}'. \end{aligned}\]
\NFolio{HM54}{246}We see that in that event we should not have started, as we must suppose we did, from two distinct systems \((x_k,y_k)\), \((x_{k'}',y_{k'}')\) and \((x_i,y_i)\), \((x_{i'}',y_{i'}')\).

3° \emph{Suppose the congruence \(\varphi(x,y)\equiv 0\) is solvable for a prime modulus \(p\). It will also be solvable for the modulus \(p^{n}\) if the function \(\varphi\) is such that we cannot have simultaneously}
\[\varphi\equiv 0, \quad \frac{d\varphi}{dx}\equiv 0, \quad \frac{d\varphi}{dy}\equiv 0 \quad \ModB{\mon{p}}.\]
\emph{In this case, if \(\pi\) denotes the number of solutions for the modulus \(p\), the number of solutions for the modulus \(p^{n}\) will be \(p^{n-1}\pi\).}

If we let \(x\equiv\xi\), \(y\equiv\eta\) stand for any of the solutions of the congruence
\[\varphi(x,y)\equiv 0 \quad \ModB{\mon{p^{n}}}\]
all the pairs of integers that make the function \(\varphi\) divisible by \(p^{n}\) will be included in the formulas
\[x=\xi+p^{n}X, \quad y=\eta+p^{n}Y.\]
This being so, I say that under the conditions stated we can solve the same congruence modulo \(p^{n+1}\). Indeed, we can find values of \(X\) and \(Y\) such that
\[\varphi(\xi+p^{n}X,\eta+p^{n}Y)\]
is divisible by \(p^{n+1}\). For on expanding we see that it will be enough that \(p\) divide the sum of the terms
\[\frac{1}{p^{n}}\varphi+X\frac{d\varphi}{d\xi}+Y\frac{d\varphi}{d\eta}\]
and this will always be possible if we never have simultaneously
\[\frac{d\varphi}{d\xi}\equiv 0, \quad \frac{d\varphi}{d\eta}\equiv 0 \quad \ModB{\mon{p}}\]
for the indeterminate equation
\[\frac{1}{p^{n}}\varphi+X\frac{d\varphi}{d\xi}+Y\frac{d\varphi}{d\eta}=pZ\]
\NFolio{HM54}{247}will then be solvable in integers. Let \(X=X_0\), \(Y=Y_0\) be any one pair of values of the unknowns \(X\) and \(Y\). It is easy to see that all possible solutions will be given by the formulas
\[\left.\begin{aligned} X&\equiv X_0+t\frac{d\varphi}{d\eta} \\ Y&\equiv Y_0-t\frac{d\varphi}{d\xi} \end{aligned}\right\} \quad \ModB{\mon{p}}\]
and that incongruent values of the indeterminate \(t\) modulo \(p\) will give an equal number of distinct solutions. Thus we have the following expression for the solutions of the congruence
\[\varphi(x,y)\equiv 0 \quad \ModB{\mon{p^{n+1}}}\]
\[\left.\begin{aligned} x&\equiv\xi+p^{n}\left(X_0+t\frac{d\varphi}{d\eta}\right) \\ y&\equiv\eta+p^{n}\left(Y_0-t\frac{d\varphi}{d\xi}\right) \end{aligned}\right\} \quad \ModB{\mon{p^{n+1}}}\]
and since we may give \(t\) the values \(0\), \(1\), \(2\), \(\ldots\), \(p-1\), we see that if \(\pi^{(n)}\) denotes the number of solutions for the modulus \(p^{n}\), the number of solutions for the modulus \(p^{n+1}\) will be \(\pi^{(n+1)}=p\pi^{(n)}\), from which we conclude, as we said we would,
\[\pi^{(n)}=p^{n-1}\pi.\]

\Head{\HeadMark{4-h396}{VIII}VIII.}
The preceding theorems give a general expression for the number of solutions of the congruence \(\varphi(x,y)\equiv 0\) modulo any composite number, once we know the numbers of solutions for \emph{prime} moduli. Indeed, let
\[M=p^{n}p_1^{n_1}\ldots p_{\omega}^{n_{\omega}}\]
be the decomposition of the modulus into prime factors, and let \(\pi\), \(\pi_1\), \(\ldots\), \(\pi_{\omega}\) be the numbers of solutions of the proposed congruence modulo \(p\), \(p_1\), \(\ldots\), \(p_{\omega}\). For the number \(\mu\) of solutions modulo \(M\) we will find the following value:
\[\mu=p^{n-1}\pi\times p_1^{n_1-1}\pi_1\ldots\times p_{\omega}^{n_{\omega}-1}\pi_{\omega}.\]
\NFolio{HM54}{248}We will have
\[\mu=M\frac{\pi\pi_1\ldots\pi_{\omega}}{pp_1\ldots p_{\omega}}.\]
For congruences in \(k\) unknowns we should have the analogous formula
\[\mu=M^{k-1}\frac{\pi\pi_1\ldots\pi_{\omega}}{(pp_1\ldots p_{\omega})^{k-1}}.\]

We will now apply this to the particular congruence we had chiefly in view, namely
\[x^{2}+Ay^{2}\equiv\Delta \quad \ModB{\mon{M}}.\]
To find the numbers \(\pi\), \(\pi_1\), \(\ldots\) we must then distinguish two cases according as \(-A\) is a \emph{nonresidue} or a \emph{residue} modulo \(p\). We will take them in turn.

1° \(-A\) \emph{a nonresidue modulo \(p\).} --- In this case \(\Delta\) itself may be a \emph{residue} or a \emph{nonresidue} modulo \(p\), so that we may suppose
\[\Delta\equiv a^{2} \text{ or } \Delta\equiv -Aa^{2} \quad \ModB{\mon{p}}\]
which gives these two forms of congruence
\[x^{2}+Ay^{2}\equiv a^{2} \text{ and } x^{2}+Ay^{2}\equiv -Aa^{2} \quad \ModB{\mon{p}}.\]
Now if we put in the first
\[x\equiv a\xi, \quad y\equiv a\eta \quad \ModB{\mon{p}}\]
and in the second
\[x\equiv Aa\eta, \quad y\equiv a\xi \quad \ModB{\mon{p}}\]
they will become, respectively,
\[\xi^{2}+A\eta^{2}\equiv 1 \text{ and } \xi^{2}+A\eta^{2}\equiv -1.\]
This being so, since \(-A\) is a nonresidue modulo \(p\), we will have
\[(\xi+\eta\sqrt{-A})^{p}\equiv\xi-\eta\sqrt{-A} \quad \ModB{\mon{p}}\]
and hence
\[\xi^{2}+A\eta^{2}\equiv(\xi+\eta\sqrt{-A})^{p+1}.\]

All the solutions of the proposed congruences will therefore be given by the \(p+1\) complex numbers \(\xi+\eta\sqrt{-A}\) that satisfy \NFolio{HM54}{249}one or the other of the binomial congruences
\[z^{p+1}\equiv 1 \text{ and } z^{p+1}= -1 \quad \ModB{\mon{p}}.\]

Thus in both cases the number \(\pi\) of solutions of the proposed congruence for the prime modulus \(p\), modulo which \(-A\) is a \emph{nonresidue}, will be
\[\pi=p+1.\]

2° \(-A\) \emph{a residue modulo \(p\).} --- Here we can give a more general method, which need not assume, as we did just now, that the modulus is a prime. In fact, if we suppose \(-A\) a \emph{residue} modulo any integer \(M\), we can find a proper representation of this number, or of one of its multiples, by the principal form \(x^{2}+Ay^{2}\). Let \(KM\) be this multiple, \(N\) a value of the expression
\[\sqrt{-A} \quad \ModB{\mon{KM}}\]
and
\[M'=\frac{N^{2}+A}{KM}\]
the two forms
\[x^{2}+Ay^{2} \text{ and } KMX^{2}+2NXY+M'Y^{2}\]
will be equivalent. Now let
\[\begin{aligned} x&=\alpha X+\beta Y, \\ y&=\gamma X+\delta Y \end{aligned}\]
be a transformation of one into the other. On making this substitution in the proposed congruence we find that it becomes
\[2NXY+M'Y^{2}\equiv\Delta \quad \ModB{\mon{M}}.\]

We see then that we can give \(Y\) any integral value, provided it is relatively prime to the modulus \(M\), and that we will find a corresponding integral value of \(X\) from the congruence of the first degree
\[2NXY\equiv\Delta-M'Y^{2} \quad \ModB{\mon{M}}.\]
This congruence will indeed be solvable if \(2N\) too is relatively prime to \(M\). This amounts to supposing the modulus \emph{odd} and the \NFolio{HM54}{250}number \(A\) free of factors common to it, as we see from the condition
\[N^{2}+A\equiv 0 \quad \ModB{\mon{M}}.\]
The proposed congruence will therefore have as many solutions as there are numbers less than \(M\) and relatively prime to \(M\), for we can have
\[\left.\begin{aligned} \alpha X+\beta Y&\equiv\alpha X'+\beta Y' \\ \gamma X+\delta Y&\equiv\gamma X'+\delta Y' \end{aligned}\right\} \quad \ModB{\mon{M}}\]
only if we have simultaneously
\[\begin{aligned} X&\equiv X', \\ Y&\equiv Y', \end{aligned}\]
that is, distinct solutions of the transformed congruence in \(X\) and \(Y\) necessarily give distinct solutions of the proposed congruence.

We are thus led to the following value for the number \(\mu\) of solutions for a modulus \(M\) relative to which \(-A\) is a \emph{residue}. Supposing
\[M=p^{n}p_1^{n_1}\ldots p_{\omega}^{n_{\omega}}\]
we will have
\[\mu=p^{n-1}(p-1)\times p_1^{n_1-1}(p_1-1)\ldots\times p_{\omega}^{n_{\omega}-1}(p_{\omega}-1).\]

If we now combine this result with the one we found earlier for moduli relative to which \(-A\) is a \emph{nonresidue}, we arrive at the general expression we sought for the number of solutions. Still supposing
\[M=p^{n}p_1^{n_1}p_2^{n_2}\ldots p_{\omega}^{n_{\omega}}\]
we will easily find that this general expression takes the following form:
\[\mu=\frac{M}{pp_1\ldots p_{\omega}}\left[p-\left(\frac{-A}{p}\right)\right]\left[p_1-\left(\frac{-A}{p_1}\right)\right]\cdots\left[p_{\omega}-\left(\frac{-A}{p_{\omega}}\right)\right]\]
where \(\left(\frac{-A}{p}\right)\) is \(+1\) or \(-1\) according as \(-A\) is a \emph{residue} or a \emph{nonresidue} modulo the prime number \(p\).

\NFolio{HM54}{251}\Head{IX.}
The principles governing the representation of numbers by the quaternary forms we are studying in this memoir lead us to the question of the arithmetic equivalence of these forms. In this new inquiry we can still follow for a long way the analogy that has already served us as a guide, and we will see new connections emerge between the theory of \emph{real} numbers and that of \emph{complex} numbers.

In fact, for the reduction of the forms \(f\) when they are definite, we will find results entirely similar to those for binary forms of negative determinant. Then, taking these results as the basis of new principles for the study of homogeneous functions in two indeterminates with complex coefficients, we will give another example of how the same methods apply to real numbers and to complex numbers alike. In this vast field of research our chief aim will be to return to the study of forms of the second degree, to which Mr. Dirichlet has already devoted an important memoir. As the learned geometer left aside the difficult question of how to distribute these forms of the same determinant into \emph{periods}, I will try in a separate memoir to fill this gap. What we will say below about complex continued fractions will, incidentally, give some idea of the fractions we will use.

1° \emph{To every definite form with arbitrary coefficients}
\[f=Avv_0+Bvu_0+B_0v_0u+Cuu_0\]
\emph{there always corresponds an arithmetically equivalent transform}
\[F=\mathfrak{A}VV_0+\mathfrak{B}VU_0+\mathfrak{B}_0V_0U+\mathfrak{C}UU_0\]
\emph{such that \(\mathfrak{A}\) is no greater than \(\mathfrak{C}\) and such that, if we put}
\[\mathfrak{B}=m+n\sqrt{-1}, \quad \mathfrak{B}_0=m-n\sqrt{-1}\]
\emph{we have, disregarding signs,}
\[2m\leqq\mathfrak{A}, \quad 2n\leqq\mathfrak{A}.\]

\NFolio{HM54}{252}Suppose we make in \(f\) all the substitutions
\[\begin{aligned} v&=aV+bU, & v_0&=a_0V_0+b_0U_0, \\ u&=cV+dU, & u_0&=c_0V_0+d_0U_0, \end{aligned}\]
where \(a\), \(b\), \(c\), \(d\) range over all complex integers with determinant \(ad-bc= 1\), and \(a_0\), \(b_0\), \(c_0\), \(d_0\) denote their respective conjugates. Now from among all the transforms so found let us first group together those in which the coefficient of \(VV_0\) is as small as possible. Then, in this group, let us take all those in which the coefficient of \(UU_0\) is itself a minimum. I say that the form we arrive at this way, or the several forms if we find more than one, will satisfy the conditions stated.

Indeed, suppose that one of them is
\[F=\mathfrak{A}VV_0+\mathfrak{B}VU_0+\mathfrak{B}_0UV_0+\mathfrak{C}UU_0\]
and that we have
\[\mathfrak{B}=m+n\sqrt{-1}, \quad \mathfrak{B}_0=m-n\sqrt{-1}.\]

Let \(\mu\) and \(\nu\) denote two quantities each of absolute value one, the first having the same sign as \(m\) and the second as \(n\). If in \(F\) we make the substitution of determinant \emph{one}
\[\begin{aligned} V&=V'-\mu U', & V_0&=V_0'-\mu U_0', \\ U&=U', & U_0&=U_0', \end{aligned}\]
we will find a transform
\[F'=\mathfrak{A}'V'V_0'+\mathfrak{B}'V'U_0'+\mathfrak{B}_0'V_0'U'+\mathfrak{C}'U'U_0'\]
in which
\[\mathfrak{A}'=\mathfrak{A}, \quad \mathfrak{C}'=\mathfrak{A}-2\mu m+\mathfrak{C}.\]
Now it follows from the very way we defined and found \(F\) that we must have
\[\mathfrak{C}\geqq\mathfrak{A}, \quad \mathfrak{C}'\geqq\mathfrak{C}\]
and this last inequality amounts to
\[2\mu m\leqq\mathfrak{A}.\]

Consider next the substitution
\[\begin{aligned} V&=V'+\nu\sqrt{-1}U', & V_0&=V_0'-\nu\sqrt{-1}U_0', \\ U&=U', & U_0&=U_0', \end{aligned}\]
\NFolio{HM54}{253}which again has determinant \emph{one}. In just the same way we arrive at the condition
\[2\nu n\leqq\mathfrak{A}.\]

Thus our theorem is proved.

We will call the forms \(F\) that satisfy the preceding conditions \emph{reduced}. We leave to a later stage of these researches the full discussion of the various cases in which two reduced forms are equivalent without being identical. This discussion is closely bound up with that of the various orders of improper equivalence we spoke of above.

2° The conditions we have just established give at once
\[\mathfrak{B}\mathfrak{B}_0<\frac{1}{2}\mathfrak{A}^{2}\]
and \emph{a fortiori}
\[\mathfrak{B}\mathfrak{B}_0<\frac{1}{2}\mathfrak{A}\mathfrak{C}.\]

We conclude that
\[\mathfrak{A}\mathfrak{C}<2(\mathfrak{A}\mathfrak{C}-\mathfrak{B}\mathfrak{B}_0)\]
or again
\[\mathfrak{A}\mathfrak{C}<2(AC-BB_0)\]
since \(F\) and \(f\) have the same \emph{invariant}. The theorems we have just proved presuppose, by the way, only this notion of an invariant, so easy to arrive at. They have a long train of consequences, as we think we have already shown for binary forms in our memoir on the introduction of continuous variables into the theory of numbers. Following a similar course here, we will first take up the questions that arise in approximating arbitrary imaginary quantities by complex rational fractions.

For this purpose consider the form
\[f=(v-au)(v_0-a_0u_0)+\frac{uu_0}{\delta^{2}}\]
in which \(a\) is an imaginary quantity, \(a_0\) its conjugate, and \(\delta\) any real quantity. Let
\[F=\mathfrak{A}VV_0+\mathfrak{B}VU_0+\mathfrak{B}_0V_0U+\mathfrak{C}UU_0\]
be its reduced form, and
\[\begin{aligned} v&=mV+\mu U, & v_0&=m_0V_0+\mu_0U_0, \\ u&=nV+\nu U, & u_0&=n_0V_0+\nu_0U_0 \end{aligned}\]
\NFolio{HM54}{254}the substitution that gives it. The condition \(\mathfrak{A}\mathfrak{C}<-2\Delta\) shows that the minimum coefficient \(\mathfrak{A}\) is bounded by \(\sqrt{-2\Delta}\). Moreover, we have
\[\Delta=-\frac{1}{\delta^{2}}, \quad \mathfrak{A}=(m-an)(m_0-a_0n_0)+\frac{nn_0}{\delta^{2}}\]
so that for any value we give \(\delta\) we can always find two complex integers \(m\) and \(n\) such that
\[(m-an)(m_0-a_0n_0)+\frac{nn_0}{\delta^{2}}<\frac{\sqrt{2}}{\delta}.\]

We draw the following conclusions.

\emph{First}, since the expressions
\[(m-an)(m_0-a_0n_0) \text{ and } \frac{nn_0}{\delta^{2}}\]
are essentially positive, we have \emph{a fortiori}
\[\EqKey{en-eq-420-A}(m-an)(m_0-a_0n_0)<\frac{\sqrt{2}}{\delta}, \quad \frac{nn_0}{\delta^{2}}<\frac{\sqrt{2}}{\delta} \text{ or } nn_0<\delta\sqrt{2}. \tag{A}\]

\emph{Second}, since the product of the same expressions is less than the square of half their sum, we will again have \emph{a fortiori}
\[(m-an)(m_0-a_0n_0)\times\frac{nn_0}{\delta^{2}}<\frac{1}{2\delta^{2}}\]
or
\[(m-an)(m_0-a_0n_0)<\frac{1}{2nn_0}\]
and
\[\EqKey{en-eq-421-B}\left(\frac{m}{n}-a\right)\left(\frac{m_0}{n_0}-a_0\right)<\frac{1}{2n^{2}n_0^{2}}. \tag{B}\]

Now the \emph{first} relation \Go{en-eq-420-A}{(A)} shows that we can always approximate any given imaginary quantity \(a\) by a complex rational fraction \(\frac{m}{n}\) in such a way that the norm of \(m-an\) is less than any given quantity.

The \emph{second} relation \Go{en-eq-420-A}{(A)} gives the order of magnitude of the denominator of the fraction once we fix the bound below which the norm of \(m-an\) must fall.

Relation \Go{en-eq-421-B}{(B)} gives a precise bound for the error \NFolio{HM54}{255}\(\frac{m}{n}-a\), whatever value of \(\delta\) the approximation found may correspond to.

On the other hand, if we observe that, whatever \(\delta\) may be, the complex integers \(m\) and \(n\) give the minimum of \(f\), we are led to this further consequence:

\emph{There is no other pair of complex numbers \(m'\) and \(n'\) for which the norm of \(n'\) is less than the norm of \(n\) and the norm of \(m'-an'\) is also less than that of \(m-an\).}

Thus the expression \((m-an)(m_0-a_0n_0)\) represents a \emph{minimum} of the expression \((v-au)(v_0-a_0u_0)\) for all complex integral values \(n\) whose norm does not exceed a given bound. We may also say that \(\frac{m}{n}\) comes closer to \(a\) than any fraction whose denominator has a smaller norm. For the hypothesis
\[n'n_0'<nn_0\]
implies
\[(m'-an')(m_0'-a_0n_0')>(m-an)(m_0-a_0n_0)\]
and dividing corresponding sides of these two inequalities, which run in opposite directions, we conclude that
\[\text{norm }\left(\frac{m'}{n'}-a\right)>\text{ norm }\left(\frac{m}{n}-a\right).\]

Finally, we can give a complete and rigorous proof of a theorem on the fractions \(\frac{m}{n}\) which I have already given in my Letters to Mr. Jacobi on the theory of numbers.

Let us consider two consecutive minima of the form \(f\) and the two corresponding pairs of complex integers
\[v=m, \quad u=n; \quad v=m', \quad u=n'\]
we can imagine two infinitely close values of \(\delta\), the first giving one pair and the second the other, so that, if \(\varepsilon\) denotes an infinitely small quantity, we have
\[\begin{aligned} (m-an)(m_0-a_0n_0)+\frac{nn_0}{\delta^{2}}&<\frac{\sqrt{2}}{\delta}, \\ (m'-an')(m_0'-a_0n_0')+\frac{n'n_0'}{(\delta+\varepsilon)^{2}}&<\frac{\sqrt{2}}{\delta+\varepsilon}. \end{aligned}\]
\NFolio{HM54}{256}Let us put the second inequality in the form
\[(m'-an')(m_0'-a_0n_0')+\frac{n'n_0'}{\delta^{2}}<\frac{\sqrt{2}}{\delta}+\eta\]
where \(\eta\) is again infinitely small, and multiply its two sides by the corresponding sides of the first. If in the following identity
\[\begin{aligned} &(MM_0+NN_0)(M'M_0'+N'N_0') \\ &\quad=(MM_0'+NN_0')(M_0M'+N_0N')+(M'N-MN')(M_0'N_0-M_0N_0') \end{aligned}\]
(which we find by working out the product on the right-hand side, that of the determinants
\[\begin{vmatrix} N & M \\ N' & M' \end{vmatrix} \text{ and } \begin{vmatrix} N_0 & M_0 \\ N_0' & M_0' \end{vmatrix}\]
) we put
\[\begin{aligned} M&=m-an, & M_0&=m_0-a_0n_0, \\ M'&=m'-an', & M_0'&=m_0'-a_0n_0'; \\ N&=\frac{n}{\delta}, & N_0&=\frac{n_0}{\delta}, \\ N'&=\frac{n'}{\delta}, & N_0'&=\frac{n_0'}{\delta}, \end{aligned}\]
the product of the left-hand sides will take the form
\[\text{norm }\left[(m-an)(m_0'-a_0n_0')+\frac{nn_0'}{\delta^{2}}\right]+\frac{1}{\delta^{2}}\text{ norm }(mn'-m'n)\]
while the product of the right-hand sides is
\[\frac{2}{\delta^{2}}+\frac{\eta\sqrt{2}}{\delta}.\]
Now if we neglect \(\eta\) in comparison with finite quantities and multiply by \(\delta^{2}\), we conclude that
\[\text{norm }(mn'-m'n)<2\]
and since \(m\), \(n\), \(m'\), \(n'\) are complex integers \Fn{One may wonder why Mr. Hermite does not allow for the possibility of the equality norm \((mn'-m'n)=2\). In fact, equality could hold, but then it would be possible to introduce an intermediate approximation satisfying the required condition. E. P.},
\[\text{norm }(mn'-m'n)=1.\]

\NFolio{HM54}{257}This relation between the fractions that correspond to two consecutive approximations establishes the full connection between the present theory and the elementary theory of continued fractions. The principles on which we have relied have, as we see, very quickly enabled us to extend this theory to \emph{complex numbers}. The more natural course of starting from Mr. Dirichlet's procedure for finding the greatest common divisor of two complex quantities would, on the contrary, meet with many difficulties. In particular, it seems to us impossible from this point of view to give a simple proof of the minimum properties of the expressions \(m-an\), \(\frac{m}{n}-a\). These properties characterize the way continued fractions approximate real quantities, and our method gives them at the very outset. Mr. Dirichlet gave the theorem expressed by the relation
\[(m-an)(m_0-a_0n_0)<\frac{1}{2nn_0}\]
with a less precise numerical bound in his admirable memoir on the theory of quadratic forms with complex coefficients and indeterminates. The procedure the illustrious analyst used on that occasion, so ingenious and so simple, leads by the shortest path to an important result, yet it does not seem to me capable of giving the relations between two consecutive approximations, relations we must nevertheless find to bring out in full the analogy between real numbers and complex numbers.

3° \emph{The forms \(f\) with integral coefficients and the same invariant can be divided into a finite number of classes.}

Indeed, the bounds given above for the coefficients of the reduced forms show that for a given invariant the number of these reduced forms is necessarily finite. We can, moreover, find them all by the following method:

Let \(\Delta\) be the given invariant and, to fix our ideas, let us consider only \emph{positive} forms. For \(\mathfrak{A}\) we will take all the real integers that do not exceed \(\sqrt{-2\Delta}\), and to each value of \(\mathfrak{A}\) we will assign a value of \(\mathfrak{B}\) represented by the complex number \NFolio{HM54}{258}\(x+y\sqrt{-1}\), where \(x\), \(y\) form a solution of the congruence
\[x^{2}+y^{2}\equiv\Delta \quad \ModB{\mon{\mathfrak{A}}}\]
and are such that in absolute value
\[2x\leqq\mathfrak{A}, \quad 2y\leqq\mathfrak{A}.\]

As for \(\mathfrak{C}\), we will find it from the relation
\[\mathfrak{B}\mathfrak{B}_0-\mathfrak{A}\mathfrak{C}=\Delta\]
which will always give an integral value. But if in this way we happen to find any forms in which \(\mathfrak{C}\) is \(<\mathfrak{A}\), we must reject them, and the others will evidently be reduced forms.

Take for example the case \(\Delta=-1\). We will have only the value \(\mathfrak{A}=1\), which gives \(\mathfrak{B}=0\) and consequently \(\mathfrak{C}=1\). Thus by the special kind of substitutions we are considering here, all the forms \(f\) of invariant \(-1\) can be reduced to the single form
\[VV_0+UU_0.\]

This result will lead us very simply to Jacobi's theorem on the number of representations of any odd integer as a sum of four squares.

\Head{XII.}
1° \emph{In the theory of the forms \(f\) any odd number \(M\) can be represented by the form \(vv_0+uu_0\).}

In fact, we have proved that the congruence
\[x^{2}+y^{2}\equiv -1 \quad \ModB{\mon{M}}\]
is always solvable for any odd modulus. Now all the forms
\[F=MVV_0+(x+y\sqrt{-1})VU_0+(x-y\sqrt{-1})V_0U+\frac{x^{2}+y^{2}+1}{M}UU_0\]
having the invariant \(-1\) will be equivalent to the unique reduced form \(vv_0+uu_0\) we found in this case. This being so, let
\[\begin{aligned} v&=aV+bU, & v_0&=a_0V_0+b_0U_0, \\ u&=cV+dU, & u_0&=c_0V_0+d_0U_0 \end{aligned}\]
\NFolio{HM54}{259}be any one of the substitutions with determinant \(ad-bc=1\) that give
\[vv_0+uu_0=MVV_0+(x+y\sqrt{-1})VU_0+(x-y\sqrt{-1})V_0U+\frac{x^{2}+y^{2}+1}{M}UU_0\]
Then we will find
\[M=aa_0+cc_0\]
which gives a representation of \(M\) by the form \(vv_0+uu_0\), a sum of four squares when we consider it in the real variables.

But by the theory of the forms \(f\) this representation has the very special property that the two complex integers \(a\) and \(c\) are relatively prime. We are thus led to the following conclusion\Fn{In fact Mr. Hermite does not prove the proposition he states, for though \(a\) and \(c\) are relatively prime, the same need not be true of \(aa_0\) and \(cc_0\). The theorem is probably true all the same. E. P.}:

\emph{Every odd number can be decomposed into four squares, and among these decompositions there are always some in which the sum of two of the squares is relatively prime to the sum of the other two.}

2° We will now use the propositions proved in this memoir to find a general expression for the total number of representations of this kind.

Let us denote this expression by \(\varphi(M)\). It follows from the theorems proved in § \Go{en-4-i378}{VI} that if \(\mu\) denotes the number of solutions of the congruence
\[x^{2}+y^{2}\equiv -1 \quad \ModB{\mon{M}}\]
and \(\delta\) the number of transformations of the form \(vv_0+uu_0\) into itself, we will have
\[\varphi(M)=\mu\delta.\]
Now we will prove as we pursue these researches that \(\delta=8\), so that if we put
\[M=p^{n}p_1^{n_1}\ldots p_{\omega}^{n_{\omega}}\]
we will find
\[\varphi(M)=\frac{8M}{pp_1\ldots p_{\omega}}\left[p-\left(\frac{-1}{p}\right)\right]\left[p_1-\left(\frac{-1}{p_1}\right)\right]\cdots\left[p_{\omega}-\left(\frac{-1}{p_{\omega}}\right)\right].\]
Thus when \(M\) contains only primes \NFolio{HM54}{260}\(\equiv -1 \ModB{\mon{4}}\) and these only to the first power, we will have
\[\left(\frac{-1}{p}\right)=-1, \quad \left(\frac{-1}{p_1}\right)=-1, \quad \ldots\]
and as the formula becomes
\[\varphi(M)=8(p+1)(p_1+1)\ldots(p_{\omega}+1)\]
we recognize the remarkable function that gives the sum of all the divisors of \(M\). But then we see at once that the only decompositions of \(M\) into four squares are those that arise from the proper representations of \(M\), in the theory of the forms \(f\), by \(vv_0+uu_0\). Thus if \(\Phi(M)\) denotes the general expression for all the representations of \(M\) as a sum of four squares, we will have in this case
\[\Phi(M)=\varphi(M)=8(p+1)(p_1+1)\ldots(p_{\omega}+1)\]
as Jacobi found by the theory of elliptic functions.

3° To find \(\Phi(M)\) in general we must turn to the improper representations of \(M\) by the form \(vv_0+uu_0\). We get these representations by putting
\[\begin{aligned} v&=kg, & v_0&=k_0g_0, \\ u&=kh, & u_0&=k_0h_0, \end{aligned}\]
where \(k\) is the greatest common divisor of the complex numbers \(u\) and \(v\). It follows that
\[M=kk_0(gg_0+hh_0)\]
so that \(M\) is divisible by \(kk_0\), and the substitution
\[\begin{aligned} v&=g, & v_0&=g_0, \\ u&=h, & u_0&=h_0, \end{aligned}\]
gives a proper representation of the number \(\frac{M}{kk_0}\) by the form \(vv_0+uu_0\). Having thus found the values
\[\begin{aligned} v&=g, & v_0&=g_0, \\ u&=h, & u_0&=h_0, \end{aligned}\]
we will deduce those for which \(k\) is the greatest common divisor of \(v\) and \(u\) by taking
\[\begin{aligned} v&=kg, & v_0&=k_0g_0, \\ u&=kh, & u_0&=k_0h_0. \end{aligned}\]
\NFolio{HM54}{261}From this we can easily deduce all possible decompositions of a number into four squares.

In fact, let
\[M=\mathrm{m}^{2}+\mathrm{m}'^{2}+\mathrm{m}''^{2}+\mathrm{m}'''^{2}.\]
If, for instance, the two sums \(\mathrm{m}^{2}+\mathrm{m}'^{2}\) and \(\mathrm{m}''^{2}+\mathrm{m}'''^{2}\) have a common divisor, we know from the theory of binary forms that it must be a sum of two squares. Thus the greatest common divisor \(m\) will itself be of the form \(m=\alpha^{2}+\beta^{2}\), and the decomposition in question will arise from a proper representation of \(\frac{M}{m}\) by the form \(vv_0+uu_0\).

4° These very simple considerations lead us to express the function \(\Phi(M)\), which counts all the representations of \(M\) as a sum of four squares, in terms of the function \(\varphi(M)\). In fact, let \(m_1\), \(m_2\), \(\ldots\), \(m_i\) be the various divisors of \(M\) that can be decomposed into two squares, and \(\mu_1\), \(\mu_2\), \(\ldots\), \(\mu_i\) the corresponding numbers of representations by such a sum. We will have
\[\Phi(M)=\mu_1\varphi\left(\frac{M}{m_1}\right)+\mu_2\varphi\left(\frac{M}{m_2}\right)+\ldots+\mu_i\varphi\left(\frac{M}{m_i}\right).\]

This relation will give us Jacobi's theorem, which we will prove in the case where each prime that divides \(M\) occurs only to the first power.

To this end let us decompose \(M\) into two factors \(P\) and \(Q\), the first being the product \(pp_1\ldots p_{\omega}\) of the primes
\[\equiv +1 \quad \ModB{\mon{4}},\]
the second the product \(qq_1\ldots q_{\varpi}\) of the primes
\[\equiv -1 \quad \ModB{\mon{4}}.\]
The divisors that can be decomposed into two squares, denoted in the preceding relation by the letter \(m\), will, as we know, be the several terms of the expansion
\[(1+p)(1+p_1)\ldots(1+p_{\omega}).\]
Now it follows from the theory of binary forms that for a divisor \NFolio{HM54}{262}\(m\) composed of \(\lambda\) prime factors, the corresponding number \(\mu\) will be \(2^{\lambda}\).

Thus we can write the expression for \(\Phi(M)\) as follows:
\[\begin{aligned} \Phi(M)=\varphi(M)&+2\left[\varphi\left(\frac{M}{p}\right)+\varphi\left(\frac{M}{p_1}\right)+\ldots+\varphi\left(\frac{M}{p_{\omega}}\right)\right] \\ &+2^{2}\left[\varphi\left(\frac{M}{pp_1}\right)+\varphi\left(\frac{M}{pp_2}\right)+\ldots+\varphi\left(\frac{M}{p_{\omega-1}p_{\omega}}\right)\right] \\ &+2^{3}\left[\varphi\left(\frac{M}{pp_1p_2}\right)+\varphi\left(\frac{M}{pp_1p_3}\right)+\ldots+\varphi\left(\frac{M}{p_{\omega-2}p_{\omega-1}p_{\omega}}\right)\right], \\ \hdotsfor{2} \end{aligned}\]
Now by what we found above in the general case,
\[\varphi(M)=8(p-1)(p_1-1)\ldots(p_{\omega}-1)(q+1)(q_1+1)\ldots(q_{\varpi}+1)\]
from which we infer the relations
\[\begin{aligned} \varphi\left(\frac{M}{p}\right)&=\frac{\varphi(M)}{p-1}, \\ \varphi\left(\frac{M}{pp_1}\right)&=\frac{\varphi(M)}{(p-1)(p_1-1)}, \\ \varphi\left(\frac{M}{pp_1p_2}\right)&=\frac{\varphi(M)}{(p-1)(p_1-1)(p_2-1)}, \\ \hdotsfor{2}, \end{aligned}\]
so that the expression for \(\Phi(M)\) takes this new form
\[\begin{aligned} \Phi(M)=\varphi(M)\Bigg[1+2\sum\frac{1}{p-1}&+2^{2}\sum\frac{1}{(p-1)(p_1-1)} \\ &+2^{3}\sum\frac{1}{(p-1)(p_1-1)(p_2-1)}+\ldots\Bigg], \end{aligned}\]
where the symbols \(\sum\) denote in turn the sum of the quantities \(\frac{1}{p-1}\), the sum of their products two at a time, three at a time, etc. Now we evidently have here the expansion of the product
\[\left(1+\frac{2}{p-1}\right)\left(1+\frac{2}{p_1-1}\right)\cdots\left(1+\frac{2}{p_{\omega}-1}\right)\]
which reduces to
\[\frac{p+1}{p-1}\cdot \frac{p_1+1}{p_1-1}\cdots\frac{p_{\omega}+1}{p_{\omega}-1}.\]

\NFolio{HM54}{263}Canceling the common factor \((p-1)(p_1-1)\ldots(p_{\omega}-1)\), we therefore find
\[\Phi(M)=8(p+1)(p_1+1)\ldots(p_{\omega}+1)(q+1)(q_1+1)\ldots(q_{\varpi}+1)\]
which is precisely Jacobi's theorem.

We will take up the more complicated case, where the number \(M\) contains prime divisors to arbitrary powers, when we publish the continuation of these researches. We hope then to present it more concisely and more elegantly than we could now.

\Right{Paris, August 1853.}
\selectlanguage{english}\frenchspacing
\UnitStart{5}{No. 5}{5. Equation of the fifth degree (1858)}
\Source{\emph{C.~R.\ Acad.\ Sci.\ Paris} 46 (1858), p.~508; \emph{\OE uvres}~II, pp.~5--12}
\PaperTitle{\NFolio{HM58a}{5}On the Solution of the Equation of the Fifth Degree.}
\Center{\emph{Comptes rendus de l'Académie des Sciences}, vol. XLVI, 1858 (I), p. 508.}
We know that the general equation of the fifth degree can be reduced, by a substitution whose coefficients can be found using no irrationalities beyond square and cube roots, to the form
\[x^{5}-x-a=0.\]
This remarkable result, due to the English geometer Mr. Jerrard, is the most important step taken in the algebraic theory of equations of the fifth degree since Abel proved it impossible to solve them by radicals. For this very impossibility makes clear the need to introduce some new analytic element into the search for a solution, and on this account it seems natural to call to our aid the roots of the very simple equation we have just spoken of. Yet to give full justification for using this equation as an essential element in the solution of the general equation, it remained to see whether its simplicity of form really allowed us to learn something of the nature of its roots, so as to grasp what is peculiar and essential in the way these quantities exist, when all we know of them so far is that they cannot be expressed by radicals. Now it is quite remarkable that Mr. Jerrard's equation lends itself so readily to this inquiry and even admits of a genuine \NFolio{HM58a}{6}analytic solution in the sense we are about to explain. In fact, we may take a different view of the question of solving algebraic equations from the one long ago suggested by the solution of equations of the first four degrees, the one to which most attention has been given. Instead of trying to represent the system of roots, so closely bound together when we consider them as functions of the coefficients, by a single formula in radicals with multiple determinations, we may try, as the example of the third degree has shown us, to introduce auxiliary variables and express the roots separately by as many distinct single-valued functions of these new variables. In the case we have just spoken of, that of the equation
\[x^{3}-3x+2a=0\]
we need only, as we know, represent the coefficient \(a\) by the sine of an arc \(\alpha\) for the roots to separate into these three perfectly definite functions
\[2\sin\frac{\alpha}{3}, \quad 2\sin\frac{\alpha+2\pi}{3}, \quad 2\sin\frac{\alpha+4\pi}{3}.\]
Now we have to set out a very similar fact for the equation
\[x^{5}-x-a=0.\]
Only, in place of sines or cosines we will have to introduce the elliptic transcendental functions, and we will first recall their definitions.

If \(K\) and \(K'\) are the periods of the elliptic integral
\[\int\frac{d\varphi}{\sqrt{1-k^{2}\sin^{2}\varphi}}\]
that is,
\[K=\int_{0}^{\frac{\pi}{2}}\frac{d\varphi}{\sqrt{1-k^{2}\sin^{2}\varphi}}, \quad K'=\int_{0}^{\frac{\pi}{2}}\frac{d\varphi}{\sqrt{1-k'^{2}\sin^{2}\varphi}}\]
and if
\[q=e^{-\pi\frac{K'}{K}}\]
we can express the fourth roots of the modulus and its complementary modulus in terms of \(q\) by means of the functions Jacobi discovered, \NFolio{HM58a}{7}as follows:
\[\begin{aligned} \sqrt[4]{k}&=\sqrt{2}\sqrt[8]{q}\frac{1-q^{4}-q^{8}+q^{20}+\ldots}{1+q-q^{2}-q^{5}-\ldots}=\sqrt{2}\sqrt[8]{q}\frac{\sum(-1)^{m}q^{6m^{2}+2m}}{\sum(-1)^{\frac{1}{2}m(m+1)}q^{\frac{1}{2}(3m^{2}+m)}}, \\ &=\sqrt{2}\sqrt[8]{q}\frac{1+q^{2}+q^{6}+q^{12}+\ldots}{1+q+q^{3}+q^{6}+\ldots}=\sqrt{2}\sqrt[8]{q}\frac{\sum q^{4m^{2}+2m}}{\sum q^{2m^{2}+m}}, \\ &=\sqrt{2}\sqrt[8]{q}\frac{1-q-q^{3}+q^{6}+\ldots}{1-2q^{2}+2q^{8}-2q^{18}+\ldots}=\sqrt{2}\sqrt[8]{q}\frac{\sum(-1)^{m}q^{2m^{2}+m}}{\sum(-1)^{m}q^{2m^{2}}}, \\ &=\sqrt{2}\sqrt[8]{q}\frac{1+q+q^{3}+q^{6}+\ldots}{1+2q+2q^{4}+2q^{9}+\ldots}=\sqrt{2}\sqrt[8]{q}\frac{\sum q^{2m^{2}+m}}{\sum q^{m^{2}}}; \\ \sqrt[4]{k'}&=\frac{1-q-q^{2}+q^{5}+q^{7}-q^{12}-\ldots}{1+q-q^{2}-q^{5}-q^{7}-q^{12}+\ldots}=\frac{\sum(-1)^{m}q^{\frac{1}{2}(3m^{2}+m)}}{\sum(-1)^{\frac{1}{2}m(m+1)}q^{\frac{1}{2}(3m^{2}+m)}}, \\ &=\frac{1-q-q^{3}+q^{6}+q^{10}-\ldots}{1+q+q^{3}+q^{6}+q^{10}+\ldots}=\frac{\sum(-1)^{m}q^{2m^{2}+m}}{\sum q^{2m^{2}+m}}, \\ &=\frac{1-2q+2q^{4}-2q^{9}+2q^{16}-\ldots}{1-2q^{2}+2q^{8}-2q^{18}+2q^{32}-\ldots}=\frac{\sum(-1)^{m}q^{m^{2}}}{\sum(-1)^{m}q^{2m^{2}}}, \\ &=\frac{1-2q^{2}+2q^{8}-2q^{18}+2q^{32}-\ldots}{1+2q+2q^{4}+2q^{9}+2q^{16}+\ldots}=\frac{\sum(-1)^{m}q^{2m^{2}}}{\sum q^{m^{2}}}. \end{aligned}\]
Putting
\[q=e^{i\pi\omega}\]
we will denote \(\sqrt[4]{k}\) by \(\varphi(\omega)\) and \(\sqrt[4]{k'}\) by \(\psi(\omega)\). As functions of this variable \(\omega\) they are thus free from the ambiguity due to the factor \(\sqrt[8]{q}\), and I will state their fundamental properties in a few words. They follow from these \NFolio{HM58a}{8}relations, the proof of which is immediate:
\[\begin{aligned} \varphi^{8}(\omega)+\psi^{8}(\omega)&=1, \\ \varphi\left(-\frac{1}{\omega}\right)&=\psi(\omega), \\ \varphi(\omega+1)&=e^{\frac{i\pi}{8}}\frac{\varphi(\omega)}{\psi(\omega)}, \\ \psi(\omega+1)&=\frac{1}{\psi(\omega)}. \end{aligned}\]
We infer that \(\varphi\left(\frac{c+d\omega}{a+b\omega}\right)\) and \(\psi\left(\frac{c+d\omega}{a+b\omega}\right)\) are simply expressed in terms of \(\varphi(\omega)\) and \(\psi(\omega)\), where \(a\), \(b\), \(c\), \(d\) are any integers subject only to the condition
\[ad-bc=1.\]
The relations we reach in this way are of great importance both for our present purpose and for the theory of elliptic functions and its applications to arithmetic. I will therefore state them, confining myself for brevity to the values of \(\varphi\left(\frac{c+d\omega}{a+b\omega}\right)\). To this end I observe that the congruence
\[ad-bc\equiv 1 \quad \ModB{\mon{2}}\]
has six distinct solutions, given in this table:
\[\begin{array}{|l|c|c|c|c|} \multicolumn{1}{c}{} & \multicolumn{1}{c}{a} & \multicolumn{1}{c}{b} & \multicolumn{1}{c}{c} & \multicolumn{1}{c}{d} \\ \hline \text{I.} & 1 & 0 & 0 & 1 \\ \hline \text{II.} & 0 & 1 & 1 & 0 \\ \hline \text{III.} & 1 & 1 & 0 & 1 \\ \hline \text{IV.} & 1 & 1 & 1 & 0 \\ \hline \text{V.} & 1 & 0 & 1 & 1 \\ \hline \text{VI.} & 0 & 1 & 1 & 1 \\ \hline \end{array}\]
\NFolio{HM58a}{9}These give as many different forms for the expressions \(\frac{c+d\omega}{a+b\omega}\). With this understood, we will have for the six cases in turn the equations
\[\varphi\left(\frac{c+d\omega}{a+b\omega}\right)=\varphi(\omega)e^{\frac{i\pi}{8}[d(c+d)-1]} \tag{I}\]
\[\varphi\left(\frac{c+d\omega}{a+b\omega}\right)=\psi(\omega)e^{\frac{i\pi}{8}[c(c-d)-1]} \tag{II}\]
\[\varphi\left(\frac{c+d\omega}{a+b\omega}\right)=\frac{1}{\varphi(\omega)}e^{\frac{i\pi}{8}[d(d-c)-1]} \tag{III}\]
\[\varphi\left(\frac{c+d\omega}{a+b\omega}\right)=\frac{1}{\psi(\omega)}e^{\frac{i\pi}{8}[c(c+d)-1]} \tag{IV}\]
\[\varphi\left(\frac{c+d\omega}{a+b\omega}\right)=\frac{\varphi(\omega)}{\psi(\omega)}e^{\frac{i\pi}{8}cd} \tag{V}\]
\[\varphi\left(\frac{c+d\omega}{a+b\omega}\right)=\frac{\psi(\omega)}{\varphi(\omega)}e^{-\frac{i\pi}{8}cd}. \tag{VI}\]

Let us recall one more fundamental property. If \(n\) denotes a prime number and we put
\[v=\varphi(n\omega), \quad u=\varphi(\omega)\]
\(v\) and \(u\) are connected by an equation of degree \(n+1\). This gives us a new type of algebraic equation whose roots separate analytically on the introduction of a new variable. Indeed, if \(\varepsilon\) denotes a number equal to \(1\) or \(-1\) according as \(2\) is a quadratic residue or nonresidue modulo \(n\), the \(n+1\) roots \(v\) will be
\[\varepsilon\varphi(n\omega) \text{ and } \varphi\left(\frac{\omega+16m}{n}\right)\]
where \(m\) is an integer taken modulo \(n\)\Fn{Mr. Sohnke determined \(\varepsilon\) in an excellent paper published in vol. 16 of the \emph{Journal de Crelle} under the title \emph{Æquationes modulares pro transformatione functionum ellipticarum.}\Qm{3}}\Qt{3}{``Modular equations for the transformation of elliptic functions.''}. But without dwelling here on the other remarkable properties of modular equations, I will confine myself to the very important fact announced by Galois, that we can \NFolio{HM58a}{10}lower their degree by one in the cases
\[n=5, \quad n=7 \text{ and } n=11.\]
Though we have only a few fragments of his work on this question, it is not difficult, by following the path he opened, to recover the proof of this beautiful proposition. But in this way we can only make sure that the reduction is possible, and an important gap still had to be filled before we could carry the matter through to the end\Fn{After my first researches, which remained unpublished, though the results had been announced (\emph{Œuvres de Jacobi}, vol. II, p. 249), a distinguished Italian geometer, Mr. Betti, published a paper on the same subject in the \emph{Annales de Mr. Tortolini.}}. After attempts that go back many years, I have found that for the modular equation of the sixth degree
\[u^{6}-v^{6}+5u^{2}v^{2}(u^{2}-v^{2})+4uv(1-u^{4}v^{4})=0\]
one can easily reach this end by considering the following function:
\[\begin{aligned} \Phi(\omega)=-\left[\varphi(5\omega)+\varphi\left(\frac{\omega}{5}\right)\right]&\left[\varphi\left(\frac{\omega+16}{5}\right)-\varphi\left(\frac{\omega+4\cdot 16}{5}\right)\right] \\ \times&\left[\varphi\left(\frac{\omega+2\cdot 16}{5}\right)-\varphi\left(\frac{\omega+3\cdot 16}{5}\right)\right]. \end{aligned}\]
In fact, the quantities
\[\Phi(\omega), \quad \Phi(\omega+16), \quad \Phi(\omega+2\cdot 16), \quad \Phi(\omega+3\cdot 16), \quad \Phi(\omega+4\cdot 16)\]
are the roots of an equation of the fifth degree whose coefficients are rational functions of \(\varphi(\omega)\), namely
\[\Phi^{5}-2^{4}\cdot 5^{3}\Phi\varphi^{4}(\omega)\psi^{16}(\omega)-2^{6}\sqrt{5^{5}}\varphi^{3}(\omega)\psi^{16}(\omega)[1+\varphi^{8}(\omega)]=0.\]
Now we see that we reduce this equation to Mr. Jerrard's simply by putting
\[\Phi=\sqrt[4]{2^{4}5^{3}}\varphi(\omega)\psi^{4}(\omega)x\]
for this gives
\[x^{5}-x-\frac{2}{\sqrt[4]{5^{5}}}\frac{1+\varphi^{8}(\omega)}{\varphi^{2}(\omega)\psi^{4}(\omega)}=0.\]
\NFolio{HM58a}{11}Thus to express the roots of the equation
\[x^{5}-x-a=0\]
by the function \(\Phi(\omega)\) we need only find \(\omega\) or rather \(\varphi(\omega)\) from the following condition:
\[\frac{2}{\sqrt[4]{5^{5}}}\frac{1+\varphi^{8}(\omega)}{\varphi^{2}(\omega)\psi^{4}(\omega)}=a.\]

For simplicity put
\[A=\frac{\sqrt[4]{5^{5}}}{2}a\]
and take as our unknown \(\varphi^{4}(\omega)\), or the modulus \(k\) itself of the elliptic integral. We will arrive at an equation of the fourth degree
\[k^{4}+A^{2}k^{3}+2k^{2}-A^{2}k+1=0\]
which admits of an analytic solution from precisely the point of view we take here. For if we put
\[\frac{4}{A^{2}}=\sin\alpha\]
we will find these expressions for the roots
\[k=\operatorname{tang}\frac{\alpha}{4}, \quad \operatorname{tang}\frac{\alpha+2\pi}{4}, \quad \operatorname{tang}\frac{\pi-\alpha}{4}, \quad \operatorname{tang}\frac{3\pi-\alpha}{4}.\]
Choosing one of them as modulus, so as to deduce the corresponding value of \(\omega\), we will have for the roots of Mr. Jerrard's equation the following values of \(x\):
\[\begin{gathered} \frac{1}{\sqrt[4]{2^{4}5^{3}}}\frac{\Phi(\omega)}{\varphi(\omega)\psi^{4}(\omega)}, \quad \frac{1}{\sqrt[4]{2^{4}5^{3}}}\frac{\Phi(\omega+16)}{\varphi(\omega)\psi^{4}(\omega)}, \quad \frac{1}{\sqrt[4]{2^{4}5^{3}}}\frac{\Phi(\omega+2\cdot 16)}{\varphi(\omega)\psi^{4}(\omega)}, \\ \frac{1}{\sqrt[4]{2^{4}5^{3}}}\frac{\Phi(\omega+3\cdot 16)}{\varphi(\omega)\psi^{4}(\omega)}, \quad \frac{1}{\sqrt[4]{2^{4}5^{3}}}\frac{\Phi(\omega+4\cdot 16)}{\varphi(\omega)\psi^{4}(\omega)}. \end{gathered}\]
We have thus solved the equation in the sense that the roots are represented separately by single-valued functions. As for the numerical calculation, the series in the numerator and denominator of \(\varphi(\omega)\) converge with extraordinary rapidity, so it will be very short even when \(q\) is imaginary, for we \NFolio{HM58a}{12}know that its absolute value can always be brought below the bound \(e^{-\pi\sqrt{\frac{3}{4}}}=0,0658\). We can also expand in ascending powers of \(q\), which gives, on putting \(q^{\frac{1}{5}}=\mathfrak{q}\) for simplicity,
\[\Phi(\omega)=\sqrt{2^{3}5}\sqrt[8]{\mathfrak{q}^{3}}(1+\mathfrak{q}-\mathfrak{q}^{2}+\mathfrak{q}^{3}-8\mathfrak{q}^{5}-9\mathfrak{q}^{6}+8\mathfrak{q}^{7}-9\mathfrak{q}^{8}+\ldots)\]
and for the square and cube of \(\Phi(\omega)\) we should find
\[\begin{aligned} \Phi^{2}(\omega)&=2^{3}5\sqrt[4]{\mathfrak{q}^{3}}(1+2\mathfrak{q}-\mathfrak{q}^{2}+3\mathfrak{q}^{4}-18\mathfrak{q}^{5}-33\mathfrak{q}^{6}+14\mathfrak{q}^{7}+\ldots), \\ \Phi^{3}(\omega)&=\sqrt{2^{9}5^{3}}\sqrt[8]{\mathfrak{q}^{9}}(1+3\mathfrak{q}-2\mathfrak{q}^{3}+6\mathfrak{q}^{4}-24\mathfrak{q}^{5}-79\mathfrak{q}^{6}+\ldots). \end{aligned}\]
The first of the series in parentheses lacks the powers of \(\mathfrak{q}\) whose exponents are \(\equiv 4, \mon{5}\). The second and third lack the powers whose exponents are \(\equiv 3\) and \(\equiv 2, \mon{5}\) in that order. Moreover, changing \(\omega\) to \(\omega+16m\) will amount to multiplying the quantity \(\mathfrak{q}\) by the various fifth roots of unity.

Finally, I will observe that the system of five functions \(\Phi(\omega+16m)\) has, under the substitutions \(\frac{c+d\omega}{a+b\omega}\) belonging to the first class, properties entirely like those of \(\varphi(\omega)\). Indeed, if for brevity we put
\[\Phi(\omega+16m)=\Phi_m(\omega)\]
we will find, for instance,
\[\begin{aligned} \Phi_m(\omega+2a)&=\Phi_{m+2a}(\omega)e^{-\frac{i\pi a}{4}}, \\ \Phi_m\left(\frac{\omega}{1+2a\omega}\right)&=\Phi_{4a^{3}+m+2am^{2}+3a^{2}m^{3}}(\omega); \end{aligned}\]
where the subscript, which is cubic in \(m\), is taken modulo 5.

At one of the next meetings I will have the honor of presenting to the Academy the analogous results I have reached for the reduction of the modular equation of the eighth degree to the seventh and of the modular equation of the twelfth degree to the eleventh.

\selectlanguage{english}\frenchspacing
\UnitStart{6}{No. 6}{6. Letter to Tannery (1900)}
\Source{\emph{\OE uvres}~II, pp.~13--21}
\PaperTitle{\NFolio{HM58a}{13}Letter from Charles Hermite to Mr. Jules Tannery on Modular Functions \Fn{We reproduce a letter from Hermite to Mr. Jules Tannery which contains the proof of the formulas merely stated in the preceding article on the equation of the fifth degree. Messrs. Tannery and Molk have already published this letter in their \emph{Traité sur la théorie des fonctions elliptiques}, interspersing a few supplementary explanations with references to certain parts of the \emph{Traité}. Here we give the very text of Hermite's letter, which Mr. Tannery was kind enough to send us. We have corrected only a few slight oversights. E. P.}.}
\Right{``Saint-Jean-de-Luz, Villa Bel-air, September 24, 1900.}
``My dear friend,

``Here I am to keep my word and, very late in the day, I must confess, to fulfill my promise to prove for you the formulas concerning the quantities \(\varphi\left(\frac{c+d\omega}{a+b\omega}\right)\) that I gave in my old article \emph{Sur l'équation du cinquième degré.}

``The good sea air has helped me shake off the lethargy that kept me from my work. I take advantage of it to escape the reproaches of my conscience and, supposing you have the article before you, I take up the question as follows.

``I start from the formulas on pages 2 and 3, which express \(\sqrt[4]{k}\) and \(\sqrt[4]{k'}\) as single-valued functions of \(q\) or rather of \(\omega\), when we put \(\omega=\frac{iK'}{K}\). Of these extremely important formulas, which we owe to Jacobi, this is the one I will consider here:
\[\sqrt[4]{k'}=\frac{1-2q+2q^{4}+\ldots}{1-2q^{2}+2q^{8}+\ldots}=\frac{\sum(-1)^{n}q^{n^{2}}}{\sum(-1)^{n}q^{2n^{2}}} \quad (n=0, \pm 1, \pm 2, \ldots).\]

\NFolio{HM58a}{14}``I will first introduce the quantity \(\omega\) here, using in place of the functions \(\Theta\), \(H\), \(\ldots\) the series
\[\theta_{\mu,\nu}(x)=\sum(-1)^{n\nu}e^{i\pi\left[(2n+\mu)x+\frac{\omega}{4}(2n+\mu)^{2}\right]} \quad (n=0, \pm 1, \pm 2, \ldots)\]
[\emph{see} my article \emph{Sur quelques formules relatives à la transformation des fonctions elliptiques} (\emph{Journ. de Liouville}, 1858)], and I will write
\[\sqrt[4]{k'}=\frac{\theta_{0,1}(0\,|\,\omega)}{\theta_{0,1}(0\,|\,2\omega)}\]
or more simply
\[\sqrt[4]{k'}=\frac{\theta_{0,1}(\omega)}{\theta_{0,1}(2\omega)}.\]
As you know, I have put
\[\sqrt[4]{k}=\varphi(\omega), \quad \sqrt[4]{k'}=\psi(\omega)\]
so we will have
\[\psi\left(\frac{c+d\omega}{a+b\omega}\right)=\frac{\theta_{0,1}\left(\frac{c+d\omega}{a+b\omega}\right)}{\theta_{0,1}\left(2\frac{c+d\omega}{a+b\omega}\right)}.\]
In this equality \(a\), \(b\), \(c\), \(d\) denote integers subject to the condition \(ad-bc=1\). I will suppose they fall under the first case (page 4), where \(b\) and \(c\) are even, \(a\) and \(d\) odd, and I will put
\[b=2b', \quad 2c=c'\]
we will thus have
\[\psi\left(\frac{c+d\omega}{a+b\omega}\right)=\frac{\theta_{0,1}\left(\frac{c+d\omega}{a+b\omega}\right)}{\theta_{0,1}\left(\frac{c'+d\cdot 2\omega}{a+b'\cdot 2\omega}\right)}\]
and since we still have the condition \(ad-b'c'=1\), the question reduces to that of the transformation of the function \(\theta_{\mu,\nu}(x)\). In the article I cited just now I found the following results, which I will now use.

``In general, for any values of \(a\), \(b\), \(c\), \(d\), let
\[\begin{aligned} \mu_1&=a\mu+b\nu+ab, \\ \nu_1&=c\mu+d\nu+cd, \\ \delta&=e^{-\frac{i\pi}{4}(ac\mu^{2}+2bc\mu\nu+bd\nu^{2}+2abc\mu+2abd\nu+ab^{2}c)}; \end{aligned}\]
\NFolio{HM58a}{15}and then, supposing \(b\) positive, let
\[\begin{aligned} S&=\sum e^{-\frac{i\pi a}{b}\left(\rho-\frac{1}{2}b\right)^{2}} \quad (\rho=0, 1, 2, \ldots, b-1), \\ T&=\frac{S\delta}{\sqrt{-ib(a+b\omega)}}, \end{aligned}\]
the sign of the square root being chosen to make its real part positive. We will have the equality
\[\theta_{\mu,\nu}[(a+b\omega)x,\omega]e^{i\pi b(a+b\omega)x^{2}}=T\theta_{\mu_1,\nu_1}\left(x,\frac{c+d\omega}{a+b\omega}\right)\]
and for \(x=0\) we conclude that
\[\theta_{\mu,\nu}(\omega)=T\theta_{\mu_1,\nu_1}\left(\frac{c+d\omega}{a+b\omega}\right).\]

``We can always make \(b\) positive by changing the signs of the four integers \(a\), \(b\), \(c\), \(d\), as we are free to do. We can then express the sum \(S\) as follows by means of the symbol \(\left(\frac{a}{b}\right)\) from the theory of quadratic residues.

``Suppose \(b\) is even. I will put \(b=2^{k}b_1\), where \(b_1\) is odd, and according as the exponent \(k\) is even or odd we will have
\[S=\sqrt{b}\left(\frac{-a}{b_1}\right)e^{\frac{i\pi}{8}[a^{2}+1+3(ab_1+1)^{2}+(b_1-1)^{2}]}\]
or
\[S=\sqrt{b}\left(\frac{-a}{b_1}\right)e^{\frac{i\pi}{8}[2+3(ab_1+1)^{2}+(b_1-1)^{2}]}.\]

``I will now apply these formulas, giving every detail of the calculation, to the quantities
\[\theta_{0,1}\left(\frac{c+d\omega}{a+b\omega}\right) \text{ and } \theta_{0,1}\left(\frac{c'+d\cdot 2\omega}{a+b'\cdot 2\omega}\right).\]
I will suppose we have
\[a\equiv 1, \quad b\equiv 0, \quad c\equiv 0, \quad d\equiv 1 \quad \ModB{\mon{2}}.\]
So it is the first of the six cases that we will have to consider. We will soon see that all the others follow from it at once.

``First let \(\mu=0\), \(\nu=1\). Of the two numbers
\[\begin{aligned} \mu_1&=b+ab, \\ \nu_1&=d+cd, \end{aligned}\]
\NFolio{HM58a}{16}the first is even, indeed a multiple of 4, and the second is odd. Since in general we have
\[\theta_{2\mu,2\nu+1}(x,\omega)=(-1)^{\mu}\theta_{0,1}(x,\omega)\]
we conclude that
\[\theta_{0,1}(\omega)=T\cdot \theta_{0,1}\left(\frac{c+d\omega}{a+b\omega}\right).\]

``I may add that we can give a simpler form to the quantity
\[\delta=e^{-\frac{i\pi}{4}(bd+2abd+ab^{2}c)}\]
that enters into the value of the factor
\[T=\frac{S\delta}{\sqrt{-ib(a+b\omega)}}.\]
Indeed the assumptions made about the integers \(a\), \(b\), \(c\), \(d\) give the congruence
\[bd+2abd+ab^{2}c\equiv -bd \quad \ModB{\mon{8}}\]
which allows us to write
\[\delta=e^{\frac{i\pi}{4}bd}.\]

``If we turn next to the quantity \(\theta_{0,1}\left(\frac{c'+d\cdot 2\omega}{a+b'\cdot 2\omega}\right)\), where \(b'=\frac{b}{2}\) and \(c'=2c\) take the places of \(b\) and \(c\) while \(a\) and \(d\) stay the same, we have
\[\begin{aligned} \mu_1&=b'+ab', \\ \nu_1&=d+c'd; \end{aligned}\]
the first of these two numbers is again even and the second odd, but \(\mu_1\) need not be divisible by 4, and consequently we have the equality
\[\theta_{0,1}(2\omega)=(-1)^{\frac{b'+ab'}{2}}T'\cdot \theta_{0,1}\left(\frac{c'+d\cdot 2\omega}{a+b'\cdot 2\omega}\right)\]
where \(T'\) denotes the value the factor \(T\) takes in this second case.

``Let \(\delta'\) and \(S'\) also denote the new values of \(\delta\) and \(S\). We will have
\[T'=\frac{S'\delta'}{\sqrt{-ib'(a+b'\cdot 2\omega)}}\]
\NFolio{HM58a}{17}that is,
\[T'=\frac{S'\delta'}{\sqrt{-\frac{1}{2}ib(a+b\omega)}}\]
and we conclude that
\[\frac{T'}{T}=\sqrt{2}\frac{S'\delta'}{S\delta}.\]

``Let me pause at this formula and observe first that in passing from \(S\) to \(S'\) we replace the number \(b\) by \(\frac{b}{2}\). Since we put \(b=2^{k}b_1\), it follows that the exponent \(k\) changes by one from one sum to the other. Comparing the values of \(S\) and \(S'\) therefore gives us the equality
\[S'=\frac{1}{\sqrt{2}}e^{\frac{i\pi}{8}(a^{2}-1)}S\]
from which we have
\[\frac{T'}{T}=\frac{e^{\frac{i\pi}{8}(a^{2}-1)}\delta'}{\delta}.\]

``With this understood, let us write the factor \((-1)^{\frac{b'+ab'}{2}}\) in the form \(e^{\frac{i\pi}{4}(b+ab)}\) and use the expression for \(\delta'\), namely
\[\delta'=e^{-\frac{i\pi}{4}(b'd+2ab'd+ab'^{2}c')}=e^{-\frac{i\pi}{8}(bd+2abd+ab^{2}c)}\]
we will thus have
\[(-1)^{\frac{b'+ab'}{2}}\frac{T'}{T}=e^{\frac{i\pi}{8}[a^{2}-1+2b(1+a)-3bd-2abd-ab^{2}c]}.\]

``Now it is easy to verify the following congruence:
\[2b(1+a)-3bd-2abd-ab^{2}c\equiv -ab \quad \ModB{\mon{16}} \tag{A}\]
for if we bring all the terms to one side and divide by \(b\), which is even, we can write it
\[2(1-ad)+3(a-d)-abc\equiv 0 \quad \ModB{\mon{8}}\]
and then, by the condition \(ad-bc=1\),
\[-2bc+3(a-d)-a(ad-1)\equiv 0 \quad \ModB{\mon{8}}\]
but since \(b\) and \(c\) are even and \(a\) odd, we have
\[2bc\equiv 0,\quad a^{2}\equiv 1 \quad \ModB{\mon{8}}\]
so it will become simply
\[4(a-d)\equiv 0 \quad \ModB{\mon{8}}\]
\NFolio{HM58a}{18}which indeed holds since \(a\) and \(d\) are odd. Consequently we have
\[(-1)^{\frac{b'+ab'}{2}}\frac{T'}{T}=e^{\frac{i\pi}{8}(a^{2}-ab-1)}.\]

``Next, from the expression we started with,
\[\psi(\omega)=\frac{\theta_{0.1}(\omega)}{\theta_{0,1}(2\omega)}\]
we find the fundamental relation
\[\EqKey{en-eq-477-I}\psi\left(\frac{c+d\omega}{a+b\omega}\right)=\psi(\omega)e^{\frac{i\pi}{8}(a^{2}-ab-1)}. \tag{I}\]

``From this we deduce the two systems of formulas for the functions \(\varphi(\omega)\) and \(\psi(\omega)\) for all the cases that arise when we take the integers \(a\), \(b\), \(c\), \(d\) modulo 2. These cases are shown in the following table, which I gave in my article \emph{Sur l'Équation du cinquième degré}:
\[\begin{array}{|l|c|c|c|c|} \hline  & a & b & c & d \\ \hline \text{I}\ldots & 1 & 0 & 0 & 1 \\ \hline \text{II}\ldots & 0 & 1 & 1 & 0 \\ \hline \text{III}\ldots & 1 & 1 & 0 & 1 \\ \hline \text{IV}\ldots & 1 & 1 & 1 & 0 \\ \hline \text{V}\ldots & 1 & 0 & 1 & 1 \\ \hline \text{VI}\ldots & 0 & 1 & 1 & 1 \\ \hline \end{array}\]

``First, in equation \Go{en-eq-477-I}{(I)}, I change \(\omega\) to \(-\frac{1}{\omega}\) and \(a\), \(b\), \(c\), \(d\) to \(b\), \(-a\), \(d\), \(-c\). We thus find
\[\EqKey{en-eq-479-II}\psi\left(\frac{c+d\omega}{a+b\omega}\right)=\varphi(\omega)e^{\frac{i\pi}{8}(b^{2}+ab-1)}. \tag{II}\]

\NFolio{HM58a}{19}``Next, in the same equation, I replace \(\omega\) by \(\omega-1\), \(a\) and \(c\) by \(a+b\) and \(c+d\). This gives
\[\EqKey{en-eq-480-V}\psi\left(\frac{c+d\omega}{a+b\omega}\right)=\frac{1}{\psi(\omega)}e^{\frac{i\pi}{8}(a^{2}+ab-1)}. \tag{V}\]
Turning to equation \Go{en-eq-479-II}{(II)}, I change \(\omega\) to \(\omega+1\), \(a\) and \(c\) to \(a-b\) and \(c-d\), which gives
\[\psi\left(\frac{c+d\omega}{a+b\omega}\right)=\frac{\varphi(\omega)}{\psi(\omega)}e^{\frac{i\pi}{8}ab}. \tag{IV}\]

``In \Go{en-eq-480-V}{(V)} I go on to replace \(\omega\) by \(-\frac{1}{\omega}\) and \(a\), \(b\), \(c\), \(d\) by \(b\), \(-a\), \(d\), \(-c\), and I find
\[\psi\left(\frac{c+d\omega}{a+b\omega}\right)=\frac{1}{\varphi(\omega)}e^{\frac{i\pi}{8}(b^{2}-ab-1)}. \tag{VI}\]

``To complete the system of formulas we seek, I have only to change, in this equation, \(\omega\) to \(\omega-1\), \(a\) and \(c\) to \(a+b\) and \(c+d\). We thus find
\[\psi\left(\frac{c+d\omega}{a+b\omega}\right)=\frac{\psi(\omega)}{\varphi(\omega)}e^{-\frac{i\pi}{8}ab} \tag{III}\]
by using the equality
\[\varphi(\omega-1)=e^{-\frac{i\pi}{8}}\frac{\varphi(\omega)}{\psi(\omega)}.\]

``Here are the results now, brought together alongside the six cases listed in the preceding table:
\[\psi\left(\frac{c+d\omega}{a+b\omega}\right)=\psi(\omega)e^{\frac{i\pi}{8}(a^{2}-ab-1)} \tag*{I.}\]
\[\psi\left(\frac{c+d\omega}{a+b\omega}\right)=\varphi(\omega)e^{\frac{i\pi}{8}(b^{2}+ab-1)} \tag*{II.}\]
\[\psi\left(\frac{c+d\omega}{a+b\omega}\right)=\frac{\psi(\omega)}{\varphi(\omega)}e^{-\frac{i\pi}{8}ab} \tag*{III.}\]
\[\psi\left(\frac{c+d\omega}{a+b\omega}\right)=\frac{\varphi(\omega)}{\psi(\omega)}e^{\frac{i\pi}{8}ab} \tag*{IV.}\]
\[\psi\left(\frac{c+d\omega}{a+b\omega}\right)=\frac{1}{\psi(\omega)}e^{\frac{i\pi}{8}(a^{2}+ab-1)} \tag*{V.}\]
\[\psi\left(\frac{c+d\omega}{a+b\omega}\right)=\frac{1}{\varphi(\omega)}e^{\frac{i\pi}{8}(b^{2}-ab-1)}. \tag*{VI.}\]

\NFolio{HM58a}{20}``Finally I must add the formulas for the function \(\varphi(\omega)\). To this end I will replace \(a\), \(b\), \(c\), \(d\) by \(-c\), \(-d\), \(a\), \(b\). This changes
\[\psi\left(\frac{c+d\omega}{a+b\omega}\right)\]
into
\[\varphi\left(\frac{c+d\omega}{a+b\omega}\right)\]
and in place of the various cases
\[\text{(I)},\quad \text{(II)},\quad \text{(III)},\quad \text{(IV)},\quad \text{(V)},\quad \text{(VI)}\]
we have these
\[\text{(II)},\quad \text{(I)},\quad \text{(VI)},\quad \text{(V)},\quad \text{(IV)},\quad \text{(III)}.\]

``We thus have this second system of relations
\[\varphi\left(\frac{c+d\omega}{a+b\omega}\right)=\varphi(\omega)e^{\frac{i\pi}{8}(d^{2}+cd-1)} \tag*{I.}\]
\[\varphi\left(\frac{c+d\omega}{a+b\omega}\right)=\psi(\omega)e^{\frac{i\pi}{8}(c^{2}-cd-1)} \tag*{II.}\]
\[\varphi\left(\frac{c+d\omega}{a+b\omega}\right)=\frac{1}{\varphi(\omega)}e^{\frac{i\pi}{8}(d^{2}-cd-1)} \tag*{III.}\]
\[\varphi\left(\frac{c+d\omega}{a+b\omega}\right)=\frac{1}{\psi(\omega)}e^{\frac{i\pi}{8}(c^{2}+cd-1)} \tag*{IV.}\]
\[\varphi\left(\frac{c+d\omega}{a+b\omega}\right)=\frac{\varphi(\omega)}{\psi(\omega)}e^{\frac{i\pi}{8}cd} \tag*{V.}\]
\[\varphi\left(\frac{c+d\omega}{a+b\omega}\right)=\frac{\psi(\omega)}{\varphi(\omega)}e^{-\frac{i\pi}{8}cd}. \tag*{VI.}\]

``I observe finally that the two sets of formulas we proved for the case where \(b\) is positive hold in all cases, as we see by changing \(a\), \(b\), \(c\), \(d\) to \(-a\), \(-b\), \(-c\), \(-d\).

``These are indeed the results I stated, and I reproach myself for having taken so long to give you the proof you asked me for\Fn{The preceding formulas do not all have the same form as those in the Note on the equation of the fifth degree (p. 9 of this volume), but they reduce to them if one takes account of the congruences the integers \(a\), \(b\), \(c\), \(d\) satisfy. E. P.}. But this proof, I must admit, \emph{opere peracto}\Qm{4}\Qt{4}{``now that the work is done''}, does not satisfy me at all. It is long, and above all \NFolio{HM58a}{21}indirect. It rests entirely on a chance encounter with a formula of Jacobi's, forgotten and all but lost among so many discoveries due to his genius. I send it to you, my dear friend, \emph{valeat quantum}\Qm{5}\Qt{5}{``for what it is worth''}, and let you know that I will be back in a few days and at your disposal for anything you may wish to ask me. And we will talk of other things besides Analysis. We will argue, we will quarrel. From my stay so near Spain I am bringing back some Spanish ladies' cigarettes. If you don't come and smoke some with your collaborator of today, your teacher of long ago, you have the heart of a tiger.

``\emph{Totus tuus et toto corde.}\Qm{6}\Qt{6}{``Wholly yours and with all my heart.''}

\Right{``\Name{Ch.} HERMITE.''}
\selectlanguage{english}\frenchspacing
\UnitStart{7}{No. 7}{7. Equation of the fourth degree (1858)}
\Source{\emph{C.~R.\ Acad.\ Sci.\ Paris} 46 (1858), p.~715; \emph{\OE uvres}~II, pp.~22--29}
\PaperTitle{\NFolio{HM58b}{22}On the Solution of the Equation of the Fourth Degree.}
\Center{\emph{Comptes rendus de l'Académie des Sciences}, vol. XLVI, 1858 (I), p. 715.}
The theory of cubic forms in three indeterminates leads to several remarkable equations of the fourth degree which play an important part, in particular, in finding the points of inflection of curves of the third order. In studying these equations I noticed their very close affinity with those we meet in the transformation of the third order of elliptic functions. It seemed to me worth pausing over this connection, which may perhaps lead us to compare in the same way the equations of the ninth degree on which the coordinates of the points of inflection depend with the one that arises when we wish, for instance, to express \(\operatorname{sin\,am}\frac{x}{3}\) in terms of \(\operatorname{sin\,am}x\). This analogy has, moreover, opened the way for me to represent the roots of the general equation of the fourth degree by elliptic transcendental functions, which was the result I chiefly wished to reach. Before I describe this inquiry, which is naturally connected with those I had the honor of communicating to the Academy on the equation of the fifth degree, I will recall the origin and indicate the main properties of these special equations of the fourth degree to which the theory of cubic forms in three indeterminates leads.

Using the same notation as Mr. Cayley\Fn{For the expressions for \(HU\), \(PU\), etc., I refer the reader to the learned geometer's fine paper published in the \emph{Transactions de la Société Royale} under the title \emph{Third memoir upon Quantics}, and shall confine myself here to giving their canonical forms, which are
\[\begin{aligned} U&=x^{3}+y^{3}+z^{3}+6lxyz, \\ HU&=l^{2}(x^{3}+y^{3}+z^{3})-(1+2l^{3})xyz, \\ PU&=-l(x^{3}+y^{3}+z^{3})-(1-4l^{3})xyz, \\ QU&=(1-10l^{3})(x^{3}+y^{3}+z^{3})-6l^{2}(5+4l^{3})xyz, \\ S&=-4l+4l^{4}, \\ T&=1-20l^{3}-8l^{6}, \\ S_1&=1+8l^{3}. \end{aligned}\]
}, \NFolio{HM58b}{23}let \(U\) be any cubic form, \(HU\), \(PU\), \(QU\) the covariant and the two adjoint forms of the third degree in the indeterminates, \(S\) and \(T\) Mr. Aronhold's two invariants, and \(S_1\) a quantity defined by the condition
\[S^{3}+S_1^{3}=T^{2}\]
then these equations will be
\[\EqKey{en-eq-492-1}f(x)=x^{4}-6Sx^{2}-8Tx-3S^{2}=0 \tag{1}\]
\[\EqKey{en-eq-492-2}f_1(x)=x^{4}-6S_1x^{2}-8Tx-3S_1^{2}=0 \tag{2}\]
\[\EqKey{en-eq-492-3}F(x)=12Sx^{4}+8Tx^{3}-6S^{2}x^{2}-6STx-T^{2}-\frac{1}{4}S^{3}=0 \tag{3}\]
and here are their essential properties. Let \(\delta\) be a root of the first and \(\Delta\) a root of the third. The two functions
\[\delta U+6HU,\quad 6\Delta PU+QU\]
will be decomposable into linear factors. Let \(\delta_1\) also denote a root of equation \Go{en-eq-492-2}{(2)}, which we deduced from equation \Go{en-eq-492-1}{(1)} by interchanging \(S\) and \(S_1\). We will have
\[\delta_1=\frac{3}{d^{2}}\]
where \(d\) denotes the determinant of the substitution that reduces \(U\) to the canonical form
\[x^{3}+y^{3}+z^{3}+6lxyz.\]
These quantities \(\delta\), \(\delta_1\), \(\Delta\) will, moreover, satisfy the following relations:
\[\begin{gathered} \Delta=\frac{1}{4}\left(\delta+\frac{S}{\delta}\right),\quad \Delta=-\frac{1}{2}\frac{1}{S}\left(T+\frac{S_1^{2}}{\delta_1}\right), \\ \delta_1=-\frac{24S_1^{2}}{f'(\delta)},\quad \delta=-\frac{24S^{2}}{f_1'(\delta_1)}. \end{gathered}\]
\NFolio{HM58b}{24}With this understood, I will first compare equations \Go{en-eq-492-1}{(1)} and \Go{en-eq-492-2}{(2)} with the modular equation
\[v^{4}+2u^{3}v^{3}-2uv-u^{4}=0.\]
We know that if we put \(u=\varphi(\omega)\) we have for \(v\) the four values
\[v=-\varphi(3\omega),\quad \varphi\left(\frac{\omega}{3}\right),\quad \varphi\left(\frac{\omega+16}{3}\right),\quad \varphi\left(\frac{\omega+2\cdot 16}{3}\right)\]
now if we put
\[k^{2}=\frac{2\sqrt{S^{3}}}{T+\sqrt{S^{3}}}\]
and
\[K=\int_{0}^{\frac{\pi}{2}}\frac{d\varphi}{\sqrt{1-k^{2}\sin^{2}\varphi}},\quad K'=\int_{0}^{\frac{\pi}{2}}\frac{d\varphi}{\sqrt{1-k'^{2}\sin^{2}\varphi}},\quad \omega=\frac{iK'}{K}\]
we will find the following expressions for the four roots \(\delta\):
\[\EqKey{en-eq-492-4}\left\{\begin{aligned} &\sqrt{S}\left[1-2\frac{\varphi(3\omega)}{\varphi^{3}(\omega)}\right],\quad \sqrt{S}\left[1+2\frac{\varphi\left(\frac{\omega+16}{3}\right)}{\varphi^{3}(\omega)}\right]. \\ &\sqrt{S}\left[1+2\frac{\varphi\left(\frac{\omega}{3}\right)}{\varphi^{3}(\omega)}\right],\quad \sqrt{S}\left[1+2\frac{\varphi\left(\frac{\omega+2\cdot 16}{3}\right)}{\varphi^{3}(\omega)}\right]. \end{aligned}\right. \tag{4}\]

If we now change \(S\) to \(S_1\) to reach the analogous formulas for the roots \(\delta_1\) of equation \Go{en-eq-492-2}{(2)}, we will be led to the modulus
\[l^{2}=\frac{2\sqrt{S_1^{3}}}{T+\sqrt{S_1^{3}}}\]
the relation \(S^{3}+S_1^{3}=T^{2}\) will then have its counterpart in the following relation between \(k\) and \(l\):
\[l=\frac{2\sqrt{k'}}{1+k'}\]
it follows at once that we pass from \(\delta\) to \(\delta_1\) simply by changing \(\omega\) to \(-\frac{1}{2\omega}\).

But there is another equation of the fourth degree that also arises in the transformation of the third order of elliptic functions, and to which equations \Go{en-eq-492-1}{(1)} and \Go{en-eq-492-2}{(2)} reduce still more directly. I mean the \NFolio{HM58b}{25}relation between the multiplier \(M\) and the modulus \(k\), which, on putting \(\frac{1}{M}=z\)\Fn{Jacobi was the first to call attention to these equations, which are of great interest, particularly for the theory of complex multiplication, on which Mr. Kronecker has recently communicated to the Berlin Academy results as beautiful as they are important. But so far the only equation known was the one Jacobi gave for the transformation of the fifth order. Father Joubert calculated the one I used. Following the example Mr. Sohnke set for modular equations, he has worked out how to form these equations and has succeeded in finding them for the fifth, seventh and eleventh orders in the following forms:
\[(M-1)^{5}\left(M-\frac{1}{5}\right)+\frac{2^{8}}{5}k^{2}k'^{2}M^{5}=0\]
\[\begin{aligned} k'^{2}(M+1)^{7}\left(M-\frac{1}{7}\right)&+k^{2}(M-1)^{7}\left(M+\frac{1}{7}\right) \\ &+3\cdot 2^{8}k^{2}k'^{2}M^{6}+\frac{2^{11}}{7}k^{2}k'^{2}(k^{2}-k'^{2})M^{7}=0, \end{aligned}\]
\[\begin{aligned} k'^{2}(M+1)^{11}\left(M-\frac{1}{11}\right)&+k^{2}(M-1)^{11}\left(M+\frac{1}{11}\right) \\ &+\frac{2^{12}}{11}k^{2}k'^{2}(k^{2}-k'^{2})(15-2^{7}k^{2}k'^{2})M^{11} \\ &+3\cdot 2^{8}k^{2}k'^{2}(111+2^{9}k^{2}k'^{2})M^{10}+83\cdot 2^{11}\cdot k^{2}k'^{2}(k^{2}-k'^{2})M^{9} \\ &+21\cdot 2^{9}k^{2}k'^{2}M^{8}+2^{12}k^{2}k'^{2}(k^{2}-k'^{2})M^{7}+33\cdot 2^{8}k^{2}k'^{2}M^{6}=0. \end{aligned}\]
\NPar Another very interesting result, also due to Father Joubert, is that if \(M\), \(M'\), \(M''\), etc. denote the roots of the equation for the fifth order, the following function of the roots, analogous to the one that gave me the solution of Mr. Jerrard's equation, namely
\[x=5(M-M')(M''-M''')(M^{\text{IV}}-M^{\text{V}})\]
satisfies this equation
\[x(x^{2}+5^{2}\cdot 2^{8}k^{2}k'^{2})^{2}=5^{2}\cdot 2^{22}k^{4}k'^{4}(1-4k^{2}k'^{2})\sqrt{5}.\]
\NPar [Mr. Hermite here gives the substitution that can reduce the equation to Jerrard's form, but as it is inaccurate we do not reproduce it.] E. P.}, is as follows:
\[z^{4}-6z^{2}-8(1-2k^{2})z-3=0.\]

Comparing this equation with equation \Go{en-eq-492-1}{(1)}, introducing the modulus
\[k^{2}=\frac{T+\sqrt{S^{3}}}{2\sqrt{S^{3}}}\]
and using Jacobi's expression for \(M\) in the \NFolio{HM58b}{26}\emph{Fundamenta}, we find the following values for the four roots \(\delta\):
\[\EqKey{en-eq-495-5}\left\{\begin{aligned} &\sqrt{S}\frac{\sin^{2}\operatorname{am}\frac{4}{3}K}{\sin^{2}\operatorname{coam}\frac{4}{3}K},\quad \sqrt{S}\frac{\sin^{2}\operatorname{am}\frac{4}{3}(K+iK')}{\sin^{2}\operatorname{coam}\frac{4}{3}(K+iK')}, \\ &\sqrt{S}\frac{\sin^{2}\operatorname{am}\frac{4}{3}iK'}{\sin^{2}\operatorname{coam}\frac{4}{3}iK'},\quad \sqrt{S}\frac{\sin^{2}\operatorname{am}\frac{4}{3}(K-iK')}{\sin^{2}\operatorname{coam}\frac{4}{3}(K-iK')}. \end{aligned}\right. \tag{5}\]

To these formulas I will add those which represent the roots \(\Delta\) of equation \Go{en-eq-492-3}{(3)} and in which the elliptic functions still have the same modulus, namely
\[\left\{\begin{aligned} &\frac{1}{2}\sqrt{S}\frac{1+\cos^{2}\operatorname{am}\frac{4}{3}K}{\sin^{2}\operatorname{am}\frac{4}{3}K},\quad \frac{1}{2}\sqrt{S}\frac{1+\cos^{2}\operatorname{am}\frac{4}{3}(K+iK')}{\sin^{2}\operatorname{am}\frac{4}{3}(K+iK')}, \\ &\frac{1}{2}\sqrt{S}\frac{1+\cos^{2}\operatorname{am}\frac{4}{3}iK'}{\sin^{2}\operatorname{am}\frac{4}{3}iK'},\quad \frac{1}{2}\sqrt{S}\frac{1+\cos^{2}\operatorname{am}\frac{4}{3}(K-iK')}{\sin^{2}\operatorname{am}\frac{4}{3}(K-iK')}. \end{aligned}\right. \tag{6}\]

This, then, from the point of view I took in my researches on the equation of the fifth degree, is the solution of the special equations of the fourth degree that arise in the theory of cubic forms in three variables. These results, as I said above, open the way to treating the general equation in a similar way and expressing the roots separately by well-defined functions. But before entering on this inquiry, which calls for principles I will discuss in another article, I will make one more essential observation about the preceding formulas. They depend on the radical \(\sqrt{S}\), and it is important to understand clearly how they hold as a whole when we change the sign of this radical. Consider in particular the formulas \Go{en-eq-495-5}{(5)}. We see first that on putting \(-\sqrt{S}\) in place of \(\sqrt{S}\) we change the modulus to its complementary modulus. Now we know from the theory of transformation that the multiplier \(M\), when we replace \(k\) in it by \(k'\), changes to \(-M\). Thus our formulas stay the same because the two factors \NFolio{HM58b}{27}that enter into them change sign together. The individual roots, however, do not stay the same when we thus change the modulus to its complementary modulus, or \(\omega\) to \(-\frac{1}{\omega}\), and the following table, which shows how they are then interchanged, will make quite clear all the consequences of the ambiguity inherent in the radical we have used:
\[\omega\left\{\begin{aligned} &\sqrt{S}\frac{\sin^{2}\operatorname{am}\frac{4}{3}K}{\sin^{2}\operatorname{coam}\frac{4}{3}K}, \\ &\sqrt{S}\frac{\sin^{2}\operatorname{am}\frac{4}{3}iK'}{\sin^{2}\operatorname{coam}\frac{4}{3}iK'}, \\ &\sqrt{S}\frac{\sin^{2}\operatorname{am}\frac{4}{3}(K+iK')}{\sin^{2}\operatorname{coam}\frac{4}{3}(K+iK')}, \\ &\sqrt{S}\frac{\sin^{2}\operatorname{am}\frac{4}{3}(K-iK')}{\sin^{2}\operatorname{coam}\frac{4}{3}(K-iK')}. \end{aligned}\right. \quad -\frac{1}{\omega}\left\{\begin{aligned} &\sqrt{S}\frac{\sin^{2}\operatorname{am}\frac{4}{3}iK'}{\sin^{2}\operatorname{coam}\frac{4}{3}iK'}, \\ &\sqrt{S}\frac{\sin^{2}\operatorname{am}\frac{4}{3}K}{\sin^{2}\operatorname{coam}\frac{4}{3}K}, \\ &\sqrt{S}\frac{\sin^{2}\operatorname{am}\frac{4}{3}(K-iK')}{\sin^{2}\operatorname{coam}\frac{4}{3}(K-iK')}, \\ &\sqrt{S}\frac{\sin^{2}\operatorname{am}\frac{4}{3}(K+iK')}{\sin^{2}\operatorname{coam}\frac{4}{3}(K+iK')}. \end{aligned}\right.\]

The formulas for the roots \(\Delta\) give entirely similar results. As for the formulas \Go{en-eq-492-4}{(4)}, I will merely observe that since the two moduli
\[\frac{2\sqrt{S^{3}}}{T+\sqrt{S^{3}}}\text{ and }\frac{T+\sqrt{S^{3}}}{2\sqrt{S^{3}}}\]
are reciprocals, these formulas are essentially identical with the formulas \Go{en-eq-495-5}{(5)} and can be reduced to them by substituting \(\frac{\omega}{1+\omega}\) for \(\omega\). Nor shall I dwell on the relations between the roots of each of the equations
\[f(x)=0,\quad f_1(x)=0,\quad F(x)=0\]
which follow easily from the expressions we have given. I will only observe that these equations, like those from the theory of elliptic functions that I have used, do not belong to the most complex type of irrationalities of \NFolio{HM58b}{28}the general equation of the fourth degree. Indeed, if we consider for these equations Galois's equation in \(V\), whose degree distinguishes and characterizes so precisely what we may call the \emph{various orders of irrationalities}, we find it to be only of the twelfth degree, whereas in the general case it is necessarily of the twenty-fourth. Hence for these equations there are nonsymmetric functions that can be expressed rationally in terms of the coefficients, and the product of the six differences of the roots gives the type of these functions very simply. From this follow important consequences for the theory of elliptic functions, which come down to the fact that \emph{the product of two functions \(\varphi(\omega)\) and \(\psi(\omega)\) is the cube of a new function equally well determined.} A formula Jacobi found long ago [\emph{Fundamenta}, § 36, eq. (4)] had, it is true, already given an idea of this new transcendental function, but without leading to any of its properties. I will briefly state these in concluding this Note. I will first define it by the equation
\[\chi(\omega)=\sqrt[6]{2}\sqrt[24]{q}(1-q)(1+q^{2})(1-q^{3})(1+q^{4})\ldots\]
still putting \(q=e^{i\pi\omega}\), so that as a function of \(\omega\) we have a completely determined expression. This being so, we will have the following relations, which are proved at once:
\[\begin{gathered} \chi^{3}(\omega)=\varphi(\omega)\psi(\omega), \\ \chi(\omega+1)=e^{\frac{i\pi}{24}}\frac{\chi(\omega)}{\psi(\omega)},\quad \chi\left(-\frac{1}{\omega}\right)=\chi(\omega). \end{gathered}\]

We come now to the relations it was most important to find, those for substitutions of the form \(\frac{c+d\omega}{a+b\omega}\), where \(a\), \(b\), \(c\), \(d\) are integers subject to the condition \(ad-bc=1\). Dividing these substitutions into six classes, as I have already done on a very similar occasion [\emph{see} my Note on the equation of the fifth degree\Fn{Page 8 of this volume. E. P.}], and putting for brevity
\[\rho=e^{\frac{2i\pi}{3}(ab+ac+bd-ab^{2}c)}\]
\NFolio{HM58b}{29}we will have
\[\chi\left(\frac{c+d\omega}{a+b\omega}\right)=\rho\chi(\omega)\left(\frac{2}{ad}\right)e^{-\frac{3i\pi}{8}(ab-cd)} \tag{I}\]
\[\chi\left(\frac{c+d\omega}{a+b\omega}\right)=\rho\chi(\omega)\left(\frac{2}{bc}\right)e^{\frac{3i\pi}{8}(ab-cd)} \tag{II}\]
\[\chi\left(\frac{c+d\omega}{a+b\omega}\right)=-\rho\frac{\chi(\omega)}{\varphi(\omega)}\left(\frac{2}{d}\right)e^{-\frac{3i\pi}{8}(ab+cd)} \tag{III}\]
\[\chi\left(\frac{c+d\omega}{a+b\omega}\right)=-\rho\frac{\chi(\omega)}{\psi(\omega)}\left(\frac{2}{c}\right)e^{\frac{3i\pi}{8}(ab+cd)} \tag{IV}\]
\[\chi\left(\frac{c+d\omega}{a+b\omega}\right)=-\rho\frac{\chi(\omega)}{\psi(\omega)}\left(\frac{2}{a}\right)e^{\frac{3i\pi}{8}(ab+cd)} \tag{V}\]
\[\chi\left(\frac{c+d\omega}{a+b\omega}\right)=-\rho\frac{\chi(\omega)}{\varphi(\omega)}\left(\frac{2}{b}\right)e^{-\frac{3i\pi}{8}(ab+cd)}. \tag{VI}\]

The symbols \(\left(\frac{2}{a}\right)\), \(\left(\frac{2}{b}\right)\) indicate, as usual, the quadratic characteristic of the denominator with respect to the number 2.

I hope on another occasion to be able to present the consequences of these theorems for arithmetic.

\selectlanguage{english}\frenchspacing
\UnitStart{8}{No. 8}{8. Theorems of algebra (1858)}
\Source{\emph{C.~R.\ Acad.\ Sci.\ Paris} 46 (1858), p.~961; \emph{\OE uvres}~II, pp.~30--37}
\PaperTitle{\NFolio{HM58b}{30}On Some Theorems of Algebra and the Solution of the Equation of the Fourth Degree.}
\Center{\emph{Comptes rendus de l'Académie des Sciences}, vol. XLVI, 1858 (I), p. 961.}
As we know, any equation \(f(x)=0\) can be transformed into another of the same degree in \(y\) by the substitution \(y=\varphi(x)\), where \(\varphi x\) denotes a rational function. We will use this method of transformation, so often employed in algebra, to reduce the general equation of the fourth degree to the particular equations considered in an earlier article, whose roots I expressed in terms of elliptic functions. But in view of its importance, and especially its application to the solution of the equation of the fifth degree, this method of transformation seemed to me to call for a fresh study, and I will begin by giving the results.

\emph{Let}
\[f(x)=ax^{n}+bx^{n-1}+\ldots+gx^{2}+hx+k=0\]
\emph{be the given equation. The most general expression for \(\varphi x\) will, as we know, be a polynomial of degree \(n-1\), namely}
\[\varphi(x)=t+t_0x+t_1x^{2}+\ldots+t_{n-2}x^{n-1}.\]
Now if we write the transformed equation in \(y\) as
\[y^{n}+p_1y^{n-1}+p_2y^{n-2}+\ldots+p_n=0\]
any one of the coefficients, say \(p_i\), will be a fraction with denominator \(a^{(n-1)i}\) and numerator a \NFolio{HM58b}{31}homogeneous polynomial of degree \(i\) in \(t\), \(t_0\), \(t_1\), \(\ldots\), \(t_{n-2}\) and of degree \((n-1)i\) in the coefficients \(a\), \(b\), \(\ldots\), \(h\), \(k\). So high a degree makes it all but impracticable to calculate the equation in \(y\). Thus the most important results arrived at by considering this transformed equation, in particular Mr. Jerrard's theorem on the equation of the fifth degree, seem only to have been established as possibilities, so exceedingly complicated are the operations needed to arrive at an actual result. But we can overcome these difficulties by the following proposition.

\emph{Let}
\[\begin{aligned} t&=aT+bT_0+\ldots+gT_{n-3}+hT_{n-2}, \\ t_0&=aT_0+bT_1+\ldots+gT_{n-2}, \\ \hdotsfor{2}, \\ t_{n-3}&=aT_{n-3}+bT_{n-2}, \\ t_{n-2}&=aT_{n-2}. \end{aligned}\]

\emph{This substitution in the function \(p_i\) will change it into a function \(P_i\) of the same degree in the new indeterminates \(T\), \(T_0\), \(T_1\), \(\ldots\), \(T_{n-2}\), but free of all denominators and of degree only \(i\) in the coefficients \(a\), \(b\), \(\ldots\), \(h\), \(k\). Further, \(P_n\) will be divisible by \(a\), so that \(\frac{1}{a}P_n\) will be of degree only \(n-1\) in these coefficients.}

This proposition, which is very easy to prove, leads to the true analytic form we should give to the function \(\varphi(x)\). From now on, then, we will write the formula for the transformation as
\[\begin{array}{r|r|r|l} y=\varphi(x)=aT+ax & T_0+ax^{2} & T_1+\ldots+ax^{n-1} & T_{n-2} \\ +b & +bx & +bx^{n-2} & \\ & +c & \vdots & \\ & & +h & \end{array}\]
and the transformed equation as
\[y^{n}+P_1y^{n-1}+P_2y^{n-2}+\ldots+P_n=0\]
all the coefficients being polynomials in those of \(f(x)\).

The introduction of the variables \(T\), \(T_0\), \(T_1\), \(\ldots\), \(T_{n-2}\) has yet another consequence. Everyone knows how much work \NFolio{HM58b}{32}has gone into the theory of homogeneous functions in two indeterminates, and how many important analytic ideas this study has given to algebra. For example, the functions known as \emph{invariants}, by the very property that defines them, that of reproducing themselves in all the transforms by linear substitutions, give the elements that characterize the essential properties of the roots of algebraic equations, those that persist in all these transforms\Fn{For example, the conditions that determine the number of real and imaginary roots of equations with real coefficients depend solely on the invariants, except in the case of the fourth degree. I have given these conditions, independently of Mr. Sturm's theorem, for equations of the fifth degree in a memoir on the theory of homogeneous functions in two indeterminates. (\emph{Cambridge and Dublin mathematical Journal}, 1854.)}. On the other hand, what we have learned of these functions and of those we call \emph{covariants} often enables us to arrive effortlessly at the result of long calculations which, had we made no direct use of these functions, would in the end have served only to display them or to bring out, in some special problem, one of the properties we now understand in its full generality. But so many fine results, for which science is indebted above all to the work of the learned English geometers Messrs. Cayley and Sylvester, seem to be of no use once we go beyond comparing equations by linear substitutions of the form
\[\EqKey{en-eq-508-1}x=\frac{\alpha X+\beta}{\gamma X+\delta},\text{ or else }X=\frac{\delta x-\beta}{\alpha-\gamma x} \tag{1}\]
to consider, as we do here, the most general substitutions. Indeed, no rational combination of the coefficients \(p_1\), \(p_2\), \(\ldots\), \(p_n\) brings out the covariants of the given equation. Yet, as we will see, these very quantities come to light at once when we introduce the variables \(T\), \(T_0\), \(T_1\), \(\ldots\), \(T_{n-2}\). This follows from the next proposition.

\emph{Let}
\[F(X)=(\gamma X+\delta)^{n}f\left(\frac{\alpha X+\beta}{\gamma X+\delta}\right)=AX^{n}+BX^{n-1}+\ldots+HX+K=0\]
\emph{be the equation obtained by applying the substitution} \Go{en-eq-508-1}{(1)} \emph{to the given equation,} \NFolio{HM58b}{33}\emph{and let us write the expression analogous to \(\varphi(x)\) for this equation as}
\[\begin{array}{r|r|r|l} \Phi(X)=A\mathfrak{T}+AX & \mathfrak{T}_0+AX^{2} & \mathfrak{T}_1+\ldots+AX^{n-1} & \mathfrak{T}_{n-2} \\ +B & +BX & +BX^{n-2} & \\ & +C & \vdots & \\ & & +H & \end{array}\]
\emph{We can find \(\Phi\) at once by making the following substitutions in \(\varphi\). First, put}
\[\EqKey{en-eq-509-2}\left\{\begin{aligned} T_0&=(\alpha\delta-\beta\gamma)(\alpha+\beta\mathfrak{T})^{n-2}, \\ T_1&=(\alpha\delta-\beta\gamma)(\alpha+\beta\mathfrak{T})^{n-3}(\gamma+\delta\mathfrak{T}), \\ \hdotsfor{2} \\ T_i&=(\alpha\delta-\beta\gamma)(\alpha+\beta\mathfrak{T})^{n-2-i}(\gamma+\delta\mathfrak{T})^{i}, \\ \hdotsfor{2} \\ T_{n-2}&=(\alpha\delta-\beta\gamma)(\gamma+\delta\mathfrak{T})^{n-2}, \end{aligned}\right. \tag{2}\]
\emph{with the proviso that after expanding we replace \(\mathfrak{T}^{i}\) by \(\mathfrak{T}_i\) so as to arrive at linear expressions in \(\mathfrak{T}_0\), \(\mathfrak{T}_1\), \(\ldots\), \(\mathfrak{T}_{n-2}\). Second, the value to substitute for \(T\) will follow from the relation}
\[\begin{aligned} &naT+(n-1)bT_0+(n-2)cT_1+\ldots+2gT_{n-3}+hT_{n-2} \\ &=nA\mathfrak{T}+(n-1)B\mathfrak{T}_0+(n-2)C\mathfrak{T}_1+\ldots+2G\mathfrak{T}_{n-3}+H\mathfrak{T}_{n-2}. \end{aligned}\]

Notice the connection that this proposition establishes between the two sets of indeterminates \(T_0\), \(T_1\), \(\ldots\), \(T_{n-2}\) and \(\mathfrak{T}_0\), \(\mathfrak{T}_1\), \(\ldots\), \(\mathfrak{T}_{n-2}\), and the quite separate part played by the indeterminate \(T\). These relations \Go{en-eq-509-2}{(2)}, independent of the coefficients \(a\), \(b\), \(\ldots\), \(g\), \(h\), represent precisely what Mr. Sylvester has called a substitution \emph{congredient} with the binary substitution
\[\EqKey{en-eq-510-3}\left\{\begin{aligned} x&=\alpha x'+\beta y', \\ y&=\gamma x'+\delta y', \end{aligned}\right. \tag{3}\]
and the following proposition will settle precisely what we are to understand by this expression.

\emph{Let \(S\) and \((S)\) denote the substitutions} \Go{en-eq-510-3}{(3)} \emph{and} \Go{en-eq-509-2}{(2)} \emph{in that order. If we form \(S\) by composing two similar substitutions \(S'\), \(S''\), so that}
\[S=S'S''\]
\NFolio{HM58b}{34}\emph{the substitution \((S)\) will likewise be the composite of two others, and if \((S')\) and \((S'')\) denote the substitutions derived from \(S'\) and \(S''\) by the same law as \((S)\) from \(S\), we will have the relation}
\[(S)=(S')(S'').\]

It follows that every function of the quantities \(P_1\), \(P_2\), \(\ldots\), \(P_n\) that is independent of \(T\), for example any symmetric function of the differences of the roots \(y\), will be, in \(T_0\), \(T_1\), \(\ldots\), \(T_{n-2}\), a covariant of the homogeneous function \(y^{n}f\left(\frac{x}{y}\right)\). Such in particular are the quantities
\[(n-1)P_1^{2}-2nP_2,\quad (n-1)(n-2)P_1^{3}-3n(n-2)P_1P_2+3n^{2}P_3,\text{ etc.}\]
which play the chief part in my investigations on the reduction of the equation of the fifth degree to the form found by Mr. Jerrard, investigations I hope soon to be able to communicate to the Academy. But for the present it is to equations of the fourth degree that I am going to apply these considerations, to reduce them to the form
\[\EqKey{en-eq-512-4}x^{4}-6Sx^{2}-8Tx-3S^{2}=0 \tag{4}\]
and so deduce expressions for their roots in terms of elliptic functions. For this purpose I will take as my starting point the observation that in this equation, as in the equations of the theory of elliptic functions with which it has been compared, namely
\[v^{4}+2u^{3}v^{3}-2uv-u^{4}=0\]
and
\[z^{4}-6z^{2}-8(1-2k^{2})z-3=0\]
the quadratic invariant vanishes. Now any equation of the fourth degree
\[Ax^{4}+4Bx^{3}+6Cx^{2}+4Dx+E=0\]
in which we suppose
\[I=AE-4BD+3C^{2}=0\]
becomes, on replacing \(x\) by \(\frac{x-B}{A}\),
\[x^{4}-6(B^{2}-AC)x^{2}+4(A^{2}D-3ABC+2B^{3})x-3(B^{2}-AC)^{2}=0\]
\NFolio{HM58b}{35}which is just the form of equation \Go{en-eq-512-4}{(4)}. Given, then, the general equation
\[ax^{4}+4bx^{3}+6cx^{2}+4dx+e=0\]
let us try to determine the substitution
\[\begin{array}{r|r|r|l} y=\varphi(x)=aT+ax & T_0+ax^{2} & T_1+ax^{3} & T_2, \\ +4b & +4bx & +4bx^{2} & \\ & +6c & +6cx & \\ & & +4d & \end{array}\]
so that in the transformed equation, which we will write
\[y^{4}+4P_1y^{3}+6P_2y^{2}+4P_3y+P_4=0\]
the quadratic invariant is zero. We must put
\[P_4-4P_1P_3+3P_2^{2}=0\]
a relation of the fourth degree in \(T_0\), \(T_1\), \(T_2\). But what precisely justifies the method of reduction we have in mind is that this relation splits into two factors, so that on putting
\[\begin{gathered} \mathfrak{f}=aT_0^{2}+4cT_1^{2}+eT_2^{2}+4dT_1T_2+2cT_0T_2+4bT_0T_1, \\ I=ae-4bd+3c^{2}, \\ J=ace+2bcd-ad^{2}-eb^{2}-c^{3}, \end{gathered}\]
we will have one or the other of these equations of the second degree only
\[\begin{gathered} I\mathfrak{f}+\left(6J+\frac{2}{\sqrt{-3}}\sqrt{I^{3}-27J^{2}}\right)(T_0T_2-T_1^{2})=0, \\ I\mathfrak{f}+\left(6J-\frac{2}{\sqrt{-3}}\sqrt{I^{3}-27J^{2}}\right)(T_0T_2-T_1^{2})=0. \end{gathered}\]

Thus, by adjoining square roots alone, we can determine in infinitely many ways a substitution that reduces any equation of the fourth degree to equation \Go{en-eq-512-4}{(4)}, whose roots have been expressed in terms of elliptic functions. And notice that \(\mathfrak{f}\) is indeed a covariant of the form
\[f=ax^{4}+4bx^{3}y+6cx^{2}y^{2}+4dxy^{3}+ey^{4}\]
\NFolio{HM58b}{36}for we can find this quantity by replacing, in the expression
\[\xi^{2}\frac{d^{2}f}{dx^{2}}+2\xi\eta\frac{d^{2}f}{dx\,dy}+\eta^{2}\frac{d^{2}f}{dy^{2}}\]
\(x^{2}\), \(xy\), \(y^{2}\) on the one hand and \(\xi^{2}\), \(\xi\eta\), \(\eta^{2}\) on the other by \(T_0\), \(T_1\), \(T_2\) in each case and in that order. Besides, \(I\) and \(J\) are the two invariants and \(I^{3}-27J^{2}\) the discriminant.

But the theory of transformation of the third order gives another equation to which we could likewise reduce any equation of the fourth degree by a substitution of the form \(y=\frac{\alpha x+\beta}{\gamma x+\delta}\). In general, for any order \(n\), let
\[U=\sqrt[4]{kk'},\quad V=\sqrt[4]{\lambda\lambda'}\]
Starting from the expressions given in the \emph{Fundamenta} for \(\lambda\) and \(\lambda'\), from which we get
\[V=U^{n}\frac{\sin\operatorname{coam}2\omega\cdot \sin\operatorname{coam}4\omega,\ldots,\sin\operatorname{coam}(n-1)\omega}{\Delta\operatorname{am}2\omega\cdot \Delta\operatorname{am}4\omega,\ldots,\Delta\operatorname{am}(n-1)\omega}\]
Father Joubert has made the important observation that the rational symmetric functions of the various values of \(V\) corresponding to all the determinations of \(\omega\) depend only on the product of the modulus and its complementary modulus. Thus there is an equation of degree \(n+1\) between \(V\) and \(U\), analogous in several essential properties\Fn{These properties will be the subject of a forthcoming article.} to the modular equation between \(v\) and \(u\). For example, for \(n=3\), \(n=5\), \(n=7\), Father Joubert's calculation gives the relations
\[\begin{aligned} &V^{4}-4U^{3}V^{3}+2UV+U^{4}=0, \\ &V^{6}-16U^{5}V^{5}+15U^{2}V^{4}+15U^{4}V^{2}+4UV+U^{6}=0, \\ &V^{8}-64U^{7}V^{7}+7\cdot 48U^{6}V^{6}-7\cdot 96U^{5}V^{5}+7\cdot 94U^{4}V^{4} \\ &\quad -7\cdot 48U^{3}V^{3}+7\cdot 12U^{2}V^{2}-8UV+U^{8}=0. \end{aligned}\]
The first could serve the purpose we have in mind. But in closing this Note I will confine myself to showing that it gives a fresh example of the connection I have tried to \NFolio{HM58b}{37}bring out between the theory of transformation of the third order and that of cubic forms in three indeterminates. Indeed, the parameter \(l\) that appears in the canonical transform
\[x^{3}+y^{3}+z^{3}+6lxyz\]
depends on the invariants \(S\) and \(T\), or rather on \(S\) and \(S_1\), through the equation
\[\frac{l^{4}-l}{8l^{3}+1}=\frac{1}{4}\frac{S}{S_1}.\]

Now we need only introduce a single indeterminate and put \(l=\rho V\) to reduce this equation to the relation between \(V\) and \(U\). It follows that if we take as modulus
\[k^{2}=\frac{T+\sqrt{S^{3}}}{2\sqrt{S^{3}}}\]
and put, for brevity,
\[\varphi=\frac{4}{3}(mK+m'iK')\]
we have the following expressions for the three quantities \(\delta\), \(\Delta\) and \(l\), namely
\[\delta=\sqrt{S}\frac{\sin^{2}\operatorname{am}\varphi}{\sin^{2}\operatorname{coam}\varphi},\quad \Delta=\frac{1}{2}\sqrt{S}\frac{1+\cos^{2}\operatorname{am}\varphi}{\sin^{2}\operatorname{am}\varphi},\quad l=-\frac{S}{S_1}\frac{\Delta\operatorname{am}\varphi}{\sin\operatorname{coam}\varphi}.\]
In these formulas we may take for \(m\) and \(m'\) any two integers, provided they are neither both zero nor both divisible by 3.

\selectlanguage{english}\frenchspacing
\UnitStart{9}{No. 9}{9. Modular equations (1859)}
\Source{\emph{C.~R.\ Acad.\ Sci.\ Paris} 48 (1859), pp.~940, 1079, 1096, and 49 (1859), pp.~16, 110, 141; \emph{\OE uvres}~II, pp.~38--82}
\PaperTitle{\NFolio{HM58b}{38}On the Theory of Modular Equations.}
\Center{\emph{C. R.}, vol. XLVIII, 1859 (I), pp. 940-1079-1096.}
\Center{Vol. XLIX, 1859 (II), pp. 16-110-141.}
We all know the importance of the \emph{discriminant} in the theory of algebraic equations. This is the name given to that function of the coefficients which represents the symmetric product of the squares of the differences of the roots. Geometers have therefore sought, especially of late, the best ways of shortening the calculation. But when we come to apply these general methods to a given equation, the labor they entail usually makes them impracticable. It was this difficulty that held me up for so long in forming the reduced equation of the eleventh degree for the modular equation of the twelfth. The function of the roots I used to lower the degree led me in all three cases, the sixth, eighth and twelfth degrees, to calculate the discriminants of these equations. I therefore tried to study the discriminant of modular equations in general, starting from the transcendental expressions for the roots, in the hope of finding a calculation that I could carry out at least in the case I had in mind. I did in fact succeed, and at the same time I saw this inquiry lead, by a path as simple as it was natural, to important ideas in arithmetic and to propositions, which I hope will be found of some interest, on sums of class numbers of quadratic forms whose determinants follow a certain law. Mr. Kronecker has already given in the \emph{Comptes rendus de l'Académie de Berlin} (meeting of \NFolio{HM58b}{39}October 29, 1857) the statements of several fine theorems of this kind. Those I am about to prove in this Note, which, unless I am mistaken, rest on other principles, will, I think, help, together with the propositions we owe to that illustrious geometer, to throw new light on one of the most important theories of arithmetic by linking it afresh with algebra and transcendental analysis.

\Head{I.}
Let \(n\) be a prime number and \(\Theta(v,u)=0\) the modular equation of degree \(n+1\). Putting \(\varepsilon=\left(\frac{2}{n}\right)\) for brevity, we find very easily that the product of the squares of the differences of the roots \(v\) taken two at a time, which I will denote by \(D\), has the following form,
\[D=u^{n+1}(1-u^{8})^{n+\varepsilon}(a_0+a_1u^{8}+a_2u^{16}+\ldots+a_{\nu}u^{8\nu})\]
where the polynomial \(a_0+a_1u^{8}+\ldots\) is reciprocal, that is, \(a_i=a_{\nu-i}\), and contains neither the factor \(u\) nor the factor \(1-u^{8}\). As for the number \(\nu\), its value is
\[\nu=\frac{n^{2}-1}{4}-(n+\varepsilon).\]
I will begin, then, by proving that \(D\) is a perfect square. I will use the important relation Jacobi gave between the multiplier \(M\), the given modulus and the transformed modulus, namely
\[M^{2}=\frac{1}{n}\cdot\frac{\lambda(1-\lambda^{2})}{k(1-k^{2})}\cdot\frac{dk}{d\lambda}.\]
If we put
\[\frac{d\Theta}{dv}=\theta(v,u),\quad \frac{d\Theta}{du}=\vartheta(v,u)\]
so that by the modular equation
\[\frac{du}{dv}=-\frac{\theta(v,u)}{\vartheta(v,u)}\]
\NFolio{HM58b}{40}and introduce \(u\) and \(v\) in place of \(\sqrt[4]{k}\) and \(\sqrt[4]{\lambda}\), this relation becomes
\[M^{2}=-\frac{1}{n}\frac{v(1-v^{8})\theta(v,u)}{u(1-u^{8})\vartheta(v,u)}.\]
Moreover, as we know, the corresponding values of \(v\) and \(M\) are
\[\begin{gathered} v=u^{n}[\sin\operatorname{coam}2\rho\sin\operatorname{coam}4\rho\ldots\sin\operatorname{coam}(n-1)\rho], \\ M=(-1)^{\frac{n-1}{2}}\left[\frac{\sin\operatorname{coam}2\rho\sin\operatorname{coam}4\rho\ldots\sin\operatorname{coam}(n-1)\rho}{\sin\operatorname{am}2\rho\sin\operatorname{am}4\rho\ldots\sin\operatorname{am}(n-1)\rho}\right]^{2}, \end{gathered}\]
so that on putting
\[\rho=\frac{K}{n},\quad \frac{iK'}{n},\quad \frac{K+iK'}{n},\quad \ldots,\quad \frac{(n-1)K+iK'}{n}\]
we will get at the same time the \(n+1\) values of \(M\) and the \(n+1\) roots \(v_0\), \(v_1\), \(\ldots\), \(v_n\) of the modular equation. Now the equations connecting \(M\) and \(k\) have polynomials in \(k\) as coefficients, the leading coefficient in \(M\) being unity and the constant term the number \(\frac{(-1)^{\frac{n-1}{2}}}{n}\), so that the multiplier can never vanish or become infinite for any finite value of \(k\). This important property, which we owe to Father Joubert, shows that the values of \(v\) and \(u\) that satisfy the modular equation and its derivative \(\theta(v,u)=0\) must also make the denominator of \(M\) vanish, and hence \(\vartheta(v,u)\), if we exclude the limiting cases \(u=0\), \(u^{8}=1\), to which, as we know, \(v=0\), \(v^{8}=1\) correspond. With this restriction we can conclude that all the remaining simultaneous solutions of the equations \(\Theta(v,u)=0\), \(\theta(v,u)=0\) are double. Indeed, they make the functional determinant
\[\frac{d\Theta}{dv}\cdot\frac{d\theta}{du}-\frac{d\Theta}{du}\cdot\frac{d\theta}{dv}=\theta\frac{d\theta}{du}-\vartheta\frac{d\theta}{dv}\]
vanish, since by the equation \(\theta=0\) this determinant contains the factor \(\vartheta(v,u)\). That is to say, all the factors of the discriminant other than \(u\) and \(1-u^{8}\) enter it squared. Hence the polynomial \(a_0+a_1u^{8}+\ldots\), which does not contain these factors, and consequently the discriminant itself, is a perfect square. Strictly speaking, one might indeed ask for a proof that it \NFolio{HM58b}{41}contains no factors raised to the third or any odd power. But this point too will be fully established later, with the help of an observation I have still to make here. Let us multiply side by side the \(n+1\) equations that follow from the relation
\[M^{2}=-\frac{1}{n}\frac{v(1-v^{8})\theta(v,u)}{u(1-u^{8})\vartheta(v,u)}\]
when we replace \(v\) in turn by all the roots of the modular equation. Since the product of the values of \(M\) is \(\pm\frac{1}{n}\), we will find, using the product sign \(\Pi\) for brevity,
\[\frac{1}{n^{2}}=\frac{1}{n^{n+1}}\frac{\Pi v(1-v^{8})}{u^{n+1}(1-u^{8})^{n+1}}\frac{\Pi\theta(v,u)}{\Pi\vartheta(v,u)}.\]

But we know that
\[\Pi v=\varepsilon u^{n+1}\]
From this we conclude\Fn{We need only put \(u=\varphi(\omega)\), then change \(\omega\) to \(-\frac{1}{\omega}\) and raise both sides to the eighth power, the roots \(v_0\), \(v_1\), \(\ldots\) having thus become \(\sqrt[8]{1-v_0^{8}}\), \(\sqrt[8]{1-v_1^{8}}\), etc.} that
\[\Pi(1-v^{8})=(1-u^{8})^{n+1}\]
and consequently
\[\Pi\vartheta(v,u)=\frac{\varepsilon}{n^{n-1}}\Pi\theta(v,u).\]
Now, apart from the sign, \(\Pi\theta(v,u)\) is the discriminant, and this relation shows that we can regard it as the result of eliminating \(v\) between the equations
\[\Theta(v,u)=0,\quad \vartheta(v,u)=0\]
the second being the derivative \(\frac{d\Theta}{du}\). Now change \(v\) to \(u\) and \(u\) to \(\varepsilon v\). By a fundamental property of modular equations, \(\Theta\) will be unchanged. Thus \(\frac{d\Theta}{du}=0\) will become \(\frac{d\Theta}{dv}=0\), and the discriminant, once we have put \(\varepsilon v\) in place of \(u\), will represent the result of eliminating \(u\) between the \NFolio{HM58b}{42}equations
\[\Theta=0,\quad \frac{d\Theta}{dv}=0.\]
But since \(D\) contains only even powers of \(u\), this change amounts to writing the letter \(v\) in place of \(u\). It follows that the set of coincident values of the roots \(v_0\), \(v_1\), \(\ldots\), \(v_n\) is the very same as the series of values of \(u\) for which these roots of the modular equation coincide.

\Head{\SecKey{9-i522}II.}
Now that we have proved the discriminant to be a perfect square, we may write
\[D=u^{n+1}(1-u^{8})^{n+\varepsilon}\theta^{2}(u)\]
if we put
\[\theta(u)=a_0+a_1u^{8}+\ldots+a_{\nu}u^{8\nu},\quad \nu=\frac{n^{2}-1}{8}-\frac{n+\varepsilon}{2}\]
We will introduce the transcendental function whose definition and fundamental properties I have given elsewhere\Fn{\emph{Comptes rendus}, 1858, p. 511.} by putting
\[u=\varphi(\omega)\]
and in this way we will succeed in representing all the roots of the polynomial \(\theta(u)\) explicitly, by giving the value of \(\omega\) for each of them. The chief feature of these values is that each is a root of a quadratic equation with integral coefficients. The two roots are always imaginary, and we take the one in which the coefficient of \(i\)\Fn{To avoid any ambiguity it may be as well to say that the quantity \(i\) in question is precisely the one that occurs in the analytic expression for \(\varphi(\omega)\), where it was introduced by putting \(q=e^{i\pi\omega}\).} is positive. We will write these equations in the form
\[\EqKey{en-eq-523-a}P\omega^{2}+2Q\omega+R=0. \tag{\(a\)}\]
We are going to show how to find all these equations by \NFolio{HM58b}{43}deriving them from certain classes of quadratic forms of negative determinant. But first we must state the following proposition on the connection we establish between the equations and the classes.

With two exceptions, of which we will speak below, each class will always give either two or six groups of eight equations. This will hold for all the classes of a given determinant or only for certain orders. All the equations of any one group follow from one of them on replacing \(\omega\) by \(\omega+2m\), with \(m\) taken modulo 8. Thus if we want only the distinct values of \(\varphi^{8}(\omega)\), we will keep just one form from each group. Then, on this condition, each class will give two or six equations \Go{en-eq-523-a}{(\(a\))}.

In the first case let
\[P\omega^{2}+2Q\omega+R=0\]
denote one of the equations. The other will follow on replacing \(\omega\) by \(\frac{\omega}{1+\omega}\), and the two values \(\varphi(\omega)\) and \(\frac{1}{\varphi(\omega)}\) so found will be two reciprocal roots of the polynomial \(\theta(u)\).

In the second case we will have first the two equations we have just spoken of, and each will give two more on replacing \(\omega\) by \(-\frac{1}{\omega}\) and \(\omega-1\). In other words, the six equations will follow from any one of them by the substitutions
\[\omega,\quad \frac{\omega}{1+\omega},\quad -\frac{1}{\omega},\quad \frac{1}{1-\omega},\quad \omega-1,\quad 1-\frac{1}{\omega}.\]
To these six values of \(\omega\) correspond six groups of eight roots of the polynomial \(\theta(u)\), which we will find from the relations
\[u^{8}=\varphi^{8}(\omega),\quad \frac{1}{\varphi^{8}(\omega)},\quad 1-\varphi^{8}(\omega),\quad \frac{1}{1-\varphi^{8}(\omega)},\quad \frac{\varphi^{8}(\omega)}{\varphi^{8}(\omega)-1},\quad \frac{\varphi^{8}(\omega)-1}{\varphi^{8}(\omega)}.\]

The exceptions to these rules concern the classes derived from the two forms \((1,0,1)\) and \((2,1,2)\). We meet with the former when the prime \(n\) is \(\equiv 1 \ModB{\mon{4}}\) and we can put
\[n=a^{2}+4b^{2}.\]
\NFolio{HM58b}{44}According as they have the characteristics of forms that give two equations or of those that give six, we must take just one equation, namely
\[\omega^{2}-2\omega+2=0\]
whence
\[\omega=1+i,\quad \varphi^{8}(\omega)=-1\]
or else the following three,
\[\begin{aligned} \omega^{2}+1&=0, \\ \omega^{2}-2\omega+2&=0, \\ 2\omega^{2}+2\omega+1&=0, \end{aligned}\]
whence
\[\begin{aligned} &\omega=i, && \varphi^{8}(\omega)=\frac{1}{2}, \\ &\omega=1+i, && \varphi^{8}(\omega)=-1, \\ &\omega=\frac{-1}{1+i}, && \varphi^{8}(\omega)=2. \end{aligned}\]
The first case occurs when \(b\) is odd or oddly even, the second when \(b\) is divisible by 4 in the equation
\[n=a^{2}+4b^{2}.\]
The classes derived from \((2,1,2)\) occur when
\[n=a^{2}+3b^{2}\]
and always have the properties peculiar to forms that give six equations. But we must take only two, which are
\[\omega^{2}+\omega+1=0,\quad \omega^{2}-\omega+1=0\]
and the values of \(\varphi(\omega)\) they determine depend on the equation
\[\varphi^{16}(\omega)-\varphi^{8}(\omega)+1=0.\]
Thus the factor \(u^{16}-u^{8}+1\) will occur in the polynomial \(\theta(u)\) for \(n=7\), 13, 19, etc.

With these preliminaries behind us, we come to the actual formation of the equations in \(\omega\). For this purpose we will consider two series of determinants, the one given by the expression
\[\Delta=(8\delta-3n)(n-2\delta)\]
the other by
\[\Delta'=8\delta(n-8\delta)\]
\NFolio{HM58b}{45}taking for \(\delta\) all the values, evidently finite in number, that make them positive. We then have the following propositions.
\[\text{First series: }\Delta=(8\delta-3n)(n-2\delta).\]

For \(\Delta\equiv 1 \ModB{\mon{4}}\), all classes of determinant \(-\Delta\) can be represented by forms \((P,Q,R)\) in which \(Q\) is odd and \(R\) oddly even. These forms will give two equations of precisely the type
\[P\omega^{2}+2Q\omega+R=0.\]

For \(\Delta\equiv -1 \ModB{\mon{4}}\), only the classes of the improperly primitive order or those derived from improperly primitive orders can be represented in the same way. All others will be excluded, and each of the former will give two or six equations according as \(\Delta\equiv -1\) or \(3 \ModB{\mon{8}}\).
\[\text{Second series: }\Delta'=8\delta(n-8\delta).\]

For \(\delta\) odd, we exclude the classes in which all three coefficients are divisible by 2. All the others give two equations each.

If \(\delta\) is even, we take all classes of determinant \(-\Delta'\) without exception, and only then do we meet with the groups of classes to which six equations correspond. The first of these groups occurs when \(\delta\equiv -2n \ModB{\mon{8}}\). It consists of all the classes whose coefficients are divisible by 4 and which, on removal of this factor, belong to the improperly primitive order or to orders derived from improperly primitive orders\Fn{This collection of orders, which occurs in both series of determinants, might simply be called the \emph{improperly primitive group.} It would thus comprise all the classes \((A,B,C)\) in which \(B\) is odd and \(A\) and \(C\) even, these three numbers possibly having any odd common divisor.} of determinant \(-\frac{\Delta'}{16}\). The second is given by the values of \(\delta\) that are multiples of 8 and consists of all the classes whose coefficients are divisible by 8. If we denote any one of these classes to which six equations correspond by \((P,Q,R)\), we are led at once to \NFolio{HM58b}{46}the representative equation
\[P\omega^{2}+2Q\omega+R=0\]
But the other classes, to which two equations correspond, can be represented as follows,
\[\rho(A,B,C)\]
where \(\rho\) is 1, 2 or 4 and \(A\), \(B\), \(C\) are no longer all divisible by 2. From \((A,B,C)\) we can always derive a transform \((P,Q,R)\) in which \(P\) is odd and \(R\) even, and the equation in \(\omega\) will again be
\[P\omega^{2}+2Q\omega+R=0.\]

One essential observation must be added to the preceding properties. In the series of equations we are to form, we will never get the same one twice, provided we bear in mind what was said above about the classes derived from the forms \((1,0,1)\) and \((2,1,2)\). By considering reduced forms we can prove this very easily, and it follows that a prime number has only one representation in the group of forms of the same determinant whose middle coefficient is zero.

\Head{III.}
Several of the results proved above extend to the more general equations that give the relation between the moduli for all transformations of elliptic functions. The results I am about to give, taking for the order of the transformation an odd number \(n\) free of square factors, will show, I think, what has so interested me in these investigations, which I hope to carry further in time. In this case the degree of the rational equation between \(v=\sqrt[4]{\lambda}\) and \(u=\sqrt[4]{k}\) equals the sum of the divisors of \(n\), and the first point I had to establish was that if we put \(u=\varphi(\omega)\), the roots will have the expressions
\[v=\left(\frac{2}{\delta}\right)\varphi\left(\frac{\delta\omega+16m}{\delta_1}\right)\]
\NFolio{HM58b}{47}where \(\delta\) and \(\delta_1\) are two divisors of \(n\) such that \(n=\delta\delta_1\), \(m\) is taken modulo \(\delta_1\), and \(\left(\frac{2}{\delta}\right)\) has the usual meaning for composite numbers.

Turning next to the product of the squares of the differences of the roots, which I will still denote by \(D\), I found that
\[D=u^{N}(1-u^{8})^{N'}(a_0+a_1u^{8}+a_2u^{16}+\ldots+a_{\nu}u^{8\nu})\]
where \(N\), \(N'\) and \(\nu\) are integers whose values depend on the following arithmetical functions, which appear here for the first time in analysis.

Let \(\delta\) and \(\delta'\) be two divisors of \(n\) such that
\[\delta\delta'<n\]
The first of these functions will be the sum of all the quantities \(\delta\delta'\), and I will denote it by
\[\Delta_n=\Sigma\delta\delta'.\]
The second, \(\Delta_n'\), is defined like the first, but taking for \(\delta\) and \(\delta'\) only those divisors of \(n\) that satisfy the condition
\[\left(\frac{2}{\delta}\right)=\left(\frac{2}{n\delta'}\right)\FnM{en4}.\]\FnT{en4}{\(\delta\) and \(\delta'\) cannot be taken equal to one another and equal to unity.}Now if \(\mathcal{N}\) and \(\mathcal{N}'\) denote the sum and the number of the divisors of \(n\), we will have
\[\begin{aligned} N&=n\mathcal{N}'-\mathcal{N}+2\Delta_n, \\ N'&=n\mathcal{N}'-\mathcal{N}+2\Delta_n', \\ 4\nu&=\mathcal{N}^{2}-\mathcal{N}-N-4N'. \end{aligned}\]

These quantities, to which the discriminant of the modular equation leads at once, thus show the first use of the functions \(\Delta_n\), \(\Delta_n'\). Taken complete, that is, with all the divisors of \(n\) included in the sums, they would be of the same nature as the arithmetical functions to which Mr. Liouville has recently devoted some important work. But the restriction \(\delta\delta'<n\) \NFolio{HM58b}{48}gives them a special character which recalls in the theory of numbers the analytic idea of \emph{parts of functions}. The same is true of the expression for the sum of those divisors of \(n\) that are less than \(\sqrt{n}\). Mr. Kronecker was the first to show how to use it, in the fine paper I have already cited. And so far it seems that these three functions will play their chief part in evaluating sums of class numbers of quadratic forms whose determinants follow certain quadratic progressions. But here my chief aim will be to bring out, in the case where \(n\) is prime, the connection between the degree of the discriminant and these class numbers. For this I must prove, as I have already said I would, that apart from \(u\) and \(1-u^{8}\) the discriminant contains no factors of multiplicity greater than two.

\Head{IV.}
The values of \(\omega\) by which we have expressed the roots of the discriminant, apart from \(u=0\), \(u^{8}=1\), in the form
\[u=\varphi(\omega)\]
have this property, that two quantities \(\varphi(\omega)\), \(\varphi(\omega')\) are necessarily distinct whenever \(\omega\) and \(\omega'\) do not depend on the same equation. It follows in the first place that the common value taken by two roots of the modular equation for \(u=\varphi(\omega)\) can likewise never equal the common value taken by two roots for \(u=\varphi(\omega')\). This point settled, I observe next that since the determinant \(Q^{2}-PR\) of the equation
\[P\omega^{2}+2Q\omega+R=0\]
is a quadratic residue of \(n\), the congruence
\[Px^{2}+2Qx+R\equiv 0 \quad \ModB{\mon{n}}\]
has, if \(P\) is not a multiple of the modulus, two real solutions \NFolio{HM58b}{49}which we can always represent by multiples of 16,
\[x\equiv\mu,\quad x\equiv\mu'.\]
The two roots of the modular equation that become equal when we put \(u=\varphi(\omega)\) will then be
\[\varphi\left(\frac{\omega-\mu}{n}\right)\text{ and }\varphi\left(\frac{\omega-\mu'}{n}\right).\]
And if we suppose \(P\equiv 0 \ModB{\mon{n}}\), the congruence now having only one solution \(x\equiv\mu\), we should have the equality
\[\varphi\left(\frac{\omega-\mu}{n}\right)=\left(\frac{2}{n}\right)\varphi(n\omega).\]
But we can always arrange to exclude one of the cases, to keep to the first, for example, by deriving the equation in \(\omega\) from a quadratic form \((P,Q,R)\) in which \(P\) is not divisible by \(n\). Nor can the modular equation have a third root \(\varphi\left(\frac{\omega-\mu''}{n}\right)\) equal to the first two when we put \(u=\varphi(\omega)\), for \(\mu''\), like \(\mu\) and \(\mu'\), would necessarily satisfy the congruence \(Px^{2}+2Qx+R\equiv 0 \ModB{\mon{n}}\), which is impossible when the modulus is a prime number. Now we have proved that the roots of the discriminant are the very set of coincident values of the roots \(v_0\), \(v_1\), \(\ldots\), \(v_n\) of the modular equation. We conclude that there are no triple factors in the discriminant, precisely because no three of the quantities \(v_0\), \(v_1\), \(\ldots\), \(v_n\) can coincide for any finite value of \(\omega\). Since we have put
\[D=u^{n+1}(1-u^{8})^{n+\varepsilon}\theta^{2}(u)\]
we may therefore take all the roots of the equation \(\theta(u)=0\) to be distinct. And this is the proposition we wanted to establish in order to arrive at the following one.

\emph{For every prime number \(n\), the sum of the numbers of equations derived from the classes of quadratic forms of the first series of determinants \(-\Delta\) and of the second series of determinants \(-\Delta'\) equals the degree of the polynomial \(\theta(u)\).}

\NFolio{HM58b}{50}But if for simplicity we consider only the equations that give distinct values of \(\varphi^{8}(\omega)\), we can replace this statement by the following one.

\emph{Let \(\sigma_1\) and \(\sigma_2\) be the numbers of classes in the first series giving two and six equations, respectively, and \(\sigma_1'\) and \(\sigma_2'\) the analogous quantities for the second series. Taking into account the classes derived from \((1,0,1)\) and \((2,1,2)\), we will have the relation}
\[2(\sigma_1+\sigma_1')+6(\sigma_2+\sigma_2')=\nu=\frac{n^{2}-1}{8}-\frac{n+\varepsilon}{2}.\]

This then is the theorem, so far essentially restricted to the case where \(n\) is prime, which we are going to verify by a number of examples. In each case we will give the series of equations in \(\omega\), and so have occasion at the same time to show how the various rules we stated above for forming these equations apply.

\Head{V.}
For this purpose I will use the following brief notation. For any form \((A,B,C)\) I will put
\[\begin{gathered} (C,-B,A)=(A,B,C)_1, \\ (A,-A+B,A-2B+C)=(A,B,C)_2. \end{gathered}\]
This will enable us to connect the equations directly with the reduced forms. We have all the more reason to use the latter to represent the classes, since this will give us the simplest coefficients and the values of \(\omega\) for which the elliptic series converge most rapidly. Indeed, if we confine ourselves to the equations that give distinct values of \(\varphi^{8}(\omega)\), or even to the representative equation alone (see \emph{Comptes rendus}, p. 946 and § \Go{en-9-i522}{II} of this memoir), we will always have one of the following,
\[(A,B,C)=0,\quad (A,B,C)_1=0,\quad (A,B,C)_2=0\]
\NFolio{HM58b}{51}with the indeterminates \(x\) and \(y\) replaced by \(\omega\) and 1 and with \((A,B,C)\) a reduced form. Finally, I will denote the equations by their left-hand sides alone. I will use \(\Sigma\) and \(\Sigma'\) for the sums of the numbers of equations giving distinct values of \(\varphi^{8}(\omega)\), the former for the first series of determinants and the latter for the second. Thus the relation we propose to verify will be
\[\Sigma+\Sigma'=\nu=\frac{n^{2}-1}{8}-\frac{n+\varepsilon}{2}.\]

With this understood, here are the results we find, beginning with the simplest cases.

\Head{\(n=3\).}
The number \(\nu\) reduces to zero, \(\theta(u)\) is a constant, and the discriminant of the modular equation \(u^{4}-v^{4}+2uv(1-u^{2}v^{2})=0\), as a direct calculation easily shows, is
\[D=u^{4}(1-u^{8})^{2}.\]

\Head{\(n=5\), \(\nu=1\).}
The first series of determinants gives only the value \(\Delta=1\), hence the class \((1,0,1)\), which exceptionally gives just one equation \((1,0,1)_2\) in place of two. There is no second series of determinants, and we find simply
\[\theta(u)=1+u^{8},\quad D=u^{6}(1-u^{8})^{4}(1+u^{8})^{2}.\]

\Head{\(n=7\), \(\nu=2\).}
Only the first series occurs and gives \(\Delta=3\), hence the two classes \((1,0,3)\), \((2,1,2)\). But we must use only the improperly primitive class, which, again by way of exception, gives only two equations in place of six, the representative equation being \((2,1,2)\). The value of \(D\) is
\[D=u^{8}(1-u^{8})^{8}(1-u^{8}+u^{16})^{2}.\]

\NFolio{HM58b}{52}\Head{\(n=11\), \(\nu=10\).}
The first series gives \(\Delta=7\) and the improperly primitive class \((2,1,4)\), hence the representative equation \((2,1,4)_1\). We have then \(\Sigma=2\). In the second series \(\Delta'=24\), and we find the four representative equations
\[(1,0,24),\quad (3,0,8),\quad (4,2,7)_1,\quad (5,1,5)_2\]
so that \(\Sigma'=8\), \(\Sigma+\Sigma'=10\).

We will see in a forthcoming article how we then arrive at the expression\Fn{Mr. Bourget's calculation has led us to alter some of the numerical coefficients given by Hermite. E. P.}
\[\begin{aligned} D&=u^{12}(1-u^{8})^{10}(16-31u^{8}+16u^{16})^{2} \\ &\quad\times(1-301960u^{8}+3550492u^{16}-2178232u^{24}-1092026u^{32} \\ &\quad -2178232u^{40}+3550492u^{48}-301960u^{56}+u^{64})^{2}. \end{aligned}\]

For larger values of \(n\) I will sum up the results in the following table. \NFolio{HM58b}{53}\[\begin{array}{|c|c|c|c|} \hline n & \text{FIRST SERIES.} & \text{SECOND SERIES.} & \nu \\ \hline 13 & \Delta=3 & & 15 \\ & (2,1,2) & & \\ & \Delta=9 & \Delta'=40 & \\ & (1,0,9)_2(2,1,5)_1 & (1,0,40)(5,0,8)(4,2,11)_1 & \\ & (3,0,3)_2 & (7,3,7)_2 & \\ & \Sigma=7 & \Sigma'=8 & \\ \hline 17 & \Delta=13 & \Delta'=72 & 27 \\ & (1,0,13)_2(2,1,7)_1 & (1,0,72)(3,0,24)(8,0,9)_1(4,2,19)_1 & \\ & & (9,3,9)_2(8,4,11)_1 & \\ & \Delta=15 & \Delta'=16 & \\ & (2,1,8)_1(4,1,4)_2 & (1,0,16)(2,0,8)(4,2,5)_1 & \\ & & (4,0,4)_2 & \\ & \Sigma=8 & \Sigma'=19 & \\ \hline 19 & \Delta=15 & \Delta'=88 & 36 \\ & (2,1,8)_1(4,1,4)_2 & (1,0,88)(8,0,11)_1(4,2,23)_1(8,4,13)_1 & \\ & \Delta=21 & \Delta'=48 & \\ & (1,0,21)_2(3,0,7)_2 & (1,0,48)(2,0,24)(3,0,16)(4,0,12)_2 & \\ & (2,1,11)_1(5,2,5)_2 & (6,0,8)(7,1,7)_2(4,2,13)_1(8,4,8) & \\ & \Sigma=12 & \Sigma'=24 & \\ \hline 23 & \Delta=19 & & 54 \\ & (2,1,10) & & \\ & \Delta=33 & \Delta'=112 & \\ & (1,0,33)_2(3,0,11)_2 & (1,0,112)(2,0,56)(4,0,28)_2(8,0,14)_1 & \\ & (2,1,17)_1(6,3,7)_1 & (7,0,16)(4,2,29)_1(11,3,11)_2(8,4,16) & \\ & \Delta=15 & \Delta'=120 & \\ & (2,1,8)_1(4,1,4)_2 & (1,0,120)(3,0,40)(5,0,24)(8,0,15)_1 & \\ & & (11,1,11)_2(4,2,31)_1(8,4,17)_1(12,6,13)_1 & \\ & \Sigma=18 & \Sigma'=36 & \\ \hline 29 & \Delta=25 & \Delta'=120 & 91 \\ & (1,0,25)_2(2,1,13)_1 & (1,0,120)(3,0,40)(5,0,24)(8,0,15)_1 & \\ & (5,0,5)_2 & (11,1,11)_2(4,2,31)_1 & \\ & & (8,4,17)_1(12,6,13)_1 & \\ & \Delta=51 & \Delta'=208 & \\ & (2,1,26)(6,3,10) & (1,0,208)(2,0,104)(4,0,52)_2(8,0,26)_1 & \\ & \Delta=45 & (13,0,16) & \\ & (1,0,45)_2(3,0,15)_2(5,0,9)_2 & (11,1,19)_2(11,-1,19)_2(7,3,31)_2 & \\ & (2,1,23)_1(7,2,7)_2(6,3,9)_1 & (7,-3,31)_2(4,2,53)_1(8,4,28)_1 & \\ & & (16,8,17)_1(14,4,16)(14,-4,16) & \\ & \Delta=7 & \Delta'=168 & \\ & (2,1,4)_1 & (1,0,168)(8,0,21)_1(3,0,56)(7,0,24) & \\ & & (13,1,13)_2(4,2,43)_1 & \\ & & (8,4,23)_1(12,6,17)_1 & \\ & \Sigma=31 & \Sigma'=60 & \\ \hline \end{array}\]

\NFolio{HM58b}{54}\Head{VI.}
One important consequence of the preceding results is that all the values of \(u^{8}=\varphi^{8}(\omega)\) for which the modular equation acquires double roots also represent moduli of elliptic functions admitting complex multiplication. Indeed, we saw that the quantity \(\omega\) depends on the relation
\[A\omega^{2}+2B\omega+C=0\]
where \((A,B,C)\) is a quadratic form of negative determinant, and this is precisely the essential characteristic of these moduli. I will therefore offer some observations on the algebraic equations that serve to determine these moduli. The preceding investigations have naturally led me to these observations, which will supplement the fundamental theorems Mr. Kronecker has already given on the subject.

First I will make a particular choice of the forms to represent the various classes of quadratic forms belonging to the same determinant. Denoting these forms by \((A,B,C)\) and putting \(\Delta=AC-B^{2}\), I will suppose, as is always possible, that \(C\) is even and \(A\) odd. Thus in the properly primitive group\Fn{\emph{Comptes rendus}, p. 947 and § I of this memoir.} we will have, according to the case,
\[\begin{aligned} &\Delta\equiv 1 \ModB{\mon{4}}, && B\text{ and }\frac{1}{2}C\text{ odd;} \\ &\Delta\equiv 2 \ModB{\mon{4}}, && B\text{ even and }\frac{1}{2}C\text{ odd;} \\ &\Delta\equiv -1 \ModB{\mon{4}}, && B\text{ odd and }C\text{ a multiple of }4. \end{aligned}\]

Next, as for the improperly primitive group, we will impose no condition when \(\Delta\equiv 3 \ModB{\mon{8}}\), but when \(\Delta\equiv -1 \ModB{\mon{8}}\) we will take \(C\) oddly even. The forms so chosen, which we will keep from now on to represent the classes, have the property \NFolio{HM58b}{55}of retaining the same characteristics in all their transforms by substitutions of determinant \emph{one}, \(x=\alpha X+\beta Y\), \(y=\gamma X+\delta Y\), in which \(\beta\) is even and \(\alpha\) and \(\delta\) odd. Now if we determine \(\omega\) by putting
\[A\omega^{2}+2B\omega+C=0\]
where \((A,B,C)\) represents in turn all the classes of the properly primitive group of the same determinant \(-\Delta\), the various quantities \(x=\varphi^{8}(\omega)\) will be roots of a reciprocal equation of degree twice the number of classes, with integral coefficients if we take the coefficient of the highest power of \(x\) to be unity.

In the second place, for the improperly primitive group, we will find as before a reciprocal equation of degree again twice the number of classes, but with a power of 2 for its leading coefficient when \(\Delta\equiv -1 \ModB{\mon{8}}\). Finally, if we suppose \(\Delta\equiv 3 \ModB{\mon{8}}\), the degree will be six times the number of classes and all the coefficients integers, the leading coefficient being unity.

Here now is the method by which we can find these equations in every case.

\Head{\SecKey{9-i564}VII.}
To bring out the determinant of the quadratic forms on which these equations chiefly depend, let us agree to denote them by
\[\begin{aligned} &F_1(x,\Delta)=0 && \text{ when } && \Delta\equiv 1 \ModB{\mon{4}}, \\ &F_2(x,\Delta)=0 && \text{ when } && \Delta\equiv 2 \ModB{\mon{4}}, \end{aligned}\]
since for these two determinants only the properly primitive group exists. In the following cases it is the equations corresponding to the forms of the improperly primitive group that we ought to consider, and we will denote them by
\[\begin{aligned} &\mathcal{F}_1(x,\Delta)=0 && \text{ when } && \Delta\equiv 3 \ModB{\mon{8}}, \\ &\mathcal{F}_2(x,\Delta)=0 && \text{ when } && \Delta\equiv -1 \ModB{\mon{8}}. \end{aligned}\]
Now let \(\Theta(v,u)=0\) be the modular equation for the transformation \NFolio{HM58b}{56}corresponding to any odd number \(n\). By combining this equation with the following ones,
\[u^{4}=\frac{v^{4}-1}{v^{4}+1},\quad u^{8}=x \tag*{1°}\]
\[u^{4}=-\frac{v^{4}-1}{v^{4}+1},\quad u^{8}=x \tag*{2°}\]
\[u^{8}=\frac{1}{1-v^{8}},\quad u^{8}=x \tag*{3°}\]
\[u^{2}=\frac{1-v^{4}}{2iv^{2}},\quad u^{8}=1-x \tag*{4°}\]
we will deduce four equations in \(x\) whose left-hand sides have the remarkable property of being products of factors of the following respective forms,
\[\left.\begin{array}{lr} \text{1°} & F_1(x,\Delta) \\ \text{2°} & F_2(x,\Delta) \\ \text{3°} & \mathcal{F}_1(x,\Delta) \\ \text{4°} & x\text{ and }\mathcal{F}_2(x,\Delta) \end{array}\right\}\Delta\text{ taking the values }\left\{\begin{array}{lll} 2n-1, & 2n-9, & 2n-25,\ldots, \\ 2n, & 2n-4, & 2n-16,\ldots, \\ 4n-1, & 4n-9, & 4n-25,\ldots, \\ 8n-1, & 8n-9, & 8n-25,\ldots. \end{array}\right.\]
It follows that we can find the polynomials \(F_1(x,\Delta)\), \(F_2(x,\Delta)\), \(\mathcal{F}_1(x,\Delta)\), \(\mathcal{F}_2(x,\Delta)\) by taking the greatest common divisor of the left-hand sides of two of the equations we have just considered, corresponding to two values of \(n\), which in the successive cases will be
\[\frac{\Delta+\rho^{2}}{2},\quad \frac{\Delta+\rho'^{2}}{2},\quad \rho\text{ and }\rho'\text{ both odd;} \tag*{1°}\]
\[\frac{\Delta+\rho^{2}}{2},\quad \frac{\Delta+\rho'^{2}}{2},\quad \rho\text{ and }\rho'\text{ both even;} \tag*{2°}\]
\[\frac{\Delta+\rho^{2}}{4},\quad \frac{\Delta+\rho'^{2}}{4},\quad \rho\text{ and }\rho'\text{ both odd;} \tag*{3°}\]
\[\frac{\Delta+\rho^{2}}{8},\quad \frac{\Delta+\rho'^{2}}{8},\quad \rho\text{ and }\rho'\text{ both odd.} \tag*{4°}\]

Next let us see how to pass, without changing the degree, from the two equations \(\mathcal{F}_1(x,\Delta)=0\), \(\mathcal{F}_2(x,\Delta)=0\) for the improperly primitive group to those for the properly primitive group. In both cases we will first calculate the transform of half the degree in \(z=\frac{1}{4}\left(x+2+\frac{1}{x}\right)\), then \NFolio{HM58b}{57}replace \(z\) in it by \(\left(\frac{x+1}{x-1}\right)^{2}\), which will restore the original degree\Fn{In this calculation for the equation \(\mathcal{F}_2(x, \Delta)=0\) one remarkable point is that the coefficient of the highest power of \(x\), which was a power of 2, becomes unity in the transformed equation.}. Finally, to pass from the equations for the determinant \(-\Delta\) to those for the determinant \(-4\Delta\), in the equation belonging to the properly primitive group of forms of determinant \(-\Delta\) we will make the substitution
\[x=\frac{1}{2}+\frac{y+1}{4\sqrt{y}}.\]
And if we represent the classes of determinant \(-4\Delta\) whose three coefficients are not all even by forms \((A, B, C)\) where \(C\) is even and \(A\) odd, then on putting
\[A\omega^{2}+2B\omega+C=0\]
the quantities \(\varphi^{8}(\omega)\) will be precisely the roots of the equation in \(y\). Its degree is moreover plainly twice that of the equation in \(x\), just as the number of classes of determinant \(-4\Delta\) we have just spoken of is twice the number of classes of determinant \(-\Delta\). Repeated application of this procedure would suffice to give the equations for determinants divisible by a power of 4. But here we must distinguish those that are four times an odd number from those divisible by 8. It is to the former that the method just given particularly applies, and from now on we will denote the corresponding equations by \(F_3(x, \Delta)=0\). If we denote by \(F_4(x, \Delta)=0\) those for determinants divisible by 8, we have in fact the following proposition. The system
\[\Theta(v, u)=0,\quad u^{2}=\frac{v^{2}-1}{v^{2}+1},\quad u^{8}=x\]
analogous to those considered a moment ago gives an equation in \(x\) whose left-hand side is a product of factors of the form \(F_4(x, \Delta)\), where \(\Delta\) takes in turn the values \(4(n-1)\), \(4(n-9)\), \(4(n-25)\), etc. I will not dwell just now on the consequences to be drawn from this, any more than on \NFolio{HM58b}{58}the many questions of importance to the theory of quadratic forms to which the preceding results lead\Fn{In particular for summations analogous to those first given by Mr. Kronecker.}, and I will merely observe that from the propositions stated for the collections of orders called the \emph{properly} and \emph{improperly primitive groups} we can deduce the following at once.

\emph{If we represent the system of classes of the properly primitive order for any determinant by forms \((A, B, C)\) in which \(C\) is even and \(A\) odd, the quantities \(\varphi^{8}(\omega)\), where we define \(\omega\) by the relations \(A\omega^{2}+2B\omega+C=0\), are roots of a reciprocal equation with integral coefficients whose degree is precisely twice the number of classes.}

\emph{And likewise, if we represent the classes of the improperly primitive order of determinant \(\Delta\equiv -1\ \ModB{\mon{8}}\) by forms \((A, B, C)\) in which \(C\) is oddly even, we will have a reciprocal equation whose degree will again be twice the number of classes.}

\emph{But for the improperly primitive order of determinant \(\equiv 3\ \ModB{\mon{8}}\) the degree is six times the number of classes.}

\emph{Finally, we may take the leading coefficient of these equations to be unity, except in those corresponding to the improperly primitive order, where it is a power of 2 when \(\Delta\equiv -1\ \ModB{\mon{8}}\).}

\Head{\HeadMark{9-h571}{VIII}VIII.}
The chief property of the polynomial \(\mathcal{F}_1(x, \Delta)\) is that it splits into factors of the sixth degree of the remarkable form
\[(x^{2}-x+1)^{3}+\alpha(x^{2}-x)^{2}\]
so that the substitution \(y=\frac{(x^{2}-x+1)^{3}}{(x^{2}-x)^{2}}\) reduces the equation \(\mathcal{F}_1(x, \Delta)=0\) to a degree precisely equal to the number of improperly primitive classes of determinant \(-\Delta\). This follows from the fact that we can arrange the roots in groups, in each of which they are represented \NFolio{HM58b}{59}by the expression \(\varphi^{8}\left(\frac{c+d\omega}{a+b\omega}\right)\), where \(a\), \(b\), \(c\), \(d\) are any integers such that \(ad-bc=1\). Now if we put \(\varphi^{8}(\omega)=\rho\), this expression represents the six distinct values
\[\rho,\quad \frac{1}{\rho},\quad 1-\rho,\quad \frac{1}{1-\rho},\quad \frac{\rho}{\rho-1},\quad \frac{\rho-1}{\rho}\]
and these will be the roots of the equation
\[(x^{2}-x+1)^{3}+\alpha(x^{2}-x)^{2}=0\]
for we see at once that it remains the same when we replace \(x\) by \(\frac{1}{x}\) or \(1-x\), and hence under the substitutions composed of these, namely \(\frac{1}{1-x}\), \(\frac{x}{x-1}\), \(\frac{x-1}{x}\). Moreover, since only \(\rho\) is arbitrary, this equation, which contains one indeterminate \(\alpha\), will indeed have the most general analytic form. In fact it suggests itself when we look for the polynomial \(\mathcal{F}_1(x, \Delta)\) in the simplest cases. Let us start, for example, from the modular equations for \(n=3\) and \(n=5\), to which, by what we have said, we must add
\[u^{8}=x=\frac{1}{1-v^{8}}.\]

Of the various forms we can give them, I will choose those Jacobi finds on putting \(q=1-2k^{2}\), \(l=1-2\lambda^{2}\), namely
\[\begin{gathered}(q-l)^{4}=64(1-q^{2})(1-l^{2})(3+ql), \\ (q-l)^{6}=256(1-q^{2})(1-l^{2})[16ql(9-ql)^{2}+9(45-ql)(q-l)^{2}].\end{gathered}\]
Indeed, these quantities are given at once in terms of \(x\), and on substituting the values
\[q=1-2x,\quad l=\frac{x+1}{x-1}\]
whence
\[q-l=2\frac{x^{2}-x+1}{1-x}\]
the first equation gives
\[(x^{2}-x+1)[(x^{2}-x+1)^{3}+2^{7}(x^{2}-x)^{2}]=0\]
and the second
\[[(x^{2}-x+1)^{3}+2^{7}(x^{2}-x)^{2}][(x^{2}-x+1)^{3}+2^{7}\cdot 3^{3}(x^{2}-x)^{2}]=0.\]
\NFolio{HM58b}{60}The factor common to both cases corresponds to \(\Delta=11\) and the others to the determinants \(-3\), \(-19\). For \(\Delta=27\) we should find
\[(x^{2}-x+1)^{3}+2^{7}\cdot 5^{3}\cdot 3(x^{2}-x)^{2}=0.\]
In general, when the improperly primitive order of determinant \(-\Delta\) consists of the single class \(\left(2, 1, \frac{\Delta+1}{2}\right)\), \(\alpha\) will be an integer which we can calculate by expressing the condition that the equation holds for
\[x=\varphi^{8}(\omega)\]
or from the condition
\[2\omega^{2}+2\omega+\frac{\Delta+1}{2}=0,\quad \omega=\frac{-1+i\sqrt{\Delta}}{2}.\]
Let then \(q=e^{i\pi\omega}\). Using Jacobi's expression
\[\sqrt[4]{kk'}=\sqrt{2}\cdot \sqrt[8]{q}\,\frac{\Sigma(-1)^{i}q^{2i^{2}+i}}{\Sigma q^{i^{2}}}\]
we will find this value involving only \(q^{2}\),
\[2^{8}\alpha=-\frac{1}{q^{2}}\frac{(1+2^{4}\cdot 3\cdot 5q^{2}+2^{4}\cdot 3^{3}\cdot 5\cdot q^{4}+2^{6}\cdot 3\cdot 5\cdot 7\cdot q^{6}+\ldots)^{3}}{(1-3q^{2}+5q^{6}-7q^{12}+\ldots)^{8}}\]
and consequently, observing that \(q^{2}=-e^{-\pi\sqrt{\Delta}}\),
\[2^{8}\cdot \alpha=e^{\pi\sqrt{\Delta}}-744+\frac{196\,884}{e^{\pi\sqrt{\Delta}}}+\ldots.\]
Now once we reach \(\Delta=19\), the terms of the series beginning with the third cease to affect the integral part, so that if \(a\) denotes the integer next above \(e^{\pi\sqrt{\Delta}}\), we have exactly
\[\alpha=\frac{a-744}{2^{8}}.\]
Moreover, these neglected terms decrease very rapidly as \(\Delta\) increases. It follows that the numerical transcendental \(e^{\pi\sqrt{\Delta}}\) then comes extremely close to an integer. Take, for instance, \(\Delta=43\), which gives just one improperly primitive class. We find
\[e^{\pi\sqrt{43}}=884\,736\,743,999\,777\,5\ldots\]
\NFolio{HM58b}{61}and \(\alpha=2^{10}\cdot 3^{3}\cdot 5^{3}\). The same is true of the determinants \(-67\) and \(-163\), so that in the quantity \(e^{\pi\sqrt{163}}\) the decimal part would begin with a string of twelve nines.

\Head{IX.}
The study of the functions \(F_1(x, \Delta)\) and \(F_2(x, \Delta)\), which have the same properties, leads to results analogous to those we have just given for \(\mathcal{F}_1(x, \Delta)\), while \(\mathcal{F}_2(x, \Delta)\), which corresponds to the improperly primitive order of classes of determinant \(-\Delta\) in the case \(\Delta\equiv -1\ \ModB{\mon{8}}\), seems likely to have no part whatever in this analogy. Leaving the study of this function for another occasion, I will now confine myself to the results concerning the first two, whose chief property is as follows.

Except in the cases \(\Delta=1\), \(\Delta=2\), we can divide their roots into groups of four, each group having the form
\[\rho,\quad \left(\frac{1-\sqrt{\rho}}{1+\sqrt{\rho}}\right)^{2},\quad \frac{1}{\rho},\quad \left(\frac{1+\sqrt{\rho}}{1-\sqrt{\rho}}\right)^{2}.\]
It follows that the functions split into factors of the fourth degree of the form
\[(x+1)^{4}+\alpha x(x-1)^{2}\]
and that we can reduce the two equations
\[F_1(x, \Delta)=0,\quad F_2(x, \Delta)=0\]
to a quarter of their degree, and hence to half the number of classes of determinant \(-\Delta\), by the substitution
\[y=\frac{(x+1)^{4}}{x(x-1)^{2}}.\]

The arithmetical considerations that lead to this result show at the same time that the number of classes of determinant \(-\Delta\) is always even when \(\Delta\equiv 1\) or \(\equiv 2\ \ModB{\mon{4}}\), apart from the \NFolio{HM58b}{62}exceptions \(\Delta=1\), \(\Delta=2\) mentioned above. If this number is only two, \(\alpha\) will be an integer, which we can calculate as follows.
\[1^{\circ}\qquad \Delta\equiv 1\quad \ModB{\mon{4}}.\]

The two classes are then represented by the reduced forms
\[(1, 0, \Delta),\quad \left(2, 1, \frac{\Delta+1}{2}\right)\]
and the first gives the equation
\[(1, 0, \Delta)_2=0\]
whence
\[\omega=1+i\sqrt{\Delta}.\]

Thus we need only express the condition that
\[(x+1)^{4}+\alpha x(x-1)^{2}=0\]
holds for
\[x=\varphi^{8}(\omega)\]
which gives, on putting \(q=e^{i\pi\omega}\),
\[16\alpha=-\left(\frac{1}{q}+104+4\,372q+96\,256q^{2}+\ldots\right)\]
and consequently, since from the value of \(\omega\) we have \(q=-e^{-\pi\sqrt{\Delta}}\),
\[16\alpha=e^{\pi\sqrt{\Delta}}-104+\frac{4\,372}{e^{\pi\sqrt{\Delta}}}-\frac{96\,256}{e^{2\pi\sqrt{\Delta}}}+\ldots.\]
Now from \(\Delta=9\) on, we can confine ourselves to the first two terms of this sequence, and if \(a\) denotes the integer next above \(e^{\pi\sqrt{\Delta}}\), we will have exactly
\[\alpha=\frac{a-104}{16}.\]

The determinants that thus give only two classes in the primitive order and to which we can apply this formula are
\[-5,\quad -9,\quad -13,\quad -25,\quad -37,\quad \text{etc.}\]

The algebraic method given in an earlier article \NFolio{HM58b}{63}(see \emph{Comptes rendus}, vol. XLVIII, p. 1097 and § \Go{en-9-i564}{VII} of this memoir) gives the following results, which the formula may serve to verify.
\[\begin{array}{lll}(x+1)^{4}+2^{6}x & (x-1)^{2}=0 & \Delta=5, \\ (x+1)^{4}+3\cdot 2^{8}x & (x-1)^{2}=0 & \Delta=9, \\ (x+1)^{4}+3^{4}\cdot 2^{6}x & (x-1)^{2}=0 & \Delta=13, \\ (x+1)^{4}+5\cdot 3^{4}\cdot 2^{10}x & (x-1)^{2}=0 & \Delta=25.\end{array}\]
\[2^{\circ}\qquad \Delta\equiv 2\quad \ModB{\mon{4}}.\]

The two classes, which we suppose to be the only ones, are represented by the forms
\[(1, 0, \Delta),\quad \left(2, 0, \frac{1}{2}\Delta\right)\]
The first gives the value
\[\omega=i\sqrt{\Delta}\]
whence
\[q=e^{-\pi\sqrt{\Delta}}\]
and, exactly as before, we are led to the expression
\[16\alpha=-\left(e^{\pi\sqrt{\Delta}}+104+\frac{4\,372}{e^{\pi\sqrt{\Delta}}}+\frac{96\,256}{e^{2\pi\sqrt{\Delta}}}+\ldots\right).\]

Again denoting by \(a\) the integer next above \(e^{\pi\sqrt{\Delta}}\), we will have the formula
\[\alpha=-\frac{a+104}{16}\]
which will apply from \(\Delta=10\) on.

The determinants that give only two classes in the primitive order will be
\[-6,\quad -10,\quad -18,\quad -22,\quad -58,\quad \text{etc.}\]
If we add these to the earlier ones and to those we have already spoken of in connection with the polynomial \(\mathcal{F}_1(x, \Delta)\), we will have just so many cases in which the quantity \(e^{\pi\sqrt{\Delta}}\) comes closer to an integer the greater \(\Delta\) is. For instance, in the quantity \(e^{\pi\sqrt{58}}\) the decimal part begins with a string of nine nines.

\NFolio{HM58b}{64}Here are the equations to which, as we are about to see, the general algebraic method leads,
\[\begin{array}{lrl} & x^{2}-6x+1=0 & \Delta=2, \\ (x+1)^{4}-3^{2}\cdot 2^{4}\cdot x & (x-1)^{2}=0 & \Delta=6, \\ (x+1)^{4}-5^{2}\cdot 2^{2}\cdot x & (x-1)^{2}=0 & \Delta=10, \\ (x+1)^{4}-7^{4}\cdot 2^{4}\cdot x & (x-1)^{2}=0 & \Delta=18, \\ (x+1)^{4}-11^{2}\cdot 3^{4}\cdot 2^{4}x & (x-1)^{2}=0 & \Delta=22.\end{array}\]

Notice that the numerical coefficient \(-\alpha\) is always a square divisible by \(\Delta\), except in the case of the determinant \(-18\), the only one which, though not twice a prime, still has just two classes in the primitive order. But when \(\Delta\equiv 1\ \ModB{\mon{4}}\) it is the quantity \(\alpha+16\) that contains \(\Delta\) as a factor when the latter is prime, and the quotient \(\frac{\alpha+16}{\Delta}\) always turns out to be a square. We observe the same circumstance in the equations
\[(x^{2}-x+1)^{3}+\alpha(x^{2}-x)^{2}=0\]
for the quantity \(4\alpha+27\)\Fn{The identity
\[4[(x^{2}-x+1)^{3}+\alpha(x^{2}-x)^{2}]=(2x^{3}-3x^{2}-3x+2)^{2}+(4\alpha+27)(x^{2}-x)^{2}\]
shows its origin and at the same time gives an easy solution of the equations \(\mathcal{F}_1(x, \Delta)=0\) when they are of the \(6\)th degree.}, which is likewise the product of \(\Delta\) by a square when \(\Delta\) is prime.

\Head{X.}
As we have said, the calculation of the polynomials \(F_1(x, \Delta)\) and \(F_2(x, \Delta)\) rests on forming the equation that follows from the system
\[\Theta(v, u)=0,\quad u^{4}=\frac{v^{4}-1}{v^{4}+1}\]
or
\[\Theta(v, u)=0,\quad u^{4}=-\frac{v^{4}-1}{v^{4}+1}\]
\NFolio{HM58b}{65}on putting \(u^{8}=x\)\Fn{The system
\[\Theta(v, u)=0,\quad v=\frac{e^{\frac{i\pi}{4}}}{u},\quad u^{8}=x\]
also gives an equation in \(x\) whose left-hand side is a product of factors all of the form \(F_1(x, \Delta)\) or \(F_2(x, \Delta)\). The first case occurs when the number \(n\), which denotes the order of the transformation to which the modular equation refers, is \(\equiv 1\ \ModB{\mon{4}}\), and then
\[\Delta=n-\rho^{2}\]
where \(\rho\) is odd. If \(n\equiv -1\ \ModB{\mon{4}}\), it is the factors \(F_2(x, \Delta)\) that occur, \(\Delta\) being again \(n-\rho^{2}\), but \(\rho\) now to be taken even.}. The quantities \(\Delta\) corresponding in the two cases to the values of \(n\) for which we have the modular equation are given in this table.
\[\begin{array}{rrrrrrrr}n. & \multicolumn{3}{c}{\Delta=1\ \ModB{\mon{4}}.} & \multicolumn{4}{c}{\Delta=2\ \ModB{\mon{4}}.} \\ 3 & 5 & & & 2, & 6 & & \\ 5 & 1, & 9 & & 6, & 10 & & \\ 7 & 5, & 13 & & 10, & 14 & & \\ 11 & 13, & 21 & & 6, & 18, & 22 & \\ 13 & 1, & 17, & 25 & 10, & 22, & 26 & \\ 17 & 9, & 25, & 33 & 18, & 30, & 34 & \\ 19 & 13, & 29, & 37 & 2, & 22, & 34, & 38\end{array}\]

We see that \(n=11\) leads to three determinants \(\equiv 2\ \ModB{\mon{4}}\) each with just two classes in the primitive order, the determinant \(-18\) giving in addition a class derived from \((1, 0, 2)\). This case will therefore give the polynomials \(F_2(x, \Delta)\) for the values \(\Delta=2\), 6, 18, 22, and we will choose it as an example of how we may proceed in this kind of calculation.

To this end I observe that if we arrange the terms of Mr. Sohnke's equation in a suitable order, we can write it
\[\begin{aligned}&v^{12}-u^{12}+44u^{6}v^{6}(v^{4}-u^{4})+165u^{4}v^{4}(v^{4}-u^{4}) \\ &\quad +44u^{2}v^{2}(v^{4}-u^{4})+32u^{11}v^{11}-22u^{3}v^{3}(v^{8}+u^{8})+88u^{9}v^{9} \\ &\quad +132u^{7}v^{7}-132u^{5}v^{5}-88u^{3}v^{3}+22uv(v^{8}+u^{8})-32uv=0,\end{aligned}\]
or again, bringing out the factor \(v^{4}-u^{4}\),
\[\begin{aligned}&(v^{4}-u^{4})(v^{8}+u^{8}+44u^{6}v^{6}+166u^{4}v^{4}+44u^{2}v^{2}) \\ &\quad +32u^{11}v^{11}-22u^{3}v^{3}(v^{8}+u^{8})+88u^{9}v^{9}+132u^{7}v^{7} \\ &\qquad -132u^{5}v^{5}-88u^{3}v^{3}+22uv(v^{8}+u^{8})-32uv=0.\end{aligned}\]

\NFolio{HM58b}{66}Now if we put \(uv=w\), the relation
\[u^{4}=-\frac{v^{4}-1}{v^{4}+1}\]
or
\[u^{4}v^{4}+u^{4}+v^{4}-1=0\]
gives
\[\begin{aligned}v^{4}+u^{4}&=1-w^{4}, \\ v^{8}+u^{8}&=1-4w^{4}+w^{8}, \\ v^{4}-u^{4}&=\sqrt{1-6w^{4}+w^{8}};\end{aligned}\]
so that we can deduce at once from the modular equation a relation containing only \(w\), namely
\[\begin{aligned}&\sqrt{1-6w^{4}+w^{8}}(w^{8}+44w^{6}+162w^{4}+44w^{2}+1) \\ &\quad +10w(w^{10}+11w^{8}+22w^{6}-22w^{4}-11w^{2}-1)=0.\end{aligned}\]
Now on removing the radical we arrive at a reciprocal equation in \(w^{2}\), which suggests putting
\[w^{2}+\frac{1}{w^{2}}=z\]
and we thus find
\[(z^{2}-8)(z^{2}+44z+160)^{2}-100(z-2)(z^{2}+12z+32)^{2}=0\]
or
\[z(z+4)^{2}(z-20)(z^{2}+192)=0.\]

Now observe that on putting \(u^{8}=x\) we have
\[w^{4}=\sqrt{x}\frac{1-\sqrt{x}}{1+\sqrt{x}}\quad \text{ and }\quad w^{4}+\frac{1}{w^{4}}-2=-\frac{(x+1)^{2}}{\sqrt{x}(x-1)}.\]

Thus the expression \(\frac{(x+1)^{4}}{x(x-1)^{2}}\), which we have already spoken of as an essential part of the equations we wish to find, appears here of its own accord, and since
\[w^{4}+\frac{1}{w^{4}}-2=z^{2}-4\]
the quantity \(\alpha\) will be connected with \(z\) by the very simple relation
\[\alpha=-(z^{2}-4)^{2}.\]
\NFolio{HM58b}{67}It follows that the equation in \(x\) is the product of the following factors,
\[\begin{gathered}(x+1)^{4}-2^{4}x(x-1)^{2},\quad [(x+1)^{4}-3^{2}\cdot 2^{4}x(x-1)^{2}]^{2}, \\{} [(x+1)^{4}-7^{4}\cdot 2^{4}x(x-1)^{2}]^{2}\end{gathered}\]
and
\[(x+1)^{4}-11^{2}\cdot 3^{4}\cdot 2^{4}x(x-1)^{2}\]
the last, which corresponds to the largest value of \(\Delta\), being the only one that does not enter squared, for
\[(x+1)^{4}-2^{4}x(x-1)^{2}=(x^{2}-6x+1)^{2}.\]
And since they are written in order of increasing values of the quantity \(\alpha\), they correspond in turn to \(\Delta=2\), 6, 18, 22, since, apart from the sign, \(\alpha\) increases with \(\Delta\) by the relation
\[16\alpha=-(e^{\pi\sqrt{\Delta}}+104+\ldots).\]

\Head{XI.}
In the simplest case, where \(\Delta=7\), we find the polynomial \(\mathcal{F}_2(x, \Delta)\) at once from the fundamental equations
\[u^{4}=\frac{1-v^{4}}{2iv^{2}},\quad u^{8}=1-x\]
by supposing \(v=u\) and dropping the factor \(x\) from the result. We thus find the equation
\[16x^{2}-31x+16=0.\]
For the next values of \(\Delta\) the calculation becomes more difficult, and it was by using special methods that Father Joubert, in an important work on the discriminant of the equations in
\[U=\sqrt[4]{kk'}\quad \text{ and }\quad V=\sqrt[4]{\lambda\lambda'}\]
succeeded in finding these polynomials for \(\Delta=15\), 23, 31. I will confine myself to giving an idea of these procedures and of the variety of methods we can follow in these investigations by considering the case \(\Delta=15\).

\NFolio{HM58b}{68}We then have in the improperly primitive order two forms leading to the representative equations
\[(2, 1, 8)_1=0,\quad (4, 1, 4)_2=0\]
and if for a moment we put
\[(4, 1, 4)=0\quad \text{ or }\quad 2\omega^{2}+\omega+2=0\quad \text{ and }\quad \xi=\varphi^{2}(\omega)\psi^{2}(\omega)\]
we will find the equation in \(\xi\) very easily by observing that we can write
\[2\omega+1=-\frac{2}{\omega}\]
whence
\[\psi(2\omega+1)=\psi\left(-\frac{2}{\omega}\right)=\varphi\left(\frac{\omega}{2}\right)\]
and consequently, on raising to the fourth power,
\[\frac{1+\psi^{4}(\omega)}{2\psi^{2}(\omega)}=\frac{2\varphi^{2}(\omega)}{1+\varphi^{4}(\omega)}.\]
Since we have besides
\[[\varphi^{4}(\omega)+\psi^{4}(\omega)]^{2}=1+2\xi^{2}\]
we will find
\[1+\xi^{2}+\sqrt{1+2\xi^{2}}=4\xi\]
which gives
\[(\xi-2)(\xi^{2}-6\xi+4)=0.\]

Only the quadratic factor will do, and from it we can deduce the equation in \(x\) by observing that we must suppose
\[x=\varphi^{8}(\omega+1)=\frac{\varphi^{8}(\omega)}{\varphi^{8}(\omega)-1}\]
so that we will have
\[\xi^{4}=-\frac{x}{(x-1)^{2}}\]
and consequently
\[2^{8}(x-1)^{4}+2^{4}\cdot 47x(x-1)^{2}+x^{2}=0.\]

The coefficient of \(x^{4}\) in this equation is a power of 2, as we said it would be in general. And the particular form in which the equation presents itself will make it very easy to deduce the transform corresponding to the properly primitive order\NFolio{HM58b}{69}\Fn{See \emph{Comptes rendus}, vol. XLVIII, p. 1098 and § \Go{en-9-i564}{VII} of this memoir.}, namely
\[(x-1)^{4}+2^{8}\cdot 47x(x-1)^{2}+2^{16}x^{2}=0\]
and thus to verify that in this transform the coefficient of the highest power of \(x\) again becomes unity.

\Head{XII.}
We now have all the elements that occur in the discriminant of the modular equation of the \(12\)th degree, namely the factors for the improperly primitive order of determinant \(-7\) and the primitive order of determinant \(-24\). The first, as we have just found, is \(16x^{2}-31x+16\). The second must be derived from the equation
\[(x+1)^{4}-3^{2}\cdot 2^{4}x(x-1)^{2}=0\]
which corresponds to the determinant \(-6\), by replacing \(x\) in it by
\[\frac{1}{2}+\frac{x+1}{4\sqrt{x}}\]
and removing \(\sqrt{x}\) by squaring. We thus find the expression
\[\begin{aligned}&x^{8}-301\,960x^{7}+3\,550\,492x^{6}-2\,178\,232x^{5}-1\,092\,026x^{4} \\ &\qquad -2\,178\,232x^{3}+3\,550\,492x^{2}-301\,960x+1=0;\end{aligned}\]
which leads to the result already given, one that, as we see, it would have been very difficult to deduce algebraically from the modular equation. To finish this part of my investigations I have now only to indicate a way of verifying it, and that will be the subject of a forthcoming article.

\Head{\SecKey{9-i601}\HeadMark{9-h601}{XIII}XIII.}
Denoting by \(D\) the product of the squares of the differences of the roots of the modular equation \(\Theta(v, u)=0\) of degree \(n+1\), where we \NFolio{HM58b}{70}suppose \(n\) to be prime, let us put for a moment
\[\mathcal{D}=\sqrt{(-1)^{\frac{n-1}{2}}\frac{D}{n^{n}}}.\]
This expression will be a polynomial in \(u\), since \(D\) is a perfect square, and what is more, the coefficients of the various powers of \(u\) will themselves be integers. Now if we replace these powers by their expressions as infinite series in \(q=e^{i\pi\omega}\), we arrive at a result whose value modulo the prime \(n\) we can find as follows.

Put
\[f(q)=\frac{(1+q^{2})(1+q^{4})(1+q^{6})\ldots}{(1+q)(1+q^{3})(1+q^{5})\ldots}=1-q+2q^{2}-3q^{3}+4q^{4}-6q^{5}+\ldots\]
and consequently
\[u=\varphi(\omega)=\sqrt{2}\sqrt[8]{q}f(q)\]
We will have the congruence
\[\mathcal{D}\equiv 2^{\frac{n^{2}-1}{4}}(\sqrt{2}\sqrt[8]{q})^{\frac{n+1}{2}}[f(q)+8qf'(q)]^{\frac{n-1}{2}}\left[f(q)-\left(\frac{2}{n}\right)q^{\frac{n^{2}-1}{8}}f(q^{n^{2}})\right]\mon{n}\]
in which we have kept the coefficient of the lowest power of \(q\) without adding or subtracting multiples of \(n\). This enables us to determine the numerical factor we must attach to the various polynomials in \(u\), which we now know for \(n=3\), 5, 7, 11, to get the precise value of \(\mathcal{D}\). This factor, as we see, is always a power of 2. Thus for \(n=11\) we will have
\[\mathcal{D}=2^{26}u^{6}(1-u^{8})^{5}(16-31u^{8}+16u^{16})(1-301\,960u^{8}+\ldots).\]
We could also write the right-hand side of the preceding congruence in this other form
\[2^{\frac{n^{2}-1}{4}}\left(\frac{8}{i\pi}\frac{d\varphi}{d\omega}\right)^{\frac{n-1}{2}}\left[\varphi(\omega)-\left(\frac{2}{n}\right)\varphi(n^{2}\omega)\right]\]
but it is the first form that we ought to use to verify, \NFolio{HM58b}{71}as we said we would, the discriminant of the modular equation of the twelfth degree. For this purpose I observe that the polynomial
\[1-301\,960u^{8}+3\,550\,492u^{16}+\ldots\]
reduces modulo 11 to the simple expression
\[1+u^{8}-u^{24}-u^{32}-u^{40}+u^{56}+u^{64}\]
and that consequently we will find
\[\mathcal{D}\equiv u^{6}(1+3u^{8}-3u^{24}-3u^{32}+u^{40}+\ldots)\ \ModB{\mon{11}}.\]

Now if we substitute for the various powers of \(u\) their expansions in terms of \(q\), we get
\[\mathcal{D}\equiv (\sqrt{2}\sqrt[8]{q})^{6}(1-2q+4q^{2}+3q^{3}+4q^{4}-4q^{5}+\ldots).\]
But this is precisely the result the congruence gives when we carry out the indicated expansions, and so we have the verification we wanted.

\Head{\SecKey{9-i605}XIV.}
This is as far as I have gone in my study of modular equations. All that remains for me to do is to take up in particular those of the sixth, eighth, and twelfth degrees and give the method I followed in deriving from them reduced equations of degree one less. Galois, as I said at the beginning of these researches, was the first to discover this reduction, a fact so remarkable both for the theory of elliptic functions and for algebra. Here, as he conceived it, is the theorem that serves as our fundamental principle.

Let us first observe that the roots of the modular equation are given by
\[v=u^{n}[\sin\operatorname{coam}2\rho\sin\operatorname{coam}4\rho\ldots\sin\operatorname{coam}(n-1)\rho]\]
if we put
\[\rho=\frac{mK+m'iK'}{n}\]
\NFolio{HM58b}{72}where \(m\) and \(m'\) are two integers that we may multiply by the same factor without changing the value of \(v\). It follows that the ratio \(\frac{m'}{m}\) alone defines each root, and since both its terms are taken modulo \(n\), it takes the value \(\infty\) for \(m\equiv 0\) and otherwise runs through the series of \(n\) integers 0, 1, 2, \(\ldots\), \(n-1\). We are thus led quite naturally to use the notation \(v_k\) for the roots of the modular equation, where \(k\) denotes \(\frac{m'}{m}\) and is to run through the \(n+1\) values \(\infty\), 0, 1, 2, \(\ldots\), \(n-1\). With this understood, here is Galois's proposition:

\emph{Any nonsymmetric rational function of the roots \(v_k\) that remains unchanged when we replace the various indices \(k\) by \(\frac{ak+b}{ck+d}\), where \(a\), \(b\), \(c\), \(d\) are integers taken modulo \(n\) and the determinant \(ad-cb\) is not \(\equiv 0\)}\Fn{Mr. Serret has studied substitutions of this form in several papers published in the \emph{Comptes rendus}, vol. XLVIII, sessions of January 10, 17, and 24, 1859.}, \emph{will be expressible as a rational function of \(u\)}\Fn{Father Joubert gave a proof of this important theorem in a paper I have already cited (\emph{Comptes rendus}, vol. XLVI, p. 718).}.

I would add that this theorem still holds if we restrict the substitution \(\frac{ak+b}{ck+d}\) by requiring \(ad-bc\) to be a quadratic residue of \(n\), provided we adjoin the radical
\[\sqrt{(-1)^{\frac{n-1}{2}}n}.\]

Take, for instance, the product \(\Pi(v_k-v_{k'})\) of the differences of the roots. When we replace \(k\) by \(\frac{ak+b}{ck+d}\), this product changes sign or reproduces itself exactly according as \(ad-bc\) is a quadratic nonresidue or a quadratic residue of \(n\). As we saw in Section \Go{en-9-i601}{XIII}, it can be expressed as a rational function of \(u\) with integral coefficients, multiplied, however, by the factor
\[\sqrt{(-1)^{\frac{n-1}{2}}n}.\]
Indeed, let \(F\) and \(F'\) be the two values that a \NFolio{HM58b}{73}rational function of the roots can take if it is invariant under the substitutions for which \(ad-bc\) is a residue. The two expressions \(F+F'\), \(\frac{F-F'}{\Pi(v_k-v_{k'})}\) will remain invariant under all the substitutions and, by Galois's proposition, will be expressible rationally in \(u\). It follows that \(F\) and \(F'\) themselves can be expressed in the form stated.

Once we have established this essential point, the question of lowering the degree of the modular equations by one turns on a closer study of the substitutions \(\frac{ak+b}{ck+d}\). Only a few traces of such a study survive in what has come down to us of Galois's work. By following the path they point out, Mr. Betti rediscovered the important proposition on the equations of the sixth, eighth, and twelfth degrees. The following extract from a letter with which this learned geometer has honored me will show how, by this route, one arrives at the results I for my part reached by quite a different method:

\Right{``Pisa, March 24, 1859.}
``In a memoir, \emph{Sopra l'abassamento dell' equazioni modulari}, published in 1853 in the \emph{Annali di Tortolini}, I studied the substitutions
\[\EqKey{en-eq-613-1}\frac{ak+b}{ck+d}\tag{1}\]
to prove that it was possible to lower the degree of the modular equations, and I found the results you communicate to me in your letter.

``For the prime modulus \(n=4p+3\), here are the expressions I found at the time for the decomposition into \(n\) groups of the group consisting of all substitutions of the form \Go{en-eq-613-1}{(1)} for which \(ad-bc\) is a residue of \(n\).

``Suppose \(g\) is a primitive root of \(n\) with the property that \(g-1\) is a residue of \(n\) and the odd powers of \(g\) with exponents \(<n-2\) satisfy the congruence
\[[g^{2}x^{2}-g(g+1)x+1][g^{2}x^{2}-(g+1)x+1]\equiv 0\Mod{n}\]
\NFolio{HM58b}{74}(which happens only for \(n=7\), 11). Then, if we put
\[\theta(k)\equiv g^{2\delta}\frac{k-g^{2\alpha+1}}{k-g^{2\alpha}},\quad g^{2\delta+1}\frac{k-g^{2\alpha}}{k-g^{2\alpha+1}},\quad g^{2\delta}k,\quad \frac{g^{2\delta+1}}{k}\]
we will have a group \([k, \theta(k)]\) of \(\frac{(n+1)(n-1)}{2}\) substitutions of the form \Go{en-eq-613-1}{(1)} such that, by applying the substitutions \((k, k+i)\) to this group, we get \(n\) groups which together form the given group.

``Now if \(n=7\), we have two primitive roots \(g=3\), \(g=5\). Here \(5-1\) is a residue of 7 and the two odd powers of 5 with exponents less than 5, namely 5, \(5^{3}\), satisfy the congruence
\[(4x^{2}+5x+1)(4x^{2}+x+1)\equiv 0\ \ModB{\mon{7}}.\]

``Thus, when \(n=7\), we have two systems of values for \(\theta(k)\), namely
\[\theta(k)\equiv a\frac{k-3b}{k-b},\quad -a\frac{k-b}{k-3b},\quad ak,\quad \frac{-a}{k}\]
if we take \(g=3\), and
\[\vartheta(k)\equiv a\frac{k+2b}{k+b},\quad -a\frac{k+b}{k+2b},\quad ak,\quad \frac{-a}{k}\]
if we take \(g=5\), where \(a\) and \(b\) denote residues of 7.

``If \(n=11\), we have four primitive roots, 2, 6, 7, 8. Here \(2-1\) is a residue of 11 and the odd powers of 2 with exponents less than 9 satisfy the congruence
\[(4x^{2}-6x+1)(4x^{2}-3x+1)\equiv 0\ \ModB{\mon{11}}.\]
Likewise, \(6-1\) is a residue of 11 and the odd powers of 6 with exponents less than 9 satisfy the congruence
\[(3x^{2}+2x+1)(3x^{2}+4x+1)\equiv 0\ \ModB{\mon{11}}.\]

``Now if we take \(g=2\) and let \(a\) and \(b\) be residues of 11, we will have
\[\theta(k)\equiv a\frac{k-2b}{k-b},\quad -a\frac{k-b}{k-2b},\quad ak,\quad \frac{-a}{k}\]
and if we take \(g=6\),
\[\vartheta(k)\equiv a\frac{k-6b}{k-b},\quad -a\frac{k-b}{k-6b},\quad ak,\quad \frac{-a}{k}.\]

\NFolio{HM58b}{75}``The primitive roots 7 and 8 do not have the property of making \(g-1\) a residue of 11, and when we put \(g=7\), 8 in the congruence, the odd powers of 7 and 8 with exponents less than 9 do not satisfy it.

``The substitutions \(\theta(k)\), \(\vartheta(k)\) have the property of acting on paired letters. That is, if we divide the letters into sets of two each, as follows,
\[v_0v_\infty,\quad v_{g^{2}}v_{g^{3}},\quad v_{g^{4}}v_{g^{5}},\quad \ldots,\quad v_{g^{2\alpha}}v_{g^{2\alpha+1}},\quad \ldots\]
every substitution \(\theta(k)\), \(\vartheta(k)\) either interchanges the letters of a set or takes one set into another.

``In the case \(n=5\) I had found results like the preceding ones and formed a group of twelve permutations by considering the three substitutions
\[\theta(k)\equiv 4k,\quad \frac{1}{k},\quad 3\frac{k+1}{k-1}\]
and those we get by composing them with one another\(\ldots\).''

\Head{XV.}
I will now treat the same questions from a very different point of view. Thus, leaving aside all questions of the decomposition of groups, I define \emph{a priori}, for \(n=5\), 7, 11, the roots \(z\) of the reduced equations of the fifth, seventh, and eleventh degrees as follows:
\[\begin{aligned}n&=5,&\quad z_i&=(v_\infty-v_i)(v_{1+i}-v_{4+i})(v_{2+i}-v_{3+i}), \\ n&=7,&\quad z_i&=(v_\infty-v_i)(v_{1+i}-v_{5+i})(v_{2+i}-v_{3+i})(v_{4+i}-v_{6+i}), \\ n&=11,&\quad z_i&=(v_\infty-v_i)(v_{1+i}-v_{2+i})(v_{4+i}-v_{8+i})(v_{3+i}-v_{6+i}) \\ &&&\qquad (v_{9+i}-v_{7+i})(v_{5+i}-v_{10+i}),\end{aligned}\]
where in each case the indices \(i\) are to be taken modulo \(n\). In this way we get three systems of \(n\) rational functions of the roots \(v\), and I verify that the quantities in each system merely change places with one another when we make the corresponding \NFolio{HM58b}{76}substitution from the following list:
\[\begin{aligned}n&=5\quad \binom{v_k}{v_{4k}}, \\ n&=7\quad \binom{v_k}{v_{2k}}, \\ n&=11\quad \binom{v_k}{v_{4k}}.\end{aligned}\]
It follows by successive compositions that these systems remain invariant under the substitutions \(\binom{v_k}{v_{ak}}\), where \(a\) is any quadratic residue of \(n\). Now it is clear that they do not change under the substitution \(\binom{v_k}{v_{k+1}}\) either. If we further verify that the same holds for the substitution \(\binom{v_k}{v_{-\frac{1}{k}}}\), we will come to the conclusion that they remain invariant under all substitutions in which we replace \(k\) by \(\frac{ak+b}{ck+d}\), where \(ad-bc\) is a residue of \(n\). For we get this expression in all its generality by composing those we have just considered. The theorem of Section \Go{en-9-i605}{XIV} is therefore enough to assure us that the coefficients of the reduced equations in \(z\) will be rational functions of \(u\) in which the only irrationals to appear will be the radicals \(\sqrt{5}\), \(\sqrt{-7}\), \(\sqrt{-11}\), according to the case.

If we now look for the special substitutions \(\binom{v_k}{v_{\theta(k)}}\) that leave a single root invariant when we consider it by itself, \(z_0\) for instance, we will readily find the following results, where \(a\) and \(b\) denote quadratic residues of \(n\):
\[\begin{array}{lllll}n=5 & \theta(k)\equiv ak, & \frac{-a}{k}, & a\frac{k+b}{k-b}, & -a\frac{k-b}{k+b}, \\[7pt] n=7 & \theta(k)\equiv ak, & \frac{-a}{k}, & a\frac{k+2b}{k+b}, & -a\frac{k+b}{k+2b}, \\[7pt] n=11 & \theta(k)\equiv ak, & \frac{-a}{k}, & a\frac{k-2b}{k-b}, & -a\frac{k-b}{k-2b}.\end{array}\]
These are the expressions Mr. Betti reached by another route, and in general they form a system of \(\frac{n^{2}-1}{2}\) conjugate substitutions, so that all the quantities \(\frac{ak+b}{ck+d}\) for which \(ad-bc\) is a quadratic residue \NFolio{HM58b}{77}of \(n\) can be represented as follows:
\[\theta(k+i)\]
where \(i\) is an integer taken modulo \(n\).

Finally, if we denote by \(z_{\varphi(i)}\) what \(z_i\) becomes when we apply the substitutions we have considered to the roots \(v\), we will find, for \(n=5\),
\[\varphi(i)\equiv ai+b\equiv (ai+b)^{3}+c\]
for \(n=7\),
\[\varphi(i)\equiv ai+b\equiv -(ai+b)^{5}-2(ai+b)^{2}+c\]
for \(n=11\),
\[\varphi(i)\equiv ai+b\equiv (ai+b)^{9}+3(ai+b)^{4}+c\]
where \(b\) and \(c\) are any integers taken modulo \(n\) and \(a\) is a quadratic residue. This gives in general \(\frac{n(n^{2}-1)}{2}\) distinct substitutions.

The equations of the seventh and eleventh degrees have the property that the nonsymmetric functions of their roots invariant under the substitutions just defined have rational values. They thus constitute a special order of irrationality that sets them sharply apart from the most general equations of these degrees. They are, in Mr. Kronecker's words, equations with an \emph{affection}, and it will no doubt be possible to reduce them by analysis to those we first came to know through the theory of elliptic functions. But leaving aside the beautiful and difficult questions to which this subject leads, and which Mr. Kronecker was the first to take up, I will confine myself to showing that \(\left\{\begin{matrix}z_i \\ z_{\varphi i}\end{matrix}\right\}\) does indeed represent a system of conjugate substitutions when we let the function \(\varphi i\) run through all its values. In fact, let us put for a moment
\[\chi(i)\equiv -i^{5}-2i^{2}\]
so that for \(n=7\) we have
\[\varphi(i)\equiv ai+b\equiv \chi(ai+b)+c\]
\NFolio{HM58b}{78}we readily verify that
\[\left.\begin{aligned}a\chi(i)&\equiv \chi(a^{2}i) \\ \chi[\chi(i)]&\equiv i \\ \chi[a\chi(i)+b]&\equiv 2ab^{4}\chi\left(i+\frac{2}{a^{2}b}\right)+\text{const.}\end{aligned}\right\}\mon{7}\]
where we suppose \(a\) to be a residue of 7. And if for \(n=11\) we put, likewise,
\[\chi(i)\equiv i^{9}+3i^{4}\]
we will have
\[\left.\begin{aligned}a\chi(i)&\equiv \chi(a^{4}i) \\ \chi[\chi(i)]&\equiv i \\ \chi[a\chi(i)+b]&\equiv 9ab^{8}\chi\left(i+\frac{2}{a^{4}b}\right)+\text{const.}\end{aligned}\right\}\mon{11}\]
where \(a\) is a residue of 11.

Thus the functions \(\chi(ai+b)\), like the simpler expressions \(ai+b\), reappear when we compose them. It follows that for the primes \(n=7\), 11 there are functions of \(n\) letters with \(\frac{1\cdot 2\cdot 3\ldots n}{\frac{1}{2}n(n^{2}-1)}\) values, that is, 30 and 60480. Mr. Kronecker came upon both. He was the first to publish the case of functions of seven letters (\emph{Comptes rendus des séances de l'Académie de Berlin}, April 22, 1858), and on the analytic representation of substitutions used here\Fn{For substitutions of five letters, Mr. Betti gave the expressions
\[z_i,\quad z_{ai+b},\quad z_{(ai+b)^{3}+c}\]
before I did, in vol. II of the \emph{Annales de Tortolini}, p. 17. For the case of seven letters, see the \emph{Annali di Matematica}, 1859, No. \textbf{1}.} he made a very apt observation. He showed how two expressions, though algebraically different, may yet represent one and the same substitution, thus reducing to a single type two systems I had at first regarded as distinct. (\emph{See} the \emph{Annali di Matematica}, 1859, Nos. \textbf{1} and \textbf{2}, and \emph{C. R.}, vol. XLVI, p. 879).

\NFolio{HM58b}{79}\Head{XVI.}
To calculate the reduced equations in \(z\) for the three values of \(n\) we have to consider, we rely on two observations. In these equations we may replace \(u\) by \(\varepsilon u\) and \(z\) by \(\varepsilon^{\frac{n(n+1)}{2}}z\), where \(\varepsilon\) is an eighth root of unity, or again \(u\) by \(\frac{1}{u}\) and \(z\) by
\[\frac{z}{u^{n+1}}(-1)^{\frac{n^{2}-1}{8}+\frac{n+1}{2}}.\]
The first observation, together with the fact that the expansion of the roots in terms of \(q\) begins with
\[\left(\sqrt{2}\sqrt[8]{q^{\frac{1}{n}}}\right)^{\frac{n+1}{2}}\]
proves that the coefficients are polynomials in \(u^{8}\) with a certain power of \(u\) as a factor. Thus these equations are made up of terms of the form
\[z^{n-\nu}u^{\alpha_\nu}(a+bu^{8}+cu^{16}+\ldots+hu^{8\rho_\nu})\]
and to find the exponent \(\alpha_\nu\) we take the positive value of \(\nu\frac{n(n+1)}{2}\ \ModB{\mon{8}}\) that lies next above the quantity \(\nu\frac{n+1}{2n}\). The second observation shows that the polynomials
\[a+bu^{8}+cu^{16}+\ldots\]
are reciprocal, though here we must distinguish the case \(n=11\) from the other two on account of the factor \((-1)^{\frac{n^{2}-1}{8}+\frac{n+1}{2}}\), which then equals \(-1\). Indeed it follows that in the polynomials multiplying the even powers of \(z\), coefficients equidistant from the two ends are equal in magnitude and opposite in sign, while in those multiplying the odd powers the corresponding coefficients are equal and of the same sign, as for \(n=5\), 7. In all cases, moreover, this gives us the value of \(\rho_\nu\) in the form
\[\rho_\nu=\frac{(n+1)\nu-2\alpha_\nu}{8}\]
\NFolio{HM58b}{80}and if we observe finally, as is very easy to prove, that the quantity \(1-u^{8}\) occurs as a factor in the polynomial
\[a+bu^{8}+cu^{16}+\ldots+hu^{8\rho_\nu}\]
with an exponent\Fn{When \(n=11\), this exponent is odd in the coefficients of the even powers of \(z\). Apart from this case it is always even.} whose lower bound is
\[\frac{\nu}{2n}\left[n+\left(\frac{2}{n}\right)\right]\]
we will have everything we need to write down the reduced equations \emph{a priori} and without calculation in the following forms, where \(D\) still denotes the discriminant:

\(1^{\circ}\) \(n=5\).
\[z^{5}+z\alpha u^{4}(1-u^{8})^{2}-\sqrt{D}=0.\]

There is no term in \(z^{4}\) because we find a negative value for \(\rho_1\). The terms in \(z^{3}\) and \(z^{2}\) disappear because their coefficients must have the factors \(1-u^{8}\) and \((1-u^{8})^{2}\), respectively, which is incompatible with the values \(\rho_2=0\), \(\rho_3=1\).

\(2^{\circ}\) \(n=7\).
\[z^{7}+z^{4}\alpha u^{4}(1-u^{8})^{2}+z^{2}\alpha'u^{4}(1-u^{8})^{4}+z\alpha''u^{8}(1-u^{8})^{4}-\sqrt{D}=0.\]

We must notice the important fact that the coefficient \(\alpha'\) vanishes. The reason is that in the expansion of the roots in powers of \(\sqrt[7]{q}=\mathfrak{q}\), namely
\[z=4\sqrt{-7}\sqrt{\mathfrak{q}}\left(1+\frac{\sqrt{-7}-1}{2}\mathfrak{q}^{2}+\mathfrak{q}^{4}+\ldots\right)\]
the quantity in parentheses has no term in the first power of \(\mathfrak{q}\). This no doubt accounts for our having here the simplest analytic type of equation of the seventh degree solvable by elliptic functions.

\(3^{\circ}\) \(n=11\).

If, as before, we use \(\alpha\), \(\beta\), \(\ldots\) to denote numerical \NFolio{HM58b}{81}constants, we have the equation
\[\begin{aligned}&z^{11}+z^{10}\alpha u^{2}(1-u^{8})+z^{9}\alpha'u^{4}(1-u^{8})^{2}+z^{8}\alpha''u^{6}(1-u^{8})^{3} \\ &\quad +z^{7}u^{8}(1-u^{8})^{2}(\beta+\beta'u^{8}+\beta u^{16})+z^{6}u^{10}(1-u^{8})^{3}(\gamma+\gamma'u^{8}+\gamma u^{16}) \\ &\quad +z^{5}u^{4}(1-u^{8})^{4}(\delta+\delta'u^{8}+\delta''u^{16}+\delta'u^{24}+\delta u^{32}) \\ &\quad +z^{4}u^{6}(1-u^{8})^{5}(\varepsilon+\varepsilon'u^{8}+\varepsilon''u^{16}+\varepsilon'u^{24}+\varepsilon u^{32}) \\ &\quad +z^{3}u^{8}(1-u^{8})^{4}(\eta+\eta'u^{8}+\eta''u^{16}+\eta'''u^{24}+\eta''u^{32}+\eta'u^{40}+\eta u^{48}) \\ &\quad +z^{2}u^{10}(1-u^{8})^{5}(\zeta+\zeta'u^{8}+\zeta''u^{16}+\zeta'''u^{24}+\zeta''u^{32}+\zeta'u^{40}+\zeta u^{48}) \\ &\quad +zu^{12}(1-u^{8})^{6}(\theta+\theta'u^{8}+\theta''u^{16}+\theta'''u^{24}+\theta''u^{32}+\theta'u^{40}+\theta u^{48}) \\ &\qquad -\sqrt{D}=0.\end{aligned}\]
We can find these constants by expanding the coefficients in powers of \(q\) and substituting for \(z\) the corresponding expansion in powers of \(\sqrt[11]{q}\). The calculation this leads to is rather long, but by no means impracticable. I have not thought it necessary to dwell on it, however, for the chief interest the result may have lies in the study of equations of the eleventh degree solvable by elliptic functions. As I bring my researches to a close here, I call attention once more to these beautiful questions, which will furnish one of the most important applications of the theory founded by Abel and Jacobi. But it was above all the immortal author of the \emph{Fundamenta} himself who recognized these remarkable relations of the new transcendental functions to algebra and the properties of numbers. Among so many fine results due to his genius, which have opened up such fruitful avenues to the science of our day, I cannot help recalling the statements in the Notices of the first volumes of the \emph{Journal de Crelle} on the properties of the equations between the multiplier \(M\) and the modulus \(k\). For it was there that Mr. Kronecker found the principle of the remarkable method for solving the equation of the fifth degree which he communicated to me in a letter published in vol. XLVI, p. 1150, of the \emph{Comptes rendus}, and one may see in a very important paper by Mr. Brioschi on this subject\Fn{\emph{Sul metodo di Kronecker per la risoluzione delle equazioni di quinto grado}, in the \emph{Actes de l'Institut Lombard}, vol. I.} how this method follows from the singular relations Jacobi gave between the roots of these equations in the case of equations of the sixth \NFolio{HM58b}{82}degree. The work of these two learned geometers has thus opened up an easier way to solve the general equation of the fifth degree than the one I followed when I took as my starting point Jerrard's reduction to the form
\[x^{5}-x-a=0\]
and it is along this new path that I hope to return to the subject later and help give it the thorough study it calls for.

\selectlanguage{english}\frenchspacing
\UnitStart{10}{No. 10}{10. Modular equation of the eighth degree (1859)}
\Source{\emph{Ann.\ Mat.\ Pura Appl.} 2 (1859), p.~59; \emph{\OE uvres}~II, pp.~83--86}
\PaperTitle{\NFolio{HM58b}{83}On the Lowering of the Modular Equation of the Eighth Degree.}
\Center{Extract from a letter to Mr. Brioschi (\emph{Annali di Matematica pura ed applicata}, vol. II, 1859, p. 59).}
``\(\ldots\). I have undertaken the calculation that reduces the modular equation from the eighth degree to the seventh, and here is the final result I have just reached. Introduce the variable \(\omega\)\Fn{See \emph{C. R.}, vol. XLVI, p. 510.} and put \(u=\varphi(\omega)\). The eight roots will be
\[\varphi(7\omega)\quad \text{ and }\quad \varphi\left(\frac{\omega+16m}{7}\right)\]
where the integer \(m\) is taken modulo 7. Now I take first
\[\begin{aligned}z&=\left[\varphi(7\omega)-\varphi\left(\frac{\omega}{7}\right)\right]\left[\varphi\left(\frac{\omega+16}{7}\right)-\varphi\left(\frac{\omega+16\cdot 3}{7}\right)\right] \\ &\quad \times\left[\varphi\left(\frac{\omega+16\cdot 2}{7}\right)-\varphi\left(\frac{\omega+16\cdot 6}{7}\right)\right]\left[\varphi\left(\frac{\omega+16\cdot 4}{7}\right)-\varphi\left(\frac{\omega+16\cdot 5}{7}\right)\right]\end{aligned}\]
and then
\[\begin{aligned}z'&=\left[\varphi(7\omega)-\varphi\left(\frac{\omega}{7}\right)\right]\left[\varphi\left(\frac{\omega+16}{7}\right)-\varphi\left(\frac{\omega+16\cdot 5}{7}\right)\right] \\ &\quad \times\left[\varphi\left(\frac{\omega+16\cdot 2}{7}\right)-\varphi\left(\frac{\omega+16\cdot 3}{7}\right)\right]\left[\varphi\left(\frac{\omega+16\cdot 4}{7}\right)-\varphi\left(\frac{\omega+16\cdot 6}{7}\right)\right],\end{aligned}\]
\NFolio{HM58b}{84}and I find that \(z\) depends on the following equation of the seventh degree, namely
\[\begin{aligned}&z^{7}-4^{2}\cdot 7^{2}\sqrt{-7}\alpha kk'^{4}\cdot z^{4}-4^{4}\cdot 7^{4}(\alpha-3)k^{2}k'^{8}z \\ &\qquad +4^{6}7^{3}\sqrt{-7}kk'^{8}(1-k^{2}+k^{4})=0,\end{aligned}\]
where \(\alpha\) is
\[\frac{1-\sqrt{-7}}{2}.\]
And \(z'\) depends on an entirely similar equation, which we get from this one by changing the sign of the radical \(\sqrt{-7}\). The essential analytic fact here, it seems to me, is not so much the absence of a certain number of terms from this equation. What strikes me most is that we come upon two types of equations of the seventh degree solvable by elliptic functions, and I will try to show you how far we ought to regard them as distinct. To do so I will define precisely which \emph{nonsymmetric} functions of the roots \(z\) or of the roots \(z'\) can be expressed rationally in terms of the coefficients, and you will see that these functions, analogous as they undoubtedly are, do not admit the same permutations of the roots. To this end, following the usual practice, I use the notation \(z_x\), with the index \(x\) an integer taken modulo 7, for the several roots \(z\). For brevity I also put
\[\theta(x)\equiv 2x^{2}-x^{5}\ \ModB{\mon{7}}.\]

``With this understood, the nonsymmetric functions of the roots that can be expressed rationally in terms of the coefficients are those that remain invariant under the substitutions
\[\EqKey{en-eq-639-A}Z_x,\quad Z_{ax+b},\quad Z_{a\theta(x+b)+c}\tag{A}\]
where \(a\) is a quadratic residue of 7 and \(b\) and \(c\) are any two integers. The formulas \Go{en-eq-639-A}{(A)} thus represent
\[3\cdot 7+3\cdot 7^{2}=168\]
different substitutions, forming what Mr. Cauchy calls a system of conjugate substitutions. Now, when we pass to the expression in \(z'\), we must replace the function \(\theta(x)\) by this one
\[\theta'(x)\equiv -2x^{2}-x^{5}\ \ModB{\mon{7}}\]
\NFolio{HM58b}{85}which leads to a system of 168 conjugate substitutions, namely
\[Z'_x,\quad Z'_{ax+b},\quad Z'_{a\theta'(x+b)+c}\tag{$A'$}\]
and it follows that there are two types of functions of seven letters with thirty distinct values, though Mr. Kronecker had spoken of only one\Fn{\emph{Monatsberichte der Akademie zu Berlin}; April 1858. Mr. Kronecker's function remains invariant under the substitutions of the system (\(A^{\prime}\)).}.

``Besides, nothing is easier than to prove that \Go{en-eq-639-A}{(A)} and (A') are systems of conjugate substitutions. This follows from the congruences below, where we still suppose \(a\) to be a quadratic residue of 7:
\[\begin{aligned}\theta(ax)&\equiv a^{2}\theta(x),&\quad \theta[m+\theta(x)]&\equiv 2m^{4}\theta\left(\frac{2}{m}+x\right)+\text{const.}, \\ \theta'(ax)&\equiv a^{2}\theta'(x),&\quad \theta'[m+\theta'(x)]&\equiv 2m^{4}\theta'\left(\frac{2}{m}+x\right)+\text{const.}\end{aligned}\]

``In these congruences, as you see, the functions \(\theta(x)\) and \(\theta'(x)\) enter in exactly the same way. The theory of the modular equation of the twelfth degree leads to analogous results, which I hope to communicate to you on another occasion.

``In the course of this research I have once again had to use this analytic representation of substitutions, which I have found very useful, though I do not know whether it will prove useful outside these questions.

``Be that as it may, here are a few remarks on the subject. In the case of five letters we can represent the 120 substitutions as follows,
\[Z_x,\quad Z_{ax+b},\quad Z_{(ax+b)^{3}+c}\]
excluding the value \(a\equiv 0\) and taking the indices modulo 5.

``For seven letters we will have, in much the same way, the 5040 substitutions
\[Z_x,\quad Z_{ax+b},\quad Z_{a\theta(x+b)+c}\]
\NFolio{HM58b}{86}if we give the function \(\theta\) the following forms:
\[\begin{array}{ll}\theta(x)\equiv -x^{5}\pm 2x^{2}, & \\ \theta(x)\equiv 3x\pm x^{4}, & \\ \theta(x)\equiv x^{5}+ax^{3}+3a^{2}x & (a\text{ arbitrary}), \\ \theta(x)\equiv x^{5}+ax^{3}\pm x^{2}+3a^{2}x & (a\text{ a nonresidue of }7).\end{array}\]

``As for a prime number of letters, I do have a few general types of formulas for substitutions, but other questions keep me from pursuing this research\(\ldots\).

\Right{``Paris, December 17, 1858.''}
\selectlanguage{english}\frenchspacing
\UnitStart{11}{No. 11}{11. Expansion in series (1864)}
\Source{\emph{C.~R.\ Acad.\ Sci.\ Paris} 58 (1864), pp.~93 and 266; \emph{\OE uvres}~II, pp.~293--308}
\PaperTitle{\NFolio{HM64}{293}On a New Series Expansion of Functions.}
\Center{\emph{Comptes rendus de l'Académie des Sciences}, vol. LVIII, 1864 (I), pp. 93 and 266.}
As we know, the single-valued functions of several variables with simultaneous periods by means of which Messrs. Weierstrass and Riemann solved the problem of inverting the integrals of arbitrary algebraic differentials are represented by the quotient of two series of the form
\[\sum e^{-\varphi(x+m, y+n, z+p, \ldots)}\]
where \(\varphi\) denotes a quadratic form whose real part is positive definite, and the sign \(\sum\) extends over all values of the integers \(m\), \(n\), \(p\), \(\ldots\) from \(-\infty\) to \(+\infty\). The fundamental element of these new transcendental functions, given by the expression
\[e^{-\varphi(x, y, z, \ldots)}\]
enters into all their analytic relations and so acquires an importance that cannot fail to strike us. The theory of elliptic functions has already advanced far enough to give us some idea of what we may expect of these transcendental functions of several variables. In the case of \(e^{-x^{2}}\) in particular it shows how essential this element is in expressing their properties and how, so to speak, we can never lose sight of it in the researches to which they lead. This is what led me to \NFolio{HM64}{294}observe that the exponentials \(e^{-x^{2}}\) and \(e^{-\varphi(x, y, z, \ldots)}\) give rise, like the radical
\[(1-2\alpha x+\alpha^{2})^{-\frac{1}{2}}\]
and the expression
\[\left[1-2\alpha(xy+\cos\theta\sqrt{1-x^{2}}\sqrt{1-y^{2}})+\alpha^{2}\right]^{-\frac{1}{2}}\]
which plays the leading part in several of the most important questions of \emph{Mécanique céleste}, to a system of polynomials that can serve to expand functions of any number of variables. But while the functions of Legendre and Laplace lead to expansions in which the variables lie within the limits \(-1\) and \(+1\), here we will have to take in the whole range of real values from \(-\infty\) to \(+\infty\). For all that, we will see the most complete analogy between the properties of expressions of such different origins. To bring it out in full relief, I will begin with the case of functions of a single variable and the polynomials like \(X_n\) that we derive from the exponential \(e^{-x^{2}}\).

\Head{I.}
Let us denote by \(e^{-x^{2}}U_n\) the derivative of order \(n\) of \(e^{-x^{2}}\), so that we have successively
\[\begin{aligned}U_0&=1, \\ U_1&=-2x, \\ U_2&=4x^{2}-2, \\ U_3&=-8x^{3}+12x, \\ U_4&=16x^{4}-48x^{2}+12, \\ \hdotsfor{2},\end{aligned}\]
and in general
\[\begin{aligned}(-1)^{n}U_n&=(2x)^{n}-\frac{n(n-1)}{1}(2x)^{n-2}+\frac{n(n-1)(n-2)(n-3)}{1\cdot 2}(2x)^{n-4} \\ &\quad -\frac{n(n-1)(n-2)(n-3)(n-4)(n-5)}{1\cdot 2\cdot 3}(2x)^{n-6}+\ldots,\end{aligned}\]
\NFolio{HM64}{295}or, in another form,
\[\begin{aligned}\frac{(-1)^{\frac{1}{2}n}U_n}{n(n-1)\ldots\left(\frac{n}{2}+1\right)}&=1-nx^{2}+\frac{n(n-2)}{1\cdot 2\cdot 3\cdot 4}2^{2}x^{4}-\frac{n(n-2)(n-4)}{1\cdot 2\cdot 3\cdot 4\cdot 5\cdot 6}2^{3}x^{6} \\ &\quad +\frac{n(n-2)(n-4)(n-6)}{1\cdot 2\cdot 3\cdot 4\cdot 5\cdot 6\cdot 7\cdot 8}2^{4}x^{8}-\ldots,\end{aligned}\]
when \(n\) is even, and
\[\begin{aligned}\frac{(-1)^{\frac{n+1}{2}}U_n}{2n(n-1)\ldots\left(\frac{n+1}{2}\right)}&=x-\frac{n-1}{1\cdot 2\cdot 3}2x^{3}+\frac{(n-1)(n-3)}{1\cdot 2\cdot 3\cdot 4\cdot 5}2^{2}x^{5} \\ &\quad -\frac{(n-1)(n-3)(n-5)}{1\cdot 2\cdot 3\cdot 4\cdot 5\cdot 6\cdot 7}2^{3}x^{7}+\ldots,\end{aligned}\]
when \(n\) is odd.

With this understood, we can easily prove the following propositions:

\textbf{1.} Three consecutive polynomials \(U_{n+1}\), \(U_n\), \(U_{n-1}\) are connected by the relation
\[U_{n+1}+2xU_n+2nU_{n-1}=0\]
and hence we may regard them as the successive convergents of the continued fraction
\[-\frac{1}{2x-\frac{2}{2x-\frac{4}{2x-\frac{6}{2x-\ddots}}}}.\]
We have in addition
\[\frac{dU_n}{dx}=-2nU_{n-1}\]
and from this we deduce the equation of the second order
\[\frac{d^{2}U_n}{dx^{2}}-2x\frac{dU_n}{dx}+2nU_n=0.\]

\textbf{2.} The roots of the equation \(U_n=0\) are all real. Their absolute values lie between the bounds \(\frac{1}{\sqrt{n}}\) and \(\sqrt{\frac{n^{2}-n}{2}}\).

\NFolio{HM64}{296}\textbf{3.} The integral \(\int_{-\infty}^{+\infty}e^{-x^{2}}U_ndx\) vanishes for every value of \(n\) except \(n=0\), and the integral \(\int_{-\infty}^{+\infty}e^{-x^{2}}U_nU_{n'}dx\) vanishes when \(n\) differs from \(n'\). For \(n=n'\) we have
\[\int_{-\infty}^{+\infty}e^{-x^{2}}U_n^{2}dx=2\cdot 4\cdot 6\ldots 2n\cdot \sqrt{\pi}.\]

\textbf{4.} We can express any polynomial \(F(x)\) of degree \(n\) as follows
\[F(x)=A_0U_0+A_1U_1+\ldots+A_nU_n\]
where the quantities \(A_0\), \(A_1\), \(\ldots\) are constants. Indeed, we need only observe that for any power we have
\[\begin{aligned}(-2x)^{n}&=U_n+\frac{n(n-1)}{1}U_{n-2}+\frac{n(n-1)(n-2)(n-3)}{1\cdot 2}U_{n-4} \\ &\quad +\frac{n(n-1)(n-2)(n-3)(n-4)(n-5)}{1\cdot 2\cdot 3}U_{n-6}+\ldots,\end{aligned}\]
and in general the same holds for any function \(F(x)\) if we put
\[A_n=\frac{1}{2\cdot 4\cdot 6\ldots 2n\cdot \sqrt{\pi}}\int_{-\infty}^{+\infty}e^{-x^{2}}U_nF(x)dx.\]

One of the distinctive features of these expansions will be that they keep the same form after differentiation and integration. In fact we have
\[\begin{aligned}F(x)&=\sum A_nU_n, \\ F'(x)&=-2\sum(n+1)A_{n+1}U_n, \\ \int F(x)dx&=-\frac{1}{2}\sum\frac{A_{n-1}}{n}U_n.\end{aligned}\]

\textbf{5.} In particular we will find
\[\begin{aligned}\cos 2\omega x&=e^{-\omega^{2}}\left(U_0-\frac{\omega^{2}}{1\cdot 2}U_2+\frac{\omega^{4}}{1\cdot 2\cdot 3\cdot 4}U_4-\ldots\right), \\ \sin 2\omega x&=-e^{-\omega^{2}}\left(\frac{\omega}{1}U_1-\frac{\omega^{3}}{1\cdot 2\cdot 3}U_3+\frac{\omega^{5}}{1\cdot 2\cdot 3\cdot 4\cdot 5}U_5-\ldots\right).\end{aligned}\]

\NFolio{HM64}{297}All these results will hold as well for the more general functions we could derive from the successive derivatives of the expression \(e^{-ax^{2}}\), which I have found it indispensable to use in certain circumstances. Without dwelling on them for the moment, I come to the polynomials analogous to \(U_n\) that contain any number of variables\Fn{If we put \(x=2\cos\varphi\), the quantities \(V_n=2\cos n\varphi\), \(U_n=\frac{\sin\left(n+\frac{1}{2}\right)\varphi}{\sin\frac{1}{2}\varphi}\) will also be polynomials of degree \(n\) in \(x\), such that the integrals
\[\int_{-2}^{+2}V_nV_{n'}\frac{dx}{\sqrt{4-x^{2}}}\quad \text{ and }\quad \int_{-2}^{+2}U_nU_{n'}\sqrt{\frac{2-x}{2+x}}dx\]
will vanish or equal \(2\pi\) according as \(n\) differs from \(n'\) or is equal to it. These polynomials satisfy the differential equations
\[\begin{aligned}&(x^{2}-4)\frac{d^{2}V_n}{dx^{2}}+x\frac{dV_n}{dx}-n^{2}V_n=0, \\ &(x^{2}-4)\frac{d^{2}U_n}{dx^{2}}+2(x+1)\frac{dU_n}{dx}-n(n+1)U_n=0,\end{aligned}\]
the first of which Mr. Serret gives in his \emph{Algèbre supérieure}. We may also regard them as the denominators of the successive convergents of the following continued fractions:
\[\frac{2}{\sqrt{x^{2}-4}}=\frac{2}{x-\frac{2}{x-\frac{1}{x-\frac{1}{x-\ddots}}}}\]
and
\[\sqrt{\frac{x-2}{x+2}}=1-\frac{2}{x+1-\frac{1}{x-\frac{1}{x-\ddots}}}\]
\NPar Finally, I need hardly recall Mr. Lamé's polynomials \(P_l^{(n)}\), whose properties that illustrious geometer has set forth with such simplicity and elegance in his work on the inverse functions of transcendental functions and on isothermal surfaces.}.

\NFolio{HM64}{298}\Head{II.}
Let \(\varphi(x,\penalty300  y,\penalty300  z,\penalty300  \ldots)\) be a quadratic form in \(\mu\) variables \(x\), \(y\), \(z\), \(\ldots\) with positive definite real part. Let us denote the quadratic contravariant, or Gauss's adjoint form, by \(\psi(x,\penalty300  y,\penalty300  z,\penalty300  \ldots)\), and the invariant by \(\delta\). We will consider two systems of polynomials in \(x\), \(y\), \(z\), \(\ldots\), which we will define as follows.

First let us expand the exponential
\[e^{-\varphi(x+h, y+h_1, z+h_2, \ldots)}\]
in powers of the increments \(h\), \(h_1\), \(h_2\), \(\ldots\), and, writing \((n)\) for the product \(1\cdot 2\cdot 3\ldots n\) for brevity, put
\[e^{-\varphi(x+h, y+h_1, z+h_2, \ldots)}=e^{-\varphi(x, y, z, \ldots)}\sum\frac{h^{n}h_1^{n'}h_2^{n''}\ldots}{(n)(n')(n'')\ldots}U_{n, n', n'', \ldots}\]
the quantities \(U_{n, n', n'', \ldots}\), which are polynomials in \(x\), \(y\), \(z\), \(\ldots\) of degree \(n+n'+n''+\ldots\), will form the first system.

We will derive the second from it by a linear substitution on the increments \(h\), \(h_1\), \(h_2\), \(\ldots\). Introducing the polynomial \(\psi(k,\penalty300  k_1,\penalty300  k_2,\penalty300  \ldots)\), we will put
\[h=\frac{d\psi}{dk},\quad h_1=\frac{d\psi}{dk_1},\quad h_2=\frac{d\psi}{dk_2},\quad \ldots\]
and define the polynomials of this system by expanding the following expression in powers of \(k\), \(k_1\), \(k_2\), \(\ldots\):
\[e^{-\varphi\left(x+\frac{d\psi}{dk}, y+\frac{d\psi}{dk_1}, z+\frac{d\psi}{dk_2}, \ldots\right)}.\]
We will denote them by \(V_{n, n', n'', \ldots}\), putting, as we did just now,
\[e^{-\varphi\left(x+\frac{d\psi}{dk}, y+\frac{d\psi}{dk_1}, z+\frac{d\psi}{dk_2}, \ldots\right)}=e^{-\varphi(x, y, z, \ldots)}\sum\frac{k^{n}k_1^{n'}k_2^{n''}\ldots}{(n)(n')(n'')\ldots}V_{n, n', n'', \ldots}.\]

Now here is how we arrive at their characteristic property. \NFolio{HM64}{299}Let us put for a moment
\[\begin{aligned}\Phi(x, y, z, \ldots)&=\varphi(x+h, y+h_1, z+h_2, \ldots) \\ &\quad +\varphi\left(x+\frac{d\psi}{dk}, y+\frac{d\psi}{dk_1}, z+\frac{d\psi}{dk_2}, \ldots\right)-\varphi(x, y, z, \ldots),\end{aligned}\]
and the defining equations themselves give
\[\begin{aligned}e^{-\Phi(x, y, z, \ldots)}&=e^{-\varphi(x, y, z, \ldots)}\sum\frac{h^{n}h_1^{n'}h_2^{n''}\ldots}{(n)(n')(n'')\ldots}U_{n, n', n'', \ldots} \\ &\quad \times\sum\frac{k^{n}k_1^{n'}k_2^{n''}\ldots}{(n)(n')(n'')\ldots}V_{n, n', n'', \ldots}.\end{aligned}\]

Let us multiply both sides by \(dxdydz\ldots\) and integrate \(\mu\) times between the limits \(-\infty\) and \(+\infty\). A very simple transformation of the expression
\[\int_{-\infty}^{+\infty}\int_{-\infty}^{+\infty}\ldots e^{-\Phi(x, y, z, \ldots)}dxdydz\ldots\]
will lead us to the result.

In fact, if we put
\[\begin{aligned}x&=\xi-h-\frac{d\psi}{dk}, \\ y&=\eta-h_1-\frac{d\psi}{dk_1}, \\ z&=\zeta-h_2-\frac{d\psi}{dk_2}, \\ \hdotsfor{2},\end{aligned}\]
the limits for the variables \(\xi\), \(\eta\), \(\zeta\), \(\ldots\) will still be \(-\infty\) and \(+\infty\), and we readily verify that
\[\Phi(x, y, z, \ldots)=\varphi(\xi, \eta, \zeta, \ldots)-\left(\frac{d\varphi}{dh}\frac{d\psi}{dk}+\frac{d\varphi}{dh_1}\frac{d\psi}{dk_1}+\frac{d\varphi}{dh_2}\frac{d\psi}{dk_2}+\ldots\right).\]
This reduces the integral we seek to the following one:
\[\int_{-\infty}^{+\infty}\int_{-\infty}^{+\infty}\ldots e^{-\varphi(\xi, \eta, \zeta, \ldots)}d\xi d\eta d\zeta\ldots=\sqrt{\frac{\pi^{\mu}}{\delta}}.\]
But the very nature of the adjoint polynomial
\[\psi(k, k_1, k_2, \ldots)\]
gives us in addition the identity
\[\frac{d\varphi}{dh}\frac{d\psi}{dk}+\frac{d\varphi}{dh_1}\frac{d\psi}{dk_1}+\frac{d\varphi}{dh_2}\frac{d\psi}{dk_2}+\ldots=4\delta(hk+h_1k_1+h_2k_2+\ldots)\]
\NFolio{HM64}{300}so that we arrive at the fundamental relation
\[\begin{aligned}&\sqrt{\frac{\pi^{\mu}}{\delta}}e^{4\delta(hk+h_1k_1+h_2k_2+\ldots)}=\int_{-\infty}^{+\infty}\int_{-\infty}^{+\infty}\ldots dxdydz\ldots e^{-\varphi(x, y, z, \ldots)} \\ &\quad \times\sum\frac{h^{n}h_1^{n'}h_2^{n''}\ldots}{(n)(n')(n'')\ldots}U_{n, n', n'', \ldots}\times\sum\frac{k^{n}k_1^{n'}k_2^{n''}\ldots}{(n)(n')(n'')\ldots}V_{n, n', n'', \ldots}.\end{aligned}\]
It follows at once that the integral
\[\int_{-\infty}^{+\infty}\int_{-\infty}^{+\infty}\ldots e^{-\varphi(x, y, z, \ldots)}U_{n, n', n'', \ldots}V_{m, m', m'', \ldots}dxdydz\ldots\]
vanishes if none of the differences \(n-m\), \(n'-m'\), \(n''-m''\), \(\ldots\) vanishes, while if we suppose \(n=m\), \(n'=m'\), \(n''=m''\), \(\ldots\), we have
\[\begin{aligned}&\int_{-\infty}^{+\infty}\int_{-\infty}^{+\infty}\ldots e^{-\varphi(x, y, z, \ldots)}U_{n, n', n'', \ldots}V_{n, n', n'', \ldots}dxdydz\ldots \\ &\quad =\sqrt{\frac{\pi^{\mu}}{\delta}}(n)(n')(n'')\ldots(4\delta)^{n+n'+n''+\ldots}.\end{aligned}\]
As we see, this proposition may serve as a basis for studying the expansion of a function \(F(x,\penalty300  y,\penalty300  z,\penalty300  \ldots)\) in the two forms
\[F(x, y, z, \ldots)=\sum A_{n, n', n'', \ldots}U_{n, n', n'', \ldots}=\sum B_{n, n', n'', \ldots}V_{n, n', n'', \ldots}\]
where we determine the coefficients as follows:
\[\begin{aligned}A_{n, n', n'', \ldots}&=\frac{1}{(n)(n')(n'')\ldots(4\delta)^{n+n'+n''+\ldots}}\sqrt{\frac{\delta}{\pi^{\mu}}}\int_{-\infty}^{+\infty}\int_{-\infty}^{+\infty}\ldots e^{-\varphi(x, y, z, \ldots)} \\ &\quad \times V_{n, n', n'', \ldots}F(x, y, z, \ldots)dxdydz\ldots, \\ B_{n, n', n'', \ldots}&=\frac{1}{(n)(n')(n'')\ldots(4\delta)^{n+n'+n''+\ldots}}\sqrt{\frac{\delta}{\pi^{\mu}}}\int_{-\infty}^{+\infty}\int_{-\infty}^{+\infty}\ldots e^{-\varphi(x, y, z, \ldots)} \\ &\quad \times U_{n, n', n'', \ldots}F(x, y, z, \ldots)dxdydz\ldots.\end{aligned}\]
But naturally we must investigate the properties of the polynomials \(U\) and \(V\) before taking up this question. I will try to return to it on another occasion.

\NFolio{HM64}{301}\Head{III.}
I will make a few further remarks on the polynomials we derive from the exponentials \(e^{-ax^{2}}\), \(e^{-\varphi(x, y, z, \ldots)}\) and can use, as I did before (\emph{Comptes rendus}, vol. LVIII, meeting of January 11), to expand functions of one or more variables in series. I will point out first a slight change in their definition which, as we will see, simplifies their algebraic expressions. Thus I will replace the equations
\[e^{-\varphi(x+h, y+h_1, z+h_2, \ldots)}=e^{-\varphi(x, y, z, \ldots)}\sum\frac{h^{n}h_1^{n'}h_2^{n''}\ldots}{(n)(n')(n'')\ldots}U_{n, n', n'', \ldots}\]
and
\[e^{-\varphi\left(x+\frac{d\psi}{dk}, y+\frac{d\psi}{dk_1}, z+\frac{d\psi}{dk_2}, \ldots\right)}=e^{-\varphi(x, y, z, \ldots)}\sum\frac{k^{n}k_1^{n'}k_2^{n''}\ldots}{(n)(n')(n'')\ldots}V_{n, n', n'', \ldots}\]
that I first gave by the following ones:
\[\begin{aligned}&e^{-\frac{1}{2}\varphi(x-h, y-h_1, z-h_2, \ldots)}=e^{-\frac{1}{2}\varphi(x, y, z, \ldots)}\sum\frac{h^{n}h_1^{n'}h_2^{n''}\ldots}{(n)(n')(n'')\ldots}U_{n, n', n'', \ldots}, \\ &\quad e^{-\frac{1}{2}\varphi\left(x-\frac{1}{2\delta}\frac{d\psi}{dk}, y-\frac{1}{2\delta}\frac{d\psi}{dk_1}, z-\frac{1}{2\delta}\frac{d\psi}{dk_2}, \ldots\right)} \\ &\qquad =e^{-\frac{1}{2}\varphi(x, y, z, \ldots)}\sum\frac{k^{n}k_1^{n'}k_2^{n''}\ldots}{(n)(n')(n'')\ldots}V_{n, n', n'', \ldots}.\end{aligned}\]

In particular, for a single variable I will put
\[e^{-\frac{a}{2}(x-h)^{2}}=e^{-\frac{x^{2}a}{2}}\left(U_0+\frac{h}{1}U_1+\frac{h^{2}}{1\cdot 2}U_2+\ldots\right)\]
and we will then have
\[\begin{aligned}U_n&=a^{n}x^{n}-\frac{n(n-1)}{2}a^{n-1}x^{n-2}+\frac{n(n-1)(n-2)(n-3)}{2\cdot 4}a^{n-2}x^{n-4} \\ &\quad -\frac{n(n-1)(n-2)(n-3)(n-4)(n-5)}{2\cdot 4\cdot 6}a^{n-3}x^{n-6}+\ldots,\end{aligned}\]
which already shows the simplification I have in mind. Arranging the terms in \NFolio{HM64}{302}ascending powers, we will find for \(n\) even
\[\begin{aligned}&\frac{(-1)^{\frac{n}{2}}U_n}{1\cdot 3\cdot 5\ldots n-1\cdot a^{\frac{n}{2}}} \\ &\quad =1-\frac{nax^{2}}{1\cdot 2}+\frac{n(n-2)a^{2}x^{4}}{1\cdot 2\cdot 3\cdot 4}-\frac{n(n-2)(n-4)a^{3}x^{6}}{1\cdot 2\cdot 3\cdot 4\cdot 5\cdot 6}+\ldots,\end{aligned}\]
and for \(n\) odd
\[\begin{aligned}&\frac{(-1)^{\frac{n-1}{2}}U_n}{1\cdot 3\cdot 5\ldots n\cdot a^{\frac{n+1}{2}}} \\ &\quad =x-\frac{(n-1)ax^{3}}{1\cdot 2\cdot 3}+\frac{(n-1)(n-3)a^{2}x^{5}}{1\cdot 2\cdot 3\cdot 4\cdot 5}-\frac{(n-1)(n-3)(n-5)a^{3}x^{7}}{1\cdot 2\cdot 3\cdot 4\cdot 5\cdot 6\cdot 7}+\ldots.\end{aligned}\]

To these formulas I will add the relations
\[\begin{gathered}U_{n+1}-axU_n+anU_{n-1}=0, \\ \frac{d^{2}U_n}{dx^{2}}-ax\frac{dU_n}{dx}+anU_n=0, \\ \int_{-\infty}^{+\infty}e^{-\frac{ax^{2}}{2}}U_nU_{n'}dx=0\quad (n\neq n'), \\ \int_{-\infty}^{+\infty}e^{-\frac{ax^{2}}{2}}U_n^{2}dx=1\cdot 2\cdot 3\ldots n\cdot a^{n}\sqrt{\frac{2\pi}{a}}.\end{gathered}\]

Now I come to the polynomials in several variables.

\Head{IV.}
For simplicity let us take just two variables and put
\[\varphi(x, y)=ax^{2}+2bxy+cy^{2}\]
the equation defining our polynomials will be
\[e^{-\frac{1}{2}\varphi(x-h, y-h_1)}=e^{-\frac{1}{2}\varphi(x, y)}\sum\frac{h^{m}h_1^{n}}{(m)(n)}U_{m, n}\]
or again
\[e^{h(ax+by)+h_1(bx+cy)}=e^{\frac{1}{2}\varphi(h, h_1)}\sum\frac{h^{m}h_1^{n}}{(m)(n)}U_{m, n}.\]

\NFolio{HM64}{303}Thus, if for brevity we put
\[ax+by=\xi,\quad bx+cy=\eta\]
we will find the values
\[\begin{aligned} U_{0,0}&=1, & U_{3,0}&=\xi^{3}-3a\xi, \\ U_{1,0}&=\xi, & U_{2,1}&=\xi^{2}\eta-2b\xi-a\eta, \\ U_{0,1}&=\eta, & U_{1,2}&=\xi\eta^{2}-2b\eta-c\xi, \\ U_{2,0}&=\xi^{2}-a, & U_{0,3}&=\eta^{3}-3c\eta, \\ U_{1,1}&=\xi\eta-b, & U_{4,0}&=\xi^{4}-6a\xi^{2}+3a^{2}, \\ U_{0,2}&=\eta^{2}-c, & &\ldots \end{aligned}.\]
In general, put
\[F_{n}(x,a)=x^{n}-\frac{n(n-1)}{2}ax^{n-2}+\frac{n(n-1)(n-2)(n-3)}{2\cdot 4}a^{2}x^{n-4}-\ldots\]
that is, the very expression for \(U_{n}\) when we substitute \(\frac{x}{a}\) for \(x\). We will have
\[\begin{aligned} U_{m,n}={}&F_{m}(\xi,a)F_{n}(\eta,c)-mnbF_{m-1}(\xi,a)F_{n-1}(\eta,c) \\ &+\frac{mn(m-1)(n-1)}{1\cdot 2}b^{2}F_{m-2}(\xi,a)F_{n-2}(\eta,c) \\ &-\frac{mn(m-1)(n-1)(m-2)(n-2)}{1\cdot 2\cdot 3}b^{3}F_{m-3}(\xi,a)F_{n-3}(\eta,c) \\ &+\ldots \end{aligned}.\]
As for the polynomials \(V_{m,n}\), the defining equation gives
\[e^{kx+k_{1}y}=e^{\frac{\psi(k,k_{1})}{2\delta}}\sum\frac{k^{m}k_{1}^{n}}{(m)(n)}V_{m,n}\]
which shows that their expression will agree with the preceding one if we put \(x\) and \(y\) in place of \(\xi\) and \(\eta\), and replace \(a\), \(b\), \(c\) by the coefficients of the adjoint form divided by the determinant \(\delta=ac-b^{2}\), namely \(\frac{c}{\delta}\), \(\frac{-b}{\delta}\), \(\frac{a}{\delta}\). With this understood, we readily find the relations
\[\begin{aligned} U_{m+1,n}-\xi U_{m,n}+amU_{m-1,n}+bnU_{m,n-1}&=0, \\ U_{m,n+1}-\eta U_{m,n}+bmU_{m-1,n}+cnU_{m,n-1}&=0, \end{aligned}\]
and these others
\[\frac{dU_{m,n}}{d\xi}=mU_{m-1,n},\quad \frac{dU_{m,n}}{d\eta}=nU_{m,n-1}\]
\NFolio{HM64}{304}from which we derive the two linear partial differential equations of the second order
\[\begin{aligned} a\frac{d^{2}U_{m,n}}{d\xi^{2}}+b\frac{d^{2}U_{m,n}}{d\xi\,d\eta}-\xi\frac{dU_{m,n}}{d\xi}+mU_{m,n}&=0, \\ c\frac{d^{2}U_{m,n}}{d\eta^{2}}+b\frac{d^{2}U_{m,n}}{d\xi\,d\eta}-\eta\frac{dU_{m,n}}{d\eta}+nU_{m,n}&=0. \end{aligned}\]
I will also add to the fundamental relation
\[\int_{-\infty}^{+\infty}\int_{-\infty}^{+\infty}e^{-\frac{1}{2}\varphi(x,y)}U_{m,n}V_{p,q}dxdy=0\]
the following ones
\[\int_{-\infty}^{+\infty}e^{-\frac{1}{2}\varphi(x,y)}U_{m,n}V_{p,q}dx=0\]
on condition that \(m>p\), and
\[\int_{-\infty}^{+\infty}e^{-\frac{1}{2}\varphi(x,y)}U_{m,n}V_{p,q}dy=0\]
if we suppose \(n>q\). We readily deduce
\[\int_{-\infty}^{+\infty}e^{-\frac{1}{2}\varphi(x,y)}U_{m,n}\theta(x)dx=0,\quad \int_{-\infty}^{+\infty}e^{-\frac{1}{2}\varphi(x,y)}U_{m,n}\vartheta(y)dy=0\]
where \(\theta(x)\) and \(\vartheta(y)\) are polynomials in \(x\) and \(y\) of degrees \(m-1\) and \(n-1\), with arbitrary coefficients. Here is the consequence we draw from this.

\Head{V.}
I say that the equation \(U_{m,n}=0\), considered as an equation in \(x\), has at least \(m\) real roots whatever the value of \(y\), and as an equation in \(y\), \(n\) real roots whatever the value of \(x\). In fact, following the beautiful method Legendre gives in the \emph{Exercices de Calcul intégral} for the functions \(X_{n}\), I will suppose we have \(i\) real roots
\[x=x_{1}, x_{2}, \ldots, x_{i}\]
\NFolio{HM64}{305}where \(i\) is less than \(m\). If for a moment I put
\[\begin{aligned} f(x)&=(x-x_{1})(x-x_{2})\ldots(x-x_{i}), \\ U_{m,n}&=f(x)F(x), \end{aligned}\]
I will take \(\theta(x)=f(x)\), which gives the equality
\[\int_{-\infty}^{+\infty}e^{-\frac{1}{2}\varphi(x,y)}f^{2}(x)F(x)dx=0.\]
We conclude that the polynomial \(F(x)\) changes sign at least once between \(-\infty\) and \(+\infty\), since otherwise the elements of the integral would all be positive and the integral could not vanish. We can thus add a new real root to the preceding ones and go on in this way until we reach the limit set by the degree of \(\theta(x)\). This gives us, then, \(m\) real roots in \(x\), and if we proceeded in the same way with \(y\) we should likewise get the result stated. But we can go further and prove that the equation \(U_{m,n}=0\), whether we consider it in \(x\) or in \(y\), always has all its roots real.

To this end I go back to the very definition of our functions, namely
\[e^{-\frac{1}{2}\varphi(x,y)}U_{m,n}=(-1)^{m+n}\frac{d^{m+n}e^{-\frac{1}{2}\varphi(x,y)}}{dx^{m}dy^{n}}\]
and observe that for \(m=0\) we have
\[e^{-\frac{1}{2}\varphi(x,y)}U_{0,n}=(-1)^{n}\frac{d^{n}e^{-\frac{1}{2}\varphi(x,y)}}{dy^{n}}\]
so that we may write
\[e^{-\frac{1}{2}\varphi(x,y)}U_{m,n}=(-1)^{m}\frac{d^{m}e^{-\frac{1}{2}\varphi(x,y)}U_{0,n}}{dx^{m}}.\]
Now, by the general expression given above, we have
\[U_{0,n}=F_{n}(\eta,c)\]
and from the connection we noticed between \(F_{n}\) and the functions \(U_{n}\) of one variable we already know that the equation \(U_{0,n}=0\) has \(n\) real roots in \(\eta=bx+cy\), and consequently in \(x\) whatever the value of \(y\). Since the exponential factor is always positive, we conclude that the derivative \NFolio{HM64}{306}\(\frac{de^{-\frac{1}{2}\varphi(x,y)}U_{0,n}}{dx}\) has \(n-1\) roots between the first and last of the preceding roots. But on account of this same exponential factor the expression \(e^{-\frac{1}{2}\varphi(x,y)}U_{0,n}\) vanishes for \(x=-\infty\) and \(x=+\infty\), so that the derivative necessarily has two more roots, one between \(-\infty\) and the smallest root of the equation \(U_{0,n}=0\), the other between the largest and \(+\infty\). This proves that the new equation \(U_{1,n}=0\) has \(n+1\) roots. By continuing the same reasoning step by step we will establish the existence of \(m+n\) real roots of the equation \(U_{m,n}=0\), of degree \(m+n\) in \(x\). The same will clearly be true of \(y\), and this proves our proposition.

\Head{VI.}
I will close with a remark on the limiting value, when we suppose \(n\) very large, of the terms in the expansion of a function \(F(x)\) by the formula
\[F(x)=\sum A_{n}U_{n}\]
where, as we said above, the relation
\[A_{n}=\frac{1}{1\cdot 2\ldots n\cdot a^{n}}\sqrt{\frac{a}{2\pi}}\int_{-\infty}^{+\infty}e^{-\frac{ax^{2}}{2}}U_{n}F(x)dx\]
determines the coefficient \(A_{n}\). This remark may help us find the conditions for the convergence of the expansion. For this purpose, following the method given by Laplace in the \emph{Connaissance des Temps} for 1827 and applied by that great geometer to Legendre's functions \(X_{n}\), I will represent a solution of the equation
\[\frac{d^{2}U_{n}}{dx^{2}}-ax\frac{dU_{n}}{dx}+anU_{n}=0\]
by
\[U_{n}=p\sin\left(x\sqrt{an}\right)+q\cos\left(x\sqrt{an}\right).\]
If we substitute and equate separately to zero the coefficients of \NFolio{HM64}{307}\(\sin\left(x\sqrt{an}\right)\) and \(\cos\left(x\sqrt{an}\right)\), we will have
\[\begin{aligned} axp-2\frac{dp}{dx}&=\frac{1}{\sqrt{an}}\left(\frac{d^{2}q}{dx^{2}}-ax\frac{dq}{dx}\right), \\ 2\frac{dq}{dx}-axq&=\frac{1}{\sqrt{an}}\left(\frac{d^{2}p}{dx^{2}}-ax\frac{dp}{dx}\right), \end{aligned}\]
and hence, neglecting the terms divided by \(\sqrt{n}\),
\[axp-2\frac{dp}{dx}=0,\quad axq-2\frac{dq}{dx}=0\]
whence
\[p=\alpha e^{\frac{ax^{2}}{4}},\quad q=\beta e^{\frac{ax^{2}}{4}}.\]
We determine the constants \(\alpha\) and \(\beta\) by requiring \(U_{n}\) to be an even or an odd function of \(x\) according as \(n\) itself is even or odd, and by comparing with the first term of the expansions
\[\begin{aligned} (-1)^{\frac{n}{2}}U_{n}&=1\cdot 3\cdot 5\ldots n-1\cdot a^{\frac{n}{2}}\left(1-\frac{nax^{2}}{2}+\ldots\right), \\ (-1)^{\frac{n-1}{2}}U_{n}&=1\cdot 3\cdot 5\ldots n\cdot a^{\frac{n+1}{2}}\left[x-\frac{(n-1)ax^{3}}{1\cdot 2\cdot 3}+\ldots\right]. \end{aligned}\]
We thus get for \(n\) even the limiting expression
\[A_{n}U_{n}=\sqrt{\frac{a}{n}}\cdot e^{\frac{ax^{2}}{4}}\cos\left(x\sqrt{an}\right)\times\frac{1}{\pi}\int_{-\infty}^{+\infty}e^{-\frac{ax^{2}}{4}}F(x)\cos\left(x\sqrt{an}\right)dx\]
and for \(n\) odd
\[A_{n}U_{n}=\sqrt{\frac{a}{n}}\cdot e^{\frac{ax^{2}}{4}}\sin\left(x\sqrt{an}\right)\times\frac{1}{\pi}\int_{-\infty}^{+\infty}e^{-\frac{ax^{2}}{4}}F(x)\sin\left(x\sqrt{an}\right)dx.\]

If we substitute \(\frac{x}{\sqrt{an}}\) for \(x\) in the integrals, we may also say that the terms of the expansion \(\sum A_{n}U_{n}\) come closer and closer to those of the series
\[e^{\frac{ax^{2}}{4}}\sum\frac{1}{n}\left[a_{n}\cos\left(x\sqrt{an}\right)+b_{n}\sin\left(x\sqrt{an}\right)\right]\]
\NFolio{HM64}{308}where we put
\[\begin{aligned} a_{n}&=\frac{1}{\pi}\int_{-\infty}^{+\infty}e^{-\frac{x^{2}}{4n}}F\left(\frac{x}{\sqrt{an}}\right)\cos x\,dx, \\ b_{n}&=\frac{1}{\pi}\int_{-\infty}^{+\infty}e^{-\frac{x^{2}}{4n}}F\left(\frac{x}{\sqrt{an}}\right)\sin x\,dx. \end{aligned}\]
According to an important observation Mr. Bienaymé made on the occasion of a memoir by Mr. Chebyshev [\emph{Sur les fractions continues} (\emph{Journal de Mr. Liouville}, 1858)], these series representations by means of the polynomial \(U_{n}\) belong to the very extensive class of expansions that give formulas for interpolation by the method of least squares. I will observe finally that the quantity \(U_{n}\) occurs in the theory of heat, and that Mr. Sturm has already considered it in his fine \emph{Mémoire sur une classe d'équations aux différences partielles} \Fn{See \emph{Journal de Liouville}, vol. I, p. 373.}. If \(u\) denotes the temperature of a thin, nonhomogeneous bar placed in a medium at a constant temperature, we have, as we know, the equation
\[g\frac{du}{dt}=\frac{d\left(k\frac{du}{dx}\right)}{dx}-lu.\]
Considering the case in which, for \(x=\xi\), \(t=\tau\), the function \(u\) vanishes along with its first \(2n-1\) derivatives with respect to \(x\), Mr. Sturm gives the expression
\[u(\xi+x,\tau-t)=A\left(\frac{kt}{g}\right)^{n}(P+\varepsilon)\]
where the polynomial \(P\), if we put
\[x=z\sqrt{\frac{kt}{g}}\]
has the value
\[P=\frac{z^{2n}}{(2n)}-\frac{z^{2n-2}}{(2n-2)}+\frac{z^{2n-4}}{1\cdot 2(2n-4)}-\frac{z^{2n-6}}{1\cdot 2\cdot 3(2n-6)}+\ldots.\]
Now this gives us precisely the function \(\frac{2^{2n}}{(2n)}U_{2n}\) if we take the constant \(a\) equal to \(\frac{1}{2}\).

\selectlanguage{english}\frenchspacing
\UnitStart{12}{No. 12}{12. Functions of several variables (1865)}
\Source{\emph{C.~R.\ Acad.\ Sci.\ Paris} 60 (1865), pp.~370, 432, 461 and 512; \emph{\OE uvres}~II, pp.~319--346}
\PaperTitle{\NFolio{HM65}{319}On Some Series Expansions of Functions of Several Variables.}
\Center{\emph{Comptes rendus de l'Académie des Sciences}, vol. LX, 1865 (I), pp. 370, 432, 461, and 512.}
In the researches I have had the honor of communicating to the Academy, I considered the derivatives of various orders of the expression
\[e^{-\varphi(x,y,z,\ldots)}\]
in which \(\varphi(x,\penalty300 y,\penalty300 z,\penalty300 \ldots)\) represents a positive definite quadratic form and which gives us a method of expanding functions of several variables in series \Fn{\emph{Comptes rendus de l'Académie des Sciences}, vol. LVIII, meetings of January 11 and February 8. \emph{See} also \Name{Hermite}, \emph{Œuvres}, vol. II, p. 293.}. These researches have led me to make a careful study of Legendre's functions \(X_{n}\), which furnish the most important example and the very model of the properties I have observed in the polynomials \(U_{n,n',n'',\ldots}\) defined by the equation
\[e^{-\varphi(x-h,y-h_{1},z-h_{2},\ldots)}=e^{-\varphi(x,y,z,\ldots)}\sum\frac{h^{n}h_{1}^{n'}h_{2}^{n''}\ldots}{(n)(n')(n'')}U_{n,n',n'',\ldots}.\]
I was thus led to generalize these functions \(X_{n}\) from a new point of view. I mean that I came upon a system of polynomials in any number of variables which have the same origin as Legendre's, a feature the quantities \(U_{n,n',n'',\ldots}\) lacked, and for which we will recover most of the \NFolio{HM65}{320}propositions of that illustrious geometer, and even the analogue of Jacobi's beautiful theorem, namely
\[X_{n}=\frac{1}{1\cdot 2\ldots n\cdot 2^{n}}\frac{d^{n}(x^{2}-1)^{n}}{dx^{n}}.\]

This system of polynomials, and another that goes with it quite naturally, lead to expansions of functions of several variables \(x\), \(y\), \(z\), \(\ldots\) over the region bounded by the condition
\[x^{2}+y^{2}+z^{2}+\ldots\leqq 1\]
or more generally
\[\varphi(x,y,z,\ldots)\leqq 1\]
where the left-hand side of the inequality is a positive definite quadratic form. The method so fruitful and so well known since Fourier, in which we multiply the function by a suitable factor and then find the coefficients by integration, applies here too, but with a modification that seems characteristic of functions of several variables. The chief interest of these new expansions lies, moreover, in the fact that they treat the variables simultaneously. Thus they do not arise, as is most often the case, from applying the same procedure again and again to each of the quantities \(x\), \(y\), \(z\), \(\ldots\) taken in turn as the sole variable. Finally, we may presume that these polynomials will give the solution of problems of minima or of interpolation of the kind Mr. Chebyshev has treated, and I must say that it was various questions our learned colleague put to me on this subject on several occasions that led me to this study.

\Head{I.}
The expression
\[1-2ax+a^{2}\]
which gives rise to Legendre's functions and to the trigonometric formulas for the multiplication of arcs by virtue of the relations \NFolio{HM65}{321}\[\begin{aligned} (1-2ax+a^{2})^{-\frac{1}{2}}&=\sum a^{n}X_{n}, \\ (1-2ax+a^{2})^{-1}&=\sum a^{n}\frac{\sin[(n+1)\operatorname{arc\,cos}x]}{\sqrt{1-x^{2}}} \end{aligned}\]
lends itself to the mode of generalization Göpel and Mr. Rosenhain discovered for passing from Jacobi's elliptic series to Abelian functions of any number of variables. In fact, on comparing the two expressions
\[\begin{gathered} \sum e^{i\pi(2mx+m^{2}\omega)}, \\ \sum\sum e^{i\pi(2mx+2ny+gm^{2}+2hmn+g'n^{2})}, \end{gathered}\]
we are led quite naturally to extend it as follows
\[1-2ax-2by+ga^{2}+2hab+g'b^{2}\]
or, with \(n\) variables \(x\), \(y\), \(z\), \(\ldots\), \(u\),
\[1-2ax-2by-\ldots-2ku+\varphi(a,b,c,\ldots,k)\]
where \(\varphi(a,\penalty300 b,\penalty300 c,\penalty300 \ldots,\penalty300 k)\) is a homogeneous polynomial of the second degree in \(a\), \(b\), \(\ldots\), \(k\). Putting it in homogeneous form with one more indeterminate,
\[l^{2}-2alx-2bly-\ldots-2klu+\varphi(a,b,\ldots k)\]
we will also consider its adjoint form or quadratic contravariant, which we can readily find as follows. Let
\[\psi(a,b,\ldots,k)\]
be the adjoint form of \(\varphi\), and \(\Delta\) its invariant. If for brevity we put
\[\chi(a,b,\ldots,k)=\frac{1}{2}\left(x\frac{d\psi}{da}+y\frac{d\psi}{db}+\ldots+u\frac{d\psi}{dk}\right)\]
we will find
\[[l\Delta-\chi(a,b,\ldots,k)]^{2}-\psi(a,b,\ldots,k)[\psi(x,y,\ldots,u)-\Delta].\]
Such are the algebraic elements we will take as the starting point of our researches. We will, however, confine ourselves to two variables \NFolio{HM65}{322}and to the simplest case, in which we suppose
\[\varphi(a,b)=a^{2}+b^{2}\]
which leads to the quantities
\[\begin{gathered} 1-2ax-2by+a^{2}+b^{2}, \\ \begin{aligned} &(1-ax-by)^{2}-(a^{2}+b^{2})(x^{2}+y^{2}-1) \\ &\quad=1-2ax-2by+a^{2}(1-y^{2})+2abxy+b^{2}(1-x^{2}). \end{aligned} \end{gathered}\]
With this understood, here are the functions whose expansions we are going to study. We put them in two groups, first
\[\begin{gathered} (1-2ax-2by+a^{2}+b^{2})^{-1}, \\{} [1-2ax-2by+a^{2}(1-y^{2})+2abxy+b^{2}(1-x^{2})]^{-\frac{1}{2}}, \end{gathered}\]
and secondly
\[\begin{gathered} (1-2ax-2by+a^{2}+b^{2})^{-\frac{3}{2}}, \\ (1-x^{2}-y^{2})^{\frac{1}{2}}[1-2ax-2by+a^{2}(1-y^{2})+2abxy+b^{2}(1-x^{2})]^{-1}. \end{gathered}\]
Thus their analogy with the functions of one variable, which they include as a special case if we suppose \(b=0\) and \(y=0\), extends both to Legendre's polynomials and to the formulas for the multiplication of arcs in the theory of circular functions.

\Head{II.}
Let us put first
\[(1-2ax-2by+a^{2}+b^{2})^{-1}=\sum a^{m}b^{n}V_{m,n}.\]
We see at once that \(V_{m,n}\) is a polynomial in \(x\) and \(y\) of degree \(m+n\), but with \(x^{m}y^{n}\) as its one and only term of that degree. For example, we will have
\[\begin{aligned} V_{0,0}&=1, \\ V_{1,0}&=2x, \\ V_{0,1}&=2y, \\ V_{2,0}&=4x^{2}-1, \\ V_{1,1}&=8xy, \end{aligned}\]
\NFolio{HM65}{323}and
\[\begin{aligned} V_{0,2}&=4y^{2}-1, \\ V_{3,0}&=8x^{3}-4x, \\ V_{2,1}&=24x^{2}y-4y, \\ V_{1,2}&=24xy^{2}-4x, \\ V_{0,3}&=8y^{3}-4y, \\ V_{4,0}&=16x^{4}-12x^{2}+1, \\ V_{3,1}&=64x^{3}y-24xy, \\ V_{2,2}&=96x^{2}y^{2}-12x^{2}-12y^{2}+2, \\ V_{1,3}&=64xy^{3}-24xy, \\ V_{0,4}&=16y^{4}-12y^{2}+1, \\ \hdotsfor{2} \end{aligned}.\]
Conversely, we will be able to express \(x^{m}y^{n}\) as a linear function of \(V_{m,n}\) and the polynomials of lower degree, so that with a suitable choice of the constants the formula
\[\sum A_{m,n}V_{m,n}\]
will represent any polynomial in \(x\) and \(y\). Here now is their fundamental property.

Consider the double integral
\[A=\int\int dxdy(1-2ax-2by+a^{2}+b^{2})^{-1}(1-2a'x-2b'y+a'^{2}+b'^{2})^{-1}\]
with the variables subject to the condition
\[x^{2}+y^{2}\leqq 1.\]
A calculation for which I refer the reader to the \emph{Annales de l'École Normale supérieure} (1865) \Fn{\emph{See} also \Name{Hermite}, \emph{Œuvres}, vol. II, p. 313.} leads to the value
\[A=\frac{\pi}{ab'-ba'}\operatorname{arc\,tang}\frac{ab'-ba'}{1-aa'-bb'}.\]
We see that this expression does not change if we replace \(a\) and \(b\) by \(at\) and \(bt\), and \(a'\) and \(b'\) by \(\frac{a'}{t}\), \(\frac{b'}{t}\), so that \(t\) must disappear from the integral
\[\int\int dxdy\sum a^{m}b^{n}t^{m+n}V_{m,n}\sum a'^{\mu}b'^{\nu}t^{-\mu-\nu}V_{\mu,\nu}.\]
\NFolio{HM65}{324}This requires us to have
\[\int\int dxdyV_{m,n}V_{\mu,\nu}=0\]
within the limits
\[x^{2}+y^{2}\leqq 1\]
whenever the degrees \(m+n\) and \(\mu+\nu\) differ. This proposition points the way to an expansion such as \(\sum A_{m,n}V_{m,n}\) for any function \(F(x,y)\) where the variables satisfy the condition \(x^{2}+y^{2}\leqq 1\). It does not suffice, however, to determine the coefficients, and now we must consider the second function we spoke of, namely
\[[1-2ax-2by+a^{2}(1-y^{2})+2abxy+b^{2}(1-x^{2})]^{-\frac{1}{2}}.\]

\Head{III.}
Let us denote by \(U_{m,n}\) the polynomials in \(x\) and \(y\) of degree \(m+n\) that arise from the expansion
\[[1-2ax-2by+a^{2}(1-y^{2})+2abxy+b^{2}(1-x^{2})]^{-\frac{1}{2}}=\sum a^{m}b^{n}U_{m,n}\]
the first few of which are
\[\begin{aligned} U_{0,0}&=1, & U_{3,0}&=\frac{1}{2}(5x^{3}+3xy^{2}-3x), \\ U_{1,0}&=x, & U_{2,1}&=\frac{3}{2}(3x^{2}y+y^{3}-y), \\ U_{0,1}&=y, & U_{1,2}&=\frac{3}{2}(3xy^{2}+x^{3}-x), \\ U_{2,0}&=\frac{1}{2}(3x^{2}+y^{2}-1), & U_{0,3}&=\frac{1}{2}(5y^{3}+3x^{2}y-3y), \\ U_{1,1}&=2xy, & &\ldots \\ U_{0,2}&=\frac{1}{2}(3y^{2}+x^{2}-1). \end{aligned}\]
The double integral, taken as before within the limits \NFolio{HM65}{325}\(x^{2}+y^{2}\leqq 1\), namely
\[\begin{aligned} B={}&\int\int dxdy(1-2a'x-2b'y+a'^{2}+b'^{2})^{-1} \\ &\times[1-2ax-2by+a^{2}(1-y^{2})+2abxy+b^{2}(1-x^{2})]^{-\frac{1}{2}}, \end{aligned}\]
will give us their fundamental property. Indeed, we find
\[B=\frac{\pi}{aa'+bb'}\log\frac{1}{1-aa'-bb'}\]
a value that does not change when we replace \(a\), \(b\), \(a'\), \(b'\) by \(at\), \(bu\), \(\frac{a'}{t}\), \(\frac{b'}{u}\). It follows that in general we have
\[\int\int dxdyV_{m,n}U_{\mu,\nu}=0\]
unless the indices \(m\) and \(\mu\) are equal and \(n\) and \(\nu\) are equal at the same time. In the latter case we get
\[\int\int dxdyV_{m,n}U_{m,n}=\frac{\pi}{m+n+1}\frac{n+1\cdot n+2\ldots n+m}{1\cdot 2\ldots m}.\]

Thus we can now use the ordinary method to determine the coefficients of the expansion considered above, namely
\[F(x,y)=\sum A_{m,n}V_{m,n}\]
in this way we find
\[\int\int dxdyF(x,y)U_{m,n}=\frac{\pi}{m+n+1}\frac{n+1\cdot n+2\ldots n+m}{1\cdot 2\ldots m}A_{m,n}\]
where the integral is taken within the limits \(x^{2}+y^{2}\leqq 1\). We think that, for functions of several variables in general, the characteristic modification we spoke of at the outset lies precisely in the need to introduce the factor \(U_{m,n}\), different from \(V_{m,n}\). We could equally well put
\[F(x,y)=\sum B_{m,n}U_{m,n}\]
but we prefer to keep to the first expansion, since the nature of the polynomial \(U_{m,n}\) lets us see at once that the value of \(A_{m,n}\) tends to zero as \(m\) and \(n\) \NFolio{HM65}{326}increase. This follows, as we will see, from the expression
\[U_{m,n}=\frac{1}{1\cdot 2\ldots m\cdot 1\cdot 2\ldots n\cdot 2^{m+n}}\frac{d^{m+n}(x^{2}+y^{2}-1)^{m+n}}{dx^{m}dy^{n}}\]
which we are going to establish.

\Head{IV.}
The series Lagrange gave for solving the equation
\[z=x+af(z)\]
namely
\[\begin{aligned} \varphi(z)={}&\varphi(x)+\frac{a}{1}f(x)\varphi'(x) \\ &+\frac{a^{2}}{1\cdot 2}\frac{df^{2}(x)\varphi'(x)}{dx}+\frac{a^{3}}{1\cdot 2\cdot 3}\frac{d^{2}f^{3}(x)\varphi'(x)}{dx^{2}}+\ldots, \end{aligned}\]
can be put in another form which we must establish for the purpose we have in view. Let us first suppose \(x=0\), \(a=1\). I will write it as follows
\[\varphi(z)=\varphi(0)+[f(z)\varphi'(z)]_{z=0}+\frac{1}{1\cdot 2}\left[\frac{df^{2}(z)\varphi'(z)}{dz}\right]_{z=0}+\ldots\]
or again
\[\int_{0}^{z}\varphi(z)dz=[f(z)\varphi(z)]_{z=0}+\frac{1}{1\cdot 2}\left[\frac{df^{2}(z)\varphi(z)}{dz}\right]_{z=0}+\ldots\]
if for \(\varphi'(z)\) I substitute \(\varphi(z)\). Now put
\[\begin{aligned} f(z)&=F(x+az), \\ \varphi(z)&=\Phi(x+az), \end{aligned}\]
which will clearly give
\[\begin{aligned} &\int_{0}^{z}\Phi(x+az)dz \\ &\quad=F(x)\Phi(x)+\frac{a}{1\cdot 2}\frac{dF^{2}(x)\Phi(x)}{dx}+\frac{a^{2}}{1\cdot 2\cdot 3}\frac{d^{2}F^{3}(x)\Phi(x)}{dx^{2}}+\ldots. \end{aligned}\]
\NFolio{HM65}{327}On differentiating with respect to \(x\) we deduce
\[\begin{aligned} &\frac{\Phi(x+az)-\Phi(x)}{a}+\frac{dz}{dx}\Phi(x+az) \\ &\quad=\frac{dF(x)\Phi(x)}{dx}+\frac{a}{1\cdot 2}\frac{d^{2}F^{2}(x)\Phi(x)}{dx^{2}}+\ldots, \end{aligned}\]
and on simplifying
\[\begin{aligned} &\left(1+a\frac{dz}{dx}\right)\Phi(x+az) \\ &\quad=\Phi(x)+\frac{a}{1}\frac{dF(x)\Phi(x)}{dx}+\frac{a^{2}}{1\cdot 2}\frac{d^{2}F^{2}(x)\Phi(x)}{dx^{2}}+\ldots. \end{aligned}\]
But the equation in \(z\) is now
\[z-F(x+az)=0\]
and from it we get
\[1+a\frac{dz}{dx}=\frac{1}{1-aF'(x+az)}\]
so that if we put
\[\mathcal{F}(z)=z-F(x+az)\]
we will have finally
\[\frac{\Phi(x+az)}{\mathcal{F}'(z)}=\Phi(x)+\frac{a}{1}\frac{dF(x)\Phi(x)}{dx}+\frac{a^{2}}{1\cdot 2}\frac{d^{2}F^{2}(x)\Phi(x)}{dx^{2}}+\ldots.\]

With Lagrange's series in this new form we can apply to it the elementary procedure that takes us from one variable to several in Taylor's series
\[F(x+h)=F(x)+\frac{h}{1}F'(x)+\frac{h^{2}}{1\cdot 2}F''(x)+\ldots.\]

Thus we will first put \(x=0\), \(a=1\), and use this special case to introduce, in place of \(F(z)\) and \(\Phi(z)\), the functions
\[F(x+az,y+bz),\quad \Phi(x+az,y+bz)\]
and we will arrive at the following expansion, where for brevity we have written \(F\) and \(\Phi\) on the right-hand side for \(F(x,y)\) and \(\Phi(x,y)\), \NFolio{HM65}{328}namely
\[\begin{array}{rlll} \frac{\Phi(x+az,y+bz)}{\mathcal{F}'(z)}=\Phi & +a\frac{dF\Phi}{dx} & +\frac{a^{2}}{1\cdot 2}\frac{d^{2}F^{2}\Phi}{dx^{2}} & +\ldots \\[7pt] & +b\frac{dF\Phi}{dy} & +ab\frac{d^{2}F^{2}\Phi}{dxdy} & +\ldots \\[7pt] & & +\frac{b^{2}}{1\cdot 2}\frac{d^{2}F^{2}\Phi}{dy^{2}} & +\ldots \\[7pt] & & & +\ldots, \end{array}\]
or again
\[\frac{\Phi(x+az,y+bz)}{\mathcal{F}'(z)}=\sum\frac{a^{m}b^{n}}{1\cdot 2\ldots m\cdot 1\cdot 2\ldots n}\frac{d^{m+n}F^{m+n}\Phi}{dx^{m}dy^{n}}\]
where the equation in \(z\) is
\[\mathcal{F}(z)=z-F(x+az,y+bz)=0.\]

This consequence of Lagrange's formula gives the theorem we set out to prove. In fact, if we suppose
\[F(x,y)=x^{2}+y^{2}-1,\quad \Phi(x,y)=1\]
and replace \(a\) and \(b\) by \(\frac{a}{2}\), \(\frac{b}{2}\), the equation becomes
\[\mathcal{F}(z)=z-\left(x+\frac{az}{2}\right)^{2}-\left(y+\frac{bz}{2}\right)^{2}+1=0.\]
From this we get
\[\mathcal{F}'(z)=[1-2ax-2by+a^{2}(1-y^{2})+2abxy+b^{2}(1-x^{2})]^{\frac{1}{2}}\]
and consequently
\[\begin{aligned} &[1-2ax-2by+a^{2}(1-y^{2})+2abxy+b^{2}(1-x^{2})]^{-\frac{1}{2}} \\ &\quad=\sum\frac{a^{m}b^{n}}{1\cdot 2\ldots m\cdot 1\cdot 2\ldots n\cdot 2^{m+n}}\frac{d^{m+n}(x^{2}+y^{2}-1)^{m+n}}{dx^{m}dy^{n}}. \end{aligned}\]

Here is what follows from this expression for the polynomials \(U_{m,n}\).

\Head{V.}
In the first place, as for \(V_{m,n}\), we have the relation
\[\int\int dxdyU_{m,n}U_{\mu,\nu}=0\]
\NFolio{HM65}{329}under the condition
\[x^{2}+y^{2}\leqq 1\]
when \(m+n\) is unequal to \(\mu+\nu\). We will deduce it from the following formula
\[\begin{aligned} \int F(x)\frac{d^{n}\Phi(x)}{dx^{n}}dx={}&F\frac{d^{n-1}\Phi}{dx^{n-1}}-\frac{dF}{dx}\frac{d^{n-2}\Phi}{dx^{n-2}}+\frac{d^{2}F}{dx^{2}}\frac{d^{n-3}\Phi}{dx^{n-3}}-\ldots \\ &+(-1)^{n-1}\frac{d^{n-1}F}{dx^{n-1}}\Phi+(-1)^{n}\int\Phi(x)\frac{d^{n}F(x)}{dx^{n}}dx, \end{aligned}\]
which gives
\[\int_{a}^{b}F(x)\frac{d^{n}\Phi(x)}{dx^{n}}dx=(-1)^{n}\int_{a}^{b}\Phi(x)\frac{d^{n}F(x)}{dx^{n}}dx\]
if we suppose that \(a\) and \(b\) make \(\Phi(x)\) and its first \(n-1\) derivatives vanish. In fact, consider the double integral
\[\int\int dxdyF(x,y)\frac{d^{m+n}(x^{2}+y^{2}-1)^{m+n}}{dx^{m}dy^{n}}\]
under the condition
\[x^{2}+y^{2}\leqq 1\]
and let us integrate first with respect to \(y\), between the limits \(-\sqrt{1-x^{2}}\) and \(+\sqrt{1-x^{2}}\). We will have
\[\begin{aligned} &\int_{-\sqrt{1-x^{2}}}^{+\sqrt{1-x^{2}}}dyF(x,y)\frac{d^{m+n}(x^{2}+y^{2}-1)^{m+n}}{dx^{m}dy^{n}} \\ &\quad=(-1)^{n}\int_{-\sqrt{1-x^{2}}}^{+\sqrt{1-x^{2}}}dy\frac{d^{n}F(x,y)}{dy^{n}}\frac{d^{m}(x^{2}+y^{2}-1)^{m+n}}{dx^{m}}, \end{aligned}\]
so that we may write
\[\begin{aligned} &\int\int dxdyF(x,y)\frac{d^{m+n}(x^{2}+y^{2}-1)^{m+n}}{dx^{m}dy^{n}} \\ &\quad=(-1)^{n}\int\int dxdy\frac{d^{n}F}{dy^{n}}\frac{d^{m}(x^{2}+y^{2}-1)^{m+n}}{dx^{m}}. \end{aligned}\]

Operating next on the variable \(x\) as we did on \(y\), we will have
\[\begin{aligned} &\int\int dxdyF(x,y)\frac{d^{m+n}(x^{2}+y^{2}-1)^{m+n}}{dx^{m}dy^{n}} \\ &\quad=(-1)^{m+n}\int\int dxdy\frac{d^{m+n}F(x,y)}{dx^{m}dy^{n}}(x^{2}+y^{2}-1)^{m+n}, \end{aligned}\]
\NFolio{HM65}{330}and the proposition stated follows if we take
\[F(x,y)=U_{\mu,\nu}\]
and suppose \(\mu+\nu<m+n\), which clearly makes the right-hand side vanish. It follows, as we can easily show, that the polynomial \(U_{m,n}\) is a linear function of the several polynomials \(V_{m+n,0}\), \(V_{m+n-1,1}\), \(\ldots\), \(V_{0,m+n}\) of degree \(m+n\).

In the second place, consider the general term in the expansion of any function \(F(x,y)\) in the form
\[F(x,y)=\sum A_{m,n}V_{m,n}\]
namely
\[\frac{\pi}{m+n+1}\frac{m+1\cdot m+2\ldots m+n}{1\cdot 2\ldots n}A_{m,n}=\int\int dxdyF(x,y)U_{m,n}.\]

Applying the same formula to the right-hand side, we deduce
\[\begin{aligned} &\frac{\pi}{m+n+1}1\cdot 2\ldots m+n\cdot 2^{m+n}A_{m,n} \\ &\quad=(-1)^{m+n}\int\int dxdy\frac{d^{m+n}F(x,y)}{dx^{m}dy^{n}}(x^{2}+y^{2}-1)^{m+n} \\ &\quad=\int\int dxdy\frac{d^{m+n}F(x,y)}{dx^{m}dy^{n}}(1-x^{2}-y^{2})^{m+n}, \end{aligned}\]
which brings under the integral signs powers of a factor less than unity, powers that become smaller the larger the indices \(m\) and \(n\). As we also readily find
\[\int\int dxdy(1-x^{2}-y^{2})^{m+n}=\frac{\pi}{m+n+1}\]
we will have, if we denote by \(\rho_{m,n}\) the maximum of the expression \(\frac{d^{m+n}F(x,y)}{dx^{m}dy^{n}}\) under the condition \(x^{2}+y^{2}\leqq 1\), the following very simple upper bound for \(A_{m,n}\), namely
\[A_{m,n}<\frac{\rho_{m,n}}{1\cdot 2\ldots m+n\cdot 2^{m+n}}.\]

If then we suppose that \(\frac{\rho_{m,n}}{1\cdot 2\ldots m+n}\) never exceeds a \NFolio{HM65}{331}certain constant \(k\), the terms of the expansion \(\sum A_{m,n}V_{m,n}\) we are considering will likewise never exceed those of the series
\[k\sum\frac{1}{2^{m+n}}V_{m,n}\]
which represents the function
\[k(1-2ax-2by+a^{2}+b^{2})^{-1}\]
on the hypothesis
\[a=\frac{1}{2}\quad\text{ and }\quad b=\frac{1}{2}.\]
But other properties of the polynomial \(U_{m,n}\) will show us once again, and independently of the preceding transformation, that the value of \(A_{m,n}\) decreases as the indices increase.

\Head{VI.}
We know that Legendre's function \(X_{n}\) remains, whatever \(n\) may be, less than unity in absolute value as \(x\) varies from \(-1\) to \(+1\), and that the equation \(X_{n}=0\) has \(n\) distinct real roots between these same limits. Thus in the integral
\[\int_{-1}^{+1}F(x)X_{n}dx\]
we multiply \(F(x)\) by a factor that changes sign \(n\) times between the limits without exceeding unity. Now, apart from infinitesimals of the second order, a function takes values equal in magnitude and opposite in sign just before and just after it passes through zero. Since the function \(F(x)\) then varies only infinitesimally, we see that near its roots the factor \(X_{n}\) brings together elements of the integral that differ only infinitesimally in magnitude and have opposite signs. Hence the integral decreases in value as the number of these roots increases. Similar considerations apply to the double integral
\[\int\int dxdyF(x,y)U_{m,n}\]
\NFolio{HM65}{332}whose limits are fixed by the condition
\[x^{2}+y^{2}\leqq 1\]
and rest on the following properties of the polynomial \(U_{m,n}\).

Suppose the variables \(x\) and \(y\) are rectangular coordinates. The curve given by the equation \(U_{m,n}=0\) will, apart from the factor \(x\) or \(y\) as the case may be, lie wholly inside the circle \(x^{2}+y^{2}=1\). Further, a line parallel to the axis of abscissas will meet it in \(m\) points, and one parallel to the axis of ordinates in \(n\) points. It is the changes of sign of the factor \(U_{m,n}\) due to these intersections that will give us, in the integrations with respect to \(x\) or \(y\), the same consequences and the same conclusion as before \Fn{I must point out one difference, however, concerning the maximum of \(U_{m,n}\), which equals unity if we suppose one of the indices zero, and whose general expression is
\[\frac{1\cdot 2\ldots m+n}{1\cdot 2\ldots m\cdot 1\cdot 2\ldots n}\left(\frac{m}{m+n}\right)^{\frac{1}{2}m}\left(\frac{n}{m+n}\right)^{\frac{1}{2}n}.\]
}.

The first point follows from a form of the expansion of the expression
\[[1-2ax-2by+a^{2}(1-y^{2})+2abxy+b^{2}(1-x^{2})]^{-\frac{1}{2}}\]
which we get as follows. Put for a moment
\[u=\frac{1}{1-ax-by}\]
we can write the expression thus
\[u[1-(a^{2}+b^{2})(x^{2}+y^{2}-1)u^{2}]^{-\frac{1}{2}}\]
which gives the series
\[\begin{aligned} &u+\frac{1}{2}(a^{2}+b^{2})(x^{2}+y^{2}-1)u^{3}+\frac{1\cdot 3}{2\cdot 4}(a^{2}+b^{2})^{2}(x^{2}+y^{2}-1)^{2}u^{5}+\ldots \\ &\quad+\frac{1\cdot 3\cdot 5\ldots 2n-1}{2\cdot 4\cdot 6\ldots 2n}(a^{2}+b^{2})^{n}(x^{2}+y^{2}-1)^{n}u^{2n+1}+\ldots. \end{aligned}\]
Let us further put
\[ax+by=z\]
\NFolio{HM65}{333}so as to have
\[u=\frac{1}{1-z}\]
and consequently
\[\frac{du}{dz}=\frac{1}{(1-z)^{2}},\quad \frac{d^{2}u}{dz^{2}}=\frac{1\cdot 2}{(1-z)^{3}},\quad \ldots,\quad \frac{d^{n}u}{dz^{n}}=\frac{1\cdot 2\ldots n}{(1-z)^{n+1}}\]
or again
\[\frac{du}{dz}=u^{2},\quad \frac{d^{2}u}{dz^{2}}=1\cdot 2u^{3},\quad \ldots,\quad \frac{d^{n}u}{dz^{n}}=1\cdot 2\ldots n\cdot u^{n+1}\]
if we replace the powers of \(u\) by the derivatives, the series becomes
\[\begin{aligned} &u+\frac{1}{1\cdot 2}\frac{d^{2}u}{dz^{2}}\frac{1}{2}(a^{2}+b^{2})(x^{2}+y^{2}-1) \\ &\quad+\frac{1}{1\cdot 2\cdot 3\cdot 4}\frac{d^{4}u}{dz^{4}}\frac{1\cdot 3}{2\cdot 4}(a^{2}+b^{2})^{2}(x^{2}+y^{2}-1)^{2}+\ldots. \end{aligned}\]

With this understood, we will collect from it all the terms homogeneous of degree \(k\) in \(a\) and \(b\) by expanding in powers of \(z\) the quantity
\[u=\frac{1}{1-z}=\sum z^{n}\]
and its derivatives
\[\frac{du}{dz}=\sum nz^{n-1},\quad \frac{d^{2}u}{dz^{2}}=\sum n(n-1)z^{n-2},\quad \ldots.\]
In this way we get the following expression, in which the pattern is plain:
\[\begin{aligned} &z^{k}+\frac{k(k-1)}{1\cdot 2}\frac{1}{2}(a^{2}+b^{2})(x^{2}+y^{2}-1)z^{k-2} \\ &\quad+\frac{k(k-1)(k-2)(k-3)}{1\cdot 2\cdot 3\cdot 4}\frac{1\cdot 3}{2\cdot 4}(a^{2}+b^{2})^{2}(x^{2}+y^{2}-1)^{2}z^{k-4}+\ldots. \end{aligned}\]
Thus, on substituting for \(z\) its value \(ax+by\), we will be led to the relation
\[\begin{aligned} &a^{k}U_{k,0}+a^{k-1}bU_{k-1,1}+\ldots+ab^{k-1}U_{1,k-1}+b^{k}U_{0,k} \\ &\quad=(ax+by)^{k}+\frac{k(k-1)}{1\cdot 2}\frac{1}{2}(a^{2}+b^{2})(x^{2}+y^{2}-1)(ax+by)^{k-2} \\ &\qquad+\frac{k(k-1)(k-2)(k-3)}{1\cdot 2\cdot 3\cdot 4}\frac{1\cdot 3}{2\cdot 4}(a^{2}+b^{2})^{2}(x^{2}+y^{2}-1)^{2}(ax+by)^{k-4}+\ldots. \end{aligned}\]

\NFolio{HM65}{334}It shows at once that for positive values of the coordinates that make the function \(x^{2}+y^{2}-1\) positive, all the quantities \(U_{k,0}\), \(U_{k-1,1}\), \(\ldots\), \(U_{1,k-1}\), \(U_{0,k}\) will likewise be positive. Now in the four cases
\[\left.\begin{array}{cccc} m\equiv 0 & m\equiv 1 & m\equiv 0 & m\equiv 1 \\ n\equiv 0 & n\equiv 0 & n\equiv 1 & n\equiv 1 \end{array}\right\}\Mod{2}\]
the expressions for \(U_{m,n}\) are
\[F(x^{2},y^{2}),\quad xF(x^{2},y^{2}),\quad yF(x^{2},y^{2}),\quad xyF(x^{2},y^{2})\]
respectively. Consequently, whatever the signs of the coordinates, if we leave out of account the factor \(x\) or \(y\), the polynomial can vanish only if \(x^{2}+y^{2}-1<0\), which proves our proposition.

To give an example, consider the curve \(U_{m,0}=0\). We readily verify that according as \(m\) is even or odd, it consists of \(\frac{m}{2}\) or \(\frac{m-1}{2}\) ellipses with equations \(\frac{x^{2}}{\rho^{2}}+y^{2}=1\), where \(\rho\) is one of the roots of Legendre's polynomial \(X_{m}\). Since these roots are less than unity, the several ellipses do indeed lie within the circle
\[x^{2}+y^{2}=1.\]

Let us prove, finally, that a line parallel to the axis of \(y\), for instance, meets the curve \(U_{m,n}=0\) in \(n\) points. To this end observe that we can put
\[\frac{d^{m}(x^{2}+y^{2}-1)^{m+n}}{dx^{m}}=(x^{2}+y^{2}-1)^{n}Z\]
where \(Z\) denotes a polynomial in \(x\) and \(y\). It follows that
\[U_{m,n}=\frac{1}{1\cdot 2\ldots m\cdot 1\cdot 2\ldots n\cdot 2^{m+n}}\frac{d^{n}(x^{2}+y^{2}-1)^{n}Z}{dy^{n}}\]
and in this form Rolle's theorem alone suffices to show that in \(y\) the equation \(U_{m,n}=0\) has \(n\) real roots between the limits \(-\sqrt{1-x^{2}}\) and \(+\sqrt{1-x^{2}}\). Thus every ordinate of the circle \(x^{2}+y^{2}=1\) does indeed meet our curve in \(n\) points.

The same proof will of course apply to a line parallel to the axis of \(x\).

\NFolio{HM65}{335}\Head{VII.}
In what precedes we have tried to show the analogy between the polynomials \(U_{m,n}\) in two variables and Legendre's functions. From this point of view the most characteristic fact turned out to be the relation
\[U_{m,n}=\frac{1}{1\cdot 2\ldots m\cdot 1\cdot 2\ldots n\cdot 2^{m+n}}\frac{d^{m+n}(x^{2}+y^{2}-1)^{m+n}}{dx^{m}dy^{n}}\]
so like the expression Jacobi gave,
\[X_{n}=\frac{1}{1\cdot 2\ldots n\cdot 2^{n}}\frac{d^{n}(x^{2}-1)^{n}}{dx^{n}}.\]

We must now consider the functions that arise from the expansion of the quantities
\[\begin{gathered} (1-2ax-2by+a^{2}+b^{2})^{-\frac{3}{2}}, \\ (1-x^{2}-y^{2})^{\frac{1}{2}}[1-2ax-2by+a^{2}(1-y^{2})+2abxy+b^{2}(1-x^{2})]^{-1}, \end{gathered}\]
and which we will define as follows
\[\begin{gathered} (1-2ax-2by+a^{2}+b^{2})^{-\frac{3}{2}}=\sum a^{m}b^{n}\mathcal{V}_{m,n}, \\ \begin{aligned} &(1-x^{2}-y^{2})^{\frac{1}{2}}[1-2ax-2by+a^{2}(1-y^{2}) \\ &\qquad+2abxy+b^{2}(1-x^{2})]^{-1}=\sum a^{m}b^{n}\mathcal{U}_{m,n}. \end{aligned} \end{gathered}\]

The equation
\[\mathcal{U}_{m,n}=\frac{1\cdot 2\ldots m+n}{1\cdot 2\ldots m\cdot 1\cdot 2\ldots n}\frac{(-1)^{m+n}(m+n+1)}{1\cdot 3\cdot 5\ldots 2(m+n)+1}\frac{d^{m+n}(1-x^{2}-y^{2})^{m+n+\frac{1}{2}}}{dx^{m}dy^{n}}\]
which we will establish shortly, shows how closely the analytic form of these functions of two variables resembles that of the expressions that give the sine of a multiple of an arc in terms of the cosine of that arc. This beautiful result, again due to Jacobi, makes the similarity plain:
\[\sin[(n+1)\operatorname{arc\,cos}x]=\frac{(-1)^{n}(n+1)}{1\cdot 3\cdot 5\ldots 2n+1}\frac{d^{n}(1-x^{2})^{n+\frac{1}{2}}}{dx^{n}}.\]

\NFolio{HM65}{336}For \(\mathcal{V}_{m,n}\) and \(\mathcal{U}_{m,n}\), too, we will have properties entirely analogous to the preceding ones, and as we establish them in the same way, it will suffice to point out briefly the most important.

First, here are their values in the simplest cases
\[\begin{aligned} \mathcal{V}_{0,0}&=1, & \mathcal{V}_{1,2}&=\frac{15}{2}(7xy^{2}-x), \\ \mathcal{V}_{1,0}&=3x, & \mathcal{V}_{0,3}&=\frac{5}{2}(7y^{3}-3y), \\ \mathcal{V}_{0,1}&=3y, & \mathcal{V}_{4,0}&=\frac{15}{8}(21x^{4}-14x^{2}+1), \\ \mathcal{V}_{2,0}&=\frac{3}{2}(5x^{2}-1), & \mathcal{V}_{3,1}&=\frac{105}{2}(3x^{3}y-xy), \\ \mathcal{V}_{1,1}&=15xy, & \mathcal{V}_{2,2}&=\frac{15}{4}(63x^{2}y^{2}-7x^{2}-7y^{2}+1), \\ \mathcal{V}_{0,2}&=\frac{3}{2}(5y^{2}-1), & \mathcal{V}_{1,3}&=\frac{105}{2}(3xy^{3}-xy), \\ \mathcal{V}_{3,0}&=\frac{5}{2}(7x^{3}-3x), & \mathcal{V}_{0,4}&=\frac{15}{8}(21y^{4}-14y^{2}+1), \\ \mathcal{V}_{2,1}&=\frac{15}{2}(7x^{2}y-y), & &\ldots, \end{aligned}\]
and, writing for brevity
\[\rho=\sqrt{1-x^{2}-y^{2}}\]
\[\begin{aligned} \mathcal{U}_{0,0}&=\rho, & \mathcal{U}_{1,2}&=4\rho(4xy^{2}+x^{3}-x), \\ \mathcal{U}_{1,0}&=2\rho x, & \mathcal{U}_{0,3}&=4\rho(2y^{3}+x^{2}y-y), \\ \mathcal{U}_{0,1}&=2\rho y, & \mathcal{U}_{4,0}&=\rho(16x^{4}+12x^{2}y^{2}+y^{4}-12x^{2}-2y^{2}+1), \\ \mathcal{U}_{2,0}&=\rho(4x^{2}+y^{2}-1), & \mathcal{U}_{3,1}&=20\rho(2x^{3}y+xy^{3}-xy), \\ \mathcal{U}_{1,1}&=6\rho xy, & \mathcal{U}_{2,2}&=2\rho(6x^{4}+27x^{2}y^{2}+6y^{4}-7x^{2}-7y^{2}+1), \\ \mathcal{U}_{0,2}&=\rho(4y^{2}+x^{2}-1), & \mathcal{U}_{1,3}&=20\rho(2xy^{3}+x^{3}y-xy), \\ \mathcal{U}_{3,0}&=4\rho(2x^{3}+xy^{2}-x), & \mathcal{U}_{0,4}&=\rho(16y^{4}+12x^{2}y^{2}+x^{4}-12y^{2}-2x^{2}+1), \\ \mathcal{U}_{2,1}&=4\rho(4x^{2}y+y^{3}-y), & &\ldots \end{aligned}\]

With this understood, still taking the integrals within the limits fixed by the condition
\[x^{2}+y^{2}\leqq 1\]
we will have
\[\int\int dxdy\mathcal{V}_{m,n}\mathcal{V}_{\mu,\nu}=0,\quad \int\int dxdy\mathcal{U}_{m,n}\mathcal{U}_{\mu,\nu}=0\]
\NFolio{HM65}{337}if the degrees \(m+n\) and \(\mu+\nu\) differ, and in addition
\[\int\int dxdy\mathcal{V}_{m,n}\mathcal{U}_{\mu,\nu}=0\]
unless we have equality both between the indices \(m\) and \(\mu\) and between \(n\) and \(\nu\). When both equalities hold, we get
\[\int\int dxdy\mathcal{V}_{m,n}\mathcal{U}_{m,n}=\pi\left(1-\frac{1}{2m+2n+3}\right)\frac{n+1\cdot n+2\ldots n+m}{1\cdot 2\ldots m}.\]
This last point follows from considering a double integral analogous to those we denoted above by \(A\) and \(B\), namely
\[\begin{aligned} C={}&\int\int dxdy(1-2a'x-2b'y+a'^{2}+b'^{2})^{-\frac{3}{2}}(1-x^{2}-y^{2})^{\frac{1}{2}} \\ &\times[1-2ax-2by+a^{2}(1-y^{2})+2abxy+b^{2}(1-x^{2})]^{-1}. \end{aligned}\]
We are now going to evaluate it.

\Head{\HeadMark{12-h719}{VIII}VIII.}
For brevity put
\[\begin{aligned} r^{2}&=a^{2}+b^{2}, \\ r'^{2}&=a'^{2}+b'^{2}. \end{aligned}\]
If we put
\[x=\frac{a'\xi+b'\eta}{r'},\quad y=\frac{b'\xi-a'\eta}{r'}\]
and introduce the following quantities
\[\frac{aa'+bb'}{rr'}=\cos\theta,\quad \frac{ab'-ba'}{rr'}=\sin\theta\]
we obtain a transformed integral in \(\xi\) and \(\eta\), which we will write as follows
\[\begin{aligned} C={}&\int\int d\xi d\eta(1-2r'\xi+r'^{2})^{-\frac{3}{2}}(1-\xi^{2}-\eta^{2})^{\frac{1}{2}} \\ &\times[(1-r\cos\theta\xi-r\sin\theta\eta)^{2}-r^{2}(\xi^{2}+\eta^{2}-1)]^{-1}. \end{aligned}\]

This result leads us to integrate first with respect to \(\eta\), \NFolio{HM65}{338}that is, to the expression
\[\int d\eta(1-\xi^{2}-\eta^{2})^{\frac{1}{2}}[(1-r\cos\theta\xi-r\sin\theta\eta)^{2}-r^{2}(\xi^{2}+\eta^{2}-1)]^{-1}\]
which we can split up as follows
\[\begin{aligned} &-\frac{1}{2ir}\int d\eta\left(1-r\cos\theta\xi-r\sin\theta\eta-r\sqrt{\xi^{2}+\eta^{2}-1}\right)^{-1} \\ &+\frac{1}{2ir}\int d\eta\left(1-r\cos\theta\xi-r\sin\theta\eta+r\sqrt{\xi^{2}+\eta^{2}-1}\right)^{-1}. \end{aligned}\]
If we put
\[\eta=\sqrt{1-\xi^{2}}\cos\varphi\]
the limits of \(\eta\) require us to let the angle \(\varphi\) increase from zero to \(\pi\), and if we put
\[\begin{aligned} L&=1-r\cos\theta\xi, \\ M&=r\sin\theta\sqrt{1-\xi^{2}}, \\ N&=r\sqrt{1-\xi^{2}}, \end{aligned}\]
these integrals become
\[-\frac{\sqrt{1-\xi^{2}}}{2ir}\int_{0}^{\pi}\frac{\sin\varphi d\varphi}{L-M\cos\varphi-iN\sin\varphi}+\frac{\sqrt{1-\xi^{2}}}{2ir}\int_{0}^{\pi}\frac{\sin\varphi d\varphi}{L-M\cos\varphi+iN\sin\varphi}\]
which we can clearly reduce to the single integral
\[-\frac{\sqrt{1-\xi^{2}}}{2ir}\int_{-\pi}^{+\pi}\frac{\sin\varphi d\varphi}{L-M\cos\varphi-iN\sin\varphi}.\]
Introducing finally the variable \(e^{i\varphi}=z\), we are led to integrate around a circle with center at the origin and radius unity the rational fraction
\[\frac{1-z^{2}}{z[2Lz-M(z^{2}+1)-N(z^{2}-1)]}\]
so that all we have left to do is to find its residues.

To this end we will suppose \(r\) and \(r'\) less than unity, a restriction we are free to make since we have to expand the integral in ascending powers of the quantities \(a\), \(b\), \(a'\), \(b'\). Under this condition the equation
\[2Lz-M(z^{2}+1)-N(z^{2}-1)=0\]
\NFolio{HM65}{339}has a root less than unity, for the left-hand side takes the positive value
\[2L-2M=2\left(1-r\cos\theta\xi-r\sin\theta\sqrt{1-\xi^{2}}\right)\]
for \(z=1\) and for \(z=-1\) the negative value
\[-2L-2M=-2\left(1-r\cos\theta\xi+r\sin\theta\sqrt{1-\xi^{2}}\right).\]
Now the residue of the given fraction at this root is
\[-\frac{1}{r\cos^{2}\theta\sqrt{1-\xi^{2}}}\left(\sin\theta+\frac{1-r\cos\theta\xi}{\sqrt{1-2r\cos\theta\xi+r^{2}\cos^{2}\theta}}\right)\]
if we add to it the residue at the root \(z=0\), namely
\[\frac{1}{r(1-\sin\theta)\sqrt{1-\xi^{2}}}\]
we find for the integral of the rational fraction
\[\begin{aligned} &\int\frac{(1-z^{2})dz}{z[2Lz-M(z^{2}+1)-N(z^{2}-1)]} \\ &\quad=\frac{2i\pi}{r\cos^{2}\theta\sqrt{1-\xi^{2}}}\left(1-\frac{1-r\cos\theta\xi}{\sqrt{1-2r\cos\theta\xi+r^{2}\cos^{2}\theta}}\right), \end{aligned}\]
and consequently
\[\begin{aligned} &\frac{\sqrt{1-\xi^{2}}}{2ir}\int_{-\pi}^{+\pi}\frac{\sin\varphi d\varphi}{L-M\cos\varphi-iN\sin\varphi} \\ &\quad=\frac{\pi}{r^{2}\cos^{2}\theta}\left(1-\frac{1-r\cos\theta\xi}{\sqrt{1-2r\cos\theta\xi+r^{2}\cos^{2}\theta}}\right), \end{aligned}\]
which reduces the proposed double integral to
\[C=\frac{-\pi}{r^{2}\cos^{2}\theta}\int_{-1}^{+1}\frac{d\xi}{(1-2r'\xi+r'^{2})^{\frac{3}{2}}}\left(1-\frac{1-r\cos\theta\xi}{\sqrt{1-2r\cos\theta\xi+r^{2}\cos^{2}\theta}}\right).\]
We can now finish the calculation by elementary methods, and we get
\[C=\frac{-\pi}{rr'\cos\theta}\left(\frac{1}{1-rr'\cos\theta}-\frac{1}{2\sqrt{rr'\cos\theta}}\log\frac{1+\sqrt{rr'\cos\theta}}{1-\sqrt{rr'\cos\theta}}\right)\]
\NFolio{HM65}{340}so that finally, on replacing \(rr'\cos\theta\) by its value, we have
\[C=\frac{-\pi}{aa'+bb'}\left(\frac{1}{1-aa'-bb'}-\frac{1}{2\sqrt{aa'+bb'}}\log\frac{1+\sqrt{aa'+bb'}}{1-\sqrt{aa'+bb'}}\right)\]
and from this we deduce at once the proposition stated for the integral
\[\int\int dxdy\mathcal{V}_{m,n}\mathcal{U}_{\mu,\nu}\]
taken within the limits fixed by the condition \(x^{2}+y^{2}\leqq 1\).

\Head{IX.}
We are now going to consider the expansion in ascending powers of \(a\) and \(b\) of the function
\[\begin{aligned} &(1-x^{2}-y^{2})^{\frac{1}{2}}[1-2ax-2by+a^{2}(1-y^{2}) \\ &\qquad+2abxy+b^{2}(1-x^{2})]^{-1}=\sum a^{m}b^{n}\mathcal{U}_{m,n}, \end{aligned}\]
in order to establish the expression we have already given for the polynomial \(\mathcal{U}_{m,n}\).

For this purpose let
\[\begin{aligned} P&=ax+by+(a^{2}+b^{2})^{\frac{1}{2}}(x^{2}+y^{2}-1)^{\frac{1}{2}}, \\ Q&=ax+by-(a^{2}+b^{2})^{\frac{1}{2}}(x^{2}+y^{2}-1)^{\frac{1}{2}}; \end{aligned}\]
we readily see that we can write
\[\begin{aligned} &(1-x^{2}-y^{2})^{\frac{1}{2}}[1-2ax-2by+a^{2}(1-y^{2})+2abxy+b^{2}(1-x^{2})]^{-1} \\ &\quad=\frac{1}{2i\sqrt{a^{2}+b^{2}}}[(1-P)^{-1}-(1-Q)^{-1}], \end{aligned}\]
so that the homogeneous part of degree \(k\) in this expansion will be
\[\frac{P^{k+1}-Q^{k+1}}{2i\sqrt{a^{2}+b^{2}}}\]
and here is how we arrive at the expression for these terms.

\NFolio{HM65}{341}Let us go back to the formula
\[\frac{\Phi(x+az,y+bz)}{\mathcal{F}'(z)}=\sum\frac{a^{m}b^{n}}{1\cdot 2\ldots m\cdot 1\cdot 2\ldots n}\frac{d^{m+n}F^{m+n}\Phi}{dx^{m}dy^{n}}\]
where \(z\) is a root of the equation
\[\mathcal{F}(z)=z-F(x+az,y+bz)=0\]
and replace \(a\) and \(b\) as before by \(\frac{a}{2}\), \(\frac{b}{2}\). If we take
\[\begin{aligned} F(x,y)&=x^{2}+y^{2}-1, \\ \Phi(x,y)&=(x^{2}+y^{2}-1)^{\frac{1}{2}}, \end{aligned}\]
we will first recover the same equation in \(z\), namely
\[\frac{1}{4}Gz^{2}-Hz+K=0\]
where for brevity we put
\[\begin{aligned} G&=a^{2}+b^{2}, \\ H&=1-ax-by, \\ K&=x^{2}+y^{2}-1. \end{aligned}\]
From it we will get
\[z=2\frac{H-\sqrt{H^{2}-GK}}{G}\]
so that, since we clearly have
\[\Phi\left(x+\frac{az}{2},y+\frac{bz}{2}\right)=\sqrt{z}\]
an easy calculation gives
\[\begin{aligned} &\frac{\Phi\left(x+\frac{az}{2},y+\frac{bz}{2}\right)}{\mathcal{F}'(z)} \\ &\quad=\frac{\sqrt{z}}{\sqrt{H^{2}-GK}}=\frac{1}{\sqrt{G}}\left[\left(H-\sqrt{GK}\right)^{-\frac{1}{2}}-\left(H+\sqrt{GK}\right)^{-\frac{1}{2}}\right]. \end{aligned}\]
But by the values of \(G\), \(H\), \(K\) this expression is precisely \NFolio{HM65}{342}\[\frac{(1-P)^{-\frac{1}{2}}-(1-Q)^{-\frac{1}{2}}}{\sqrt{a^{2}+b^{2}}}\]
and if we expand the fractional powers we will find the homogeneous part of degree \(k\) in \(a\) and \(b\) in the form
\[\frac{1\cdot 3\cdot 5\ldots 2k+1}{2\cdot 4\cdot 6\ldots 2k+2}\frac{P^{k+1}-Q^{k+1}}{\sqrt{a^{2}+b^{2}}}\]
so that, putting \(k=m+n\), we have
\[\begin{aligned} &\frac{1\cdot 3\cdot 5\ldots 2k+1}{2\cdot 4\cdot 6\ldots 2k+2}\frac{P^{k+1}-Q^{k+1}}{\sqrt{a^{2}+b^{2}}} \\ &\quad=\sum\frac{a^{m}b^{n}}{1\cdot 2\ldots m\cdot 1\cdot 2\ldots n\cdot 2^{m+n}}\frac{d^{m+n}(x^{2}+y^{2}-1)^{m+n+\frac{1}{2}}}{dx^{m}dy^{n}}, \end{aligned}\]
and consequently the result we wished to reach,
\[\begin{aligned} \frac{P^{k+1}-Q^{k+1}}{2i\sqrt{a^{2}+b^{2}}}={}&\sum\frac{n+1\cdot n+2\ldots n+m}{1\cdot 2\ldots m} \\ &\times\frac{(m+n+1)(-1)^{m+n}a^{m}b^{n}}{1\cdot 3\cdot 5\ldots 2(m+n)+1}\frac{d^{m+n}(1-x^{2}-y^{2})^{m+n+\frac{1}{2}}}{dx^{m}dy^{n}}. \end{aligned}\]
For the coefficient of \(a^{m}b^{n}\) in the expansion of the proposed function, this gives us the expression we set out to prove for the polynomial \(\mathcal{U}_{m,n}\), namely
\[\begin{aligned} \mathcal{U}_{m,n}={}&\frac{n+1\cdot n+2\ldots n+m}{1\cdot 2\ldots m} \\ &\times\frac{(m+n+1)(-1)^{m+n}}{1\cdot 3\cdot 5\ldots 2(m+n)+1}\frac{d^{m+n}(1-x^{2}-y^{2})^{m+n+\frac{1}{2}}}{dx^{m}dy^{n}}. \end{aligned}\]
If now we start from this expression and consider the expansion of any function in the form
\[F(x,y)=\sum A_{m,n}\mathcal{V}_{m,n}\]
we will clearly reach the same conclusions as before both about the integral
\[\int\int dxdyF(x,y)\mathcal{U}_{m,n}\]
\NFolio{HM65}{343}taken within the limits
\[x^{2}+y^{2}\leqq 1\]
and about the properties of the curve \(\mathcal{U}_{m,n}=0\). For brevity I will not dwell on this, and I will close with one last remark on the polynomials \(U_{m,n}\) and \(V_{m,n}\).

\Head{X.}
As we have seen, the successive derivatives of the exponential \(e^{-\varphi(x,y,z,\ldots)}\), where \(\varphi(x,\penalty300 y,\penalty300 z,\penalty300 \ldots)\) denotes a quadratic form, lead to a mode of expansion of any function in which the variables may take all values from \(-\infty\) to \(+\infty\). Now we can derive just such a mode of expansion from the formulas
\[F(x,y)=\sum A_{m,n}V_{m,n}=\sum B_{m,n}U_{m,n}\]
and those in which we use \(\mathcal{V}_{m,n}\) and \(\mathcal{U}_{m,n}\), supposing \(x\) and \(y\) restricted by the condition
\[x^{2}+y^{2}\leqq 1.\]

In fact, consider the substitution
\[x=\frac{\xi}{\sqrt{1+\xi^{2}+\eta^{2}}},\quad y=\frac{\eta}{\sqrt{1+\xi^{2}+\eta^{2}}}\]
from it we get
\[1-x^{2}-y^{2}=\frac{1}{1+\xi^{2}+\eta^{2}}\]
which shows that the new variables may range from \(-\infty\) to \(+\infty\) and leads us to inquire what the polynomials \(U_{m,n}\) and \(V_{m,n}\) become as functions of \(\xi\) and \(\eta\). If we put
\[\begin{aligned} U_{m,n}&=R_{m,n}(1+\xi^{2}+\eta^{2})^{-\frac{m+n}{2}}, \\ V_{m,n}&=S_{m,n}(1+\xi^{2}+\eta^{2})^{-\frac{m+n}{2}}, \end{aligned}\]
we see at once that the quantities \(R_{m,n}\), \(S_{m,n}\) are \NFolio{HM65}{344}polynomials of degree \(m+n\) in \(\xi\) and \(\eta\). Thus we will have
\[\begin{aligned} R_{0,0}&=1, & R_{3,0}&=\frac{1}{2}(2\xi^{3}-3\xi), \\ R_{1,0}&=\xi, & R_{2,1}&=\frac{3}{2}(2\xi^{2}\eta-\eta), \\ R_{0,1}&=\eta, & R_{1,2}&=\frac{3}{2}(2\eta^{2}\xi-\xi), \\ R_{2,0}&=\frac{1}{2}(2\xi^{2}-1), & R_{0,3}&=\frac{1}{2}(2\eta^{3}-3\eta), \\ R_{1,1}&=2\xi\eta, & R_{4,0}&=\frac{1}{8}(8\xi^{4}-24\xi^{2}+3), \\ R_{0,2}&=\frac{1}{2}(2\eta^{2}-1), & &\ldots, \\ S_{0,0}&=1, & S_{3,0}&=4(\xi^{3}-\eta^{2}\xi-\xi), \\ S_{1,0}&=2\xi, & S_{2,1}&=4(5\xi^{2}\eta-\eta^{3}-\eta), \\ S_{0,1}&=2\eta, & S_{1,2}&=4(5\eta^{2}\xi-\xi^{3}-\xi), \\ S_{2,0}&=3\xi^{2}-\eta^{2}-1, & S_{0,3}&=4(\eta^{3}-\xi^{2}\eta-\eta), \\ S_{1,1}&=8\xi\eta, & S_{4,0}&=5\xi^{4}-10\xi^{2}\eta^{2}+\eta^{4}-10\xi^{2}+2\eta^{2}+1, \\ S_{0,2}&=3\eta^{2}-\xi^{2}-1, & &\ldots \end{aligned}\]

But to see what sort of polynomials they are, let us go back to the defining equations
\[\begin{gathered}{} [1-2ax-2by+a^{2}(1-y^{2})+2abxy+b^{2}(1-x^{2})]^{-\frac{1}{2}}=\sum a^{m}b^{n}U_{m,n}, \\ (1-2ax-2by+a^{2}+b^{2})^{-1}=\sum a^{m}b^{n}V_{m,n}. \end{gathered}\]

If in the first we put
\[\begin{aligned} x&=\frac{\xi}{\sqrt{1+\xi^{2}+\eta^{2}}}, & y&=\frac{\eta}{\sqrt{1+\xi^{2}+\eta^{2}}}, \\ a&=\alpha\sqrt{1+\xi^{2}+\eta^{2}}, & b&=\beta\sqrt{1+\xi^{2}+\eta^{2}}, \end{aligned}\]
it will take the form
\[[1-2\alpha\xi-2\beta\eta+\alpha^{2}(\xi^{2}+1)+2\alpha\beta\xi\eta+\beta^{2}(\eta^{2}+1)]^{-\frac{1}{2}}=\sum\alpha^{m}\beta^{n}R_{m,n}\]
consequently, as we readily see, \(R_{m,n}\) contains just the one term \(\xi^{m}\eta^{n}\) of degree \(m+n\). Thus the change of variables has transferred to the polynomial \(U_{m,n}\) the characteristic property of \(V_{m,n}\).

\NFolio{HM65}{345}In the second equation put
\[\begin{aligned} x&=\frac{\xi}{\sqrt{1+\xi^{2}+\eta^{2}}}, & y&=\frac{\eta}{\sqrt{1+\xi^{2}+\eta^{2}}}, \\ a&=\frac{\alpha}{\sqrt{1+\xi^{2}+\eta^{2}}}, & b&=\frac{\beta}{\sqrt{1+\xi^{2}+\eta^{2}}}; \end{aligned}\]
it becomes
\[(1+\xi^{2}+\eta^{2})[1+(\xi-\alpha)^{2}+(\eta-\beta)^{2}]^{-1}=\sum\alpha^{m}\beta^{n}S_{m,n}(1+\xi^{2}+\eta^{2})^{-(m+n)}\]
and from it we deduce the following expression, which brings us closer to the analytic form of \(U_{m,n}\), namely
\[S_{m,n}=(-1)^{m+n}\frac{(1+\xi^{2}+\eta^{2})^{m+n+1}}{1\cdot 2\ldots m\cdot 1\cdot 2\ldots n}\frac{d^{m+n}(1+\xi^{2}+\eta^{2})^{-1}}{d\xi^{m}d\eta^{n}}.\]

If we put
\[\mathcal{V}_{m,n}=\mathcal{S}_{m,n}(1+\xi^{2}+\eta^{2})^{-\frac{m+n}{2}}\]
we will find likewise
\[\mathcal{S}_{m,n}=(-1)^{m+n}\frac{(1+\xi^{2}+\eta^{2})^{m+n+\frac{3}{2}}}{1\cdot 2\ldots m\cdot 1\cdot 2\ldots n}\frac{d^{m+n}(1+\xi^{2}+\eta^{2})^{-\frac{3}{2}}}{d\xi^{m}d\eta^{n}}.\]

With the aid of this form, reasoning as I did before, we prove that the equations
\[S_{m,n}=0,\quad \mathcal{S}_{m,n}=0\]
always have \(m\) real roots when we consider them in \(\xi\), and \(n\) real roots in \(\eta\). Under the condition \(\xi>\cot\frac{\pi}{m+1}\), the equation \(S_{m,n}=0\) even has all its roots real in \(\eta\) \Fn{This assertion does not seem to be correct, as the special case \(m=2\), \(n=1\) shows. E. P.}. But I will not dwell on the study of the polynomials \(R_{m,n}\), \(S_{m,n}\), for I wished only to give one more example of the kind of expression Jacobi gave for Legendre's functions. It was in 1826, in the second volume of the \emph{Journal de Crelle}, that this great geometer established the relation
\[X_{n}=\frac{1}{1\cdot 2\ldots n\cdot 2^{n}}\frac{d^{n}(x^{2}-1)^{n}}{dx^{n}}.\]
\NFolio{HM65}{346}But much earlier, as far back as 1815, Mr. Olinde Rodrigues, a man of the most distinguished merit whose memory his many friends still hold dear, had arrived at it in a thesis, \emph{Sur l'attraction des sphéroïdes}, presented to the Faculty of Sciences of Paris. This thesis also contains the remarkable relation
\[\frac{1}{1\cdot 2\ldots m-p}\frac{d^{m-p}(x^{2}-1)^{m}}{dx^{m-p}}=\frac{(x^{2}-1)^{p}}{1\cdot 2\ldots m+p}\frac{d^{m+p}(x^{2}-1)^{m}}{dx^{m+p}}\]
which Jacobi too gave in the same memoir, and which plays an important part in the theory of the functions \(Y_{n}\). For the polynomials \(U_{m,n}\) the analogous property takes a less simple form. We could find it by starting from the following equation, which is easy to prove,
\[\begin{aligned} &\frac{1}{1\cdot 2\ldots n-p\cdot 1\cdot 2\ldots m-q}\frac{d^{m+n-p-q}(xy-1)^{m+n}}{dx^{n-p}dy^{m-q}} \\ &\quad=\frac{(xy-1)^{p+q}}{1\cdot 2\ldots m+p\cdot 1\cdot 2\ldots n+q}\frac{d^{m+n+p+q}(xy-1)^{m+n}}{dx^{n+q}dy^{m+p}}, \end{aligned}\]
and replacing the quantities \(x\) and \(y\) by \(x+y\sqrt{-1}\), \(x-y\sqrt{-1}\). But this change of variables would give a rather complicated result, and I will not dwell on it.

\selectlanguage{english}\frenchspacing
\UnitStart{13}{No. 13}{13. Irrationality of e (1873)}
\Source{\emph{Report of the British Association} 43 (1873), pp.~22--23; \emph{\OE uvres}~III, pp.~127--130}
\PaperTitle{\NFolio{HM73a}{127}On the Irrationality of the Base of the Hyperbolic Logarithms.}
\Center{\emph{Report of the British Association for Advancement of Science} (\(43^{\text{th}}\) meeting, pp. 22-23, 1873).}
We will readily agree that in mathematics we make an important truth fully and finally our own only when we have succeeded in establishing it by more than one method.

The theory of elliptic functions offers a famous example that will occur to everyone, but it is far from the only one in analysis.

I will also mention Sturm's theorem, which remained shrouded, as it were, in a kind of mystery until Mr. Sylvester's memorable discovery opened up an easier and more fruitful way to the heart of the question than the one the original discoverer had taken. So it is again, in higher arithmetic, with the laws of reciprocity between two prime numbers, with which the name of Eisenstein, forever illustrious, is associated. But in this same science, on questions of the greatest interest, such as finding the number of classes of quadratic forms with the same invariant, we have been less fortunate, and so far Dirichlet alone has had the credit for the original discovery. Finally, to come to the subject of this Note, I will cite one more example from arithmetic, Lambert's proposition on the irrationality of the ratio of the circumference to the diameter and of the powers of the base of the hyperbolic logarithms. Having lately had occasion to study this last number, I have the honor of submitting to the meeting \NFolio{HM73a}{128}of the British Association a new proof of Lambert's theorem which dispenses with the integral calculus and which I hope will seem entirely elementary. I start simply with the series
\[e^{x}=1+\frac{x}{1}+\frac{x^{2}}{1\cdot 2}+\ldots+\frac{x^{n}}{1\cdot 2\ldots n}+\ldots\]
and if for the moment I put
\[F(x)=1+\frac{x}{1}+\frac{x^{2}}{1\cdot 2}+\ldots+\frac{x^{n}}{1\cdot 2\ldots n}\]
which allows us to write
\[\frac{e^{x}-F(x)}{x^{n+1}}=\frac{1}{1\cdot 2\ldots n+1}+\frac{x}{1\cdot 2\ldots n+2}+\ldots=\sum\frac{x^{k}}{1\cdot 2\ldots n+k+1}\]
we need only, as we will see, differentiate both sides of this relation \(n\) times. Indeed, we first find
\[D_{x}^{n}\frac{e^{x}}{x^{n+1}}=\frac{e^{x}\Phi(x)}{x^{2n+1}}\]
where \(\Phi(x)\) is a polynomial of degree \(n\) with integral coefficients. We have no need whatever of its explicit expression, though it would be easy enough to form. Next we observe that in the term \(\frac{F(x)}{x^{n+1}}\), differentiating \(n\) times in succession clears the denominators of the coefficients, so that we have
\[D_{x}^{n}\frac{F(x)}{x^{n+1}}=\frac{\Phi_{1}(x)}{x^{2n+1}}\]
where \(\Phi_{1}(x)\) is a polynomial all of whose coefficients are integers. From the original relation we therefore deduce the following one,
\[\frac{e^{x}\Phi(x)-\Phi_{1}(x)}{x^{2n+1}}=\sum_{0}^{\infty}{}_{k}\frac{(k+1)(k+2)\ldots(k+n)x^{k}}{1\cdot 2\ldots k+2n+1}\]
or, in another form,
\[\begin{aligned} e^{x}\Phi(x)-\Phi_{1}(x)&=x^{2n+1}\sum\frac{(k+1)(k+2)\ldots(k+n)x^{k}}{1\cdot 2\ldots k+2n+1} \\ &=\frac{x^{2n+1}}{1\cdot 2\ldots n}\sum\frac{(k+1)(k+2)\ldots(k+n)x^{k}}{n+1\cdot n+2\ldots k+2n+1}. \end{aligned}\]

\NFolio{HM73a}{129}Now I say that as we increase \(n\), the right-hand side, which can never vanish, will become smaller than any given magnitude. This is indeed true of the factor \(\frac{x^{2n+1}}{1\cdot 2\ldots n}\), and on the other hand, if we write the infinite series \(\sum\frac{(k+1)(k+2)\ldots(k+n)x^{k}}{n+1\cdot n+2\ldots k+2n+1}\) in the form \(\sum\frac{1\cdot 2\ldots k+n}{n+1\cdot n+2\ldots k+2n+1}\frac{x^{k}}{1\cdot 2\ldots k}\), we see that it has \(e^{x}=\sum\frac{x^{k}}{1\cdot 2\ldots k}\) as an upper bound, since the factor
\[\frac{1\cdot 2\ldots k+n}{n+1\cdot n+2\ldots k+2n+1}\]
is less than unity.

It follows that if \(x\) is an integer, \(e^{x}\) cannot be a rational quantity \(\frac{b}{a}\). For we should have
\[e^{x}\Phi(x)-\Phi_{1}(x)=\frac{b\Phi(x)-a\Phi_{1}(x)}{a}\]
and this fraction, whose numerator is necessarily an integer by what we have proved about the polynomials \(\Phi(x)\) and \(\Phi_{1}(x)\), cannot fall below \(\frac{1}{a}\) without being zero.

The expression discovered by Lambert
\[\frac{e^{x}-e^{-x}}{e^{x}+e^{-x}}=\frac{x}{1+\frac{x^{2}}{3+\ddots,}},\]
which I thus avoid using, is still a result of the highest value and opens the way to some curious and interesting inquiries. If, for instance, we take \(x=2\), we may expect some trace of the very simple series of component fractions whose numerators are all 4 to survive in the equivalent ordinary continued fraction, where the numerators would all be unity.

Indeed, it seems that at intervals we then come upon partial quotients that go on increasing. At least that is what the following result suggests. We owe it to M. G. Forestier, an engineer of the Ponts et Chaussées at Rochefort.

\NFolio{HM73a}{130}Taking the expression we have in view from the term at which the component fractions become less than \(\frac{1}{2}\), that is, the quantity
\[\frac{4}{9+\frac{4}{11+\frac{4}{13+\ddots.}}}\]

Mr. Forestier found for the equivalent ordinary continued fraction
\[\frac{1}{q+\frac{1}{q'+\frac{1}{q''+\ddots,}}}\]
the following sequence of partial quotients \(q\), \(q'\), \(q''\), \(\ldots\), namely 2, 2, 1, 20, 1, 10, 19, 1, 2, 11, 7, 1, 3, 1, 5, 1, 1, 1, 20, 3, 1, 3, 67, 2, 2, 3, 1, 5, 1, 3, 3, 147, \(\ldots\).

Now we see here the terms 19, 20, 67, 147, which seem to bear out this prediction \Fn{The numbers given are incorrect. Mr. Bourget, who made the calculations twice, found the sequence 2, 2, 1, 20, 1, 10, 19, 1, 3, 1, 2, 2, 2, 70, 18, 1, 1, 1, 2, 1, 2, 1, 1, 3, 2, 5, 1, 2, 35, 1, 14, 4, \(\ldots\). E. P.}.

\selectlanguage{english}\frenchspacing
\UnitStart{14}{No. 14}{14. Letter to Gordan (1873)}
\Source{\emph{J.~reine angew.\ Math.} 76 (1873), pp.~303--311; \emph{\OE uvres}~III, pp.~135--145}
\PaperTitle{\NFolio{HM73a}{135}Extract from a Letter from Mr. Ch. Hermite to Mr. Paul Gordan on the Expression \(U\sin x+V\cos x+W\).}
\Center{\emph{Journal de Crelle}, vol. 76, pp. 303-312.}
\(\ldots\) In the meantime I take the liberty of writing to you about algebraic continued fractions, or rather about an extension of the theory. I have been looking for the system of polynomials \(U\), \(V\), \(W\) in \(x\) for which the expansion of the three-term expression
\[U\sin x+V\cos x+W\]
begins with the highest possible power of the variable. These polynomials form a doubly infinite series, as one might have expected from the analogy with the arithmetic theory of the successive minima of the quantity
\[x+ay+bz\]
where \(a\) and \(b\) are numerical constants and \(x\), \(y\), \(z\) are integers. Indeed, we find these minima by continual reduction of the ternary quadratic form
\[(x+ay+bz)^{2}+\frac{y^{2}}{\alpha}+\frac{z^{2}}{\beta}\]
which contains two indeterminates \(\alpha\) and \(\beta\) to which we must give all values from zero to infinity. The first series \NFolio{HM73a}{136}will lead to Lambert's continued fraction
\[\operatorname{tang}x=\frac{x}{1-\frac{x^{2}}{3-\frac{x^{2}}{5-\ddots}}}\]
and we find it as follows.

Let
\[A=\sin x\]
then in succession
\[\begin{aligned} A_{1}&=\int_{0}^{x}Axdx=\sin x-x\cos x, \\ A_{2}&=\int_{0}^{x}A_{1}xdx=(3-x^{2})\sin x-3x\cos x, \\ A_{3}&=\int_{0}^{x}A_{2}xdx=(15-6x^{2})\sin x-(15x-x^{3})\cos x, \\ &\ldots, \end{aligned}\]
and in general
\[A_{n+1}=\int_{0}^{x}A_{n}xdx.\]

The elementary formulas
\[\begin{aligned} \int\cos xF(x)dx&=\sin x\mathfrak{f}(x)+\cos x\mathfrak{f}'(x), \\ \int\sin xF(x)dx&=\sin x\mathfrak{f}'(x)-\cos x\mathfrak{f}(x), \end{aligned}\]
where we take \(F(x)\) to be a polynomial and put
\[\mathfrak{f}(x)=F(x)-F''(x)+F^{IV}(x)-\ldots\]
show that \(A_{n}\) is of the form \(U\sin x+V\cos x\), where \(U\) and \(V\) are polynomials, one of degree \(n\) and the other of degree \(n-1\). Next, if we start with the expansion in series
\[A=\sin x=x-\frac{x^{3}}{2\cdot 3}+\frac{x^{5}}{2\cdot 3\cdot 4\cdot 5}-\ldots\]
we readily deduce
\[A_{n}=\frac{x^{2n+1}}{1\cdot 3\cdot 5\ldots 2n+1}-\frac{x^{2n+3}}{1\cdot 2\cdot 3\cdot 5\ldots 2n+3}+\ldots\]
\NFolio{HM73a}{137}or again
\[A_{n}=x^{2n+1}\sum_{0}{}_{k}\frac{1}{(2k+1)(2k+3)\ldots(2k+2n+1)}\frac{(-1)^{k}x^{2k}}{1\cdot 2\cdot 3\ldots 2k}.\]
Since the first term of this series is in \(x^{2n+1}\), you see that \(U\) and \(V\) are indeed the polynomials given by the theory of continued fractions. But we can reach them by another route.

Let
\[\mathfrak{U}=\frac{\sin x}{x}\]
then in succession
\[\begin{aligned} \mathfrak{U}_{1}&=-\frac{1}{x}\frac{d\mathfrak{U}}{dx}=\frac{\sin x-x\cos x}{x^{3}}, \\ \mathfrak{U}_{2}&=-\frac{1}{x}\frac{d\mathfrak{U}_{1}}{dx}=\frac{(3-x^{2})\sin x-3x\cos x}{x^{5}}, \\ \mathfrak{U}_{3}&=-\frac{1}{x}\frac{d\mathfrak{U}_{2}}{dx}=\frac{(15-6x^{2})\sin x-(15x-x^{3})\cos x}{x^{7}}, \end{aligned}\]
and in general
\[\mathfrak{U}_{n+1}=-\frac{1}{x}\frac{d\mathfrak{U}_{n}}{dx}.\]

We see at once that we will have
\[\mathfrak{U}_{n}=\frac{U\sin x+V\cos x}{x^{2n+1}}\]
where \(U\) and \(V\) are again polynomials, one of degree \(n\) and the other of degree \(n-1\). We can just as easily find the series
\[\mathfrak{U}_{n}=\frac{1}{1\cdot 3\cdot 5\ldots 2n+1}-\frac{x^{2}}{2\cdot 3\cdot 5\ldots 2n+3}+\ldots.\]
It follows that
\[\mathfrak{U}_{n}=\frac{A_{n}}{x^{2n+1}}\]
and consequently
\[\frac{A_{n+1}}{x^{2n+3}}=-\frac{1}{x}\frac{d}{dx}\left(\frac{A_{n}}{x^{2n+1}}\right)\]
that is,
\[A_{n+1}=(2n+1)A_{n}-\frac{dA_{n}}{dx}x\]
\NFolio{HM73a}{138}but
\[\frac{dA_{n}}{dx}=A_{n-1}x\]
and we arrive at the following relation between three consecutive terms
\[A_{n+1}=(2n+1)A_{n}-A_{n-1}x^{2}.\]
From this we deduce Lambert's continued fraction and the differential equation of Bessel's transcendental functions. Indeed, we need only observe that
\[A_{n-1}=\frac{1}{x}\frac{dA_{n}}{dx},\quad A_{n-2}=\frac{1}{x^{2}}\left(\frac{d^{2}A_{n}}{dx^{2}}-\frac{1}{x}\frac{dA_{n}}{dx}\right)\]
to pass from the equality
\[A_{n}=(2n-1)A_{n-1}-A_{n-2}x^{2}\]
to the familiar equation
\[\frac{d^{2}A_{n}}{dx^{2}}-\frac{2n}{x}\frac{dA_{n}}{dx}+A_{n}=0\]
of which a second solution is given, as it is easy to see, by the formula
\[A_{n}=U\cos x-V\sin x.\]

I will now leave the field of continued fractions and define a second series of polynomials \(U\), \(V\), \(W\) by putting
\[B_{n}=\int_{0}^{x}A_{n}dx\]
then in turn a third, a fourth, etc., by the analogous relations
\[C_{n}=\int_{0}^{x}B_{n}dx,\quad D_{n}=\int_{0}^{x}C_{n}dx,\quad \ldots.\]
The formulas we have already used
\[\begin{aligned} \int\cos xF(x)dx&=\sin x\mathfrak{f}(x)+\cos x\mathfrak{f}'(x), \\ \int\sin xF(x)dx&=\sin x\mathfrak{f}'(x)-\cos x\mathfrak{f}(x) \end{aligned}\]
\NFolio{HM73a}{139}show how these quantities are made up and tell us that if we denote the general term of the \(p\)th series by \(P_{n}\), we will have
\[P_{n}=U\sin x+V\cos x+W\]
where \(U\) and \(V\) are polynomials, one of degree \(n\), the other of degree \(n-1\), and \(W\) is of degree \(p-2\). Now the expansion
\[P_{n}=x^{2n+p}\sum_{0}{}_{k}\frac{(2k+2)(2k+4)\ldots(2k+2n)(-1)^{k}x^{2k}}{1\cdot 2\cdot 3\ldots 2k+2n+p}\]
whose first term is of degree \(2n+p\), has just the form we want. We can find these same quantities in another way, as follows. According as \(p\) is even or odd, let us put
\[\mathfrak{P}=\frac{(-1)^{\frac{1}{2}p}}{x^{p}}\left[\cos x-1+\frac{x^{2}}{1\cdot 2}-\frac{x^{4}}{1\cdot 2\cdot 3\cdot 4}+\ldots+(-1)^{\frac{1}{2}p}\frac{x^{p-2}}{1\cdot 2\ldots p-2}\right]\]
or
\[\mathfrak{P}=\frac{(-1)^{\frac{p-1}{2}}}{x^{p}}\left[\sin x-x+\frac{x^{3}}{1\cdot 2\cdot 3}-\ldots+(-1)^{\frac{p-1}{2}}\frac{x^{p-2}}{1\cdot 2\ldots p-2}\right]\]
and set in succession
\[\mathfrak{P}_{1}=-\frac{1}{x}\frac{d\mathfrak{P}}{dx},\quad \mathfrak{P}_{2}=-\frac{1}{x}\frac{d\mathfrak{P}_{1}}{dx},\quad \ldots,\quad \mathfrak{P}_{n+1}=-\frac{1}{x}\frac{d\mathfrak{P}_{n}}{dx}.\]

With this rule of formation we can very easily expand \(\mathfrak{P}_{n}\) in series, starting from the expansion of \(\mathfrak{P}\), namely
\[\mathfrak{P}=\frac{1}{1\cdot 2\ldots p}-\frac{x^{2}}{1\cdot 2\ldots p+2}+\frac{x^{4}}{1\cdot 2\ldots p+4}-\ldots.\]
We thus find once more
\[\mathfrak{P}_{n}=\sum_{0}{}_{k}\frac{(2k+2)(2k+4)\ldots(2k+2n)(-1)^{k}x^{2k}}{1\cdot 2\cdot 3\ldots 2k+2n+p}\]
which leads to the relation
\[\mathfrak{P}_{n}=\frac{P_{n}}{x^{2n+p}}\]
from which we deduce, as we did for the quantities \(A_{n}\), the following one,
\[P_{n+1}=(2n+p)P_{n}-\frac{dP_{n}}{dx}x.\]
\NFolio{HM73a}{140}But the derivative \(\frac{dP_{n}}{dx}\) is the \(n\)th term of the \((p-1)\)th series. Taking, then,
\[p=2, 3, 4, \ldots\]
we will have in succession
\[\begin{aligned} B_{n+1}&=(2n+2)B_{n}-A_{n}x, \\ C_{n+1}&=(2n+3)C_{n}-B_{n}x, \\ D_{n+1}&=(2n+4)D_{n}-C_{n}x, \\ \hdotsfor{2} \end{aligned}\]
I have used these formulas and those for \(A_{n}\) to calculate the following values:
\[\begin{aligned} A_{1}&=\sin x-x\cos x, \\ A_{2}&=(3-x^{2})\sin x-3x\cos x, \\ A_{3}&=(15-6x^{2})\sin x-(15x-x^{3})\cos x, \\ A_{4}&=(105-45x^{2}+x^{4})\sin x-(105x-10x^{3})\cos x, \\ A_{5}&=(945-420x^{2}+15x^{4})\sin x-(945x-105x^{3}+x^{5})\cos x, \\ &\ldots, \\ B_{0}&=-\cos x+1, \\ B_{1}&=-x\sin x-2\cos x+2, \\ B_{2}&=-5x\sin x-(8-x^{2})\cos x+8, \\ B_{3}&=-(33x-x^{3})\sin x-(48-9x^{2})\cos x+48, \\ B_{4}&=-(279x-14x^{3})\sin x-(384-87x^{2}+x^{4})\cos x+384, \\ B_{5}&=-(2895x-185x^{3}+x^{5})\sin x-(3840-975x^{2}+20x^{4})\cos x+3840, \\ &\ldots, \\ C_{0}&=-\sin x+x, \\ C_{1}&=-3\sin x+x\cos x+2x, \\ C_{2}&=-(15-x^{2})\sin x+7x\cos x+8x, \\ C_{3}&=-(105-12x^{2})\sin x+(57x-x^{3})\cos x+48x, \\ C_{4}&=-(945-141x^{2}+x^{4})\sin x+(561x-18x^{3})\cos x+384x, \\ &\ldots, \\ D_{0}&=\cos x-1+\frac{x^{2}}{2}, \\ D_{1}&=x\sin x+4\cos x+x^{2}-4, \\ D_{2}&=9x\sin x+(24-x^{2})\cos x+4x^{2}-24, \\ D_{3}&=(87x-x^{3})\sin x+(192-15x^{2})\cos x+24x^{2}-192, \\ &\ldots \end{aligned}\]

\NFolio{HM73a}{141}And now, sir, a question of great interest in arithmetic presents itself. Suppose \(x=i\) and write for short
\[h=\frac{\sin i}{i}=\frac{e-e^{-1}}{2},\quad h'=\cos i=\frac{e+e^{-1}}{2}\]
the quantity
\[P_n=U\sin x+V\cos x+W\]
will take the following form,
\[i^{2n+p}(uh+vh'+w)\]
where \(u\) and \(v\) are always integers, while \(w\) may be fractional but also becomes an integer when \(n\) increases beyond a certain bound. Indeed, we have
\[W=-(-1)^{\frac{1}{2}p}\sum\frac{(p-k)(p-k+2)\ldots(p-k+2n-2)(-1)^{\frac{1}{2}k}x^k}{1\cdot 2\cdot 3\ldots k}\]
taking \(k=0,\penalty300  2,\penalty300  4,\penalty300  \ldots,\penalty300  p-2\) if \(p\) is even, and
\[W=-(-1)^{\frac{p-1}{2}}\sum\frac{(p-k)(p-k+2)\ldots(p-k+2n-2)(-1)^{\frac{k-1}{2}}x^k}{1\cdot 2\cdot 3\ldots k}\]
taking \(k=1,\penalty300  3,\penalty300  5,\penalty300  \ldots,\penalty300  p-2\) if \(p\) is odd. Now in either case the coefficient
\[\frac{(p-k)(p-k+2)\ldots(p-k+2n-2)}{1\cdot 2\cdot 3\ldots k}\]
plainly becomes an integer in the end. Will the various systems of numbers
\[x=u,\quad y=v,\quad z=w\]
then give minima of the linear function \(xh+yh'+z\)?

You know Dirichlet's memorable discovery concerning the minima of linear functions in any number of indeterminates. It seems to me, if I may say so, as important for arithmetic as the theory of elliptic functions is for analysis. But while continued fractions are in everyday use, it is still all but impossible to apply Dirichlet's theorems numerically, and I admit that in this respect I have as yet done very little to advance the question by deducing these theorems from the study of \NFolio{HM73a}{142}quadratic forms. For the moment, however, I will look at the matter from my own point of view and consider the minima of the form
\[f=(xh+yh'+z)^2+\frac{x^2}{\alpha}+\frac{y^2}{\beta}\]
where \(\alpha\) and \(\beta\) are positive and the invariant is \(D=\frac{1}{\alpha\beta}\). These minima satisfy the condition \(f\leqq\sqrt[3]{2D}\). Now the product \((hx+h'y+z)^2\frac{x^2}{\alpha}\frac{y^2}{\beta}\) has the maximum \(\left(\frac{f}{3}\right)^3\), which gives the following relation independent of \(\alpha\) and \(\beta\), namely
\[(hx+h'y+z)xy<\sqrt{\frac{2}{27}}.\]

On applying this criterion to the numbers given by the quantities \(B_n\), we see at once that they cannot serve. But in the series that follow I find
\[\begin{aligned} iC_2&=16h-7h'-8=\frac{1}{3\cdot 5\cdot 6\cdot 7}+\ldots, \\ D_2&=-9h+25h'-28=\frac{1}{3\cdot 5\cdot 6\cdot 7\cdot 8}+\ldots, \\ D_3&=-88h+207h'-216=-\frac{1}{3\cdot 5\cdot 7\cdot 8\cdot 9\cdot 10}-\ldots, \\ iE_3&=-333h+124h'+200=\frac{1}{3\cdot 5\cdot 7\cdot 8\cdot 9\cdot 10\cdot 11}+\ldots, \\ F_3&=166h-501h'+578=\frac{1}{3\cdot 5\cdot 7\cdot 8\cdot 9\cdot 10\cdot 11\cdot 12}+\ldots, \\ F_4&=2327h-6136h'+6736=-\frac{1}{3\cdot 5\cdot 7\cdot 9\cdot 10\cdot 11\cdot 12\cdot 13\cdot 14}-\ldots, \\ \hdotsfor{2}, \end{aligned}\]
and you see that the condition is fully satisfied, for in the last case the calculation by logarithms gives
\[\frac{2327\cdot 6136}{3\cdot 5\cdot 7\cdot 9\cdot 10\cdot 11\cdot 12\cdot 13\cdot 14}=0,06006.\]

But I return to algebra to consider the approximate rational expressions for \(\sin x\) and \(\cos x\) given by two equations such as
\[A_n=0,\quad B_n=0\]
\NFolio{HM73a}{143}or again
\[B_n=0,\quad C_n=0;\quad C_n=0,\quad D_n=0,\quad \ldots.\]
In the first case, for instance, we find for \(n=1, 2, 3\) the values
\[\begin{aligned} \sin x&=\frac{2x}{2+x^2}=\frac{24x}{24+4x^2+x^4}=\frac{720x-48x^3}{720+72x^2+6x^4+x^6}, \\ \cos x&=\frac{2}{2+x^2}=\frac{24-8x^2}{24+4x^2+x^4}=\frac{720-288x^2}{720+72x^2+6x^4+x^6}, \end{aligned}\]
and in general it is easy to see that they will be of the form
\[\cos x=\frac{S}{R},\quad \sin x=\frac{T}{R}\]
where \(R\), \(S\) and \(T\) are polynomials, the first two containing only even powers of the variable and the third only odd powers. I first deduce from the given relations
\[\cos x+i\sin x=\frac{S+iT}{R}\]
and I observe that if we change \(x\) to \(-ix\), we arrive at an entirely real expression for the exponential \(e^x\) as a fraction whose denominator contains only even powers. Taking this simpler view, I notice that if we put
\[\Phi(x)=a_0+a_1x^2+a_2x^4+\ldots+a_nx^{2n}\]
we can in general choose the coefficients \(a_0\), \(a_1\), \(\ldots\) so that the product \(e^x\Phi(x)\), arranged in ascending powers of \(x\), lacks the \(n\) terms in \(x^{n+p+1}\), \(x^{n+p+2}\), \(\ldots\), \(x^{2n+p}\) and is of the form
\[e^x\Phi(x)=\Pi(x)+\varepsilon x^{2n+p+1}+\varepsilon'x^{2n+p+2}+\ldots.\]
It follows that if we put
\[\Pi_1(x)=\Pi(-x)\]
we will have, up to terms of order \(2n+p+1\),
\[e^x=\frac{\Pi(x)}{\Phi(x)},\quad e^{-x}=\frac{\Pi_1(x)}{\Phi(x)}\]
\NFolio{HM73a}{144}and we need only change \(x\) to \(ix\) to recover in real form the expressions I first had in view,
\[\cos x=\frac{S}{R},\quad \sin x=\frac{T}{R}.\]

Now it seems to me that we must study these polynomials \(\Phi(x)\) and \(\Pi(x)\) if we are to go more deeply into the difficult question of arithmetic I have barely touched on. Here is how to find them.

I apply the formula
\[\int F(t)e^{-tx}dt=-e^{-tx}\mathfrak{F}(t)\]
where \(F(t)\) is a polynomial and \(\mathfrak{F}\) denotes the quantity
\[\mathfrak{F}(t)=\frac{F(t)}{x}+\frac{F'(t)}{x^2}+\frac{F''(t)}{x^3}+\ldots\]
to the definite integral \(\int_0^1 t^n(1-t^2)^p e^{-tx}dt\). To evaluate it I observe that the relation
\[\int_0^1 F(t)e^{-tx}dt=\mathfrak{F}(0)-e^{-x}\mathfrak{F}(1)\]
displays two terms, the first of which we calculate by means of the expansion
\[F(t)=t^n(1-t^2)^p=t^n-\frac{p}{1}t^{n+2}+\frac{p(p-1)}{1\cdot 2}t^{n+4}-\ldots+(-1)^p t^{n+2p}\]
which gives the values of the derivatives of \(F(t)\) for \(t=0\). We thus have at once
\[\begin{aligned} \mathfrak{F}(0)=&\frac{1\cdot 2\cdot 3\ldots n}{x^{n+1}}-\frac{p}{1}\frac{1\cdot 2\cdot 3\ldots n+2}{x^{n+3}}+\ldots \\ &+(-1)^p\frac{1\cdot 2\cdot 3\ldots n+2p}{x^{n+2p+1}}=\frac{1\cdot 2\cdot 3\ldots n}{x^{n+2p+1}}\Phi(x), \end{aligned}\]
on putting
\[\begin{aligned} \Phi(x)=&x^{2p}-\frac{p}{1}(n+1)(n+2)x^{2p-2} \\ &+\frac{p(p-1)}{1\cdot 2}(n+1)(n+2)(n+3)(n+4)x^{2p-4}-\ldots. \end{aligned}\]

\NFolio{HM73a}{145}Next let \(t=1+h\). To find the derivatives of \(F(t)\) for \(t=1\), we expand the following quantity in powers of \(h\),
\[F(1+h)=(-1)^p h^p(1+h)^n(2+h)^p.\]
Put
\[(1+h)^n(2+h)^p=A+Bh+Ch^2+\ldots+h^{n+p}\]
and we will similarly deduce
\[\mathfrak{F}(1)=\frac{(-1)^p\cdot 1\cdot 2\cdot 3\ldots p}{x^{n+2p+1}}\Pi(x)\]
writing for short
\[\Pi(x)=Ax^{n+p}+pBx^{n+p-1}+p(p+1)Cx^{n+p-2}+\ldots.\]

Now the integral \(\int_0^1 t^n(1-t^2)^p e^{-tx}dt\) can obviously be expanded in the form \(\varepsilon+\varepsilon_1x+\varepsilon_2x^2+\ldots\). With this observation the relation at which we arrive, namely
\[\frac{1\cdot 2\cdot 3\ldots n}{x^{n+2p+1}}\Phi(x)-e^{-x}\frac{(-1)^p\cdot 1\cdot 2\cdot 3\ldots p}{x^{n+2p+1}}\Pi(x)=\varepsilon+\varepsilon_1x+\varepsilon_2x^2+\ldots\]
readily gives
\[e^x\Phi(x)-(-1)^p\frac{1\cdot 2\cdot 3\ldots p}{1\cdot 2\cdot 3\ldots n}\Pi(x)=\varepsilon'x^{n+2p+1}+\varepsilon''x^{n+2p+2}+\ldots.\]

We have thus found the polynomials we sought in the general case, but so far I have made no close study of them. I have only observed that the definite integral \(\int_0^1 t^n(1-t^2)^p e^{-tx}dt\) and these two others
\[\int_0^{-1}t^n(1-t^2)^p e^{-tx}dt,\quad \int_0^{\infty}t^n(1-t^2)^p e^{-tx}dt\]
satisfy the linear equation of the third order
\[x\frac{d^3y}{dx^3}+(n+2p+3)\frac{d^2y}{dx^2}-x\frac{dy}{dx}-(n+1)y=0.\]

\selectlanguage{english}\frenchspacing
\UnitStart{15}{No. 15}{15. Letter to Borchardt (1873)}
\Source{\emph{J.~reine angew.\ Math.} 76 (1873), pp.~342--344; \emph{\OE uvres}~III, pp.~146--149}
\PaperTitle{\NFolio{HM73a}{146}Extract from a Letter from Mr. Ch. Hermite to Mr. Borchardt on Some Algebraic Approximations.}
\Center{\emph{Journal de Crelle}, vol. 76, pp. 342--344, 1873.}
\(\ldots\) I will not venture to look for a proof of the transcendence of the number \(\pi\). Let others try their hand at it. No one will be happier than I at their success, but take my word for it, my dear friend, it will cost them some effort all the same. All I can do is repeat what Lambert has already done, only in a different way, by means of the equality
\[A_n=U\sin x+V\cos x=\frac{x^{2n+1}}{2\cdot 4\ldots 2n}\int_0^1(1-z^2)^n\cos xz\,dz\]
where \(A_n\), \(U\) and \(V\) denote the same quantities as in my letter to Mr. Gordan. You know that \(U\) is a polynomial in \(x^2\) with integral coefficients, of degree \(\frac{n}{2}\) or \(\frac{n-1}{2}\) according as \(n\) is even or odd. It follows in the first case, for instance, that for \(x=\frac{\pi}{2}\), if we suppose \(\frac{\pi^2}{4}\) to be a fraction \(\frac{b}{a}\), we will have
\[U=\frac{N}{a^{\frac{1}{2}n}}\]
\NFolio{HM73a}{147}where \(N\) is an integer, and the relation we started with gives
\[\frac{N}{a^{\frac{1}{2}n}}=\frac{\left(\frac{b}{a}\right)^{\frac{1}{2}}\left(\frac{b}{a}\right)^n}{2\cdot 4\ldots 2n}\int_0^1(1-z^2)^n\cos\frac{\pi z}{2}dz\]
or
\[N=\frac{\left(\frac{b}{a}\right)^{\frac{1}{2}}\left(\frac{b}{\sqrt{a}}\right)^n}{2\cdot 4\ldots 2n}\int_0^1(1-z^2)^n\cos\frac{\pi z}{2}dz.\]
Now the impossibility is at once apparent, since as \(n\) increases the right-hand side becomes smaller than any given quantity, yet can never vanish, while the left-hand side is an integer.

Here is another consequence of expressing \(A_n\) by a definite integral. From it we readily deduce the quantities
\[B_n=\int_0^x A_n dx,\quad C_n=\int_0^x B_n dx,\quad \ldots\]
in the form of double integrals by using the elementary formulas
\[\begin{aligned} \int_0^x dx\int_0^x f(x)dx&=\int_0^x(x-z)f(z)dz=x^2\int_0^1(1-\lambda)f(\lambda x)d\lambda, \\ \int_0^x dx\int_0^x dx\int_0^x f(x)dx&=\int_0^x\frac{(x-z)^2}{1\cdot 2}f(z)dz \\ &=\frac{x^3}{1\cdot 2}\int_0^1(1-\lambda)^2f(\lambda x)d\lambda, \\ \hdotsfor{2}, \end{aligned}\]
and we thus find
\[P_n=\frac{x^{2n+p+1}}{1\cdot 2\ldots p-1\cdot 2\cdot 4\ldots 2n}\int_0^1\int_0^1(1-\lambda^2)^n(1-\lambda_1)^{p-1}\lambda_1^{2n+1}\cos\lambda\lambda_1x\,d\lambda\,d\lambda_1.\]

But to take a more general view, suppose we have determined the \(i\) polynomials \(\Phi_m(x)\), \(\Phi_n(x)\), \(\ldots\), \(\Phi_r(x)\) of degrees \(m\), \(n\), \(\ldots\), \(r\) so that when we expand the function
\[f(x)=e^{\alpha x}\Phi_m(x)+e^{\beta x}\Phi_n(x)+\ldots+\Phi_r(x)\]
\NFolio{HM73a}{148}in ascending powers of the variable we begin with a term in \(x^{m+n+\ldots+r+i-1}\), the highest possible power. If we multiply by a further exponential \(e^{\omega x}\) and form the sequence of quantities
\[\begin{gathered} f_1(x)=\int_0^x e^{\omega x}f(x)dx,\quad f_2(x)=\int_0^x f_1(x)dx,\quad \ldots, \\ f_{s+1}(x)=\int_0^x f_s(x)dx, \end{gathered}\]
it is clear that the last will be of the following form,
\[f_{s+1}(x)=e^{(\alpha+\omega)x}\Psi_m(x)+e^{(\beta+\omega)x}\Psi_n(x)+\ldots+e^{\omega x}\Psi_r(x)+\Psi_s(x)\]
where \(\Psi_m(x)\), \(\Psi_n(x)\), \(\ldots\), \(\Psi_s(x)\) will be polynomials of degrees \(m\), \(n\), \(\ldots\), \(s\), and that its expansion will begin with a term of degree \(m+n+\ldots+s+i\). We readily conclude that if we put
\[\begin{aligned} \Theta(\lambda_1,\lambda_2,\ldots,\lambda_i)&=(1-\lambda_1)^n(1-\lambda_2)^p\ldots(1-\lambda_i)^s\lambda_1^m\lambda_2^{m+n+1}\ldots\lambda_i^{m+n+\ldots+r+i-1} \\ \Lambda&=(\alpha-\beta)\lambda_1\lambda_2\ldots\lambda_i+(\beta-\gamma)\lambda_2\lambda_3\ldots\lambda_i+(\gamma-\delta)\lambda_3\lambda_4\ldots\lambda_i+\ldots+\omega\lambda_i \end{aligned}\]
we will have the relation
\[\begin{aligned} &\int_0^1\int_0^1\cdots\int_0^1\Theta(\lambda_1,\lambda_2,\ldots,\lambda_i)e^{\Lambda x}d\lambda_1d\lambda_2\ldots d\lambda_i \\ &\quad=\frac{e^{\alpha x}\Theta_m(x)+e^{\beta x}\Theta_n(x)+\ldots+e^{\omega x}\Theta_r(x)+\Theta_s(x)}{x^{m+n+\ldots+s+i}}, \end{aligned}\]
where \(\Theta_m(x)\), \(\Theta_n(x)\), \(\ldots\), \(\Theta_s(x)\) are polynomials of degrees \(m\), \(n\), \(\ldots\), \(s\). Thus a multiple integral defines the system of polynomials of given degrees that give the closest approximation to the linear function formed from the exponentials \(e^{\alpha x}\), \(e^{\beta x}\), \(\ldots\), \(e^{\omega x}\).

In the course of these investigations one question of arithmetic has occupied me a great deal. If for an integral value of \(x\) we take the continued fraction
\[\frac{e^x-1}{e^x+1}=\frac{x}{2+\frac{x^2}{6+\ddots}}\]
must there not be something distinctive about the \NFolio{HM73a}{149}equivalent ordinary continued fraction in which the numerators of the component fractions are all unity? I had thought that at least at intervals the partial quotients would grow larger, and this is borne out to some extent by the following result, which I owe to the kindness of Mr. Forestier. Let \(x=3\) and put
\[\frac{e^3-1}{e^3+1}=\frac{1}{q+\frac{1}{q'+\frac{1}{q''+\ddots}}}\]
The sequence of integers \(q\), \(q'\), \(q''\), \(\ldots\) is
\[1, 8, 1, 16, 2, 1, 1, 2, 4, 1, 2, 11, 2, 1, 2, 36, 1, 8, 4, 17, 9, 1, 1, 1, 1, 1, 2, 3, 90, \ldots.\]

Unfortunately the calculations are so long and so laborious that we cannot hope to discover any law by induction \Fn{After checking his calculation twice, Mr. Bourget found the following sequence, which differs from the one in the text: 1, 9, 1, 1, 5, 2, 1, 8, 1, 1, 12, 2, 1, 7, 1, 3, 8, 4, 6, 1, 1, 6, 1, 1, 1, 1, 1, 2, 1, 2, 1, 1, \(\ldots\). E. P.}.

\selectlanguage{english}\frenchspacing
\UnitStart{16}{No. 16}{16. Exponential function (1873)}
\Source{\emph{C.~R.\ Acad.\ Sci.\ Paris} 77 (1873), pp.~18--24, 74--79, 226--233 and 285--293; \emph{\OE uvres}~III, pp.~150--181}
\PaperTitle{\NFolio{HM73b}{150}On the Exponential Function.}
\Center{\emph{Comptes rendus de l'Académie des Sciences}, vol. LXXVII, 1873, pp. 18--24, 74--79, 226--233, 285--293.}
I. Given any number of numerical quantities \(\alpha_1\), \(\alpha_2\), \(\ldots\), \(\alpha_n\), we know we can approximate them simultaneously by fractions with the same denominator in such a way that we have
\[\begin{aligned} \alpha_1&=\frac{A_1}{A}+\frac{\delta_1}{A\sqrt[n]{A}}, \\ \alpha_2&=\frac{A_2}{A}+\frac{\delta_2}{A\sqrt[n]{A}}, \\ \hdotsfor{2}, \\ \alpha_n&=\frac{A_n}{A}+\frac{\delta_n}{A\sqrt[n]{A}}, \end{aligned}\]
where \(\delta_1\), \(\delta_2\), \(\ldots\), \(\delta_n\) cannot exceed a bound that depends only on \(n\). This, as we see, extends the mode of approximation given by the theory of continued fractions, which would correspond to the simplest case, \(n=1\). Now we may seek a similar generalization of the theory of algebraic continued fractions by looking for approximate expressions for \(n\) functions \(\varphi_1(x)\), \(\varphi_2(x)\), \(\ldots\), \(\varphi_n(x)\) in terms of rational fractions \(\frac{\Phi_1(x)}{\Phi(x)}\), \(\frac{\Phi_2(x)}{\Phi(x)}\), \(\ldots\), \(\frac{\Phi_n(x)}{\Phi(x)}\), such that the expansions in series in ascending powers of the variable agree up to a given power \(x^M\). A first result in this direction presents itself at once. Suppose that the \NFolio{HM73b}{151}functions \(\varphi_1(x)\), \(\varphi_2(x)\), \(\ldots\), \(\varphi_n(x)\) can all be expanded in series of the form \(\alpha+\beta x+\gamma x^2+\ldots\) and put
\[\Phi(x)=Ax^m+Bx^{m-1}+\ldots+Kx+L.\]
In general we will be able to choose the coefficients \(A\), \(B\), \(\ldots\), \(L\) so as to make the following terms vanish in the \(n\) products \(\varphi_i(x)\Phi(x)\), namely those in
\[x^M,\quad x^{M-1},\quad \ldots,\quad x^{M-\mu_i+1}\]
where \(\mu_i\) is an arbitrary integer. We will thus set up precisely \(\mu_i\) homogeneous equations of the first degree and shall have
\[\varphi_i(x)\Phi(x)=\Phi_i(x)+\varepsilon_1x^{M+1}+\varepsilon_2x^{M+2}+\ldots\]
where \(\varepsilon_1\), \(\varepsilon_2\), \(\ldots\) are constants and \(\Phi_i(x)\) is a polynomial of degree \(M-\mu_i\). Now this relation gives
\[\varphi_i(x)=\frac{\Phi_i(x)}{\Phi(x)}+\frac{\varepsilon_1x^{M+1}+\varepsilon_2x^{M+2}+\ldots}{\Phi(x)}\]
so we see that the expansions in series of the rational fraction and the function will indeed agree through the terms in \(x^M\). And since the total number of equations we have set up is \(\mu_1+\mu_2+\ldots+\mu_n\), we need impose only the one condition
\[\mu_1+\mu_2+\ldots+\mu_n=m\]
on the integers \(\mu_i\), which until now have been quite arbitrary. This very simple consideration was the starting point of the study of the exponential function that I am about to present. I propose to apply it to the quantities
\[\varphi_1(x)=e^{ax},\quad \varphi_2(x)=e^{bx},\quad \ldots,\quad \varphi_n(x)=e^{hx}.\]

II. Let \(M-m=\mu\) for short. With the constants \(a\), \(b\), \(\ldots\), \(h\) I form the polynomial
\[F(z)=z^{\mu}(z-a)^{\mu_1}(z-b)^{\mu_2}\ldots(z-h)^{\mu_n}\]
of degree \(\mu+\mu_1+\ldots+\mu_n=M\) and consider the \(n\) definite integrals
\[\int_0^a e^{-zx}F(z)dz,\quad \int_0^b e^{-zx}F(z)dz,\quad \ldots,\quad \int_0^h e^{-zx}F(z)dz\]
\NFolio{HM73b}{152}which are easy to find in explicit form. Indeed, putting
\[\mathcal{F}(z)=\frac{F(z)}{x}+\frac{F'(z)}{x^2}+\ldots+\frac{F^{(M)}(z)}{x^{M+1}}\]
we will have
\[\int e^{-zx}F(z)dz=-e^{-zx}\mathcal{F}(z)\]
and consequently
\[\begin{aligned} &\int_0^a e^{-zx}F(z)dz=\mathcal{F}(0)-e^{-ax}\mathcal{F}(a), \\ &\int_0^b e^{-zx}F(z)dz=\mathcal{F}(0)-e^{-bx}\mathcal{F}(b), \\ &\hdotsfor{1} \end{aligned}\]
Now the expression for \(\mathcal{F}(z)\) gives us at once the various quantities \(\mathcal{F}(0)\), \(\mathcal{F}(a)\), \(\mathcal{F}(b)\), \(\ldots\) as polynomials in ascending powers of \(\frac{1}{x}\), and if we observe that we have
\[F(0)=0,\quad F'(0)=0,\quad \ldots,\quad F^{(\mu-1)}(0)=0\]
and then in succession
\[\begin{array}{llll} F(a)=0, & F'(a)=0, & \ldots, & F^{(\mu_1-1)}(a)=0, \\ F(b)=0, & F'(b)=0, & \ldots, & F^{(\mu_2-1)}(b)=0, \\ \hdotsfor{4}, \end{array}\]
we will deduce the following results
\[\mathcal{F}(0)=\frac{\Phi(x)}{x^{M+1}},\quad \mathcal{F}(a)=\frac{\Phi_1(x)}{x^{M+1}},\quad \ldots,\quad \mathcal{F}(h)=\frac{\Phi_n(x)}{x^{M+1}}\]
where the polynomial \(\Phi(x)\) is of degree \(M-\mu=m\) and the others \(\Phi_1(x)\), \(\Phi_2(x)\), \(\ldots\), \(\Phi_n(x)\) of degrees \(M-\mu_1\), \(M-\mu_2\), \(\ldots\), \(M-\mu_n\). With this notation we will write
\[\begin{aligned} e^{ax}\Phi(x)-\Phi_1(x)&=x^{M+1}e^{ax}\int_0^a e^{-zx}F(z)dz, \\ e^{bx}\Phi(x)-\Phi_2(x)&=x^{M+1}e^{bx}\int_0^b e^{-zx}F(z)dz, \\ \hdotsfor{2}, \\ e^{hx}\Phi(x)-\Phi_n(x)&=x^{M+1}e^{hx}\int_0^h e^{-zx}F(z)dz; \end{aligned}\]
\NFolio{HM73b}{153}now since the definite integrals expand in series of the form \(\alpha+\beta x+\gamma x^2+\ldots\), we see that the conditions we laid down above to define the new mode of approximation of functions are all satisfied. We have thus found in full generality the system of rational fractions \(\frac{\Phi_1(x)}{\Phi(x)}\), \(\frac{\Phi_2(x)}{\Phi(x)}\), \(\ldots\), \(\frac{\Phi_n(x)}{\Phi(x)}\) with the same denominator which represent the functions \(e^{ax}\), \(e^{bx}\), \(\ldots\), \(e^{hx}\) up to terms of order \(x^{M+1}\).

III. As an application let \(n=1\) and suppose further that \(\mu=\mu_1=m\), which gives
\[M=2m,\quad F(z)=z^m(z-1)^m\]
the binomial expansion
\[F(z)=z^{2m}-\frac{m}{1}z^{2m-1}+\frac{m(m-1)}{1\cdot 2}z^{2m-2}-\ldots+(-1)^m z^m\]
gives us at once the derivatives of \(F(z)\) for \(z=0\), and we find
\[\frac{F^{(2m-k)}(0)}{1\cdot 2\cdot 3\ldots 2m-k}=\frac{m(m-1)\ldots(m-k+1)}{1\cdot 2\cdot 3\ldots k}(-1)^k\]
whence in turn
\[\begin{aligned} \frac{\Phi(x)}{1\cdot 2\cdot 3\ldots m}=&2m(2m-1)\ldots(m+1)-(2m-1)(2m-2)\ldots(m+1)\frac{m}{1}x \\ &+(2m-2)(2m-3)\ldots(m+1)\frac{m(m-1)}{1\cdot 2}x^2-\ldots+(-1)^m x^m. \end{aligned}\]

Next, to find the values of the derivatives when \(z=1\), we will put \(z=1+h\) so as to expand the polynomial \(F(1+h)=h^m(h+1)^m\) in powers of \(h\). Now since the coefficients we found before recur apart from the sign, we see that we will have
\[\Phi_1(x)=\Phi(-x).\]

These results lead us to introduce, in place of \(\Phi(x)\) and \(\Phi_1(x)\), the polynomials
\[\Pi(x)=\frac{\Phi(x)}{1\cdot 2\cdot 3\ldots m},\quad \Pi_1(x)=\frac{\Phi_1(x)}{1\cdot 2\cdot 3\ldots m}\]
\NFolio{HM73b}{154}whose coefficients are integers. We will thus have
\[\begin{aligned} e^x\Pi(x)-\Pi_1(x)&=\frac{x^{2m+1}}{1\cdot 2\cdot 3\ldots m}e^x\int_0^1 e^{-zx}z^m(z-1)^m dz \\ &=(-1)^m\frac{x^{2m+1}}{1\cdot 2\cdot 3\ldots m}\int_0^1 e^{x(1-z)}z^m(1-z)^m dz, \end{aligned}\]
and we see plainly that for \(m\) large enough the left-hand side can become smaller than any given quantity. Indeed, we know that the factor \(\frac{x^{2m+1}}{1\cdot 2\cdot 3\ldots m}\) has zero for its limit, and so does the integral, since the quantity \(z^m(1-z)^m\) is always less than its maximum \(\left(\frac{1}{2}\right)^m\), which decreases indefinitely as \(m\) increases. It follows that if \(x\) is an integer, the exponential \(e^x\) cannot have a rational value. For if we put \(e^x=\frac{b}{a}\), we arrive, on clearing the denominator, at the equality
\[b\Pi(x)-a\Pi_1(x)=(-1)^m\frac{ax^{2m+1}}{1\cdot 2\cdot 3\ldots m}\int_0^1 e^{x(1-z)}z^m(1-z)^m dz\]
whose right-hand side can become smaller than any given magnitude without ever vanishing, while the left-hand side is an integer. To Lambert we owe this proposition and also the only proof so far found of the irrationality of the ratio of the circumference to the diameter and of its square. He drew these important results from the continued fraction
\[\frac{e^x-e^{-x}}{e^x+e^{-x}}=\frac{x}{1+\frac{x^2}{3+\frac{x^2}{5+\ldots}}}\]
which we will reach later. Leaving the ratio of the circumference to the diameter entirely aside, I will now try to go further with the number \(e\) by proving the impossibility of a relation of the form
\[N+e^aN_1+e^bN_2+\ldots+e^hN_n=0\]
\NFolio{HM73b}{155}where \(a\), \(b\), \(\ldots\), \(h\) are integers, as are the coefficients \(N\), \(N_1\), \(\ldots\), \(N_n\).

IV. To this end I choose from the various systems of rational fractions \(\frac{\Phi_1(x)}{\Phi(x)}\), \(\frac{\Phi_2(x)}{\Phi(x)}\), \(\ldots\), \(\frac{\Phi_n(x)}{\Phi(x)}\) the one we find by taking \(\mu=\mu_1=\ldots=\mu_n\), which gives
\[m=n\mu,\quad M=(n+1)\mu\quad \text{ and }\quad F(z)=f^{\mu}(z)\]
on putting
\[f(z)=z(z-a)(z-b)\ldots(z-h).\]
Let us then put, as before,
\[\begin{gathered} \Pi(x)=\frac{\Phi(x)}{1\cdot 2\cdot 3\ldots\mu},\quad \Pi_1(x)=\frac{\Phi_1(x)}{1\cdot 2\cdot 3\ldots\mu},\quad \ldots, \\ \Pi_n(x)=\frac{\Phi_n(x)}{1\cdot 2\cdot 3\ldots\mu}; \end{gathered}\]
these new polynomials will again have integral coefficients and will lead to the following relations:
\[\EqKey{en-eq-775-A}\left\{\begin{aligned} e^{ax}\Pi(x)-\Pi_1(x)&=\varepsilon_1, \\ e^{bx}\Pi(x)-\Pi_2(x)&=\varepsilon_2, \\ \hdotsfor{2}, \\ e^{hx}\Pi(x)-\Pi_n(x)&=\varepsilon_n, \end{aligned}\right. \tag{A}\]
where for brevity we write
\[\begin{aligned} \varepsilon_1&=\frac{x^{M+1}e^{ax}}{1\cdot 2\cdot 3\ldots\mu}\int_0^a e^{-zx}F(z)dz=\int_0^a e^{x(a-z)}\frac{f^{\mu}(z)x^{(n+1)\mu+1}}{1\cdot 2\cdot 3\ldots\mu}dz, \\ \varepsilon_2&=\frac{x^{M+1}e^{bx}}{1\cdot 2\cdot 3\ldots\mu}\int_0^b e^{-zx}F(z)dz=\int_0^b e^{x(b-z)}\frac{f^{\mu}(z)x^{(n+1)\mu+1}}{1\cdot 2\cdot 3\ldots\mu}dz, \\ \hdotsfor{2} \end{aligned}\]

This being so, I observe first that for \(\mu\) large enough \(\varepsilon_1\), \(\varepsilon_2\), \(\ldots\) become smaller than any given quantity. For since the polynomial \(f(z)\) never exceeds a certain bound \(\lambda\) in the interval through which the variable runs, the factor \(\frac{f^{\mu}(z)x^{(n+1)\mu+1}}{1\cdot 2\cdot 3\ldots\mu}\) which multiplies the exponential under the integral sign is always less than the quantity \(\frac{(\lambda x^{n+1})^{\mu}x}{1\cdot 2\cdot 3\ldots\mu}\), which has zero for its limit.

\NFolio{HM73b}{156}I now put \(x=1\) in equations \Go{en-eq-775-A}{(A)} and denote by \(P_i\) the corresponding value of \(\Pi_i(x)\), which will be an integer on the assumption we have made about \(a\), \(b\), \(\ldots\), \(h\). The equations become
\[\begin{aligned} e^aP-P_1&=\varepsilon_1, \\ e^bP-P_2&=\varepsilon_2, \\ \hdotsfor{2}, \\ e^hP-P_n&=\varepsilon_n, \end{aligned}\]
and the supposed relation
\[N+e^aN_1+e^bN_2+\ldots+e^hN_n=0\]
readily gives this one,
\[NP+N_1P_1+\ldots+N_nP_n=-(N_1\varepsilon_1+N_2\varepsilon_2+\ldots+N_n\varepsilon_n)\]
whose left-hand side is necessarily an integer, while the right-hand side, by what we have proved about \(\varepsilon_1\), \(\varepsilon_2\), \(\ldots\), can become smaller than any given magnitude as \(\mu\) increases. Thus for some value of \(\mu\) and for all greater values we must have
\[NP+N_1P_1+\ldots+N_nP_n=0.\]

Suppose, accordingly, that as \(\mu\) takes in turn the values \(\mu+1\), \(\mu+2\), \(\ldots\), \(\mu+n\), \(P_i\) becomes \(P_i'\), \(P_i''\), \(\ldots\), \(P_i^{(n)}\). We will likewise have
\[\begin{array}{llll} NP' & +N_1P_1' & +\ldots+N_nP_n' & =0, \\ NP'' & +N_1P_1'' & +\ldots+N_nP_n'' & =0, \\ \hdotsfor{4}, \\ NP^{(n)} & +N_1P_1^{(n)} & +\ldots+N_nP_n^{(n)} & =0. \end{array}\]
These relations entail the following condition:
\[\begin{vmatrix} P & P_1 & \ldots & P_n \\ P' & P_1' & \ldots & P_n' \\ P'' & P_1'' & \ldots & P_n'' \\ \vdots & \vdots & \vdots & \vdots \\ P^{(n)} & P_1^{(n)} & \ldots & P_n^{(n)} \end{vmatrix}=0.\]
Thus by proving that this determinant differs from zero we \NFolio{HM73b}{157}shall prove the impossibility of the assumed relation
\[N+e^aN_1+e^bN_2+\ldots+e^hN_n=0.\]

To this end I observe that we can replace the terms of each horizontal row by linear combinations of the same kind for all the rows. I will show what they are by taking the first row, for example. We replace \(P\), \(P_1\), \(P_2\), \(\ldots\), \(P_{n-1}\), \(P_n\) by \(P-e^{-a}P_1\), \(e^{-a}P_1-e^{-b}P_2\), \(\ldots\), \(e^{-g}P_{n-1}-e^{-h}P_n\), \(e^{-h}P_n\) in that order. It is then easy to see that if we multiply all these quantities by \(1\cdot 2\cdot 3\ldots\mu\), they become precisely the integrals
\[\begin{gathered} \int_0^a e^{-z}f^{\mu}(z)dz,\quad \int_a^b e^{-z}f^{\mu}(z)dz,\quad \ldots, \\ \int_g^h e^{-z}f^{\mu}(z)dz,\quad \int_h^{\infty}e^{-z}f^{\mu}(z)dz. \end{gathered}\]

Now the other rows follow from this one on changing \(\mu\) to \(\mu+1\), \(\mu+2\), \(\ldots\), \(\mu+n\), and the transformed determinant on which we will base our argument is the following:
\[\Delta=\begin{vmatrix} \int_0^a e^{-z}f^{\mu}(z)dz, & \int_a^b e^{-z}f^{\mu}(z)dz, & \ldots, & \int_h^{\infty}e^{-z}f^{\mu}(z)dz \\[9pt] \int_0^a e^{-z}f^{\mu+1}(z)dz, & \int_a^b e^{-z}f^{\mu+1}(z)dz, & \ldots, & \int_h^{\infty}e^{-z}f^{\mu+1}(z)dz \\[9pt] \hdotsfor{4} \\ \int_0^a e^{-z}f^{\mu+n}(z)dz, & \int_a^b e^{-z}f^{\mu+n}(z)dz, & \ldots, & \int_h^{\infty}e^{-z}f^{\mu+n}(z)dz \end{vmatrix}.\]

V. As we saw earlier, we must suppose \(\mu\) to be a large number. This leads us to use Laplace's beautiful method (\emph{De l'intégration par approximation des différentielles qui renferment des facteurs élevés à de grandes puissances} in the \emph{Théorie analytique des Probabilités}, p. 88) to find the asymptotic expression for the integrals
\[\int_0^a e^{-z}f^{\mu}(z)dz,\quad \int_a^b e^{-z}f^{\mu}(z)dz,\quad \ldots,\quad \int_h^{\infty}e^{-z}f^{\mu}(z)dz\]
\NFolio{HM73b}{158}so as to deduce an approximate value of \(\Delta\) whose ratio to the exact value tends to unity as \(\mu\) becomes infinite. To this end I assume that the integers \(a\), \(b\), \(\ldots\), \(h\) are all positive and arranged in increasing order of magnitude, so that in each integral the function \(e^{-z}f^{\mu}(z)\), which vanishes at the limits, has only one maximum in the interval. I will first consider the equation
\[\frac{f'(z)}{f(z)}=\frac{1}{\mu}\]
on which all these maxima depend. Now we know that its roots are real, the first \(z_1\) lying between zero and \(a\), the second \(z_2\) between \(a\) and \(b\), and so on, the largest \(z_{n+1}\) being greater than \(h\). If we look upon them as functions of \(\mu\), it is easy to see that they increase as \(\mu\) increases, and that if we denote by \(p\), \(q\), \(\ldots\), \(s\) the roots of the derived equation \(f'(z)=0\) in increasing order of magnitude, we will have, neglecting \(\frac{1}{\mu^2}\),
\[z_1=p+\frac{1}{\mu}\frac{f(p)}{f''(p)},\quad z_2=q+\frac{1}{\mu}\frac{f(q)}{f''(q)},\quad \ldots,\quad z_n=s+\frac{1}{\mu}\frac{f(s)}{f''(s)}\]
and lastly
\[z_{n+1}=(n+1)\mu+\frac{a+b+\ldots+h}{n+1}\]
since no closer approximation is then necessary. This being so, if for a moment we write
\[\varphi(z)=\frac{f(z)}{\sqrt{f'^2(z)-f(z)f''(z)}}\]
the values we seek will be
\[\begin{gathered} \sqrt{\frac{2\pi}{\mu}}e^{-z_1}f^{\mu}(z_1)\varphi(z_1),\quad \sqrt{\frac{2\pi}{\mu}}e^{-z_2}f^{\mu}(z_2)\varphi(z_2),\quad \ldots, \\ \sqrt{\frac{2\pi}{\mu}}e^{-z_{n+1}}f^{\mu}(z_{n+1})\varphi(z_{n+1}); \end{gathered}\]
but these quantities simplify, as we will see.

To fix our ideas I take the first integral and observe that we have
\[z_1=p+\frac{1}{\mu}\frac{f(p)}{f''(p)}\]
\NFolio{HM73b}{159}where \(p\) satisfies the condition \(f'(p)=0\). It follows that \(f(z_1)=f(p)\) if we neglect only \(\frac{1}{\mu^2}\). Consequently, if we put
\[f(z_1)=f(p)\left(1+\frac{\alpha}{\mu^2}+\frac{\alpha'}{\mu^3}+\ldots\right)\]
and then in the same way
\[\varphi(z_1)=\varphi(p)\left(1+\frac{\beta}{\mu}+\frac{\beta'}{\mu^2}+\ldots\right)\]
we will have first
\[f^{\mu}(z_1)=f^{\mu}(p)\left(1+\frac{\alpha}{\mu}+\ldots\right)\]
and we readily deduce
\[f^{\mu}(z_1)\varphi(z_1)=f^{\mu}(p)\varphi(p)\left(1+\frac{\gamma}{\mu}+\frac{\gamma'}{\mu^2}+\ldots\right).\]

Thus, neglecting only quantities infinitely small in comparison with the term we retain, we can write
\[\int_0^a e^{-z}f^{\mu}(z)dz=\sqrt{\frac{2\pi}{\mu}}e^{-p}f^{\mu}(p)\varphi(p)\]
and similarly we will have
\[\begin{aligned} &\int_a^b e^{-z}f^{\mu}(z)dz=\sqrt{\frac{2\pi}{\mu}}e^{-q}f^{\mu}(q)\varphi(q), \\ &\hdotsfor{1}, \\ &\int_g^h e^{-z}f^{\mu}(z)dz=\sqrt{\frac{2\pi}{\mu}}e^{-s}f^{\mu}(s)\varphi(s). \end{aligned}\]

But the last integral \(\int_h^{\infty}e^{-z}f^{\mu}(z)dz\) has a different analytic form on account of the value \(z_{n+1}=(n+1)\mu\), which becomes infinite with \(\mu\). To evaluate it I will expand the expression
\[\log[e^{-z}f^{\mu}(z)\varphi(z)]\]
in descending powers of the variable, neglecting the terms in \(\frac{1}{z}\), \(\frac{1}{z^2}\), \(\ldots\). This allows us to write
\[\log f(z)=(n+1)\log z,\quad \log\varphi z=\log\frac{z^{n+1}}{\sqrt{(n+1)z^{2n}+\ldots}}=\log\frac{z}{\sqrt{n+1}}\]
\NFolio{HM73b}{160}and consequently
\[\log[e^{-z}f^{\mu}(z)\varphi(z)]=(n\mu+\mu+1)\log z-z-\frac{1}{2}\log(n+1).\]

Once we substitute the value of \(z_{n+1}\), a little simplification gives us, if we write for short
\[\theta(\mu)=(n\mu+\mu+1)\log(n+1)\mu-(n+1)\mu-\frac{1}{2}\log(n+1)\]
this expression, similar to that for Eulerian integrals of the first kind,
\[\int_h^{\infty}e^{-z}f^{\mu}(z)dz=\sqrt{\frac{2\pi}{\mu}}e^{\theta(\mu)}.\]
We will now see how easily the results we have found lead to the value of the determinant \(\Delta\).

VI. I will make a first simplification by dropping the factor \(\sqrt{\frac{2\pi}{\mu+i}}\) from the terms of horizontal row \(i\), then a second by dividing all the terms of each vertical column by the first of them. If for brevity we put
\[P=f(p),\quad Q=f(q),\quad \ldots,\quad S=f(s)\]
the new determinant thus found will obviously be
\[\begin{vmatrix} 1 & 1 & 1 & 1 \\ P & Q & S & e^{\theta(\mu+1)-\theta(\mu)} \\ P^2 & Q^2 & S^2 & e^{\theta(\mu+2)-\theta(\mu)} \\ \vdots & \vdots & \vdots & \vdots \\ P^n & Q^n & S^n & e^{\theta(\mu+n)-\theta(\mu)} \end{vmatrix}.\]

Now we see that \(\mu\) occurs in only one column, whose terms increase in such a way that the last, \(e^{\theta(\mu+n)-\theta(\mu)}\), is infinitely greater than all the others. Indeed, we have
\[\begin{aligned} \theta(\mu+i)&=\theta(\mu)+i\theta'(\mu)+\frac{i^2}{2}\theta''(\mu)+\ldots \\ &=\theta(\mu)+i\left[\frac{1}{\mu}+(n+1)\log(n+1)\mu\right] \\ &\quad+\frac{i^2}{2}\left(-\frac{1}{\mu^2}+\frac{n+1}{\mu}\right)+\ldots, \end{aligned}\]
\NFolio{HM73b}{161}and consequently, neglecting \(\frac{1}{\mu}\), \(\frac{1}{\mu^2}\), \(\ldots\),
\[\theta(\mu+i)-\theta(\mu)=i(n+1)\log(n+1)\mu\]
whence
\[e^{\theta(\mu+i)-\theta(\mu)}=[(n+1)\mu]^{i(n+1)}.\]
If then we retain in the determinant only the term of highest order in \(\mu\), it reduces simply to the expression
\[[(n+1)\mu]^{n(n+1)}\begin{vmatrix} 1 & 1 & 1 \\ P & Q & S \\ P^2 & Q^2 & S^2 \\ \vdots & \vdots & \vdots \\ P^{n-1} & Q^{n-1} & S^{n-1} \end{vmatrix}.\]

It follows that in general we cannot admit that the proposed determinant \(\Delta\) vanishes, for the quantities \(P=f(p)\), \(Q=f(q)\), \(\ldots\), which are the values of one and the same polynomial at the roots \(p\), \(q\), \(\ldots\) of the derived equation \(f'(x)=0\), will, like the roots themselves, be distinct. This is what we had to establish to prove the impossibility of any relation of the form
\[N+e^aN_1+e^bN_2+\ldots+e^hN_n=0\]
and thus arrive at the proof that \emph{the number \(e\) cannot be a root of an algebraic equation of any degree whatever with integral coefficients.}

But another route will lead us to a second, more rigorous proof. Indeed, as we will see, we can extend to the rational fractions
\[\frac{\Phi_1(x)}{\Phi(x)},\quad \frac{\Phi_2(x)}{\Phi(x)},\quad \ldots,\quad \frac{\Phi_n(x)}{\Phi(x)}\]
the rule for forming convergents given by the theory of continued fractions, and so bring out more fully the arithmetic character of a nonalgebraic irrational. Along these lines Mr. Liouville has already found a remarkable theorem, the subject of his paper entitled \emph{Sur des classes très étendues de quantités dont la valeur n'est ni algébrique, ni} \NFolio{HM73b}{162}\emph{même réductible à des irrationnelles algébriques} \Fn{\emph{Comptes rendus}, vol. XVIII, pp. 883 and 910.}, and I will also recall that in the cases of the equation of the second degree and of the equation of the fourth degree without odd powers the illustrious geometer was the first to prove the proposition that is the subject of these investigations [\emph{Note sur l'irrationnalité du nombre \(e\)} (\emph{Journal de Mathématiques}, vol. V, p. 192)]. From the point of view I have taken, here is the first proposition to be proved:

VII. \emph{Let \(F(z)\), \(F_1(z)\), \(\ldots\), \(F_{n+1}(z)\) be the polynomials we derive from the expression}
\[z^{\mu}(z-a)^{\mu_1}(z-b)^{\mu_2}\ldots(z-h)^{\mu_n}\]
\emph{by assigning \(n+2\) different systems of positive integral values to the exponents \(\mu\), \(\mu_1\), \(\ldots\), \(\mu_n\). If, for any one of these polynomials \(F_k(z)\), we denote in general by \(\frac{\Phi_i^k(x)}{\Phi^k(x)}\) the corresponding fractions converging to the exponentials, we can always determine the quantities \(A\), \(B\), \(C\), \(\ldots\), \(L\) by the following equations:}
\[\begin{gathered} A\Phi(x)+B\Phi^1(x)+C\Phi^2(x)+\ldots+L\Phi^{n+1}(x)=0, \\ A\Phi_1(x)+B\Phi_1^1(x)+C\Phi_1^2(x)+\ldots+L\Phi_1^{n+1}(x)=0, \\ \hdotsfor{1}, \\ A\Phi_n(x)+B\Phi_n^1(x)+C\Phi_n^2(x)+\ldots+L\Phi_n^{n+1}(x)=0. \end{gathered}\]

But instead of deducing such relations from the polynomials \(\Phi_i^k(x)\) on the assumption that we know them, our object is to find the relations directly and \emph{a priori.} To this end I will prove that the indefinite integrals
\[\int e^{-zx}F(z)dz,\quad \int e^{-zx}F_1(z)dz,\quad \ldots,\quad \int e^{-zx}F_{n+1}(z)dz\]
satisfy an equation of the form
\[\begin{aligned} \mathcal{A}\int e^{-zx}F(z)dz&+\mathcal{B}\int e^{-zx}F_1(z)dz+\ldots \\ &+\mathcal{L}\int e^{-zx}F_{n+1}(z)dz=e^{-zx}\Theta(z), \end{aligned}\]
\NFolio{HM73b}{163}where the coefficients \(\mathcal{A}\), \(\mathcal{B}\), \(\ldots\), \(\mathcal{L}\) are independent of \(z\) and \(\Theta(z)\) is a polynomial divisible by \(f(z)\). Indeed, if we put
\[\mathcal{F}_k(z)=\frac{F_k(z)}{x}+\frac{F_k'(z)}{x^2}+\frac{F_k''(z)}{x^3}+\ldots\]
we will have
\[\begin{aligned} &\mathcal{A}\int e^{-zx}F(z)dz+\mathcal{B}\int e^{-zx}F_1(z)dz+\ldots+\mathcal{L}\int e^{-zx}F_{n+1}(z)dz \\ &\quad=-e^{-zx}[\mathcal{A}\mathcal{F}(z)+\mathcal{B}\mathcal{F}_1(z)+\ldots+\mathcal{L}\mathcal{F}_{n+1}(z)], \end{aligned}\]
and it is clear that the ratios \(\frac{\mathcal{B}}{\mathcal{A}}\), \(\frac{\mathcal{C}}{\mathcal{A}}\), \(\ldots\), \(\frac{\mathcal{L}}{\mathcal{A}}\) can be determined, and in a single way, by the condition we have supposed, that the polynomial
\[\Theta(z)=-[\mathcal{A}\mathcal{F}(z)+\mathcal{B}\mathcal{F}_1(z)+\ldots+\mathcal{L}\mathcal{F}_{n+1}(z)]\]
have as a factor
\[f(z)=z(z-a)(z-b)\ldots(z-h).\]
Hence, taking the integrals between the limits \(z=0\) and \(z=a\), for example, we will deduce
\[\begin{aligned} \mathcal{A}\int_0^a e^{-zx}F(z)dz&+\mathcal{B}\int_0^a e^{-zx}F_1(z)dz+\ldots \\ &+\mathcal{L}\int_0^a e^{-zx}F_{n+1}(z)dz=0. \end{aligned}\]

If now in the relations
\[\begin{aligned} &\int_0^a e^{-zx}F(z)dz=\frac{e^{ax}\Phi(x)-\Phi_1(x)}{e^{ax}x^{M+1}}, \\ &\int_0^a e^{-zx}F_1(z)dz=\frac{e^{ax}\Phi^1(x)-\Phi_1^1(x)}{e^{ax}x^{M_1+1}}, \\ &\hdotsfor{1} \end{aligned}\]
we equate to zero separately the algebraic term and the coefficient of the exponential \(e^{ax}\) and put for short
\[A=\frac{\mathcal{A}}{x^{M+1}},\quad B=\frac{\mathcal{B}}{x^{M_1+1}},\quad \ldots,\quad L=\frac{\mathcal{L}}{x^{M_{n+1}+1}}\]
\NFolio{HM73b}{164}we will have the following equalities:
\[\begin{gathered} A\Phi(x)+B\Phi^1(x)+\ldots+L\Phi^{n+1}(x)=0, \\ A\Phi_1(x)+B\Phi_1^1(x)+\ldots+L\Phi_1^{n+1}(x)=0. \end{gathered}\]

Similarly, taking \(z=b,\penalty300  c,\penalty300  \ldots,\penalty300  h\) for the upper limits of the integrals, we will have
\[\begin{gathered} A\Phi_2(x)+B\Phi_2^1(x)+\ldots+L\Phi_2^{n+1}(x)=0, \\ \hdotsfor{1}, \\ A\Phi_n(x)+B\Phi_n^1(x)+\ldots+L\Phi_n^{n+1}(x)=0, \end{gathered}\]
and it is easy to see that we may take the coefficients \(A\), \(B\), \(\ldots\), \(L\) to be polynomials in \(x\). The integral
\[\int_0^1 e^{-zx}z^m(z-1)^m dz\]
which occurs in the relation we considered earlier (p. 154),
\[e^x\Pi(x)-\Pi_1(x)=\frac{x^{2m+1}e^x}{1\cdot 2\cdot 3\ldots m}\int_0^1 e^{-zx}z^m(z-1)^m dz\]
will serve as our first example.

VIII. In this easy case, where we have simply
\[f(z)=z(z-1)\]
I will put
\[\Theta(z)=xf^{m+1}(z)+(m+1)f^m(z)f'(z)\]
and start with the following identity:
\[\begin{aligned} \frac{d[e^{-zx}\Theta(z)]}{dz}&=e^{-zx}[\Theta'(z)-x\Theta(z)] \\ &=e^{-zx}[-x^2f^{m+1}(z)+(m+1)f^m(z)f''(z) \\ &\quad+m(m+1)f^{m-1}(z)f'^2(z)], \end{aligned}\]
and I observe that
\[f'^2(z)=4z^2-4z+1=4f(z)+1,\quad f''(z)=2\]
so that we can write it as follows:
\[\begin{aligned} \frac{d[e^{-zx}\Theta(z)]}{dz}&=e^{-zx}[-x^2f^{m+1}(z) \\ &\quad+(2m+1)(2m+2)f^m(z)+m(m+1)f^{m-1}(z)]. \end{aligned}\]

\NFolio{HM73b}{165}On integrating we will therefore have
\[\begin{aligned} e^{-zx}\Theta(z)=&-x^2\int e^{-zx}f^{m+1}(z)dz+(2m+1)(2m+2)\int e^{-zx}f^m(z)dz \\ &+m(m+1)\int e^{-zx}f^{m-1}(z)dz, \end{aligned}\]
and then, if we take \(z=0\) and \(z=1\) as our limits,
\[\begin{aligned} x^2\int_0^1 e^{-zx}f^{m+1}(z)dz=&(2m+1)(2m+2)\int_0^1 e^{-zx}f^m(z)dz \\ &+m(m+1)\int_0^1 e^{-zx}f^{m-1}(z)dz. \end{aligned}\]

Let us now put
\[\varepsilon_m=\frac{x^{2m+1}e^x}{1\cdot 2\ldots m}\int_0^1 e^{-zx}z^m(z-1)^m dz\]
and this relation becomes
\[\varepsilon_{m+1}=(4m+2)\varepsilon_m+x^2\varepsilon_{m-1}.\]
This is the result we wished to reach. Taking \(m=1,\penalty300  2,\penalty300  3,\penalty300  \ldots\) in turn, we deduce the equations
\[\begin{aligned} \varepsilon_2&=6\varepsilon_1+x^2\varepsilon_0, \\ \varepsilon_3&=10\varepsilon_2+x^2\varepsilon_1, \\ \varepsilon_4&=14\varepsilon_3+x^2\varepsilon_2, \\ \hdotsfor{2} \end{aligned}\]
which readily give the continued fraction
\[\frac{\varepsilon_1}{\varepsilon_0}=-\frac{x^2}{6+\frac{x^2}{10+\frac{x^2}{14+\ddots}}}\]
and we need only use the values
\[\begin{aligned} \varepsilon_0&=xe^x\int_0^1 e^{-zx}dz=e^x-1, \\ \varepsilon_1&=x^3e^x\int_0^1 e^{-zx}z(z-1)dz=e^x(2-x)-2-x, \end{aligned}\]
\NFolio{HM73b}{166}from which we deduce
\[\frac{\varepsilon_1}{\varepsilon_0}=2-\frac{e^x+1}{e^x-1}x\]
to recover, apart from changing \(x\) to \(\frac{x}{2}\), Lambert's result \Fn{Mémoire sur quelques propriétés remarquables des quantités transcendantes circulaires et logarithmiques (\emph{Mémoires de l'Académie des Sciences de Berlin}, for the year 1761, p. 265). \emph{See} also Note IV of Legendre's \emph{Éléments de Géométrie}, p. 288.}
\[\frac{e^x-1}{e^x+1}=\frac{x}{2+\frac{x^2}{6+\frac{x^2}{10+\frac{x^2}{14+\ddots}}}}.\]

I now come to the general case. I propose to find an algorithm for calculating the definite integrals
\[\int_0^a e^{-z}f^m(z)dz,\quad \int_0^b e^{-z}f^m(z)dz,\quad \ldots,\quad \int_0^h e^{-z}f^m(z)dz\]
step by step for all values of the integer \(m\), and to give the calculations greater symmetry I will modify our earlier notation as follows. I will put
\[f(z)=(z-z_0)(z-z_1)\ldots(z-z_n)\]
in place of
\[f(z)=z(z-a)(z-b)\ldots(z-h)\]
so as to consider the most general polynomial of degree \(n+1\). Then, denoting by \(Z\) any one of the quantities \(z_1\), \(z_2\), \(\ldots\), \(z_n\), I will argue from the integral
\[\int_{z_0}^Z e^{-z}f^m(z)dz\]
which will obviously give us all those we have in view if we put \(z_0=0\). With this understood, here is the observation that opened the way for me and led me to the method I am about to explain.

\NFolio{HM73b}{167}IX. Integrating both sides of the identity
\[\frac{d[e^{-z}f^m(z)]}{dz}=e^{-z}[mf^{m-1}(z)f'(z)-f^m(z)]\]
we find
\[e^{-z}f^m(z)=m\int e^{-z}f^{m-1}(z)f'(z)dz-\int e^{-z}f^m(z)dz\]
and consequently
\[\int_{z_0}^Z e^{-z}f^m(z)dz=m\int_{z_0}^Z e^{-z}f^{m-1}(z)f'(z)dz\]
or again
\[\begin{aligned} \int_{z_0}^Z e^{-z}f^m(z)dz=&m\int_{z_0}^Z\frac{e^{-z}f^m(z)}{z-z_0}dz \\ &+m\int_{z_0}^Z\frac{e^{-z}f^m(z)}{z-z_1}dz+\ldots+m\int_{z_0}^Z\frac{e^{-z}f^m(z)}{z-z_n}dz, \end{aligned}\]
by the formula
\[\frac{f'(z)}{f(z)}=\frac{1}{z-z_0}+\frac{1}{z-z_1}+\ldots+\frac{1}{z-z_n}.\]

Now it is these new integrals
\[\int_{z_0}^Z\frac{e^{-z}f^m(z)}{z-z_0}dz,\quad \int_{z_0}^Z\frac{e^{-z}f^m(z)}{z-z_1}dz,\quad \ldots,\quad \int_{z_0}^Z\frac{e^{-z}f^m(z)}{z-z_n}dz\]
that give rise to a system of recurrence relations of the form
\[\begin{aligned} \int_{z_0}^Z\frac{e^{-z}f^{m+1}(z)}{z-z_0}dz=&(00)\int_{z_0}^Z\frac{e^{-z}f^m(z)}{z-z_0}dz \\ &+(01)\int_{z_0}^Z\frac{e^{-z}f^m(z)}{z-z_1}dz+\ldots+(0n)\int_{z_0}^Z\frac{e^{-z}f^m(z)}{z-z_n}dz, \\ \int_{z_0}^Z\frac{e^{-z}f^{m+1}(z)}{z-z_1}dz=&(10)\int_{z_0}^Z\frac{e^{-z}f^m(z)}{z-z_0}dz \\ &+(11)\int_{z_0}^Z\frac{e^{-z}f^m(z)}{z-z_1}dz+\ldots+(1n)\int_{z_0}^Z\frac{e^{-z}f^m(z)}{z-z_n}dz, \\ \hdotsfor{2}, \\ \int_{z_0}^Z\frac{e^{-z}f^{m+1}(z)}{z-z_n}dz=&(n0)\int_{z_0}^Z\frac{e^{-z}f^m(z)}{z-z_0}dz \\ &+(n1)\int_{z_0}^Z\frac{e^{-z}f^m(z)}{z-z_1}dz+\ldots+(nn)\int_{z_0}^Z\frac{e^{-z}f^m(z)}{z-z_n}dz, \end{aligned}\]
\NFolio{HM73b}{168}where the coefficients \((ik)\) and their determinant are easy to find, as we will see.

Thus it is by working with the \(n+1\) elements into which we have resolved the integral \(\int_{z_0}^Z e^{-z}f^m(z)dz\) that we find its value, instead of seeking, as a natural analogy might seem to suggest, a linear expression for \(\int_{z_0}^Z e^{-z}f^{m+n+1}(z)dz\) in terms of
\[\int_{z_0}^Z e^{-z}f^m(z)dz,\quad \int_{z_0}^Z e^{-z}f^{m+1}(z)dz,\quad \ldots,\quad \int_{z_0}^Z e^{-z}f^{m+n}(z)dz.\]

But more generally, for any integral values of the exponents let
\[F(z)=(z-z_0)^{\mu_0}(z-z_1)^{\mu_1}\ldots(z-z_n)^{\mu_n}\]
integrating both sides of the identity
\[\frac{d[e^{-z}F(z)]}{dz}=e^{-z}[F'(z)-F(z)]\]
we will have
\[e^{-z}F(z)=\int e^{-z}F'(z)dz-\int e^{-z}F(z)dz\]
whence
\[\int_{z_0}^Z e^{-z}F(z)dz=\int_{z_0}^Z e^{-z}F'(z)dz.\]

Now the formula
\[\frac{F'(z)}{F(z)}=\frac{\mu_0}{z-z_0}+\frac{\mu_1}{z-z_1}+\ldots+\frac{\mu_n}{z-z_n}\]
gives the following decomposition,
\[\begin{aligned} \int_{z_0}^Z e^{-z}F(z)dz=&\mu_0\int_{z_0}^Z\frac{e^{-z}F(z)dz}{z-z_0} \\ &+\mu_1\int_{z_0}^Z\frac{e^{-z}F(z)dz}{z-z_1}+\ldots+\mu_n\int_{z_0}^Z\frac{e^{-z}F(z)dz}{z-z_n}, \end{aligned}\]
\NFolio{HM73b}{169}which will likewise lead us to calculate the various terms of the sequence
\[\int_{z_0}^Z e^{-z}F(z)dz,\quad \int_{z_0}^Z e^{-z}F(z)f(z)dz,\quad \ldots,\quad \int_{z_0}^Z e^{-z}F(z)f^k(z)dz\]
indeed, as we will show, the elements into which any one of them is resolved can be expressed as linear functions of the corresponding quantities for the preceding term.

X. To this end I will prove that we can always find two polynomials of degree \(n\), \(\Theta(z)\) and \(\Theta_1(z)\), such that if \(\zeta\) denotes one of the roots \(z_0\), \(z_1\), \(\ldots\), \(z_n\), we have the following relation:
\[\int\frac{e^{-z}F(z)f(z)}{z-\zeta}dz=\int\frac{e^{-z}F(z)\Theta_1(z)}{f(z)}dz-e^{-z}F(z)\Theta(z).\]

Indeed, if after differentiating both sides we multiply by the factor \(\frac{f(z)}{F(z)}\), we find
\[\frac{f(z)}{z-\zeta}f(z)=\Theta_1(z)+\left[1-\frac{F'(z)}{F(z)}\right]f(z)\Theta(z)-f(z)\Theta'(z).\]

Now since \(f(z)\) is divisible by \(z-\zeta\), the left-hand side of this equality is a polynomial of degree \(2n+1\). The right-hand side is of the same degree by the assumption we made about \(\Theta(z)\) and \(\Theta_1(z)\), and since each of these polynomials thus contains \(n+1\) undetermined coefficients, we have just the requisite number of arbitrary constants, namely \(2n+2\), to make the two sides identical. This point settled, I observe that for \(z=z_i\) the rational fraction \(\frac{F'(z)f(z)}{F(z)}\) has the value \(\mu_i f'(z_i)\). We have, consequently, the conditions
\[\begin{aligned} \Theta_1(z_0)&=\mu_0f'(z_0)\Theta(z_0), \\ \Theta_1(z_1)&=\mu_1f'(z_1)\Theta(z_1), \\ \hdotsfor{2}, \\ \Theta_1(z_n)&=\mu_nf'(z_n)\Theta(z_n), \end{aligned}\]
which allow us, by the interpolation formula, to calculate \(\Theta_1(z)\) at once when we know \(\Theta(z)\). In this \NFolio{HM73b}{170}way we have, in fact, the following expression,
\[\frac{\Theta_1(z)}{f(z)}=\frac{\mu_0\Theta(z_0)}{z-z_0}+\frac{\mu_1\Theta(z_1)}{z-z_1}+\ldots+\frac{\mu_n\Theta(z_n)}{z-z_n}\]
which we will soon use. To find \(\Theta(z)\) I now go back to the original relation and divide both sides by \(f(z)\), which gives
\[\frac{f(z)}{z-\zeta}=\frac{\Theta_1(z)}{f(z)}+\left[1-\frac{F'(z)}{F(z)}\right]\Theta(z)-\Theta'(z)\]
and I observe that since the fraction \(\frac{\Theta_1(z)}{f(z)}\) has no polynomial part, the polynomial we seek must be such that the polynomial part of the expression
\[\left[1-\frac{F'(z)}{F(z)}\right]\Theta(z)-\Theta'(z)\]
is equal to the quotient \(\frac{f(z)}{z-\zeta}\). This leads us easily to \(\Theta(z)\). Let us then begin by putting
\[f(z)=z^{n+1}+p_1z^n+p_2z^{n-1}+\ldots+p_{n+1}\]
which gives
\[\begin{array}{r|r|r} \frac{f(z)}{z-\zeta}=z^n+\zeta & z^{n-1}+\zeta^2 & z^{n-2}+\ldots+\zeta^n \\[7pt] +p_1 & +p_1\zeta & +p_1\zeta^{n-1} \\ & +p_2 & +p_2\zeta^{n-2} \\ & & \ldots \\ & & +p_n, \end{array}\]
or rather
\[\frac{f(z)}{z-\zeta}=z^n+\zeta_1z^{n-1}+\zeta_2z^{n-2}+\ldots+\zeta_n\]
writing for short
\[\zeta_i=\zeta^i+p_1\zeta^{i-1}+p_2\zeta^{i-2}+\ldots+p_i.\]

Let us also put
\[\Theta(z)=\alpha_0z^n+\alpha_1z^{n-1}+\alpha_2z^{n-2}+\ldots+\alpha_n\]
and expand the function \(\frac{F'(z)}{F(z)}\) in descending powers \NFolio{HM73b}{171}of the variable so as to find the polynomial part of the product \(\frac{F'(z)}{F(z)}\Theta(z)\). Thus, putting \(s_i=\mu_0z_0^i+\mu_1z_1^i+\mu_2z_2^i+\ldots+\mu_nz_n^i\), we will have
\[\frac{F'(z)}{F(z)}=\frac{s_0}{z}+\frac{s_1}{z^2}+\frac{s_2}{z^3}+\ldots\]
and consequently
\[\begin{array}{r|r|l} \frac{F'(z)}{F(z)}\Theta(z)=\alpha_0s_0z^{n-1}+\alpha_1s_0 & z^{n-2}+\alpha_2s_0 & z^{n-3}+\ldots. \\[7pt] +\alpha_0s_1 & +\alpha_1s_1 & \\ & +\alpha_0s_2 & \end{array}\]

The equations in \(\alpha_0\), \(\alpha_1\), \(\alpha_2\), \(\ldots\) to which we are led by equating coefficients are therefore
\[\begin{aligned} 1&=\alpha_0, \\ \zeta_1&=\alpha_1-\alpha_0(s_0+n), \\ \zeta_2&=\alpha_2-\alpha_1(s_0+n-1)-\alpha_0s_1, \\ \zeta_3&=\alpha_3-\alpha_2(s_0+n-2)-\alpha_1s_1-\alpha_0s_2, \\ \hdotsfor{2} \end{aligned}\]

They give
\[\begin{aligned} \alpha_0&=1, \\ \alpha_1&=\zeta_1+s_0+n, \\ \alpha_2&=\zeta_2+(s_0+n-1)\zeta_1+(s_0+n)(s_0+n-1)+s_1, \\ \hdotsfor{2}, \end{aligned}\]
and show that \(\alpha_0\), \(\alpha_1\), \(\alpha_2\), \(\ldots\) are polynomials in \(\zeta\). Their coefficients are themselves polynomials with integral coefficients in \(s_0\), \(s_1\), \(s_2\), \(\ldots\) and hence in the roots \(z_0\), \(z_1\), \(\ldots\), \(z_n\). We see further that \(\alpha_i\) is a polynomial of degree \(i\) in which the coefficient of \(\zeta^i\) is unity. Thus if for greater clarity we put
\[\alpha_i=\theta_i(\zeta)\]
and from now on write \(\Theta(z,\zeta)\) in place of \(\Theta(z)\) to show the dependence on \(\zeta\), we will have
\[\Theta(z,\zeta)=z^n+\theta_1(\zeta)z^{n-1}+\theta_2(\zeta)z^{n-2}+\ldots+\theta_n(\zeta).\]

Hence for the polynomial \(\Theta_1(z)\) we have the formula
\[\frac{\Theta_1(z)}{f(z)}=\frac{\mu_0\Theta(z_0,\zeta)}{z-z_0}+\frac{\mu_1\Theta(z_1,\zeta)}{z-z_1}+\ldots+\frac{\mu_n\Theta(z_n,\zeta)}{z-z_n}\]
\NFolio{HM73b}{172}and from it we deduce at once the result we set out to find. Indeed, we need only take the integrals between the limits \(z_0\) and \(Z\) in the relation
\[\int\frac{e^{-z}F(z)f(z)}{z-\zeta}dz=\int\frac{e^{-z}F(z)\Theta_1(z)}{f(z)}dz-e^{-z}F(z)\Theta(z)\]
which gives
\[\begin{aligned} \int_{z_0}^Z\frac{e^{-z}F(z)f(z)}{z-\zeta}dz=&\int_{z_0}^Z\frac{e^{-z}F(z)\Theta_1(z)}{f(z)}dz \\ =&\mu_0\Theta(z_0,\zeta)\int_{z_0}^Z\frac{e^{-z}F(z)}{z-z_0}dz, \\ &+\mu_1\Theta(z_1,\zeta)\int_{z_0}^Z\frac{e^{-z}F(z)}{z-z_1}dz, \\ &\hdotsfor{1}, \\ &+\mu_n\Theta(z_n,\zeta)\int_{z_0}^Z\frac{e^{-z}F(z)}{z-z_n}dz. \end{aligned}\]

We will use this equation chiefly in the case
\[\mu_0=\mu_1=\ldots=\mu_n=m\]
where, if we put
\[m\Theta(z_k,z_i)=(ik)\]
and take \(\zeta\) equal in turn to \(z_0\), \(z_1\), \(\ldots\), \(z_n\), we deduce, as we see, the relations stated earlier. They follow from this one,
\[\begin{aligned} \int_{z_0}^Z\frac{e^{-z}f^{m+1}(z)}{z-z_i}dz=&(i0)\int_{z_0}^Z\frac{e^{-z}f^m(z)}{z-z_0}dz \\ &+(i1)\int_{z_0}^Z\frac{e^{-z}f^m(z)}{z-z_1}dz+\ldots+(in)\int_{z_0}^Z\frac{e^{-z}f^m(z)}{z-z_n}dz, \end{aligned}\]
for \(i=0,\penalty300  1,\penalty300  2,\penalty300  \ldots,\penalty300  n\). I will, however, keep to the general case a little longer to establish the following proposition:

XI. \emph{Let \(\Delta\) and \(\delta\) be the determinants}
\[\begin{vmatrix} \Theta(z_0,z_0) & \Theta(z_1,z_0) & \ldots & \Theta(z_n,z_0) \\ \Theta(z_0,z_1) & \Theta(z_1,z_1) & \ldots & \Theta(z_n,z_1) \\ \hdotsfor{4} \\ \Theta(z_0,z_n) & \Theta(z_1,z_n) & \ldots & \Theta(z_n,z_n) \end{vmatrix}\]
\NFolio{HM73b}{173}\emph{and}
\[\begin{vmatrix} 1 & 1 & \ldots & 1 \\ z_0 & z_1 & \ldots & z_n \\ z_0^2 & z_1^2 & \ldots & z_n^2 \\ \hdotsfor{4} \\ z_0^n & z_1^n & \ldots & z_n^n \end{vmatrix}\]
\emph{I say that we have}
\[\Delta=\delta^2.\]

Indeed, the expression for \(\Theta(z,\zeta)\) in the form
\[\Theta(z,\zeta)=z^n+\theta_1(\zeta)z^{n-1}+\theta_2(\zeta)z^{n-2}+\ldots+\theta_n(\zeta)\]
shows that \(\Delta\) is the product of the two determinants
\[\begin{vmatrix} 1 & 1 & \ldots & 1 \\ z_0 & z_1 & \ldots & z_n \\ z_0^2 & z_1^2 & \ldots & z_n^2 \\ \hdotsfor{4} \\ z_0^n & z_1^n & \ldots & z_n^n \end{vmatrix}\]
and
\[\begin{vmatrix} 1 & 1 & \ldots & 1 \\ \theta_1(z_0) & \theta_1(z_1) & \ldots & \theta_1(z_n) \\ \theta_2(z_0) & \theta_2(z_1) & \ldots & \theta_2(z_n) \\ \hdotsfor{4} \\ \theta_n(z_0) & \theta_n(z_1) & \ldots & \theta_n(z_n) \end{vmatrix}.\]

But since \(\theta_i(\zeta)\) is a polynomial in \(\zeta\) of degree only \(i\), so that we can put
\[\theta_i(\zeta)=\zeta^i+r\zeta^{i-1}+s\zeta^{i-2}+\ldots\]
the second of these quantities, by the familiar theorems, reduces simply to the first, and we do have, as we wished to prove,
\[\Delta=\delta^2.\]

This being so, let
\[\begin{aligned} \varepsilon_m&=\frac{1}{1\cdot 2\ldots m}\int_{z_0}^Z e^{-z}f^m(z)dz, \\ \varepsilon_m^i&=\frac{1}{1\cdot 2\ldots m-1}\int_{z_0}^Z\frac{e^{-z}f^m(z)}{z-z_i}dz; \end{aligned}\]
\NFolio{HM73b}{174}the relation established on page 167
\[\begin{aligned} \int_{z_0}^Z e^{-z}f^m(z)dz=&m\int_{z_0}^Z\frac{e^{-z}f^m(z)}{z-z_0}dz \\ &+m\int_{z_0}^Z\frac{e^{-z}f^m(z)}{z-z_1}dz+\ldots+m\int_{z_0}^Z\frac{e^{-z}f^m(z)}{z-z_n}dz \end{aligned}\]
will take the simpler form
\[\varepsilon_m=\varepsilon_m^0+\varepsilon_m^1+\ldots+\varepsilon_m^n\]
and the relation
\[\begin{aligned} \int_{z_0}^Z\frac{e^{-z}f^{m+1}(z)}{z-\zeta}dz=&m\Theta(z_0,\zeta)\int_{z_0}^Z\frac{e^{-z}f^m(z)}{z-z_0}dz \\ &+m\Theta(z_1,\zeta)\int_{z_0}^Z\frac{e^{-z}f^m(z)}{z-z_1}dz+\ldots \\ &+m\Theta(z_n,\zeta)\int_{z_0}^Z\frac{e^{-z}f^m(z)}{z-z_n}dz, \end{aligned}\]
if we take \(\zeta=z_0,\penalty300  z_1,\penalty300  \ldots,\penalty300  z_n\) in turn, will give us the following substitution, which I will denote by \(S_m\), namely
\[\begin{aligned} \varepsilon_{m+1}^0&=\Theta(z_0,z_0)\varepsilon_m^0+\Theta(z_1,z_0)\varepsilon_m^1+\ldots+\Theta(z_n,z_0)\varepsilon_m^n, \\ \varepsilon_{m+1}^1&=\Theta(z_0,z_1)\varepsilon_m^0+\Theta(z_1,z_1)\varepsilon_m^1+\ldots+\Theta(z_n,z_1)\varepsilon_m^n, \\ \hdotsfor{2}, \\ \varepsilon_{m+1}^n&=\Theta(z_0,z_n)\varepsilon_m^0+\Theta(z_1,z_n)\varepsilon_m^1+\ldots+\Theta(z_n,z_n)\varepsilon_m^n. \end{aligned}\]

If we now compose \(S_1\), \(S_2\), \(\ldots\), \(S_{m-1}\) one after another, we will deduce expressions for \(\varepsilon_m^0\), \(\varepsilon_m^1\), \(\ldots\), \(\varepsilon_m^n\) in terms of \(\varepsilon_1^0\), \(\varepsilon_1^1\), \(\ldots\), \(\varepsilon_1^n\), which I will write as follows:
\[\begin{aligned} \varepsilon_m^0&=A_0\varepsilon_1^0+A_1\varepsilon_1^1+\ldots+A_n\varepsilon_1^n, \\ \varepsilon_m^1&=B_0\varepsilon_1^0+B_1\varepsilon_1^1+\ldots+B_n\varepsilon_1^n, \\ \hdotsfor{2}, \\ \varepsilon_m^n&=L_0\varepsilon_1^0+L_1\varepsilon_1^1+\ldots+L_n\varepsilon_1^n, \end{aligned}\]
and the determinant of this new substitution, being equal to the product of the determinants of the component substitutions, will be \(\delta^{2(m-1)}\). We have only to replace \(\varepsilon_1^0\), \(\varepsilon_1^1\), \(\ldots\), \(\varepsilon_1^n\) by their values to express the quantities \(\varepsilon_m^i\) in the form suited to our purpose. These values are easy to find, as we will see.

\NFolio{HM73b}{175}XII. To this end I apply the general formula
\[\int e^{-z}F(z)dz=-e^{-z}\mathcal{F}(z)\]
taking
\[F(z)=\frac{f(z)}{z-\zeta}\]
that is,
\[\begin{array}{r|r|l} F(z)=z^n+\zeta & z^{n-1}+\zeta^2 & z^{n-2}+\ldots. \\ +p_1 & +p_1\zeta & \\ & +p_2 & \end{array}\]

It is then easy to see that \(\mathcal{F}(z)\) becomes a polynomial in \(z\) and \(\zeta\) exactly like \(\Theta(z,\zeta)\) in form, so that if we denote it by \(\Phi(z,\zeta)\) we have
\[\Phi(z,\zeta)=z^n+\varphi_1(\zeta)z^{n-1}+\varphi_2(\zeta)z^{n-2}+\ldots+\varphi_n(\zeta)\]
where \(\varphi_i(\zeta)\) is a polynomial in \(\zeta\) of degree \(i\) in which the coefficient of \(\zeta^i\) is unity. Thus in particular we find
\[\begin{aligned} \varphi_1(\zeta)&=\zeta+p_1+n, \\ \varphi_2(\zeta)&=\zeta^2+(p_1+n-1)\zeta+p_2+(n-1)p_1+n(n-1), \\ \hdotsfor{2}, \end{aligned}\]
and the analogy in form with \(\Theta(z,\zeta)\) shows that the determinant
\[\begin{vmatrix} \Phi(z_0,z_0) & \Phi(z_1,z_0) & \ldots & \Phi(z_n,z_0) \\ \Phi(z_0,z_1) & \Phi(z_1,z_1) & \ldots & \Phi(z_n,z_1) \\ \hdotsfor{4} \\ \Phi(z_0,z_n) & \Phi(z_1,z_n) & \ldots & \Phi(z_n,z_n) \end{vmatrix}\]
is again equal to \(\delta^2\). This being so, if we take \(\zeta=z_i\) in the relation
\[\int_{z_0}^Z\frac{e^{-z}f(z)}{z-\zeta}dz=e^{-z_0}\Phi(z_0,\zeta)-e^{-Z}\Phi(Z,\zeta)\]
we deduce the value we seek,
\[\varepsilon_1^i=e^{-z_0}\Phi(z_0,z_i)-e^{-Z}\Phi(Z,z_i).\]

Here, then, are the resulting expressions for the quantities \(\varepsilon_m^i\).

Let
\[\begin{aligned} \mathcal{A}&=A_0\Phi(Z,z_0)+A_1\Phi(Z,z_1)+\ldots+A_n\Phi(Z,z_n), \\ \mathcal{B}&=B_0\Phi(Z,z_0)+B_1\Phi(Z,z_1)+\ldots+B_n\Phi(Z,z_n), \\ \hdotsfor{2}, \\ \mathcal{L}&=L_0\Phi(Z,z_0)+L_1\Phi(Z,z_1)+\ldots+L_n\Phi(Z,z_n), \end{aligned}\]
\NFolio{HM73b}{176}and let us agree to denote by \(\mathcal{A}_0\), \(\mathcal{B}_0\), \(\ldots\), \(\mathcal{L}_0\) the values we find for \(Z=z_0\). We will have
\[\begin{aligned} \varepsilon_m^0&=e^{-z_0}\mathcal{A}_0-e^{-Z}\mathcal{A}, \\ \varepsilon_m^1&=e^{-z_0}\mathcal{B}_0-e^{-Z}\mathcal{B}, \\ \hdotsfor{2}, \\ \varepsilon_m^n&=e^{-z_0}\mathcal{L}_0-e^{-Z}\mathcal{L}. \end{aligned}\]

In these formulas \(Z\) denotes any one of the quantities \(z_1\), \(z_2\), \(\ldots\), \(z_n\). Now if we wish to bring out the result corresponding to \(Z=z_k\), we will further agree to denote by \(\mathcal{A}_k\), \(\mathcal{B}_k\), \(\ldots\), \(\mathcal{L}_k\) the values taken in this case by the coefficients \(\mathcal{A}\), \(\mathcal{B}\), \(\ldots\), \(\mathcal{L}\), and by \(\eta_k^0\), \(\eta_k^1\), \(\ldots\), \(\eta_k^n\) the values of the quantities \(\varepsilon_m^0\), \(\varepsilon_m^1\), \(\ldots\), \(\varepsilon_m^n\). We thus find the equations
\[\begin{aligned} \eta_k^0&=e^{-z_0}\mathcal{A}_0-e^{-z_k}\mathcal{A}_k, \\ \eta_k^1&=e^{-z_0}\mathcal{B}_0-e^{-z_k}\mathcal{B}_k, \\ \hdotsfor{2}, \\ \eta_k^n&=e^{-z_0}\mathcal{L}_0-e^{-z_k}\mathcal{L}_k, \end{aligned}\]
which will lead us to the second proof I announced of the impossibility of a relation of the form
\[e^{z_0}N_0+e^{z_1}N_1+\ldots+e^{z_n}N_n=0\]
where the exponents \(z_0\), \(z_1\), \(\ldots\), \(z_n\) are supposed to be integers, as are the coefficients \(N_0\), \(N_1\), \(\ldots\), \(N_n\).

XIII. I say first that for \(m\) large enough \(\varepsilon_m^i\) can become smaller than any given quantity. Indeed, since the exponential \(e^{-z}\) is always positive, we have, as we know,
\[\int_{z_0}^Z e^{-z}F(z)dz=F(\xi)\int_{z_0}^Z e^{-z}dz=F(\xi)(e^{-z_0}-e^{-Z})\]
where \(F(z)\) is any function and \(\xi\) a quantity between the limits \(z_0\) and \(Z\) of the integral. Now if we take
\[F(z)=\frac{f^m(z)}{z-z_i}\]
\NFolio{HM73b}{177}we will have the expression
\[\varepsilon_m^i=\frac{f^{m-1}(\xi)}{1\cdot 2\ldots m-1}\frac{f(\xi)}{\xi-z_i}(e^{-z_0}-e^{-Z})\]
which makes the property just stated plain. This being so, from the equations
\[\begin{aligned} \eta_1^0&=e^{-z_0}\mathcal{A}_0-e^{-z_1}\mathcal{A}_1, \\ \eta_2^0&=e^{-z_0}\mathcal{A}_0-e^{-z_2}\mathcal{A}_2, \\ \hdotsfor{2}, \\ \eta_n^0&=e^{-z_0}\mathcal{A}_0-e^{-z_n}\mathcal{A}_n, \end{aligned}\]
I deduce the following relation,
\[\begin{aligned} &e^{z_1}\eta_1^0N_1+e^{z_2}\eta_2^0N_2+\ldots+e^{z_n}\eta_n^0N_n \\ &\quad=e^{-z_0}(e^{z_1}N_1+e^{z_2}N_2+\ldots+e^{z_n}N_n)\mathcal{A}_0 \\ &\quad-(\mathcal{A}_1N_1+\mathcal{A}_2N_2+\ldots+\mathcal{A}_nN_n). \end{aligned}\]

If we introduce the condition
\[e^{z_0}N_0+e^{z_1}N_1+\ldots+e^{z_n}N_n=0\]
it becomes
\[\begin{aligned} &e^{z_1}\eta_1^0N_1+e^{z_2}\eta_2^0N_2+\ldots+e^{z_n}\eta_n^0N_n \\ &\quad=-(\mathcal{A}_0N_0+\mathcal{A}_1N_1+\ldots+\mathcal{A}_nN_n). \end{aligned}\]

Now if we suppose \(z_0\), \(z_1\), \(\ldots\), \(z_n\) to be integers, the same is true of the quantities \(\Theta(z_i,z_k)\), \(\Phi(z_i,z_k)\) and consequently of \(\mathcal{A}_0\), \(\mathcal{A}_1\), \(\ldots\), \(\mathcal{A}_n\). We have then an integer
\[\mathcal{A}_0N_0+\mathcal{A}_1N_1+\ldots+\mathcal{A}_nN_n\]
which decreases indefinitely along with \(\eta_1^0\), \(\eta_2^0\), \(\ldots\), \(\eta_n^0\) as \(m\) increases. It follows that from a certain value of \(m\) onward, and for all greater values, we will have
\[\mathcal{A}_0N_0+\mathcal{A}_1N_1+\ldots+\mathcal{A}_nN_n=0\]
and since we find in the same way the conditions
\[\begin{gathered} \mathcal{B}_0N_0+\mathcal{B}_1N_1+\ldots+\mathcal{B}_nN_n=0, \\ \hdotsfor{1}, \\ \mathcal{L}_0N_0+\mathcal{L}_1N_1+\ldots+\mathcal{L}_nN_n=0, \end{gathered}\]
the relation
\[e^{z_0}N_0+e^{z_1}N_1+\ldots+e^{z_n}N_n=0\]
\NFolio{HM73b}{178}entails that the determinant
\[\Delta=\begin{vmatrix} \mathcal{A}_0 & \mathcal{A}_1 & \ldots & \mathcal{A}_n \\ \mathcal{B}_0 & \mathcal{B}_1 & \ldots & \mathcal{B}_n \\ \hdotsfor{4} \\ \mathcal{L}_0 & \mathcal{L}_1 & \ldots & \mathcal{L}_n \end{vmatrix}\]
must necessarily vanish. But the expressions for the quantities \(\mathcal{A}_k\), \(\mathcal{B}_k\), \(\ldots\), \(\mathcal{L}_k\) show that \(\Delta\) is the product of these two other determinants
\[\begin{vmatrix} A_0 & A_1 & \ldots & A_n \\ B_0 & B_1 & \ldots & B_n \\ \hdotsfor{4} \\ L_0 & L_1 & \ldots & L_n \end{vmatrix}\]
and
\[\begin{vmatrix} \Phi(z_0,z_0) & \Phi(z_1,z_0) & \ldots & \Phi(z_n,z_0) \\ \Phi(z_0,z_1) & \Phi(z_1,z_1) & \ldots & \Phi(z_n,z_1) \\ \hdotsfor{4} \\ \Phi(z_0,z_n) & \Phi(z_1,z_n) & \ldots & \Phi(z_n,z_n) \end{vmatrix}\]
of which the first has the value \(\delta^{2(m-1)}\) and the second \(\delta^2\). Thus we have \(\Delta=\delta^{2m}\), and we have now proved with complete rigor that the supposed relation is impossible and that consequently the number \(e\) is not among the algebraic irrationals.

XIV. It will be useful to give a few examples of the method of approximating quantities to which we have been led. I will take first the simplest case, where we consider only the single exponential \(e^x\). Putting then \(f(z)=z(z-x)\), we will have
\[\varepsilon_m=\frac{1}{1\cdot 2\ldots m}\int_0^x e^{-z}z^m(z-x)^m dz\]
and
\[\begin{aligned} \varepsilon_m^0&=\frac{1}{1\cdot 2\ldots m-1}\int_0^x e^{-z}z^{m-1}(z-x)^m dz, \\ \varepsilon_m^1&=\frac{1}{1\cdot 2\ldots m-1}\int_0^x e^{-z}z^m(z-x)^{m-1}dz. \end{aligned}\]
\NFolio{HM73b}{179}Now we find at once
\[\Theta(z,\zeta)=z+\zeta+2m+1-x\]
whence
\[\begin{array}{ll} \Theta(0,0)=2m+1-x, & \Theta(x,0)=2m+1, \\ \Theta(0,x)=2m+1, & \Theta(x,x)=2m+1+x, \end{array}\]
and consequently the relations
\[\begin{aligned} \varepsilon_{m+1}^0&=(2m+1-x)\varepsilon_m^0+(2m+1)\varepsilon_m^1, \\ \varepsilon_{m+1}^1&=(2m+1)\varepsilon_m^0+(2m+1+x)\varepsilon_m^1. \end{aligned}\]

I now observe that subtracting corresponding sides gives
\[\varepsilon_{m+1}^1-\varepsilon_{m+1}^0=x(\varepsilon_m^0+\varepsilon_m^1)\]
so that, since we have
\[\varepsilon_m=\varepsilon_m^0+\varepsilon_m^1\]
we conclude
\[\varepsilon_{m+1}^1-\varepsilon_{m+1}^0=x\varepsilon_m.\]

Let us take with this equation the following one:
\[\varepsilon_{m+1}^1+\varepsilon_{m+1}^0=\varepsilon_{m+1}\]
we will deduce the values
\[\varepsilon_{m+1}^1=\frac{\varepsilon_{m+1}+x\varepsilon_m}{2},\quad \varepsilon_{m+1}^0=\frac{\varepsilon_{m+1}-x\varepsilon_m}{2}\]
and if in these we change \(m\) to \(m-1\), a simple substitution, for instance in the relation
\[\varepsilon_{m+1}^0=(2m+1-x)\varepsilon_m^0+(2m+1)\varepsilon_m^1\]
will give the result found earlier (p. 165),
\[\varepsilon_{m+1}=(4m+2)\varepsilon_m+x^2\varepsilon_{m-1}.\]

Next let
\[n=2,\quad z_0=0,\quad z_1=1,\quad z_2=2\]
whence
\[f(z)=z(z-1)(z-2)=z^3-3z^2+2z\]
we will find
\[\Theta(z,\zeta)=z^2+(\zeta-1)z+(\zeta-1)^2+3m(z+\zeta+1)+9m^2\]
\NFolio{HM73b}{180}and consequently
\[\begin{array}{lll} \Theta(0,0)=9m^2+3m+1, & \Theta(0,1)=9m^2+6m, & \Theta(0,2)=9m^2+9m+1, \\ \Theta(1,0)=9m^2+6m+1, & \Theta(1,1)=9m^2+9m+1, & \Theta(1,2)=9m^2+12m+3, \\ \Theta(2,0)=9m^2+9m+3, & \Theta(2,1)=9m^2+12m+4, & \Theta(2,2)=9m^2+15m+7. \end{array}\]

In particular, for \(m=1\) we will have
\[\begin{aligned} \varepsilon_2^0&=13\varepsilon_1^0+16\varepsilon_1^1+21\varepsilon_1^2, \\ \varepsilon_2^1&=15\varepsilon_1^0+19\varepsilon_1^1+25\varepsilon_1^2, \\ \varepsilon_2^2&=19\varepsilon_1^0+24\varepsilon_1^1+31\varepsilon_1^2; \end{aligned}\]
we also find without difficulty
\[\Phi(z,\zeta)=z^2+(\zeta-1)z+(\zeta-1)^2\]
which gives
\[\begin{aligned} \varepsilon_1^0&=1-e^{-Z}(Z^2-Z+1), \\ \varepsilon_1^1&=-e^{-Z}Z^2, \\ \varepsilon_1^2&=1-e^{-Z}(Z^2+Z+1); \end{aligned}\]
we conclude that
\[\begin{aligned} \varepsilon_2^0&=34-e^{-Z}(50Z^2+8Z+34), \\ \varepsilon_2^1&=40-e^{-Z}(59Z^2+10Z+40), \\ \varepsilon_2^2&=50-e^{-Z}(74Z^2+12Z+50). \end{aligned}\]

It follows that
\[\begin{gathered} \varepsilon_1=\varepsilon_1^0+\varepsilon_1^1+\varepsilon_1^2=2-e^{-Z}(3Z^2+2), \\ \varepsilon_2=\varepsilon_2^0+\varepsilon_2^1+\varepsilon_2^2=124-e^{-Z}(183Z^2+30Z+124); \end{gathered}\]
and if we put \(Z=1\), \(Z=2\) in turn, the expression for \(\varepsilon_1\) gives the approximate values
\[e=\frac{5}{2},\quad e^2=\frac{14}{2}=7\]
and from that for \(\varepsilon_2\) we get the following values:
\[e=\frac{337}{124},\quad e^2=\frac{916}{124}\]
where the error is only in the fourth decimal place. If next we take \NFolio{HM73b}{181}\(m=2\), which gives \Fn{In Hermite's text the last term on the right-hand side of the third line has the coefficient 75. On repeating the calculations Mr. Bourget found the coefficient 73. This correction led to quite substantial changes in the values of \(e\) and \(e^2\), bringing the errors down to the order of ten-millionths. E. P.}
\[\begin{aligned} \varepsilon_3^0&=43\varepsilon_2^0+49\varepsilon_2^1+57\varepsilon_2^2, \\ \varepsilon_3^1&=48\varepsilon_2^0+55\varepsilon_2^1+64\varepsilon_2^2, \\ \varepsilon_3^2&=55\varepsilon_2^0+63\varepsilon_2^1+73\varepsilon_2^2, \end{aligned}\]
we will find
\[\begin{aligned} \varepsilon_3^0&=6272-e^{-Z}(9259Z^2+1518Z+6272), \\ \varepsilon_3^1&=7032-e^{-Z}(10381Z^2+1702Z+7032), \\ \varepsilon_3^2&=8040-e^{-Z}(11869Z^2+1946Z+8040), \end{aligned}\]
whence
\[\varepsilon_3=21344-e^{-Z}(31509Z^2+5166Z+21344)\]
and consequently
\[e=\frac{58019}{21344},\quad e^2=\frac{157712}{21344}\]
the error being of the order of ten-millionths.

\clearpage\endgroup
\pagestyle{guide}
\Drop{glossary}{0}{Glossary}
\Banner{EDITORIAL APPENDIX \quad / \quad 1}{Glossary}
\noindent Hermite wrote in French. The text includes contributions from Jacobi, Betti and the editor of the \emph{\OE uvres}, \'Emile Picard. An entry gives the word of the original and beside it the English of the translation. It leads to a page of the print on which the word stands, in both texts; the two numbers on the right are pages of this reader. The reference leads to a \Go{sources}{work in English} that uses the term. Where that work has another word, it stands in parentheses, and where no work is named, the word is ordinary mathematical English or our own rendering. The glossaries of this series of editions agree with each other: the same word in the same meaning has the same English. Where a word of the time means something else today, the remark says so.\par
\medskip
\newcommand{\TermHeading}{\noindent{\small\sffamily\bfseries\color{Ochre}%
\makebox[.066\linewidth][l]{No.}\makebox[.368\linewidth][l]{Term of the original}English equivalent\hfill
\makebox[.082\linewidth][r]{Original}\makebox[.091\linewidth][r]{English}}\par\smallskip\Rule}
\TermHeading
\newcommand{\TermRow}[5]{\par\nointerlineskip\noindent\begin{minipage}{\linewidth}
\vspace*{4pt}%
\noindent\AtKey{g-#1}\makebox[.066\linewidth][l]{\textcolor{Ochre}{\sffamily\small #1}}%
\parbox[t]{.352\linewidth}{\raggedright{\Go{or-f-#4}{\bfseries\boldmath\strut#2\strut}}}%
\hspace{.016\linewidth}\parbox[t]{.374\linewidth}{\raggedright\Go{en-f-#4}{\itshape\strut#3\strut}}%
\hfill\makebox[.082\linewidth][r]{\sffamily\Go{or-f-#4}{\PageFor{or-f-#4}}}%
\makebox[.091\linewidth][r]{\sffamily\Go{en-f-#4}{\PageFor{en-f-#4}}}\par
\vskip 1pt
\begingroup\raggedright\leftskip=.066\linewidth\small\color{Ink}\noindent\strut #5\strut\par\endgroup
\vskip 4pt\Rule\end{minipage}\par\penalty0}

\Subhead{Quadratic forms and forms of higher degree}
\TermRow{1}{forme quadratique; formes quadratiques}{quadratic form}{HM50-101}{2, p.~101. \Go{ref-7}{[7] Mathews}, p.~58; \Go{ref-11}{[11] Smith}, p.~212}
\TermRow{2}{forme ternaire; formes ternaires; ternaire; binaire; binaires}{ternary form, binary form}{HM50-106}{2, p.~106. \Go{ref-11}{[11] Smith}, p.~254}
\TermRow{3}{forme définie; formes définies; définie et positive; forme indéfinie; formes indéfinies}{definite form, positive definite, indefinite form}{HM50-115}{2, p.~115. \Go{ref-11}{[11] Smith}, p.~247}
\TermRow{4}{réduite; réduites; forme réduite; formes réduites}{reduced form; convergent; reduced equation}{HM50-111}{2, p.~111. \Go{ref-7}{[7] Mathews}, p.~66; \Go{ref-2}{[2] Dickson on Hensel}, p.~22; \Go{ref-4}{[4] Goldstein~2011}, p.~223. Three things have this name: a reduced quadratic form, a convergent of a continued fraction, and an equation of lower degree obtained from another one (\Go{en-f-HM58b-71}{9, p.~71}).}
\TermRow{5}{réduction; réduction continuelle; réduire}{reduction, continual reduction, to reduce}{HM43-17}{1, p.~17. \Go{ref-2}{[2] Dickson on Hensel}, p.~22. Reduction for all values of a parameter that changes continuously.}
\TermRow{6}{réduites adjacentes; formes contiguës}{adjacent reduced forms, contiguous forms}{HM54-229}{3, p.~229. Reduced forms that follow each other when the parameters change; the forms that belong to them are called contiguous. This is not Gauss's word.}
\TermRow{7}{transformation semblable; transformations semblables; substitution semblable; substitutions semblables}{similar transformation, similar substitution}{HM54-200}{3, p.~200. \Go{ref-11}{[11] Smith}, p.~267 (\emph{automorphic}); \Go{ref-2}{[2] Dickson on Hensel}, p.~236 (\emph{automorph}). A substitution that leaves the form unchanged, now an automorph.}
\TermRow{8}{propre à réduire}{that reduces the form}{HM50-152}{2, p.~152}
\TermRow{9}{forme adjointe; formes adjointes; contrevariant quadratique}{adjoint form, quadratic contravariant}{HM50-102}{2, p.~102. \Go{ref-2}{[2] Dickson on Hensel}, p.~235}
\TermRow{10}{dérivée; forme dérivée; classe dérivée; classes dérivées}{derived form, derived class; derivative}{HM43-12}{1, p.~12. \Go{ref-11}{[11] Smith}, p.~323. In the letters to Jacobi a form in several variables that is made of the coefficients of the given one; in the papers on modular equations a multiple of a primitive form, as with Gauss.}
\TermRow{11}{déterminant; déterminants}{determinant}{HM43-10}{1, p.~10. \Go{ref-11}{[11] Smith}, p.~212; \Go{ref-9}{[9] Netto, tr. Cole}, p.~153. Of a form \((a,b,c)\) the number \(b^{2}-ac\).}
\TermRow{12}{discriminant}{discriminant}{HM50-111}{2, p.~111. \Go{ref-2}{[2] Dickson on Hensel}, p.~106}
\TermRow{13}{invariant; invariants}{invariant}{HM54-220}{3, p.~220. In 1854 he calls the determinant of a form its invariant, after the English geometers (\Go{en-f-HM54-221}{3, p.~221}).}
\TermRow{14}{covariant; covariants; forme canonique}{covariant, canonical form}{HM58b-22}{7, p.~22}
\TermRow{15}{type quadratique; type factoriel}{quadratic type, factorial type}{HM54-222}{3, p.~222. \Go{ref-2}{[2] Dickson on Hensel}, p.~235. The simplest forms into which real substitutions change a quadratic form or a product of linear factors. \emph{Factoriel}: made of factors.}
\TermRow{16}{indice; indices}{index; indices of periodicity}{HM43-12}{1, p.~12. \Go{ref-2}{[2] Dickson on Hensel}, p.~235. Of a quadratic form the number of its negative squares. In the letter of 1843 the \emph{indices} of a function are its periods, a word of Jacobi's.}
\TermRow{17}{forme décomposable en facteurs linéaires; formes décomposables en facteurs linéaires; décomposables en facteurs linéaires}{decomposable into linear factors}{HM54-200}{3, p.~200. \Go{ref-2}{[2] Dickson on Hensel}, p.~236 (\emph{decomposable form})}
\TermRow{18}{équivalence; équivalentes; équivalence arithmétique; équivalence algébrique}{equivalence, equivalent, arithmetic equivalence, algebraic equivalence}{HM50-110}{2, p.~110. \Go{ref-7}{[7] Mathews}, p.~13; \Go{ref-11}{[11] Smith}, p.~217. Under substitutions with whole coefficients; under substitutions with any coefficients.}
\TermRow{19}{classe; classes; nombre des classes; nombre de classes}{class, number of classes}{HM43-16}{1, p.~16. \Go{ref-7}{[7] Mathews}, p.~58; \Go{ref-11}{[11] Smith}, p.~214; \Go{ref-2}{[2] Dickson on Hensel}, p.~91 (\emph{class number})}
\TermRow{20}{ordre; ordres}{order}{HM50-106}{2, p.~106. \Go{ref-11}{[11] Smith}, p.~210. Of a transformation; of classes of forms; of a form the number of its variables: \emph{forme d'ordre \(n+1\)}, a form in \(n+1\) indeterminates.}
\TermRow{21}{genre; genres}{genus}{HM43-30}{1, p.~30. \Go{ref-11}{[11] Smith}, p.~218; \Go{ref-7}{[7] Mathews}, p.~135}
\TermRow{22}{groupe; groupes}{group, collection}{HM50-130}{2, p.~130. \Go{ref-4}{[4] Goldstein~2011}, p.~242. In the first papers a collection of forms or classes. In Betti's letter, no.~9, p.~73, a set of substitutions as with Galois.}
\TermRow{23}{proprement primitif; proprement primitives; improprement primitif; improprement primitives; proprement primitive; improprement primitive}{properly primitive, improperly primitive}{HM58b-54}{9, p.~54. \Go{ref-11}{[11] Smith}, p.~213; \Go{ref-2}{[2] Dickson on Hensel}, p.~106}
\TermRow{24}{représentation; représentations; représentation propre; représentations propres}{representation, proper representation}{HM50-119}{2, p.~119. \Go{ref-11}{[11] Smith}, p.~212; \Go{ref-7}{[7] Mathews}, p.~58. Proper: the values of the indeterminates are relatively prime.}
\TermRow{25}{forme principale}{principal form}{HM54-249}{4, p.~249. \Go{ref-11}{[11] Smith}, p.~279; \Go{ref-7}{[7] Mathews}, p.~60}
\TermRow{26}{substitution; substitutions; substitution linéaire; substitutions linéaires}{substitution, linear substitution}{HM43-30}{1, p.~30. \Go{ref-3}{[3] Forsyth}, p.~512}
\TermRow{27}{indéterminée; indéterminées}{indeterminate}{HM50-122}{2, p.~122. \Go{ref-11}{[11] Smith}, p.~213}
\TermRow{28}{arguments; argument}{argument}{HM43-10}{1, p.~10. \Go{ref-2}{[2] Dickson on Hensel}, p.~235. In the papers on forms the parameters on which a definite form depends; elsewhere the variable of a function.}
\TermRow{29}{variables continues; introduction des variables continues}{continuous variables}{HM54-227}{3, p.~227. Continuous parameters in the reduction of forms, Hermite's own method.}
\TermRow{30}{limitation; limitations; limité; limités; limitée; limitées}{bound, bounded}{HM50-155}{2, p.~155}
\TermRow{31}{limite; limites; limite supérieure; limite inférieure}{limit; bound; upper bound, lower bound}{HM43-14}{1, p.~14. \Go{ref-12}{[12] Whittaker and Watson}, p.~13}
\TermRow{32}{minimum; minima; maximum}{minimum, maximum}{HM50-105}{2, p.~105}
\Subhead{Numbers and congruences}
\TermRow{33}{nombre entier; nombres entiers; entier; entiers; entière; entières}{integer, integral}{HM43-11}{1, p.~11. \Go{ref-10}{[10] Reid}, p.~13; \Go{ref-7}{[7] Mathews}, p.~13}
\TermRow{34}{nombre premier; nombres premiers}{prime number, prime}{HM43-15}{1, p.~15. \Go{ref-10}{[10] Reid}, p.~13; \Go{ref-7}{[7] Mathews}, p.~18}
\TermRow{35}{premiers entre eux; premier à; premier avec}{relatively prime}{HM43-17}{1, p.~17. \Go{ref-11}{[11] Smith}, p.~242}
\TermRow{36}{diviseur; diviseurs; commun diviseur}{divisor, common divisor}{HM43-10}{1, p.~10. \Go{ref-11}{[11] Smith}, p.~212; \Go{ref-7}{[7] Mathews}, p.~13}
\TermRow{37}{module; suivant le module}{modulus}{HM43-22}{1, p.~22. \Go{ref-11}{[11] Smith}, p.~213; \Go{ref-12}{[12] Whittaker and Watson}, p.~26. Of a congruence; of an elliptic function; \emph{module analytique}, the absolute value of a complex number.}
\TermRow{38}{résidu; résidu quadratique; résidus quadratiques}{residue, quadratic residue}{HM50-101}{2, p.~101. \Go{ref-11}{[11] Smith}, p.~270}
\TermRow{39}{congruence; congru; congrus}{congruence, congruent}{HM50-107}{2, p.~107. \Go{ref-11}{[11] Smith}, p.~242; \Go{ref-7}{[7] Mathews}, p.~13}
\TermRow{40}{impairement pair; impairement pairs}{oddly even}{HM54-234}{4, p.~234. \Go{ref-7}{[7] Mathews}, p.~174. Twice an odd number.}
\TermRow{41}{nombre complexe; nombres complexes; entier complexe; entiers complexes; complexes; complexe}{complex number, complex integer, complex}{HM50-136}{2, p.~136. \Go{ref-11}{[11] Smith}, p.~282. Said here of \(a+b\sqrt{-1}\) with whole or rational \(a\), \(b\), and of the numbers of Kummer.}
\TermRow{42}{imaginaire; imaginaires; imaginaires conjuguées; imaginaires conjugués}{imaginary, conjugate imaginary}{HM43-22}{1, p.~22. \Go{ref-2}{[2] Dickson on Hensel}, p.~269 (\emph{conjugate imaginaries}). Every number that is not real.}
\TermRow{43}{unité complexe; unités complexes}{complex unit}{HM50-147}{2, p.~147}
\TermRow{44}{norme; normes}{norm}{HM50-142}{2, p.~142. \Go{ref-11}{[11] Smith}, p.~405; \Go{ref-10}{[10] Reid}, p.~154}
\TermRow{45}{irrationnelle; irrationnelles; irrationnalité; irrationnalités; irrationnelles algébriques}{irrational, algebraic irrational, irrationality}{HM43-12}{1, p.~12. \Go{ref-4}{[4] Goldstein~2011}, p.~248. An algebraic number that is not rational.}
\TermRow{46}{commensurable; commensurables; incommensurable; incommensurables}{rational, irrational}{HM73a-129}{13, p.~129. A number that has a common measure with 1.}
\TermRow{47}{caractère; caractères; caractéristique; caractéristiques}{property, characteristic}{HM43-23}{1, p.~23. That by which something is recognized.}
\TermRow{48}{êtres de raison}{entities of reason}{HM50-131}{2, p.~131. \Go{ref-5}{[5] Goldstein~2019}, p.~9}
\TermRow{49}{Arithmétique supérieure}{higher arithmetic}{HM73a-127}{13, p.~127. The theory of numbers.}
\Subhead{Equations and Galois's theory}
\TermRow{50}{équation du cinquième degré; équation générale du cinquième degré}{equation of the fifth degree}{HM58a-5}{5, p.~5}
\TermRow{51}{résolution; résolution par radicaux; résoudre; résolubles par radicaux; résoluble par radicaux}{solution, solution by radicals, solvable by radicals}{HM50-112}{2, p.~112. \Go{ref-4}{[4] Goldstein~2011}, p.~231}
\TermRow{52}{équation réciproque; équations réciproques}{reciprocal equation}{HM54-206}{3, p.~206. \Go{ref-8}{[8] Morrice}, p.~163}
\TermRow{53}{racine; racines}{root}{HM43-10}{1, p.~10. \Go{ref-11}{[11] Smith}, p.~257}
\TermRow{54}{équation irréductible; équations irréductibles; irréductible; irréductibles}{irreducible equation, irreducible}{HM50-107}{2, p.~107. \Go{ref-9}{[9] Netto, tr. Cole}, p.~174}
\TermRow{55}{substitutions conjuguées; système de substitutions conjuguées; conjuguées}{conjugate substitutions}{HM58b-76}{9, p.~76. \Go{ref-4}{[4] Goldstein~2011}, p.~234 (\emph{systems of conjugate substitutions}). Cauchy's name for a group of substitutions.}
\TermRow{56}{lettres conjointes; conjointes}{paired letters}{HM58b-75}{9, p.~75. A pair of letters that the substitutions carry into a pair.}
\TermRow{57}{douées d'affections; affections}{with an affection}{HM58b-77}{9, p.~77. Kronecker's \emph{Affect}: the Galois group is smaller than the symmetric group.}
\TermRow{58}{fonction symétrique; fonctions symétriques; non symétrique; non symétriques}{symmetric function, nonsymmetric}{HM43-11}{1, p.~11. \Go{ref-4}{[4] Goldstein~2011}, p.~244; \Go{ref-9}{[9] Netto, tr. Cole}, p.~14}
\TermRow{59}{déterminante fonctionnelle; déterminant fonctionnel}{functional determinant}{HM58b-39}{9, p.~39. Now the Jacobian.}
\Subhead{Elliptic functions and modular equations}
\TermRow{60}{fonctions elliptiques; fonction elliptique}{elliptic function}{HM43-16}{1, p.~16. \Go{ref-12}{[12] Whittaker and Watson}, p.~51}
\TermRow{61}{équation modulaire; équations modulaires}{modular equation}{HM50-135}{2, p.~135. \Go{ref-11}{[11] Smith}, p.~301; \Go{ref-8}{[8] Morrice}, p.~120}
\TermRow{62}{fonction modulaire; fonctions modulaires}{modular function}{HM58a-13}{6, p.~13. \Go{ref-3}{[3] Forsyth}, p.~129}
\TermRow{63}{abaissement; abaisser; abaissé}{lowering, to lower}{HM58a-9}{5, p.~9. \Go{ref-4}{[4] Goldstein~2011}, p.~216 (\emph{lowered}). Of the degree of a modular equation by one, a discovery of Galois.}
\TermRow{64}{transformation; transformations; ordre de la transformation}{transformation, order of the transformation}{HM43-20}{1, p.~20. \Go{ref-11}{[11] Smith}, p.~242}
\TermRow{65}{multiplicateur}{multiplier}{HM50-120}{2, p.~120. \Go{ref-11}{[11] Smith}, p.~245}
\TermRow{66}{complément}{complementary modulus}{HM50-105}{2, p.~105. \Go{ref-4}{[4] Goldstein~2011}, p.~230; \Go{ref-12}{[12] Whittaker and Watson}, p.~479}
\TermRow{67}{multiplication complexe}{complex multiplication}{HM58b-24}{7, p.~24. \Go{ref-11}{[11] Smith}, p.~304}
\TermRow{68}{division des arguments; division des indices; fonction complète; fonctions complètes}{division of the arguments, division of the indices, complete function}{HM43-10}{1, p.~10. \Go{ref-4}{[4] Goldstein~2011}, p.~228. The complete function is the value at a half-period, Legendre's complete integral.}
\TermRow{69}{fonctions ultra-elliptiques; ultra-elliptiques}{ultra-elliptic functions}{HM43-16}{1, p.~16. \Go{ref-4}{[4] Goldstein~2011}, p.~228. Legendre's name, now hyperelliptic.}
\TermRow{70}{fonctions abéliennes; transcendantes abéliennes; abéliennes}{Abelian functions}{HM43-18}{1, p.~18. \Go{ref-1}{[1] Baker}, p.~32}
\TermRow{71}{périodicité; période; périodes; périodique; périodiques}{periodicity, period, periodic}{HM43-18}{1, p.~18. \Go{ref-12}{[12] Whittaker and Watson}, p.~72}
\TermRow{72}{simultanées; simultanés; simultanément}{simultaneous, simultaneously}{HM43-10}{1, p.~10. Said of periods, roots and approximations that belong together in pairs or systems.}
\TermRow{73}{fonction uniforme; fonctions uniformes; uniforme; uniformes}{single-valued function, single-valued}{HM58a-5}{5, p.~5. \Go{ref-4}{[4] Goldstein~2011}, p.~245 (\emph{uniform function})}
\TermRow{74}{déterminations multiples}{multiple determinations}{HM58a-6}{5, p.~6. \Go{ref-4}{[4] Goldstein~2011}, p.~245. Many values.}
\TermRow{75}{transcendante; transcendantes; transcendante numérique}{transcendental function, transcendental, numerical transcendental}{HM43-16}{1, p.~16. \Go{ref-4}{[4] Goldstein~2011}, p.~243}
\Subhead{Series and polynomials}
\TermRow{76}{polynome; polynomes; polynôme; polynômes; polynome entier; polynomes entiers}{polynomial}{HM43-17}{1, p.~17. \Go{ref-6}{[6] Guggenbühl}, p.~100 (\emph{integral polynomial}); \Go{ref-12}{[12] Whittaker and Watson}, p.~95}
\TermRow{77}{fonction entière; fonctions entières; expression entière}{polynomial}{HM43-25}{1, p.~25. \Go{ref-6}{[6] Guggenbühl}, p.~100 (\emph{integral functions}). In these papers always a polynomial.}
\TermRow{78}{fonction rationnelle; fonctions rationnelles}{rational function}{HM43-10}{1, p.~10. \Go{ref-12}{[12] Whittaker and Watson}, p.~238}
\TermRow{79}{développement; développements; développer; développement en série; développements en série}{expansion, to expand, expansion in series}{HM43-28}{1, p.~28. \Go{ref-12}{[12] Whittaker and Watson}, p.~37}
\TermRow{80}{série; séries; série entière}{series}{HM43-23}{1, p.~23. \Go{ref-12}{[12] Whittaker and Watson}, p.~16}
\TermRow{81}{convergence; convergent; convergente; convergentes}{convergence, convergent}{HM43-23}{1, p.~23. \Go{ref-12}{[12] Whittaker and Watson}, p.~13}
\TermRow{82}{puissances ascendantes; puissances croissantes; puissances descendantes}{ascending powers, increasing powers, descending powers}{HM58a-11}{5, p.~11. \Go{ref-12}{[12] Whittaker and Watson}, p.~145}
\TermRow{83}{fonctions \(X_n\); Legendre}{Legendre's functions \(X_n\)}{HM43-10}{1, p.~10. \Go{ref-12}{[12] Whittaker and Watson}, p.~240. The Legendre polynomials.}
\TermRow{84}{différences partielles; équation aux différences partielles}{partial differential equation}{HM64-303}{11, p.~303. \Go{ref-12}{[12] Whittaker and Watson}, p.~470}
\TermRow{85}{intégrale; intégrales; intégrale eulérienne}{integral, Eulerian integral}{HM43-14}{1, p.~14. \Go{ref-12}{[12] Whittaker and Watson}, p.~241}
\Subhead{Approximation and the number \(e\)}
\TermRow{86}{fraction continue; fractions continues}{continued fraction}{HM50-100}{2, p.~100. \Go{ref-7}{[7] Mathews}, p.~30}
\TermRow{87}{fractions intégrantes}{component fractions}{HM73a-129}{13, p.~129. The fractions of which a continued fraction is built.}
\TermRow{88}{quotients incomplets; quotient incomplet}{partial quotients}{HM73a-129}{13, p.~129. \Go{ref-4}{[4] Goldstein~2011}, p.~223 (\emph{incomplete quotients}). Literally \emph{incomplete quotients}.}
\TermRow{89}{fractions convergentes}{converging fractions}{HM73b-162}{16, p.~162. Rational approximations that converge to the exponentials; they are not convergents of a continued fraction.}
\TermRow{90}{approximation; approximations; mode d'approximation}{approximation, mode of approximation}{HM50-100}{2, p.~100}
\TermRow{91}{expression limite; valeur limite; expression asymptotique}{limiting expression, limiting value, asymptotic expression}{HM64-306}{11, p.~306. \Go{ref-12}{[12] Whittaker and Watson}, p.~152}
\TermRow{92}{exponentielle; exponentielles; fonction exponentielle}{exponential, exponential function}{HM43-22}{1, p.~22. \Go{ref-12}{[12] Whittaker and Watson}, p.~580}
\TermRow{93}{base des logarithmes hyperboliques; logarithmes hyperboliques}{base of the hyperbolic logarithms}{HM73a-127}{13, p.~127. The number \(e\).}
\TermRow{94}{rapport de la circonférence au diamètre}{ratio of the circumference to the diameter}{HM73a-127}{13, p.~127. The number \(\pi\).}
\TermRow{95}{de proche en proche}{step by step}{HM54-232}{3, p.~232}
\TermRow{96}{mettre en évidence; mettant en évidence}{to display, displaying}{HM54-216}{3, p.~216}
\Subhead{Words of general use}
\TermRow{97}{géomètre; géomètres}{geometer}{HM50-101}{2, p.~101. A mathematician of any kind.}
\TermRow{98}{théorème; théorèmes; lemme; proposition; propositions}{theorem, lemma, proposition}{HM43-10}{1, p.~10}
\TermRow{99}{démonstration; démontrer}{proof, to prove}{HM43-13}{1, p.~13}
\TermRow{100}{premier membre; second membre; deux membres; premiers membres}{left-hand side, right-hand side, both sides}{HM43-12}{1, p.~12}
\TermRow{101}{équations de définition}{defining equations}{HM43-29}{1, p.~29}
\TermRow{102}{quantité; quantités}{quantity}{HM43-10}{1, p.~10. A number, real or complex.}
\TermRow{103}{degré; degrés; ordre de multiplicité}{degree}{HM43-10}{1, p.~10}
\TermRow{104}{valeur; valeurs}{value}{HM43-11}{1, p.~11}
\TermRow{105}{suite}{sequence}{HM43-10}{1, p.~10}
\TermRow{106}{Mémoire; Mémoires}{memoir}{HM43-10}{1, p.~10}
\clearpage\Drop{symbols}{0}{Notation}
\Banner{EDITORIAL APPENDIX \quad / \quad 2}{Notation}
\noindent Both languages have the letters and signs of the print. This page explains those that have a meaning of their own in these papers or have gone out of use. The links on the right open the page on which a sign is introduced or explained.\par
\Subhead{Conventions of this edition}
\noindent The numbers of the formulas stand on the right. The notes at the foot of the page are numbered through each paper; in the print they have stars or numbers that begin again on every page. Words and theorems that the print spaces out or sets in italics are in italics here. The letters change their meaning from paper to paper. In the modular equations \(q\) belongs to an exponential series, except on \Go{en-f-HM58b-59}{9, p.~59}, where \(q=1-2k^2\). In nos.~13 and~15, on continued fractions, \(q\) is a positive integer. A small circle in the original text marks a \Go{misprints}{misprint}.\par
\Subhead{The letters to Jacobi}
\KSym{HM43-10}{1, p.~10}{\(\Delta(x)\)}{The square root of the product of the five factors under the radical in the two integrals. Hermite writes \(\partial x\) for the differential in these integrals.}
\KSym{HM43-10}{1, p.~10}{\(\lambda_0(u,u'),\ \lambda_1(u,u')\)}{The two upper limits \(x,y\), expressed in terms of the sums \(u,u'\) of integrals. The prime distinguishes the second sum.}
\KSym{HM43-11}{1, p.~11}{\(x_n,\ y_n\)}{The values of the same two functions when both arguments are multiplied by \(n\).}
\KSym{HM43-11}{1, p.~11}{\(I,\ I'\)}{The two sums formed from the periods with the same four integer multipliers. The arguments in the division problem are shifted by \(I/n\) and \(I'/n\) together.}
\KSym{HM43-18}{1, p.~18}{\(\operatorname{sin\,am}(u,\varkappa)\)}{The sine of the amplitude, with argument \(u\) and modulus \(\varkappa\). The two words belong together.}
\KSym{HM50-104}{2, p.~104}{\(\pi_1,\ \pi_2,\ \ldots\)}{Successive greatest common divisors. Hermite starts with \(\alpha,\beta\), then takes the greatest common divisor of \(\pi_1\) and \(\gamma\).}
\KSym{HM50-128}{2, p.~128}{\(\mathfrak A,\ \mathfrak B,\ \mathfrak C,\ldots\)}{The least coefficients of squares in a form and its successive reduced derivatives. The first form here has \(n+1\) variables.}
\KSym{HM50-147}{2, p.~147}{\(m=n+2n'\)}{The degree of \(F\). Here \(n\) counts the real roots and \(n'\) the pairs of conjugate nonreal roots \(\beta_j,\gamma_j\).}
\Subhead{The two memoirs on forms}
\KSym{HM54-202}{3, p.~202}{\(\left(\begin{smallmatrix}a&a'&a''\\ b&b'&b''\end{smallmatrix}\right)\)}{The top row gives the coefficients of \(x^2,y^2,z^2\). Twice the entries of the bottom row multiply \(yz,xz,xy\), in that order. The letter \(g\) denotes the adjoint form.}
\KSym{HM54-237}{4, p.~237}{\(v,\ v_0,\ w,\ w_0\)}{The numbers \(x+y\sqrt{-1}\) and \(z+u\sqrt{-1}\) are \(v,w\). A subscript 0 denotes the complex conjugate.}
\KSym{HM54-238}{4, p.~238}{\(A,\ B,\ B_0,\ C\)}{The coefficients of \(vv_0,vw_0,wv_0,ww_0\) respectively. The outside pair is real and the middle two are conjugates.}
\KSym{HM54-239}{4, p.~239}{\(\Delta=BB_0-AC\)}{Hermite's invariant has the opposite sign to the determinant of the two by two matrix of coefficients.}
\Subhead{The modular equations}
\KSym{HM58a-6}{5, p.~6}{\(K,\ K',\ q\)}{The two complete integrals for the modulus \(k\) and its complement \(k'\). Hermite puts \(q=e^{-\pi K'/K}\).}
\KSym{HM58a-7}{5, p.~7}{\(\varphi(\omega),\ \psi(\omega)\)}{The fourth roots of \(k\) and \(k'\), with \(q=e^{i\pi\omega}\). Thus the sum of their eighth powers is 1 (\Go{en-f-HM58a-8}{5, p.~8}).}
\KSym{HM58a-9}{5, p.~9}{\(u,\ v\)}{Hermite takes \(u=\varphi(\omega)\), \(v=\varphi(n\omega)\). For an odd prime \(n\) the modular equation has degree \(n+1\) in \(v\).}
\KSym{HM58a-10}{5, p.~10}{\(\Phi(\omega)\)}{The product of three factors used to lower the degree from six to five. Hermite forms five values by adding \(0,16,32,48,64\) to \(\omega\).}
\KSym{HM58a-12}{5, p.~12}{\(\mathfrak q\)}{The fifth root of \(q\) in the series for \(\Phi\).}
\KSym{HM58a-14}{6, p.~14}{\(\theta_{0,1}(\omega)\)}{In the letter to Tannery this abbreviates \(\theta_{0,1}(0\mid\omega)\). The argument set equal to zero has disappeared.}
\KSym{HM58b-39}{9, p.~39}{\(\Theta(v,u),\ D\)}{The polynomial of the modular equation and its discriminant, the product of the squared differences of its roots taken in pairs.}
\KSym{HM58b-39}{9, p.~39}{\(\theta(v,u),\ \vartheta(v,u)\)}{The derivatives of \(\Theta\) with respect to \(v\) and \(u\), in that order.}
\KSym{HM58b-72}{9, p.~72}{\(v_k,\quad k=m'/m\)}{The index is taken modulo the prime \(n\). Along with \(0,\ldots,n-1\) there is one more index, \(\infty\), for \(m\equiv0\pmod n\).}
\Subhead{Expansions and approximations}
\KSym{HM64-294}{11, p.~294}{\(U_n\)}{Hermite takes the \(n\)th derivative of \(e^{-x^2}\) and divides by \(e^{-x^2}\). In particular \(U_1=-2x\).}
\KSym{HM64-298}{11, p.~298}{\((n),\quad (n)(n')\)}{The factorial \(1\cdot2\cdots n\), and the product \(n!\,n'!\).}
\KSym{HM64-298}{11, p.~298}{\(U_{n,n',\ldots},\ V_{n,n',\ldots}\)}{The coefficients in two expansions of a translated exponential, with factorials in the denominators. In the second the increments are the derivatives of the adjoint form \(\psi\).}
\KSym{HM65-319}{12, p.~319}{\(X_n\)}{Legendre's polynomial. The formula by differentiation is on \Go{en-f-HM65-320}{12, p.~320}, the generating function on \Go{en-f-HM65-321}{12, p.~321}.}
\KSym{HM73a-130}{13, p.~130}{\(q,\ q',\ q'',\ldots\)}{The partial quotients in \(1/(q+1/(q'+\cdots))\). Counting begins with \(q\) and leaves out the initial integer part 0.}
\KSym{HM73b-166}{16, p.~166}{\(z_0,\ldots,z_n,\quad Z\)}{The roots of \(f\). The integral starts at \(z_0\) and ends at \(Z\), one of \(z_1,\ldots,z_n\).}
\KSym{HM73b-173}{16, p.~173}{\(\varepsilon_m,\ \varepsilon_m^i\)}{The integral with \(f^m\) divided by \(m!\), and its \(i\)th part, with \(f^m/(z-z_i)\) and divisor \((m-1)!\). The upper \(i\) is an index. The parts add to \(\varepsilon_m\) (\Go{en-f-HM73b-174}{16, p.~174}).}
\KSym{HM73b-174}{16, p.~174}{\(S_m\)}{The substitution that gives the \(n+1\) parts for \(m+1\) in terms of those for \(m\).}

\clearpage\Drop{misprints}{0}{Misprints}
\Banner{EDITORIAL APPENDIX \quad / \quad 3}{Misprints}
\noindent The original text keeps the misprints of the print. A small circle marks the place and leads to this list, and the page number leads back. The wrong part stands in color, and beside it the reading. The translation has the right reading at once. ``Uncertain'' means that something is wrong, but that the reading is only the likeliest one. The spelling of the time is no misprint.\par
\noindent AI models found these places. The two that read the pages and the one that translated them noted what looked wrong to them, and another worked out every note at the page and in the calculation. Among the notes it received stood 33 that a program had invented; it rejected all of them. No mathematician has checked the list so far.\par\medskip
\noindent{\small\sffamily\bfseries\color{Ochre}\makebox[.095\linewidth][l]{Page}\makebox[.31\linewidth][l]{Print}\makebox[.30\linewidth][l]{Read}\hfill\makebox[.28\linewidth][l]{Note}}\par\smallskip\Rule

\Mis{1}{or-f-HM43-13}{1, p.~13}{\(\displaystyle (\alpha'\beta-\beta'\alpha)\Hl{\frac{dx}{du'}}\)}{\(\displaystyle (\alpha'\beta-\beta'\alpha)\Hl{\frac{dy}{du'}}\)}{The four formulas give \(\frac{dx}{du}\), \(\frac{dx}{du'}\), \(\frac{dy}{du}\), \(\frac{dy}{du'}\); the right side belongs to \(y\).}
\Mis{2}{or-f-HM43-18}{1, p.~18}{laquelle vous \Hl{avec} accueilli mes}{laquelle vous \Hl{avez} accueilli mes}{}
\Mis{3}{or-f-HM43-24}{1, p.~24}{\(H^{n}(x)+BH^{n-1}\Theta(x)+\ldots\)}{\(H^{n}(x)+BH^{n-1}\Hl{(x)}\Theta(x)+\ldots\)}{The argument of \(H^{n-1}\) is missing; it stands in formula \((\alpha)\) on the same page.}
\Mis{4}{or-f-HM43-27}{1, p.~27}{\(+[\Hl{H(x)}\Theta(x)-H(x)\Theta'\)}{\(+[\Hl{H'(x)}\Theta(x)-H(x)\Theta'\)}{So in formula \((\alpha)\) on p.~\Go{en-f-HM43-24}{24}; as printed the bracket is not the numerator of the derivative.}
\MisW{5}{or-f-HM43-29}{1, p.~29}{\(\displaystyle \sum_{1}^{\infty}{}_{n}(-1)^{n}\left\{e^{\frac{\pi}{4KK'}[x+(2n+1)iK']^{2}}-e^{\frac{\pi}{4KK'}[x-(2n+1)iK']^{2}}\right\}.)\)}{\(\displaystyle \Hl{\frac{1}{i}}\sum_{1}^{\infty}{}_{n}(-1)^{n}\left\{e^{\frac{\pi}{4KK'}[x+(2n+1)iK']^{2}}-e^{\frac{\pi}{4KK'}[x-(2n+1)iK']^{2}}\right\}.)\)}{The difference of the two exponentials gives \(2i\sin\frac{(2n+1)\pi x}{2K}\); without the factor \(\frac{1}{i}\) the sum is \(i\) times the function.}
\Mis{6}{or-f-HM43-29}{1, p.~29}{\(\displaystyle \sum_{\Hl{1}}^{\infty}{}_{n}(-1)^{n}\{e^{\frac{\pi}{4KK'}[x+(2n+1)iK']^{2}}\)}{\(\displaystyle \sum_{\Hl{0}}^{\infty}{}_{n}(-1)^{n}\{e^{\frac{\pi}{4KK'}[x+(2n+1)iK']^{2}}\)}{The series for \(H\) begins with \(2\sqrt[4]{q}\sin\frac{\pi x}{2K}\), the term \(n=0\).}
\Mis{7}{or-f-HM50-104}{2, p.~104}{\(a\beta-b\alpha=\Hl{\alpha_{1}}\)}{\(a\beta-b\alpha=\Hl{\pi_{1}}\)}{\(\pi_1\) is the greatest common divisor of \(\alpha\) and \(\beta\), as the next line says.}
\Mis{8}{or-f-HM50-110}{2, p.~110}{\(=G(Y_{0}, Y_{1}, \Hl{..,,} Y_{n})\)}{\(=G(Y_{0}, Y_{1}, \Hl{\ldots,} Y_{n})\)}{A comma stands in place of the third dot.}
\Mis{9}{or-f-HM50-117}{2, p.~117}{et enfin, en \Hl{remplaçan} \(a\) par sa}{et enfin, en \Hl{remplaçant} \(a\) par sa}{The last letter is missing.}
\Mis{10}{or-f-HM50-118}{2, p.~118}{\(D_0D_1\ldots D_{k-1}D_{k+1}\ldots D_n\Hl{,}\)}{\(D_0D_1\ldots D_{k-1}D_{k+1}\ldots D_n\)}{The product goes on in the next line.}
\Mis{11}{or-f-HM50-118}{2, p.~118}{\(\omega_{k+1})\ldots\Hl{\Phi_n(\omega_n)}<(a^{(n)}\)}{\(\omega_{k+1})\ldots\Hl{\Phi_n^2(\omega_n)}<(a^{(n)}\)}{All the other factors of the product are squares.}
\Mis{12}{or-f-HM50-118}{2, p.~118}{\(D_k\Hl{\Phi_i(\omega_k)}<a^{(i)}\)}{\(D_k\Hl{\Phi_i^2(\omega_k)}<a^{(i)}\)}{\(D_k\Phi_i^2(\omega_k)\) is one term of the sum \(a^{(i)}\) above.}
\Mis{13}{or-f-HM50-121}{2, p.~121}{\(f^{(m+1)}\Hl{>}f^{(m)}\text{ et }f^{(m+1)}\)}{\(f^{(m+1)}\Hl{\geqq}f^{(m)}\text{ et }f^{(m+1)}\)}{The sentence before says “égale ou supérieure”; so also below for quaternary forms.}
\Mis{14}{or-f-HM50-125}{2, p.~125}{\(<a_{\mu^{(k-1)},\mu^{(k-1)}}^{(k)}\)}{\(\displaystyle <\Hl{\frac{1}{2}}a_{\mu^{(k-1)},\mu^{(k-1)}}^{(k)}\)}{as in the two inequalities before it and in the proposition on p.~\Go{en-f-HM50-124}{124}}
\Mis{15}{or-f-HM50-129}{2, p.~129}{\(\displaystyle \left(\frac{4}{3}\right)^3=\Hl{2,36}\ldots\)}{\(\displaystyle \left(\frac{4}{3}\right)^3=\Hl{2,37}\ldots\)}{\(64/27=2,370\ldots\); nothing depends on it}
\Mis{16}{or-f-HM50-131}{2, p.~131}{\(P(\alpha)=p+\alpha p'+\alpha^2\Hl{p}\)}{\(P(\alpha)=p+\alpha p'+\alpha^2\Hl{p''}\)}{as in \(P(\beta)\) and \(P(\gamma)\) below it}
\MisW{17}{or-f-HM50-133}{2, p.~133}{Cela posé, \Hl{d'apèrs} tout ce qui vient}{Cela posé, \Hl{d'après} tout ce qui vient}{}
\Mis{18}{or-f-HM50-140}{2, p.~140}{\(\displaystyle =\frac{\Hl{1}}{\mathfrak{F}}[(ae^2-3bce+2c^3\)}{\(\displaystyle =\frac{\Hl{2}}{\mathfrak{F}}[(ae^2-3bce+2c^3\)}{\emph{Uncertain.} For \(\mathfrak{F}=a^2e^2-6abce+4ac^3+4b^3e-3b^2c^2\) the derivatives are twice the bracket. Uncertain: Hermite does not write \(\mathfrak{F}\) out; with half of it the line is right.}
\Mis{19}{or-f-HM50-144}{2, p.~144}{limite \Hl{supréieure} du minimum.}{limite \Hl{supérieure} du minimum.}{in Picard's note}
\Mis{20}{or-f-HM50-147}{2, p.~147}{minimum de \Hl{\(\varphi\)}, dans l'hypothèse}{minimum de \Hl{\(\Phi\)}, dans l'hypothèse}{the quadratic form \(\Phi\) of the next line is meant}
\Mis{21}{or-f-HM50-148}{2, p.~148}{\(\beta_{n'})=\varphi_0(\beta_{\Hl{n}})\psi(\beta_{n'})\)}{\(\beta_{n'})=\varphi_0(\beta_{\Hl{{n'}}})\psi(\beta_{n'})\)}{\(\beta_{n'}\) as on both sides of it; the prime is missing}
\Mis{22}{or-f-HM50-148}{2, p.~148}{\(\psi(\beta_{n'})\psi(\gamma_{\Hl{n}})=1\)}{\(\psi(\beta_{n'})\psi(\gamma_{\Hl{{n'}}})=1\)}{\(\gamma_{n'}\) belongs to \(\beta_{n'}\); the prime is missing}
\MisW{23}{or-f-HM50-150}{2, p.~150}{choisir pour \Hl{réduire} s'obtiendra par}{choisir pour \Hl{réduite} s'obtiendra par}{the reduced form, as in the next paragraph}
\Mis{24}{or-f-HM50-153}{2, p.~153}{l'expression de \Hl{\(\psi\)} devient}{l'expression de \Hl{\(\Psi\)} devient}{the form \(\Psi\) of p.~\Go{en-f-HM50-152}{152} and of the next line}
\Mis{25}{or-f-HM50-161}{2, p.~161}{\(\gamma_2)+\ldots+F^2(\beta_{n'},\ \Hl{{}_{n'}})\)}{\(\gamma_2)+\ldots+F^2(\beta_{n'},\ \Hl{\gamma_{n'}})\)}{the letter has not printed; \((\beta_{n'},\gamma_{n'})\) in the determinant below}
\Mis{26}{or-f-HM50-162}{2, p.~162}{\(=\log \Hl{Y}(\alpha)\)}{\(=\log \Hl{Y^2}(\alpha)\)}{So also \(Z^2\), \(\ldots\), \(V^2\): \((\alpha)_i=\log\varphi_i^2(\alpha)\), and p.~\Go{en-f-HM50-161}{161} has \(F(\alpha)=\log\Phi^2(\alpha)\). As printed, products of powers give only the \(\varphi_i^2\).}
\Mis{27}{or-f-HM54-202}{3, p.~202}{que la \Hl{susbtitution} \(\Sigma\) change}{que la \Hl{substitution} \(\Sigma\) change}{}
\Mis{28}{or-f-HM54-210}{3, p.~210}{\(\varphi^2-\gamma'\pi^2+2\Gamma\pi\pi'-\gamma\Hl{\pi^2}\)}{\(\varphi^2-\gamma'\pi^2+2\Gamma\pi\pi'-\gamma\Hl{\pi'^2}\)}{the prime has not printed; the space for it is there}
\MisW{29}{or-f-HM54-213}{3, p.~213}{substitution composée \Hl{\(S\), \(S'\)}, on aura}{substitution composée \Hl{\(S\)\(S'\)}, on aura}{so on p.~\Go{en-f-HM54-207}{207} and p.~\Go{en-f-HM54-208}{208}}
\Mis{30}{or-f-HM54-214}{3, p.~214}{\Hl{\(\lambda\), \(\mu\), \(\nu\)} étant trois entiers}{\Hl{\(\alpha\), \(\beta\), \(\gamma\)} étant trois entiers}{\(\lambda=k\alpha\), \(\mu=k\beta\), \(\nu=k\gamma\) vary with \(k\)}
\Mis{31}{or-f-HM54-214}{3, p.~214}{six autres \Hl{membres} \(\alpha'\), \(\beta'\),}{six autres \Hl{nombres} \(\alpha'\), \(\beta'\),}{}
\Mis{32}{or-f-HM54-220}{3, p.~220}{nous avons \Hl{entreprises} sous un}{nous avons \Hl{entreprise} sous un}{\emph{Uncertain.} It goes with «l'étude arithmétique»; then «en la faisant» should follow as well. As printed it could only go with «recherches».}
\MisW{33}{or-f-HM54-221}{3, p.~221}{très simple \Hl{déroule} de cette notion.}{très simple \Hl{découle} de cette notion.}{}
\Mis{34}{or-f-HM54-221}{3, p.~221}{coefficients, qui \Hl{la} reproduit dans}{coefficients, qui \Hl{se} reproduit dans}{«se reproduira» in the same sense further down the page}
\Mis{35}{or-f-HM54-223}{3, p.~223}{termes \Hl{\(\frac{\Delta_{i-1}}{\Delta_i}\) et \(\frac{\Delta_i}{\Delta_{i+1}}\)} comme}{termes \Hl{\(\frac{\Delta_i}{\Delta_{i-1}}\) et \(\frac{\Delta_{i+1}}{\Delta_i}\)} comme}{the terms of the series on p.~\Go{en-f-HM54-222}{222}; both fractions are upside down}
\MisW{36}{or-f-HM54-223}{3, p.~223}{\emph{et le type quadratique de \(\varphi\) ont précisément même indice.} \Hl{Alors, si} l'un}{\emph{et le type quadratique de \(\varphi\) ont précisément même indice.} \Hl{Ainsi} l'un}{\emph{Uncertain.} The index fixes the type, so each does determine the other, without an ``if''; the wording is a conjecture}
\Mis{37}{or-f-HM54-227}{3, p.~227}{\(u-\Hl{u}=2\nu'\)}{\(u-\Hl{u'}=2\nu'\)}{the prime has not printed; the space for it is there}
\Mis{38}{or-f-HM54-228}{3, p.~228}{\(\alpha'\nu')^2+(\beta\nu+\beta'\Hl{\nu})^2\)}{\(\alpha'\nu')^2+(\beta\nu+\beta'\Hl{\nu'})^2\)}{from \(U'=\beta\nu+\beta'\nu'\) on p.~\Go{en-f-HM54-227}{227}; the prime has not printed}
\Mis{39}{or-f-HM54-228}{3, p.~228}{\(\beta')\nu\nu'+(\alpha'^2+\beta'^2)\Hl{\nu'}\)}{\(\beta')\nu\nu'+(\alpha'^2+\beta'^2)\Hl{\nu'^2}\)}{}
\MisW{40}{or-f-HM54-228}{3, p.~228}{continuelle de l'une \Hl{en} l'autre des formes}{continuelle de l'une \Hl{ou} l'autre des formes}{\emph{Uncertain.} Two forms are called \(\varphi\), on p.~\Go{en-f-HM54-224}{224} and p.~\Go{en-f-HM54-226}{226}; neither is reduced into the other. «et» is possible too.}
\Mis{41}{or-f-HM54-228}{3, p.~228}{précédemment \Hl{désignés, par} \(\varphi\).}{précédemment \Hl{désignées par} \(\varphi\).}{}
\Mis{42}{or-f-HM54-232}{3, p.~232}{précédents, \Hl{leurs} sont contiguës.}{précédents, \Hl{leur} sont contiguës.}{}
\Mis{43}{or-f-HM54-239}{4, p.~239}{\(=\Hl{V}\)}{\(=\Hl{V_0}\)}{\emph{Uncertain.} \(m\frac{df}{dv}+n\frac{df}{du}\) contains only \(v_0\), \(u_0\); in (1) \(V\) depends on \(v\), \(u\). Exchanging \(U\) and \(U_0\) would do too. The next formula holds anyway.}
\Mis{44}{or-f-HM54-239}{4, p.~239}{\(=\Hl{V_0}\)}{\(=\Hl{V}\)}{\emph{Uncertain.} Goes with the change of \(V\) into \(V_0\) in the same line}
\Mis{45}{or-f-HM54-247}{4, p.~247}{\(\Hl{X}\)}{\(\Hl{x}\)}{\(x=\xi+p^nX\) on p.~\Go{en-f-HM54-246}{246}}
\Mis{46}{or-f-HM54-247}{4, p.~247}{\(\Hl{Y}\)}{\(\Hl{y}\)}{\(y=\eta+p^nY\) on p.~\Go{en-f-HM54-246}{246}}
\Mis{47}{or-f-HM54-252}{4, p.~252}{\(ad-bc\Hl{\equiv} 1\)}{\(ad-bc\Hl{=} 1\)}{an equation, as on p.~\Go{en-f-HM54-259}{259}; there is no modulus}
\Mis{48}{or-f-HM54-255}{4, p.~255}{\(>(m-an)(m_0-\Hl{an_0})\)}{\(>(m-an)(m_0-\Hl{a_0n_0})\)}{the conjugate of \(m-an\)}
\Mis{49}{or-f-HM54-258}{4, p.~258}{\Hl{XII}.}{\Hl{X}.}{\emph{Uncertain.} The section before it is IX (p.~\Go{en-f-HM54-251}{251}). Either the number is wrong or the headings X and XI are missing.}
\Mis{50}{or-f-HM54-262}{4, p.~262}{L'expression de \Hl{\(\varphi(M)\)} peut donc}{L'expression de \Hl{\(\Phi(M)\)} peut donc}{the left side of the formula that follows}
\Mis{51}{or-f-HM58a-9}{5, p.~9}{\(n\), les \(n+1\) racines \Hl{\(u\)} seront}{\(n\), les \(n+1\) racines \Hl{\(v\)} seront}{\(u=\varphi(\omega)\) is given, \(v\) is the unknown}
\Mis{52}{or-f-HM58a-10}{5, p.~10}{\(\displaystyle \Phi(\omega)=[\varphi(5\omega)+\varphi(\frac{\omega}{5}\)}{\(\displaystyle \Phi(\omega)=\Hl{-}[\varphi(5\omega)+\varphi(\frac{\omega}{5}\)}{As printed it begins with \(-\sqrt{2^{3}5}\,\sqrt[8]{\mathfrak{q}^{3}}\); the equation below, p.~\Go{en-f-HM58a-11}{11} and the series on p.~\Go{en-f-HM58a-12}{12} need the opposite sign (calculated).}
\Mis{53}{or-f-HM58a-15}{6, p.~15}{\(\displaystyle \frac{i\pi}{8}[3(ab_1+1)^{2}+(b_1\)}{\(\displaystyle \frac{i\pi}{8}[\Hl{2+}3(ab_1+1)^{2}+(b_1\)}{a factor \(e^{\frac{i\pi}{4}}\) is missing: for \(a=1\), \(b=2\) the sum is \(1-i\); p.~\Go{en-f-HM58a-17}{17} supposes the right value}
\Mis{54}{or-f-HM58a-19}{6, p.~19}{\(\displaystyle \frac{\psi(\omega)}{\varphi(\omega)}e^{-\frac{\Hl{\pi}}{8}ab}\)}{\(\displaystyle \frac{\psi(\omega)}{\varphi(\omega)}e^{-\frac{\Hl{i\pi}}{8}ab}\)}{so in (III) on the same page}
\Mis{55}{or-f-HM58a-20}{6, p.~20}{\(\varphi(\Hl{\tau})\)}{\(\varphi(\Hl{\omega})\)}{the variable is \(\omega\) throughout}
\Mis{56}{or-f-HM58b-23}{7, p.~23}{\(\displaystyle \delta_1=\frac{24S_1^{2}}{f'(\delta)}\)}{\(\displaystyle \delta_1=\Hl{-}\frac{24S_1^{2}}{f'(\delta)}\)}{From the two values of \(\Delta\). In the canonical form \(\delta=-6l^{2}\) belongs to \(\delta_1=3\), and there \(\frac{24S_1^{2}}{f'(\delta)}=-3\).}
\Mis{57}{or-f-HM58b-23}{7, p.~23}{\(\displaystyle \delta=\frac{24S^{2}}{f_1'(\delta)}\)}{\(\displaystyle \delta=\Hl{-}\frac{24S^{2}}{f_1'(\delta)}\)}{In the canonical form \(\delta_1=3\) gives \(\frac{24S^{2}}{f_1'(\delta_1)}=6l^{2}\), while \(\delta=-6l^{2}\).}
\Mis{58}{or-f-HM58b-23}{7, p.~23}{\(\displaystyle \delta=\frac{24S^{2}}{f_1'(\Hl{\delta})}\)}{\(\displaystyle \delta=\frac{24S^{2}}{f_1'(\Hl{\delta_1})}\)}{\(\delta_1\) is the root of \(f_1(x)=0\); for the sign see the next remark}
\Mis{59}{or-f-HM58b-24}{7, p.~24}{\(\displaystyle K=\int_{0}^{\Hl{1}}\frac{d\varphi}{\sqrt{1-k^{2}\sin^{2}\varphi}}\)}{\(\displaystyle K=\int_{0}^{\Hl{\frac{\pi}{2}}}\frac{d\varphi}{\sqrt{1-k^{2}\sin^{2}\varphi}}\)}{the variable is the angle \(\varphi\)}
\Mis{60}{or-f-HM58b-24}{7, p.~24}{\(\displaystyle =\int_{0}^{\Hl{1}}\frac{d\varphi}{\sqrt{1-k'^{2}\sin^{2}\varphi}}\)}{\(\displaystyle =\int_{0}^{\Hl{\frac{\pi}{2}}}\frac{d\varphi}{\sqrt{1-k'^{2}\sin^{2}\varphi}}\)}{the variable is the angle \(\varphi\)}
\Mis{61}{or-f-HM58b-25}{7, p.~25}{\((15-\Hl{2^{17}}k^{2}k'^{2})M^{11}\)}{\((15-\Hl{2^{7}}k^{2}k'^{2})M^{11}\)}{only with \(2^{7}\) do the twelve multipliers of the eleventh order satisfy the equation (checked numerically)}
\Mis{62}{or-f-HM58b-25}{7, p.~25}{\(x=(M-M')(M''-M'''\)}{\(x=\Hl{5}(M-M')(M''-M'''\)}{\emph{Uncertain.} With the roots \(M\) of the first equation of this note the result holds only for \(\pm5x\) (calculated). Uncertain: without 5 it holds for their reciprocals \(z=\frac{1}{M}\).}
\Mis{63}{or-f-HM58b-28}{7, p.~28}{produit des \Hl{cinq} différences des}{produit des \Hl{six} différences des}{four roots have six differences; only the product of all six is rational here}
\Mis{64}{or-f-HM58b-34}{8, p.~34}{\(x^{4}-6(B^{2}\Hl{+}AC)x^{2}+4(A^{2}\)}{\(x^{4}-6(B^{2}\Hl{-}AC)x^{2}+4(A^{2}\)}{from the substitution; so in the last term}
\Mis{65}{or-f-HM58b-41}{9, p.~41}{\(\displaystyle \frac{d\Theta}{\Hl{dv}}\)}{\(\displaystyle \frac{d\Theta}{\Hl{du}}\)}{\(\vartheta\) is the derivative by \(u\) on p.~\Go{en-f-HM58b-39}{39}; so in the reprint of 1859}
\Mis{66}{or-f-HM58b-41}{9, p.~41}{\(\displaystyle \frac{d\Theta}{\Hl{dv}}=0\)}{\(\displaystyle \frac{d\Theta}{\Hl{du}}=0\)}{the exchange of \(u\) and \(v\) turns this derivative into \(\frac{d\Theta}{dv}\), see p.~\Go{en-f-HM58b-42}{42}; so in the reprint of 1859}
\Mis{67}{or-f-HM58b-42}{9, p.~42}{\Hl{I.}}{\Hl{II.}}{I. stands on p.~\Go{en-f-HM58b-39}{39}, III. on p.~\Go{en-f-HM58b-46}{46}; p.~\Go{en-f-HM58b-50}{50} refers to § II}
\Mis{68}{or-f-HM58b-47}{9, p.~47}{\Hl{Le} seconde \(\Delta_n'\) sera définie comme}{\Hl{La} seconde \(\Delta_n'\) sera définie comme}{the word meant is fonction}
\Mis{69}{or-f-HM58b-47}{9, p.~47}{\(\delta\), \(\delta'\) \Hl{ne peuvent} être pris égaux}{\(\delta\), \(\delta'\) \Hl{peuvent} être pris égaux}{the pair \(\delta=\delta'=1\) must be counted: for prime \(n\) only so do \(N=n+1\), \(N'=n+\varepsilon\) of p.~\Go{en-f-HM58b-39}{39} result}
\Mis{70}{or-f-HM58b-53}{9, p.~53}{\((3,0,16)(4,0,12)\)}{\((3,0,16)(4,0,12)_2\)}{\(4(1,0,3)\) must become \(4(1,-1,4)\), last coefficient even (p.~\Go{en-f-HM58b-46}{46}); like \((4,0,28)_2\) for \(n=23\); checked by calculation}
\Mis{71}{or-f-HM58b-53}{9, p.~53}{\((2,1,11)_{\Hl{2}}(5,2,5)_2\)}{\((2,1,11)_{\Hl{1}}(5,2,5)_2\)}{only \((11,-1,2)\) has an even last coefficient (p.~\Go{en-f-HM58b-45}{45}); checked by calculation}
\Mis{72}{or-f-HM58b-53}{9, p.~53}{\((4,2,31)(8,4,17)_1\)}{\((4,2,31)_1(8,4,17)_1\)}{only \((31,-2,4)\) has the first coefficient odd and the last even (p.~\Go{en-f-HM58b-46}{46}); checked by calculation}
\Mis{73}{or-f-HM58b-53}{9, p.~53}{\(\Hl{\Delta}=120\)}{\(\Hl{\Delta'}=120\)}{second series}
\Mis{74}{or-f-HM58b-53}{9, p.~53}{\((1,0,25)_2(2,1,\Hl{3})_1\)}{\((1,0,25)_2(2,1,\Hl{13})_1\)}{the determinant must be \(-25\)}
\Mis{75}{or-f-HM58b-53}{9, p.~53}{\(11,1,11)_2(4,2,\Hl{32})_1\)}{\(11,1,11)_2(4,2,\Hl{31})_1\)}{the determinant must be \(-120\); so for \(n=23\)}
\Mis{76}{or-f-HM58b-53}{9, p.~53}{\(\Hl{\Delta}=208\)}{\(\Hl{\Delta'}=208\)}{second series}
\Mis{77}{or-f-HM58b-53}{9, p.~53}{\((4,0,52)(8,0,26)_1\)}{\((4,0,52)_2(8,0,26)_1\)}{\(4(1,0,13)\) must become \(4(1,-1,14)\), last coefficient even (p.~\Go{en-f-HM58b-46}{46}); like \((4,0,28)_2\) for \(n=23\); checked by calculation}
\Mis{78}{or-f-HM58b-53}{9, p.~53}{\((11,1,\Hl{29})_2(11,-1\)}{\((11,1,\Hl{19})_2(11,-1\)}{the determinant must be \(-208\)}
\Mis{79}{or-f-HM58b-53}{9, p.~53}{\((11,-1,\Hl{29})_2(7,3,31\)}{\((11,-1,\Hl{19})_2(7,3,31\)}{the determinant must be \(-208\)}
\Mis{80}{or-f-HM58b-53}{9, p.~53}{\(\Hl{\Delta}=168\)}{\(\Hl{\Delta'}=168\)}{second series}
\Mis{81}{or-f-HM58b-56}{9, p.~56}{\(\displaystyle \frac{\Delta+\rho^{2}}{\Hl{4}}\)}{\(\displaystyle \frac{\Delta+\rho^{2}}{\Hl{2}}\)}{from \(\Delta=2n-\rho^{2}\) with \(\rho\) even, above}
\Mis{82}{or-f-HM58b-56}{9, p.~56}{\(\displaystyle \frac{\Delta+\rho'^{2}}{\Hl{4}}\)}{\(\displaystyle \frac{\Delta+\rho'^{2}}{\Hl{2}}\)}{from \(\Delta=2n-\rho^{2}\) with \(\rho\) even, above}
\Mis{83}{or-f-HM58b-57}{9, p.~57}{\(F_{\Hl{1}}(x, \Delta)=0\)}{\(F_{\Hl{4}}(x, \Delta)=0\)}{\(F_1\) belongs to \(\Delta\equiv 1\) (mod 4), p.~\Go{en-f-HM58b-55}{55}; the next formula has \(F_4\)}
\Mis{84}{or-f-HM58b-60}{9, p.~60}{\(\Hl{+19}\)}{\(\Hl{-19}\)}{\(\Delta=19\), the determinant is \(-\Delta\)}
\Mis{85}{or-f-HM58b-60}{9, p.~60}{\(\Sigma(-1)^{i}q^{\Hl{\lambda i^{2}+1}}\)}{\(\Sigma(-1)^{i}q^{\Hl{2i^{2}+i}}\)}{so in the reprint of 1859; checked by calculation}
\Mis{86}{or-f-HM58b-60}{9, p.~60}{\(-3q^{2}+5q^{6}\Hl{-6q^{10}}+\ldots)^{8}\)}{\(-3q^{2}+5q^{6}\Hl{-7q^{12}}+\ldots)^{8}\)}{Jacobi's series, terms \((-1)^{i}(2i+1)q^{i(i+1)}\); the reprint of 1859 has the same mistake}
\Mis{87}{or-f-HM58b-60}{9, p.~60}{\(\displaystyle 744+\frac{\Hl{196\,880}}{e^{\pi\sqrt{\Delta}}}+\ldots\)}{\(\displaystyle 744+\frac{\Hl{196\,884}}{e^{\pi\sqrt{\Delta}}}+\ldots\)}{from the quotient before it; the reprint of 1859 has the same mistake}
\Mis{88}{or-f-HM58b-63}{9, p.~63}{\((x+1)^{4}+5.3^{4}.2^{\Hl{7}}x\)}{\((x+1)^{4}+5.3^{4}.2^{\Hl{10}}x\)}{\( (a-104)/16=(6635624-104)/16=414720=5.3^{4}.2^{10} \)}
\Mis{89}{or-f-HM58b-63}{9, p.~63}{\(q=e^{-\sqrt{\Delta}}\)}{\(q=e^{-\Hl{\pi}\sqrt{\Delta}}\)}{from \( q=e^{i\pi\omega} \), \( \omega=i\sqrt{\Delta} \)}
\Mis{90}{or-f-HM58b-64}{9, p.~64}{\((x+1)^{4}-7^{\Hl{2}}.2^{4}.x\)}{\((x+1)^{4}-7^{\Hl{4}}.2^{4}.x\)}{so on p.~\Go{en-f-HM58b-67}{67}; \( (614552+104)/16=38416=7^{4}.2^{4} \)}
\Mis{91}{or-f-HM58b-65}{9, p.~65}{\(\displaystyle v=\frac{e^{\frac{i\pi}{\Hl{8}}}}{u}\)}{\(\displaystyle v=\frac{e^{\frac{i\pi}{\Hl{4}}}}{u}\)}{with \( n=3 \) this gives \( x^{2}-6x+1=0 \), \( \Delta=2 \); with 8 the equation in \( x \) is not even real}
\Mis{92}{or-f-HM58b-65}{9, p.~65}{\(27, \enspace  39\)}{\(29, \enspace  37\)}{\( \Delta=2n-\rho^{2} \) with \( n=19 \): \( 38-25 \), \( 38-9 \), \( 38-1 \)}
\Mis{93}{or-f-HM58b-65}{9, p.~65}{\(u^{4})+32\Hl{v^{11}}v^{11}-22u^{3}\)}{\(u^{4})+32\Hl{u^{11}}v^{11}-22u^{3}\)}{so in the next formula}
\Mis{94}{or-f-HM58b-66}{9, p.~66}{\(v^{8}\Hl{-}u^{8}\)}{\(v^{8}\Hl{+}u^{8}\)}{\( (v^{4}+u^{4})^{2}-2w^{4} \); the sum is used in the next formula}
\Mis{95}{or-f-HM58b-67}{9, p.~67}{\(\displaystyle u^{\Hl{2}}=\frac{1-v^{4}}{2iv^{2}}\)}{\(\displaystyle u^{\Hl{4}}=\frac{1-v^{4}}{2iv^{2}}\)}{only then \( v=u \) gives \( x(16x^{2}-31x+16)=0 \); the same misprint on p.~\Go{en-f-HM58b-56}{56}}
\Mis{96}{or-f-HM58b-68}{9, p.~68}{\(\displaystyle =\psi\left(-\frac{2}{\omega}\right)=\varphi\left(\Hl{\frac{2}{\omega}}\right)\)}{\(\displaystyle =\psi\left(-\frac{2}{\omega}\right)=\varphi\left(\Hl{\frac{\omega}{2}}\right)\)}{\( \psi(-1/t)=\varphi(t) \) with \( t=\omega/2 \); the next formula uses it so}
\MisW{97}{or-f-HM58b-69}{9, p.~69}{la puissance de \(x\) redevient égal}{la puissance \Hl{la plus élevée }de \(x\) redevient égal}{words left out; so in the note on p.~\Go{en-f-HM58b-57}{57}}
\Mis{98}{or-f-HM58b-70}{9, p.~70}{\((1\Hl{-}q)(1+q^{3})(1+q^{5})\)}{\((1\Hl{+}q)(1+q^{3})(1+q^{5})\)}{the series \( 1-q+2q^{2}-\ldots \) belongs to \( 1+q \)}
\Mis{99}{or-f-HM58b-71}{9, p.~71}{\(960u^{8}+3\,\Hl{556}\,492u^{16}+\ldots\)}{\(960u^{8}+3\,\Hl{550}\,492u^{16}+\ldots\)}{so on pp.~\Go{en-f-HM58b-52}{52} and \Go{en-f-HM58b-69}{69}; only this is divisible by 11, as the next formula requires}
\Mis{100}{or-f-HM58b-71}{9, p.~71}{\(q^{2}+3q^{3}+4q^{4}\Hl{+3}q^{5}+\ldots)\)}{\(q^{2}+3q^{3}+4q^{4}\Hl{-4}q^{5}+\ldots)\)}{both ways of calculating give \( -4\equiv 7 \) (mod 11)}
\Mis{101}{or-f-HM58b-74}{9, p.~74}{\((\Hl{2x^{2}+2x}+1)(4x^{2}+x\)}{\((\Hl{4x^{2}+5x}+1)(4x^{2}+x\)}{from the congruence on p.~\Go{en-f-HM58b-73}{73} with \( g=5 \); the printed factor belongs to \( g=3 \)}
\Mis{102}{or-f-HM58b-74}{9, p.~74}{\(\displaystyle \vartheta(k)\equiv a\frac{k-6\Hl{k}}{k-b}\)}{\(\displaystyle \vartheta(k)\equiv a\frac{k-6\Hl{b}}{k-b}\)}{so in the next fraction}
\Mis{103}{or-f-HM58b-77}{9, p.~77}{fonctions \Hl{analytiques} a donné}{fonctions \Hl{elliptiques} a donné}{\emph{Uncertain.} Meant are the reduced modular equations of degree 7 and 11, ``résolubles par les fonctions elliptiques'' (p.~\Go{en-f-HM58b-81}{81}); inferred from the sense only}
\Mis{104}{or-f-HM58b-81}{9, p.~81}{\(+z^{4}u^{6}(1\Hl{+}u^{8})^{5}(\varepsilon+\varepsilon'\)}{\(+z^{4}u^{6}(1\Hl{-}u^{8})^{5}(\varepsilon+\varepsilon'\)}{\( 1-u^{8} \) is the factor in every term, p.~\Go{en-f-HM58b-80}{80}}
\Mis{105}{or-f-HM58b-81}{9, p.~81}{\(\Hl{\varepsilon''u^{24}+\varepsilon'u^{32}+\varepsilon u^{40}}\)}{\(\Hl{\varepsilon'u^{24}+\varepsilon u^{32}}\)}{one term too many: by p.~\Go{en-f-HM58b-79}{79} \(\rho_7=9\), of which the factor \((1-u^8)^5\) takes 5}
\Mis{106}{or-f-HM58b-81}{9, p.~81}{\(+zu^{\Hl{4}}(1-u^{8})^{6}(\theta+\theta'u^{8}\)}{\(+zu^{\Hl{12}}(1-u^{8})^{6}(\theta+\theta'u^{8}\)}{by p.~\Go{en-f-HM58b-79}{79} the exponent is \(\equiv4\) (mod 8) and greater than 60/11; then \(\rho_{10}=12=6+6\)}
\Mis{107}{or-f-HM58b-81}{9, p.~81}{la \Hl{rizoluzione} delle equazioni}{la \Hl{risoluzione} delle equazioni}{Italian risoluzione}
\Mis{108}{or-f-HM58b-85}{10, p.~85}{\Hl{Monatberichte} der Akademie zu}{\Hl{Monats berichte} der Akademie zu}{Monatsberichte}
\Mis{109}{or-f-HM58b-85}{10, p.~85}{substitutions du système (\Hl{\(A^{i}\)}).}{substitutions du système (\Hl{\(A^{\prime}\)}).}{the system (A') is meant}
\Mis{110}{or-f-HM64-298}{11, p.~298}{\(U_{n, n', \Hl{n'''}, \ldots}\)}{\(U_{n, n', \Hl{n''}, \ldots}\)}{so in the formula before it}
\Mis{111}{or-f-HM64-299}{11, p.~299}{\(\Phi(x, y, z)=\varphi(\xi, \eta, \zeta\)}{\(\Phi(x, y, z\Hl{, \ldots})=\varphi(\xi, \eta, \zeta\)}{so above}
\Mis{112}{or-f-HM64-300}{11, p.~300}{\((n)(n')(n'')\ldots\)}{\((n)(n')(n'')\ldots\Hl{(4\delta)^{n+n'+n''+\ldots}}\)}{the integral of \(UV\) just above contains this factor}
\Mis{113}{or-f-HM64-300}{11, p.~300}{\((n)(n')(n'')\ldots\)}{\((n)(n')(n'')\ldots\Hl{(4\delta)^{n+n'+n''+\ldots}}\)}{the integral of \(UV\) just above contains this factor}
\Mis{114}{or-f-HM64-302}{11, p.~302}{\(\displaystyle \frac{(-1)^{\frac{\Hl{n+1}}{2}}U_n}{1.3.5\ldots n.a^{\frac{n+1}{2}}}\)}{\(\displaystyle \frac{(-1)^{\frac{\Hl{n-1}}{2}}U_n}{1.3.5\ldots n.a^{\frac{n+1}{2}}}\)}{for \(n=1\), \(U_1=ax\) (p.~\Go{en-f-HM64-301}{301})}
\Mis{115}{or-f-HM64-307}{11, p.~307}{\(\displaystyle (-1)^{\frac{\Hl{n+1}}{2}}U_{n}\)}{\(\displaystyle (-1)^{\frac{\Hl{n-1}}{2}}U_{n}\)}{for \(n=1\), \(U_1=ax\); the same slip on p.~\Go{en-f-HM64-302}{302}}
\Mis{116}{or-f-HM64-308}{11, p.~308}{\(\Hl{n-1}\)}{\(\Hl{2n-1}\)}{for \(t=0\) the expression begins with \(x^{2n}\), since \(P\) is of degree \(2n\)}
\Mis{117}{or-f-HM64-308}{11, p.~308}{\(\displaystyle \Hl{\frac{1}{2^{2n}(2n)}}U_{2n}\)}{\(\displaystyle \Hl{\frac{2^{2n}}{(2n)}}U_{2n}\)}{for \(a=\frac{1}{2}\), \(U_{2n}\) begins with \(\frac{x^{2n}}{2^{2n}}\) (p.~\Go{en-f-HM64-301}{301}), and \(P\) with \(\frac{z^{2n}}{(2n)}\)}
\Mis{118}{or-f-HM65-321}{12, p.~321}{\(alx-2bly\Hl{+}\ldots-2klu+\varphi\)}{\(alx-2bly\Hl{-}\ldots-2klu+\varphi\)}{so in the expression with \(1\) in place of \(l\), a few lines before}
\Mis{119}{or-f-HM65-321}{12, p.~321}{\(\displaystyle +y\frac{d\psi}{db}+\ldots+\frac{d\psi}{dk})\)}{\(\displaystyle +y\frac{d\psi}{db}+\ldots+\Hl{u}\frac{d\psi}{dk})\)}{\(u\) belongs to \(k\) as \(x\) to \(a\) and \(y\) to \(b\)}
\Mis{120}{or-f-HM65-323}{12, p.~323}{\(x-2b'y+a'^{2}+\Hl{b'})^{-1}\)}{\(x-2b'y+a'^{2}+\Hl{b'^{2}})^{-1}\)}{so on p.~\Go{en-f-HM65-325}{325}}
\Mis{121}{or-f-HM65-324}{12, p.~324}{\(1-y^{2})+\Hl{2bxy}+b^{2}(1-x^{2}\)}{\(1-y^{2})+\Hl{2abxy}+b^{2}(1-x^{2}\)}{so on p.~\Go{en-f-HM65-322}{322} and in the next display}
\Mis{122}{or-f-HM65-329}{12, p.~329}{\(\displaystyle \frac{d^{n}F}{\Hl{dxdy}}\frac{d^{m}(x^{2}+y^{2}-1)^{m+n}}{dx^{m}}\)}{\(\displaystyle \frac{d^{n}F}{\Hl{dy^{n}}}\frac{d^{m}(x^{2}+y^{2}-1)^{m+n}}{dx^{m}}\)}{so in the display before}
\Mis{123}{or-f-HM65-331}{12, p.~331}{\(-2ax-\Hl{by}+a^{2}+b^{2})^{-1}\)}{\(-2ax-\Hl{2by}+a^{2}+b^{2})^{-1}\)}{so on p.~\Go{en-f-HM65-322}{322}}
\Mis{124}{or-f-HM65-331}{12, p.~331}{\(\Hl{n+1}\)}{\(\Hl{n}\)}{\(X_n\) has \(n\) simple roots between the limits, so \(n\) changes of sign}
\Mis{125}{or-f-HM65-336}{12, p.~336}{\(\displaystyle =\frac{\Hl{3}}{2}(7y^{3}-3y)\)}{\(\displaystyle =\frac{\Hl{5}}{2}(7y^{3}-3y)\)}{as in \(\mathcal{V}_{3,0}\)}
\Mis{126}{or-f-HM65-342}{12, p.~342}{\(\displaystyle \frac{n+1.n+2\ldots n+m}{1.2\ldots \Hl{n}}\)}{\(\displaystyle \frac{n+1.n+2\ldots n+m}{1.2\ldots \Hl{m}}\)}{the binomial coefficient of p.~\Go{en-f-HM65-335}{335}; so also on p.~\Go{en-f-HM65-337}{337}}
\Mis{127}{or-f-HM65-342}{12, p.~342}{\(\displaystyle \frac{n+1.n+2\ldots n+m}{1.2\ldots \Hl{n}}\)}{\(\displaystyle \frac{n+1.n+2\ldots n+m}{1.2\ldots \Hl{m}}\)}{the binomial coefficient of p.~\Go{en-f-HM65-335}{335}; so also on p.~\Go{en-f-HM65-337}{337}}
\Mis{128}{or-f-HM65-344}{12, p.~344}{\(=4(\eta^{3}-\Hl{\xi\eta^{2}}-\eta)\)}{\(=4(\eta^{3}-\Hl{\xi^{2}\eta}-\eta)\)}{from \(V_{0,3}\), and by exchange of the variables in \(S_{3,0}\)}
\Mis{129}{or-f-HM65-345}{12, p.~345}{\((1+\Hl{\zeta^{2}}+\eta^{2})^{m+n+1}\)}{\((1+\Hl{\xi^{2}}+\eta^{2})^{m+n+1}\)}{}
\Mis{130}{or-f-HM65-345}{12, p.~345}{\(\displaystyle \xi>\cot\frac{\pi}{\Hl{n+1}}\)}{\(\displaystyle \xi>\cot\frac{\pi}{\Hl{m+1}}\)}{then \(S_{m,0}\) has only real roots in \(\eta\), and by Rolle \(S_{m,n}\) too; the note by Picard rightly refutes the printed condition}
\Mis{131}{or-f-HM65-346}{12, p.~346}{\(\displaystyle \frac{d^{m+n+p+q}(xy-1)^{m+n}}{\Hl{dx^{m+q}dy^{n+q}}}\)}{\(\displaystyle \frac{d^{m+n+p+q}(xy-1)^{m+n}}{\Hl{dx^{n+q}dy^{m+p}}}\)}{the left side requires these orders; for \(m=1\), \(n=p=q=0\) both sides are then \(x\)}
\Mis{132}{or-f-HM73a-127}{13, p.~127}{\Hl{th}}{\Hl{rd}}{}
\Mis{133}{or-f-HM73a-139}{14, p.~139}{\(p-\Hl{1}\)}{\(p-\Hl{2}\)}{\(W\) is constant for \(p=2\), \(2x\) for \(C_1\) (p.~\Go{en-f-HM73a-140}{140}); the sums below end with \(x^{p-2}\)}
\Mis{134}{or-f-HM73a-139}{14, p.~139}{\(\displaystyle \frac{x^{2}}{1.2\ldots p+2}+\frac{x^{4}}{1.2\ldots p+4}\ldots\)}{\(\displaystyle \frac{x^{2}}{1.2\ldots p+2}+\frac{x^{4}}{1.2\ldots p+4}\Hl{-}\ldots\)}{the signs alternate}
\Mis{135}{or-f-HM73a-141}{14, p.~141}{\(\displaystyle W=(-1)^{\frac{p-1}{2}}\sum\)}{\(\displaystyle W=\Hl{-}(-1)^{\frac{p-1}{2}}\sum\)}{as for even \(p\); \(p=3\), \(n=1\) must give \(+2x\), as in \(C_1\) on p.~\Go{en-f-HM73a-140}{140}}
\Mis{136}{or-f-HM73a-142}{14, p.~142}{\(f\leqq\Hl{\sqrt{2D}}\)}{\(f\leqq\Hl{\sqrt[3]{2D}}\)}{the form has three variables; the next bound uses \(f^3\leqq 2D\)}
\Mis{137}{or-f-HM73a-142}{14, p.~142}{\(\displaystyle 124h'\Hl{-}200=\frac{1}{3.5.7.8.9.10.11}\)}{\(\displaystyle 124h'\Hl{+}200=\frac{1}{3.5.7.8.9.10.11}\)}{from \(E_{n+1}=(2n+5)E_n-D_nx\); with \(-200\) the value would be near \(-400\)}
\Mis{138}{or-f-HM73a-142}{14, p.~142}{\(\displaystyle 501h'\Hl{-}578=\frac{1}{3.5.7.8.9.10.11.12}\)}{\(\displaystyle 501h'\Hl{+}578=\frac{1}{3.5.7.8.9.10.11.12}\)}{from \(F_{n+1}=(2n+6)F_n-E_nx\); with \(-578\) the value would be near \(-1156\)}
\MisW{139}{or-f-HM73a-142}{14, p.~142}{\(\displaystyle -6136h'\Hl{-}6736=-\frac{1}{3.5.7.9.10.11.12.13.14}\)}{\(\displaystyle -6136h'\Hl{+}6736=-\frac{1}{3.5.7.9.10.11.12.13.14}\)}{from \(F_{n+1}=(2n+6)F_n-E_nx\)}
\Mis{140}{or-f-HM73a-148}{15, p.~148}{\(\lambda_2^{m+n+1}\ldots\lambda_i^{m+n+\ldots+r+i-}\)}{\(\lambda_2^{m+n+1}\ldots\lambda_i^{m+n+\ldots+r+i-\Hl{1}}\)}{the end of the line did not print; \(f(x)\) begins with \(x^{m+n+\ldots+r+i-1}\)}
\Mis{141}{or-f-HM73b-150}{16, p.~150}{\(\displaystyle =\frac{A_1}{A}+\frac{\delta_1}{A\Hl{\sqrt{A}}}\)}{\(\displaystyle =\frac{A_1}{A}+\frac{\delta_1}{A\Hl{\sqrt[n]{A}}}\)}{as in the other lines; so in the Comptes rendus}
\Mis{142}{or-f-HM73b-154}{16, p.~154}{\(\displaystyle \frac{ax^{2m+1}}{1.2.3\ldots m}\Hl{\int^1} e^{x(1-x)}\)}{\(\displaystyle \frac{ax^{2m+1}}{1.2.3\ldots m}\Hl{\int_0^1} e^{x(1-x)}\)}{the lower limit is missing; it stands in the Comptes rendus}
\Mis{143}{or-f-HM73b-154}{16, p.~154}{\(\displaystyle \frac{ax^{2m+1}}{1.2.3\ldots m}\int^1 e^{x(1-\Hl{x})}z^m\)}{\(\displaystyle \frac{ax^{2m+1}}{1.2.3\ldots m}\int^1 e^{x(1-\Hl{z})}z^m\)}{so in the second line of the page, and in the Comptes rendus}
\Mis{144}{or-f-HM73b-155}{16, p.~155}{\(\displaystyle =\Hl{\int^b} e^{x(b-z)}\frac{f^{\mu}(z)x^{(n+1)\mu+1}}{1.2.3\ldots\mu}\)}{\(\displaystyle =\Hl{\int_0^b} e^{x(b-z)}\frac{f^{\mu}(z)x^{(n+1)\mu+1}}{1.2.3\ldots\mu}\)}{the lower limit is missing}
\Mis{145}{or-f-HM73b-156}{16, p.~156}{\(+N_1\Hl{P_n'}\)}{\(+N_1\Hl{P_1'}\)}{as in the next lines and in the determinant}
\Mis{146}{or-f-HM73b-157}{16, p.~157}{\(N_1+e^bN_2+\ldots+e^{\Hl{b}}N_n=0\)}{\(N_1+e^bN_2+\ldots+e^{\Hl{h}}N_n=0\)}{so on p.~\Go{en-f-HM73b-156}{156} and in the Comptes rendus}
\Mis{147}{or-f-HM73b-159}{16, p.~159}{\(f(\Hl{x_1})=f(p)\)}{\(f(\Hl{z_1})=f(p)\)}{as in the next formula}
\Mis{148}{or-f-HM73b-163}{16, p.~163}{entre les \Hl{limite} \(z=0\) et \(z=a\),}{entre les \Hl{limites} \(z=0\) et \(z=a\),}{}
\Mis{149}{or-f-HM73b-163}{16, p.~163}{\(e^{ax}\Hl{\Phi_1(x)-\Phi_1'(x)}\)}{\(e^{ax}\Hl{\Phi^1(x)-\Phi_1^1(x)}\)}{the upper index 1 belongs to \(F_1\), as on pp.~\Go{en-f-HM73b-162}{162} and \Go{en-f-HM73b-164}{164}; so in the Comptes rendus}
\Mis{150}{or-f-HM73b-164}{16, p.~164}{\((m+1)f^{m-1}f'^2(z)]\)}{\((m+1)f^{m-1}\Hl{(z)}f'^2(z)]\)}{the argument is missing}
\Mis{151}{or-f-HM73b-164}{16, p.~164}{\(\displaystyle \frac{d[e^{-zx}\Theta(z)]}{d\Hl{x}}\)}{\(\displaystyle \frac{d[e^{-zx}\Theta(z)]}{d\Hl{z}}\)}{so in the first formula of the same derivative}
\Mis{152}{or-f-HM73b-168}{16, p.~168}{\(\displaystyle \int_{z_0}^Z\frac{e^{-z}F(z)dz}{z-\Hl{z_0}}\)}{\(\displaystyle \int_{z_0}^Z\frac{e^{-z}F(z)dz}{z-\Hl{z_n}}\)}{from the formula before it; so in the Comptes rendus}
\Mis{153}{or-f-HM73b-171}{16, p.~171}{\(\Hl{z^{n-2}+\theta_2(\zeta)z^{n-3}}+\ldots\)}{\(\Hl{z^{n-1}+\theta_2(\zeta)z^{n-2}}+\ldots\)}{so on p.~\Go{en-f-HM73b-173}{173}}
\Mis{154}{or-f-HM73b-172}{16, p.~172}{\(m\Theta(\Hl{z_i,z_k})=(ik)\)}{\(m\Theta(\Hl{z_k,z_i})=(ik)\)}{from the relation above with \(\zeta=z_i\); \(\Theta\) is not symmetric, see \(\Theta(0,1)\) and \(\Theta(1,0)\) on p.~\Go{en-f-HM73b-180}{180}}
\Mis{155}{or-f-HM73b-172}{16, p.~172}{\Hl{X}. \emph{Soient \(\Delta\) et \(\delta\) les déterminants}}{\Hl{XI}. \emph{Soient \(\Delta\) et \(\delta\) les déterminants}}{X stands already on p.~\Go{en-f-HM73b-169}{169}, XII follows on p.~\Go{en-f-HM73b-175}{175}; so in the Comptes rendus}
\MisW{156}{or-f-HM73b-174}{16, p.~174}{maintenant de \Hl{proche} \(S_1\), \(S_2\),}{maintenant de \Hl{proche en proche} \(S_1\), \(S_2\),}{two words are missing}
\Mis{157}{or-f-HM73b-176}{16, p.~176}{\(e^{z_0}N_0+e^{\Hl{z_0}}N_1+\ldots+e^{z_n}\)}{\(e^{z_0}N_0+e^{\Hl{z_1}}N_1+\ldots+e^{z_n}\)}{so on p.~\Go{en-f-HM73b-177}{177} and in the Comptes rendus}
\Mis{158}{or-f-HM73b-176}{16, p.~176}{\(\displaystyle F(z)=\frac{f^m(z)}{z-\Hl{z_1}}\)}{\(\displaystyle F(z)=\frac{f^m(z)}{z-\Hl{z_i}}\)}{from the definition of \(\varepsilon_m^i\) on p.~\Go{en-f-HM73b-173}{173}; so in the Comptes rendus}
\Mis{159}{or-f-HM73b-177}{16, p.~177}{\(\eta_1^0\), \Hl{\(\eta_1^1\), \(\ldots\), \(\eta_1^n\)}, lorsque}{\(\eta_1^0\), \Hl{\(\eta_2^0\), \(\ldots\), \(\eta_n^0\)}, lorsque}{these are the quantities in the sum above}
\Mis{160}{or-f-HM73b-178}{16, p.~178}{\(\displaystyle =\frac{1}{1.2\ldots m-1}\Hl{\int^x} e^{-z}z^m\)}{\(\displaystyle =\frac{1}{1.2\ldots m-1}\Hl{\int_0^x} e^{-z}z^m\)}{the lower limit is missing}
\clearpage\Drop{after}{0}{Notes}
\Banner{EDITORIAL APPENDIX \quad / \quad 4}{Notes}
\noindent These notes were written for this edition. They tell what became of some results and questions in these papers, and where one can read about it.\par
\Subhead{Letters and quadratic forms}
\KSym{HM43-10}{1, p.~10}{How old were the letters when they appeared?}{The dates at the heads of the two letters are January 1843 and August 1844 (\Go{en-f-HM43-18}{1, p.~18}). They appeared together in \href{https://doi.org/10.1515/crll.1846.32.277}{\emph{J.~reine angew.\ Math.} 32 (1846), 277--299}. At the beginning of the next set (\Go{en-f-HM50-100}{2, p.~100}) Jacobi dates his own reply to 6~August 1845. B.~Belhoste places Hermite's answer about the summer of 1847 (\href{https://doi.org/10.24033/rhm.51}{\emph{Rev.\ hist.\ math.} 2 (1996), 1--66}, pp.~10, 17). Hermite's four letters on numbers appeared in \emph{J.~reine angew.\ Math.} 40 (1850), \href{https://doi.org/10.1515/crll.1850.40.261}{261--278} and \href{https://doi.org/10.1515/crll.1850.40.279}{279--315}.}
\KSym{HM50-128}{2, p.~128}{Where does the eighth variable enter?}{The first form in this calculation has \(n+1\) variables, so that \(n=7\) already includes eight. Picard explains in his second note on \Go{en-f-HM50-129}{2, p.~129} why he omitted the discussion of eight variables and put seven in the conclusion on \Go{en-f-HM50-130}{2, p.~130}. In eight variables the sum of eight squares represents 1, whereas the even form of determinant 1 on the lattice \(E_8\) takes only even values. These are the two classes of positive definite integral unimodular lattices in rank eight. See R.~L.~Griess, Jr., \href{https://doi.org/10.1016/S0022-314X(03)00107-0}{\emph{J.~Number Theory} 103 (2003), 77--84}, \href{https://sites.lsa.umich.edu/rlg/wp-content/uploads/sites/1335/2024/09/uniqe8.pdf}{author's text, Theorem~3.4}.}
\KSym{HM50-131}{2, p.~131}{What does Hermite want to classify?}{He asks for characters of the different kinds of algebraic irrationalities, like those furnished by continued fractions for quadratic irrationalities. His groups here are collections of objects to be distinguished from one another. Compare C.~Goldstein's two translations, \href{https://doi.org/10.24033/rhm.161}{\emph{Rev.\ hist.\ math.} 17 (2011), 211--270}, p.~248, and \href{https://arxiv.org/abs/1910.13139}{arXiv:1910.13139}, p.~9. The glossary follows the latter for \emph{\^etres de raison}.}
\KSym{HM50-148}{2, p.~148}{Which roots of unity?}{Hermite has found that the units in question are roots of unity. He goes on to suggest \(2n'+1\) for the denominator. The unit \(i\) of the Gaussian integers has order four, although there is just one conjugate pair and \(2n'+1=3\). L.~Kronecker's theorem of 1857 gives the first conclusion for every nonzero algebraic integer whose conjugates, including the number itself, all have absolute value at most 1. See \href{https://doi.org/10.1515/crll.1857.53.173}{\emph{J.~reine angew.\ Math.} 53 (1857), 173--175}, as stated by D.~W.~Boyd, \href{https://doi.org/10.4153/cmb-1978-023-x}{\emph{Canad.\ Math.\ Bull.} 21 (1978), 129--133}, p.~129.}
\KSym{HM54-202}{3, p.~202}{The word ``all''}{Hermite begins with an earlier expression for the substitutions that preserve a ternary quadratic form. The question is whether the expression gives every such substitution, even before one requires integral coefficients. L.~E.~Dickson, \href{https://archive.org/details/HistoryOfTheTheoryOfNumbersIii}{\emph{History of the Theory of Numbers} III (1923)}, p.~214, describes the gap found by P.~Bachmann and Hermite's subsequent modification. He refers to Bachmann, \href{https://doi.org/10.1515/crll.1873.76.331}{\emph{J.~reine angew.\ Math.} 76 (1873), 331--341}, and Hermite's letter to Borchardt, \href{https://doi.org/10.1515/crll.1874.78.325}{ibid.\ 78 (1874), 325--328} (\emph{\OE uvres} III, 185--189).}
\KSym{HM54-237}{4, p.~237}{How four squares lead to Hermitian forms}{Hermite has just written \(A\) as a sum of four squares. He now pairs the four real variables into two complex ones and asks which real substitutions come from substitutions on the pair. The form on \Go{en-f-HM54-238}{4, p.~238} is real because the two middle terms are conjugates. C.~Goldstein follows this passage from four real variables to two complex variables in \href{https://doi.org/10.1142/9789813272880_0021}{\emph{Proc.\ ICM 2018} I (2019), 487--522}, \href{https://arxiv.org/abs/1910.13139}{author's text}, pp.~7--12.}
\Subhead{The fifth and fourth degrees}
\KSym{HM58a-6}{5, p.~6}{In what sense is the quintic solved?}{The new variable is essential. For the equation \(x^5-x-a=0\) Hermite chooses \(\omega\) to give the prescribed \(a\), and then writes the five roots separately as single-valued functions of \(\omega\) (\Go{en-f-HM58a-10}{5, p.~10}, \Go{en-f-HM58a-11}{5, p.~11}). C.~Goldstein translates the description of the problem and the sentence in which Hermite says he has solved it (\href{https://doi.org/10.24033/rhm.161}{\emph{Rev.\ hist.\ math.} 17 (2011), 211--270}, pp.~242--245). Her ``uniform'' and our ``single-valued'' render the same word.}
\KSym{HM58a-9}{5, p.~9}{Where are the proofs of the six formulas?}{Hermite supplied them in the letter of 24~September 1900 to Jules Tannery (\Go{en-f-HM58a-13}{6, p.~13}). Picard says that Tannery and Molk had printed the letter with explanations in their \emph{Traité sur la théorie des fonctions elliptiques} and that Tannery gave him the letter itself. On \Go{en-f-HM58a-20}{6, p.~20} Picard explains why the two sets of formulas look different. The congruences on \(a,b,c,d\) reconcile them.}
\KSym{HM58a-10}{5, p.~10}{The sign of the product}{Yu.~V.~Brezhnev draws attention to the last sign in the quintic (\href{https://doi.org/10.17323/1609-4514-2008-8-2-233-271}{\emph{Mosc.\ Math.~J.} 8 (2008), 233--271}, \href{https://arxiv.org/abs/math/0205261}{author's text}, p.~27, note~10). There is another place to make the change. The series for \(\Phi\) on \Go{en-f-HM58a-12}{5, p.~12} begins with \(+\sqrt{40}\,\mathfrak q^{3/8}\), whereas the product as printed gives the negative of that term. In the English a minus sign before the product reconciles the equation with the series.}
\KSym{HM58b-22}{7, p.~22}{Where does the quartic come from?}{The first quartics here arise in finding the points of inflection of a cubic. Hermite compares them with the equations for a transformation of elliptic functions of order three. C.~Goldstein translates this comparison and explains the role of the multiplier equation (\href{https://doi.org/10.24033/rhm.314}{\emph{Rev.\ hist.\ math.} 30 (2024), 149--196}, p.~163, note~31). In her earlier study she translates the comparison of degrees 12 and 24 at \Go{en-f-HM58b-28}{7, p.~28} (\href{https://doi.org/10.24033/rhm.161}{ibid.\ 17 (2011), 211--270}, p.~249).}
\KSym{HM58b-34}{8, p.~34}{Why separate \(T\) from the other letters?}{A change in \(T\) adds the same quantity to all the transformed roots (\Go{en-f-HM58b-31}{8, p.~31}). It disappears from their differences. A.~Cayley restates the theorem for a quartic, writing \(B,C,D\) for \(T_0,T_1,T_2\), and chooses \(T\) to remove the cubic term (\href{https://doi.org/10.1098/rstl.1862.0027}{\emph{Phil.\ Trans.\ R.~Soc.\ London} 152 (1862), 561--578}, pp.~561--562, also \href{https://archive.org/details/collmathpapers04caylrich}{\emph{Collected Mathematical Papers} IV}, pp.~375--376).}
\Subhead{The modular equations}
\KSym{HM58b-54}{9, p.~54}{Hermite after the table, \href{https://archive.org/details/surlathoriedesq00hermgoog/page/n54/mode/1up}{Paris, 1859, p.~42}}{\emph{Separate printing, after the table on \Go{en-f-HM58b-53}{9, p.~53} and before \S~VI (editorial brackets)} ``Before passing to other matters I shall also point out how one might have been led by a wholly arithmetical path to the proposition used above, that the set of equal values of \(v_0,v_1,\ldots,v_n\) is the same as the series of values of \(u\) for which the modular equation acquires these equal roots. Take again the equation \(P\omega^2+2Q\omega+R=0\) and the quantity \(u=\varphi(\omega)\), to which, as I said just now, there correspond the two equal roots \(\varphi((\omega-\mu)/n)\) and \(\varphi((\omega-\mu')/n)\). Putting \((\omega-\mu)/n=\varpi\), we shall have
 \[nP\omega^2+2(P\mu+Q)\varpi+\frac{P\mu^2+2Q\mu+R}{n}=0,\]
 [read \(\varpi^2\) for \(\omega^2\)] an equation with integral coefficients, which we can regard as derived from a quadratic form of the same determinant as \((P,Q,R)\) and which also has all the characteristics peculiar to the equations in \(\omega\). Indeed, since \(n\) is odd and \(\mu\) a multiple of 16, it is clear that we shall have
 \[P\mu+Q\equiv Q\pmod{2},\qquad \frac{P\mu^2+2Q\mu+R}{n}\equiv R\pmod{4}.\]
 If, then, the two forms \((P,Q,R)\) and \(\bigl(nP,P\mu+Q,(P\mu^2+2Q\mu+R)/n\bigr)\) belong to the same class, we shall obtain precisely \(\varphi^8(\omega)=\varphi^8(\varpi)\). But in general they will be inequivalent, and we can only say that \emph{all the values of \(u\) derived from a system of classes of the same determinant recur among the corresponding equal values of the roots \(v_0,v_1,\ldots,v_n\)}.''}
\KSym{HM58b-63}{9, p.~63}{Hermite's note on \(\Delta=37\)}{The \href{https://archive.org/details/surlathoriedesq00hermgoog/page/n62/mode/1up}{printing of 1859, p.~50}, has this note by Hermite at the four equations for \(\Delta=5,9,13,25\). ``In applying it to the case \(\Delta=37\), one will have occasion to verify that in the quantity \(e^{\pi\sqrt{37}}+4372/e^{\pi\sqrt{37}}\) the decimal part begins with eleven zeros.'' The sum is \(199148648.000000000002427\ldots\). A different example follows on p.~51 of that printing, which gives seven initial nines for \(e^{\pi\sqrt{58}}\). The \emph{\OE uvres} give nine. Direct evaluation gives six, \(24591257751.99999982\ldots\).}
\KSym{HM58b-73}{9, p.~73}{Who writes from Pisa?}{From the date 24~March 1859 to the end of \S~XIV on \Go{en-f-HM58b-75}{9, p.~75} the writer is Enrico Betti. For \(n=5\) he describes a group of twelve permutations. In \S~XV Hermite resumes in his own voice and writes down products of differences of roots for \(n=5,7,11\). C.~Goldstein translates parts of Betti's letter and sets the two methods beside one another (\href{https://doi.org/10.24033/rhm.161}{\emph{Rev.\ hist.\ math.} 17 (2011), 211--270}, pp.~236--238, 242--244).}
\Subhead{Polynomials and continued fractions}
\KSym{HM64-294}{11, p.~294}{Which sign for the Hermite polynomials?}{With \(H_n\) as in the \href{https://dlmf.nist.gov/18.5}{\emph{NIST Digital Library of Mathematical Functions}, (18.5.5) and Table~18.5.1}, Hermite's \(U_n\) here is \((-1)^n H_n\). In several variables he expands with \(x+h,y+h_1,\ldots\) on \Go{en-f-HM64-298}{11, p.~298}, and with \(x-h,y-h_1,\ldots\) on \Go{en-f-HM64-301}{11, p.~301}, where the exponent is halved, and on \Go{en-f-HM65-319}{12, p.~319}. Between \Go{en-f-HM64-298}{11, p.~298} and \Go{en-f-HM65-319}{12, p.~319} each coefficient changes by the sign \((-1)^{n+n'+\cdots}\). In 1864 he pairs two different systems \(U,V\) under the integral (\Go{en-f-HM64-300}{11, p.~300}). The next paper takes up the analogy with Legendre's polynomials over a bounded region (\Go{en-f-HM65-320}{12, p.~320}). See also C.~Goldstein, \href{https://doi.org/10.24033/rhm.314}{\emph{Rev.\ hist.\ math.} 30 (2024), 149--196}, pp.~160--162, including her translation of part of the opening comparison.}
\KSym{HM73a-130}{13, p.~130}{Which list of quotients?}{For \(4/(9+4/(11+\cdots))\), G.~Forestier's list in the text agrees through quotient 31. The next is 125 in place of 147. In the list that Picard gives on Bourget's authority, the ninth entry is 3 where the fraction gives 2. One can check the digits by replacing the tail \(4/(81+\cdots)\) first by 0 and then by \(4/81\). The two resulting rational bounds have the same first 32 partial quotients. Compare Hermite, \emph{Report of the British Association}, Bradford meeting of 1873 (London, 1874), \emph{Notices and Abstracts}, pp.~22--23, and Picard's note in \emph{\OE uvres} III, p.~130.}
\KSym{HM73a-146}{15, p.~146}{The proof Hermite left to others}{Hermite tells Borchardt that he will leave the proof of the transcendence of \(\pi\) to others (\href{https://doi.org/10.1515/crll.1873.76.342}{\emph{J.~reine angew.\ Math.} 76 (1873), 342--344}). F.~Lindemann adapted Hermite's method and proved it in \href{https://doi.org/10.1007/BF01446522}{\emph{Math.\ Ann.} 20 (1882), 213--225}. M.~Waldschmidt places the two arguments together in \href{https://doi.org/10.4000/bibnum.893}{\emph{BibNum}, March 2009}, pp.~7--8. E.~P.~Ozhigova gives the opening sentences in Russian in \href{https://www.mathedu.ru/text/ozhigova_sharl_ermit_1982/}{\emph{Sharl' Ermit, 1822--1901}} (Leningrad, Nauka, 1982), p.~90.}
\KSym{HM73a-149}{15, p.~149}{The second calculation by Bourget}{Here the fraction is \((e^3-1)/(e^3+1)\). Forestier gives 8 for the second quotient, and Picard's note gives Bourget's 9 (\emph{\OE uvres} III, p.~149). This time Bourget's list agrees for thirty terms. Where the note continues with \(1,1\), the fraction gives \(3,1,4,\ldots\). For a check, sum the series for \(e^3\) through \(3^{80}/80!\) and bound the remaining terms by a geometric series with ratio \(3/81\). The resulting lower and upper bounds for the fraction give the same first 33 quotients.}
\Subhead{The exponential function}
\KSym{HM73b-161}{16, p.~161}{Why a second proof?}{Distinct roots \(p,q,\ldots\) of \(f'\) need not give distinct values \(f(p),f(q),\ldots\). The argument here therefore leaves open whether the determinant vanishes. See M.~Waldschmidt, \href{https://doi.org/10.4000/bibnum.893}{\emph{BibNum}, March 2009}, pp.~7--8. In the second proof Hermite obtains a power of the determinant of differences of the original roots (\Go{en-f-HM73b-173}{16, p.~173}, \Go{en-f-HM73b-178}{16, p.~178}). Laura Guggenb\"uhl's \href{https://archive.org/details/sourcebookinmath1929smit/page/100/mode/1up}{English extract} begins partway through \S~IX at \Go{en-f-HM73b-168}{16, p.~168}, and ends with the conclusion on \Go{en-f-HM73b-178}{16, p.~178}.}
\KSym{HM73b-181}{16, p.~181}{Why do the last fractions differ?}{Hermite's \href{https://archive.org/details/surlafonctionexp00hermuoft/page/n36/mode/1up}{\emph{Sur la fonction exponentielle} (Paris, 1874), p.~33}, gives \(58291/21444\) and \(158452/21444\) for \(e\) and \(e^2\). Picard's note credits Bourget with changing the last coefficient of the third line from 75 to 73. The change runs through the calculation and gives \(58019/21344\) and \(157712/21344\). Both errors are then less than a millionth. The introduction to Guggenb\"uhl's extract in D.~E.~Smith's \href{https://archive.org/details/sourcebookinmath1929smit/page/99/mode/1up}{\emph{A Source Book in Mathematics} (1929), p.~99}, gives the earlier fractions and mentions the correction.}

\clearpage\Drop{sources}{0}{References}
\Banner{EDITORIAL APPENDIX \quad / \quad 5}{References}
\noindent These are the works that the glossary cites. The numbers after each reference lead back to its entries. The works named in the notes stand there in full.\par\medskip
\newcommand{\GRef}[3]{\par\addvspace{8pt}\noindent\begin{minipage}{\linewidth}
\raggedright\small\AtKey{ref-#1}\makebox[.067\linewidth][l]{\sffamily\bfseries\color{Ochre}[#1]}%
\parbox[t]{.926\linewidth}{\raggedright\strut#2\par\vskip 2pt{\sffamily\footnotesize\raggedright Entries\enspace #3\strut\par}}\par\vskip 7pt\Rule\end{minipage}\par}

\GRef{1}{H.~F.~Baker, \emph{Abel’s Theorem and the Allied Theory Including the Theory of the Theta Functions} (Cambridge: University Press, 1897).\enspace\href{https://archive.org/details/abelstheoremalli00bakeuoft}{\sffamily\footnotesize [Online]}}{\Go{g-70}{70}}
\GRef{2}{L.~E.~Dickson, Hensel's Theory of Algebraic Numbers, \emph{Bulletin of the American Mathematical Society}~17 (1910), 23--36.\enspace\href{https://doi.org/10.1090/S0002-9904-1910-01993-5}{\sffamily\footnotesize [Online]}}{\Go{g-4}{4}, \Go{g-5}{5}, \Go{g-7}{7}, \Go{g-9}{9}, \Go{g-12}{12}, \Go{g-15}{15}, \Go{g-16}{16}, \Go{g-17}{17}, \Go{g-19}{19}, \Go{g-23}{23}, \Go{g-28}{28}, \Go{g-42}{42}}
\GRef{3}{A.~R.~Forsyth, \emph{Theory of Functions of a Complex Variable} (Cambridge: University Press, 1893).\enspace\href{https://archive.org/details/theoryoffunction00fors}{\sffamily\footnotesize [Online]}}{\Go{g-26}{26}, \Go{g-62}{62}}
\GRef{4}{Catherine Goldstein, Charles Hermite's stroll through the Galois fields, \emph{Revue d'histoire des mathématiques} 17 (2011), 211--270.\enspace\href{https://www.numdam.org/item/RHM_2011__17_2_211_0/}{\sffamily\footnotesize [Online]}}{\Go{g-4}{4}, \Go{g-22}{22}, \Go{g-45}{45}, \Go{g-51}{51}, \Go{g-55}{55}, \Go{g-58}{58}, \Go{g-63}{63}, \Go{g-66}{66}, \Go{g-68}{68}, \Go{g-69}{69}, \Go{g-73}{73}, \Go{g-74}{74}, \Go{g-75}{75}, \Go{g-88}{88}}
\GRef{5}{Catherine Goldstein, Long-term history and ephemeral configurations, \emph{Proceedings of the International Congress of Mathematicians 2018}; arXiv 1910.13139.\enspace\href{https://arxiv.org/abs/1910.13139}{\sffamily\footnotesize [Online]}}{\Go{g-48}{48}}
\GRef{6}{Laura Guggenbühl, Hermite. On the Transcendence of \emph{e}, in D.~E.~Smith (ed.), \emph{A Source Book in Mathematics} (New York: McGraw-Hill, 1929), pp.~99--106.\enspace\href{https://archive.org/details/sourcebookinmath1929smit}{\sffamily\footnotesize [Online]}}{\Go{g-76}{76}, \Go{g-77}{77}}
\GRef{7}{G.~B.~Mathews, \emph{Theory of Numbers}, part~I (Cambridge: Deighton, Bell, 1892). The words of the arithmetic of quadratic forms, after Gauss and Dirichlet.\enspace\href{https://archive.org/details/theoryofnumbersp00math}{\sffamily\footnotesize [Online]}}{\Go{g-1}{1}, \Go{g-4}{4}, \Go{g-18}{18}, \Go{g-19}{19}, \Go{g-21}{21}, \Go{g-24}{24}, \Go{g-25}{25}, \Go{g-33}{33}, \Go{g-34}{34}, \Go{g-36}{36}, \Go{g-39}{39}, \Go{g-40}{40}, \Go{g-86}{86}}
\GRef{8}{F.~Klein, \emph{Lectures on the Ikosahedron and the Solution of Equations of the Fifth Degree}, translated by G.~G.~Morrice (London: Trübner, 1888).\enspace\href{https://archive.org/details/lectures-on-icosahedron-felix-klein-george-gavin-morrice}{\sffamily\footnotesize [Online]}}{\Go{g-52}{52}, \Go{g-61}{61}}
\GRef{9}{Eugen Netto, \emph{The Theory of Substitutions and its Applications to Algebra}, translated by F.~N.~Cole (Ann Arbor: Register Publishing Company, 1892).\enspace\href{https://archive.org/details/theoryofsubstitu00nettuoft}{\sffamily\footnotesize [Online]}}{\Go{g-11}{11}, \Go{g-54}{54}, \Go{g-58}{58}}
\GRef{10}{Legh Wilber Reid, \emph{The Elements of the Theory of Algebraic Numbers}, with an introduction by David Hilbert (New York: Macmillan, 1910). A textbook on ideals in quadratic fields; a field is a \emph{realm} there.}{\Go{g-33}{33}, \Go{g-34}{34}, \Go{g-44}{44}}
\GRef{11}{Henry J.~S.~Smith, \emph{Report on the Theory of Numbers} (1859--1865), in \emph{The Collected Mathematical Papers}, volume~I (Oxford: Clarendon Press, 1894).\enspace\href{https://archive.org/details/collectedmathema01smituoft}{\sffamily\footnotesize [Online]}}{\Go{g-1}{1}, \Go{g-2}{2}, \Go{g-3}{3}, \Go{g-7}{7}, \Go{g-10}{10}, \Go{g-11}{11}, \Go{g-18}{18}, \Go{g-19}{19}, \Go{g-20}{20}, \Go{g-21}{21}, \Go{g-23}{23}, \Go{g-24}{24}, \Go{g-25}{25}, \Go{g-27}{27}, \Go{g-35}{35}, \Go{g-36}{36}, \Go{g-37}{37}, \Go{g-38}{38}, \Go{g-39}{39}, \Go{g-41}{41}, \Go{g-44}{44}, \Go{g-53}{53}, \Go{g-61}{61}, \Go{g-64}{64}, \Go{g-65}{65}, \Go{g-67}{67}}
\GRef{12}{E.~T.~Whittaker and G.~N.~Watson, \emph{A Course of Modern Analysis}, third edition (Cambridge: University Press, 1920).}{\Go{g-31}{31}, \Go{g-37}{37}, \Go{g-60}{60}, \Go{g-66}{66}, \Go{g-71}{71}, \Go{g-76}{76}, \Go{g-78}{78}, \Go{g-79}{79}, \Go{g-80}{80}, \Go{g-81}{81}, \Go{g-82}{82}, \Go{g-83}{83}, \Go{g-84}{84}, \Go{g-85}{85}, \Go{g-91}{91}, \Go{g-92}{92}}
\clearpage\Drop{edition}{0}{Text, sources and credits}
\Banner{EDITORIAL APPENDIX \quad / \quad 6}{Text, sources and credits}
\noindent Sixteen papers and letters by Charles Hermite. In the letters to Jacobi he asks how to divide the arguments of Abelian functions and how to distinguish different kinds of algebraic numbers. Two memoirs of 1854 apply the arithmetic of forms first to three variables and then to pairs of conjugate variables. Beside the solution of the quintic by elliptic functions stands a letter of 24~September 1900 to Jules Tannery with proofs of the transformation formulas. The papers on the quartic and the modular equations end with a letter to Brioschi on lowering the degree from eight to seven. Two papers of 1864 and 1865 take up expansions in polynomials of several variables. The last four writings, of 1873, lead from the irrationality of \(e\) to its transcendence.\par
\Subhead{The author}
\noindent Charles Hermite was born at Dieuze on 24~December 1822 and died in Paris on 14~January 1901. He was twenty when he wrote the first letter in this book. From 1869 he taught both at the \'Ecole Polytechnique and at the Sorbonne. He left the former chair in 1876 and held the latter until 1897. See J.~J.~O'Connor and E.~F.~Robertson, \href{https://mathshistory.st-andrews.ac.uk/Biographies/Hermite/}{\emph{MacTutor}, Charles Hermite}.\par
\Subhead{Earlier translations}
\noindent Laura Guggenb\"uhl translated a substantial part of no.~16 as \href{https://archive.org/details/sourcebookinmath1929smit/page/99/mode/1up}{\emph{On the Transcendence of \(e\)}} in D.~E.~Smith (ed.), \emph{A Source Book in Mathematics} (New York, McGraw-Hill, 1929), pp.~99--106. The extract begins within \S~IX at \Go{en-f-HM73b-168}{16, p.~168} and reaches the conclusion of \S~XIII at \Go{en-f-HM73b-178}{16, p.~178}, with omissions. Here both proofs and the numerical examples run together in a new translation. The glossary takes account of her terminology. Where she has ``integral polynomials'' we have ``polynomials''. Her p.~100 and the separate printing of 1874, p.~19, support \(z-z_n\) in the denominator of the last integral on \Go{en-f-HM73b-168}{16, p.~168}. On her p.~100 the powers after \(z^n\) descend from \(n-2\), as on \Go{en-f-HM73b-171}{16, p.~171}. Our English follows the expansion on \Go{en-f-HM73b-173}{16, p.~173} and begins with \(n-1\). At \Go{en-f-HM73b-174}{16, p.~174} her p.~102 describes building up the substitutions in turn. We say explicitly that Hermite composes them one after another. On her p.~104 the list of possible \(Z\)'s starts with \(z_0\). We follow \Go{en-f-HM73b-176}{16, p.~176}, where \(z_0\) has been taken separately and the list starts with \(z_1\).
\par\noindent Catherine Goldstein translates passages from nos.~2, 5, 7 and 9 in \href{https://www.numdam.org/item/RHM_2011__17_2_211_0/}{\emph{Charles Hermite's stroll through the Galois fields}} (2011), pp.~216, 236--238, 242--245, 248--249, and from nos.~2 and 4 in \href{https://arxiv.org/abs/1910.13139}{\emph{Long-term history and ephemeral configurations}} (2019), pp.~7, 9 and 11 of the author's text. Both studies helped with the glossary. We follow her later rendering of \emph{\^etres de raison} on \Go{en-f-HM50-131}{2, p.~131}. On \Go{en-f-HM54-234}{4, p.~234} we take \emph{la plupart} to mean most of the fundamental notions. Her English makes the distinction one of importance. Her chapter \href{https://doi.org/10.1007/978-3-540-34720-0_13}{\emph{The Hermitian Form of Reading the Disquisitiones}} in \emph{The Shaping of Arithmetic} (2007) is a bibliographical reference only. For the English of forms and modular equations the glossary also draws on H.~J.~S.~Smith's \emph{Report on the Theory of Numbers}, G.~B.~Mathews's \emph{Theory of Numbers} and G.~G.~Morrice's translation of F.~Klein's \emph{Lectures on the Ikosahedron}.
\par\noindent Two comparisons followed the draft. Goldstein's \href{https://smf.emath.fr/system/files/filepdf/GOLDSTEIN.pdf}{\emph{Charles Hermite's practices and the problem of the unity of mathematics}} (2024), pp.~160, 163 and 165, notes 23, 31 and 38, includes passages from \Go{en-f-HM64-294}{11, p.~294}, \Go{en-f-HM58b-22}{7, p.~22} and the opening of \Go{en-f-HM73a-127}{13, p.~127}. Where she keeps \emph{rapprochement}, we say ``connection''. For the opening of no.~13 she refers to III, p.~128. The sentence begins on p.~127. E.~P.~Ozhigova's \href{https://www.mathedu.ru/text/ozhigova_sharl_ermit_1982/}{Russian life of Hermite} (1982), p.~90, gives the opening of no.~15, \Go{en-f-HM73a-146}{15, p.~146}, down to the effort the proof would cost. Our English continues with Lambert. The search of 29~December 2026 included OpenAlex, Crossref, HAL, CiNii, Open Library, the Internet Archive, GitHub, Zenodo, Source Library, zbMATH and searches by title on the web, including Scribd.\par
\Subhead{Reading the text}
\noindent The papers and letters of 1843 to 1873 are numbered in the order of their dates. The \Go{list-1}{contents} give the page of each one in both languages. The words at the head of a page open the same paper in the other language. The numbers in the right margin are the page numbers of the print, and each opens the same page in the other language. In the translation a page number stands beside the line in which the page begins, to within a few words.\par
\noindent Hermite's references to numbered formulas and sections are links. Where more than one formula of a paper has the number, the place was decided by reading. References to pages and to other works have no link.\par
\Subhead{The original text}
\noindent The text follows the \emph{\OE uvres de Charles Hermite}, edited by \'Emile Picard (Paris, Gauthier-Villars), I (1905), II (1908) and III (1912). It includes notes signed by C.~G.~J.~Jacobi in no.~2 and a letter from Enrico Betti in no.~9. The initials E.~P. are Picard's. He cites Stouff for the case of seven variables on \Go{en-f-HM50-129}{2, p.~129} and Bourget for the calculations on \Go{en-f-HM58b-52}{9, p.~52}, \Go{en-f-HM73a-130}{13, p.~130}, \Go{en-f-HM73a-149}{15, p.~149} and \Go{en-f-HM73b-181}{16, p.~181}.
\par\noindent Two separate printings afford a comparison. Hermite's \href{https://archive.org/details/surlathoriedesq00hermgoog}{\emph{Sur la théorie des équations modulaires et la résolution de l'équation du cinquième degré}} (Paris, Mallet-Bachelier, 1859), pp.~1--24 and 29--68, contains nos.~5, 7, 8 and 9. Leopold Kronecker's letter to Hermite on pp.~25--28 falls outside this selection. The \Go{after}{notes} translate two passages of Hermite's on pp.~42 and 50 which are absent from the collected text of no.~9. For no.~16 see also \href{https://archive.org/details/surlafonctionexp00hermuoft}{\emph{Sur la fonction exponentielle}} (Paris, Gauthier-Villars, 1874), pp.~1--33. Its last page has the calculation as it stood before Bourget's correction.\par
\noindent The text is an AI transcription of 333 printed pages. Two AI models read each page independently of each other. On 268 pages the two readings were the same, apart from different ways of writing the same print; the 124 differences on the other 65 were decided on the photographs. At the end four runs of Claude Opus 5.6 at effort high read 48~pages of this volume and of three others, drawn at random, sign by sign against the photographs; a program had put 96~errors into them. They found all of them. What they noted besides concerns only the form of a dash, a comma and the indentation of some paragraphs. \par
\noindent The text keeps the spelling, the punctuation and the misprints of the print. The \Go{misprints}{misprints} are listed with their corrections, 151 in all, and besides them 9 uncertain places.
\par
\noindent \emph{Limits of the checks.} The two readings can agree on a mistaken letter. The notes explain particular calculations. The comparisons do not establish every step in the proofs.\par
\Subhead{The English text}
\noindent The English text is a new AI translation, made from the original text of this edition. The model was asked to let the reader hear the young man writing to Jacobi, eager to tell him what he has found and a little afraid of taking up his time, and in the papers the delight with which Hermite shows how simply a result comes out. It had the glossary and the sentences in which the author explains his own words. The formulas were not given to the model to write: a program carried them over from the original, and formulas, page marks and notes were compared by program afterwards. The translation was then read beside the original, paragraph by paragraph. In the text that these readers received, 28 words had been changed on purpose so that the sense was wrong; they found all of them. Titles of works stay in their own language, and so do quotations in a third language, with an English version at the foot of the page. The notes with a~Q are ours. The \Go{glossary}{glossary} names works in English that use the terms.\par
\Subhead{Transcription, translation and editing}
\begingroup\small
\noindent All steps were taken on 29 to 31~December 2026. Claude Opus 5.6 at effort low, in eight runs, made the first reading, Claude Sonnet 5.6 at effort low, in eight runs, the second. Claude Opus 5.6 at effort medium decided the differences, in two runs. OpenAI GPT-6.2 Sol in Codex at reasoning effort max translated the sixteen items into English in seven parts. OpenAI GPT-6.3 Astra in Codex at reasoning effort max assembled the translation and compared the separate printings of 1859 and 1874. Claude Opus 5.6 at effort medium, in seven runs, read the English beside the original; besides the words changed on purpose these readers had 26 suggestions, of which 25 were taken in. Claude Opus 5.6 at effort high tested the notes on misprints in eleven runs. Claude Opus 5.6 at effort high compared earlier editions and translations for the glossary and the notes. OpenAI GPT-6.3 Astra in Codex at reasoning effort ultra compared earlier translations with the English, drafted the introduction, guide to the notation and notes, and translated Hermite's two additions of 1859. Another run of Claude Opus 5.6 at effort high checked these texts statement by statement on 30~December. Claude Opus 5.6 at effort max wrote the programs, compiled the glossary and prepared the reader.\par\smallskip
\noindent The photographs of the \emph{\OE uvres} come from the University of Toronto copies at the Internet Archive, \href{https://archive.org/details/oeuvresdecharles01hermuoft}{I}, \href{https://archive.org/details/oeuvresdecharles02hermuoft}{II} and \href{https://archive.org/details/oeuvresdecharles03hermuoft}{III}. The text was newly transcribed and typeset from them. No photographs are reproduced here. The editable source is \href{https://github.com/KokunoYumeto/modern-latex-manuscripts/tree/main/editions/hermite-papers}{on GitHub}.\par\smallskip
\noindent The writings are in the public domain in the European Union and in the United States. The project dedicates its rights in the transcription, translation, editing and typesetting to \href{https://creativecommons.org/publicdomain/zero/1.0/}{CC0 1.0}. The works cited in the glossary and in the notes keep their own terms. The edition is published for educational, non-profit purposes. If you hold rights in a part of it and object to its publication, please \href{https://github.com/KokunoYumeto/modern-latex-manuscripts/issues}{open an issue on GitHub}, and we will take that part down.\par\endgroup

\end{document}